\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}
\usepackage{textcomp}
\usepackage[french,english]{babel}
\usepackage[leqno]{amsmath}\usepackage{amssymb,mathtools,bm,mathrsfs}
\usepackage{array,booktabs,tabularx,longtable,graphicx,needspace,enumitem}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,angles,quotes,calc,intersections,patterns,decorations.markings,positioning,bending}
\usepackage[unicode,colorlinks=true,bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\newcommand{\BookTag}{PC}
\newcommand{\BookShort}{Picard}
\newcommand{\CodeO}{FRANÇAIS}
\newcommand{\NameO}{French}
\newcommand{\HeadO}{{Table}{Glossaire}{Errata}}
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\BookTag-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1\strut}\par\nobreak\vskip 1pt}
\newmarks\UnitMarks
\newcommand{\Here}{o}\newcommand{\Other}{e}
\newcommand{\HeadWords}[3]{\def\HW@c{#1}\def\HW@g{#2}\def\HW@m{#3}}
\HeadWords{Contents}{Glossary}{Misprints}
\newcommand{\EnterLanguage}[3]{\ifnum\pdfstrcmp{#1}{o}=0 \expandafter\HeadWords\HeadO\fi\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\selectlanguage{#3}\setcounter{footnote}{0}\setcounter{equation}{0}}
\newcommand{\UnitName}[4]{\@namedef{U@#1@#2}{#3}\@namedef{B@#1@#2}{#4}}
\newcommand{\Lang@one}[2]{\ifnum\pdfstrcmp{#1}{\Here}=0 {\bfseries #2}\else\Go{#1-\Current}{#2}\fi}
\newcommand{\HeadLinks}{\Go{list-1}{\HW@c}\quad\Go{glossary}{\HW@g}\quad\Go{misprints}{\HW@m}}
\newcommand{\ReadHeader}{\begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\firstmarks\UnitMarks}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries\BookShort}\quad\ifx\Current\@empty\else\@nameuse{U@\Here @\Current}\fi
 \hfil\HeadLinks\ifx\Current\@empty\else\qquad\Lang@one{o}{\CodeO}\hskip.6em\Lang@one{e}{ENGLISH}\fi}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries\BookShort}\quad Editorial appendix\hfil\HeadLinks\quad\Go{edition}{Text and credits}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead\def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead\def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newif\ifJoined 
\newenvironment{headc}{\@endparpenalty\@M\center}{\endcenter}
\newcommand{\Vanish}[1]{\par\begingroup\setbox\z@\vbox{\vskip 9pt\hbox to\hsize{\hfil#1\hfil}\vskip 9pt}\dimen@\dimexpr\ht\z@+\dp\z@+.1pt\relax\cleaders\box\z@\vskip\dimen@\endgroup}
\newcommand{\ChapHead}[2]{\begin{headc}{\Large #1}\par\vskip 8pt{\large #2\par}\vskip 9pt\rule{18mm}{.4pt}\end{headc}}
\newcommand{\Para}[1]{\par\addvspace{9pt plus 2pt minus 1pt}\textbf{#1}}
\newcommand{\Unit}[1]{\par\addvspace{20pt plus 5pt minus 4pt}\if@nobreak\else\ifJoined\else\Needspace{11\baselineskip}\fi\fi\global\Joinedfalse\marks\UnitMarks{#1}\Drop{\Here-#1}{1}{\@nameuse{B@\Here @#1}}\nobreak}
\newcommand{\Sect}[1]{\par\addvspace{12pt plus 4pt minus 3pt}\if@nobreak\else\Needspace{8\baselineskip}\fi\Drop{\Here-#1}{2}{\@nameuse{B@\Here @#1}}\nobreak}
\newcommand{\PlacePrint}[4]{\csgappto{PrintSide@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){\makebox[15mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2}{\FolioName{#2}}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\FolioHere}[1]{\AtKey{\Here-f-#1}\pdfsavepos\begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\newcommand{\Folio}[1]{\ifvmode\AddToHookNext{para/begin}{\FolioHere{#1}}\else\FolioHere{#1}\fi}
\newcommand{\TocLine}[4]{\par\begingroup\noindent\hangindent=13mm\hangafter=1\rightskip=12mm plus 1fil\relax\parfillskip=-12mm\makebox[13mm][l]{\Go{\Here-#1}{#2}}#3\nobreak\hskip 1em plus 1fill\relax\Go{\Here-#1}{#4}\par\endgroup}
\def\@makefnmark{\hbox{\kern.06em\@textsuperscript{\normalfont\sffamily\color{Sea}(\@thefnmark)}}}
\long\def\@makefntext#1{\parindent1em\noindent\hspace*{1em}\@makefnmark\enspace#1}
\newcommand{\Sic}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}}
\newcommand{\Slp}[1]{\hyperlink{slip-#1}{\textcolor{Ochre}{\raisebox{.62ex}{\scalebox{.62}{$\bullet$}}}}}

\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\makebox[\PageCol][r]{\NameO}\makebox[\PageCol][r]{English}}\par\vskip 6pt\Rule}
\newcommand{\CPages}[1]{\hfil\makebox[\PageCol][r]{\sffamily\small\Go{o-#1}{\PageFor{o-#1}}}\makebox[\PageCol][r]{\sffamily\small\Go{e-#1}{\PageFor{e-#1}}}}
\newcommand{\CRow}[4]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}\vskip 1.2pt\noindent\hbox to\linewidth{\makebox[13mm][l]{\sffamily\footnotesize\color{Ink}\strut#2}%
\parbox[t]{61mm}{\raggedright\small\Go{o-#1}{\strut#3\strut}}\hspace{4mm}\parbox[t]{61mm}{\raggedright\small\itshape\Go{e-#1}{\strut#4\strut}}\CPages{#1}}\vskip 1.2pt\Rule\end{minipage}\par}
\newcommand{\PHead}[1]{\par\addvspace{13pt}\Needspace{8\baselineskip}\noindent\Series{#1}\par\nobreak\vskip 4pt\Rule\nobreak}
\newcommand{\ContentsFoot}{\par\nobreak\nointerlineskip\vbox to\z@{\vskip 12pt\noindent\hbox to\linewidth{\sffamily\small\strut\Go{cover}{Title}\hfill\Go{glossary}{Glossary}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Text and credits}}\vss}\par}
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.045\linewidth][l]{No.}\makebox[.375\linewidth][l]{Term of the original}English\hfill\makebox[.082\linewidth][r]{\NameO}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}\vspace*{4pt}\noindent\AtKey{g-#1}\makebox[.045\linewidth][l]{\strut\sffamily\footnotesize\color{Ochre}#1}\parbox[t]{.36\linewidth}{\raggedright\Go{o-#4}{\bfseries\boldmath\strut#2\strut}}\hspace{.015\linewidth}\parbox[t]{.39\linewidth}{\raggedright\Go{e-#4}{\itshape\strut#3\strut}}\hfill\makebox[.082\linewidth][r]{\sffamily\Go{o-#4}{\PageFor{o-#4}}}\makebox[.091\linewidth][r]{\sffamily\Go{e-#4}{\PageFor{e-#4}}}\par
\ifnum\pdfstrcmp{\detokenize{#5}}{}=0 \else\vskip 1pt\begingroup\raggedright\leftskip=.045\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup\fi\vskip 4pt\Rule\end{minipage}\par\penalty0}
\newcommand{\MisHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.11\linewidth][l]{Page}\makebox[.30\linewidth][l]{Print}\makebox[.29\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule}
\newcommand{\Mis}[6]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}\vskip 2.8pt\small\AtKey{sic-#1}\parbox[t]{.10\linewidth}{\raggedright\sffamily\footnotesize\strut\Go{o-#2}{#3}\strut}\hspace{.01\linewidth}\parbox[t]{.29\linewidth}{\raggedright\strut #4\strut}\hspace{.01\linewidth}\parbox[t]{.28\linewidth}{\raggedright\strut #5\strut}\hfill\parbox[t]{.28\linewidth}{\raggedright\footnotesize\strut #6\strut}\vskip 2.8pt\Rule\end{minipage}\par\penalty0}
\newcommand{\Rem}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}\vskip 2.8pt\small\AtKey{slip-#1}\parbox[t]{.10\linewidth}{\raggedright\sffamily\footnotesize\strut\Go{e-#2}{#3}\strut}\hspace{.01\linewidth}\ifnum\pdfstrcmp{\detokenize{#4}}{}=0 \parbox[t]{.88\linewidth}{\raggedright\strut #5\strut}\hfil\else\parbox[t]{.31\linewidth}{\raggedright\strut #4\strut}\hfill\parbox[t]{.56\linewidth}{\raggedright\strut #5\strut}\fi\vskip 2.8pt\Rule\end{minipage}\par\penalty0}
\newcommand{\GRef}[2]{\par\addvspace{5pt}\noindent\AtKey{ref-#1}\hangindent=9mm\hangafter=1\makebox[9mm][l]{\sffamily\small\bfseries\color{Ochre}[#1]}{\small\raggedright #2\par}}

\newcommand{\KSym}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small p.~\FolioName{#1}\quad\Go{o-f-#1}{\NameO}\quad\Go{e-f-#1}{English}}\par\smallskip\leavevmode\strut #3\strut\par\vskip 3.6pt\Rule\end{minipage}\par}
\newcommand{\ReadingChoice}[3]{\par\vskip 6pt\noindent\Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{18}{22}\selectfont #2}\kern 4pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 6pt\Rule}
\newcommand{\Place}[2]{\Go{#1}{#2}\par\smallskip}
\newcommand{\Coord}[1]{\vskip 3mm\Rule\vskip 3mm\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par\vskip 1.2mm\noindent{\sffamily\scriptsize\color{Ink}\raggedright #1\par}}
\makeatother
\AtBeginDocument{\allowdisplaybreaks[1]\lineskiplimit=.6pt\lineskip=2.5pt\abovedisplayskip=7pt plus 3pt minus 4pt\belowdisplayskip=7pt plus 3pt minus 4pt\abovedisplayshortskip=3pt plus 3pt\belowdisplayshortskip=5pt plus 3pt minus 2pt}
\hypersetup{pdftitle={Émile Picard, Traité d'analyse, volume I (1891). French text with an AI translation into English},pdfsubject={The whole first volume: simple and multiple integrals, Laplace's equation and its applications, expansions in series, geometric applications of the infinitesimal calculus, in French and in English. Generated under the coordination of Floris Alderliefste.},pdfauthor={Émile Picard}}
\newcommand{\tang}{\operatorname{tang}}
\newcommand{\arctang}{\operatorname{arc\,tang}}
\newcommand{\OrnamentLine}{\begin{tikzpicture}[x=1cm,y=1cm,baseline]
  \draw[line width=0.35pt] (-1.05,0)--(-0.23,0);
  \draw[line width=0.35pt] (0.23,0)--(1.05,0);
  \draw[line width=0.35pt] (-0.23,0).. controls (-0.10,0.06) and (-0.06,0.06)..(0,0);
  \draw[line width=0.35pt] (0,0).. controls (0.06,-0.06) and (0.10,-0.06)..(0.23,0);
  \foreach \x in {-0.10,0,0.10}{\draw[line width=0.3pt] (\x,0) circle (0.025);}
\end{tikzpicture}}
\newcommand{\ornament}{\Vanish{\OrnamentLine}}
\newcommand{\BookHead}[2]{\begin{headc}{\Huge #1\par}\vskip 10pt{\Large #2}\end{headc}}
\newcommand{\PartHead}[2]{\begin{headc}{\LARGE #1}\par\vskip 9pt{\large #2\par}\vskip 12pt\OrnamentLine\end{headc}}

\newcommand{\figone}{\begin{center}{\small Fig. 1.}\par\nobreak\vspace{0.15em}\begin{tikzpicture}[x=1cm,y=1cm,scale=0.90,line cap=round,line join=round,>=Stealth]
  \draw[line width=0.45pt] (0,0)--(5.05,0);
  \draw[line width=0.45pt] (0,0)--(0,3.05);
  \node[left] at (0,2.98) {$y$};
  \node[right] at (5.02,0) {$x$};
  \node[below left] at (0,0) {$\mathrm{O}$};
  \coordinate (A) at (1.02,1.36);
  \coordinate (C) at (2.25,1.68);
  \coordinate (D) at (2.25,2.38);
  \coordinate (B) at (3.62,1.44);
  \draw[dashed,line width=0.42pt] (1.02,0)--(A);
  \draw[dashed,line width=0.42pt] (2.25,0)--(D);
  \draw[dashed,line width=0.42pt] (3.62,0)--(B);
  \draw[line width=0.62pt] (A).. controls (1.34,1.56) and (1.80,1.68)..(C);
  \draw[line width=0.62pt] (C)--(D);
  \draw[line width=0.62pt] (D).. controls (2.82,2.25) and (3.42,1.78)..(B);
  \node[left] at (A) {$\mathrm{A}$};
  \node[right] at (C) {$\mathrm{C}$};
  \node[above] at (D) {$\mathrm{D}$};
  \node[right] at (B) {$\mathrm{B}$};
  \node[below] at (1.02,0) {$a$};
  \node[below] at (2.25,0) {$c$};
  \node[below] at (3.62,0) {$b$};
\end{tikzpicture}\end{center}}

\newcommand{\figtwo}{\begin{center}{\small Fig. 2.}\par\nobreak\vspace{0.15em}\begin{tikzpicture}[x=1cm,y=1cm,scale=0.90,line cap=round,line join=round,>=Stealth]
  \draw[line width=0.45pt] (0,0)--(5.65,0);
  \draw[line width=0.45pt] (0,0)--(0,3.90);
  \node[left] at (0,3.77) {$y$};
  \node[right] at (5.57,0) {$x$};
  \node[below left] at (0,0) {$\mathrm{O}$};
  \coordinate (alpha) at (0.88,1.43);
  \coordinate (aone) at (1.38,1.78);
  \coordinate (atwo) at (1.90,2.05);
  \coordinate (anm) at (3.55,2.80);
  \coordinate (beta) at (4.38,3.08);
  \draw[dashed,line width=0.42pt] (0.88,0)--(alpha);
  \draw[dashed,line width=0.42pt] (4.38,0)--(beta);
  \draw[line width=0.64pt] (alpha)
    .. controls (1.08,1.62) and (1.22,1.70)..(aone)
    .. controls (1.58,1.88) and (1.70,1.96)..(atwo)
    .. controls (2.38,2.36) and (3.04,2.62)..(anm)
    .. controls (3.88,2.92) and (4.16,3.02)..(beta);
  \foreach \p in {alpha,aone,atwo,anm,beta}{\fill (\p) circle (1.25pt);}
  \node[left] at (alpha) {$\alpha$};
  \node[above left] at (aone) {$\alpha_1$};
  \node[above] at (atwo) {$\alpha_2$};
  \node[above] at (anm) {$\alpha_{n-1}$};
  \node[above] at (beta) {$\beta$};
  \node[left] at (0.88,0.76) {$\mathrm{A}$};
  \node[right] at (4.38,1.62) {$\mathrm{B}$};
  \node[below] at (0.88,0) {$a$};
  \node[below] at (4.38,0) {$b$};
  \node[below right] at (2.18,2.02) {$(\mathrm{C})$};
\end{tikzpicture}\end{center}}

\newcommand{\figthree}{\begin{center}{\small Fig. 3.}\par\nobreak\vspace{0.15em}\begin{tikzpicture}[x=0.35cm,y=0.35cm,line cap=round,line join=round,>={Stealth[length=1.5mm,width=1.1mm]},every node/.append style={font=\small,inner sep=1.5pt}]
  \draw[line width=.45pt] (1.9,11.4)--(1.9,1.9)--(16.6,1.9);
  \node[left] at (1.8,11) {$y$};
  \node[below] at (16.3,1.8) {$x$};
  \node[below left] at (1.9,1.9) {$\mathrm{O}$};
  \draw[dash pattern=on 2.6pt off 1.8pt,line width=.5pt] (4.75,1.9)--(4.75,6.1) (9.2,1.9)--(9.2,10.1) (12,1.9)--(12,6.95);
  \draw[line width=.6pt] (4.75,6.1) .. controls (6,5.35) and (7.9,4.78) .. (9.35,4.77) .. controls (10.9,4.76) and (12,5.6) .. (12,6.95) .. controls (12,8.4) and (10.5,9.75) .. (9.2,10.1);
  \node[above] at (4.65,6.2) {$\alpha$};
  \node[above] at (9.15,10.2) {$\beta$};
  \node[right] at (12.1,6.95) {$\gamma$};
  \node[above] at (7.35,5.2) {$(\mathrm{C})$};
\end{tikzpicture}\end{center}}

\newcommand{\figfour}{\begin{center}{\small Fig. 4.}\par\nobreak\vspace{0.15em}\begin{tikzpicture}[x=0.38cm,y=0.38cm,line cap=round,line join=round,>={Stealth[length=1.5mm,width=1.1mm]},every node/.append style={font=\small,inner sep=1.5pt}]
  \draw[line width=.45pt] (.95,14.6)--(.95,1.65)--(16.8,1.65);
  \node[left] at (.85,14.2) {$y$};
  \node[below] at (16.5,1.55) {$x$};
  \node[below left] at (.95,1.65) {$\mathrm{O}$};
  \draw[line width=.6pt,rotate around={32.7:(8.43,7.86)}] (8.43,7.86) ellipse (5.86 and 4.35);
  \draw[line width=.6pt,rotate around={74.4:(11.2,9.65)}] (11.2,9.65) ellipse (1.477 and 1.031);
  \draw[line width=.6pt] (6.35,6.5) circle (1.25) (7.05,10.2) circle (.72);
  \fill (7.28,10.2) circle (.9pt);
  \node[font=\footnotesize,inner sep=0pt] at (6.8,10.2) {$\mathrm{P}$};
  \draw[->,line width=.6pt] (9.1,12.3) .. controls (8.4,12.25) and (7.7,12) .. (7.1,11.7);
  \draw[->,line width=.6pt] (6.3,9.5) .. controls (6.8,9.1) and (7.4,9.1) .. (7.9,9.55);
  \draw[->,line width=.6pt] (9.7,9.2) .. controls (9.75,9.8) and (9.95,10.4) .. (10.3,10.95);
  \draw[->,line width=.6pt] (5,7.45) .. controls (5.5,7.95) and (6.2,8.15) .. (6.9,8.05);
  \node[right] at (13.65,11) {$(\mathrm{C})$};
  \node[right,font=\footnotesize,inner sep=1pt] at (12.05,8.5) {$(\mathrm{C}^{\prime})$};
  \node[right] at (7.65,6.7) {$(\mathrm{C}^{\prime\prime})$};
  \node[right] at (7.9,10.3) {$(\gamma)$};
\end{tikzpicture}\end{center}}

\newcommand{\figfive}{\begin{center}{\small Fig. 5.}\par\nobreak\vspace{0.15em}\begin{tikzpicture}[x=0.27cm,y=0.27cm,line cap=round,line join=round,>={Stealth[length=1.5mm,width=1.1mm]},every node/.append style={font=\small,inner sep=1.5pt}]
  \draw[line width=.6pt,rotate around={45.9:(9.93,9.85)}] (9.93,9.85) ellipse (6.81 and 4.6);
  \draw[line width=.55pt] (4.05,5.85)--(4.75,6.3) (15.2,13.4)--(15.85,13.85);
  \node at (3.4,5.4) {$\mathrm{A}$};
  \node at (16.6,14.4) {$\mathrm{B}$};
  \node at (5.2,14.2) {$(\mathrm{C}^{\prime})$};
  \node at (14.6,5.6) {$(\mathrm{C})$};
\end{tikzpicture}\end{center}}

\newcommand{\figsix}{\begin{center}{\small Fig. 6.}\par\nobreak\vspace{0.15em}\begin{tikzpicture}[x=0.33cm,y=0.33cm,line cap=round,line join=round,>={Stealth[length=1.5mm,width=1.1mm]},every node/.append style={font=\small,inner sep=1.5pt}]
  \draw[line width=.6pt,rotate around={29.8:(10.28,8.55)}] (10.28,8.55) ellipse (7.5 and 5.35);
  \draw[line width=.6pt,rotate around={39.5:(7.93,7.22)}] (7.93,7.22) ellipse (1.96 and 1.15);
  \draw[line width=.6pt,rotate around={66.7:(13.75,9.47)}] (13.75,9.47) ellipse (1.93 and 1.145);
  \draw[dash pattern=on 2.6pt off 1.8pt,line width=.5pt] (4.75,6.45) .. controls (4.75,8.5) and (6.5,10.3) .. (8.65,10.3) .. controls (10.2,10.3) and (11.15,9.3) .. (11.15,7.95) .. controls (11.15,6) and (9.4,4.18) .. (7.25,4.18) .. controls (5.7,4.18) and (4.75,5.1) .. (4.75,6.45);
  \draw[dash pattern=on 2.6pt off 1.8pt,line width=.5pt] (5.5,6.6) .. controls (5.5,8.2) and (6.6,9.6) .. (7.9,10.95) .. controls (9.3,12.3) and (11.4,13.2) .. (12.75,13.2) .. controls (13.75,13.2) and (14.05,12.3) .. (13.3,11.75) .. controls (12.2,10.9) and (11.55,10) .. (11.55,9) .. controls (11.55,7.9) and (12.9,7.4) .. (13.15,6.4) .. controls (13.35,5.3) and (13.15,4.9) .. (12.4,4.4) .. controls (11.3,3.7) and (9.9,3.45) .. (8.8,3.45) .. controls (6.8,3.45) and (5.5,4.9) .. (5.5,6.6);
  \node at (7.95,7.2) {$(\mathrm{C}^{\prime})$};
  \node at (13.8,9.45) {$(\mathrm{C}^{\prime\prime})$};
  \node at (8.4,12.65) {$(\Gamma^{\prime})$};
  \node at (12.05,5.6) {$(\Gamma)$};
  \node[right] at (15.7,5.8) {$(\mathrm{C})$};
\end{tikzpicture}\end{center}}

\newcommand{\figseven}{\begin{center}{\small Fig. 7.}\par\nobreak\vspace{0.15em}\begin{tikzpicture}[x=0.36cm,y=0.36cm,line cap=round,line join=round,>={Stealth[length=1.5mm,width=1.1mm]},every node/.append style={font=\small,inner sep=1.5pt}]
  \draw[line width=.6pt,rotate around={28.8:(10.45,9.28)}] (10.45,9.28) ellipse (7.81 and 6.37);
  \draw[dash pattern=on 2.6pt off 1.8pt,line width=.5pt,rotate around={28.65:(10.43,9.3)}] (10.43,9.3) ellipse (6.785 and 5.335);
  \draw[line width=.6pt] (7.4,7.6) circle (1.62) (13.55,10.93) circle (1.62);
  \draw[dash pattern=on 2.6pt off 1.8pt,line width=.5pt] (7.45,7.6) circle (2.65) (13.55,10.93) circle (2.65);
  \draw[dash pattern=on 2.6pt off 1.8pt,line width=.5pt] (7.7,10.24) .. controls (8.5,11.3) and (9.8,12.1) .. (11.2,12.2);
  \draw[->,line width=.6pt] (9.75,12.4) .. controls (9.2,12.2) and (8.7,11.9) .. (8.2,11.45);
  \draw[->,line width=.6pt] (8.8,10.85) .. controls (9.2,11.2) and (9.7,11.45) .. (10.3,11.65);
  \node at (7.4,7.65) {$(\mathrm{C}^{\prime})$};
  \node at (13.55,10.95) {$(\mathrm{C}^{\prime\prime})$};
  \node at (7.15,10.65) {$m$};
  \node at (10.75,12.65) {$n$};
  \node at (8.75,13.2) {$(\Gamma)$};
  \node at (9.2,4.5) {$(\Gamma^{\prime})$};
  \node at (13.6,7.3) {$(\Gamma^{\prime\prime})$};
  \node[right] at (17.05,6.2) {$(\mathrm{C})$};
\end{tikzpicture}\end{center}}

\UnitName{o}{title}{Titres}{Titres}
\UnitName{o}{intro}{Introduction}{Introduction}
\UnitName{o}{toc}{Table des matières}{Table des matières}
\UnitName{o}{c1}{I. Intégrales définies}{I. Intégrales définies}
\UnitName{o}{1.I}{I, I. L'intégrale définie}{I, I. L'intégrale définie}
\UnitName{o}{1.II}{I, II. Fonction ayant pour dérivée une fonction donnée}{I, II. Fonction ayant pour dérivée une fonction donnée}
\UnitName{o}{1.III}{I, III. Intégrations par parties}{I, III. Intégrations par parties}
\UnitName{o}{1.IV}{I, IV. Extension de la notion d'intégrale définie}{I, IV. Extension de la notion d'intégrale définie}
\UnitName{o}{1.V}{I, V. Différentiation sous le signe d'intégration}{I, V. Différentiation sous le signe d'intégration}
\UnitName{o}{1.VI}{I, VI. Fonction complexe d'une variable réelle}{I, VI. Fonction complexe d'une variable réelle}
\UnitName{o}{c2}{II. Intégrales indéfinies}{II. Intégrales indéfinies}
\UnitName{o}{2.I}{II, I. Intégrales des fractions rationnelles}{II, I. Intégrales des fractions rationnelles}
\UnitName{o}{2.II}{II, II. Intégrales hyperelliptiques}{II, II. Intégrales hyperelliptiques}
\UnitName{o}{2.III}{II, III. Intégrales de différentielles algébriques}{II, III. Intégrales de différentielles algébriques}
\UnitName{o}{2.IV}{II, IV. Fonctions rationnelles de sin x et cos x}{II, IV. Fonctions rationnelles de sin x et cos x}
\UnitName{o}{c3}{III. Intégrales curvilignes}{III. Intégrales curvilignes}
\UnitName{o}{3.I}{III, I. Définition des intégrales curvilignes}{III, I. Définition des intégrales curvilignes}
\UnitName{o}{3.II}{III, II. Quand elle ne dépend que des limites}{III, II. Quand elle ne dépend que des limites}
\UnitName{o}{3.III}{III, III. Fonction de la limite supérieure}{III, III. Fonction de la limite supérieure}
\UnitName{o}{3.IV}{III, IV. Contours fermés. Racines communes}{III, IV. Contours fermés. Racines communes}
\UnitName{o}{c4}{IV. Des intégrales doubles}{IV. Des intégrales doubles}
\UnitName{o}{4.I}{IV, I. Définition des intégrales doubles}{IV, I. Définition des intégrales doubles}
\UnitName{o}{4.II}{IV, II. Changement de variables}{IV, II. Changement de variables}
\UnitName{o}{4.III}{IV, III. Applications}{IV, III. Applications}
\UnitName{o}{4.IV}{IV, IV. Définition des intégrales de surfaces}{IV, IV. Définition des intégrales de surfaces}
\UnitName{o}{4.V}{IV, V. Quand elle ne dépend que du contour}{IV, V. Quand elle ne dépend que du contour}
\UnitName{o}{4.VI}{IV, VI. Formule de Stokes}{IV, VI. Formule de Stokes}
\UnitName{o}{4.VII}{IV, VII. Racines communes à trois équations}{IV, VII. Racines communes à trois équations}
\UnitName{o}{c5}{V. Des intégrales multiples}{V. Des intégrales multiples}
\UnitName{o}{5.I}{V, I. Définition et propriétés}{V, I. Définition et propriétés}
\UnitName{o}{5.II}{V, II. Fonction infinie ou indéterminée}{V, II. Fonction infinie ou indéterminée}
\UnitName{o}{5.III}{V, III. Formules relatives aux intégrales triples}{V, III. Formules relatives aux intégrales triples}
\UnitName{o}{c6}{VI. De l'équation de Laplace}{VI. De l'équation de Laplace}
\UnitName{o}{6.I}{VI, I. Formule fondamentale}{VI, I. Formule fondamentale}
\UnitName{o}{6.II}{VI, II. Problème de Dirichlet dans le cas d'une sphère}{VI, II. Problème de Dirichlet dans le cas d'une sphère}
\UnitName{o}{6.III}{VI, III. Sur une généralisation de l'intégrale de Gauss}{VI, III. Sur une généralisation de l'intégrale de Gauss}
\UnitName{o}{6.IV}{VI, IV. Principe de Dirichlet pour une surface convexe}{VI, IV. Principe de Dirichlet pour une surface convexe}
\UnitName{o}{c7}{VII. Attraction et potentiel}{VII. Attraction et potentiel}
\UnitName{o}{7.I}{VII, I. Le potentiel, premières propriétés}{VII, I. Le potentiel, premières propriétés}
\UnitName{o}{7.II}{VII, II. Formule de Poisson}{VII, II. Formule de Poisson}
\UnitName{o}{7.III}{VII, III. Attraction d'une couche superficielle}{VII, III. Attraction d'une couche superficielle}
\UnitName{o}{7.IV}{VII, IV. Méthode de M. Neumann}{VII, IV. Méthode de M. Neumann}
\UnitName{o}{c8}{VIII. Intégration des séries}{VIII. Intégration des séries}
\UnitName{o}{8.I}{VIII, I. Des séries uniformément convergentes}{VIII, I. Des séries uniformément convergentes}
\UnitName{o}{8.II}{VIII, II. Séries entières}{VIII, II. Séries entières}
\UnitName{o}{c9}{IX. Des séries trigonométriques}{IX. Des séries trigonométriques}
\UnitName{o}{9.I}{IX, I. Généralités}{IX, I. Généralités}
\UnitName{o}{9.II}{IX, II. Série de Fourier}{IX, II. Série de Fourier}
\UnitName{o}{9.III}{IX, III. Les séries les plus générales}{IX, III. Les séries les plus générales}
\UnitName{o}{9.IV}{IX, IV. L'intégrale de Poisson}{IX, IV. L'intégrale de Poisson}
\UnitName{o}{c10}{X. Séries multiples}{X. Séries multiples}
\UnitName{o}{10.I}{X, I. Généralités sur les séries multiples}{X, I. Généralités sur les séries multiples}
\UnitName{o}{10.II}{X, II. Quelques applications}{X, II. Quelques applications}
\UnitName{o}{10.III}{X, III. Entiers qui ne sont pas arbitraires}{X, III. Entiers qui ne sont pas arbitraires}
\UnitName{o}{c11}{XI. Théorie des enveloppes}{XI. Théorie des enveloppes}
\UnitName{o}{11.I}{XI, I. Théorie des enveloppes}{XI, I. Théorie des enveloppes}
\UnitName{o}{11.II}{XI, II. Surfaces réglées}{XI, II. Surfaces réglées}
\UnitName{o}{11.III}{XI, III. Généralités sur les complexes}{XI, III. Généralités sur les complexes}
\UnitName{o}{c12}{XII. Théorie du contact}{XII. Théorie du contact}
\UnitName{o}{12.I}{XII, I. Contact des courbes planes}{XII, I. Contact des courbes planes}
\UnitName{o}{12.II}{XII, II. Courbure des courbes planes}{XII, II. Courbure des courbes planes}
\UnitName{o}{12.III}{XII, III. Contact des courbes gauches}{XII, III. Contact des courbes gauches}
\UnitName{o}{12.IV}{XII, IV. Courbes gauches algébriques}{XII, IV. Courbes gauches algébriques}
\UnitName{o}{c13}{XIII. Courbure et torsion des courbes gauches}{XIII. Courbure et torsion des courbes gauches}
\UnitName{o}{13.I}{XIII, I. Courbure et torsion des courbes gauches}{XIII, I. Courbure et torsion des courbes gauches}
\UnitName{o}{13.II}{XIII, II. Formules de Frenet}{XIII, II. Formules de Frenet}
\UnitName{o}{13.III}{XIII, III. Développées des courbes gauches}{XIII, III. Développées des courbes gauches}
\UnitName{o}{c14}{XIV. Des courbes tracées sur une surface}{XIV. Des courbes tracées sur une surface}
\UnitName{o}{14.I}{XIV, I. Euler et Meusnier}{XIV, I. Euler et Meusnier}
\UnitName{o}{14.II}{XIV, II. Lignes de courbure}{XIV, II. Lignes de courbure}
\UnitName{o}{14.III}{XIV, III. Théorème de Joachimsthal}{XIV, III. Théorème de Joachimsthal}
\UnitName{o}{14.IV}{XIV, IV. Surface enveloppe de sphères}{XIV, IV. Surface enveloppe de sphères}
\UnitName{o}{14.V}{XIV, V. Généralités sur les lignes asymptotiques}{XIV, V. Généralités sur les lignes asymptotiques}
\UnitName{o}{14.VI}{XIV, VI. Lignes asymptotiques, surfaces réglées}{XIV, VI. Lignes asymptotiques, surfaces réglées}
\UnitName{o}{c15}{XV. Surfaces applicables}{XV. Surfaces applicables}
\UnitName{o}{15.I}{XV, I. Le carré de l'élément d'arc}{XV, I. Le carré de l'élément d'arc}
\UnitName{o}{15.II}{XV, II. Représentation conforme d'un plan sur un plan}{XV, II. Représentation conforme d'un plan sur un plan}
\UnitName{o}{15.III}{XV, III. Quelques exemples de représentation conforme}{XV, III. Quelques exemples de représentation conforme}
\UnitName{o}{15.IV}{XV, IV. Carte d'une surface}{XV, IV. Carte d'une surface}
\UnitName{e}{title}{Title pages}{Title pages}
\UnitName{e}{intro}{Introduction}{Introduction}
\UnitName{e}{toc}{Table of contents}{Table of contents}
\UnitName{e}{c1}{I. Definite integrals}{I. Definite integrals}
\UnitName{e}{1.I}{I, I. The definite integral}{I, I. The definite integral}
\UnitName{e}{1.II}{I, II. A function whose derivative is a given function}{I, II. A function whose derivative is a given function}
\UnitName{e}{1.III}{I, III. Integration by parts}{I, III. Integration by parts}
\UnitName{e}{1.IV}{I, IV. Extension of the notion of the definite integral}{I, IV. Extension of the notion of the definite integral}
\UnitName{e}{1.V}{I, V. Differentiation under the integral sign}{I, V. Differentiation under the integral sign}
\UnitName{e}{1.VI}{I, VI. Complex function of a real variable}{I, VI. Complex function of a real variable}
\UnitName{e}{c2}{II. Indefinite integrals}{II. Indefinite integrals}
\UnitName{e}{2.I}{II, I. Integrals of rational fractions}{II, I. Integrals of rational fractions}
\UnitName{e}{2.II}{II, II. Hyperelliptic integrals}{II, II. Hyperelliptic integrals}
\UnitName{e}{2.III}{II, III. Integrals of algebraic differentials}{II, III. Integrals of algebraic differentials}
\UnitName{e}{2.IV}{II, IV. Rational functions of sin x and cos x}{II, IV. Rational functions of sin x and cos x}
\UnitName{e}{c3}{III. Curvilinear integrals}{III. Curvilinear integrals}
\UnitName{e}{3.I}{III, I. Definition of curvilinear integrals}{III, I. Definition of curvilinear integrals}
\UnitName{e}{3.II}{III, II. When it depends only on its limits}{III, II. When it depends only on its limits}
\UnitName{e}{3.III}{III, III. Function of the upper limit}{III, III. Function of the upper limit}
\UnitName{e}{3.IV}{III, IV. Closed contours. Common roots}{III, IV. Closed contours. Common roots}
\UnitName{e}{c4}{IV. Double integrals}{IV. Double integrals}
\UnitName{e}{4.I}{IV, I. Definition of double integrals}{IV, I. Definition of double integrals}
\UnitName{e}{4.II}{IV, II. Change of variables}{IV, II. Change of variables}
\UnitName{e}{4.III}{IV, III. Applications}{IV, III. Applications}
\UnitName{e}{4.IV}{IV, IV. Definition of surface integrals}{IV, IV. Definition of surface integrals}
\UnitName{e}{4.V}{IV, V. When it depends only on the contour}{IV, V. When it depends only on the contour}
\UnitName{e}{4.VI}{IV, VI. Stokes' formula}{IV, VI. Stokes' formula}
\UnitName{e}{4.VII}{IV, VII. Common roots of three equations}{IV, VII. Common roots of three equations}
\UnitName{e}{c5}{V. Multiple integrals}{V. Multiple integrals}
\UnitName{e}{5.I}{V, I. Definition and properties}{V, I. Definition and properties}
\UnitName{e}{5.II}{V, II. Infinite or indeterminate function}{V, II. Infinite or indeterminate function}
\UnitName{e}{5.III}{V, III. Formulas for triple integrals}{V, III. Formulas for triple integrals}
\UnitName{e}{c6}{VI. Laplace's equation}{VI. Laplace's equation}
\UnitName{e}{6.I}{VI, I. Fundamental formula}{VI, I. Fundamental formula}
\UnitName{e}{6.II}{VI, II. The Dirichlet problem for a sphere}{VI, II. The Dirichlet problem for a sphere}
\UnitName{e}{6.III}{VI, III. On a generalization of Gauss's integral}{VI, III. On a generalization of Gauss's integral}
\UnitName{e}{6.IV}{VI, IV. Dirichlet's principle for a convex surface}{VI, IV. Dirichlet's principle for a convex surface}
\UnitName{e}{c7}{VII. Attraction and potential}{VII. Attraction and potential}
\UnitName{e}{7.I}{VII, I. The potential, first properties}{VII, I. The potential, first properties}
\UnitName{e}{7.II}{VII, II. Poisson's formula}{VII, II. Poisson's formula}
\UnitName{e}{7.III}{VII, III. Attraction of a surface layer}{VII, III. Attraction of a surface layer}
\UnitName{e}{7.IV}{VII, IV. Mr. Neumann's method}{VII, IV. Mr. Neumann's method}
\UnitName{e}{c8}{VIII. Integration of series}{VIII. Integration of series}
\UnitName{e}{8.I}{VIII, I. Uniformly convergent series}{VIII, I. Uniformly convergent series}
\UnitName{e}{8.II}{VIII, II. Power series}{VIII, II. Power series}
\UnitName{e}{c9}{IX. Trigonometric series}{IX. Trigonometric series}
\UnitName{e}{9.I}{IX, I. General remarks}{IX, I. General remarks}
\UnitName{e}{9.II}{IX, II. The Fourier series}{IX, II. The Fourier series}
\UnitName{e}{9.III}{IX, III. The most general series}{IX, III. The most general series}
\UnitName{e}{9.IV}{IX, IV. The Poisson integral}{IX, IV. The Poisson integral}
\UnitName{e}{c10}{X. Multiple series}{X. Multiple series}
\UnitName{e}{10.I}{X, I. General remarks on multiple series}{X, I. General remarks on multiple series}
\UnitName{e}{10.II}{X, II. Some applications}{X, II. Some applications}
\UnitName{e}{10.III}{X, III. Integers that are not arbitrary}{X, III. Integers that are not arbitrary}
\UnitName{e}{c11}{XI. Theory of envelopes}{XI. Theory of envelopes}
\UnitName{e}{11.I}{XI, I. Theory of envelopes}{XI, I. Theory of envelopes}
\UnitName{e}{11.II}{XI, II. Ruled surfaces}{XI, II. Ruled surfaces}
\UnitName{e}{11.III}{XI, III. General remarks on complexes}{XI, III. General remarks on complexes}
\UnitName{e}{c12}{XII. Theory of contact}{XII. Theory of contact}
\UnitName{e}{12.I}{XII, I. Contact of plane curves}{XII, I. Contact of plane curves}
\UnitName{e}{12.II}{XII, II. Curvature of plane curves}{XII, II. Curvature of plane curves}
\UnitName{e}{12.III}{XII, III. Contact of space curves}{XII, III. Contact of space curves}
\UnitName{e}{12.IV}{XII, IV. Algebraic space curves}{XII, IV. Algebraic space curves}
\UnitName{e}{c13}{XIII. Curvature and torsion of space curves}{XIII. Curvature and torsion of space curves}
\UnitName{e}{13.I}{XIII, I. Curvature and torsion of space curves}{XIII, I. Curvature and torsion of space curves}
\UnitName{e}{13.II}{XIII, II. Frenet's formulas}{XIII, II. Frenet's formulas}
\UnitName{e}{13.III}{XIII, III. Evolutes of space curves}{XIII, III. Evolutes of space curves}
\UnitName{e}{c14}{XIV. Curves drawn on a surface}{XIV. Curves drawn on a surface}
\UnitName{e}{14.I}{XIV, I. Euler and Meusnier}{XIV, I. Euler and Meusnier}
\UnitName{e}{14.II}{XIV, II. Lines of curvature}{XIV, II. Lines of curvature}
\UnitName{e}{14.III}{XIV, III. Joachimsthal's theorem}{XIV, III. Joachimsthal's theorem}
\UnitName{e}{14.IV}{XIV, IV. A surface that is the envelope of spheres}{XIV, IV. A surface that is the envelope of spheres}
\UnitName{e}{14.V}{XIV, V. General remarks on asymptotic lines}{XIV, V. General remarks on asymptotic lines}
\UnitName{e}{14.VI}{XIV, VI. Asymptotic lines, ruled surfaces}{XIV, VI. Asymptotic lines, ruled surfaces}
\UnitName{e}{c15}{XV. Applicable surfaces}{XV. Applicable surfaces}
\UnitName{e}{15.I}{XV, I. The square of the element of arc}{XV, I. The square of the element of arc}
\UnitName{e}{15.II}{XV, II. Conformal representation of a plane on a plane}{XV, II. Conformal representation of a plane on a plane}
\UnitName{e}{15.III}{XV, III. A few examples of conformal representation}{XV, III. A few examples of conformal representation}
\UnitName{e}{15.IV}{XV, IV. Map of a surface}{XV, IV. Map of a surface}
\newcommand{\FolioName}[1]{\ifcsname FN@#1\endcsname\else#1\fi}

\begin{document}

\Drop{cover}{0}{Picard, Traité d'analyse I}
\noindent\Series{READING EDITION, FRENCH AND ENGLISH}\hfill{\sffamily\small\color{Sea}1891}\par
\vspace*{7mm}
\noindent{\LARGE\color{Ink}Émile Picard}\par
\vskip 5mm
\noindent{\fontsize{25}{30}\selectfont\color{Ink}\raggedright Traité d'analyse, tome I\par}
\vskip 1.5mm
\noindent{\Large\itshape\color{Ink}Treatise on Analysis, Volume I\par}
\vskip 4mm
\noindent{\large\color{Ink}Simple and multiple integrals. Laplace's equation and its applications. Expansions in series. Geometric applications of infinitesimal calculus\par}
\vskip 3.5mm
\noindent{\color{Ink}\raggedright This volume was translated into English before, by \textbf{Chlee}: \emph{Treatise on Analysis, Vol~I}, 28~August 2025, on \href{https://www.scribd.com/document/962782804/Traite-Danalyse-Picard-2}{Scribd}. We did not know of that translation when we made ours from the French. We then compared the two sentence by sentence and changed ours in 53~places (\Go{earlier}{more in the appendix}).\par}
\vskip 3.5mm\Rule\vskip 4mm
\noindent\begin{minipage}[c]{.62\linewidth}\raggedright
{\large These are Picard's lectures at the Paris Faculty of Sciences. The volume begins with the definite integral and asks for nothing beyond the elements of differential calculus. Its first part treats simple, curvilinear, surface and multiple integrals. The second applies them to Laplace's equation and the potential and goes on to power series and trigonometric series. The third is a course on the geometry of curves and surfaces that ends with conformal representation and geographical maps.\par}
\end{minipage}\hfill\begin{minipage}[c]{.34\linewidth}\raggedleft\Go{e-f-334}{\resizebox{\linewidth}{!}{\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \coordinate (F) at (-2.66963,0);
  \coordinate (Fp) at (2.66963,0);
  \coordinate (M) at (1.66115,2.06801);
  \coordinate (Mp) at (2.37541,1.73896);
  \coordinate (N) at (0.93941,0);
  \coordinate (K) at (-1.14568,0.72771);
  \coordinate (O) at (0.20569,-2.10231);
  \draw[line width=0.55pt] (0,0) ellipse (3.55 and 2.34);
  \draw[line width=0.40pt] (-3.55,0)--(3.55,0)
    (F)--(M)--(Fp)--(Mp)--(F)
    (M)--(O) (Mp)--(O)--(0.07170,-2.33952)
    (N)--(K)--(O);
  \draw[densely dotted] (M) ++(-154.47:0.51)
    arc[start angle=-154.47,end angle=-109.24,radius=0.51];
  \draw[densely dotted] (Mp) ++(-141.29:0.43)
    arc[start angle=-141.29,end angle=-80.40,radius=0.43];
  \node at (1.18,1.61) {$\alpha$};
  \node at (2.35,0.96) {$\alpha'$};
  \node[below,inner sep=1.5pt] at (F) {$\mathrm{F}$};
  \node[below,inner sep=1.5pt] at (Fp) {$\mathrm{F}'$};
  \node[above,inner sep=1pt] at (M) {$\mathrm{M}$};
  \node[above right,inner sep=0.8pt] at (Mp) {$\mathrm{M}'$};
  \node[above left,inner sep=1pt] at (N) {$\mathrm{N}$};
  \node[above left,inner sep=1pt] at (K) {$\mathrm{K}$};
  \node[right,inner sep=1.2pt] at (O) {$\mathrm{O}$};
\end{tikzpicture}
}}\end{minipage}\par
\vskip 4mm
\noindent\Series{READ THE TEXT}\par\vskip 5pt\Rule
\ReadingChoice{o-title}{French text, AI-transcribed}{After the first edition of 1891}
\ReadingChoice{e-title}{English translation}{AI translation of the whole volume}
\vskip 5mm
\noindent\begin{minipage}[t]{.55\linewidth}
\Series{IN ENGLISH}\par\vskip 6pt
\large\raggedright
\Place{list-1}{Contents: chapters and sections}
\Place{e-intro}{What the work is about}
\Place{e-c3}{Curvilinear integrals (III)}
\Place{e-4.VI}{Stokes' formula (IV, VI)}
\Place{e-c6}{Laplace's equation (VI)}
\Place{e-14.III}{Dupin's theorem (XIV, III)}
\Place{e-15.IV}{Geographical maps (XV, IV)}
\end{minipage}\hfill
\begin{minipage}[t]{.43\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 6pt
\large\raggedright
\Place{glossary}{Glossary}
\Place{symbols}{Notation}
\Place{misprints}{Misprints}
\Place{edition}{Text, sources and credits}
\end{minipage}\par
\vfill
\noindent{\raggedright\small The words at the top of a page lead to the same section in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par}
\Coord{AI transcription, AI translation and drawings: OpenAI GPT-6.2 Sol at reasoning effort max; transcription of pp.~1--87 with Figures 1 and 2: ChatGPT, June 2026, model not recorded. First assembly: OpenAI GPT-6.3 Astra at reasoning effort max. Readings beside the print and the original: Claude Sonnet 5.6 at effort medium, Claude Opus 5.5 at efforts medium and high, Claude Opus 5.6 at effort max. Corrections, Figures 3 to 7, appendix and layout: Claude Opus 5.6 at effort max.}
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{Chapters and sections}
\THead
\PHead{FRONT MATTER}
\CRow{title}{}{Titres}{Title pages}
\CRow{intro}{}{Introduction}{Introduction}
\CRow{toc}{}{Table des matières}{Table of contents}
\PHead{PART ONE. SINGLE AND MULTIPLE INTEGRALS}
\CRow{c1}{\textbf{I}}{\textbf{Intégrales définies}}{\textbf{Definite integrals}}
\CRow{1.I}{I}{Définition de l'intégrale définie, ses propriétés fondamentales}{Definition of the definite integral, its fundamental properties}
\CRow{1.II}{II}{Fonction ayant pour dérivée une fonction donnée. Applications géométriques}{A function whose derivative is a given function. Geometric applications}
\CRow{1.III}{III}{Intégrations par parties. Formule de Taylor. Changement de variable}{Integration by parts. Taylor's formula. Change of variable}
\CRow{1.IV}{IV}{Extension de la notion d'intégrale définie. Cas où la fonction et où les limites deviennent infinies}{Extension of the notion of the definite integral. Cases in which the function or the limits become infinite}
\CRow{1.V}{V}{Différentiation sous le signe d'intégration}{Differentiation under the integral sign}
\CRow{1.VI}{VI}{Intégrale d'une fonction complexe d'une variable réelle}{Integral of a complex function of a real variable}
\CRow{c2}{\textbf{II}}{\textbf{Intégrales indéfinies}}{\textbf{Indefinite integrals}}
\CRow{2.I}{I}{Intégrales des fractions rationnelles}{Integrals of rational fractions}
\CRow{2.II}{II}{Intégrales hyperelliptiques}{Hyperelliptic integrals}
\CRow{2.III}{III}{Intégrales de différentielles algébriques}{Integrals of algebraic differentials}
\CRow{2.IV}{IV}{Intégrales des fonctions rationnelles de $\sin x$ et $\cos x$}{Integrals of rational functions of $\sin x$ and $\cos x$}
\CRow{c3}{\textbf{III}}{\textbf{Intégrales curvilignes}}{\textbf{Curvilinear integrals}}
\CRow{3.I}{I}{Définition des intégrales curvilignes}{Definition of curvilinear integrals}
\CRow{3.II}{II}{Condition pour que l'intégrale curviligne $\int \mathrm{P}\,dx+\mathrm{Q}\,dy$ ne dépende que des limites}{Condition for the curvilinear integral $\int \mathrm{P}\,dx+\mathrm{Q}\,dy$ to depend only on its limits}
\CRow{3.III}{III}{De l'intégrale curviligne considérée comme fonction de sa limite supérieure}{The curvilinear integral as a function of its upper limit}
\CRow{3.IV}{IV}{Exemples d'intégrales effectuées le long d'un contour fermé. Racines communes à deux équations}{Examples of integrals taken along a closed contour. Common roots of two equations}
\CRow{c4}{\textbf{IV}}{\textbf{Des intégrales doubles}}{\textbf{Double integrals}}
\CRow{4.I}{I}{Définition des intégrales doubles}{Definition of double integrals}
\CRow{4.II}{II}{Changement de variables dans les intégrales doubles}{Change of variables in double integrals}
\CRow{4.III}{III}{Applications. Volumes et surfaces}{Applications. Volumes and surfaces}
\CRow{4.IV}{IV}{Définition des intégrales de surfaces}{Definition of surface integrals}
\CRow{4.V}{V}{Condition pour que l'intégrale de surface $\iint \mathrm{A}\,dy\,dz+\mathrm{B}\,dz\,dx+\mathrm{C}\,dx\,dy$ ne dépende que du contour}{Condition for the surface integral $\iint \mathrm{A}\,dy\,dz+\mathrm{B}\,dz\,dx+\mathrm{C}\,dx\,dy$ to depend only on the contour}
\CRow{4.VI}{VI}{Formule de Stokes}{Stokes' formula}
\CRow{4.VII}{VII}{Racines communes à trois équations}{Common roots of three equations}
\CRow{c5}{\textbf{V}}{\textbf{Des intégrales multiples}}{\textbf{Multiple integrals}}
\CRow{5.I}{I}{Définition et propriétés fondamentales des intégrales multiples}{Definition and fundamental properties of multiple integrals}
\CRow{5.II}{II}{Cas où la fonction devient infinie ou indéterminée}{Cases in which the function becomes infinite or indeterminate}
\CRow{5.III}{III}{Quelques formules relatives aux intégrales triples}{A few formulas for triple integrals}
\PHead{PART TWO. LAPLACE'S EQUATION. EXPANSIONS IN SERIES}
\CRow{c6}{\textbf{VI}}{\textbf{De l'équation de Laplace}}{\textbf{Laplace's equation}}
\CRow{6.I}{I}{Formule fondamentale. Énoncé du principe de Dirichlet}{Fundamental formula. Statement of Dirichlet's principle}
\CRow{6.II}{II}{Problème de Dirichlet dans le cas d'une sphère}{The Dirichlet problem for a sphere}
\CRow{6.III}{III}{Sur une généralisation de l'intégrale de Gauss}{On a generalization of Gauss's integral}
\CRow{6.IV}{IV}{Principe de Dirichlet pour une surface convexe}{Dirichlet's principle for a convex surface}
\CRow{c7}{\textbf{VII}}{\textbf{Attraction et potentiel}}{\textbf{Attraction and potential}}
\CRow{7.I}{I}{Définitions et premières propriétés du potentiel}{Definitions and first properties of the potential}
\CRow{7.II}{II}{Formule de Poisson. Propriétés caractéristiques du potentiel. Attraction d'un ellipsoïde}{Poisson's formula. Characteristic properties of the potential. Attraction of an ellipsoid}
\CRow{7.III}{III}{Attraction d'une couche superficielle. Théorème de M. Bertrand}{Attraction of a surface layer. Mr. Bertrand's theorem}
\CRow{7.IV}{IV}{Méthode de M. Robin pour la recherche d'une couche sans action sur un point intérieur}{Mr. Robin's method for finding a layer that exerts no force at an interior point}
\CRow{c8}{\textbf{VIII}}{\textbf{Intégration des séries. Séries entières}}{\textbf{Integration of series. Power series}}
\CRow{8.I}{I}{Des séries uniformément convergentes}{Uniformly convergent series}
\CRow{8.II}{II}{Des séries ordonnées suivant les puissances entières et croissantes de la variable}{Series arranged in increasing integral powers of the variable}
\CRow{c9}{\textbf{IX}}{\textbf{Des séries trigonométriques}}{\textbf{Trigonometric series}}
\CRow{9.I}{I}{Généralités. Intégrale de Dirichlet}{General remarks. Dirichlet's integral}
\CRow{9.II}{II}{Série de Fourier. Ordre des coefficients. Sa convergence uniforme}{The Fourier series. Order of magnitude of the coefficients. Its uniform convergence}
\CRow{9.III}{III}{Sur les séries trigonométriques les plus générales. Théorème de M. Cantor}{On the most general trigonometric series. Mr. Cantor's theorem}
\CRow{9.IV}{IV}{L'intégrale de Poisson. Représentation approchée des fonctions}{The Poisson integral. Approximate representation of functions}
\CRow{c10}{\textbf{X}}{\textbf{Séries multiples}}{\textbf{Multiple series}}
\CRow{10.I}{I}{Généralités sur les séries multiples. Théorème de Cauchy}{General remarks on multiple series. Cauchy's theorem}
\CRow{10.II}{II}{Quelques applications}{Some applications}
\CRow{10.III}{III}{Exemples de séries multiples où les entiers ne sont pas arbitraires}{Examples of multiple series in which the integers are not arbitrary}
\PHead{PART THREE. GEOMETRIC APPLICATIONS}
\CRow{c11}{\textbf{XI}}{\textbf{Théorie des enveloppes. Surfaces réglées. Congruences et complexes}}{\textbf{Theory of envelopes. Ruled surfaces. Congruences and complexes}}
\CRow{11.I}{I}{Théorie des enveloppes. Surfaces développables}{Theory of envelopes. Developable surfaces}
\CRow{11.II}{II}{Surfaces réglées. Congruences de droites}{Ruled surfaces. Line congruences}
\CRow{11.III}{III}{Généralités sur les complexes. Complexes linéaires}{General remarks on complexes. Linear complexes}
\CRow{c12}{\textbf{XII}}{\textbf{Théorie du contact. Courbure}}{\textbf{Theory of contact. Curvature}}
\CRow{12.I}{I}{Contact des courbes planes}{Contact of plane curves}
\CRow{12.II}{II}{Courbure des courbes planes. Développées et développantes}{Curvature of plane curves. Evolutes and involutes}
\CRow{12.III}{III}{Contact des courbes gauches. Contact des courbes et des surfaces}{Contact of space curves. Contact of curves and surfaces}
\CRow{12.IV}{IV}{Remarques sur les courbes gauches algébriques; formules de Cayley. Courbes dont les tangentes appartiennent à un complexe linéaire}{Remarks on algebraic space curves; Cayley's formulas. Curves whose tangents belong to a linear complex}
\CRow{c13}{\textbf{XIII}}{\textbf{Courbure et torsion des courbes gauches. Formules fondamentales}}{\textbf{Curvature and torsion of space curves. Fundamental formulas}}
\CRow{13.I}{I}{Courbure et torsion des courbes gauches. Centre de courbure}{Curvature and torsion of space curves. Center of curvature}
\CRow{13.II}{II}{Formules de Frenet. Quelques applications}{Frenet's formulas. Some applications}
\CRow{13.III}{III}{Développées des courbes gauches. Hélices. Courbes sphériques}{Evolutes of space curves. Helices. Spherical curves}
\CRow{c14}{\textbf{XIV}}{\textbf{Des courbes tracées sur une surface}}{\textbf{Curves drawn on a surface}}
\CRow{14.I}{I}{De la courbure des courbes tracées sur une surface. Théorèmes d'Euler et de Meusnier}{Curvature of curves drawn on a surface. Euler's and Meusnier's theorems}
\CRow{14.II}{II}{Lignes de courbure. Propriétés et équations générales}{Lines of curvature. General properties and equations}
\CRow{14.III}{III}{Théorème de Joachimsthal. Théorème de Dupin}{Joachimsthal's theorem. Dupin's theorem}
\CRow{14.IV}{IV}{Surface enveloppe de sphères. Cyclide de Dupin}{A surface that is the envelope of spheres. Dupin's cyclide}
\CRow{14.V}{V}{Généralités sur les lignes asymptotiques. Quelques exemples}{General remarks on asymptotic lines. A few examples}
\CRow{14.VI}{VI}{Lignes asymptotiques de certaines surfaces réglées}{Asymptotic lines of certain ruled surfaces}
\CRow{c15}{\textbf{XV}}{\textbf{Surfaces applicables. Représentation conforme. Cartes géographiques}}{\textbf{Applicable surfaces. Conformal representation. Geographical maps}}
\CRow{15.I}{I}{Expression du carré de l'élément d'arc sur une surface}{Expression for the square of the element of arc on a surface}
\CRow{15.II}{II}{Représentation conforme d'un plan sur un plan}{Conformal representation of a plane on a plane}
\CRow{15.III}{III}{Quelques exemples de représentation conforme. Sur les substitutions linéaires}{A few examples of conformal representation. On linear substitutions}
\CRow{15.IV}{IV}{Carte d'une surface}{Map of a surface}

\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{o}{e}{french}
\bookmark[dest=PC-o-title,level=0]{AI-transcribed original}
\Unit{title}
\begin{center}

{\Large TRAITÉ}\par\vspace{0.6em}
{\Huge D'ANALYSE.}\par\vspace{1em}
{\Large TOME I.}
\end{center}
\begin{center}

{\scriptsize 16941 \quad Paris. --- Imprimerie GAUTHIER-VILLARS ET FILS, quai des Grands-Augustins, 55.}
\end{center}
\begin{center}
{\small COURS DE LA FACULTÉ DES SCIENCES DE PARIS.}\par\vspace{1em}
{\Huge TRAITÉ}\par\vspace{0.5em}
{\Huge D'ANALYSE}\par\vspace{1.2em}
{\small PAR}\par\vspace{0.6em}
{\Large ÉMILE PICARD,}\par
{\small MEMBRE DE L'INSTITUT,}\par
{\small PROFESSEUR A LA FACULTÉ DES SCIENCES.}\par\vspace{.6em}
{\Large TOME I.}\par\vspace{0.3em}
{\small Intégrales simples et multiples.}\par
{\small L'équation de Laplace et ses applications. Développements en séries.}\par
{\small Applications géométriques du Calcul infinitésimal.}\par\vspace{.8em}
{\small PARIS,}\par
{\small GAUTHIER-VILLARS ET FILS, IMPRIMEURS-LIBRAIRES}\par
{\scriptsize DU BUREAU DES LONGITUDES, DE L'ÉCOLE POLYTECHNIQUE,}\par
{\small Quai des Grands-Augustins, 55.}\par
{\small 1891}\par
{\scriptsize (Tous droits réservés.)}
\end{center}
\clearpage
\Unit{intro}
\begin{center}{\Large INTRODUCTION.}\end{center}

En publiant ce \emph{Traité d'Analyse}, j'ai pour but principal de développer la partie de mon cours de la Faculté des Sciences, relative à la théorie des équations différentielles. Cet Ouvrage sera donc surtout un traité général sur la théorie des équations différentielles à une ou plusieurs variables. Je n'ai cependant pas cru devoir adopter ce dernier titre, et cela pour deux raisons.

D'abord, quelques-uns de mes auditeurs ayant bien voulu exprimer le regret qu'une partie de mon cours lithographié de 1886--1887 ne fût pas reproduite, je me suis décidé à publier un Volume préliminaire commençant par les parties les plus élémentaires du Calcul intégral. De cette façon, je ne suppose chez le lecteur aucune autre connaissance que les éléments du Calcul différentiel aujourd'hui classiques dans les Cours de Mathématiques spéciales.

Un autre motif, d'un caractère tout scientifique, m'engageait encore à garder le titre un peu vague de \emph{Traité d'Analyse}: c'est que la théorie des équations différentielles est intimement liée à plus d'une autre théorie qu'il nous faudra approfondir. Pour ne citer qu'un exemple, l'étude préliminaire des fonctions algébriques est indispensable, quand on veut s'occuper de certaines classes d'équations différentielles.

\Folio{vi}%
Nous ne nous bornerons donc pas strictement à l'étude des équations différentielles; nous rayonnerons autour de ce centre.

Je ne me dissimule pas les difficultés de la tâche que j'entreprends. L'activité de la pensée mathématique est aujourd'hui telle, qu'il est peut-être téméraire de chercher à esquisser, sur un sujet si vaste, l'état actuel de la Science. Le portrait, à le supposer ressemblant, est destiné, dans quelques parties, à vieillir assez vite. Mais peu importe si l'on se propose seulement d'être utile, en servant de guide à ceux qui désirent se mettre au courant de l'Analyse moderne et craignent de s'égarer seuls dans la multiplicité des Mémoires remplissant les journaux scientifiques.

Le présent Volume est le Volume préliminaire dont je parlais plus haut. Dans la première Partie, j'expose les éléments du Calcul intégral, en insistant sur les notions d'intégrale curviligne et d'intégrale de surface, qui jouent un rôle si important en Physique mathématique. La seconde Partie traite d'abord de quelques applications de ces notions générales; au lieu de prendre des exemples sans intérêt, j'ai préféré développer la théorie de l'équation de Laplace et les propriétés fondamentales du potentiel. On y trouvera ensuite l'étude de quelques développements en séries, particulièrement des séries trigonométriques. La troisième Partie est consacrée aux applications géométriques du Calcul infinitésimal; elle est, avec quelques additions, la reproduction de mon cours lithographié.

Un ami dévoué, M. Georges Simart, a été pour moi un précieux collaborateur. Il a bien voulu, avant l'impression, revoir mon manuscrit; ses judicieux conseils m'ont permis \Folio{vii}%
d'améliorer en bien des points ma rédaction et de préciser ou de simplifier plus d'une démonstration. Je suis heureux de lui adresser ici l'expression de mon affectueuse reconnaissance, en même temps que mes remerciements pour la peine qu'il a prise dans la correction des épreuves.

\begin{flushright}Ém. PICARD.\end{flushright}

Paris, le 4 mai 1891.
\clearpage
\Unit{toc}
\begin{center}
{\Large TABLE DES MATIÈRES}\par
{\small DU TOME I.}\par\vspace{1em}
{\large PREMIÈRE PARTIE.}\par
{\normalsize Intégrales simples et multiples.}\par\vspace{0.7em}
{\normalsize CHAPITRE I.}\par
{\small DES INTÉGRALES DÉFINIES.}
\end{center}

\TocLine{1.I}{I.}{--- Définition de l'intégrale définie, ses propriétés fondamentales}{1}
\TocLine{1.II}{II.}{--- Fonction ayant pour dérivée une fonction donnée. --- Applications géométriques}{7}
\TocLine{1.III}{III.}{--- Intégrations par parties. --- Formule de Taylor. --- Changement de variable}{13}
\TocLine{1.IV}{IV.}{--- Extension de la notion d'intégrale définie. --- Cas où la fonction et où les limites deviennent infinies}{20}
\TocLine{1.V}{V.}{--- Différentiation sous le signe d'intégration}{29}
\TocLine{1.VI}{VI.}{--- Intégrale d'une fonction complexe d'une variable réelle}{35}
\needspace{6\baselineskip}\begin{center}{\normalsize CHAPITRE II.}\par{\small INTÉGRALES INDÉFINIES.}\end{center}
\TocLine{2.I}{I.}{--- Intégrales des fractions rationnelles}{38}
\TocLine{2.II}{II.}{--- Intégrales hyperelliptiques}{42}
\TocLine{2.III}{III.}{--- Intégrales de différentielles algébriques}{50}
\TocLine{2.IV}{IV.}{--- Intégrales des fonctions rationnelles de $\sin x$ et $\cos x$}{65}
\needspace{6\baselineskip}\begin{center}{\normalsize CHAPITRE III.}\par{\small INTÉGRALES CURVILIGNES.}\end{center}
\TocLine{3.I}{I.}{--- Définition des intégrales curvilignes}{70}
\TocLine{3.II}{II.}{--- Condition pour que l'intégrale curviligne $\displaystyle\int \mathrm{P}\,dx+\mathrm{Q}\,dy$ ne dépende que des limites}{73}
\TocLine{3.III}{III.}{--- De l'intégrale curviligne considérée comme fonction de sa limite supérieure}{81}
\TocLine{3.IV}{IV.}{--- Exemples d'intégrales effectuées le long d'un contour fermé. --- Racines communes à deux équations}{83}
\needspace{6\baselineskip}\begin{center}{\normalsize CHAPITRE IV.}\par{\small DES INTÉGRALES DOUBLES.}\end{center}
\TocLine{4.I}{I.}{--- Définition des intégrales doubles}{88}
\TocLine{4.II}{II.}{--- Changement de variables dans les intégrales doubles}{98}
\TocLine{4.III}{III.}{--- Applications. --- Volumes et surfaces}{104}
\TocLine{4.IV}{IV.}{--- Définition des intégrales de surfaces}{110}
\TocLine{4.V}{V.}{--- Condition pour que l'intégrale de surface $\displaystyle\iint \mathrm{A}\,dy\,dz+\mathrm{B}\,dz\,dx+\mathrm{C}\,dx\,dy$ ne dépende que du contour}{114}
\TocLine{4.VI}{VI.}{--- Formule de Stokes}{117}
\TocLine{4.VII}{VII.}{--- Racines communes à trois équations}{123}
\needspace{6\baselineskip}\begin{center}{\normalsize CHAPITRE V.}\par{\small DES INTÉGRALES MULTIPLES.}\end{center}
\TocLine{5.I}{I.}{--- Définition et propriétés fondamentales des intégrales multiples}{128}
\TocLine{5.II}{II.}{--- Cas où la fonction devient infinie ou indéterminée}{133}
\TocLine{5.III}{III.}{--- Quelques formules relatives aux intégales\Sic{p917a} triples}{136}
\needspace{6\baselineskip}\begin{center}{\large DEUXIÈME PARTIE.}\par
{\normalsize L'équation de Laplace et ses applications.}\par
{\normalsize Développements en séries.}\par\vspace{0.6em}
{\normalsize CHAPITRE VI.}\par{\small DE L'ÉQUATION DE LAPLACE.}
\end{center}
\TocLine{6.I}{I.}{--- Formule fondamentale. --- Énoncé du principe de Dirichlet}{141}
\TocLine{6.II}{II.}{--- Problème de Dirichlet dans le cas d'une sphère}{147}
\TocLine{6.III}{III.}{--- Sur une généralisation de l'intégrale de Gauss}{153}
\TocLine{6.IV}{IV.}{--- Principe de Dirichlet pour une surface convexe}{158}
\needspace{6\baselineskip}\begin{center}{\normalsize CHAPITRE VII.}\par{\small ATTRACTION ET POTENTIEL.}\end{center}
\TocLine{7.I}{I.}{--- Définitions et premières propriétés du potentiel}{163}
\TocLine{7.II}{II.}{--- Formule de Poisson. --- Propriétés caractéristiques du potentiel. --- Attraction d'un ellipsoïde}{168}
\TocLine{7.III}{III.}{--- Attraction d'une couche superficielle. --- Théorème de M. Bertrand}{177}
\TocLine{7.IV}{IV.}{--- Méthode de M. Robin pour la recherche d'une couche sans action sur un point intérieur}{188}
\needspace{6\baselineskip}\begin{center}{\normalsize CHAPITRE VIII.}\par{\small INTÉGRATIONS\Sic{p918a} DES SÉRIES. --- SÉRIES ENTIÈRES.}\end{center}
\TocLine{8.I}{I.}{--- Des séries uniformément convergentes}{195}
\TocLine{8.II}{II.}{--- Des séries ordonnées suivant les puissances entières et croissantes de la variable}{199}
\needspace{6\baselineskip}\begin{center}{\normalsize CHAPITRE IX.}\par{\small DES SÉRIES TRIGONOMÉTRIQUES.}\end{center}
\TocLine{9.I}{I.}{--- Généralités. --- Intégrale de Dirichlet}{215}
\TocLine{9.II}{II.}{--- Série de Fourier. --- Ordre des coefficients. --- Sa convergence conforme\Sic{p918b}}{221\Sic{p918c}}
\TocLine{9.III}{III.}{--- Sur les séries trigonométriques les plus générales. --- Théorème de M. Cantor}{239}
\TocLine{9.IV}{IV.}{--- L'intégrale de Poisson. --- Représentation approchée des fonctions}{248}
\needspace{6\baselineskip}\begin{center}{\normalsize CHAPITRE X.}\par{\small SÉRIES MULTIPLES.}\end{center}
\TocLine{10.I}{I.}{--- Généralités sur les séries multiples. --- Théorème de Cauchy}{264}
\TocLine{10.II}{II.}{--- Quelques applications}{270}
\TocLine{10.III}{III.}{--- Exemples de séries multiples où les entiers ne sont pas arbitraires}{280}
\needspace{6\baselineskip}\begin{center}{\large TROISIÈME PARTIE.}\par
{\normalsize Applications géométriques du Calcul infinitésimal.}\par\vspace{0.6em}
{\normalsize CHAPITRE XI.}\par{\small THÉORIE DES ENVELOPPES. --- SURFACES RÉGLÉES. CONGRUENCES ET COMPLEXES.}
\end{center}
\TocLine{11.I}{I.}{--- Théorie des enveloppes. --- Surfaces développables}{289}
\TocLine{11.II}{II.}{--- Surfaces réglées. --- Congruences de droites}{301}
\TocLine{11.III}{III.}{--- Généralités sur les complexes. --- Complexes linéaires}{311}
\needspace{6\baselineskip}\begin{center}{\normalsize CHAPITRE XII.}\par{\small THÉORIE DU CONTACT. --- COURBURE.}\end{center}
\TocLine{12.I}{I.}{--- Contact des courbes planes}{318}
\TocLine{12.II}{II.}{--- Courbure des courbes planes. --- Développées et développantes}{326}
\TocLine{12.III}{III.}{--- Contact des courbes gauches. --- Contact des courbes et des surfaces}{335}
\TocLine{12.IV}{IV.}{--- Remarques sur les courbes gauches algébriques; formules de Cayley. --- Courbes dont les tangentes appartiennent à un complexe linéaire}{348}
\needspace{6\baselineskip}\begin{center}{\normalsize CHAPITRE XIII.}\par{\small COURBURE ET TORSION DES COURBES GAUCHES.}\par{\small FORMULES FONDAMENTALES.}\end{center}
\TocLine{13.I}{I.}{--- Courbure et torsion des courbes gauches. --- Centre de courbure}{360}
\TocLine{13.II}{II.}{--- Formules de Frenet. --- Quelques applications}{360\Sic{p919a}}
\TocLine{13.III}{III.}{--- Développées des courbes gauches. --- Hélices. --- Courbes sphériques}{371}
\needspace{6\baselineskip}\begin{center}{\normalsize CHAPITRE XIV.}\par{\small DES COURBES TRACÉES SUR UNE SURFACE.}\end{center}
\TocLine{14.I}{I.}{--- De la courbure des courbes tracées sur une surface. --- Théorèmes d'Euler et de Meunier\Sic{p919b}}{380}
\TocLine{14.II}{II.}{--- Lignes de courbure. --- Propriétés et équations générales}{387}
\TocLine{14.III}{III.}{--- Théorème de Joachimstal\Sic{p919c}. --- Théorème de Dupin}{394}
\TocLine{14.IV}{IV.}{--- Surface enveloppe de sphères. --- Cyclide de Dupin}{399}
\TocLine{14.V}{V.}{--- Généralités sur les lignes asymptotiques. --- Quelques exemples}{404}
\TocLine{14.VI}{VI.}{--- Lignes asymptotiques de certaines surfaces réglées}{410}
\needspace{6\baselineskip}\begin{center}{\normalsize CHAPITRE XV.}\par{\small SURFACES APPLICABLES. --- REPRÉSENTATION CONFORME.}\par{\small CARTES GÉOGRAPHIQUES.}\end{center}
\TocLine{15.I}{I.}{--- Expression du carré de l'élément d'arc sur une surface}{420}
\TocLine{15.II}{II.}{--- Représentation conforme d'un plan sur un plan}{429}
\TocLine{15.III}{III.}{--- Quelques exemples de représentation conforme. --- Sur les substitutions linéaires}{435}
\TocLine{15.IV}{IV.}{--- Carte d'une surface}{451}
\needspace{6\baselineskip}\begin{center}{\small FIN DE LA TABLE DES MATIÈRES DU TOME I.}\end{center}
\clearpage
\Unit{c1}
\Folio{1}%
\BookHead{TRAITÉ\\D'ANALYSE.}{TOME I.}
\PartHead{PREMIÈRE PARTIE.}{INTÉGRALES SIMPLES ET MULTIPLES.}
\ChapHead{CHAPITRE I.}{DES INTÉGRALES DÉFINIES.}

\Unit{1.I}
\begin{headc}\textbf{I. --- Définition de l'intégrale définie, ses propriétés fondamentales.}\end{headc}

\Para{1.} Le Calcul intégral a pris naissance le jour où l'on s'est posé la question suivante: une fonction $f(x)$ étant donnée, existe-t-il une fonction qui admette $f(x)$ pour dérivée, c'est-à-dire une fonction telle que l'on ait
\begin{equation}
\frac{dy}{dx}=f(x).
\tag{1}
\end{equation}
On a d'abord répondu à cette question par une représentation géométrique qui n'a aucune valeur par elle-même, mais qui n'en a pas moins fait faire de grands progrès à la Science. On construisit \Folio{2}%
la courbe $y=f(x)$, et l'on considérait l'aire comprise entre cette courbe, l'axe des $x$ et deux parallèles à l'axe des $y$, l'une fixe, l'autre variable; on montrait que l'aire, considérée comme fonction de l'abscisse $x$ de cette dernière ordonnée, est une fonction de $x$ ayant $f(x)$ pour dérivée. Il est clair qu'à moins d'admettre que la notion d'aire est une notion première, il n'y a pas là une réponse rigoureuse au problème posé.

Nous allons supposer que la fonction $f(x)$ est une fonction continue de $x$ entre les limites où restera cette variable. Les considérations suivantes conduisent d'elles-mêmes à la combinaison analytique qui, dans le Calcul intégral, joue le rôle essentiel.

Admettons, pour un moment, qu'il existe une fonction $y$ satisfaisant à la relation (1), la fonction $y$ prenant la valeur $y_0$ pour $x=a$, et la valeur $\mathrm{Y}$ pour $x=b$. Partageons l'intervalle $(a,b)$ en $n$ intervalles et soient $x_1,x_2,\ldots,x_{n-1}$ les valeurs de $x$ aux points de subdivision; on désignera par $y_1,y_2,\ldots,y_{n-1}$ les valeurs correspondantes de $y$. Si l'intervalle $x_1-a$ est suffisamment petit, le quotient $\frac{y_1-y_0}{x_1-a}$ diffère peu de $f(a)$, et nous écrivons les relations approchées
\begin{align*}
y_1-y_0&=(x_1-a)f(a),\\
y_2-y_1&=(x_2-x_1)f(x_1),\\
&\cdots\cdots\cdots\cdots\cdots\cdots,\\
\mathrm{Y}-y_{n-1}&=(b-x_{n-1})f(x_{n-1}).
\end{align*}
En additionnant membre à membre, il vient
\[
\mathrm{Y}-y_0=(x_1-a)f(a)+(x_2-x_1)f(x_1)+\cdots+(b-x_{n-1})f(x_{n-1}),
\]
égalité approchée, mais qui, vraisemblablement, sera d'autant plus approchée que le nombre des intervalles sera plus grand, chacun d'eux se rapprochant de zéro. Nous sommes donc ainsi conduit, étant donnée la fonction continue $f(x)$, \emph{à étudier la somme}
\[
(x_1-a)f(a)+\cdots+(b-x_{n-1})f(x_{n-1}).
\]

\Para{2.} Dans cette étude, nous nous appuierons sur le lemme suivant, où nous entendrons par \emph{oscillation} d'une fonction continue dans un intervalle la différence entre la plus grande et la plus petite des valeurs qu'elle prend dans cet intervalle.

\Folio{3}%
Soient un intervalle $(a,b)$, pour fixer les idées $a<b$, et une fonction $f(x)$ continue dans cet intervalle. Étant donné un nombre positif $\varepsilon$, aussi petit que l'on voudra, \emph{on peut toujours trouver une quantité positive $\delta$ telle que, dans tout intervalle compris dans $(a,b)$ et inférieur à $\delta$, l'oscillation de la fonction soit inférieure à $\varepsilon$}.

Ce fait résulte immédiatement de la continuité. Supposons que l'intervalle $(a,b)$ soit partagé en un certain nombre de parties égales, chacune d'elles en ce même nombre de parties, et ainsi de suite. Je dis que nous arriverons ainsi à des intervalles dans chacun desquels l'oscillation de $f(x)$ sera inférieure à $\frac{\varepsilon}{2}$. Admettons, en effet, que notre lemme soit inexact; qu'arrivera-t-il? Si loin qu'on pousse la division, on aura au moins un intervalle dans lequel l'oscillation sera supérieure à $\frac{\varepsilon}{2}$, dans cet intervalle un autre intervalle où l'oscillation sera encore supérieure à $\frac{\varepsilon}{2}$, et ainsi de suite. Ces intervalles étant compris les uns dans les autres, et tendant vers zéro, les extrémités de chacun d'eux tendent forcément vers un même point limite $\alpha$; nous arrivons donc à cette conclusion que l'oscillation de la fonction serait supérieure à $\frac{\varepsilon}{2}$ dans un intervalle $(\alpha-h,\alpha+h)$, $h$ étant aussi petit qu'on voudra, ce qui est impossible puisque la fonction est continue. D'ailleurs $\alpha$ pourrait coïncider avec $a$ ou $b$, mais le raisonnement reste toujours applicable.

Pour le mode de subdivision adopté, il arrivera donc un moment où l'oscillation dans chaque intervalle sera inférieure à $\frac{\varepsilon}{2}$; prenons alors pour $\delta$ la longueur de cet intervalle, ce nombre satisfera aux conditions de l'énoncé, puisque un intervalle de longueur $\delta$ se composera toujours au plus de deux parties, dans chacune desquelles l'oscillation sera inférieure à $\frac{\varepsilon}{2}$.

Cela posé, nous pouvons démontrer le théorème fondamental qui suit:

\noindent\textsc{Théorème}. --- \emph{La somme}
\[
(x_1-a)f(a)+\cdots+(b-x_{n-1})f(x_{n-1})
\] \Folio{4}%
\emph{tend vers une limite, quand tous les intervalles $(x_{i+1},x_i)$ tendent vers zéro, suivant une loi quelconque, en même temps que leur nombre augmente indéfiniment.}

Prenons d'abord une première loi de subdivision telle qu'on passe d'une subdivision à la suivante en fractionnant chacun des intervalles. Nous poserons
\[
x_{i+1}-x_i=\delta_{i+1},
\]
et nous désignerons par $\mathrm{M}_{i+1}$ et $m_{i+1}$ le maximum et le minimum de $f(x)$ dans cet intervalle; dans ces conditions, les deux sommes, qui comprennent la somme proposée,
\begin{align*}
\mathrm{M}_1\delta_1+\mathrm{M}_2\delta_2+\cdots+\mathrm{M}_n\delta_n,\\
m_1\delta_1+m_2\delta_2+\cdots+m_n\delta_n
\end{align*}
ont chacune une limite, car la première va constamment en décroissant, et la seconde en croissant. Les deux limites sont d'ailleurs égales, car si nous prenons une subdivision telle que tous les intervalles soient moindres que $\delta$, on aura $\mathrm{M}_i-m_i<\varepsilon$, et la différence des deux sommes sera inférieure à
\[
\varepsilon(\delta_1+\delta_2+\cdots+\delta_n)\quad \text{ou}\quad \varepsilon(b-a).
\]
La différence des deux limites étant plus petite que tout nombre donné, puisque $\varepsilon$ est arbitraire, sera donc rigoureusement nulle. Soit $\mu$ la valeur de cette limite. Il faut maintenant montrer que tout autre mode de subdivision conduira à la même limite.

Considérons un certain système d'intervalles $x,(a,x_1,\ldots,x_{n-1},b)$, compris dans la loi de subdivision qui nous a donné la limite $\mu$; nous supposons, comme il est permis, que tous ces intervalles soient moindres que $\delta$. Concevons alors un autre mode de subdivision, et dans celui-ci un système d'intervalles $y,(a,y_1,\ldots,b)$, tel que le plus grand des intervalles $y$ soit inférieur au plus petit des intervalles $x$. Entre deux valeurs consécutives quelconques de $x$ se trouvera au moins une valeur de $y$. Écrivons sur une même ligne l'ensemble des valeurs de $x$ et $y$
\[
a,y_1,y_2,\ldots,y_\mu,x_1,y_{\mu+1},\ldots,y_\nu,x_2,y_{\nu+1},\ldots,b.
\]
Soient $\mathrm{S}_x$ et $\mathrm{S}_y$ les sommes relatives aux subdivisions $x$ et $y$.

\Folio{5}%
Nous pouvons écrire $\mathrm{S}_y$ de la manière suivante:
\[
\begin{aligned}
&(y_1-a)f(a)+(y_2-y_1)f(y_1)+\cdots+(y_\mu-y_{\mu-1})f(y_{\mu-1})+(x_1-y_\mu)f(y_\mu)\\
&+(y_{\mu+1}-x_1)f(y_\mu)+\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots+(x_2-y_\nu)f(y_\nu)\\
&+(y_{\nu+1}-x_2)f(y_\nu)+\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\ &\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots
\end{aligned}
\]
Comme $f(y_1),\ldots,f(y_\mu)$ diffèrent de $f(a)$ de moins de $\varepsilon$, la première ligne pourra se mettre sous la forme
\[
f(a)(x_1-a)+\mathrm{R}_1\quad \text{avec}\quad |\mathrm{R}_1|<\varepsilon(x_1-a)
\]
(le crochet $|a|$ indiquant la valeur absolue de $a$); de même la seconde ligne pourra s'écrire
\[
f(x_1)(x_2-x_1)+\mathrm{R}_2\quad \text{avec}\quad |\mathrm{R}_2|<\varepsilon(x_2-x_1),
\]
et ainsi de suite. Si donc on forme la différence $\mathrm{S}_x-\mathrm{S}_y$, on aura évidemment
\[
|\mathrm{S}_x-\mathrm{S}_y|<\varepsilon(b-a).
\]
Or $\mathrm{S}_x$ tend vers la limite $\mu$; il en résulte qu'à partir d'un certain moment $\mathrm{S}_y$ diffère de $\mu$ d'aussi peu qu'on veut, c'est-à-dire a $\mu$ pour limite, comme nous voulions l'établir.

La limite dont l'existence vient d'être démontrée s'appelle une \emph{intégrale définie} et se représente par le symbole
\[
\int_a^b f(x)\,dx,
\]
qui s'énonce: somme de $a$ à $b$ $f(x)\,dx$.

Le signe $\int$ rappelle l'origine de cette limite de sommes; la lettre $x$ sous le signe d'intégration peut être remplacée par toute autre lettre; l'expression $\int_a^b f(y)\,dy$ est identique à la précédente.

On a supposé, pour fixer les idées, $a<b$, mais on établira évidemment de la même manière l'existence de l'intégrale dans le cas où $a$ est supérieur à $b$.

\Para{3.} Au lieu de considérer la somme précédente, on eût pu considérer\Folio{6}%
 d'une manière plus générale l'expression
\[
(x_1-a)f(a+\theta_1\delta_1)+(x_2-x_1)f(x_1+\theta_2\delta_2)+\cdots+(b-x_{n-1})f(x_{n-1}+\theta_n\delta_n),
\]
les quantités $\theta$ étant prises arbitrairement entre zéro et un. La limite de cette somme sera, quels que soient les $\theta$, la même que tout à l'heure. En effet, les intervalles étant supposés plus petits que $\delta$, cette somme diffère de la précédente d'une quantité moindre que $\varepsilon(b-a)$, et l'assertion devient évidente.

Les remarques suivantes résultent immédiatement de la définition de l'intégrale. On a tout d'abord
\[
\int_a^b f(x)\,dx+\int_b^a f(x)\,dx=0,
\]
car les éléments des deux sommes sont deux à deux égaux et de signes contraires.

Plus généralement, on aura
\[
\int_a^b f(x)\,dx+\int_b^c f(x)\,dx+\int_c^a f(x)\,dx=0,
\]
comme on a en géométrie $ab+bc+ca=0$, en tenant compte du principe des signes.

Supposons maintenant que dans l'intervalle $(a,b)$ la fonction continue $f(x)$ ait un maximum $\mathrm{M}$ et un minimum $m$, l'intégrale
\[
\int_a^b f(x)\,dx
\]
sera comprise entre $\mathrm{M}(b-a)$ et $m(b-a)$, en remarquant que
\[
\int_a^b dx=b-a.
\]
On pourra donc écrire
\[
\int_a^b f(x)\,dx=\mathrm{A}(b-a),
\]
$\mathrm{A}$ étant compris entre $\mathrm{M}$ et $m$. La fonction $f(x)$ prendra la valeur $\mathrm{A}$ pour une valeur au moins $\xi$ comprise entre $a$ et $b$\footnote{Une fonction continue dans un intervalle $f(x)$ atteint effectivement son maximum et son minimum dans cet intervalle, et elle prend toutes les valeurs intermédiaires. Nous n'insistons pas sur ces théorèmes qu'on admet sans peine; on en trouvera par exemple la démonstration dans le Mémoire de M. Darboux sur les fonctions discontinues (\emph{Annales de l'École Normale}, 1875).}; nous \Folio{7}%
avons ainsi
\[
\int_a^b f(x)\,dx=f(\xi)(b-a),
\]
$\xi$ étant compris entre $a$ et $b$.

La formule précédente se généralise immédiatement. Considérons en effet l'intégrale
\[
\int_a^b f(x)\varphi(x)\,dx
\tag{2}
\]
et \emph{admettons que $\varphi(x)$ soit positif} entre les limites de l'intégrale. Désignons encore par $\mathrm{M}$ et $m$ le maximum et le minimum de $f(x)$; nous aurons
\begin{align*}
\mathrm{M}\varphi(a)(x_1-a)&>f(a)\varphi(a)(x_1-a)>m\varphi(a)(x_1-a),\\
\mathrm{M}\varphi(x_1)(x_2-x_1)&>f(x_1)\varphi(x_1)(x_2-x_1)>m\varphi(x_1)(x_2-x_1),\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
\mathrm{M}\varphi(x_{n-1})(b-x_{n-1})&>f(x_{n-1})\varphi(x_{n-1})(b-x_{n-1})>m\varphi(x_{n-1})(b-x_{n-1}),
\end{align*}
si l'on suppose, pour fixer les idées, que $a$ soit inférieur à $b$.

Ajoutant membre à membre et passant à la limite, on voit que l'intégrale (2) sera comprise entre
\[
\mathrm{M}\int_a^b \varphi(x)\,dx \quad \text{et}\quad m\int_a^b \varphi(x)\,dx.
\]
On pourra par suite écrire
\[
\int_a^b f(x)\varphi(x)\,dx=f(\xi)\int_a^b \varphi(x)\,dx,
\]
$\xi$ étant compris entre $a$ et $b$.

\bigskip
\Unit{1.II}
\begin{headc}
\textbf{II. --- Fonction ayant pour dérivée une fonction donnée.}\par
\textbf{Applications géométriques.}
\end{headc}

\Para{4.} Nous pouvons maintenant répondre d'une manière précise à la question que nous avons posée au début de ce Chapitre. Soit \Folio{8}%
$f(x)$ une fonction continue dans un intervalle $(a,b)$; $x$ étant compris dans cet intervalle, l'intégrale
\[
\int_a^x f(y)\,dy
\]
est une grandeur bien déterminée qui dépend de la limite supérieure $x$; cette intégrale est donc une fonction de $x$, $\mathrm{F}(x)$; nous allons démontrer qu'elle a $f(x)$ pour dérivée. On a en effet
\[
\mathrm{F}(x+h)-\mathrm{F}(x)=\int_x^{x+h} f(y)\,dy=h f(\xi),
\]
$\xi$ étant compris entre $x$ et $x+h$. De là résulte d'abord que la fonction $\mathrm{F}(x)$ est continue; nous avons ensuite
\[
\frac{\mathrm{F}(x+h)-\mathrm{F}(x)}{h}=f(\xi),
\]
et, en faisant tendre $h$ vers zéro, on voit que le premier membre a une limite qui est $f(x)$. Nous avons donc
\[
\mathrm{F}'(x)=f(x),
\]
\emph{et l'existence d'une fonction continue $\mathrm{F}(x)$, ayant pour dérivée une fonction continue donnée $f(x)$, est démontrée.}

\Para{5.} Si, par un procédé quelconque, on a trouvé une certaine fonction continue $\mathrm{F}(x)$ qui admet pour dérivée $f(x)$, cette fonction ne différera que par une constante $\mathrm{C}$ de l'intégrale définie
\[
\int_a^x f(y)\,dy,
\]
puisque cette intégrale a même dérivée que $\mathrm{F}(x)$. On aura donc
\[
\mathrm{F}(x)=\int_a^x f(y)\,dy+\mathrm{C}.
\]
En particulier, si $x=a$, on trouve $\mathrm{F}(a)=\mathrm{C}$; par suite
\[
\mathrm{F}(x)-\mathrm{F}(a)=\int_a^x f(y)\,dy;
\tag{3}
\]
et si l'on fait $x=b$,
\[
\mathrm{F}(b)-\mathrm{F}(a)=\int_a^b f(y)\,dy,
\] \Folio{9}%
formule qui est fondamentale pour le calcul des intégrales définies.

De cette formule et de celle établie (§ 3),
\[
\int_a^b f(x)\,dx=f(\xi)(b-a),
\]
on conclut le théorème souvent désigné sous le nom de \emph{théorème des accroissements finis}. Soit, en effet, $\mathrm{F}(x)$ une fonction continue ayant pour dérivée $f(x)$, il viendra
\[
\mathrm{F}(b)-\mathrm{F}(a)=(b-a)\mathrm{F}'(\xi):
\]
c'est le théorème des accroissements finis. Il se trouve démontré, par ces considérations, pour une fonction continue $\mathrm{F}(x)$ ayant une dérivée $\mathrm{F}'(x)$ elle-même continue.

On sait que la démonstration de M. Bonnet, donnée aujourd'hui dans tous les cours de Mathématiques spéciales, n'exige pas que la dérivée soit continue, mais seulement qu'elle existe et soit finie.

\Para{6.} Une remarque importante concerne le cas où la fonction $\mathrm{F}(x)$ aurait plusieurs déterminations, ce qui arrive pour les fonctions circulaires $\operatorname{arc\,sin}x$, $\operatorname{arc\,tang}x$. Pour éviter toute difficulté, on doit partir de la formule (3); on prend pour $\mathrm{F}(a)$ une de ses déterminations; pour $x$ voisin de $a$, il y aura, dans les cas qui se recontrent\Sic{p9a} le plus fréquemment, une seule détermination de $\mathrm{F}(x)$ voisine de celle que l'on a choisie pour $\mathrm{F}(a)$. On trouvera ainsi, de proche en proche et sans ambiguïté, la valeur qu'il faut adopter pour $\mathrm{F}(x)$, quand $x$ variera de $a$ à $b$. Soit, par exemple,
\[
f(x)=\frac{1}{1+x^2},
\]
on peut prendre
\[
\mathrm{F}(x)=\operatorname{arc\,tang}x.
\]
Parmi les déterminations diverses de $\operatorname{arc\,tang}x$, choisissons celle qui s'annule pour $x=0$; on aura alors
\[
\int_0^b \frac{dx}{1+x^2}=\operatorname{arc\,tang} b,
\]
$\operatorname{arc\,tang}b$ étant la détermination de $\operatorname{arc\,tang}x$ obtenue en suivant \Folio{10}%
d'une manière continue, de $x=0$ à $x=b$, la détermination de $\operatorname{arc\,tang}x$ qui s'annule pour $x=0$; par suite, dans la formule précédente, $\operatorname{arc\,tang}b$ représentera l'arc compris entre $-\frac{\pi}{2}$ et $+\frac{\pi}{2}$, ayant $b$ pour tangente.

\Para{7.} L'intégrale définie
\[
\int_a^b f(x)\,dx \qquad (a<b)
\]
est susceptible d'une interprétation géométrique. Considérons la courbe $y=f(x)$ et supposons d'abord $f(x)$ positif quand $x$ varie entre $a$ et $b$. Chacun des termes de la somme
\[
\Sigma f(x_i)(x_{i+1}-x_i)
\]
représente un rectangle de hauteur $f(x_i)$ et de base $(x_{i+1}-x_1)$\Sic{p10a}; si l'on convient d'appeler \emph{aire} limitée par la courbe, l'axe des $x$ et les deux droites $x=a$, $x=b$, la limite de la somme de ces rectangles, nous pourrons dire que l'intégrale définie représente une aire. Si $f(x)$ n'était pas toujours positif de $a$ à $b$, on voit de suite que l'intégrale précédente représente, en supposant toujours $a<b$, l'aire comprise entre les ordonnées $x=a$ et $x=b$, en ayant soin de considérer comme négatives les portions de cette aire situées au-dessous de l'axe $\mathrm{O}x$. Si $a>b$, ce sont au contraire les portions d'aire au-dessus de $\mathrm{O}x$ que l'on devra considérer comme négatives, et les autres comme positives.

Une autre remarque plus importante est relative au cas où la fonction $f(x)$ passerait brusquement d'une valeur à une autre, comme l'indique la figure. Pour $x=c$, $f(x)$ passe brusquement \Folio{11}%
de $c\mathrm{C}$ à $c\mathrm{D}$. L'intégrale définie n'en a pas moins un sens précis: elle représente la somme des deux aires, entendues comme il vient d'être dit, $\mathrm{AC}ac$ et $\mathrm{DB}cb$. Nous sommes donc ainsi conduit à élargir notre notion de l'intégrale définie, en voyant que $f(x)$, en général continue, peut avoir entre $a$ et $b$ un nombre limité de discontinuités de la nature indiquée sans que l'intégrale cesse d'avoir un sens précis.

\figone

Si l'on considère maintenant l'intégrale
\[
\mathrm{F}(x)=\int_a^x f(x)\,dx,
\]
ce sera une fonction continue de $x$ et elle aura pour dérivée $f(x)$, nous l'avons dit, pour les valeurs de $x$ qui rendent $f(x)$ continue. Pour une valeur telle que $x=c$, au contraire, cette fonction n'aura pas de dérivée, le rapport
\[
\frac{\mathrm{F}(c+h)-\mathrm{F}(c)}{h}
\]
tendant vers la limite $\mathrm{C}c$ ou la limite $\mathrm{D}c$, suivant que $h$ tend vers zéro par valeurs négatives ou positives.

\Para{8.} Comme seconde application géométrique de la notion d'intégrale définie, définissons \emph{la longueur d'un arc de courbe}. Soit une courbe gauche représentée par les trois équations
\[
x=f(t),\qquad y=\varphi(t),\qquad z=\psi(t),
\]
et admettons que, $t$ variant de $a$ à $b$ ($a<b$), le point $(x,y,z)$ décrive un arc de cette courbe $\mathrm{AB}$, en allant toujours dans le même sens. Les fonctions $f$, $\varphi$ et $\psi$ et leurs dérivées $f'$, $\varphi'$ et $\psi'$ sont supposées continues de $a$ à $b$.

Ceci posé, prenons sur l'arc $\mathrm{AB}$ les points $\mathrm{A}_1,\mathrm{A}_2,\ldots,\mathrm{A}_{n-1}$, correspondant aux valeurs $t_1,t_2,\ldots,t_{n-1}$ du paramètre $t$, et considérons le contour polygonal $\mathrm{A}\mathrm{A}_1\mathrm{A}_2\ldots \mathrm{A}_{n-1}\mathrm{B}$. Nous allons voir que ce contour polygonal tend vers une limite, quand tous les côtés tendent vers zéro, leur nombre augmentant indéfiniment: ce sera la longueur de l'arc. En effet, le côté $\mathrm{A}_i\mathrm{A}_{i+1}$ a pour expression
\[
c_i=\sqrt{[f(t_{i+1})-f(t_i)]^2+[\varphi(t_{i+1})-\varphi(t_i)]^2+[\psi(t_{i+1})-\psi(t_i)]^2};
\] \Folio{12}%
et l'on a
\[
f(t_{i+1})-f(t_i)=(t_{i+1}-t_i)[f'(t_i)+\varepsilon_i],
\]
avec des égalités analogues pour $\varphi$ et $\psi$. Or, si tous les intervalles $t_{i+1}-t_i$ sont suffisamment petits, \emph{toutes} les quantités $\varepsilon_i$ auront une valeur absolue moindre que telle quantité donnée à l'avance (d'après le lemme du § 2): nous pouvons donc écrire
\[
c_i=(t_{i+1}-t_i)\left[\sqrt{f'^2(t_i)+\varphi'^2(t_i)+\psi'^2(t_i)}+\rho_i\right],
\]
et \emph{tous} les $\rho_i$ sont inférieurs en valeur absolue à une quantité donnée à l'avance $\varepsilon$, si tous les intervalles sont suffisamment petits. Nous aurons alors
\[
\Sigma c_i=\Sigma (t_{i+1}-t_i)\sqrt{f'^2(t_i)+\varphi'^2(t_i)+\psi'^2(t_i)}+\Sigma \rho_i(t_{i+1}-t_i):
\]
la première somme a pour limite
\[
\int_a^b \sqrt{f'^2(t)+\varphi'^2(t)+\psi^2(t)}\Sic{p12a}\,dt;
\]
la seconde tend vers zéro, puisque sa valeur absolue est moindre que $\varepsilon(b-a)$.

Nous avons en résumé
\[
s=\int_a^b \sqrt{f'^2(t)+\varphi'^2(t)+\psi'^2(t)}\,dt.
\]
Si à la place de $b$ on met $t$ comme limite supérieure, $s$ deviendra une fonction de $t$, et on aura pour exprimer la différentielle $ds$ \emph{la formule fondamentale}
\[
ds^2=dx^2+dy^2+dz^2.
\]
Prenons comme exemple une cycloïde, c'est-à-dire la courbe plane obtenue de la manière suivante: Une circonférence de rayon $\mathrm{R}$ roule sur une droite fixe, tout point de cette circonférence décrit une cycloïde.

Faisons partir le point décrivant de l'origine des coordonnées sur la droite fixe, prise pour axe des $x$. En appelant $\theta$ l'angle dont on aura tourné le rayon allant au point fixe qui décrit la courbe, \Folio{13}%
on aura pour coordonnées de ce point
\[
x=\mathrm{R}(\theta-\sin\theta),
\qquad
 y=\mathrm{R}(1-\cos\theta).
\]
La formule
\[
ds^2=dx^2+dy^2
\]
nous donne
\[
ds^2=4\mathrm{R}^2\sin^2\frac{\theta}{2}\,d\theta\Sic{p13a},
\]
et par suite
\[
ds=2\mathrm{R}\sin\frac{\theta}{2}\,d\theta,
\]
si l'on veut que, $\theta$ étant compris entre $0$ et $2\pi$, $s$ et $\theta$ croissent ensemble. En comptant les arcs à partir de l'origine, on aura donc
\[
s=4\mathrm{R}\left(1-\cos\frac{\theta}{2}\right).
\]

\Unit{1.III}
\begin{headc}
\textbf{III. --- Intégration par parties. --- Formule de Taylor.}\par
\textbf{Changement de variable.}
\end{headc}

\Para{9.} Nous venons de voir qu'étant donnée une fonction continue $f(x)$, il existe toujours une fonction continue ayant $f(x)$ pour dérivée; on sait d'ailleurs que toutes les fonctions continues ayant même dérivée ne diffèrent que par une constante. Quant à la recherche effective de cette fonction, elle ne peut pas en général être faite; c'est qu'en effet l'opération de l'intégration conduit le plus souvent à une transcendante nouvelle, qui n'est pas susceptible de s'exprimer à l'aide de fonctions introduites auparavant dans l'Analyse mathématique. On voit donc, dès le début du Calcul intégral, s'introduire au moyen de l'intégration un nombre illimité de fonctions nouvelles. Nous étudierons bientôt quelques cas particuliers en prenant pour $f(x)$ des fonctions très-simples.

Le procédé d'intégration dit \emph{par parties} permet de transformer une intégrale en une autre, et il y a là souvent une facilité pour la recherche effective de cette intégrale. Soit l'intégrale
\[
\int_a^b u\frac{dv}{dx}\,dx,
\]
$u$ et $v$ désignant deux fonctions continues de $x$. En se servant de \Folio{14}%
la formule
\[
u\frac{dv}{dx}=\frac{d(uv)}{dx}-v\frac{du}{dx},
\]
nous aurons immédiatement, en multipliant par $dx$ et intégrant de $a$ à $b$,
\[
\int_a^b u\frac{dv}{dx}\,dx=(uv)_a^b-\int_a^b v\frac{du}{dx}\,dx,
\]
où $(uv)_a^b$ représente la différence des valeurs du produit $uv$ pour $x=a$ et $x=b$. On voit que les calculs des deux intégrales
\[
\int_a^b u\frac{dv}{dx}\,dx \quad \text{et}\quad \int_a^b v\frac{du}{dx}\,dx
\]
se ramènent l'un à l'autre.

Plus généralement, on peut ramener l'une à l'autre les deux intégrales
\[
\int_a^b u\frac{d^n v}{dx^n}\,dx \quad \text{et}\quad \int_a^b v\frac{d^n u}{dx^n}\,dx,
\]
où $\frac{d^n u}{dx^n}$ et $\frac{d^n v}{dx^n}$ désignent les dérivées d'ordre $n$ des fonctions $u$ et $v$ de $x$. On le verrait sans peine en appliquant $n$ fois de suite l'intégration par parties; mais, pour obtenir la formule finale sous une forme plus élégante, prenons, avec M. Kronecker\footnote{\emph{Ueber eine bei Anwendung der partiellen Integration nützlische\Sic{p14a} Formel} (\emph{Mémoires de l'Académie de Berlin}, 1884).}, deux fonctions $f(x)$ et $g(x)$, et partons de l'identité
\[
\tag{4}
\left\{
\begin{aligned}
f^{(h)}(x)g^{(n-h)}(-x)-f^{(h-1)}(x)g^{(n-h+1)}(-x)\\
&=\frac{d}{dx}\left[f^{(h-1)}(x)g^{(n-h)}(-x)\right].
\end{aligned}
\right.
\]
D'une manière générale $f^{(n)}(x)$ désigne, suivant l'usage, la dérivée d'ordre $n$ de $f(x)$, et $g^{(n)}(-x)$ la dérivée d'ordre $n$ de $g(x)$ où l'on remplace $x$ par $-x$.

Faisons successivement dans (4) $h=1,2,\ldots,n$ et additionnons. On aura
\[
f^{(n)}(x)g(-x)-f(x)g^{(n)}(-x)=\sum_{h=1}^{h=n}\frac{d}{dx}\left[f^{(h-1)}(x)g^{(n-h)}(-x)\right],
\] \Folio{15}%
et, si l'on intègre entre $a$ et $b$,
\[
\int_a^b f^{(n)}(x)g(-x)\,dx-\int_a^b f(x)g^{(n)}(-x)\,dx
=\sum_{h=1}^{h=n}\left[f^{(h-1)}(x)g^{(n-h)}(-x)\right]_a^b.
\]
Le calcul de la seconde intégrale se trouve donc ramené à celui de la première.

\Para{10.} Indiquons deux applications de la formule précédente. Posons
\[
f(x)=\mathrm{F}'(x),\qquad g(x)=\frac{(x+b)^n}{1.2\ldots n};
\]
nous aurons
\[
\begin{aligned}
&\int_a^b \mathrm{F}^{(n+1)}(x)\frac{(b-x)^n}{1.2\ldots n}\,dx-\int_a^b \mathrm{F}'(x)\,dx\\
&\quad =\sum_{h=1}^{h=n}\left[\mathrm{F}^{(h)}(x)\frac{(b-x)^h}{1.2\ldots h}\right]_a^b
=-\sum_{h=1}^{h=n}\mathrm{F}^{(h)}(a)\frac{(b-a)^h}{1.2\ldots h},
\end{aligned}
\]
et en développant
\[
\mathrm{F}(b)=\mathrm{F}(a)+(b-a)\mathrm{F}'(a)+\cdots+\frac{(b-a)^n}{1.2\ldots n}\mathrm{F}^{(n)}(a)+\int_a^b \mathrm{F}^{(n+1)}(x)\frac{(b-x)^n}{1.2\ldots n}\,dx.
\]
\emph{C'est la formule de Taylor}. Le reste se présente sous la forme d'une intégrale définie. Il est facile de mettre ce reste sous la forme habituelle, en se servant du théorème démontré au § 3. On peut, en effet, écrire
\[
\int_a^b \mathrm{F}^{(n+1)}(x)\frac{(b-x)^n}{1.2\ldots n}\,dx
=\mathrm{F}^{(n+1)}(\xi)\int_a^b \frac{(b-x)^n}{1.2\ldots n}\,dx
=\mathrm{F}^{(n+1)}(\xi)\frac{(b-a)^{n+1}}{1.2\ldots n\,(n+1)},
\]
$\xi$ étant compris entre $a$ et $b$.

Comme seconde application, nous prendrons
\[
g(x)=(x+a)^n(x+b)^n;
\] \Folio{16}%
la formule se réduira alors à
\[
\int_a^b f^{(n)}(x)(x-a)^n(x-b)^n\,dx-
\int_a^b f(x)g^{(n)}(-x)\,dx=0.
\]
Le premier terme de cette relation sera nul, si $f(x)$ est un polynôme, d'ailleurs arbitraire, de degré $(n-1)$, et, par suite, nous avons, en posant
\[
\mathrm{P}_n(x)=\mathrm{A}\frac{d^n(x-a)^n(x-b)^n}{dx^n},
\]
où $\mathrm{A}$ est une constante,
\[
\int_a^b f(x)\mathrm{P}_n(x)\,dx=0.
\]
$\mathrm{P}_n(x)$ est un polynôme de degré $n$ et $f(x)$, je le répète, représente un polynôme arbitraire de degré $n-1$. La relation précédente exprime une propriété remarquable du polynôme $\mathrm{P}_n(x)$ de degré $n$; nous allons montrer qu'elle le définit complètement à un facteur près. Supposons, en effet, qu'il y ait un second polynôme $\mathrm{Y}_n$ de degré $n$, tel que
\[
\int_a^b f(x)\mathrm{Y}_n\,dx=0:
\]
on aurait, $\mathrm{C}$ étant une constante arbitraire,
\[
\int_a^b (\mathrm{P}_n-\mathrm{C}\mathrm{Y}_n)f(x)\,dx=0.
\]
Or on peut choisir $\mathrm{C}$ de manière que $\mathrm{P}_n-\mathrm{C}\mathrm{Y}_n$ soit de degré $n-1$. Nous pouvons alors prendre, le polynôme $f(x)$ étant arbitraire,
\[
f(x)=\mathrm{P}_n-\mathrm{C}\mathrm{Y}_n,
\]
et nous aurions
\[
\int_a^b (\mathrm{P}_n-\mathrm{C}\mathrm{Y}_n)^2\,dx=0,
\]
ce qui entraîne nécessairement $\mathrm{P}_n-\mathrm{C}\mathrm{Y}_n=0$ pour toute valeur de $x$; \emph{donc $\mathrm{Y}_n$ ne diffère de $\mathrm{P}_n$ que par un facteur constant.}

\Folio{17}%
On aura en particulier
\[
\int_a^b \mathrm{P}_m\mathrm{P}_n\,dx=0 \qquad \text{si}\quad m\ne n.
\]
De cette seule égalité on peut conclure une relation remarquable entre trois polynômes $\mathrm{P}_n$ consécutifs. Pour définir complètement ces polynômes, supposons que le premier coefficient dans chaque polynôme soit l'unité. On aura évidemment
\[
x\mathrm{P}_n=\mathrm{P}_{n+1}+\mathrm{C}_0\mathrm{P}_n+\cdots+\mathrm{C}_n\mathrm{P}_0,
\]
les $\mathrm{C}$ étant des constantes déterminées par cette identité même. Je dis que
\[
\mathrm{C}_2=\mathrm{C}_3=\cdots=\mathrm{C}_n=0.
\]
Multiplions en effet par $\mathrm{P}_{n-2}\,dx$ les deux membres de l'identité et intégrons entre $a$ et $b$: nous aurons
\[
\mathrm{C}_2\int_a^b \mathrm{P}_{n-2}^{2}\,dx=0.
\]
Le multiplicateur de $\mathrm{C}_2$ étant une somme de quantités de même signe n'est pas nul; il faut donc que $\mathrm{C}_2=0$. Pareillement, on verra que $\mathrm{C}_3,\ldots,\mathrm{C}_n$ sont nuls, en multipliant par $\mathrm{P}_{n-3},\ldots,\mathrm{P}_0$ l'identité écrite plus haut. Il reste donc
\[
x\mathrm{P}_n=\mathrm{P}_{n+1}+\mathrm{C}_0\mathrm{P}_n+\mathrm{C}_1\mathrm{P}_{n-1}:
\]
c'est la relation entre trois polynômes consécutifs $\mathrm{P}_{n-1}, \mathrm{P}_n, \mathrm{P}_{n+1}$ que nous voulions obtenir, et qui est fondamentale dans la théorie de ces polynômes.

\Para{11.} On pourra souvent faire avec profit, dans une intégrale définie, un changement de variable. Imaginons donc que dans l'intégrale
\[
\mathrm{I}=\int_a^b f(x)\,dx
\]
on considère $x$ comme une fonction $\varphi(t)$ d'une variable $t$; nous allons supposer d'abord que, lorsque $t$ varie d'une manière continue \emph{et dans le même sens} de $t_0$ à $\mathrm{T}$, $x$ varie aussi d'une manière\Folio{18}%
 continue \emph{et dans le même sens} de $a$ à $b$. Si l'on substitue la variable $t$ à la variable $x$ dans la sommation, par quelle nouvelle sommation représenterons-nous la valeur de l'intégrale?

Pour le voir, partageons l'intervalle de $t_0$ à $\mathrm{T}$ en $n$ intervalles correspondant aux valeurs $t_1,t_2,\ldots,t_{n-1}$; soient $x_1,x_2,\ldots,x_{n-1}$ les valeurs correspondantes de $x$. On aura, d'après le théorème des accroissements finis,
\[
\begin{aligned}
x_1-a&=(t_1-t_0)\varphi'(\theta_1),\\
x_2-x_1&=(t_2-t_1)\varphi'(\theta_2),\\
&\hspace{1.4em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
b-x_{n-1}&=(\mathrm{T}-t_{n-1})\varphi'(\theta_n),
\end{aligned}
\]
$\theta_i$ d'une manière générale étant compris entre $t_{i-1}$ et $t_i$. Nous désignerons par $\xi_i$ la valeur de $x$ correspondant à $t=\theta_i$: $\xi_i$ sera compris entre $x_{i-1}$ et $x_i$. Je forme alors la somme
\[
(x_1-a)f(\xi_1)+(x_2-x_1)f(\xi_2)+\cdots+(b-x_{n-1})f(\xi_n),
\]
qui deviendra l'intégrale $\mathrm{I}$ à la limite. On peut l'écrire
\[
(t_1-t_0)\varphi'(\theta_1)f[\varphi(\theta_1)]+\cdots+(\mathrm{T}-t_{n-1})\varphi'(\theta_n)f[\varphi(\theta_n)],
\]
et, quand tous les intervalles tendent vers zéro, cette somme devient
\[
\int_{t_0}^{\mathrm{T}}f[\varphi(t)]\varphi'(t)\,dt.
\]
Ainsi donc, pour effectuer le changement de variables dans une intégrale définie, on remplace simplement $x$ par $\varphi(t)$ et $dx$ par $\varphi'(t)dt$ et l'on prend comme nouvelles limites les valeurs de $t$ correspondant aux limites primitives.

Nous avons supposé, dans ce qui précède, que, $t$ variant dans le même sens de $t_0$ à $\mathrm{T}$, $x$ variait lui aussi dans le même sens de $a$ à $b$. Cette restriction est inutile, pourvu que la fonction $f(x)$ soit continue pour l'ensemble des valeurs que prend $x=\varphi(t)$ quand $t$ varie de $t_0$ à $\mathrm{T}$. Admettons en effet que, $t$ variant d'une manière continue et dans le même sens dans cet intervalle, la fonction $x=\varphi(t)$ varie d'abord dans le même sens de $t_0$ à $t_1$, et soit $x_1=\varphi(t_1)$; puis supposons que, $t$ variant ensuite de $t_1$ à $t_2$, $x$ varie dans un sens toujours le même, mais différent du précédent, \Folio{19}%
depuis $x_1$ jusqu'à $x_2=\varphi(t_2)$, et qu'enfin, $t$ variant de $t_2$ à $\mathrm{T}$, $x$ varie de $x_2$ à $b$ dans les mêmes conditions. Les valeurs $x_1$ et $x_2$ pourront d'ailleurs ne pas être comprises entre $a$ et $b$. On aura, d'après ce qui vient d'être démontré,
\[
\begin{aligned}
\int_a^{x_1} f(x)\,dx &= \int_{t_0}^{t_1} f(\varphi)\varphi'(t)\,dt,\\
\int_{x_1}^{x_2} f(x)\,dx &= \int_{t_1}^{t_2} f(\varphi)\varphi'(t)\,dt,\\
\int_{x_2}^{b} f(x)\,dx &= \int_{t_2}^{\mathrm{T}} f(\varphi)\varphi'(t)\,dt;
\end{aligned}
\]
et, par suite, en faisant la somme,
\[
\int_a^b f(x)\,dx=\int_{t_0}^{\mathrm{T}} f(\varphi)\varphi'(t)\,dt.
\]
Cette formule est donc générale.

On ne doit pas oublier que, dans ce qui précède, la fonction $x=\varphi(t)$, servant à effectuer le changement de variable, est une fonction de $t$ ayant pour chaque valeur de $t$ entre $t_0$ et $\mathrm{T}$ une valeur unique parfaitement déterminée. L'application brutale de la formule précédente, sans se rappeler les conditions pour lesquelles elle a été établie, peut conduire à des résultats absurdes. Que l'on prenne par exemple
\[
\int_{-1}^{+1}dx
\]
et qu'on fasse sans précaution le changement de variable $x^2=t$. Comme pour $x=\pm1$ on a $t=1$, et que $dx=\frac{dt}{2\sqrt t}$, on sera conduit à l'intégrale
\[
\int_{+1}^{+1}\frac{dt}{2\sqrt t},
\]
c'est-à-dire à \emph{zéro}, ce qui est absurde. Il est manifeste que nous ne sommes pas ici dans les conditions précédemment supposées.

\Unit{1.IV}
\Folio{20}%
\begin{headc}
\textbf{IV. --- Extension de la notion d'intégrale définie. --- Cas où la\\ fonction et où les limites deviennent infinies.}
\end{headc}

\Para{12.} Dans l'étude que nous avons faite des intégrales définies, nous avons supposé que la fonction sous le signe d'intégration restait finie entre les limites et pour les limites elles-mêmes. Nous allons étendre la notion d'intégrale définie en supposant que la fonction devienne infinie, soit pour l'une des limites, soit entre ces limites.

Considérons donc l'intégrale
\[
\tag{5}
\int_a^b f(x)\,dx,
\]
$f(x)$ étant une fonction réelle de la variable réelle $x$, et supposons que cette fonction, finie pour toute valeur de $x$ comprise entre $a$ et $b$, devienne infinie pour $x=b$. Dans quel cas devra-t-on attribuer un sens au symbole précédent? Pour répondre à cette question, envisageons l'intégrale
\[
\int_a^x f(x)\,dx,
\]
la limite supérieure $x$ étant comprise entre $a$ et $b$: elle a un sens parfaitement déterminé. Si, $x$ tendant vers $b$, cette fonction de $x$ a une limite, celle-ci sera \emph{par définition} la valeur de l'intégrale (5). Un exemple simple montre qu'une pareille limite peut exister.

Soit en effet
\[
f(x)=\frac{1}{(b-x)^k},
\]
$k$ étant positif; on aura
\[
\int_a^x\frac{dx}{(b-x)^k}=\frac{(b-a)^{1-k}}{1-k}-\frac{(b-x)^{1-k}}{1-k}.
\]
Si $k<1$, le second membre tend vers une limite, et l'on pourra intégrer $f(x)$ entre les limites $a$ et $b$. Si au contraire $k>1$, l'intégrale n'aura pas de limite pour $x=b$. Pour fixer les idées, nous supposerons dans la suite $a<b$.

\Folio{21}%
\Para{13.} Il n'existe pas de règle générale permettant de reconnaître dans quels cas l'intégrale aura une limite. On peut trouver des règles d'une application de plus en plus étendue, mais on ne saurait indiquer une règle générale, de même qu'on ne peut indiquer un théorème applicable à toutes les séries, pour décider de leur convergence. Ici encore, comme dans la théorie des séries, on comparera l'intégrale à étudier à une autre que l'on sait avoir une limite.

Nous avons donné tout à l'heure un exemple simple; considérons maintenant un cas plus compliqué en supposant que la fonction $f(x)$ puisse de $a$ à $b$ être mise sous la forme
\[
f(x)=\frac{\varphi(x)}{(b-x)^k},
\]
$\varphi(x)$ restant finie dans le voisinage de $b$ et pour $x=b$ (sans avoir d'ailleurs nécessairement une valeur déterminée pour $x=b$). Je dis que, \emph{si $k$ est inférieur à l'unité, l'intégrale (5) aura un sens déterminé}.

Prenons une valeur $\alpha$ entre $a$ et $b$; nous aurons, si $x$ est compris entre $\alpha$ et $b$,
\[
\tag{6}
\int_a^x f(x)\,dx=\int_a^\alpha f(x)\,dx+\int_\alpha^x f(x)\,dx;
\]
la seconde intégrale pourra s'écrire
\[
\begin{aligned}
\int_\alpha^x f(x)\,dx
&=\int_\alpha^x\frac{\varphi(x)\,dx}{(b-x)^k}\\
&=\varphi(\xi)\int_\alpha^x\frac{dx}{(b-x)^k}
=\varphi(\xi)\left[\frac{(b-\alpha)^{1-k}}{1-k}-\frac{(b-x)^{1-k}}{1-k}\right]:
\end{aligned}
\]
$\xi$ est compris entre $\alpha$ et $x$ (§ 3). Par hypothèse $\varphi(\xi)$ est inférieure en valeur absolue à une quantité fixe $\mathrm{M}$. Le second terme du second membre, dans (6), est donc inférieur en valeur absolue à $\frac{\mathrm{M}(b-\alpha)^{1-k}}{1-k}$. Or, étant donné un nombre positif $\varepsilon$ aussi petit qu'on voudra, on peut prendre $\alpha$ suffisamment voisin de $b$ pour satisfaire à l'inégalité
\[
\frac{\mathrm{M}(b-\alpha)^{1-k}}{1-k}<\varepsilon;
\] \Folio{22}%
$\alpha$ étant ainsi choisi, l'intégrale
\[
\mathrm{I}=\int_a^x f(x)\,dx,
\]
quand $x$ varie entre $\alpha$ et $b$, sera comprise entre $\mathrm{A}+\varepsilon$ et $\mathrm{A}-\varepsilon$, si nous posons
\[
\mathrm{A}=\int_a^\alpha f(x)\,dx.
\]
Nous donnant alors un nombre $\varepsilon'$ inférieur à $\varepsilon$, nous choisissons $\alpha'$ entre $\alpha$ et $b$, de telle sorte que
\[
\frac{\mathrm{M}(b-\alpha')^{1-k}}{1-k}<\varepsilon'.
\]
Quand $x$ variera entre $\alpha'$ et $b$, l'intégrale $\mathrm{I}$ restera comprise, nécessairement, d'une part dans l'intervalle $(\mathrm{A}+\varepsilon,\mathrm{A}-\varepsilon)$ considéré plus haut, et aussi dans l'intervalle $(\mathrm{A}'+\varepsilon',\mathrm{A}'-\varepsilon')$, en posant
\[
\mathrm{A}'=\int_a^{\alpha'} f(x)\,dx.
\]
Ces deux intervalles ont nécessairement une partie commune plus petite que le premier d'entre eux, puisque $\mathrm{A}'$ est compris dans l'intervalle $(\mathrm{A}-\varepsilon,\mathrm{A}+\varepsilon)$ et que $\varepsilon'<\varepsilon$. Choisissant alors une succession de nombres $\varepsilon$ décroissant et tendant vers zéro, nous aurons, en considérant successivement ces parties communes, une suite d'intervalles tous compris les uns dans les autres et tendant vers zéro. Leurs extrémités tendent donc vers un point limite, et par suite les intégrales $\mathrm{A},\mathrm{A}',\ldots$ ont une valeur limite: ce sera la valeur de l'intégrale $\mathrm{I}$ pour $x=b$. \emph{Le théorème est donc démontré}.

A ce théorème joignons une proposition en quelque sorte inverse et qui fait connaître un cas où l'intégrale n'aura pas de limite. Si l'on peut mettre $f(x)$ sous la forme
\[
f(x)=\frac{\varphi(x)}{(b-x)^k},
\]
$k$ étant supérieur à l'unité, et $\varphi(x)$ restant, dans le voisinage de $b$, supérieur à une quantité positive $\mathrm{M}$, ou inférieur à une quantité \Folio{23}%
négative $-\mathrm{M}$, $\mathrm{M}$ étant différent de zéro, \emph{l'intégrale prise de $a$ à $b$ n'aura pas de sens}.

La démonstration est immédiate, car on aura, en désignant par $\alpha$ une valeur suffisamment voisine de $b$,
\[
\int_\alpha^x f(x)\,dx
=\int_\alpha^x\frac{\varphi(x)\,dx}{(b-x)^k}
=\varphi(\xi)\left[\frac{(b-\alpha)^{1-k}}{1-k}-\frac{(b-x)^{1-k}}{1-k}\right]:
\]
la quantité entre crochets augmente indéfiniment quand $x$ tend vers $b$, puisque $k$ est plus grand que 1; d'autre part, $\varphi(\xi)$ est supérieur à $\mathrm{M}$ en valeur absolue. Donc l'intégrale grandira sans limite.

\Para{14.} Nous avons supposé que la fonction devenait infinie pour une limite de l'intégrale; si elle devient infinie pour une valeur $c$ comprise entre $a$ et $b$, on partagera l'intégrale définie en deux autres. Chacune des intégrales
\[
\int_a^c f(x)\,dx \qquad \text{et}\qquad \int_c^b f(x)\,dx
\]
\emph{devra avoir un sens}, et l'intégrale prise de $a$ à $b$ sera, \emph{par définition}, la somme des deux intégrales précédentes.

Ajoutons une remarque importante. Si $f(x)$, discontinue pour $x=c$, est la dérivée d'une fonction $\mathrm{F}(x)$ continue pour cette valeur et ayant une seule détermination, on aura
\[
\int_a^c f(x)\,dx=\mathrm{F}(c)-\mathrm{F}(a),
\]
puisque cette intégrale est la limite $\mathrm{F}(c-\varepsilon)-\mathrm{F}(a)$ quand la quantité positive $\varepsilon$ tend vers zéro. On aura pareillement
\[
\int_c^b f(x)\,dx=\mathrm{F}(b)-\mathrm{F}(c),
\]
et enfin
\[
\int_a^b f(x)\,dx=\mathrm{F}(b)-\mathrm{F}(a).
\]

\Para{15.} Considérons maintenant le cas où l'une des limites de l'intégrale, la limite supérieure, par exemple, devient infinie. Soit \Folio{24}%
toujours l'intégrale
\[
\mathrm{I}=\int_a^x f(x)\,dx,
\]
$f(x)$ étant une fonction continue pour toute valeur finie de $x$ supérieure à $a$. Si, lorsque $x$ grandit indéfiniment, les valeurs successives de cette intégrale tendent vers une limite, on la représentera par le symbole
\[
\int_a^\infty f(x)\,dx.
\]
Un exemple simple nous est fourni par $f(x)=\frac{1}{x^n}$. On a (nous supposons $a>0$)
\[
\int_a^x\frac{dx}{x^n}=\frac{x^{-n+1}}{-n+1}-\frac{a^{-n+1}}{-n+1}.
\]
Si $n>1$, le premier terme devient nul pour $x=\infty$, et l'intégrale a une limite. Si au contraire $n<1$, l'intégrale n'aura pas de limite; il en sera de même pour $n=1$, car l'intégration donnerait alors un logarithme.

Ici, comme plus haut, la comparaison de $f(x)$ à une fonction pour laquelle on sait comment se comporte l'intégrale quand $x$ grandit indéfiniment conduit à une règle qui pourra quelquefois permettre de décider s'il y a ou non une limite. Nous pouvons être bref après les explications données (§ 13); à l'aide de raisonnements analogues, on démontrera les deux théorèmes suivants:

\emph{Si, pour $x$ suffisamment grand, $f(x)$ peut se mettre sous la forme $\frac{\varphi(x)}{x^n}$, $\varphi(x)$ restant en valeur absolue inférieur à une quantité fixe, et $n$ étant supérieur à l'unité, l'intégrale $\mathrm{I}$ aura une limite pour $x=\infty$. Au contraire, si $f(x)$ peut se mettre sous la forme précédente, $\varphi(x)$ étant, à partir d'une valeur de $x$, toujours supérieur à une quantité $+\mathrm{M}$ ou inférieur à une quantité $-\mathrm{M}$ ($\mathrm{M}$ n'étant pas nul) et $n$ étant inférieur ou égal à l'unité, l'intégrale n'aura pas de limite.}

\Para{16.} Nous aurons souvent à appliquer les théorèmes des §§ 13 et 15: quand la fonction sous le signe d'intégration est algébrique, \Folio{25}%
ils permettent toujours de décider si l'intégrale considérée a ou non une limite. Ainsi, étant donnée une fraction rationnelle irréductible $\frac{f(x)}{\mathrm{F}(x)}$, l'intégrale
\[
\int^x \frac{f(x)}{\mathrm{F}(x)}\,dx
\]
augmentera indéfiniment, quand $x$ tendra vers une racine de $\mathrm{F}(x)$. Soit en effet $b$ une racine de $\mathrm{F}(x)$, la fraction rationnelle pourra, dans le voisinage de $b$, se mettre sous la forme
\[
\frac{\varphi(x)}{(b-x)^n},
\]
$\varphi(x)$ étant fini et différant de zéro pour $x=b$, et $n$ représentant un entier positif au moins égal à l'unité.

Prenons au contraire
\[
\int^x \frac{\mathrm{P}(x)\,dx}{\sqrt{\mathrm{R}(x)}},
\]
$\mathrm{P}$ et $\mathrm{R}$ désignant deux polynômes. Quand $x$ tend vers une racine simple $b$ du polynôme $\mathrm{R}(x)$, on peut, dans le voisinage de $x=b$, écrire
\[
\frac{\mathrm{P}(x)}{\sqrt{\mathrm{R}(x)}}=\frac{\varphi(x)}{(b-x)^{\frac12}},
\]
$\varphi(x)$ restant fini pour $x=b$. L'exposant $k$ (§ 13) est ici égal à $\frac12$: l'intégrale aura donc un sens.

Voici encore une remarque importante, relative au cas où la limite supérieure augmente indéfiniment. Quand l'intégrale $\mathrm{I}$ a une limite, $f(x)$ a nécessairement zéro pour limite lorsque $x$ croît indéfiniment, \emph{si toutefois elle a une limite}. En effet, si $f(x)$ tendait vers une limite $\mathrm{M}\ne0$, cette fonction serait, à partir d'une certaine valeur $a$, supérieure à un nombre fixe $\mathrm{M}_1$; par suite,
\[
\left|\int_a^x f(x)\,dx\right|>\mathrm{M}_1\int_a^x dx=\mathrm{M}_1(x-a),
\]
et l'intégrale grandirait indéfiniment avec $x$.

Il n'est d'ailleurs pas nécessaire que $f(x)$ tende vers une limite, quand $x$ augmente indéfiniment, pour que l'intégrale ait un sens.

\Folio{26}%
C'est ce que montre l'intégrale suivante, célèbre dans la théorie de la diffraction de la lumière:
\[
\int_0^\infty \sin x^2\,dx.
\]
Cette intégrale a un sens, quoique $\sin x^2$ n'ait aucune limite pour $x=\infty$. Nous l'établirons en construisant la courbe représentée par l'équation
\[
y=\sin x^2,
\]
qui est formée d'arcs situés alternativement au-dessus et au-dessous de l'axe $\mathrm{O}x$. Nous montrerons que l'intégrale proposée a une limite, en établissant que la somme algébrique des aires des segments limités par ces arcs et l'axe $\mathrm{O}x$ tend vers une limite. Ces aires sont alternativement positives et négatives, puisqu'elles sont alternativement au-dessus et au-dessous de l'axe des $x$. Nous avons donc une série alternée: il suffit de faire voir que les aires vont en décroissant en valeur absolue et tendent vers zéro. Or le $n^{\text{ième}}$ et le $(n+1)^{\text{ième}}$ segment sont respectivement représentés par
\[
\int_{\sqrt{n\pi}}^{\sqrt{(n+1)\pi}}\sin x^2\,dx
\qquad \text{et}\qquad
\int_{\sqrt{(n+1)\pi}}^{\sqrt{(n+2)\pi}}\sin x^2\,dx.
\]
Cette seconde intégrale est, en valeur absolue, moindre que la première: car, si l'on pose $x^2=\pi+x'^2$, elle devient
\[
-\int_{\sqrt{n\pi}}^{\sqrt{(n+1)\pi}}\sin x^2\frac{x}{\sqrt{x^2+
\pi}}\,dx.
\]
D'ailleurs le segment de rang $n$ tend vers zéro, car il est moindre que l'expression
\[
\sqrt{(n+1)\pi}-\sqrt{n\pi}
\]
qui tend vers zéro quand $n$ augmente indéfiniment.

Comme autre exemple d'une intégrale où la considération d'une série d'aires joue un rôle utile dans la démonstration de l'existence de la limite, citons encore
\[
\int_0^\infty \frac{\sin x}{x}\,dx.
\]

\Folio{27}%
Des raisonnements analogues à ceux que nous venons d'employer permettent sans peine d'établir que cette intégrale a un sens.

\Para{17.} Cauchy a donné une règle élégante de convergence de certaines séries, qui se rattache aux intégrales dans lesquelles la limite supérieure devient infinie.

Soit $f(x)$ une fonction, positive à partir d'une certaine valeur de $x$, continuellement décroissante et tendant vers zéro quand $x$ augmente indéfiniment. La courbe $y=f(x)$ admet l'axe des $x$ pour asymptote, et il pourra arriver que l'intégrale
\[
\int_a^\infty f(x)\,dx
\]
ait ou non un sens. Si, alors, on considère la série
\[
f(1)+f(2)+\cdots+f(n)+\cdots,
\]
\emph{cette série sera convergente ou divergente, suivant que l'intégrale précédente aura ou non un sens.}

Si en effet l'intégrale $\int_a^x f(x)\,dx$ a une limite pour $x=\infty$, comme la somme des rectangles intérieurs construits avec la base \emph{un} et les hauteurs respectives $f(2), f(3),\ldots,f(n)$ est moindre que l'aire comprise entre la courbe, l'axe des $x$ et la droite $x=1$, on est assuré que la somme
\[
f(2)+f(3)+\cdots+f(n)
\]
reste inférieure à un nombre fixe, et la série est par suite convergente. On raisonnera de la même manière dans le second cas, mais en prenant les rectangles extérieurs à la courbe: la somme
\[
f(1)+f(2)+\cdots+f(n)
\]
est alors supérieure à une aire qui augmente indéfiniment; la série sera donc divergente.

Soit, comme exemple,
\[
f(x)=\frac{1}{x^p},\qquad p>0,
\] \Folio{28}%
on devra considérer l'intégrale
\[
\int_1^x\frac{dx}{x^p}:
\]
elle tend vers une limite pour $x=\infty$ quand $p>1$; la série dont le terme général est $\frac{1}{n^p}$ est alors convergente. Elle divergera au contraire si $p\le1$.

Prenons encore la série étudiée par Abel (\emph{\OE uvres complètes}, t. I, p. 399):
\[
\frac{1}{2\log2}+\cdots+\frac{1}{n\log n}+\cdots;
\]
elle est divergente, car l'intégrale
\[
\int_2^x\frac{dx}{x\log x}=\log\log x-\log\log2
\]
augmente indéfiniment avec $x$. Abel cite cette série comme exemple d'une série divergente à termes positifs,
\[
u_0+u_1+\cdots+u_n+\cdots,
\]
pour laquelle le produit $nu_n$ a zéro pour limite.

En restant dans le même ordre d'idées, on pourra souvent déterminer la limite d'expressions de la forme
\[
\mathrm{S}_n^p=f(n)+f(n+1)+\cdots+f(n+p),
\]
les entiers $n$ et $p$ augmentant indéfiniment, la fonction $f(x)$ satisfaisant d'ailleurs aux mêmes conditions que plus haut. La considération des rectangles intérieurs et extérieurs inscrits dans la courbe conduit de suite aux inégalités
\[
f(n)+\cdots+f(n+p-1)>\int_n^{n+p}f(x)\,dx,
\]
\[
f(n+1)+\cdots+f(n+p)<\int_n^{n+p}f(x)\,dx;
\]
donc
\[
\int_n^{n+p}f(x)\,dx+f(n)>\mathrm{S}_n^p>\int_n^{n+p}f(x)\,dx+f(n+p),
\] \Folio{29}%
et par suite la recherche de la limite de $\mathrm{S}_n^p$ reviendra à celle de
\[
\lim\int_n^{n+p}f(x)\,dx.
\]
Soit, par exemple, $f(x)=\frac1x$, on aura
\[
\mathrm{S}_n^p=\frac1n+\frac{1}{n+1}+\cdots+\frac{1}{n+p},
\]
et comme
\[
\int_n^{p+n}\frac{dx}{x}=\log\left(1+\frac pn\right),
\]
on aura, $p$ et $n$ augmentant indéfiniment de telle sorte que
\[
\lim\frac pn=\alpha,
\]
\[
\lim \mathrm{S}_n^p=\log(1+\alpha);
\]
en particulier, si $p=n$, nous voyons que la limite de
\[
\frac1n+\frac{1}{n+1}+\cdots+\frac{1}{2n}
\]
pour $n=\infty$ est égale à $\log2$.

\Unit{1.V}
\begin{headc}
\textbf{IV.\Sic{p29a} --- Différentiation sous le signe d'intégration.}
\end{headc}

\Para{18.} On rencontrera souvent, dans les applications, des fonctions $\mathrm{F}(\alpha)$ d'une variable $\alpha$, représentées par des intégrales définies
\[
\int_a^b f(x,\alpha)\,dx,
\]
$a$ et $b$ étant, soit des constantes, soit des fonctions de $\alpha$.

Cherchons comment on pourra former la dérivée de cette expression par rapport à $\alpha$.

Nous supposerons d'abord que $a$ et $b$ ne dépendent pas de $\alpha$. On a alors
\[
\mathrm{F}(\alpha+\Delta\alpha)-\mathrm{F}(\alpha)=\int_a^b [f(x,\alpha+\Delta\alpha)-f(x,\alpha)]\,dx;
\] \Folio{30}%
et, par suite,
\[
\frac{\mathrm{F}(\alpha+\Delta\alpha)-\mathrm{F}(\alpha)}{\Delta\alpha}
=\int_a^b\frac{f(x,\alpha+\Delta\alpha)-f(x,\alpha)}{\Delta\alpha}\,dx.
\]
Cela posé, nous supposerons d'abord que la fonction $f(x,\alpha)$ ait une dérivée partielle $f'_\alpha(x,\alpha)$ par rapport à $\alpha$, d'où l'on conclut
\[
\frac{\mathrm{F}(\alpha+\Delta\alpha)-\mathrm{F}(\alpha)}{\Delta\alpha}
=\int_a^b f'_\alpha(x,\alpha+\theta\Delta\alpha)\,dx,
\qquad 0<\theta<1.
\]
Nous supposerons ensuite la fonction $f'_\alpha(x,\alpha)$ telle que, $x$ \emph{étant quelconque entre $a$ et $b$}, on puisse déterminer une quantité positive $\eta$ telle que pour
\[
|\Delta\alpha|<\eta,
\]
on ait
\[
|f'_\alpha(x,\alpha+\Delta\alpha)-f'_\alpha(x,\alpha)|<\varepsilon,
\]
$\varepsilon$ étant une quantité positive donnée à l'avance aussi petite qu'on voudra. Dans ces conditions, on aura évidemment
\[
\mathrm{F}'(\alpha)=\int_a^b f'_\alpha(x,\alpha)\,dx.
\]
Ainsi donc, pour former $\mathrm{F}'(\alpha)$, \emph{il suffira de différentier sous le signe somme $f(x,\alpha)$ par rapport à $\alpha$}.

La condition requise se trouvera vérifiée si la fonction $f(x,\alpha)$ a non seulement une dérivée première, mais aussi une dérivée seconde par rapport à $\alpha$; la formule de Taylor donne en effet
\[
f'_\alpha(x,\alpha+\Delta\alpha)-f'_\alpha(x,\alpha)=\Delta\alpha f''_{\alpha^2}(x,\alpha+\theta\Delta\alpha);
\]
donc, en supposant que $f''_{\alpha^2}$ est finie, on peut satisfaire à l'égalité\Sic{p30a} demandée.

Un second cas à signaler est celui où la fonction $f'_\alpha(x,\alpha)$ des deux variables $x$ et $\alpha$ sera une fonction continue de ces deux variables par rapport à $x$ et $\alpha$, quand $x$ variera entre $a$ et $b$, et $\alpha$ dans un certain intervalle $(a',b')$; c'est ce qui sera démontré plus tard. Ce point nous sera en effet utile quand nous établirons la notion d'intégrale double: nous nous contenterons d'énoncer cette propriété d'une fonction continue de deux variables qui sera établie au Chapitre IV (§ 2).

\Folio{31}%
Nous avons, dans ce qui précède, supposé que $a$ et $b$ étaient des constantes; supposons-les maintenant fonctions de $\alpha$. On ramènera ce cas au précédent au moyen d'un changement de variables qui rendra constantes les limites de l'intégrale. Posons à cet effet
\[
x=(b-a)t+a;
\]
l'intégrale devient
\[
\mathrm{F}(\alpha)=\int_0^1 f(x,\alpha)(b-a)\,dt.
\]
En appliquant la règle précédente, on a
\[
\begin{aligned}
\mathrm{F}'(\alpha)&=\int_0^1\frac{\partial f}{\partial\alpha}(b-a)\,dt
+\int_0^1 f(x,\alpha)\left(\frac{db}{d\alpha}-\frac{da}{d\alpha}\right)dt\\
&\quad +\int_0^1\frac{\partial f}{\partial x}\left[\left(\frac{db}{d\alpha}-\frac{da}{d\alpha}\right)t+\frac{da}{d\alpha}\right](b-a)\,dt;
\end{aligned}
\]
revenant à la variable $x$, nous aurons
\[
\begin{aligned}
\mathrm{F}'(\alpha)&=\int_a^b\frac{\partial f}{\partial\alpha}\,dx
+\int_a^b f(x,\alpha)\left(\frac{db}{d\alpha}-\frac{da}{d\alpha}\right)\frac{dx}{b-a}\\
&\quad +\int_a^b\frac{\partial f}{\partial x}\left[\frac{\frac{db}{d\alpha}-\frac{da}{d\alpha}}{b-a}(x-a)+\frac{da}{d\alpha}\right]dx,
\end{aligned}
\]
ou encore
\[
\begin{aligned}
\mathrm{F}'(\alpha)&=\int_a^b\frac{\partial f}{\partial\alpha}\,dx
+\frac{\frac{db}{d\alpha}-\frac{da}{d\alpha}}{b-a}
\int_a^b\left[f(x,\alpha)+(x-a)\frac{\partial f}{\partial x}\right]dx\\
&\quad+\frac{da}{d\alpha}\int_a^b\frac{\partial f}{\partial x}\,dx;
\end{aligned}
\]
les deux dernières intégrations s'effectuent immédiatement, et l'on arrive enfin à la formule
\[
\mathrm{F}'(\alpha)=\int_a^b\frac{\partial f}{\partial\alpha}\,dx+f(b,\alpha)\frac{db}{d\alpha}-f(a,\alpha)\frac{da}{d\alpha},
\]
qui exprime la règle de différentiation dans le cas général.

\Para{19.} Les règles précédentes impliquent essentiellement que la \Folio{32}%
fonction sous le signe d'intégration reste finie entre les limites. Ainsi, considérons l'intégrale définie
\[
\int_0^\alpha\frac{dx}{\sqrt{x(x-\alpha)}}\Sic{p32a},
\]
qui a une valeur déterminée, mais dont l'élément devient infini pour $x=0$ et pour $x=\alpha$.

On ne peut appliquer à cette expression la règle de différentiation par rapport à $\alpha$: en l'appliquant, on obtient une différence, n'ayant aucun sens, de deux termes infinis.

Si l'une des limites de l'intégrale devient infinie, l'application des règles précédentes peut encore conduire à des résultats illusoires. Considérons, par exemple, l'intégrale
\[
\tag{7}
\int_0^\infty\frac{\sin\alpha x}{x}\,dx,
\]
où nous supposerons $\alpha>0$; le changement de variable $\alpha x=y$ ramène cette intégrale à la suivante
\[
\int_0^\infty\frac{\sin y}{y}\,dy,
\]
qui, nous l'avons dit, a un sens parfaitement déterminé. L'intégrale (7) ne dépend donc pas de $\alpha$; mais, si nous la différentions par rapport à $\alpha$, en appliquant la règle, nous trouvons
\[
\int_0^\infty\cos\alpha x\,dx,
\]
intégrale qui n'a aucun sens.

Ce résultat n'a rien qui doive étonner. Les hypothèses faites, en démontrant la règle de la différentiation sous le signe d'intégration, reviennent à supposer qu'on peut prendre $\Delta\alpha$ assez petit pour que le quotient
\[
\frac{f(x,\alpha+\Delta\alpha)-f(x,\alpha)}{\Delta\alpha}
\]
diffère de $f'_\alpha(x,\alpha)$ de moins de $\varepsilon$, et cela pour toute valeur de $x$ comprise dans le champ d'intégration. Ici, il faudrait donc pouvoir \Folio{33}%
déterminer $\Delta\alpha$ de façon à avoir
\[
\frac{\sin(\alpha+\Delta\alpha)x-\sin\alpha x}{x.\Delta\alpha}=\cos\alpha x+\eta,
\qquad |\eta|<\varepsilon
\]
pour toute valeur positive de $x$; or, pour $x$ très grand, le premier membre est très petit, tandis que le second est indéterminé.

Ainsi quand la fonction ou les limites deviennent infinies, on ne devra pas appliquer sans précautions la règle de différentiation. Voici, du reste, une remarque générale relative au cas où l'une des limites devient infinie.

Considérons l'intégrale
\[
\mathrm{V}(\alpha)=\int_a^\infty f(x,\alpha)\,dx,
\]
$a$ étant, pour simplifier, une constante. Supposons réalisées les deux conditions suivantes: $1^\circ$ à partir d'une certaine valeur de $x$, $f(x,\alpha)$ et la dérivée $f'_\alpha(x,\alpha)$ sont en valeur absolue moindres que $\frac{\mathrm{M}}{x^n}$, M étant une constante positive, $n$ un exposant supérieur à l'unité; $2^\circ$ étant donné un nombre $\varepsilon$ aussi petit que l'on voudra, on peut, pour toute valeur de $x$ comprise dans l'intervalle $(a,l)$ fini mais quelconque, trouver une quantité $h$ telle que, pour toute valeur $h_1$, de module moindre que $h$, on ait
\[
|f'_\alpha(x,\alpha+h_1)-f'_\alpha(x,\alpha)|<\varepsilon.
\]
Nous allons établir qu'on pourra, dans ces conditions, appliquer à la fonction $\mathrm{V}(\alpha)$ la règle de différentiation démontrée plus haut. Je remarque d'abord que les deux intégrales $\int_a^\infty f(x,\alpha)\,dx$ et $\int_a^\infty f'_\alpha(x,\alpha)\,dx$ ont un sens bien déterminé. Or on a
\[
\frac{\Delta \mathrm{V}}{\Delta\alpha}=\int_a^\infty f'_\alpha(x,\alpha+\theta\Delta\alpha)\,dx
\]
ou, en la partageant en deux parties,
\[
\frac{\Delta \mathrm{V}}{\Delta\alpha}=\int_a^l f'_\alpha(x,\alpha+\theta\Delta\alpha)\,dx+
\int_l^\infty f'_\alpha(x,\alpha+\theta\Delta\alpha)\,dx.
\]
On peut, en vertu des hypothèses faites, déterminer $l$ de façon \Folio{34}%
que l'intégrale
\[
\int_l^\infty\frac{\mathrm{M}\,dx}{x^n}
\]
soit inférieure à $\varepsilon$. On aura donc
\[
\frac{\Delta \mathrm{V}}{\Delta\alpha}=\int_a^l f'_\alpha(x,\alpha+\theta\Delta\alpha)\,dx+\eta,
\qquad |\eta|<\varepsilon.
\]
On peut en outre écrire, d'après la seconde condition,
\[
\int_a^l f'_\alpha(x,\alpha+\theta\Delta\alpha)\,dx=
\int_a^l f'_\alpha(x,\alpha)\,dx+\eta',
\qquad |\eta'|<\varepsilon,
\]
si $\Delta\alpha$ est suffisamment petit. Donc
\[
\frac{\Delta \mathrm{V}}{\Delta\alpha}=\int_a^l f'_\alpha(x,\alpha)\,dx+\eta+\eta';
\]
or $\int_a^l f'_\alpha(x,\alpha)\,dx$ diffère de $\int_a^\infty f'_\alpha(x,\alpha)\,dx$ de moins de $\varepsilon$. Par suite la différence entre $\frac{\Delta \mathrm{V}}{\Delta\alpha}$ et cette dernière intégrale n'atteint pas $3\varepsilon$, si $\Delta\alpha$ est suffisamment petit; ce qui nous donne enfin
\[
\frac{d\mathrm{V}}{d\alpha}=\int_a^\infty f'_\alpha(x,\alpha)\,dx
\]
qui est la règle de différentiation précédemment établie.

\Para{20.} On vérifiera facilement que les conditions précédentes sont remplies pour l'intégrale
\[
\mathrm{V}(\alpha)=\int_0^\infty\frac{e^{-\alpha x}\sin x}{x}\,dx,
\qquad (\alpha>0).
\]
De plus cette intégrale est une fonction continue de $\alpha$, même pour $\alpha$ tendant vers zéro par valeurs positives. Pour le voir nettement, nous procéderons comme au § 17\Sic{p34a}: on construit la courbe représentée par l'équation
\[
y=\frac{e^{-\alpha x}\sin x}{x}
\]
et on considère l'intégrale comme une série alternée. Si l'on prend \Folio{35}%
seulement dans cette série un nombre limité $n$ de termes, le reste est moindre en valeur absolue que le premier terme négligé. Or, pour $n$ suffisamment grand et $\alpha\ge0$, ce terme est aussi petit qu'on veut; d'autre part, la suite limitée de termes est une fonction évidemment continue de $\alpha$, même pour $\alpha=0$. Par conséquent l'intégrale $\mathrm{V}(\alpha)$ est une fonction continue de $\alpha\ (\alpha>0)$ même pour $\alpha=0$.

Ceci posé, pour calculer $\mathrm{V}(\alpha)$, nous calculerons d'abord l'intégrale
\[
\frac{d\mathrm{V}}{d\alpha}=-\int_0^\infty e^{-\alpha x}\sin x\,dx
\]
qui s'obtient immédiatement: en intégrant successivement deux fois par parties, il vient
\[
\int_0^\infty e^{-\alpha x}\sin x\,dx=\frac1\alpha\int_0^\infty e^{-\alpha x}\cos x\,dx,
\]
puis
\[
\int_0^\infty e^{-\alpha x}\cos x\,dx=\frac1\alpha-\frac1\alpha\int_0^\infty e^{-\alpha x}\sin x\,dx.
\]
Les deux relations précédentes donnent
\[
\frac{d\mathrm{V}}{d\alpha}=-\frac{1}{1+\alpha^2},
\]
donc
\[
\mathrm{V}=\operatorname{arctang}\frac1\alpha:
\]
nous prenons l'arc tang compris entre $-\frac\pi2$ et $+\frac\pi2$; la constante d'intégration est nulle, puisque V tend vers zéro quand $\alpha$ grandit indéfiniment.

Cette formule, établie pour $\alpha>0$, subsiste encore pour $\alpha=0$, d'après ce que nous avons dit de la continuité de la fonction V. On trouve ainsi l'intégrale importante
\[
\int_0^\infty\frac{\sin x}{x}\,dx=\frac\pi2.
\]
\Unit{1.VI}
\begin{headc}
\textbf{VI. --- Intégrales d'une fonction complexe d'une variable réelle.}
\end{headc}

\Para{21.} Nous n'avons considéré jusqu'ici que des fonctions réelles de variables réelles. Ce n'est que dans le second Volume que nous \Folio{36}%
nous occuperons du cas où la variable est complexe; mais l'extention\Sic{p36a} de la notion d'intégrale définie au cas d'une fonction complexe d'une variable réelle se fait immédiatement.

On entend par fonction complexe $\mathrm{F}(x)$ de la variable réelle $x$, une expression de la forme
\[
\mathrm{F}(x)=f(x)+i\varphi(x).
\]
On aura, \emph{par définition},
\[
\int_a^b \mathrm{F}(x)\,dx=\int_a^b f(x)\,dx+i\int_a^b\varphi(x)\,dx.
\]
Il n'y a donc pas de théorie particulière à ces intégrales, qui se ramènent aux intégrales déjà étudiées. M. Darboux (\emph{Journal de Mathématiques}, 1876) a donné une formule intéressante analogue à celle que nous avons rencontrée quand $\mathrm{F}(x)$ est une fonction réelle: dans ce dernier cas, si $\psi(x)$ désigne une fonction positive de $a$ à $b$, on a
\[
\int_a^b \mathrm{F}(x)\psi(x)\,dx=\mathrm{F}(\xi)\int_a^b\psi(x)\Sic{p36b},\qquad a<\xi<b.
\]
M. Darboux a montré comment on devait modifier cette formule dans le cas d'une fonction complexe. Le résultat auquel il est parvenu peut s'établir comme il suit. Soit
\[
\mathrm{I}=\int_a^b \mathrm{F}(x)\psi(x)\,dx=\int_a^b f(x)\psi(x)\,dx+i\int_a^b\varphi(x)\psi(x)\,dx,
\]
$\psi(x)$ étant positif entre $a$ et $b$.

On aura
\[
\operatorname{mod} \mathrm{I}<\int_a^b\sqrt{f^2(x)+\varphi^2(x)}\,\psi(x)\,dx
=\sqrt{f^2(\xi)+\varphi^2(\xi)}\int_a^b\psi(x)\,dx,
\qquad a<\xi<b:
\]
nous écrivons d'abord que le module d'une somme est plus petit que la somme des modules, et nous appliquons ensuite la formule relative aux fonctions réelles.

On a donc
\[
\operatorname{mod} \mathrm{I}=\theta\sqrt{f^2(\xi)+\varphi^2(\xi)}\int_a^b\psi(x)\,dx,
\qquad 0<\theta<1,
\] \Folio{37}%
ou
\[
\operatorname{mod} \mathrm{I}=\theta\,\operatorname{mod}\mathrm{F}(\xi)\int_a^b\psi(x)\,dx,
\]
et par suite, si $\alpha$ désigne l'argument de $\mathrm{I}$,
\[
\mathrm{I}=\theta e^{i\alpha}\operatorname{mod}\mathrm{F}(\xi)\int_a^b\psi(x)\,dx
=\theta e^{i(\alpha-\beta)}\mathrm{F}(\xi)\int_a^b\psi(x)\,dx,
\]
en appelant $\beta$ l'argument de $\mathrm{F}(\xi)$, puisque $\operatorname{mod}\mathrm{F}(\xi)=\dfrac{\mathrm{F}(\xi)}{e^{i\beta}}$. Si donc nous posons
\[
\lambda=\theta e^{i(\alpha-\beta)},
\]
il vient finalement
\[
\mathrm{I}=\lambda \mathrm{F}(\xi)\int_a^b\psi(x)\,dx,
\]
$\lambda$ étant une quantité dont le module est au plus égal à l'unité. Le cas où la fonction $\mathrm{F}(x)$ est complexe se distingue du cas où elle est réelle par la présence de ce facteur $\lambda$.

\Para{22.} La démonstration donnée pour la formule de Taylor au moyen de l'intégration par parties généralisée, s'applique sans aucune modification au cas d'une fonction complexe $\mathrm{F}(x)$, et on a encore
\[
\begin{aligned}
\mathrm{F}(x_1)=\mathrm{F}(x_0)&+(x_1-x_0)\mathrm{F}'(x_0)+\cdots\\
&+\frac{(x_1-x_0)^n}{1.2\ldots n}\mathrm{F}^{(n)}x_0
+\frac{1}{1.2\ldots n}\int_{x_0}^{x_1}\mathrm{F}^{(n+1)}(x)(x_1-x)^n\,dx.
\end{aligned}
\]
Le reste pourra, en appliquant la formule de M. Darboux, se mettre sous la forme
\[
\lambda \mathrm{F}^{(n+1)}(\xi)\frac{(x_1-x_0)^{n+1}}{1.2\ldots(n+1)},
\]
$\xi$ étant compris entre $x_0$ et $x_1$, et $\lambda$ désignant une quantité complexe de module au plus égal à l'unité.

\begin{center}
\tikz[baseline=-0.5ex,scale=0.65]{\draw[line width=0.25pt] (-1.1,0)--(-0.35,0);\draw[line width=0.25pt] (0.35,0)--(1.1,0);\draw (0,0) circle (0.10);\draw (-0.18,0) circle (0.055);\draw (0.18,0) circle (0.055);}
\end{center}

\clearpage
\Unit{c2}
\Folio{38}%
\ChapHead{CHAPITRE II.}{INTÉGRALES INDÉFINIES.}

\Unit{2.I}
\begin{headc}\textbf{I. --- Intégrales des fractions rationnelles.}\end{headc}

\Para{1.} On donne souvent le nom d'\emph{intégrale indéfinie} à une intégrale définie ayant pour limite supérieure la variable $x$ et une limite inférieure qui est une constante qu'on ne fixe pas. On représente simplement par
\[
\int f(x)\,dx
\]
cette intégrale indéfinie, sans prendre la peine de marquer les limites. C'est simplement une manière de désigner une fonction ayant pour dérivée $f(x)$.

$f(x)$ étant une fonction d'une nature déterminée, il est d'un grand intérêt de faire, quand cela est possible, la recherche explicite de cette intégrale, ou de réduire les intégrales, correspondant aux fonctions de même nature, au plus petit nombre de types. Telles sont les questions qui vont nous occuper dans ce Chapitre; nous commencerons par le cas où $f(x)$ désigne une fraction rationnelle irréductible.

\Para{2.} Considérons donc l'intégrale indéfinie
\[
\int\frac{\mathrm{F}(x)}{f(x)}\,dx.
\]
On sait, d'après la théorie de la décomposition des fractions rationnelles, que toute fraction rationnelle peut se mettre sous la \Folio{39}%
forme d'un polynôme en $x$, plus une suite de termes de la forme
\[
\sum\frac{\mathrm{A}_\alpha}{(x-a)^\alpha},
\]
les quantités $a$ étant les racines de $f(x)$, et les $\mathrm{A}_\alpha$ désignant des constantes. Or l'intégrale d'un polynôme est un polynôme, puisque
\[
\int x^m\,dx=\frac{x^{m+1}}{m+1}.
\]
D'autre part, on a
\[
\int\frac{dx}{(x-a)^\alpha}=\frac{(x-a)^{-\alpha+1}}{-\alpha+1}\qquad \text{si }\alpha\ne1,
\]
et
\[
\int\frac{dx}{x-a}=\log(x-a).
\]
Toute la théorie est contenue dans ces remarques évidentes. Mais approfondissons davantage la question.

Nous allons nous préoccuper de pousser la réduction de l'intégrale le plus loin possible, en ne faisant que les opérations élémentaires de l'Algèbre, c'est-à-dire addition, multiplication et division de polynômes. Rappelons d'abord que si $f(x)$ a été décomposé en un produit $\varphi_1(x)\times\varphi_2(x)\times\cdots\times\varphi_n(x)$ de polynômes $\varphi$ premiers entre eux, on aura
\[
\frac{\mathrm{F}(x)}{f(x)}=\sum\frac{\mathrm{F}_i(x)}{\varphi_i(x)}.
\]
Supposons, en particulier, qu'ayant appliqué la théorie des racines égales nous ayons trouvé
\[
f(x)=\mathrm{X}_1\mathrm{X}_2^2\cdots \mathrm{X}_n^n,
\]
les $\mathrm{X}$ désignant des polynômes dont toutes les racines sont simples: l'équation $\mathrm{X}_1=0$ fait connaître toutes les racines simples de $f$, l'équation $\mathrm{X}_2=0$ les racines doubles et ainsi de suite. On sait qu'on peut trouver les polynômes $\mathrm{X}$ par de simples divisions. Nous aurons donc
\[
\frac{\mathrm{F}(x)}{f(x)}=\frac{\mathrm{F}_1(x)}{\mathrm{X}_1}+\frac{\mathrm{F}_2(x)}{\mathrm{X}_2^2}+\cdots+\frac{\mathrm{F}_n(x)}{\mathrm{X}_n^n}.
\]
Nous sommes ainsi, d'une manière générale, ramené à chercher \Folio{40}%
l'intégrale
\[
\tag{1}
\int\frac{\varphi(x)\,dx}{\mathrm{X}^\alpha},
\]
$\varphi$ étant un polynôme quelconque, et $\mathrm{X}$ un polynôme qui n'a que des racines simples.

Supposons que l'entier positif $\alpha$ soit supérieur à l'unité; je dis que nous pouvons ramener la recherche de cette intégrale à une autre de même forme, mais où $\alpha$ \emph{sera remplacé par} $\alpha-1$.

Montrons en effet qu'on peut déterminer un polynôme $\mathrm{P}(x)$ tel que la différence
\[
\frac{\varphi(x)}{\mathrm{X}^\alpha}-\frac{d}{dx}\left[\frac{\mathrm{P}(x)}{\mathrm{X}^{\alpha-1}}\right]
\qquad\text{soit de la forme}\qquad
\frac{\varphi_1(x)}{\mathrm{X}^{\alpha-1}}.
\]
Il faut et il suffit pour cela que
\[
\varphi(x)+(\alpha-1)\mathrm{P}(x)\mathrm{X}',
\]
$\mathrm{X}'$ désignant la dérivée de $\mathrm{X}$, soit divisible par $\mathrm{X}$. Supposons que $\mathrm{X}$ soit de degré $m$, on pourra prendre $\mathrm{P}(x)$ de degré $m-1$, de telle sorte que l'expression précédente s'annule pour les $m$ racines de $\mathrm{X}$, ce qui est possible puisque, pour ces racines, $\mathrm{X}'$ est différent de zéro. On aura donc à déterminer un polynôme de degré $m-1$ qui prend pour $m$ valeurs de la variable des grandeurs données. Mais, en présentant sous cette forme la recherche de $\mathrm{P}(x)$, il semble qu'il faille résoudre l'équation $\mathrm{X}=0$; en réalité, l'existence de $\mathrm{P}(x)$ étant certaine d'après ce qui précède, il suffira de procéder en faisant la division, ce qui donnera des équations du premier degré pour déterminer les coefficients de $\mathrm{P}(x)$.

Ainsi de l'intégrale (1) nous passerons, en retranchant $\dfrac{\mathrm{P}(x)}{\mathrm{X}^{\alpha-1}}$, à l'intégrale
\[
\int\frac{\varphi_1(x)}{\mathrm{X}^{\alpha-1}}\,dx,
\]
et ainsi de suite, de proche en proche, jusqu'à
\[
\int\frac{\varphi_{\alpha-1}(x)}{\mathrm{X}}\,dx,
\]
pour laquelle nous ne pouvons plus évidemment continuer la réduction.\Folio{41}%
 Arrivé à ce point, il est nécessaire, pour achever l'intégration, de connaître les racines de l'équation $\mathrm{X}=0$.

\Para{3.} Supposons que les coefficients de la fraction rationnelle soient réels et que le dénominateur $\mathrm{X}$ ait été résolu: portons particulièrement notre attention sur un couple de racines imaginaires conjuguées. On sait que l'on aura, pour ce couple de racines, $a+bi$, $a-bi$, la somme des termes simples
\[
\frac{\mathrm{A}x+\mathrm{B}}{\left[(x-a)^2+b^2\right]^n}
+\frac{\mathrm{A}_1x+\mathrm{B}_1}{\left[(x-a)^2+b^2\right]^{n-1}}+\cdots+
\frac{\mathrm{A}_{n-1}x+\mathrm{B}_{n-1}}{[(x-a)^2+b^2]},
\]
les $\mathrm{A}$ et $\mathrm{B}$ étant des constantes. D'après ce qui vient d'être dit, toutes ces intégrales se ramèneront à une intégrale de même forme que la dernière, et qu'on trouvera immédiatement en l'écrivant sous la forme
\[
\frac{2\mathrm{M}(x-a)-2\mathrm{N}b}{(x-a)^2+b^2},
\]
$\mathrm{M}$ et $\mathrm{N}$ étant deux nouvelles constantes. Or on aura
\[
\int\frac{2\mathrm{M}(x-a)}{(x-a)^2+b^2}\,dx=\mathrm{M}\log\left[(x-a)^2+b^2\right],
\]
comme on le vérifie par la différentiation; d'autre part,
\[
\int\frac{2\mathrm{N}b}{(x-a)^2+b^2}\,dx=2\mathrm{N}\operatorname{arctang}\frac{x-a}{b}:
\]
donc finalement
\[
\begin{aligned}
\int_{x_0}^{x_1}\frac{2\mathrm{M}(x-a)-2\mathrm{N}b}{(x-a)^2+b^2}\,dx
&=\mathrm{M}\log\frac{(x_1-a)^2+b^2}{(x_0-a)^2+b^2}\\
&\quad -2\mathrm{N}\operatorname{arctang}\frac{x_1-a}{b}+2\mathrm{N}\operatorname{arctang}\frac{x_0-a}{b},
\end{aligned}
\]
formule qui ne présentera aucune ambiguité, si on ajoute que les arcs correspondant aux tangentes indiquées sont compris entre $-\dfrac{\pi}{2}$ et $+\dfrac{\pi}{2}$.

Nous avons écrit plus haut
\[
\int\frac{dx}{x-a}=\log(x-a);
\]
ce résultat n'a, jusqu'ici, de sens pour nous que si $a$ est réel.

\Folio{42}%
Soit maintenant $a=\alpha+\beta i$: nous aurons
\[
\begin{aligned}
\int\frac{dx}{x-a}
&=\int\frac{(x-\alpha)\,dx}{(x-\alpha)^2+\beta^2}+\int\frac{\beta i\,dx}{(x-\alpha)^2+\beta^2}\\
&=\frac12\log\left[(x-\alpha)^2+\beta^2\right]+i\operatorname{arctang}\frac{x-\alpha}{\beta}.
\end{aligned}
\]

\Unit{2.II}
\begin{headc}\textbf{II. --- Intégrales hyperelliptiques.}\end{headc}

\Para{4.} Les intégrales les plus importantes qui aient donné lieu à une théorie complète sont les intégrales de la forme
\[
\tag{2}
\int \mathrm{F}(x,y)\,dx,
\]
$\mathrm{F}$ étant une fonction rationnelle de $x$ et $y$, et $y$ une fonction algébrique quelconque de $x$, c'est-à-dire une fonction liée à $x$ par la relation
\[
f(x,y)=0,
\]
où $f$ est un polynôme. Les plus simples de ces intégrales, après celles où $y$ est une fonction rationnelle de $x$, sont celles où $y$ est liée à $x$ par la relation
\[
y^2=\mathrm{R}(x),
\]
$\mathrm{R}(x)$ étant un polynôme que nous pouvons supposer n'avoir que des racines simples. De telles intégrales sont appelées \emph{hyperelliptiques}.

Ce polynôme peut être de degré pair ou impair; les deux cas se ramènent l'un à l'autre. Supposons le polynôme de degré pair $2p$: posons, en désignant par $\alpha$ une racine de $\mathrm{R}(x)$,
\[
x=\alpha+\frac1z;
\]
l'intégrale se trouvera ramenée à une intégrale de même forme, mais où le radical portera seulement sur un polynôme de degré $2p-1$; on aura en effet
\[
\mathrm{R}(x)=\frac{\mathrm{R}_1(z)}{z^{2p}},
\]
$\mathrm{R}_1(z)$ étant un polynôme de degré $2p-1$.

Inversement, si l'on a un polynôme $\mathrm{R}(x)$ de degré impair $2p-1$, \Folio{43}%
il suffira de poser
\[
x=\frac1z,
\]
pour être ramené au cas d'un polynôme de degré $2p$.

Ceci dit, considérons l'intégrale (2): la fraction rationnelle $\mathrm{F}(x,y)$ peut se mettre sous la forme
\[
\mathrm{F}(x,y)=\frac{\mathrm{M}+\mathrm{N}y}{\mathrm{M}_1+\mathrm{N}_1y},
\]
les $\mathrm{M}$ et $\mathrm{N}$ étant des polynômes en $x$. On élimine pour cela toutes les puissances de $y$ autres que la première en remplaçant $y^{2n}$ par $\mathrm{R}^n$ et $y^{2n+1}$ par $y\mathrm{R}^n$.

Si nous multiplions les deux termes de $\mathrm{F}$ par $\mathrm{M}_1-\mathrm{N}_1y$, nous aurons
\[
\mathrm{F}(x,y)=\mathrm{P}+\mathrm{Q}y,
\]
$\mathrm{P}$ et $\mathrm{Q}$ étant des fractions rationnelles de $x$; ou encore, en remplaçant $y$ par $\dfrac{\mathrm{R}(x)}{y}$, nous aurons, d'une manière générale,
\[
\mathrm{F}=\mathrm{A}+\frac{\mathrm{B}}{\sqrt{\mathrm{R}(x)}},
\]
$\mathrm{A}$ et $\mathrm{B}$ étant des fractions rationnelles quelconques de $x$. En formant l'intégrale (2) nous avons d'abord
\[
\int \mathrm{A}\,dx,
\]
intégrale d'une fraction rationnelle déjà étudiée, et l'intégrale, dont nous devons maintenant nous occuper,
\[
\int\frac{\mathrm{B}}{\sqrt{\mathrm{R}(x)}}\,dx.
\]
La fraction rationnelle $\mathrm{B}$ peut se décomposer en un polynôme et en une suite de fractions simples dont le dénominateur est une puissance d'un binôme $(x-a)$. Nous avons donc finalement les deux types suivants
\[
\int\frac{f(x)\,dx}{\sqrt{\mathrm{R}(x)}}\quad\text{et}\quad
\int\frac{\varphi(x)\,dx}{(x-a)^\alpha\sqrt{\mathrm{R}(x)}},
\]
$f(x)$ et $\varphi(x)$ désignant des polynômes, et $\alpha$ un entier positif.

\Folio{44}%
\Para{5.} Prenons d'abord les intégrales du premier type
\[
\int\frac{f(x)\,dx}{\sqrt{\mathrm{R}(x)}}.
\]
La discussion se fera de la même manière que $\mathrm{R}$ soit de degré pair ou impair; il est néanmoins indispensable de faire une hypothèse particulière. Nous supposerons dans la suite que $\mathrm{R}(x)$ est de degré $2p+1$. Sans être essentiel au fond, le choix d'un polynôme de degré impair est préférable pour le développement de la théorie; nous ne nous en rendrons pas encore bien compte en ce moment, mais nous le verrons plus tard dans l'étude plus complète de ces intégrales.

Soit $m$ le degré de $f(x)$, nous allons montrer que \emph{ce degré peut être abaissé au degré} $2p-1$. Supposons donc $m$ supérieur à ce nombre et posons
\[
m=2p+\lambda\qquad (\lambda\ge0).
\]
Je dis que de l'expression $\dfrac{f(x)}{\sqrt{\mathrm{R}(x)}}$ on peut retrancher la dérivée de $\mathrm{C}x^\lambda\sqrt{\mathrm{R}(x)}$, $\mathrm{C}$ étant choisi de telle sorte que le numérateur de la différence soit de degré $m-1$. On a en effet
\[
\mathrm{C}\frac{d}{dx}\left[x^\lambda\sqrt{\mathrm{R}(x)}\right]
=\mathrm{C}\frac{\lambda x^{\lambda-1}\mathrm{R}(x)+\frac12x^\lambda \mathrm{R}'(x)}{\sqrt{\mathrm{R}(x)}};
\]
le degré du numérateur est $2p+\lambda$, nous pouvons donc choisir $\mathrm{C}$ de telle sorte que, dans la différence
\[
f(x)-\mathrm{C}\left[\lambda x^{\lambda-1}\mathrm{R}(x)+\frac12x^\lambda \mathrm{R}'(x)\right],
\]
le coefficient de $x^m$ soit nul. Par une série de soustractions successives nous ramènerons donc notre intégrale à une partie toute intégrée et à une intégrale
\[
\int\frac{f_1(x)\,dx}{\sqrt{\mathrm{R}(x)}},
\]
mais où cette fois $f_1(x)$ sera un polynôme au plus de degré $2p-1$, car la réduction pourra se faire pour la dernière fois quand on aura $\lambda=0$.

\Folio{45}%
\emph{Nous obtenons donc $2p$ intégrales de la forme}
\[
\int\frac{x^\mu\,dx}{\sqrt{\mathrm{R}(x)}}\qquad (\mu=0,1,2,\ldots,2p-1).
\]
En général, ces intégrales sont des transcendantes nouvelles et distinctes les unes des autres, qui ne sont pas susceptibles de s'exprimer à l'aide des fonctions introduites dans les éléments. On doit étudier sur elles-mêmes leurs propriétés extrêmement intéressantes; mais nous ne pourrons qu'ultérieurement entreprendre cette étude. Montrons seulement qu'on peut les partager en deux espèces: les intégrales de \emph{la première espèce} sont celles qui resteront finies quand $x$ augmentera indéfiniment, les autres seront dites \emph{de seconde espèce}. Nous pouvons ici appliquer le théorème du § 16\Sic{p45a} (Chap. I): la fonction $\dfrac{x^\mu}{\sqrt{\mathrm{R}(x)}}$ est comparable pour $x$ très grand à $\dfrac{1}{x^{p+\frac12-\mu}}$.

Si donc
\[
p+\frac12-\mu>1,
\]
l'intégrale sera de première espèce, ce qui revient à $\mu<p-\frac12$.

On aura donc $p$ intégrales de première espèce, c'est-à-dire restant finies pour $x=\infty$, pour $\mu=0,1,2,\ldots,p-1$; les autres intégrales seront de seconde espèce.

Rappelons d'ailleurs que toutes ces intégrales restent finies quand $x$ tend vers une racine de $\mathrm{R}(x)=0$.

\Para{6.} Passons maintenant aux intégrales du second type
\[
\tag{3}
\int\frac{\varphi(x)\,dx}{(x-a)^\alpha\sqrt{\mathrm{R}(x)}}.
\]
Deux cas sont à distinguer, suivant que $a$ est ou non racine du polynôme $\mathrm{R}(x)$. Je me place d'abord dans le premier\Sic{p45b} cas. Je vais, en supposant $\alpha>1$, retrancher de l'intégrale une expression de la forme
\[
\frac{\mathrm{C}\sqrt{\mathrm{R}(x)}}{(x-a)^{\alpha-1}},
\] \Folio{46}%
de telle sorte que la différence soit une intégrale de la forme initiale mais où $\alpha$ \emph{sera remplacé par} $\alpha-1$. On a, $\mathrm{C}$ désignant une constante,
\[
\mathrm{C}\frac{d}{dx}\left(\frac{\sqrt{\mathrm{R}(x)}}{(x-a)^{\alpha-1}}\right)
=\mathrm{C}\frac{-(\alpha-1)\mathrm{R}(x)+\frac12(x-a)\mathrm{R}'(x)}{(x-a)^\alpha\sqrt{\mathrm{R}(x)}}.
\]
Dans la différence
\[
\frac{\varphi(x)}{(x-a)^\alpha\sqrt{\mathrm{R}(x)}}
-\mathrm{C}\frac{d}{dx}\left(\frac{\sqrt{\mathrm{R}(x)}}{(x-a)^{\alpha-1}}\right),
\]
le numérateur sera divisible par $x-a$ si l'on a
\[
\varphi(a)+\mathrm{C}(\alpha-1)\mathrm{R}(a)=0,
\]
égalité qui détermine $\mathrm{C}$, puisque $\mathrm{R}(a)$ n'est pas nul et que $\alpha$ est supposé plus grand que l'unité. Ainsi, par la soustraction précédente, nous sommes conduit à une intégrale de la forme
\[
\int\frac{\varphi_1(x)\,dx}{(x-a)^{\alpha-1}\sqrt{\mathrm{R}(x)}},
\]
$\varphi_1$ étant toujours un polynôme. Nous pourrons continuer ainsi cette réduction jusqu'à ce que nous arrivions à une intégrale de la forme (3) où on ait $\alpha=1$. D'ailleurs, en divisant $\varphi(x)$ par $x-a$, cette dernière intégrale se ramènera aux intégrales du paragraphe précédent et à l'unique intégrale
\[
\int\frac{dx}{(x-a)\sqrt{\mathrm{R}(x)}}.
\]
Dans le cas où $\mathrm{R}(a)=0$, les considérations précédentes ne s'appliquent plus; mais, avec une petite modification dans les raisonnements, nous allons pouvoir effectuer la réduction aux seules intégrales du premier type. Reprenons donc l'intégrale (3) en supposant que $a$ soit racine de $\mathrm{R}(x)$. Nous formons la différence
\[
\tag{4}
\frac{\varphi(x)}{(x-a)^\alpha\sqrt{\mathrm{R}(x)}}-\mathrm{C}\frac{d}{dx}\left(\frac{\sqrt{\mathrm{R}(x)}}{(x-a)^\alpha}\right);
\] \Folio{47}%
le second terme peut s'écrire
\[
\mathrm{C}\frac{\frac12 \mathrm{R}'(x)-\alpha \mathrm{R}_1(x)}{(x-a)^\alpha\sqrt{\mathrm{R}(x)}},
\]
en posant
\[
\mathrm{R}_1(x)=\frac{\mathrm{R}(x)}{x-a}.
\]
Or $a$ est racine simple de $\mathrm{R}(x)$, donc $\mathrm{R}_1(a)=\mathrm{R}'(a)\ne0$, et par suite on peut déterminer $\mathrm{C}$ de manière que la différence (4) soit de la forme
\[
\frac{\varphi_1(x)}{(x-a)^{\alpha-1}\sqrt{\mathrm{R}(x)}}.
\]
Il suffit pour cela que
\[
\varphi(a)-\mathrm{C}\left(\frac12-\alpha\right)\mathrm{R}'(a)=0.
\]
Le coefficient de $\mathrm{C}$ est différent de zéro, même pour $\alpha=1$: on pourra donc effectuer de proche en proche la réduction jusqu'à faire disparaître toute puissance de $x-a$ au dénominateur et finalement il ne restera, dans ce cas, que des intégrales du premier type.

\emph{En résumé, le second type se ramène au premier et à des intégrales de la forme}
\[
\int\frac{dx}{(x-a)\sqrt{\mathrm{R}(x)}},
\]
la constante $a$ n'étant pas racine de $\mathrm{R}(x)=0$.

\Para{7.} Nous avons fait les réductions précédentes en supposant le polynôme $\mathrm{R}(x)$ de degré impair $2p+1$; cette hypothèse n'avait aucun intérêt pour la réduction faite en dernier lieu, qui en est évidemment indépendante. Il n'en est pas de même pour celle qui concerne les intégrales de la forme
\[
\int\frac{\varphi(x)\,dx}{\sqrt{\mathrm{R}(x)}}.
\]
Les raisonnements peuvent néanmoins être faits avec peu de modifications. Il suffira d'énoncer le résultat:

\Folio{48}%
Si le polynôme $\mathrm{R}(x)$ est de degré $2p$, toutes ces intégrales se ramèneront aux intégrales
\[
\int\frac{x^\mu\,dx}{\sqrt{\mathrm{R}(x)}},
\]
où $\mu$ devra prendre les valeurs $0,1,2,\ldots,2p-2$; il y a donc, dans ce cas, $2p-1$ intégrales du premier type.

\Para{8.} Donnons quelques exemples simples. Je supposerai d'abord le polynôme $\mathrm{R}(x)$ du second degré. D'après ce qui précède (§ 7), toutes les intégrales de la forme
\[
\int \mathrm{F}\left(x,\sqrt{\mathrm{A}x^2+\mathrm{B}x+\mathrm{C}}\right)\,dx,
\]
$\mathrm{F}$ désignant une fonction rationnelle de $x$ et de $\sqrt{\mathrm{A}x^2+\mathrm{B}x+\mathrm{C}}$, se ramèneront aux deux intégrales
\[
\int\frac{dx}{\sqrt{\mathrm{A}x^2+\mathrm{B}x+\mathrm{C}}}\qquad\text{et}\qquad
\int\frac{dx}{(x-a)\sqrt{\mathrm{A}x^2+\mathrm{B}x+\mathrm{C}}},
\]
$a$ désignant une constante. Ces deux intégrales se trouvent immédiatement; elles se ramènent d'abord l'une à l'autre, car il suffit de poser dans la seconde $x-a=\dfrac1y$ pour la ramener à la forme de la première. Quant à celle-ci, deux cas seront à distinguer suivant le signe de $\mathrm{A}$. Selon que $\mathrm{A}$ sera positif ou négatif, nous aurons, par un changement linéaire de variable, l'une ou l'autre forme
\[
\int\frac{dx}{\sqrt{x^2+\alpha}}\qquad\text{ou}\qquad
\int\frac{dx}{\sqrt{a^2-x^2}},
\]
qui sont respectivement, comme le montre la différentiation,
\[
\log\left(x+\sqrt{x^2+\alpha}\right)\qquad\text{et}\qquad \operatorname{arc\,sin}\frac{x}{a}.
\]
Passons au cas où $\mathrm{R}(x)$ serait un polynôme du troisième degré; les intégrales du premier type sont alors au nombre de \emph{deux}:
\[
\int\frac{dx}{\sqrt{\mathrm{R}(x)}},\qquad \int\frac{x\,dx}{\sqrt{\mathrm{R}(x)}};
\]
l'intégrale est dite alors une \emph{intégrale elliptique}.

\Folio{49}%
Le cas où $\mathrm{R}(x)$ est un polynôme du quatrième degré peut se ramener, d'après ce que nous avons dit d'une manière générale, au cas où le polynôme est du troisième degré. On a pris longtemps, comme polynôme normal, le polynôme du quatrième degré; on tend maintenant à faire la théorie des intégrales elliptiques et des fonctions qui s'en déduisent en prenant comme polynôme normal le polynôme du troisième degré. Indiquons cependant, relativement aux polynômes du quatrième degré, une transformation qui a joué un rôle très important: elle consiste en ce qu'on peut supposer seulement des termes de degré pair dans le polynôme. Employons en effet la transformation
\[
y=\frac{1}{p-x},
\]
$p$ désignant une constante, ce qui revient à faire la substitution $x=p-\dfrac1y$. On a alors
\[
\mathrm{R}(x)=\frac{\mathrm{R}_1(y)}{y^4}.
\]
Nous allons déterminer $p$ de façon que la somme de deux racines du polynôme transformé en $y$ soit égale à la somme des deux autres. Si nous désignons par $a,b,c,d$ les quatre racines de $\mathrm{R}(x)$, les racines de $\mathrm{R}_1(y)$ seront
\[
\frac1{p-a},\quad \frac1{p-b},\quad \frac1{p-c},\quad \frac1{p-d}.
\]
Écrivons, par exemple,
\[
\frac1{p-a}+\frac1{p-b}-\frac1{p-c}-\frac1{p-d}=0,
\]
équation qui est du second degré en $p$. Si l'on prend pour $p$ une de ses racines, le polynôme $\mathrm{R}_1(y)$ sera de la forme
\[
\mathrm{R}_1(y)=\mathrm{A}'(y^2+\lambda y+\mu)(y^2+\lambda y+\mu'),
\]
le coefficient de $y$ étant le même dans les deux facteurs. Il suffira alors de poser $y+\dfrac{\lambda}{2}=z$ pour avoir le polynôme bicarré
\[
\mathrm{A}'(z^2+\alpha)(z^2+\beta).
\]

\Folio{50}%
On peut donc supposer que le polynôme $\mathrm{R}(x)$ est bicarré, soit
\[
\mathrm{R}(x)=a_0x^4+a_1x^2+a_2.
\]
Les intégrales de la première catégorie sont alors
\[
\int\frac{dx}{\sqrt{a_0x^4+a_1x^2+a_2}},\qquad
\int\frac{x\,dx}{\sqrt{a_0x^4+a_1x^2+a^2}}\Sic{p50a},\qquad
\int\frac{x^2\,dx}{\sqrt{a_0x^4+a_1x^2+a^2}}\Sic{p50a}.
\]
La seconde de ces intégrales se ramène aux fonctions élémentaires: il suffit en effet de poser $x^2=y$ pour la ramener à l'intégrale
\[
\int\frac{dy}{\sqrt{a_0y^2+a_1y+a_2}}.
\]

\Unit{2.III}
\begin{headc}\textbf{III. --- Intégrales de différentielles algébriques.}\end{headc}

\Para{9.} Le cas général d'une intégrale de différentielle algébrique est une intégrale de la forme
\[
\int \mathrm{F}(x,y)\,dx,
\]
$\mathrm{F}$ étant une fonction rationnelle de $x$ et $y$; $y$ est liée à $x$ par la relation
\[
f(x,y)=0,
\]
étant\Sic{p50b} un polynôme irréductible en $x$ et $y$, c'est-à-dire que la courbe algébrique représentée par cette équation est indécomposable. Nous allons faire sur l'intégrale précédente quelques réductions d'une nature purement algébrique; ce ne sera qu'après avoir étudié plus tard les principes de la théorie des fonctions que nous pourrons pénétrer plus avant dans la théorie de ces intégrales, appelées \emph{intégrales abéliennes}, du nom du géomètre norvégien Abel qui a fait connaître à leur sujet un théorème d'une extrême importance.

Je supposerai la courbe $f=0$ de degré $m$; de plus l'ensemble des termes homogènes de degré $m$ dans $f(x,y)$ se compose de $m$ facteurs linéaires distincts et aucun d'eux ne se réduit à $x$ ou à $y$. En langage géométrique, ceci revient à dire que les $m$ directions asymptotiques de la courbe $f$ sont distinctes et ne sont pas parallèles aux axes. Cette supposition est toujours permise, car on peut \Folio{51}%
commencer par faire sur la courbe une transformation homographique ou une perspective qui la réalisera.

Ceci dit, j'écrirai l'intégrale sous la forme
\[
\tag{5}
\mathrm{I}=\int\psi(x,y)\frac{dx}{f'_y},
\]
ce qui revient à poser
\[
\psi(x,y)=f'_y\mathrm{F}(x,y):
\]
$\psi(x,y)$ sera une fraction rationnelle de $x$ et $y$, soit
\[
\psi(x,y)=\frac{\mathrm{M}(x,y)}{\mathrm{N}(x,y)},
\]
$\mathrm{M}$ et $\mathrm{N}$ étant des polynômes en $x$ et $y$. Montrons d'abord qu'on peut remplacer la fraction rationnelle $\dfrac{\mathrm{M}}{\mathrm{N}}$ par une autre dont le dénominateur ne renferme que la variable $x$. Nous nous appuierons pour cela sur le théorème d'Algèbre suivant:

\emph{Étant donnés deux polynômes premiers entre eux, $f(x,y)$ et $\mathrm{N}(x,y)$, on peut trouver deux polynômes en $x$ et en $y$, $\mathrm{A}$ et $\mathrm{B}$, tels que}
\[
\mathrm{A}f+\mathrm{BN}=\mathrm{X},
\]
\emph{$\mathrm{X}$ étant un polynôme en $x$.}

Ce théorème se démontre comme la proposition analogue relative à deux polynômes ne renfermant qu'une seule variable. Soient
\[
\begin{aligned}
f&=a_0y^m+a_1y^{m-1}+\cdots+a_m,\\
\mathrm{N}&=b_0y^n+b_1y^{n-1}+\cdots
\end{aligned}
\]
les deux polynômes ordonnés par rapport à $y$: les $a$ et $b$ sont des polynômes en $x$. Prenons le résultant $\mathrm{X}$ de ces deux polynômes en $y$. On peut le mettre sous la forme d'un déterminant bien connu d'ordre $m+n$
\[
\mathrm{X}=\left|\begin{array}{cccccccc}
a_0&a_1&\cdots&a_m&0&0&\cdots&0\\
0&a_0&\cdots&\cdots&a_m&0&\cdots&0\\
\cdot&\cdot&\cdots&\cdots&\cdot&\cdot&\cdots&\cdot\\
0&0&\cdots&\cdots&\cdot&\cdot&\cdots&a_m\\
b_0&b_1&\cdots&\cdots&\cdot&b_n&\cdots&0\\
\cdot&\cdot&\cdots&\cdots&\cdot&\cdot&\cdots&\cdot\\
0&0&\cdots&\cdots&\cdot&\cdot&\cdots&b_n
\end{array}\right|.
\]

\Folio{52}%
Si l'on multiplie les éléments de la première colonne verticale par $y^{m+n-1}$, ceux de la seconde par $y^{m+n-2}$ et ainsi de suite, et qu'après les avoir ainsi multipliés on les ajoute à la dernière, celle-ci se trouvera remplacée par
\[
y^{n-1}f,\quad y^{n-2}f,\quad \ldots,\quad f,\quad y^{m-1}\mathrm{N},\quad \ldots,\quad \mathrm{N}.
\]
En développant le déterminant, on a l'identité
\[
\mathrm{X}=\mathrm{A}f+\mathrm{BN},
\]
$\mathrm{A}$ et $\mathrm{B}$ étant des polynômes en $x$ et $y$; $\mathrm{X}$ ne dépend que de $x$.

On aura donc
\[
\psi=\frac{\mathrm{M}}{\mathrm{N}}=\frac{\mathrm{BM}}{\mathrm{BN}}=\frac{\mathrm{BM}}{\mathrm{X}},
\]
puisque $y$ est définie par la relation $f(x,y)=0$. La fraction $\psi$ a alors pour dénominateur $\mathrm{X}$ qui ne dépend que de $x$, et nous pouvons écrire l'intégrale (5) sous la forme
\[
\int\frac{\mathrm{P}(x,y)\,dx}{\mathrm{X}(x)f'_y}.
\]
Nous obtenons ainsi, en décomposant la fraction $\dfrac1{\mathrm{X}}$ en éléments simples, des intégrales des deux types
\[
\int\frac{\mathrm{P}(x,y)\,dx}{f'_y},\qquad
\int\frac{\mathrm{Q}(x,y)\,dx}{(x-a)^\alpha f'_y},
\]
$\mathrm{P}$ et $\mathrm{Q}$ étant des polynômes en $x$ et $y$, et ces deux formes rappellent celles que nous avons trouvées pour les intégrales hyperelliptiques.

\Para{10.} Nous allons montrer que dans les intégrales du premier type
\[
\tag{6}
\int\frac{\mathrm{P}(x,y)\,dx}{f'_y},
\]
\emph{on peut ramener le degré du polynôme $\mathrm{P}$, qui est arbitraire, à être au plus de degré $2m-4$.}

Soit $p$ le degré du polynôme $\mathrm{P}$ et supposons
\[
p\ge2m-3.
\]

\Folio{53}%
Retranchons de l'intégrale (6) un polynôme homogène en $x$ et $y$ de degré $p-m+2$: soit $\lambda(x,y)$. Ce polynôme $\lambda$ peut évidemment s'écrire, en tenant compte de la relation $f(x,y)=0$,
\[
\lambda(x,y)=\int\frac{\lambda'_x f'_y-\lambda'_y f'_x}{f'_y}\,dx.
\]
Pouvons-nous choisir $\lambda$ de telle sorte que la différence
\[
\tag{7}
\mathrm{P}(x,y)-\left(\lambda'_x f'_y-\lambda'_y f'_x\right)
\]
soit un polynôme de degré $p-1$?

Désignons par $\mathrm{P}_1(x,y)$ l'ensemble des termes homogènes de degré $p$ dans $\mathrm{P}(x,y)$, et $\varphi(x,y)$ l'ensemble des termes homogènes de degré $m$ dans $f(x,y)$; l'expression (7) se réduira à un polynôme de degré $p-1$, si
\[
\tag{8}
\mathrm{P}_1(x,y)-\left(\lambda'_x\varphi'_y-\lambda'_y\varphi'_x\right)
\]
est divisible par $\varphi(x,y)$: car alors, $\mu(x,y)$ étant le quotient, il suffira de retrancher de (7) le produit $\mu(x,y)f(x,y)$ pour avoir un polynôme de degré $p-1$. Cette soustraction ne change d'ailleurs rien à l'expression (7), puisque $f(x,y)=0$. Remplaçons $\lambda_x'$ par sa valeur
\[
\frac{(p-m+2)\lambda-y\lambda'_y}{x},
\]
tirée du théorème d'Euler relatif aux fonctions homogènes: l'expression (8) deviendra
\[
\frac{x\mathrm{P}_1(x,y)-(p-m+2)\lambda(x,y)\varphi'_y+m\lambda'_y\varphi}{x}.
\]
Elle sera divisible par $\varphi(x,y)$ si le numérateur est divisible par $\varphi$ qui, par hypothèse, ne contient pas $x$ en facteur. Nous avons donc à choisir $\lambda$ de telle sorte que
\[
x\mathrm{P}_1(x,y)-(p-m+2)\lambda(x,y)\varphi'_y
\]
soit divisible par $\varphi(x,y)$, ce qui sera possible si le degré de $\lambda(x,y)$ est supérieur ou égal à $m-1$, c'est-à-dire si
\[
-m+2\ge m-1\Sic{p53a}\qquad \text{ou}\qquad p\ge2m-3.
\]
Le degré de $\mathrm{P}(x,y)$ se trouvera donc ainsi abaissé d'une unité, \Folio{54}%
et l'on pourra continuer jusqu'à ce que ce degré atteigne $2m-4$. Donc, en résumé, \emph{dans les intégrales du premier type}
\[
\int\frac{\mathrm{P}(x,y)\,dx}{f'_y},
\]
\emph{le polynôme $\mathrm{P}(x,y)$ peut être abaissé au degré $2m-4$.}

\Para{11.} Avant de passer aux intégrales du second type, il nous faut faire quelques remarques préliminaires.

Soit $x=a$ une droite rencontrant la courbe $f(x,y)$ en $m$ points \emph{distincts} dont nous désignerons les coordonnées\Sic{p54a} par $y_1$, $y_2$, $\ldots$, $y_m$, et admettons d'autre part qu'un polynôme $\Phi(x,y)$ en $x$ et $y$ s'annule en ces $m$ points: je dis que le quotient
\[
\frac{\Phi(x,y)}{x-a},
\]
en supposant $x$ et $y$ liées par la relation $f(x,y)=0$, peut se mettre sous la forme d'un polynôme en $x$ et $y$.

En effet, $\Phi(x,y)$ peut être ordonnée suivant les puissances de $x-a$, et l'ensemble des termes ne dépendant pas de $x$ sera un polynôme en $y$, $\varphi(y)$; nous devons montrer que
\[
\tag{9}
\frac{\varphi(y)}{x-a}
\]
peut se mettre sous la forme d'un polynôme en $x$ et $y$. Or $\varphi(y)$ s'annule pour $y_1,y_2,\ldots,y_m$. D'autre part, en ordonnant le polynôme $f(x,y)$ suivant les puissances de $x-a$, l'équation $f=0$ se met sous la forme
\[
(y-y_1)\cdots(y-y_m)+(x-a)p_1(y)+(x-a)^2p_2(y)+\cdots=0,
\]
les $p$ désignant des polynômes en $y$; donc
\[
\frac{(y-y_1)(y-y_2)\cdots(y-y_m)}{x-a}\qquad \text{et, par suite,}\qquad \frac{\varphi(y)}{x-a}
\]
se mettront sous la forme d'un polynôme en $x$ et $y$.

En second lieu, supposons que la droite $x=a$ soit tangente à la courbe $f$, en un point simple, deux points de rencontre seulement étant confondus au point de contact, et les $(m-2)$ autres \Folio{55}%
points de rencontre étant distincts. Je suppose le polynôme $\Phi(x,y)$ tel que la courbe
\[
\Phi(x,y)=0
\]
soit rencontrée par la droite $x=a$ en deux points confondus au même point que $f$, et passe par les $(m-2)$ autres points de rencontre.

Je dis encore que
\[
\frac{\Phi(x,y)}{x-a},
\]
en supposant $x$ et $y$ liées par la relation $f(x,y)=0$, peut se mettre sous la forme d'un polynôme en $x$ et en $y$. La démonstration sera analogue; l'expression se réduit à la forme (9). Or, en désignant par $y_1$ l'ordonnée correspondant à la racine double et par $y_2,\ldots,y_{m-1}$ les ordonnées des $(m-2)$ autres points de rencontre, $\varphi(y)$ contiendra en facteur
\[
(y-y_1)^2(y-y_2)\cdots(y-y_{m-1});
\]
d'autre part, l'équation $f=0$ pourra se mettre sous la forme,
\[
(y-y_1)^2(y-y_2)\cdots(y-y_{m-1})+q_1(y)(x-a)+q_2(y)(x-a)^2+\cdots=0,
\]
les $q$ étant des polynômes, et la démonstration s'achève comme plus haut.

\Para{12.} Revenons maintenant aux intégrales du second type
\[
\tag{10}
\int\frac{\mathrm{Q}(x,y)\,dx}{(x-a)^\alpha f'_y}.
\]
Nous allons démontrer que:

\emph{On peut ramener, de proche en proche, cette intégrale à une intégrale analogue, mais dans laquelle le degré de $x-a$ est égal à l'unité.}

En d'autres termes, on peut toujours abaisser d'une unité le degré $\alpha>1$ de $x-a$.

Je suppose d'abord que la droite $x=a$ rencontre la courbe $f(x,y)=0$ en $m$ points distincts.

Employons le même genre de considérations: nous retrancherons\Folio{56}%
 de l'intégrale (10), en tenant compte de l'équation $f(x,y)=0$, une expression de la forme
\[
\begin{aligned}
\frac{\lambda(x,y)}{(x-a)^{\alpha-1}}
&=\int\frac{d}{dx}\left(\frac{\lambda(x,y)}{(x-a)^{\alpha-1}}\right)\,dx\\
&=\int\frac{\left(\lambda'_x f'_y-\lambda'_y f'_x\right)(x-a)-(\alpha-1)\lambda(x,y)f'_y}{(x-a)^\alpha f'_y}\,dx,
\end{aligned}
\]
$\lambda(x,y)$ étant un polynôme que nous choisirons de telle sorte que cette différence soit une intégrale analogue à (10), mais $\alpha$ étant remplacé par $\alpha-1$. Pour cela, il suffit que
\[
\frac{\mathrm{Q}(x,y)+(\alpha-1)\lambda(x,y)f'_y}{(x-a)^\alpha}
\]
puisse se mettre sous la forme $\dfrac{\mathrm{Q}_1(x,y)}{(x-a)^{\alpha-1}}$, c'est-à-dire que
\[
\frac{\mathrm{Q}(x,y)+(\alpha-1)\lambda(x,y)f'_y}{(x-a)}
\]
se réduise à un polynôme. Or ceci aura lieu si le numérateur s'annule pour les $m$ points de rencontre de $x=a$ avec la courbe (§ 11). On satisfait à cette condition en prenant pour $\lambda$ un polynôme, en $y$ seul, de degré $m-1$, qui se trouvera ainsi complètement déterminé, puisque $f'_y$ est différent de zéro.

Le théorème est donc démontré, et, en continuant de proche en proche, on est ramené uniquement à l'intégrale qui correspond à $\alpha=1$.

\Para{13.} La réduction est moins immédiate si la droite $x=a$ est tangente à la courbe $f$, dans les conditions du § 11. Placons\Sic{p56a}-nous dans cette hypothèse. Nous allons retrancher de l'intégrale (10) une expression de la forme
\[
\frac{\lambda(x,y)}{(x-a)^\alpha}.
\]
Pour effectuer la même réduction que précédemment, $\lambda(x,y)$ devra être tel que l'expression
\[
\frac{\mathrm{Q}(x,y)(x-a)+\alpha\lambda(x,y)f'_y-(x-a)(\lambda'_x f'_y-\lambda'_y f'_x)}{(x-a)^{\alpha+1}}
\] \Folio{57}%
soit de la forme
\[
\frac{\mathrm{Q}_1(x,y)}{(x-a)^{\alpha-1}}.
\]
Il faudra d'abord que $\dfrac{\lambda(x,y)f'_y}{x-a}$ puisse se mettre sous la forme d'un polynôme. Il suffit pour cela que $\lambda(x,y)$ s'annule pour
\[
(a,y_1),(a,y_2),\ldots,(a,y_{m-1}),
\]
puisque déjà $f'_y$ s'annule pour $(a,y_1)$. Le polynôme $\lambda(x,y)f'_y$, pour $x=a$, deviendra alors un polynôme en $y$ ayant la racine double $y_1$ et les racines simples $y_2,\ldots,y_{m-1}$ et, par suite, d'après le lemme (§ 11),
\[
\frac{\lambda(x,y)f'_y}{x-a}
\]
pourra se mettre sous la forme d'un polynôme. Nous pourrons prendre pour $\lambda$ le polynôme en $y$
\[
\lambda=(y-y_1)(y-y_2)\Sic{p57a}(y-y_{m-1})\mu(y),
\]
$\mu(y)$ étant un polynôme en $y$.

Il faut ensuite que
\[
\frac{\mathrm{Q}(x,y)+\alpha\dfrac{\lambda f'_y}{x-a}+\lambda'_y f'_x}{x-a}
\]
se mette encore sous la forme d'un polynôme. Nous allons une nouvelle fois appliquer le lemme (§ 11). Le numérateur peut s'écrire
\[
\tag{11}
\left\{\begin{aligned}
&\mathrm{Q}(x,y)+\alpha\frac{(y-y_1)(y-y_2)\cdots(y-y_{m-1})f'_y}{x-a}\mu(y)\\
&\quad +(y-y_1)\cdots(y-y_{m-1})\mu'(y)f'_x\\
&\quad +\mu(y)f'_x\frac{d(y-y_1)\cdots(y-y_{m-1})}{dy},
\end{aligned}\right.
\]
Cette expression doit d'abord s'annuler pour $(a,y_1),(a,y_2),\ldots,(a,y_{m-1})$: cette condition nous fait connaître les valeurs de
\[
\mu(y_1),\quad \mu(y_2),\quad \ldots,\quad \mu(y_{m-1}).
\]
Ces quantités seront parfaitement déterminées. En effet, cherchons\Folio{58}%
 le coefficient de $\mu(y_1)$, correspondant au point de contact: ce sera
\[
\tag{12}
\alpha\left[\frac{(y-y_1)(y-y_2)\cdots(y-y_{m-1})f'_y}{x-a}\right]_{\substack{x=a\\y=y_1}}
+
\left[f'_x\frac{d(y-y_1)\cdots(y-y_{m-1})}{dy}\right]_{\substack{x=a\\y=y_1}}.
\]
Or, dans le cas actuel, on a (§ 11)
\[
f(x,y)=(y-y_1)^2(y-y_2)\cdots(y-y_{m-1})+(x-a)q_1(y)+\cdots=0.
\]
Cette relation permet de calculer immédiatement l'expression (12): elle se réduit à
\[
\tag{13}
(-2\alpha+1)q_1(y_1)(y_1-y_2)\cdots(y_1-y_{m-1});
\]
or $q_1(y_1)$ n'est pas nul \emph{si le point $(a,y_1)$ est, comme nous le supposons, un point simple de la courbe $f$}. Donc le coefficient de $\mu(y_1)$ est différent de zéro.

Les autres coefficients se calculent d'une manière analogue: celui de $\mu(y_2)$ par exemple est
\[
(-\alpha+1)q_1(y_2)(y_2-y_1)(y_2-y_3)\cdots(y_2-y_{m-1}),
\]
et dans cette expression $q_1(y_2)$ n'est pas nul si \emph{au point $(a,y_2)$ la tangente à la courbe $f$ n'est pas parallèle à l'axe des $x$}, comme nous pouvons le supposer; nous avons d'ailleurs $\alpha>1$.

Il nous faut encore écrire que, dans l'expression (11) mise sous forme de polynôme et ordonnée suivant les puissances croissantes de $x-a$ et $y-y_1$, il n'y a pas de terme du premier degré en $y-y_1$. Cette condition détermine, sans impossibilité aucune, la valeur de $\mu'(y_1)$. On trouve en effet que la partie du coefficient de $y-y_1$ qui dépend de $\mu'(y_1)$ se réduit à
\[
2(1-\alpha)\mu'(y_1)q_1(y_1)(y_1-y_2)\cdots(y_1-y_{m-1});
\]
$\mu'(y_1)$ sera donc déterminée par la condition indiquée.

Ainsi $\mu(y)$ doit être un polynôme tel que
\[
\mu(y_1),\quad \mu(y_2),\quad \ldots,\quad \mu(y_{m-1}),\qquad \text{et en outre}\qquad \mu'(y_1)
\]
aient des valeurs données. Il existe une infinité de tels polynômes. Soit, par exemple, $\varphi(y)$ un polynôme d'un degré au moins égal à $m-2$ ayant pour $y=(y_1,\ldots,y_{m-1})$ les valeurs données, il en \Folio{59}%
sera de même du polynôme
\[
\mu(y)=\varphi(y)+\mathrm{C}(y-y_1)\cdots(y-y_{m-1}),
\]
dans lequel on déterminera la constante $\mathrm{C}$ par la condition que
\[
\mu'(y_1)=\varphi'(y_1)+\mathrm{C}(y_1-y_2)\cdots(y_1-y_{m-1})
\]
ait une valeur donnée.

Le théorème énoncé (§ 12) est donc encore démontré dans le cas où la droite $x=a$ est tangente à la courbe $f$ en un point simple.

\Para{14.} D'autres circonstances pourront se présenter. La courbe peut avoir des points singuliers. Supposons qu'elle ait seulement des points doubles à tangentes distinctes, et que la parallèle à l'axe des $y$ menée par un point double ne soit tangente en ce point à aucune des deux branches de courbes qui y passent. Dans ce cas les réductions faites plus haut ne peuvent plus être employées.

Montrons bien nettement le point où les raisonnements cesseront d'être applicables. D'abord la conclusion du § 11 est toujours correcte, c'est-à-dire que le quotient
\[
\frac{\Phi(x,y)}{x-a}
\]
peut toujours se mettre sous la forme d'un polynôme en $x$ et $y$, même quand la droite $x=a$ passe par un point double de la courbe $f(x,y)=0$, pourvu que la courbe
\[
\Phi(x,y)=0
\]
soit rencontrée par la droite $x=a$ en deux points confondus au point double et qu'elle passe par les $(m-2)$ autres points de rencontre de cette droite et de la courbe $f$.

Il en va autrement pour les conclusions du § 13; pour le voir, il suffit de se reporter à l'expression (13). Nous avons dit que la quantité désignée par $q_1(y_1)$ n'était pas nulle; elle sera nulle au contraire si le point $(a,y_1)$ représente le point double: nous poserons dans ce cas
\[
q_1(y)=(y-y_1)r(y).
\]

\Folio{60}%
Démontrons maintenant un nouveau lemme dont nous allons avoir à faire usage:

Si la droite $x=a$ passe par un point double à tangentes distinctes $(a,y_1)$ de la courbe $f(x,y)=0$, dans les conditions énoncées précédemment, je dis que le quotient
\[
\frac{\Phi(x,y)}{(x-a)^2}
\]
en supposant toujours $x$ et $y$ liés par la relation $f(x,y)=0$, pourra se mettre sous la forme d'un polynôme en $x$ et $y$, si, en chacun des points de rencontre de la droite $x=a$ avec la courbe, \emph{ce quotient garde une valeur finie,} et si de plus \emph{les deux valeurs correspondant aux deux branches de courbe passant par le point double $(a,y_1)$ sont égales.}

Dans le cas actuel $f(x,y)$ peut être mis sous la forme
\[
\begin{aligned}
f(x,y)&=(y-y_1)^2(y-y_2)\cdots(y-y_{m-1})\\
&\quad +(x-a)(y-y_1)r(y)+(x-a)^2q_2(y)+\cdots.
\end{aligned}
\]
Développons $\Phi(x,y)$ suivant les puissances de $x-a$,
\[
\Phi(x,y)=\varphi(y)+(x-a)\varphi_1(y)+(x-a)^2\varphi_2(y)+\cdots.
\]
On aura
\[
\left[\frac{\Phi(x,y)}{(x-a)^2}\right]_{\substack{x=a\\y=y_k}}
=
\left[\frac{\varphi(y)+(x-a)\varphi_1(y)}{(x-a)^2}\right]_{\substack{x=a\\y=y_k}}
+\varphi_2(y_k).
\]
Pour que cette expression garde une valeur finie en chacun des points de rencontre, il faut que
\[
\varphi(y_k)=0\qquad (k=1,2,\ldots,m-1)
\]
et que
\[
\varphi'(y_k)\left(\frac{dy}{dx}\right)_{\substack{x=a\\y=y_k}}+\varphi_1(y_k)=0\qquad (k=1.2\ldots m-1);
\]
mais pour $k=1$, $\left(\dfrac{dy}{dx}\right)_{\substack{x=a\\y=y_1}}$ a deux valeurs distinctes, donc
\[
\varphi'(y_1)=0\qquad\text{et}\qquad\varphi_1(y_1)=0.
\]

\Folio{61}%
Par suite, $\varphi(y)$ et $\varphi_1(y)$ seront des expressions de la forme
\[
\begin{aligned}
\varphi(y)&=\mathrm{P}(y)(y-y_1)^2(y-y_2)\cdots(y-y_{m-1}),\\
\varphi_1(y)&=(y-y_1)\mathrm{R}(y).
\end{aligned}
\]
En d'autres termes, la courbe $\Phi(x,y)=0$ aura pour point double le point $(a,y_1)$ et elle sera tangente à la courbe $f(x,y)=0$ aux points $(a,y_2)\cdots(a,y_{m-1})$. Cette dernière condition donne lieu aux relations
\[
\tag{14}
\left\{
\begin{aligned}
\mathrm{R}(y_2)&=\mathrm{P}(y_2)r(y_2),\\
\mathrm{R}(y_3)&=\mathrm{P}(y_3)r(y_3),\\
&\ldots\ldots\ldots\ldots,\\
\mathrm{R}(y_{m-1})&=\mathrm{P}(y_{m-1})r(y_{m-1}).
\end{aligned}
\right.
\]
Écrivons d'autre part que le quotient $\dfrac{\Phi(x,y)}{(x-a)^2}$ n'a qu'une valeur au point double $(a,y_1)$. Désignons par $\mu$ et $\mu'$ les deux valeurs supposées différentes du rapport $\left(\dfrac{dy}{dx}\right)_{\substack{x=a\\y=y_1}}$, ou de $\dfrac{y-y_1}{x-a}$, sur la courbe $f=0$ au point $(a,y_1)$; on devra avoir
\[
\begin{aligned}
&\mathrm{P}(y_1)\mu^2(y_1-y_2)\cdots(y_1-y_{m-1})+\mu \mathrm{R}(y_1)\\
&\qquad=\mathrm{P}(y_1)\mu'^2(y_1-y_2)\cdots(y_1-y_{m-1})+\mu'\mathrm{R}(y_1),
\end{aligned}
\]
d'où l'on conclut
\[
\mathrm{P}(y_1)(y_1-y_2)\cdots(y_1-y_{m-1})(\mu+\mu')+\mathrm{R}(y_1)=0;
\]
on aura, d'ailleurs
\[
\mu+\mu'=-\frac{r(y_1]\Sic{p61a}}{(y_1-y_2)\cdots(y_1-y_{m-1})},
\]
et la condition trouvée se réduira à
\[
\tag{15}
\mathrm{P}(y_1)r(y_1)-\mathrm{R}(y_1)=0.
\]
Ceci posé, revenons au quotient $\dfrac{\Phi(x,y)}{(x-a)^2}$, qui, à un polynôme près, est égal à
\[
\frac{\mathrm{P}(y)(y-y_1)^2(y-y_2)\cdots(y-y_{m-1})+(x-a)(y-y_1)\mathrm{R}(y)}{(x-a)^2},
\] \Folio{62}%
ou, en tenant compte de l'équation de la courbe, à
\[
\frac{-\mathrm{P}(y)(y-y_1)r(y)+(y-y_1)\mathrm{R}(y)}{x-a}.
\]
D'après les équations (14) et (15), ce quotient se réduira à un polynôme, puisque le numérateur admet la racine double $y_1$ et les racines simples $y_2,\ldots,y_{m-1}$. Notre lemme est donc démontré.

\Para{15.} Reprenons l'intégrale
\[
\int\frac{\mathrm{Q}(x,y)\,dx}{(x-a)^\alpha f'_y},
\]
en supposant que la droite $x=a$ passe, comme au paragraphe précédent, par un point double de la courbe. Nous allons ici faire la réduction en retranchant de cette intégrale une expression de la forme
\[
\frac{\lambda(x,y)}{(x-a)^{\alpha+1}}.
\]
On va montrer qu'on peut choisir le polynôme $\lambda(x,y)$ de telle sorte que la différence soit une intégrale de même forme que l'intégrale initiale, mais où $\alpha$ sera remplacé par $\alpha-1$. Il faudra pour cela que le quotient
\[
\frac{(x-a)^2\mathrm{Q}(x,y)+(\alpha+1)\lambda(x,y)f'_y-(\lambda'_x f'_y-\lambda'_y f'_x)(x-a)}{(x-a)^3}
\]
puisse se mettre sous la forme d'un polynôme en $x$ et $y$.

Tout d'abord le quotient $\dfrac{\lambda(x,y)f'_y}{x-a}$ devra se réduire à un polynôme. Cette condition sera remplie si nous prenons
\[
\lambda(x,y)=(y-y_1)\varphi(y)\mu(y)+(x-a)\nu(y)+(x-a)^2\pi(y),
\]
en désignant par $\varphi(y)$ le produit $(y-y_2)\cdots(y-y_{m-1})$, les polynômes $\mu(y)$, $\nu(y)$ et $\pi(y)$ étant, pour le moment, arbitraires. Calculons le quotient $\dfrac{\lambda(x,y)f'_y}{x-a}$; ce sera
\[
\frac{(y-y_1)\varphi(y)\mu(y)f'_y}{x-a}+\nu(y)f'_y+(x-a)\pi(y)f'_y.
\]

\Folio{63}%
Écrivons de nouveau la valeur de $f(x,y)$
\[
\begin{aligned}
f(x,y)&=(y-y_1)^2\varphi(y)+(x-a)(y-y_1)r(y)\\
&\quad +(x-a)^2q(y)+(x-a)^3s(y)+\cdots.
\end{aligned}
\]
On trouve, en ordonnant suivant les puissances de $x-a$ et en ne gardant que les termes qui seront au plus du second degré en $(y-y_1)$ et $(x-a)$,
\[
\begin{aligned}
\frac{\lambda(x,y)f'_y}{x-a}
={}&(y-y_1)\varphi(y)[2\nu(y)-\mu(y)r(y)]\\
&+(y-y_1)^2[\varphi'(y)\nu(y)-r(y)\varphi'(y)\mu(y)+r'(y)\varphi(y)\mu(y)]\\
&+(x-a)\{-2\varphi(y)\mu(y)q(y)+\nu(y)r(y)\\
&\qquad +(y-y_1)[2\varphi(y)\pi(y)-\varphi'(y)\mu(y)q(y)\\
&\qquad\qquad +\nu(y)r'(y)+q'(y)\varphi(y)\mu(y)]\\
&\qquad +(y-y_1)^2\varphi'(y)\pi(y)\}\\
&+(x-a)^2[-2s(y)\varphi(y)\mu(y)+\pi(y)r(y)+\nu(y)q'(y)].
\end{aligned}
\]
On aura d'autre part, dans les mêmes conditions,
\[
\begin{aligned}
\lambda'_x f'_y-\lambda'_y f'_x
={}&\{2(y-y_1)\varphi(y)+(y-y_1)^2\varphi'(y)\\
&\quad +(x-a)[r(y)+(y-y_1)r'(y)]+(x-a)^2q'(y)\}\\
&\times[\nu(y)+2(x-a)\pi(y)]\\
&-\big[(y-y_1)r(y)+2(x-a)q(y)+3(x-a)^2s(y)\big]\\
&\times[(y-y_1)\varphi'(y)\mu(y)+\varphi(y)\mu(y)\\
&\quad +(y-y_1)\varphi(y)\mu'(y)+(x-a)\nu'(y)].
\end{aligned}
\]
Les calculs étant ainsi préparés, nous devons chercher à choisir les trois polynômes $\mu(y)$, $\nu(y)$ et $\pi(y)$ de telle sorte que
\[
\tag{16}
\frac{(x-a)\mathrm{Q}(x,y)+(\alpha+1)\dfrac{\lambda(x,y)f'_y}{x-a}-(\lambda'_x f'_y-\lambda'_y f'_x)}{(x-a)^2}
\]
soit un polynôme en $x$ et $y$. Appliquons le lemme du paragraphe précédent. Tout d'abord, en développant le numérateur suivant les puissances de $x-a$ et $y-y_1$, nous ne devons pas avoir de terme du premier degré, ce \Folio{64}%
qui donne immédiatement
\[
\varphi(y_1)r(y_1)\mu(y_1)-2\varphi(y_1)\nu(y_1)=0,
\]
\[
-2\alpha q(y_1)\varphi(y_1)\mu(y_1)+\alpha r(y_1)\nu(y_1)+\mathrm{Q}(a,y_1)=0,
\]
équations qui déterminent les valeurs de $\mu(y_1)$ et $\nu(y_1)$; pour que les équations fussent incompatibles, il faudrait que
\[
4\varphi(y_1)q(y_1)-r^2(y_1)=0,
\]
condition qui n'est pas remplie, car elle exprime que les tangentes au point double sont confondues.

Nous devons ensuite former le polynôme homogène du second degré en $x-a$ et $y-y_1$, qui donne au numérateur l'ensemble des termes de moindre degré. En l'égalant à zéro, on forme ainsi une équation en $\dfrac{y-y_1}{x-a}$, dans laquelle la somme des racines aura une valeur donnée. Or, dans cette équation, le seul terme dépendant de $\pi(y)$ se réduit à
\[
2(\alpha-1)\varphi(y_1)\pi(y_1),
\]
qui se trouve dans le coefficient du produit $(x-a)(y-y_1)$. La valeur de $\pi(y_1)$ sera donc elle aussi déterminée si nous nous donnons, arbitrairement d'ailleurs, $\mu'(y_1)$ et $\nu'(y_1)$.

Nous avons maintenant à écrire les équations relatives aux autres points de rencontre de $x=a$ avec $f=0$; il suffira de considérer l'un d'eux: soit $(a,y_2)$. Nous devons écrire que la courbe obtenue en égalant à zéro le numérateur de (16) passe en $(a,y_2)$ et est tangente en ce point à la courbe $f$. On devra donc avoir d'abord
\[
\nu(y_2)-r(y_2)\mu(y_2)=0;
\]
et, en écrivant ensuite la condition de contact, on voit que le seul terme contenant le polynôme $\pi(y)$ figure dans le coefficient de $(x-a)$ et se réduit à
\[
(\alpha-1)\pi(y_2)(y_2-y_1)^2\varphi'(y_2).
\]
On se donnera donc pour $\nu(y_2)$ et $\mu(y_2)$ deux valeurs satisfaisant à la condition écrite plus haut, et on se donnera tout à fait arbitrairement $\nu'(y_2)$ et $\mu'(y_2)$ qui figureront dans l'expression du coefficient angulaire. La valeur de $\pi(y_2)$ sera alors complètement déterminée.

\Folio{65}%
En résumé, on voit que les polynômes $\mu(y)$ et $\nu(y)$ se trouvent déterminés par leurs valeurs et celle de leurs dérivées pour $y=y_1$, $y_2,\ldots,y_{m-1}$, et le polynôme $\pi(y)$ est déterminé par ses valeurs pour ces mêmes quantités. La réduction cherchée peut évidemment être effectuée d'une infinité de manières.

\Para{16.} La réduction est donc faite dans tous les cas pour les intégrales du second type
\[
\int\frac{\mathrm{Q}(x,y)\,dx}{(x-a)^\alpha f'_y}\qquad(\alpha>1),
\]
en supposant toutefois que la courbe ait seulement des points doubles à tangentes distinctes. Une telle intégrale peut toujours, par la soustraction d'une fraction rationnelle convenable en $x$ et $y$, être ramenée à l'intégrale
\[
\int\frac{\mathrm{R}(x,y)\,dx}{(x-a)f'_y},
\]
$\mathrm{R}$ désignant encore un polynôme.

On peut d'ailleurs supposer que le polynôme $\mathrm{R}(x,y)$ ne renferme $y$ qu'au degré $m-1$ au plus, si l'on se sert de l'équation $f(x,y)=0$ pour faire disparaître les puissances de $y$ supérieures à $m-1$. Ordonnant alors $\mathrm{R}(x,y)$ ainsi réduit par rapport aux puissances de $x-a$, on voit que cette intégrale se ramène en définitive à une intégrale du premier type et à la suivante
\[
\int\frac{\mathrm{R}(y)\,dx}{(x-a)f'_y},
\]
où $\mathrm{R}(y)$ est un polynôme en $y$ seul, de degré $m-1$ au plus.

\Unit{2.IV}
\begin{headc}
\textbf{IV. --- Intégrales des fonctions rationnelles de $\sin x$ et $\cos x$.}
\end{headc}

\Para{17.} Nous n'avons considéré jusqu'ici que des intégrales de différentielles algébriques; on rencontrera souvent, dans les applications, des intégrales de la forme
\[
\int f(\sin x,\cos x)\,dx,
\]
$f$ étant une fonction rationnelle de $\sin x$ et $\cos x$. Ces intégrales se

\Folio{66}%
ramènent immédiatement à des intégrales de fonctions rationnelles: si l'on pose en effet
\[
\tang\frac{x}{2}=y,
\]
on a, comme on sait,
\[
\sin x=\frac{2y}{1+y^2},\qquad \cos x=\frac{1-y^2}{1+y^2};
\]
d'autre part, de la relation entre $x$ et $y$, qui peut s'écrire
\[
x=2\arctang y,
\]
on tire
\[
dx=\frac{2\,dy}{1+y^2}.
\]
Après ces substitutions, notre intégrale prendra donc la forme
\[
\int \mathrm{F}(y)\,dy,
\]
$\mathrm{F}$ étant une fraction rationnelle de $y$.

On peut ramener d'une autre manière l'intégration à celle d'une fraction rationnelle: en posant
\[
e^{xi}=z,
\]
on a, d'après les formules d'Euler,
\[
\sin x=\frac{z^2-1}{2iz},\qquad \cos x=\frac{z^2+1}{2z};
\]
on aura de plus
\[
dx=\frac{dz}{zi};
\]
nous aurons donc encore, après les substitutions, à intégrer une fraction rationnelle.

Comme exemple de la première méthode d'intégration, calculons l'arc de la parabole. Soit $y^2=2px$ l'équation de la courbe rapportée à son axe et à la tangente au sommet. Exprimons les coordonnées $x$ et $y$ d'un point arbitraire de la courbe à l'aide de l'angle $\alpha$ que fait la tangente en ce point de la courbe avec l'axe des $x$. On a
\[
x=\frac{p}{2\tang^2\alpha},\qquad y=\frac{p}{\tang\alpha},
\] \Folio{67}%
et l'on trouve de suite
\[
ds^2=dx^2+dy^2=\frac{p^2\,d\alpha^2}{\sin^6\alpha}.
\]
Nous allons compter l'arc à partir du sommet: $ds$ et $d\alpha$ seront de signe contraire. Nous aurons donc
\[
s=-p\int_{\frac{\pi}{2}}^\alpha\frac{d\alpha}{\sin^3\alpha}.
\]
Pour calculer cette intégrale, posons
\[
\tang\frac{\alpha}{2}=y;
\]
il vient alors
\[
s=-p\int_1^y\frac{(1+y^2)^2\,dy}{4y^3},
\]
dont l'intégration est immédiate
\[
s=-p\int_1^y\left(\frac{1}{4y^3}+\frac{1}{2y}+\frac{y}{4}\right)dy
=p\left(\frac{1}{8}\frac{1}{y^2}-\frac{1}{2}\log y-\frac{1}{8}y^2\right),
\]
et, en remplaçant $y$ par $\tang\dfrac{\alpha}{2}$,
\[
s=\frac{p}{2}\left(\frac{\cos\alpha}{\sin^2\alpha}-\log\tang\frac{\alpha}{2}\right).
\]

\Para{18.} On peut modifier la seconde méthode d'intégration de façon à présenter cette théorie sous la forme la plus élégante. C'est ce que fait M. Hermite dans son \emph{Cours d'Analyse}, et ce que nous allons indiquer rapidement d'après lui.

Reprenons l'intégrale
\[
\int f(\sin x,\cos x)\,dx.
\]
En remplaçant $\sin x$ et $\cos x$ par leur valeur en fonction de $z=e^{xi}$, on a
\[
f(\sin x,\cos x)=\mathrm{P}(z),
\]
$\mathrm{P}$ étant une fonction rationnelle de $z$. Nous allons chercher à mettre $\mathrm{P}(z)$, considérée comme fonction de $x$, sous la forme la \Folio{68}%
plus favorable pour l'intégration. En décomposant $\mathrm{P}(z)$ en fractions simples, nous avons
\[
\mathrm{P}(z)=\pi(z)+\sum \frac{\mathrm{B}_n}{z^n}+\sum \frac{\mathrm{A}_n}{(z-a)^n},
\]
$\pi(z)$ étant un polynôme; on voit que le second terme provient de la racine $z=0$ qui pourrait se trouver au dénominateur de $\mathrm{P}(z)$, et que nous mettons ainsi en évidence. Les autres racines $a$ sont différentes de zéro. Posant alors
\[
a=e^{i\alpha},
\]
nous avons d'abord
\[
\frac{1}{z-a}=\frac{1}{e^{xi}-e^{\alpha i}}
=\frac{e^{-\alpha i}}{2}\left(-1-i\cot\frac{x-\alpha}{2}\right),
\]
conséquence immédiate de la relation qui donne $\cot x$ en fonction de $e^{xi}$. Les termes
\[
\sum\frac{\mathrm{A}_n}{(z-a)^n}
\]
se présentent maintenant sous la forme d'un polynôme en $\cot\dfrac{x-\alpha}{2}$.

Cette forme est peu favorable à l'intégration; mais nous pouvons exprimer les différentes puissances de $\cot\dfrac{x-\alpha}{2}$ en fonctions \emph{linéaires} de $\cot\dfrac{x-\alpha}{2}$ et de ses dérivées. On a en effet, pour la seconde puissance,
\[
\cot^2 x=-1-\frac{d\cot x}{dx}.
\]
Supposons d'une manière générale que l'on ait jusqu'au rang $n$
\[
\cot^n x=\sum_{k=0}^{k=n-1}\mathrm{C}_k\frac{d^k\cot x}{dx^k}\Sic{p68a},
\]
les $\mathrm{C}$ étant des constantes; il en sera de même pour $\cot^{n+1}x$. Dérivons en effet les deux membres de l'identité précédente: on aura
\[
n\cot^{n-1}x(-1-\cot^2x)=\sum_{k=0}^{k=n-1}\mathrm{C}_k\frac{d^{k+1}\cot x}{dx^{k+1}};
\] \Folio{69}%
or, $\cot^{n-1}x$ s'exprimant comme il a été dit, la même propriété subsistera, d'après cette relation, pour $\cot^{n+1}x$.

Nous avons donc, après ces réductions,
\[
\frac{\mathrm{A}_1}{z-a}+\frac{\mathrm{A}_2}{(z-a)^2}+\cdots+\frac{\mathrm{A}_n}{(z-a)^n}
=\mathrm{C}+\sum_{k=0}^{k=n-1}\mathrm{B}_k\frac{d^k\cot\left(\dfrac{x-\alpha}{2}\right)}{dx^k}.
\]
Si l'on multiplie cette expression par $dx$, et qu'on veuille intégrer, l'intégration sera immédiate, car la seule quadrature à effectuer sera
\[
\int \cot\frac{x-\alpha}{2}\,dx,
\]
qui est égale à $2\log\sin\dfrac{x-\alpha}{2}$.

Pour toutes les racines $a$ différentes de zéro, on fera un calcul analogue. Il reste donc seulement à considérer les termes
\[
\pi(z)+\sum\frac{\mathrm{B}_n}{z^n};
\]
mais, en remplaçant $z$ par $\cos x+i\sin x$, cette expression prend la forme
\[
\sum(\alpha_n\cos nx+\beta_n\sin nx),
\]
dont l'intégration est immédiate.

Ces généralités nous suffiront; je renverrai, pour les applications, au \emph{Cours d'Analyse} de M. Hermite, où le lecteur trouvera les développements les plus intéressants sur cette méthode de réduction.

\ornament

\clearpage
\Unit{c3}
\Folio{70}%
\ChapHead{CHAPITRE III.}{INTÉGRALES CURVILIGNES.}

\Unit{3.I}
\begin{headc}
\textbf{I. --- Définition des intégrales curvilignes.}
\end{headc}

\Para{1.} C'est la notion de la somme simple d'éléments de la forme $f(x_i)\,dx_i$ qui a joué jusqu'ici le rôle essentiel; nous allons chercher à la généraliser. Commençons par une extension qui, tout en n'impliquant aucune idée nouvelle, nous sera très utile dans la suite.

Considérons une fonction $\mathrm{P}(x,y)$ des deux variables $x$ et $y$ et prenons dans le plan $(\mathrm{O}x,\mathrm{O}y)$ deux points $\alpha$ et $\beta$ de coordonnées $(a,\mathrm{A})$ et $(b,\mathrm{B})$: on les joint par une courbe C (\emph{fig.} 2).

\figtwo

Divisons l'arc $\widehat{\alpha\beta}$ en un certain nombre d'intervalles par les points de subdivision $\alpha_1$, $\alpha_2,\ldots,\alpha_{n-1}$ dont les coordonnées seront $(x_1,y_1)(x_2,y_2)\cdots(x_{n-1},y_{n-1})$; nous formons la somme
\[
\mathrm{P}(a,\mathrm{A})(x_1-a)+\mathrm{P}(x_1,y_1)(x_2-x_1)+\cdots+\mathrm{P}(x_{n-1},y_{n-1})(b-x_{n-1}),
\]
tout à fait analogue, comme on voit, à celle qui nous a conduit \Folio{71}%
à l'intégrale définie, avec la seule différence que la fonction $\mathrm{P}$ ne dépend pas seulement de $x$, mais aussi de $y$.

Quand tous les intervalles $(\alpha_i,\alpha_{i+1})$ tendent vers zéro, leur nombre augmente indéfiniment, cette \emph{somme} tend vers une limite. Pour s'en rendre compte, on pourrait répéter les raisonnements faits au début; il est plus rapide de ramener cette \emph{somme} aux \emph{sommes} jusqu'ici considérées. Prenons le cas le plus simple où la courbe $\widehat{\alpha\beta}$ est telle qu'à chaque valeur de $x$ correspond une seule valeur de $y$. Soit $y=\varphi(x)$ l'équation de cette courbe $\widehat{\alpha,\beta}$; nous supposons la fonction $\varphi(x)$ continue de $a$ à $b$. En posant $\mathrm{P}[x,\varphi(x)]=\mathrm{F}(x)$, la somme précédente n'est autre chose que
\[
\mathrm{F}(a)(x_1-a)+\mathrm{F}(x_1)(x_2-x_1)+\cdots+\mathrm{F}(x_{n-1})(b-x_{n-1});
\]
elle a, par conséquent, pour limite l'intégrale définie
\[
\int_a^b \mathrm{P}[x,\varphi(x)]\,dx.
\]
Cette intégrale se représente par le symbole
\[
\int_{\mathrm{C}} \mathrm{P}(x,y)\,dx;
\]
on dit que c'est \emph{une intégrale curviligne} prise le long de la courbe C depuis $\alpha$ jusqu'à $\beta$. Pour que cette intégrale ait un sens, il ne suffit pas de donner les points extrêmes $\alpha$ et $\beta$, il faut en outre indiquer le chemin suivi pour aller de $\alpha$ à $\beta$.

Il peut arriver que la courbe joignant $\alpha$ à $\beta$ soit rencontrée en

\figthree
plus d'un point par une parallèle à l'axe des $y$. Nous partagerons alors l'arc de courbe en un certain nombre de parties \Folio{72}%
pour lesquelles à chaque valeur de $x$ ne correspondra qu'une valeur de $y$. Les extrémités de ces arcs seront les points où la tangente à la courbe est parallèle à $\mathrm{O}y$. Prenons, par exemple, la \emph{fig.} 3. Il y aura sur l'arc $(\alpha\beta)$ un point $\gamma$ où la tangente est parallèle à $\mathrm{O}y$. L'intégrale de $\alpha$ à $\gamma$ se calculera comme plus haut et pareillement celle de $\gamma$ à $\beta$; mais, dans le second cas, la fonction $y=\varphi(x)$ à substituer dans $\mathrm{P}$ ne sera pas la même que dans le premier.

\Para{2.} On définira de même l'intégrale curviligne
\[
\int_{\mathrm{C}} \mathrm{Q}(x,y)\,dy,
\]
prise le long d'un arc C et dans laquelle la variable de sommation est $y$. Elle est la limite de la somme des éléments
\[
\mathrm{Q}(a,\mathrm{A})(y_1-\mathrm{A})+\mathrm{Q}(x_1,y_1)(y_2-y_1)+\cdots+\mathrm{Q}(x_{n-1},y_{n-1})(\mathrm{B}-y_{n-1}),
\]
et les mêmes considérations serviront à la ramener à une intégrale définie.

On peut indiquer pour l'intégrale curviligne une méthode de calcul plus générale dont nous ferons fréquemment usage. Soient
\[
x=f(t),\qquad y=\varphi(t),
\]
les coordonnées d'un point quelconque de la courbe exprimées en fonction d'un paramètre $t$. Ces deux fonctions seront supposées des fonctions continues de $t$; quand $t$ variera de $t_0$ à $t_1$ le point $(x,y)$ décrira l'arc de courbe C. Admettons en outre que les fonctions $f(t)$ et $\varphi(t)$ aient des dérivées $f'(t)$ et $\varphi'(t)$ et que ces dérivées soient des fonctions continues de $t$, sauf peut-être en un nombre limité de valeurs de $t$, pour lesquelles $f'(t)$ et $\varphi'(t)$ pourront passer brusquement d'une valeur finie à une autre valeur finie. Dans ces conditions, si l'on se reporte à ce que nous avons vu relativement au changement de variable dans les intégrales définies (§ 11, Chap. I), et aux discontinuités possibles (§ 7, Chap. I) dans les fonctions que l'on intègre, il est clair que l'intégrale curviligne
\[
\int_{\mathrm{C}} \mathrm{P}\,dx,
\] \Folio{73}%
prise le long de la courbe C, s'exprimera, en prenant $t$ comme variable de sommation, par l'intégrale définie ordinaire
\[
\int_{t_0}^{t_1}\mathrm{P}(f,\varphi)f'(t)\,dt.
\]
En admettant comme possibles les discontinuités indiquées de $f'(t)$ et $\varphi'(t)$, nous pouvons avoir des courbes présentant des points anguleux où la tangente change brusquement de direction; c'est pour avoir plus de généralité dans les courbes employées que nous avons fait cette hypothèse.

Les intégrales curvilignes les plus importantes et dont nous aurons le plus souvent à nous occuper se présentent sous la forme de la somme des deux intégrales précédentes
\[
\int_{\mathrm{C}} \mathrm{P}(x,y)\,dx+\mathrm{Q}(x,y)\,dy.
\]
Si l'on emploie comme précédemment le paramètre $t$, cette intégrale pourra s'écrire
\[
\int_{t_0}^{t_1}\big[\mathrm{P}(f,\varphi)f'+\mathrm{Q}(f,\varphi)\varphi'\big]\,dt.
\]

\Unit{3.II}
\begin{headc}
\textbf{II. --- Condition pour que l'intégrale curviligne $\displaystyle\int \mathrm{P}\,dx+\mathrm{Q}\,dy$\\ ne dépende que de ses limites.}
\end{headc}

\Para{3.} Nous allons nous proposer une question d'une grande importance pour l'Analyse et pour la Physique mathématique. Je suppose que nous avons dans le plan une région \emph{limitée par un seul contour}, et que, dans cette région, les fonctions $\mathrm{P}(x,y)$ et $\mathrm{Q}(x,y)$ soient continues ainsi que leurs dérivées partielles du premier ordre. Il est entendu que le point $(x,y)$ ainsi que les courbes que nous aurons à tracer ne sortiront pas de la région envisagée. Posons-nous le problème suivant:

\emph{Quelle condition devront remplir les fonctions $\mathrm{P}$ et $\mathrm{Q}$ pour que l'intégrale $\displaystyle\int_{\mathrm{A}}^{\mathrm{A}'}\mathrm{P}\,dx+\mathrm{Q}\,dy$ prise le long d'une courbe quelconque tracée entre deux points arbitraires $\mathrm{A}$ et $\mathrm{A}'$ ne dépende\Folio{74}%
 pas du chemin suivi, mais seulement des coordonnées de ces deux points.}

Pour trouver cette condition, nous allons avoir recours à une méthode \emph{d'une extrême généralité} en Mathématiques et qu'on a appelée \emph{la méthode des variations}. Ce ne serait pas le lieu de l'exposer ici en détail. Bornons-nous aux remarques suivantes dont nous aurons à faire usage.

Soit $y=f(x)$ l'équation d'un arc de courbe joignant le point A de coordonnées $(a,b)$ au point A$'$ de coordonnées $(a',b')$. On peut considérer la courbe précédente comme faisant partie d'une famille de courbes dépendant d'un paramètre arbitraire $\alpha$ et passant toutes par les points A et A$'$, la courbe donnée correspondant à la valeur $\alpha_0$ de ce paramètre. Telle est, par exemple, la famille de courbes
\[
\tag{1}
y=f(x)+(\alpha-\alpha_0)(x-a)(x-a')\varphi(x,\alpha),
\]
$\varphi(x,\alpha)$ étant une fonction continue quelconque de $x$ et de $\alpha$. Ceci posé, formons l'intégrale curviligne de A en A$'$ sur l'une quelconque de ces courbes; cette intégrale sera, en général, une fonction de $\alpha$, puisqu'elle variera avec la courbe. Si nous supposons, comme dans le problème proposé, que l'intégrale ne dépende pas du chemin, cette fonction de $\alpha$ devra se réduire à une constante.

Nous allons avoir, dans la suite, à prendre des différentielles par rapport à $x$ et par rapport à $\alpha$: les premières seront représentées par la lettre $d$, et les secondes par $\delta$. La différentielle par rapport à $\alpha$ d'une fonction $\mathrm{S}(x,\alpha)$ est souvent appelée la \emph{variation} de cette fonction. Il est clair que l'on aura $d\,\delta \mathrm{S}=\delta\,d\mathrm{S}$, puisque l'on peut intervertir l'ordre de la différentiation, les deux variables $x$ et $\alpha$ étant indépendantes; l'égalité précédente exprime simplement l'identité
\[
\frac{\partial^2\mathrm{S}}{\partial x\,\partial\alpha}=\frac{\partial^2\mathrm{S}}{\partial\alpha\,\partial x}.
\]
Revenons à l'intégrale
\[
\mathrm{I}=\int_a^{a'}\mathrm{P}\,dx+\mathrm{Q}\,dy,
\]
prise en faisant varier $x$ de $a$ en $a'$, $y$ étant définie par l'équation (1), et calculons sa différentielle par rapport à $\alpha$, c'est-à-dire sa variation $\delta \mathrm{I}$. Sous le signe d'intégration $\mathrm{P}$, $\mathrm{Q}$ et $dy$ sont des fonctions\Folio{75}%
 de $\alpha$, puisque $y$ est fonction de $x$ et $\alpha$. Appliquons la règle de la différentiation sous le signe somme: ce qui nous donne
\[
\delta \mathrm{I}=\int_a^{a'}\delta \mathrm{P}\,dx+\delta \mathrm{Q}\,dy+\mathrm{Q}\,\delta dy.
\]
Or
\[
\delta \mathrm{P}=\frac{\partial \mathrm{P}}{\partial y}\delta y,\qquad
\delta \mathrm{Q}=\frac{\partial \mathrm{Q}}{\partial y}\delta y
\]
et, comme nous l'avons dit,
\[
\delta\,dy=d\,\delta y;
\]
nous pouvons donc écrire
\[
\delta \mathrm{I}=\int_a^{a'}\left(\frac{\partial \mathrm{P}}{\partial y}\,dx+\frac{\partial \mathrm{Q}}{\partial y}\,dy\right)\delta y+\int_a^{a'}\mathrm{Q}\,d\,\delta y.
\]
Intégrons par parties cette dernière intégrale; nous aurons
\[
\int_a^{a'}\mathrm{Q}\,d\,\delta y=(\mathrm{Q}\delta y)_a^{a'}-\int_a^{a'}\left(\frac{\partial \mathrm{Q}}{\partial x}\,dx+\frac{\partial \mathrm{Q}}{\partial y}\,dy\right)\delta y.
\]
Or $\delta y$ est nul pour $x=a$ et pour $x=a'$, puisque toutes les courbes de la famille (1) passent en A et en A$'$. Il reste donc pour $\delta \mathrm{I}$, en remarquant que les termes en $\dfrac{\partial \mathrm{Q}}{\partial y}$ disparaissent d'eux-mêmes,
\[
\delta \mathrm{I}=\int_a^{a'}\left(\frac{\partial \mathrm{P}}{\partial y}-\frac{\partial \mathrm{Q}}{\partial x}\right)\delta y\,dx,
\]
et cette quantité doit être nulle puisque $\mathrm{I}$ ne doit pas dépendre de $\alpha$.

Supposons que, dans l'équation (1), $\varphi$ ne dépende que de $x$. On aura
\[
\delta y=(x-a)(x-a')\varphi(x)\delta\alpha.
\]
Donc la variation de $\delta \mathrm{I}$\Sic{p75a} est, dans ce cas, donnée par la formule
\[
\delta \mathrm{I}=\delta\alpha\int_a^{a'}\left(\frac{\partial \mathrm{P}}{\partial y}-\frac{\partial \mathrm{Q}}{\partial x}\right)\varphi(x)\Sic{p75b}\,dx.
\]
On intègre le long d'une courbe C de la famille (1); sur cette courbe $\dfrac{\partial \mathrm{P}}{\partial y}-\dfrac{\partial \mathrm{Q}}{\partial x}$ doit être nul identiquement: car, s'il en était autrement,\Folio{76}%
 cette différence aurait sur la courbe tantôt un signe, tantôt un autre. Or $\varphi(x)$ est une fonction continue arbitraire qui pourrait être prise de telle sorte que le produit
\[
\left(\frac{\partial \mathrm{P}}{\partial y}-\frac{\partial \mathrm{Q}}{\partial x}\right)\varphi(x)\Sic{p76a}
\]
fût d'un signe invariable, et par conséquent $\delta \mathrm{I}$ ne serait pas nulle. \emph{Nous aurons donc identiquement}
\[
\frac{\partial \mathrm{P}}{\partial y}=\frac{\partial \mathrm{Q}}{\partial x},
\]
sur toute courbe joignant A à A$'$, et par suite pour toute valeur de $(x,y)$.

\Para{4.} Nous avons supposé, dans le calcul qui précède, que la courbe était donnée par une équation de la forme $y=\varphi(x)$. Il est utile de calculer la variation de l'intégrale en supposant que $x$ et $y$ soient des fonctions de $t$, $f(t)$ et $\varphi(t)$, définissant une courbe passant en A et en A$'$, de telle sorte que, pour $t=t_0$, on ait $x=a$, $y=b$ et que, pour $t=t_1$, on ait $x=a'$, $y=b'$.

Prenons, en suivant la même idée que plus haut, une famille de courbes
\[
\begin{aligned}
x&=f(t)+(\alpha-\alpha_0)(t-t_1)(t-t_0)\psi(t,\alpha),\\
y&=\varphi(t)+(\alpha-\alpha_0)(t-t_1)(t-t_0)\chi(t,\alpha).
\end{aligned}
\]
L'intégrale
\[
\mathrm{I}=\int_{t_0}^{t_1}\mathrm{P}\,dx+\mathrm{Q}\,dy
\]
aura pour variation
\[
\delta \mathrm{I}=\int_{t_0}^{t_1}\delta \mathrm{P}\,dx+\delta \mathrm{Q}\,dy+\mathrm{P}\,\delta dx+\mathrm{Q}\,\delta dy;
\]
or ici
\[
\delta \mathrm{P}=\frac{\partial \mathrm{P}}{\partial x}\delta x+\frac{\partial \mathrm{P}}{\partial y}\delta y,\qquad
\delta \mathrm{Q}=\frac{\partial \mathrm{P}}{\partial x}\Sic{p76b}\delta x+\frac{\partial \mathrm{Q}}{\partial y}\delta y.
\]
On intègre par parties, comme précédemment, les deux derniers termes, ce qui donne
\[
\int_{t_0}^{t_1}\mathrm{P}\,\delta dx=\int_{t_0}^{t_1}\mathrm{P}\,d\,\delta x=-\int_{t_0}^{t_1}d\mathrm{P}\,\delta x,
\] \Folio{77}%
et une intégrale de même forme pour le dernier terme. Il vient donc finalement, en remplaçant $d\mathrm{P}$ par
\[
\frac{\partial \mathrm{P}}{\partial x}\,dx+\frac{\partial \mathrm{P}}{\partial y}\,dy,
\]
\[
\delta \mathrm{I}=\int_{t_0}^{t_1}\left(\frac{\partial \mathrm{P}}{\partial x}-\frac{\partial \mathrm{Q}}{\partial y}\right)\Sic{p77a}(\delta y\,dx-\delta x\,dy).
\]
On retrouve ainsi la condition nécessaire, $\dfrac{\partial \mathrm{P}}{\partial x}=\dfrac{\partial \mathrm{Q}}{\partial y}$\Sic{p77a}, pour que cette intégrale ne dépende pas de $\alpha$.

\Para{5.} Nous allons établir maintenant que cette condition est suffisante. Supposons que nous ayons deux courbes passant en A et en A$'$, et soit la première donnée par
\[
x=f(t),\qquad y=\varphi(t),
\]
et la seconde par
\[
x=f_1(t),\qquad y=\varphi_1(t),
\]
les points extrêmes correspondant, pour l'une et l'autre, à $t=t_0$, $t=t_1$.

J'envisage la famille de courbes, avec un paramètre $\alpha$, définie par les équations
\[
\tag{2}
\left\{
\begin{aligned}
x&=f(t)\frac{\alpha-\alpha_2}{\alpha_1-\alpha_2}+f_1(t)\frac{\alpha-\alpha_1}{\alpha_2-\alpha_1},\\
y&=\varphi(t)\frac{\alpha-\alpha_2}{\alpha_1-\alpha_2}+\varphi_1(t)\frac{\alpha-\alpha_1}{\alpha_2-\alpha_1};
\end{aligned}
\right.
\]
$\alpha_1$ et $\alpha_2$ sont deux constantes: pour $\alpha=\alpha_1$ on aura la première courbe, et $\alpha=\alpha_2$ donnera la seconde. Or, en se reportant à l'expression de $\delta \mathrm{I}$, on voit que cette variation est nulle puisque $\dfrac{\partial \mathrm{P}}{\partial x}=\dfrac{\partial \mathrm{Q}}{\partial y}$\Sic{p77a}. Donc $\mathrm{I}$ \emph{ne dépendant pas de $\alpha$ aura la même valeur pour la première et la seconde courbe}: c'est ce que nous voulions établir.

Une remarque est nécessaire. Les courbes représentées par l'équation (2), quand on fera varier $\alpha$ de $\alpha_1$ à $\alpha_2$, se déformeront d'une manière continue en passant de la courbe $(f,\varphi)$ à la courbe $(f_1,\varphi_1)$; elles balayeront donc tout l'espace compris entre ces deux courbes. Il faut donc que dans cet espace les deux fonctions $\mathrm{P}(x,y)$ et $\mathrm{Q}(x,y)$ soient continues ainsi que leurs dérivées du premier ordre; \Folio{78}%
c'est bien ce qui arrivera d'après nos hypothèses, car, l'aire considérée étant limitée par un seul contour, deux courbes, comprises dans cette aire et ayant les mêmes extrémités, pourront se ramener l'une à l'autre sans sortir de cette aire.

\Para{6.} Nous pouvons donner une autre forme aux résultats précédents; mais auparavant donnons une nouvelle définition. On entend par \emph{intégrale le long d'un contour fermé} une intégrale curviligne où le point d'arrivée coïncide avec le point de départ. Si la fonction à intégrer n'est susceptible que d'une seule valeur en tous les points du contour d'intégration considéré, cette intégrale aura évidemment la même valeur quel que soit le point origine. De plus cette intégration peut être effectuée dans un sens ou dans l'autre; nous le préciserons de la manière suivante en nous plaçant au point de vue plus général d'une aire A limitée par une ou plusieurs courbes fermées C, C$'$, C$''$. Ce sera, dans le cas de la \emph{fig.} 4, l'aire intérieure à C et extérieure aux courbes C$'$ et C$''$. Traçons

\figfour
autour d'un point P de cette aire un élément de surface limité par le contour $\gamma$. \emph{Le sens positif} sur ce contour sera tel qu'un mobile en le décrivant se meuve dans le sens de $\mathrm{O}x$ vers $\mathrm{O}y$ par rapport au point P. Supposons maintenant que le point P soit voisin d'une portion quelconque du contour C, C$'$, C$''$ et qu'une partie du périmètre $\gamma$ appartienne à ce contour, un sens déterminé se trouvera alors fixé sur celui-ci, et nous le désignerons encore sous le nom de \emph{sens positif}.

\Folio{79}%
Cela posé, on peut énoncer le théorème suivant:

\emph{L'intégrale $\displaystyle\int \mathrm{P}\,dx+\mathrm{Q}\,dy$, effectuée le long de tout contour fermé limitant une aire en chaque point de laquelle les fonctions P et Q sont continues et satisfont à la relation $\dfrac{\partial \mathrm{P}}{\partial y}=\dfrac{\partial \mathrm{Q}}{\partial x}$, est nulle.}

La démonstration de ce théorème est immédiate: il suffit de prendre deux points A et B sur le contour (\emph{fig.} 5); l'intégrale le long de l'arc $\widehat{\mathrm{ACB}}$ sera égale à l'intégrale prise le long de l'arc $\widehat{\mathrm{A}\mathrm{C}'\mathrm{B}}$
\[
\int_{\mathrm{ACB}}\mathrm{P}\,dx+\mathrm{Q}\,dy=\int_{\mathrm{A}\mathrm{C}'\mathrm{B}}\mathrm{P}\,dx+\mathrm{Q}\,dy.
\]
Donc on aura
\[
\int \mathrm{P}\,dx+\mathrm{Q}\,dy=0,
\]
en prenant l'intégrale le long de ACBC'A, puisque une intégrale curviligne change de signe quand on parcourt en sens inverse l'arc d'intégration.

\figfive

\Para{7.} Il a été supposé, dans ce qui précède, que l'aire où restait le point $(x,y)$ et où les fonctions P et Q étaient continues, ainsi que leurs dérivées du premier ordre, était limitée par un seul contour. D'intéressantes conséquences résultent encore du théorème établi, dans le cas où l'aire est limitée par un nombre quelconque de contours. D'abord il est manifeste que l'intégrale prise le long d'un contour fermé sera certainement nulle quand ce contour pourra être ramené à un point par une déformation continue sans traverser le contour de l'aire. Si maintenant nous considérons une courbe fermée quelconque tracée dans le contour (\emph{fig.} 6), \Folio{80}%
par exemple la courbe $\Gamma$ dans l'aire A limitée par les courbes C, C$'$ et C$''$, en général l'intégrale prise le long de $\Gamma$ ne sera pas nulle; mais envisageons une seconde courbe $\Gamma'$ qui puisse se ramener à $\Gamma$ par une déformation continue sans traverser aucune des courbes C;

\figsix
\emph{les intégrales prises le long de $\Gamma$ et de $\Gamma'$ dans le même sens, le sens positif par exemple, seront égales}, si on a dans l'aire A, comme nous le supposons, la relation
\[
\tag{3}
\frac{\partial \mathrm{P}}{\partial y}=\frac{\partial \mathrm{Q}}{\partial x}
\]
et si les fonctions P et Q, ainsi que leurs dérivées du premier ordre, sont continues. Cela résulte de ce que la variation de l'intégrale est nulle quand on passe de $\Gamma'$ à $\Gamma$ par une déformation continue.

Dans certains cas la déformation pourra être faite de telle sorte que le nouveau contour se compose de deux ou plusieurs parties distinctes. Ainsi (\emph{fig.} 7) l'intégrale prise le long d'un contour $\Gamma$

\figseven
enveloppant les deux courbes limites C$'$ et C$''$ sera égale à la somme des intégrales curvilignes prises le long des contours $\Gamma'$ et $\Gamma''$ qui enveloppent respectivement C$'$ et C$''$.

\Folio{81}%
On peut en effet déformer $\Gamma$ de manière à le réduire au contour $\Gamma'mn\Gamma''nm$; il faut ici considérer $mn$ comme une ligne ayant deux bords. Les intégrales prises le long de $mn$ et de $nm$ se détruisent évidemment.

\Unit{3.III}
\begin{headc}
\textbf{III. --- De l'intégrale curviligne considérée comme fonction\\
de sa limite supérieure.}
\end{headc}

\Para{8.} Pour fixer les idées, prenons un contour simple à l'intérieur duquel les fonctions P et Q et leurs dérivées partielles sont continues et satisfont à la condition (3).

L'intégrale
\[
\int_{(a,b)}^{(x,y)} \mathrm{P}\,dx+\mathrm{Q}\,dy,
\]
prise d'un point $(a,b)$ à un point variable $(x,y)$, ne dépendant pas du chemin suivi, peut être regardée comme une fonction $u$ de $x$ et $y$. Cherchons ses dérivées par rapport à $x$ et $y$. Laissant d'abord $y$ constant, nous faisons varier $x$ de $\Delta x$, et nous aurons ainsi
\[
u(x+\Delta x,y)-u(x,y)=\int_{(x,y)}^{(x+\Delta x,y)} \mathrm{P}\,dx+\mathrm{Q}\,dy;
\]
car on peut supposer qu'on va du point $(a,b)$ au point $(x+\Delta x,y)$ en suivant d'abord le même chemin que pour aller en $(x,y)$; Puis,\Sic{p81a} pour aller du point $(x,y)$ au point $(x+\Delta x,y)$, on peut suivre le chemin rectiligne: alors l'intégrale se réduit à
\[
\int_x^{x+\Delta x} \mathrm{P}(x,y)\,dx=\Delta x.\mathrm{P}(x+\theta\Delta x,y),\qquad (0<\theta<1).
\]
Nous aurons donc
\[
\frac{u(x+\Delta x,y)-u(x,y)}{\Delta x}=\mathrm{P}(x+\theta\Delta x,y),
\]
d'où se conclut
\[
\frac{\partial u}{\partial x}=\mathrm{P}(x,y),
\]
et par un raisonnement analogue
\[
\frac{\partial u}{\partial y}=\mathrm{Q}(x,y).
\]
Ainsi la fonction $u(x,y)$ a pour dérivées partielles P et Q.

\Folio{82}%
Il est d'ailleurs évident que si l'on a une fonction $u(x,y)$ ayant des dérivées partielles P et Q, on aura
\[
\frac{\partial \mathrm{P}}{\partial y}=\frac{\partial \mathrm{Q}}{\partial x},
\]
ce qui résulte des identités
\[
\frac{\partial^2u}{\partial x\,\partial y}=\frac{\partial \mathrm{Q}}{\partial x},\qquad
\frac{\partial^2u}{\partial y\,\partial x}=\frac{\partial \mathrm{P}}{\partial y}.
\]

\Para{9.} Étant données deux fonctions $\mathrm{P}(x,y)$ et $\mathrm{Q}(x,y)$ satisfaisant à la relation précédente, on peut, d'une manière plus élémentaire, rechercher la fonction $u(x,y)$ ayant ces deux fonctions pour dérivées partielles du premier ordre. De la relation
\[
\frac{\partial u}{\partial x}=\mathrm{P}(x,y),
\]
on déduit, en intégrant par rapport à $x$ et considérant $y$ comme un paramètre arbitraire,
\[
u=\int_{x_0}^{x}\mathrm{P}(x,y)\,dx+\varphi(y),
\]
$\varphi(y)$ étant une fonction arbitraire de $y$.

Peut-on choisir $\varphi(y)$ de manière que $\frac{\partial u}{\partial y}=\mathrm{Q}$? On doit avoir
\[
\mathrm{Q}(x,y)=\int_{x_0}^{x}\frac{\partial \mathrm{P}}{\partial y}\,dx+\varphi'(y),
\]
ou, en remplaçant $\frac{\partial \mathrm{P}}{\partial y}$ par $\frac{\partial \mathrm{Q}}{\partial x}$ et intégrant,
\[
\mathrm{Q}(x,y)=\mathrm{Q}(x,y)-\mathrm{Q}(x_0,y)+\varphi'(y);
\]
donc
\[
\varphi(y)=\int_{y_0}^{y} \mathrm{Q}(x_0,y)\,dy,
\]
et il vient finalement
\[
u=\int_{x_0}^{x}\mathrm{P}(x,y)\,dx+\int_{y_0}^{y}\mathrm{Q}(x_0,y)\,dy.
\]

\Folio{83}%
Remarquons que l'intégrale curviligne
\[
\int_{(x_0,y_0)}^{(x,y)} \mathrm{P}\,dx+\mathrm{Q}\,dy
\]
pouvait nous conduire à la même forme de $u$. Prenons en effet, pour contour d'intégration, les deux portions de droite obtenues en menant respectivement par $(x_0,y_0)$ et par $(x,y)$ des parallèles à $\mathrm{O}y$ et $\mathrm{O}x$: l'intégrale sur la parallèle à $\mathrm{O}y$ se réduira à
\[
\int_{y_0}^{y} \mathrm{Q}(x_0,y)\,dy,
\]
et l'intégrale sur la parallèle à $\mathrm{O}x$ à
\[
\int_{x_0}^{x} \mathrm{P}(x,y)\,dx.
\]
La somme de ces deux intégrales fournit bien la valeur trouvée plus haut pour $u$.

\Unit{3.IV}
\begin{headc}
\textbf{IV. --- Exemples d'intégrales effectuées le long d'un contour fermé.\\
Racines communes à deux équations.}
\end{headc}

\Para{10.} Nous avons dit que l'intégrale effectuée le long d'un contour fermé n'était pas nécessairement nulle; prenons par exemple l'intégrale
\[
\frac{1}{2\pi}\int \frac{x\,dy-y\,dx}{x^2+y^2}.
\]
La condition d'intégrabilité est satisfaite. Cherchons la valeur de l'intégrale prise le long d'un cercle ayant l'origine pour centre, et dans le sens positif par exemple.

Nous aurons, R désignant le rayon du cercle et $\theta$ l'angle polaire,
\[
x=\mathrm{R}\cos\theta,\qquad y=\mathrm{R}\sin\theta;
\]
et par suite
\[
x\,dy-y\,dx=\mathrm{R}^2\,d\theta.
\]
L'intégrale se réduira donc à
\[
\frac{1}{2\pi}\int_0^{2\pi}d\theta=1.
\]

\Folio{84}%
L'intégrale prise le long de ce cercle, et plus généralement le long de toute courbe fermée tournant une fois autour de l'origine, sera égale à \emph{un}.

\Para{11.} L'intégrale précédente pouvait s'écrire
\[
\frac{1}{2\pi}\int d\arctang\frac{y}{x};
\]
prenons maintenant l'intégrale
\[
\mathrm{I}=\frac{1}{2\pi}\int d\left(\arctang\frac{\mathrm{F}_2}{\mathrm{F}_1}\right),
\]
$\mathrm{F}_2$ et $\mathrm{F}_1$ étant des polynômes en $x$ et $y$, ou même plus généralement des fonctions de $x$ et $y$ développables, dans le voisinage de toute valeur $(x_0,y_0)$ de $x$ et $y$, en série ordonnée suivant les puissances croissantes de $x-x_0$ et $y-y_0$. Cette intégrale peut s'écrire
\[
\mathrm{I}=\frac{1}{2\pi}\int\frac{\mathrm{F}_1\,d\mathrm{F}_2-\mathrm{F}_2\,d\mathrm{F}_1}{\mathrm{F}_1^2+\mathrm{F}_2^2},
\]
ou encore
\[
\tag{4}
\mathrm{I}=\frac{1}{2\pi}\int \mathrm{P}\,dx+\mathrm{Q}\,dy,
\]
en désignant par P et Q les expressions
\[
\mathrm{P}=\frac{\mathrm{F}_1\dfrac{\partial \mathrm{F}_2}{\partial x}-\mathrm{F}_2\dfrac{\partial \mathrm{F}_1}{\partial x}}{\mathrm{F}_1^2+\mathrm{F}_2^2},\qquad
\mathrm{Q}=\frac{\mathrm{F}_1\dfrac{\partial \mathrm{F}_2}{\partial y}-\mathrm{F}_2\dfrac{\partial \mathrm{F}_1}{\partial y}}{\mathrm{F}_1^2+\mathrm{F}_2^2},
\]
qui satisfont évidemment à $\dfrac{\partial \mathrm{P}}{\partial y}=\dfrac{\partial \mathrm{Q}}{\partial x}$.

Considérons maintenant un contour fermé quelconque C, pour aucun point duquel les deux fonctions $\mathrm{F}_1$ et $\mathrm{F}_2$ ne s'annulent simultanément. L'intégrale (4), prise le long de ce contour dans le sens positif, a une signification remarquable que nous nous proposons d'obtenir. Tout d'abord s'il n'y a, à l'intérieur du contour, aucune racine commune aux deux équations
\[
\mathrm{F}_1(x,y)=0,
\]
\[
\mathrm{F}_2(x,y)=0,
\] \Folio{85}%
l'intégrale sera nulle d'après le théorème fondamental (§ 6). Mais supposons qu'il y ait une ou plusieurs racines communes à ces deux équations: autour de chacune de ces racines nous pouvons décrire un contour et l'intégrale prise le long du contour initial sera égale à la somme des intégrales prises le long de chacun de ces contours.

Cherchons la valeur de l'une quelconque d'entre elles, qu'un déplacement d'axes permet de placer à l'origine.

Nous aurons dans le voisinage de $x=0$, $y=0$
\[
\begin{aligned}
\mathrm{F}_1(x,y)&=a_1x+b_1y+\cdots,\\
\mathrm{F}_2(x,y)&=a_2x+b_2y+\cdots,
\end{aligned}
\]
les termes non écrits étant de degré supérieur au premier: nous nous bornons essentiellement au cas où $a_1b_2-a_2b_1$ n'est pas nul, c'est-à-dire à celui où le point $(x=0,y=0)$ est un point simple de rencontre pour les courbes $\mathrm{F}_1=0$, $\mathrm{F}_2=0$.

Je dis que l'intégrale ne changera pas de valeur si nous réduisons $\mathrm{F}_1$ et $\mathrm{F}_2$ à ses termes du premier degré. En effet concevons qu'on intègre le long d'un cercle de rayon $\rho$ ayant l'origine pour centre, nous aurons dans l'intégrale I un terme indépendant de $\rho$, et une partie devenant infiniment petite avec $\rho$. Le terme indépendant de $\rho$ n'est autre que l'intégrale I, où $\mathrm{F}_1$ et $\mathrm{F}_2$ sont remplacées par
\[
a_1x+b_1y \qquad \text{et}\qquad a_2x+b_2y;
\]
la seconde partie doit disparaître, puisque l'intégrale ne dépend pas de $\rho$, et nous avons
\[
\mathrm{I}=\frac{\mathrm{D}}{2\pi}\int\frac{x\,dy-y\,dx}{[(a_1x+b_1y)^2+(a_2x+b_2y)^2]},
\]
en posant
\[
\mathrm{D}=a_1b_2-a_2b_1.
\]
Pour effectuer rapidement le calcul de cette intégrale, prenons comme nouveau contour d'intégration l'ellipse représentée par l'équation
\[
(a_1x+b_1y)^2+(a_2x+b_2y)^2=1,
\]
supposée parcourue dans le sens positif.

\Folio{86}%
L'intégrale se réduit alors à
\[
\mathrm{I}=\frac{\mathrm{D}}{2\pi}\int x\,dy-y\,dx.
\]
Mais si nous nous servons des coordonnées polaires $\rho$ et $\theta$, de telle sorte que
\[
x=\rho\cos\theta,\qquad y=\rho\sin\theta,
\]
on aura
\[
x\,dy-y\,dx=\rho^2\,d\theta;
\]
donc
\[
\mathrm{I}=\frac{\mathrm{D}}{2\pi}\int_0^{2\pi}\rho^2\,d\theta.
\]

La signification géométrique de l'intégrale essentiellement positive, qui figure dans le second membre, est facile à trouver; c'est le double de l'aire de notre ellipse. Or celle-ci a pour aire, comme on le trouve aisément,
\[
\frac{\pi}{|\mathrm{D}|},
\]
en désignant par $|\mathrm{D}|$ la valeur absolue de D. Nous avons donc
\[
\mathrm{I}=\frac{\mathrm{D}}{|\mathrm{D}|},
\]
et par suite $\mathrm{I}=\pm1$, suivant que D est positif ou négatif.

Quant à D ce n'est autre chose que la valeur du déterminant fonctionnel
\[
\begin{vmatrix}
\dfrac{\partial \mathrm{F}_1}{\partial x} & \dfrac{\partial \mathrm{F}_1}{\partial y}\\\noalign{\vskip 5pt}
\dfrac{\partial \mathrm{F}_2}{\partial x} & \dfrac{\partial \mathrm{F}_2}{\partial y}
\end{vmatrix},
\]
quand on substitue à $x$ et $y$ les coordonnées du point racine considéré. Chaque racine pour laquelle ce déterminant est positif donne donc $+1$ dans l'intégrale et $-1$ si ce déterminant est négatif. Nous pouvons donc énoncer le théorème suivant:

\emph{L'intégrale}
\[
\mathrm{I}=\frac{1}{2\pi}\int\frac{\mathrm{F}_1\,d\mathrm{F}_2-\mathrm{F}_2\,d\mathrm{F}_1}{\mathrm{F}_1^2+\mathrm{F}_2^2},
\]
\emph{prise le long d'un contour fermé dans le sens positif, est égale \Folio{87}%
à l'excès du nombre des racines du système d'équations}
\[
\mathrm{F}_1(x,y)=0,\qquad \mathrm{F}_2(x,y)=0,
\]
\emph{pour lesquelles le déterminant fonctionnel $\dfrac{\partial \mathrm{F}_1}{\partial x}\dfrac{\partial \mathrm{F}_2}{\partial y}-\dfrac{\partial \mathrm{F}_1}{\partial y}\dfrac{\partial \mathrm{F}_2}{\partial x}$ est positif, sur le nombre des racines pour lesquelles ce déterminant est négatif.}

On voit l'importance du signe du déterminant fonctionnel: on ne connaît pas, du moins en général, de formule donnant pour les deux équations précédentes le nombre des racines contenues dans un contour; mais si, quels que soient $x$ et $y$, le déterminant fonctionnel a un signe invariable, l'énoncé précédent permettra de trouver le nombre des racines. Prenons, en particulier, un polynôme $f(z)$ à coefficients quelconques; si on pose $z=x+iy$, on aura
\[
f(z)=\mathrm{F}_1(x,y)+i\mathrm{F}_2(x,y),
\]
$\mathrm{F}_1$ et $\mathrm{F}_2$ étant deux polynômes en $x$ et $y$. Or en différentiant, par rapport à $x$ et à $y$, l'identité précédente, on trouve
\[
f'(x+iy)=\frac{\partial \mathrm{F}_1}{\partial x}+i\frac{\partial \mathrm{F}_2}{\partial x},
\]
\[
if'(x+iy)=\frac{\partial \mathrm{F}_1}{\partial y}+i\frac{\partial \mathrm{F}_2}{\partial y},
\]
et par suite
\[
\frac{\partial \mathrm{F}_1}{\partial x}=\frac{\partial \mathrm{F}_2}{\partial y},\qquad
\frac{\partial \mathrm{F}_1}{\partial y}=-\frac{\partial \mathrm{F}_2}{\partial x}.
\]
Le déterminant fonctionnel de $\mathrm{F}_1$ et $\mathrm{F}_2$ se réduit à
\[
\left(\frac{\partial \mathrm{F}_1}{\partial x}\right)^2+
\left(\frac{\partial \mathrm{F}_1}{\partial y}\right)^2,
\]
et est positif; par suite l'intégrale I donnera le nombre des racines contenues dans un contour fermé. Nous retombons ainsi sur un important théorème dû à Cauchy, que nous aurons à étudier d'une manière plus complète dans la théorie des fonctions.

\ornament

\clearpage
\Unit{c4}
\Folio{88}%
\ChapHead{CHAPITRE IV.}{DES INTÉGRALES DOUBLES.}

\Unit{4.I}
\begin{headc}
\textbf{I. --- Définition des intégrales doubles.}
\end{headc}

\Para{1.} Nous allons donner à la notion d'intégrale une nouvelle extension qui, en partant toujours de la même idée fondamentale, nous conduira à la notion de \emph{l'intégrale double}. Soit $f(x,y)$ une fonction de deux variables $x$ et $y$; faisons varier $x$ entre $x_0$ et $\mathrm{X}$, et $y$ entre $y_0$ et $\mathrm{Y}$. On supposera que $f(x,y)$ reste continue pour toutes ces valeurs de $x$ et $y$. Pour passer d'une sommation simple à une sommation double, il est naturel de partager les intervalles $(x_0,\mathrm{X})$ et $(y_0,\mathrm{Y})$ comme nous l'avons déjà fait; on aura ainsi les suites
\[
\begin{aligned}
x_0,\quad x_1,\quad x_2,\quad \ldots,\quad x_{n-1}\Sic{p88a}\mathrm{X},\\
y_0,\quad y_1,\quad y_2,\quad \ldots,\quad y_{p-1}\Sic{p88a}\mathrm{Y},
\end{aligned}
\]
et on considérera la somme double
\[
\tag{1}
\mathrm{S}=\sum_{i=0}^{i=n-1}\sum_{k=0}^{k=p-1}f(x_i,y_k)(x_{i+1}-x_i)(y_{k+1}-y_k),
\]
en l'étendant à toutes les valeurs de $i$ et de $k$ respectivement de $0$ à $n-1$ et de $0$ à $p-1$. Nous allons démontrer que, $x_0$ et $\mathrm{X}$ ainsi que $y_0$ et $\mathrm{Y}$ restant fixes, \emph{si tous les intervalles $x_{i+1}-x_i$ et $y_{k+1}-y_k$ tendent vers zéro suivant une loi quelconque à mesure que leur nombre augmente indéfiniment, l'expression précédente a une limite déterminée}.

Une représentation géométrique facilitera le langage (\emph{fig.}~8)~: prenant deux axes de coordonnées rectangulaires, nous menons les
\Folio{89}%
droites $x=x_0$, $x=\mathrm{X}$ et $y=y_0$, $y=\mathrm{Y}$ qui forment un rectangle $\mathrm{MNPQ}$ (on suppose $x_0<\mathrm{X}$ et $y_0<\mathrm{Y}$). Ce rectangle sera divisé par les droites correspondant aux subdivisions $x_1$, $x_2$, $\ldots$, $x_{n-1}$, et $y_1$, $y_2$, $\ldots$, $y_{p-1}$ en un réseau de rectangles plus petits.
\begin{center}
{\small Fig. 8.}\par\nobreak\vspace{0.15em}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.46pt] (-0.55,0)--(5.58,0);
  \draw[line width=0.46pt] (0,-0.56)--(0,4.14);
  \foreach \x in {1.08,3.98}{\draw[line width=0.43pt] (\x,0)--(\x,4.14);}
  \foreach \x in {2.24,2.63}{\draw[line width=0.43pt] (\x,0)--(\x,3.08);}
  \foreach \y in {0.96,1.90,2.24,3.08}{\draw[line width=0.43pt] (0,\y)--(3.98,\y);}
  \node[below left,inner sep=2pt] at (0,0) {$\mathrm{O}$};
  \node[below] at (5.46,0) {$x$};
  \node[left] at (0,4.08) {$y$};
  \node[below] at (1.08,0) {$x_0$};
  \node[below left,inner sep=1.6pt] at (2.31,0) {$x_i$};
  \node[below right,inner sep=1.6pt] at (2.55,0) {$x_{i+1}$};
  \node[below] at (3.98,0) {$\mathrm{X}$};
  \node[left] at (0,0.96) {$y_0$};
  \node[left] at (0,1.90) {$y_k$};
  \node[left] at (0,2.24) {$y_{k+1}$};
  \node[left] at (0,3.08) {$\mathrm{Y}$};
  \node[below left,inner sep=1.6pt] at (1.08,0.96) {$\mathrm{M}$};
  \node[right,inner sep=1.6pt] at (3.98,0.96) {$\mathrm{N}$};
  \node[right,inner sep=1.6pt] at (3.98,3.08) {$\mathrm{P}$};
  \node[above left,inner sep=1.6pt] at (1.08,3.08) {$\mathrm{Q}$};
  \node[below left,inner sep=1.6pt] at (2.24,1.90) {$\alpha$};
  \node[below right,inner sep=1.6pt] at (2.63,1.90) {$\beta$};
  \node[above left,inner sep=1.6pt] at (2.24,2.24) {$\gamma$};
  \node[above right,inner sep=1.6pt] at (2.63,2.24) {$\delta$};
\end{tikzpicture}
\end{center}
Soit le point $\alpha$ de coordonnées $(x_i,y_k)$; j'appellerai rectangle correspondant à ce point, le rectangle ayant ce sommet et ayant pour côtés $x_{i+1}-x_i$ et $y_{k+1}-y_k$. Pour former la somme $\mathrm{S}$, on envisage donc tous les points $(x_i,y_k)$, on prend la valeur de la fonction en ce point, on la multiplie par l'aire du rectangle correspondant, et on fait la sommation.

\Para{2.} Pour démontrer le théorème annoncé, nous devons établir un lemme analogue à celui qui nous a servi dans la théorie de l'intégrale simple. Rappelons d'abord la définition de la continuité d'une fonction $f(x,y)$ de deux variables. Une telle fonction est continue dans le voisinage d'un point $(a,b)$, si, étant donné un nombre positif $\varepsilon$ aussi petit qu'on veut, on peut déterminer une quantité positive $\delta$, telle qu'on ait
\[
\lvert f(x',y')-f(x,y)\rvert<\varepsilon
\]
pour tout point $(x',y')$ dont les coordonnées satisfont aux inégalités
\[
\lvert x'-x\rvert<\delta,\qquad \lvert y'-y\rvert<\delta.
\]

Ceci posé, dans l'hypothèse où la fonction $f(x,y)$ est continue dans le rectangle indiqué, on pourra énoncer le lemme suivant~: \emph{Étant donné un nombre $\varepsilon$ aussi petit qu'on voudra, on peut
\Folio{90}%
trouver une quantité $\delta$ telle qu'à l'intérieur de tout rectangle, de côtés parallèles aux axes, compris dans le rectangle $\mathrm{MNPQ}$ et ayant ses côtés moindres que $\delta$, l'oscillation de la fonction $f(x,y)$ soit moindre que $\varepsilon$.}

Nous entendons encore par oscillation de la fonction dans une aire la différence entre le maximum et le minimum de la fonction dans cette aire. Ce lemme est une conséquence immédiate de la continuité de la fonction $f(x,y)$ à l'intérieur du rectangle; on le démontrera en raisonnant comme au §~2, Chap.~I. Partageons $\mathrm{MN}$ et $\mathrm{MQ}$ en un certain nombre de parties égales, puis de la même manière chacune de ces parties et ainsi de suite. On décomposera ainsi le rectangle $\mathrm{MNPQ}$ en un réseau de rectangles égaux de plus en plus petits; il arrivera un moment où l'oscillation de la fonction dans chacun de ces rectangles sera inférieure à $\dfrac{\varepsilon}{2}$. Si, en effet, il en était autrement, on aurait nécessairement un premier rectangle dans lequel l'oscillation serait supérieure à $\dfrac{\varepsilon}{2}$, puis dans celui-ci un second, et ainsi de suite. Ces rectangles sont compris les uns dans les autres et leurs dimensions tendent vers zéro; ils ont donc nécessairement un point pour limite. A l'intérieur d'un rectangle de dimensions aussi petites qu'on voudra autour de ce point limite, l'oscillation de la fonction serait supérieure à $\dfrac{\varepsilon}{2}$, ce qui est en contradiction avec l'hypothèse de la continuité de la fonction. Raisonnant alors comme dans le cas d'une fonction d'une variable, on voit qu'il suffit de prendre pour $\delta$ la plus petite des dimensions des rectangles, quand l'oscillation dans tous ces rectangles est devenue inférieure à $\dfrac{\varepsilon}{2}$.

\Para{3.} Nous pouvons aborder la démonstration de l'existence de la limite. Prenons d'abord une loi particulière de subdivision, pour laquelle on passera d'un mode de subdivision au suivant en conservant toujours les lignes de subdivision précédentes. Dans ces conditions, désignons par $\mathrm{M}_{i,k}$ le maximum de la fonction $f$ dans le rectangle correspondant au point $(x_i,y_k)$, et formons la somme
\[
\tag{2}
\sum\sum\mathrm{M}_{i,k}(x_{i+1}-x_i)(y_{k+1}-y_k).
\]

\Folio{91}%
Cette somme aura certainement une limite quand les rectangles tendront vers zéro en suivant la loi indiquée. En effet, elle ne peut que diminuer quand on passe d'un mode de subdivision au suivant, et, d'autre part, elle reste supérieure à
\[
m(\mathrm{X}-x_0)(\mathrm{Y}-y_0),
\]
en désignant par $m$ le minimum de $f(x,y)$ dans le rectangle $\mathrm{MNPQ}$. Soit donc $\mu$ la limite de l'expression (2). Revenons à la somme $\mathrm{S}$~: elle aura dans les mêmes conditions la même limite. En effet, on peut prendre un mode de subdivision assez loin dans la suite, pour que, dans tout rectangle $(i,k)$, on ait
\[
\lvert\mathrm{M}_{i,k}-f(x_i,y_k)\rvert<\varepsilon:
\]
il suffira que les côtés de tous les rectangles soient inférieurs à $\delta$ (d'après le lemme). Les sommes (1) et (2) différeront alors de moins de
\[
\varepsilon\sum\sum(x_{i+1}-x_i)(y_{k+1}-y_k)
\quad\text{ou}\quad \varepsilon(\mathrm{X}-x_0)(\mathrm{Y}-y_0);
\]
et, comme $\varepsilon$ est aussi petit que l'on veut, il en résulte que $\mathrm{S}$ a $\mu$ pour limite.

\Para{4.} Il nous faut maintenant démontrer qu'il y aura toujours une limite égale à $\mu$, quelle que soit la loi de subdivision adoptée. Nous allons comparer, à cet effet, la somme $\mathrm{S}$ correspondant à un mode de subdivision $(x,y)$ pris dans la loi précédemment étudiée, avec la somme $\mathrm{S}'$ correspondant à un mode quelconque de subdivision que nous désignerons par $(z,t)$. Nous donnant à l'avance un nombre $\varepsilon$ aussi petit qu'on voudra, prenons un mode de subdivision $(x,y)$ assez loin dans la série pour que chacun des intervalles $x_{i+1}-x_i$ et $y_{k+1}-y_k$ soit moindre que $\delta$; supposons d'autre part les intervalles $(z,t)$ assez petits pour qu'entre deux $x$ et entre deux $y$ consécutifs il y ait au moins un $z$ et un $t$. Au rectangle $(i,k)$ correspond dans la somme $\mathrm{S}$ le terme
\[
f(x_i,y_k)(x_{i+1}-x_i)(y_{k+1}-y_k).
\]

Écrivons, d'autre part, la somme $\mathrm{S}'$ en décomposant chaque rectangle $(z,t)$ empiétant sur plusieurs rectangles $(x,y)$, en une
\Folio{92}%
somme de rectangles contenus chacun tout entier dans un seul de ces rectangles. Nous pouvons alors comparer la part de la somme $\mathrm{S}'$ provenant du rectangle $(i,k)$, à la part de la somme $\mathrm{S}$ provenant du même rectangle. Comme la valeur de la fonction $f$ à associer à chacun des rectangles partiels formant le rectangle $(i,k)$ est la valeur de cette fonction pour un point situé dans un rectangle $(x,y)$ limitrophe du point $(i,k)$, il s'ensuit que cette valeur différera de $f(x_i,y_k)$ de moins de $\varepsilon$; par suite, la différence des deux parts considérées de $\mathrm{S}$ et $\mathrm{S}'$ sera moindre que $\varepsilon$ multipliée par la somme des aires des rectangles partiels, c'est-à-dire
\[
\varepsilon(x_{i+1}-x_i)(y_{k+1}-y_k).
\]

Nous en concluons que
\[
\lvert\mathrm{S}'-\mathrm{S}\rvert<\varepsilon(\mathrm{X}-x_0)(\mathrm{Y}-y_0).
\]

Or $\mathrm{S}$ a $\mu$ pour limite; il résulte de l'inégalité précédente que $\mathrm{S}'$ aura la même limite, comme nous voulions l'établir. On représente cette limite par le symbole
\[
\iint f(x,y)\,dx\,dy;
\]
il rappelle que cette limite est la somme des éléments $f(x,y)\,dx\,dy$, où les deux accroissements $dx$ et $dy$ sont positifs, et on dit que cette intégrale double est étendue à l'aire du rectangle $\mathrm{MNPQ}$.

\Para{5.} Le calcul de cette intégrale peut être fait en effectuant successivement la recherche de deux intégrales définies. En effet, écrivons la somme
\[
\sum\sum f(x_i,y_k)(x_{i+1}-x_i)(y_{k+1}-y_k)
\]
sous la forme
\[
\sum_k\left[(y_{k+1}-y_k)\sum_i f(x_i,y_k)(x_{i+1}-x_i)\right],
\]
et faisons tendre tous les intervalles $(x_{i+1}-x_i)$ vers zéro en laissant d'abord les $y$ constants. La somme dans la parenthèse deviendra
\[
\int_{x_0}^{\mathrm{X}} f(x,y_k)\,dx,
\]
\Folio{93}%
et, en substituant et faisant tendre les intervalles $(y_{k+1}-y_k)$ vers zéro, nous aurons enfin
\[
\int_{y_0}^{\mathrm{Y}}dy\int_{x_0}^{\mathrm{X}} f(x,y)\,dx.
\]

En effectuant la première intégration $\displaystyle\int_{x_0}^{\mathrm{X}}f(x,y)\,dx$, on regarde $y$ comme un simple paramètre~: le résultat est une fonction de $y$, qui, multipliée par $dy$, est intégrée entre $y_0$ et $\mathrm{Y}$. On aurait pu faire les intégrations dans l'ordre inverse, et le résultat eût été
\[
\int_{x_0}^{\mathrm{X}}dx\int_{y_0}^{\mathrm{Y}} f(x,y)\,dy,
\]
qui doit avoir la même valeur, puisque la loi suivant laquelle les intervalles tendent vers zéro est indifférente. On n'oubliera pas que les quatre lettres $x_0$, $\mathrm{X}$, $y_0$, $\mathrm{Y}$ représentent ici des constantes.

\Para{6.} Telle est la première généralisation de l'intégrale définie qui s'offrait immédiatement; la forme géométrique que l'on donne à cette notion, en parlant d'intégrale double étendue à l'aire d'un rectangle, inspire une généralisation plus étendue. Prenons en effet, au lieu de l'aire d'un rectangle, une aire plane quelconque limitée par une courbe $\mathrm{C}$ (\emph{fig.}~9), et traçons dans le plan une succession de parallèles à $\mathrm{O}x$ et à $\mathrm{O}y$.
\begin{center}
{\small Fig. 9.}\par\nobreak\vspace{0.15em}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.46pt] (0,0)--(5.85,0);
  \draw[line width=0.46pt] (0,0)--(0,4.58);
  \node[below left,inner sep=1.6pt] at (0,0) {$\mathrm{O}$};
  \node[below] at (5.78,0) {$x$};
  \node[left] at (0,4.48) {$y$};
  \draw[line width=0.43pt] (1.77,0)--(1.77,4.29);
  \draw[line width=0.43pt] (2.25,0)--(2.25,4.42);
  \draw[line width=0.43pt] (2.78,0)--(2.78,4.59);
  \draw[line width=0.43pt] (3.49,0)--(3.49,4.65);
  \draw[line width=0.43pt] (0.50,0.70)--(4.46,0.70);
  \draw[line width=0.43pt] (0.53,1.19)--(4.59,1.19);
  \draw[line width=0.43pt] (0.40,1.84)--(4.74,1.84);
  \draw[line width=0.43pt] (0.40,2.25)--(4.88,2.25);
  \draw[line width=0.62pt] (1.02,2.11)
    .. controls (1.02,3.20) and (2.44,4.12)..(3.49,4.16)
    .. controls (4.38,4.16) and (4.82,3.57)..(4.44,2.52)
    .. controls (4.13,1.68) and (2.94,1.00)..(2.25,0.96)
    .. controls (1.46,0.96) and (1.02,1.47)..cycle;
  \node at (1.26,3.16) {$(\mathrm{C})$};
  \node[above left,inner sep=1.5pt] at (2.78,1.19) {$m$};
  \node[above right,inner sep=1.5pt] at (3.49,1.19) {$n$};
  \node[above left,inner sep=1.5pt] at (2.78,1.84) {$p$};
  \node[above right,inner sep=1.5pt] at (3.49,1.84) {$q$};
\end{tikzpicture}
\end{center}
Nous rangeons encore, par ordre croissant de grandeurs, la succession des abscisses des
\Folio{94}%
parallèles à $\mathrm{O}y$, et des ordonnées des parallèles à $\mathrm{O}x$. Nous aurons ainsi un réseau de rectangles~: le rectangle $(i,k)$ sera, comme plus haut, celui qui correspond au point $(x_i,y_k)$ et qui aura pour côtés $x_{i+1}-x_i$ et $y_{k+1}-y_k$. Formons la somme
\[
\tag{3}
\sum\sum f(x_i,y_k)(x_{i+1}-x_i)(y_{k+1}-y_k),
\]
en l'étendant à tous les points $(x_i,y_k)$ contenus à l'intérieur ou sur le périmètre de l'aire. Certains de ces rectangles, tels que $mnpq$, pourront sortir en partie de l'aire limitée par $\mathrm{C}$; ces rectangles \emph{irréguliers} figureront néanmoins dans notre somme. Nous allons montrer que la somme précédente tend vers une limite quand tous les rectangles tendent vers zéro suivant une loi quelconque.

Prenons encore, pour commencer, une loi particulière de subdivision, pour laquelle on passera d'un mode de subdivision au suivant en conservant toujours les lignes de subdivision précédentes. Nous désignons par $\mathrm{M}_{i,k}$ le maximum de la fonction $f$ dans le rectangle $(i,k)$, et nous envisageons la somme
\[
\tag{4}
\sum\sum\mathrm{M}_{i,k}(x_{i+1}-x_i)(y_{k+1}-y_k).
\]

On voit immédiatement, comme plus haut, que cette somme a une limite quand les rectangles tendent vers zéro suivant la loi indiquée. Elle ne peut en effet que diminuer quand on passe d'un mode de subdivision au suivant, et même pour les rectangles irréguliers la diminution de la somme pourra provenir de ce que l'aire à envisager se trouve réduite. D'autre part toutes ces sommes sont supérieures à
\[
m\sum\sum(x_{i+1}-x_i)(y_{k+1}-y_k),
\]
en désignant par $m$ le minimum de $f(x,y)$ dans l'intérieur d'une courbe fixe extérieure à $\mathrm{C}$ et s'en rapprochant d'ailleurs autant qu'on veut. Or, si $m$ est positif, la somme (4) sera positive. D'autre part, si $m$ est négatif, cette somme sera supérieure à $m\mathrm{R}$, en désignant par $\mathrm{R}$ l'aire d'un rectangle quelconque comprenant à son intérieur la surface entière limitée par $\mathrm{C}$. Dans l'un et l'autre cas, la somme (4) décroissant toujours et supérieure à une quantité fixe aura bien une limite $\mu$. Il en sera de même de la somme (3), comme le montre le raisonnement fait à la fin du §~3.

\Folio{95}%
\Para{7.} Nous achèverons cette étude en montrant qu'il y aura toujours une limite égale à $\mu$, quelle que soit la loi de subdivision adoptée. Une petite difficulté se présente seulement pour les rectangles irréguliers que nous n'avions pas à considérer au §~4. Raisonnant de la même manière et employant les mêmes notations, nous voulons trouver une limite supérieure de $\lvert\mathrm{S}'-\mathrm{S}\rvert$. Or, les rectangles réguliers donnent pour cette différence une part égale au plus à
\[
\varepsilon\sum\sum(x_{i+1}-x_i)(y_{k+1}-y_k),
\]
la sommation ne comprenant ici que les rectangles réguliers. Cette expression est moindre évidemment que $\varepsilon\mathrm{R}$ (§~6). Désignons par $\mathrm{M}$ le maximum de $f$; les rectangles irréguliers donnent dans $\mathrm{S}$ et dans $\mathrm{S}'$ une part inférieure au produit de $\mathrm{M}$ par la somme des aires des rectangles irréguliers~: désignons cette dernière par $s$, nous aurons
\[
\lvert\mathrm{S}'-\mathrm{S}\rvert<\varepsilon\mathrm{R}+2\mathrm{M}s.
\]

Si donc nous démontrons que la somme $s$ des aires des rectangles irréguliers tend vers zéro quand tous les rectangles tendent vers zéro, notre démonstration sera achevée, puisque l'inégalité précédente nous montre que $\mathrm{S}'-\mathrm{S}$ aura zéro pour limite.

Pour établir que $s$ tend vers zéro, considérons deux parallèles consécutives à l'axe des $y$, et soit $ab$ un des arcs qu'elles découpent sur la courbe $\mathrm{C}$ (\emph{fig.}~10).
\begin{center}
{\small Fig. 10.}\par\nobreak\vspace{0.15em}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.46pt] (0,0)--(4.94,0);
  \draw[line width=0.46pt] (0,0)--(0,4.22);
  \node[below,inner sep=1.7pt] at (0,0) {$\mathrm{O}$};
  \node[below] at (4.85,0) {$x$};
  \node[left] at (0,4.14) {$y$};
  \draw[line width=0.48pt] (1.90,0)--(1.90,3.27)--(3.03,3.27)--(3.03,0);
  \draw[line width=0.42pt] (1.90,2.70)--(3.03,2.70);
  \draw[line width=0.42pt] (1.90,2.19)--(3.03,2.19);
  \draw[line width=0.42pt] (1.90,1.65)--(3.65,1.65);
  \draw[line width=0.65pt] (1.34,3.17)
    .. controls (1.61,3.06) and (1.77,2.98)..(1.90,2.90)
    .. controls (2.35,2.65) and (2.73,2.30)..(3.03,1.96)
    .. controls (3.23,1.73) and (3.37,1.49)..(3.55,1.19);
  \draw[line width=0.38pt] (1.90,2.90)--(3.03,1.96);
  \node[above left,inner sep=1.4pt] at (1.90,3.27) {$m$};
  \node[left,inner sep=1.4pt] at (1.90,1.65) {$n$};
  \node[above right,inner sep=1.4pt] at (1.90,2.90) {$a$};
  \node[right] at (3.03,1.99) {$b$};
\end{tikzpicture}
\end{center}
Plusieurs rectangles irréguliers pourront être traversés par l'arc $ab$~: il y en aura \emph{trois} dans le cas
\Folio{96}%
de la figure. La somme des aires de ces rectangles sera égale à leur hauteur commune $h$, distance des deux parallèles, multipliée par la somme $mn$ de leurs bases. Nous supposons d'ailleurs les côtés de tous les rectangles moindres que $\delta$; donc $mn$ sera moindre que $2\delta$ augmenté de la projection de la corde $\overline{ab}$ sur $\mathrm{O}y$, et cela quel que soit le nombre des rectangles. Nous pouvons alors dire que la somme des rectangles envisagés est moindre que
\[
h(2\delta+\overline{ab});
\]
et, par suite,
\[
s<2\delta\sum h+\sum h\overline{ab}
\]
ou, puisque $h<\delta$,
\[
s<2\delta\sum h+\delta\sum\overline{ab}.
\]

Or $\displaystyle\sum h$ est finie; car, en désignant par $\lambda$ le nombre de fois maximum qu'une parallèle à l'axe $\mathrm{O}y$ rencontre la courbe $\mathrm{C}$, et par $l$ la distance des parallèles extrêmes à $\mathrm{O}y$ rencontrant la même courbe, on a
\[
\sum h<l\lambda.
\]

D'autre part, la somme des cordes $\overline{ab}$ est finie; en effet, la somme de leurs projections sur $\mathrm{O}x$ est moindre que $l\lambda$, et la somme de leurs projections sur $\mathrm{O}y$ est moindre que $l'\lambda'$, en désignant par $\lambda'$ le nombre de fois maximum qu'une parallèle à $\mathrm{O}x$ rencontre la courbe $\mathrm{C}$, et par $l'$ la distance des parallèles extrêmes à $\mathrm{O}x$ rencontrant cette courbe. Il en résulte
\[
\sum\overline{ab}<l\lambda+l'\lambda'.
\]

$s$, étant le produit de $\delta$ par un facteur qui reste fini, tend donc vers zéro quand tous les rectangles tendent vers zéro.

On pourra établir d'une manière plus rapide que $s$ tend vers zéro si l'on suppose que l'on puisse construire deux lignes polygonales fermées, l'une intérieure, l'autre extérieure à la courbe, et telles que l'aire comprise entre ces deux lignes soit inférieure à un nombre $\varepsilon$ donné à l'avance aussi petit que l'on voudra. Tous les rectangles formant $s$, si les subdivisions sont poussées suffisamment
\Folio{97}%
loin, étant compris dans cette aire, la somme $s$ tendra vers zéro. Comme on s'en rend compte aisément, on pourra obtenir des lignes polygonales remplissant les conditions énoncées plus haut dans le cas où le contour est rencontré par toute droite en un nombre limité de points; cette dernière condition n'est d'ailleurs pas nécessaire.

L'existence de la somme (3) est donc complètement démontrée.

J'ajoute qu'au lieu de la somme (3) on peut considérer d'une manière plus générale la somme
\[
\sum\sum f(x'_i,y'_k)(x_{i+1}-x_i)(y_{k+1}-y_k),
\]
où $x'_i$ et $y'_k$ sont les coordonnées d'un point quelconque situé dans le rectangle $(i,k)$; la limite est la même. En effet, $f(x'_i,y'_k)$ diffère de $f(x_i,y_k)$ de moins $\varepsilon$, si les dimensions des rectangles sont moindres que $\delta$; les deux sommes différant de moins de
\[
\varepsilon\sum\sum(x_{i+1}-x_i)(y_{k+1}-y_k)
\]
auront la même limite.

Le calcul de cette intégrale pourra s'effectuer comme il suit.

Supposons, ce que l'on peut toujours faire par un partage d'une aire en plusieurs autres, que la courbe $\mathrm{C}$ soit seulement rencontrée en deux points par une parallèle à $\mathrm{O}y$ (\emph{fig.}~11).
\begin{center}
{\small Fig. 11.}\par\nobreak\vspace{0.15em}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.46pt] (0,0)--(5.10,0);
  \draw[line width=0.46pt] (0,0)--(0,3.91);
  \node[below,inner sep=1.6pt] at (0,0) {$\mathrm{O}$};
  \node[below] at (5.00,0) {$x$};
  \node[left] at (0,3.85) {$y$};
  \draw[dashed,line width=0.43pt] (1.18,0)--(1.18,1.87);
  \draw[dashed,line width=0.43pt] (2.89,0)--(2.89,3.18);
  \draw[dashed,line width=0.43pt] (3.79,0)--(3.79,2.35);
  \draw[line width=0.62pt] (1.18,1.87)
    .. controls (1.18,2.55) and (2.06,3.18)..(2.89,3.18)
    .. controls (3.41,3.18) and (3.79,2.84)..(3.79,2.35)
    .. controls (3.79,1.91) and (3.41,1.50)..(2.89,1.28)
    .. controls (2.08,0.94) and (1.18,1.13)..cycle;
  \node at (2.22,3.25) {$(\mathrm{C})$};
  \node[below,inner sep=1.7pt] at (1.18,0) {$a$};
  \node[below,inner sep=1.7pt] at (3.79,0) {$\mathrm{A}$};
  \node[below right,inner sep=1.4pt] at (2.89,1.28) {$y_1$};
  \node[above,inner sep=1.3pt] at (2.93,3.18) {$y_2$};
\end{tikzpicture}
\end{center}
Effectuant d'abord la sommation en laissant $x$ constant, nous avons, pour chaque accroissement $dx$,
\[
dx\int_{y_1}^{y_2} f(x,y)\,dy,
\]
\Folio{98}%
en désignant par $y_1$ et $y_2$ $(y_1>y_2)$\Sic{p98a} les ordonnées des points de rencontre avec $\mathrm{C}$ d'une parallèle à $\mathrm{O}y$ d'abscisse $x$. Sommant ensuite par rapport à $x$, nous aurons
\[
\int_a^{\mathrm{A}}dx\int_{y_1}^{y_2} f(x,y)\,dy,
\]
$a$ et $\mathrm{A}$ étant deux constantes qui représentent les abscisses des parallèles extrêmes à $\mathrm{O}y$, rencontrant la courbe. On remarquera que les limites $y_1$ et $y_2$ de la première intégrale sont au contraire, en général, des fonctions de $x$. On aurait pu effectuer ces sommations dans un autre ordre, mais les limites eussent été tout autres, ce qui eût donné pour expression de l'intégrale
\[
\int_b^{\mathrm{B}}dy\int_{x_1}^{x_2} f(x,y)\,dx,
\]
$x_1$ et $x_2$ désignant les abscisses des points de rencontre avec $\mathrm{C}$ d'une parallèle à $\mathrm{O}x$ $(x_1<x_2)$, $b$ et $\mathrm{B}$ désignant les ordonnées extrêmes.

Arrêtons-nous sur le cas simple où $f(x,y)=1$; on a alors l'intégrale double
\[
\iint dx\,dy;
\]
sa valeur sera donnée par
\[
\int_a^{\mathrm{A}}dx\int_{y_1}^{y_2}dy=\int_a^{\mathrm{A}}(y_2-y_1)\,dx.
\]

On reconnaît là l'expression de l'aire, donnée par une intégrale simple. L'aire limitée par une courbe $\mathrm{C}$ peut donc être considérée comme la limite de la somme des aires des rectangles élémentaires $dx\,dy$.

\Unit{4.II}
\begin{headc}
\textbf{II. --- Changement de variables dans les intégrales doubles.}
\end{headc}

\Para{8.} Soit à effectuer sur $x$ et $y$ le changement de variables
\[
\begin{aligned}
x&=f(\alpha,\beta),\\
y&=\varphi(\alpha,\beta)
\end{aligned}
\]

\Folio{99}%
Nous supposons que cette transformation établisse une correspondance uniforme entre les points d'une aire $\mathrm{A}$ située dans le plan $(x,y)$, et une aire $\mathrm{A}'$ située dans le plan $(\alpha,\beta)$; on entend par là qu'à un point de $\mathrm{A}$ correspond un seul point de $\mathrm{A}'$, et inversement. Il est nécessaire pour cela que le déterminant fonctionnel
\[
\mathrm{D}=\frac{\partial f}{\partial\alpha}\frac{\partial\varphi}{\partial\beta}
-\frac{\partial f}{\partial\beta}\frac{\partial\varphi}{\partial\alpha}
\]
ne s'annule pas à l'intérieur de $\mathrm{A}'$. Nous supposerons donc que $\mathrm{D}$ garde un signe invariable sans s'annuler.

Soit maintenant l'intégrale
\[
\iint \mathrm{F}(x,y)\,dx\,dy,
\]
étendue à l'aire $\mathrm{A}$. Une question importante se présente~: \emph{Par quelle intégrale étendue à l'aire $\mathrm{A}'$ pouvons-nous remplacer cette intégrale?}

Sans nous préoccuper des limites, l'intégrale double revient, comme nous l'avons dit, à la superposition de deux intégrales simples
\[
\int dy\int \mathrm{F}(x,y)\,dx.
\]

Au lieu de $x$ et $y$, prenons $\alpha$ et $y$ comme variables. La première intégration
\[
\int \mathrm{F}(x,y)\,dx
\]
suppose $y$ constant. Si l'on prend $\alpha$ pour nouvelle variable au lieu de $x$, on sait que, pour avoir le nouvel élément de l'intégrale, il suffit de remplacer $dx$ par la différentielle de $x$ en fonction de la nouvelle variable $\alpha$. Or on a
\[
x=f(\alpha,\beta),
\]
et $\beta$ est lié par $\alpha$ par la relation
\[
y=\varphi(\alpha,\beta),
\]
où $y$ est à considérer comme une constante. Nous aurons donc
\[
dx=\frac{\partial f}{\partial\alpha}\,d\alpha+\frac{\partial f}{\partial\beta}\,d\beta,
\]
\Folio{100}%
avec
\[
0=\frac{\partial\varphi}{\partial\alpha}\,d\alpha+\frac{\partial\varphi}{\partial\beta}\,d\beta,
\]
ce qui donne
\[
dx=\mathrm{D}\,\frac{d\alpha}{\dfrac{\partial\varphi}{\partial\beta}}.
\]

L'intégrale double devient alors
\[
\iint \frac{\mathrm{F}(x,y)\,\mathrm{D}}{\dfrac{\partial\varphi}{\partial\beta}}\,dy\,d\alpha
=\int d\alpha\int \frac{\mathrm{F}(x,y)\,\mathrm{D}}{\dfrac{\partial\varphi}{\partial\beta}}\,dy.
\]

Laissons maintenant $\alpha$ constant et prenons $\beta$ comme variable indépendante au lieu de $y$; nous aurons
\[
dy=\frac{\partial\varphi}{\partial\beta}\,d\beta,
\]
et par suite notre intégrale se réduit à
\[
\iint \mathrm{F}(f,\varphi)\,\mathrm{D}\,d\alpha\,d\beta.
\]

Signalons tout d'abord une difficulté qui résulte du dénominateur $\dfrac{\partial\varphi}{\partial\beta}$ introduit dans les calculs. Or ce dénominateur disparaît dans le résultat final; il y a donc lieu de penser que la difficulté n'est qu'apparente. Il en est bien ainsi, car, $\dfrac{\partial\varphi}{\partial\alpha}$ et $\dfrac{\partial\varphi}{\partial\beta}$ ne pouvant s'annuler à la fois, nous pouvons décomposer notre aire en aires partielles où l'une au moins de ces dérivées sera différente de zéro. Si $\dfrac{\partial\varphi}{\partial\beta}$ s'annule dans une de ces aires, on dirigera le calcul en introduisant d'abord $\beta$ au lieu de $\alpha$, ce qui amènera le dénominateur $\dfrac{\partial\varphi}{\partial\alpha}$, et la difficulté disparaît.

Les calculs précédents ont été faits sans se préoccuper des signes des différentielles. Or, dans une intégrale double telle que
\[
\tag{5}
\iint \mathrm{F}(x,y)\,dx\,dy,
\]
étendue à une certaine aire, $dx$ et $dy$ sont essentiellement
\Folio{101}%
positifs. Pour voir nettement comment on devra prendre l'intégrale transformée, supposons $\mathrm{F}=1$; nous avons d'une part
\[
\iint dx\,dy,
\]
et de l'autre
\[
\iint \mathrm{D}\,d\alpha\,d\beta.
\]

On a donc remplacé l'élément $dx\,dy$ par $\mathrm{D}\,d\alpha\,d\beta$. Si l'on veut que $d\alpha$ et $d\beta$ soient aussi à considérer comme positifs, il faudra mettre devant $\mathrm{D}\,d\alpha\,d\beta$ le signe de $\mathrm{D}$.

Posons $\varepsilon=\pm1$, suivant que $\mathrm{D}$, qui a un signe constant, est positif ou négatif; on substituera à $dx\,dy$ l'élément $\varepsilon\mathrm{D}\,d\alpha\,d\beta$, et dans ces conditions \emph{l'intégrale} (5) \emph{étendue à l'aire $\mathrm{A}$ sera remplacée par l'intégrale}
\[
\iint \mathrm{F}(f,\varphi)\,\varepsilon\mathrm{D}\,d\alpha\,d\beta,
\]
\emph{étendue à l'aire $\mathrm{A}'$ dans le plan $(\alpha,\beta)$.}

\Para{9.} Le théorème précédent nous permet d'élargir notre notion de l'intégrale double; jusqu'ici, pour l'obtenir, nous avons partagé le plan en deux réseaux de droites perpendiculaires, et nous avons considéré les rectangles formés par deux droites du premier réseau et deux droites du second. Prenons d'une manière plus générale deux réseaux de courbes $\alpha$ et $\beta$ (\emph{fig.}~12), tels que, par chaque
\begin{center}
{\small Fig.~12.}\par\nobreak\vspace{0.15em}
\begin{tikzpicture}[x=1.28cm,y=1.28cm,line width=0.45pt,line cap=round,line join=round]
  \draw (0.75,1.98)
    .. controls (0.75,2.95) and (1.45,3.47) .. (2.31,3.61)
    .. controls (3.40,3.79) and (4.38,3.24) .. (4.29,2.21)
    .. controls (4.21,1.22) and (3.38,0.54) .. (2.32,0.52)
    .. controls (1.51,0.53) and (0.80,1.10) .. (0.75,1.98);
  \draw (1.46,4.12) .. controls (1.15,2.69) and (1.62,1.11) .. (2.80,0.02);
  \draw (1.72,4.16) .. controls (1.63,2.71) and (2.21,1.24) .. (3.49,0.24);
  \draw (2.00,4.23) .. controls (2.01,2.83) and (2.75,1.35) .. (4.16,0.50);
  \draw (0.47,2.67) .. controls (1.55,2.63) and (2.51,3.04) .. (3.40,4.01);
  \draw (0.35,2.35) .. controls (1.70,2.20) and (2.87,2.71) .. (3.92,3.74);
  \draw (0.23,2.01) .. controls (1.74,1.70) and (3.10,2.12) .. (4.27,3.46);
  \node at (1.45,1.79) {$m$};
  \node at (2.23,1.94) {$n$};
  \node at (1.99,2.60) {$p$};
  \node at (1.31,2.51) {$q$};
\end{tikzpicture}
\end{center}
point à l'intérieur d'une courbe $\mathrm{C}$, passent une courbe et une seule du premier réseau ainsi qu'une courbe et une seule du second. Désignons par $\omega$ l'aire d'un quelconque des quadrilatères curvilignes,
\Folio{102}%
tels que $mnpq$, obtenus en traçant un certain nombre de courbes de l'un et l'autre réseau. Soit $(x,y)$ un point à l'intérieur du quadrilatère $mnpq$, et formons la somme
\[
\mathrm{S}=\sum\sum\mathrm{F}(x,y)\,\omega.
\]

Cette somme double aura encore une limite quand tous les quadrilatères curvilignes tendront vers zéro, leur nombre augmentant indéfiniment, et cette limite sera toujours la même intégrale double. Pour le montrer, évaluons l'aire
\[
\tag{6}
\iint dx\,dy,
\]
comprise entre deux courbes $\alpha$ et deux courbes $\beta$. Désignons par
\[
\begin{aligned}
x&=f(\alpha,\beta),\\
y&=\varphi(\alpha,\beta)
\end{aligned}
\]
les équations définissant les deux familles de courbes. Quand, $\alpha$ restant constant, on fait varier $\beta$, on a ce que nous avons appelé une courbe $\alpha$, et de même les courbes $\beta$ correspondent à une valeur fixe de $\alpha$\Sic{p102a}. Si nous substituons les variables $\alpha$ et $\beta$ aux variables $x$ et $y$, l'intégrale (6) deviendra
\[
\iint \varepsilon\mathrm{D}\,d\alpha\,d\beta;
\]
donc l'élément de surface $\omega$ compris entre les courbes $\alpha$, $\alpha+d\alpha$ et les courbes $\beta$, $\beta+d\beta$ est égal à $\varepsilon\mathrm{D}\,d\alpha\,d\beta$, et la limite de la somme $\mathrm{S}$ n'est autre chose que
\[
\iint \mathrm{F}(x,y)\,\varepsilon\mathrm{D}\,d\alpha\,d\beta,
\]
c'est-à-dire
\[
\iint \mathrm{F}(x,y)\,dx\,dy,
\]
cette dernière intégrale étant étendue à l'aire limitée par $\mathrm{C}$.

\Para{10.} Comme exemple de changement de variables, substituons aux coordonnées rectangulaires des coordonnées polaires. Les
\Folio{103}%
formules de substitution sont
\[
x=\rho\cos\theta,\qquad y=\rho\sin\theta.
\]
Les courbes $\rho=\mathrm{const.}$ sont des cercles et les courbes $\theta=\mathrm{const.}$ des droites issues de l'origine. Calculons le nouvel élément $\varepsilon\mathrm{D}\,d\rho\,d\theta$ qui devra remplacer $dx\,dy$. On aura ici $\mathrm{D}=\rho$, $\varepsilon=1$, et par suite
\[
\iint dx\,dy=\iint \rho\,d\rho\,d\theta.
\]

Supposons qu'étant donnée une courbe $\mathrm{C}$ on ait à calculer l'aire d'un secteur compris entre le rayon fixe $\overline{\mathrm{OA}_0}$, le rayon variable $\overline{\mathrm{OA}}$ et la courbe. On étendra l'intégrale $\iint \rho\,d\rho\,d\theta$ à l'aire de ce secteur; l'aire cherchée sera donc
\[
\iint \rho\,d\rho\,d\theta
=\int_{\theta_0}^{\theta}d\theta\int_0^{\rho}\rho\,d\rho
=\int_{\theta_0}^{\theta}\frac{\rho^2}{2}\,d\theta.
\]

Appliquons, avec Poisson, la même transformation à l'intégrale double
\[
\iint e^{-x^2-y^2}\,dx\,dy=\iint e^{-\rho^2}\rho\,d\rho\,d\theta.
\]

Étendons d'abord cette intégrale au carré de centre $\mathrm{O}$ dont les côtés sont parallèles à $\mathrm{O}x$ et $\mathrm{O}y$ et égaux à $2a$. Nous aurons ainsi l'intégrale
\[
\left(\int_{-a}^{+a} e^{-x^2}\,dx\right)^2.
\]

Si l'on étend cette intégrale au cercle de rayon $\mathrm{R}$ ayant pour centre l'origine, elle sera égale, en se servant des coordonnées polaires, à
\[
\int_0^{\mathrm{R}}d\rho\int_0^{2\pi} e^{-\rho^2}\rho\,d\theta
=\pi(1-e^{-\mathrm{R}^2}).
\]

Or l'aire du carré considéré est comprise entre l'aire du cercle de rayon $a$ et celui de rayon $a\sqrt{2}$; par suite,
\[
\pi(1-e^{-2a^2})>\left(\int_{-a}^{+a}e^{-x^2}\,dx\right)^2>\pi(1-e^{-a^2}).
\]

\Folio{104}%
Si donc nous faisons croître $a$ indéfiniment, il viendra
\[
\int_{-\infty}^{+\infty}e^{-x^2}\,dx=\sqrt{\pi}.
\]

\Unit{4.III}
\begin{headc}
\textbf{III. --- Applications. --- Volumes et surfaces.}
\end{headc}

\Para{11.} Comme exemple de transformation d'intégrale double, et pour trouver en même temps une formule importante, j'envisage l'intégrale
\[
\iint\left(\frac{\partial\mathrm{P}}{\partial y}-\frac{\partial\mathrm{Q}}{\partial x}\right)dx\,dy,
\]
étendue à l'aire limitée par une courbe fermée $\mathrm{C}$. Prenons d'abord la première intégrale
\[
\iint\frac{\partial\mathrm{P}}{\partial y}\,dx\,dy;
\]
nous pouvons effectuer une première intégration et l'écrire
\[
\int_a^{\mathrm{A}}dx\,[\mathrm{P}(y_2,x)-\mathrm{P}(y_1,x)]
\]
si nous supposons, uniquement pour simplifier, qu'une parallèle à l'axe des $y$, répondant à l'abscisse $x$, rencontre la courbe seulement en deux points de coordonnées\Sic{p104a} $y_1$ et $y_2$ $(y_1<y_2)$, et si $a$ et $\mathrm{A}$ $(a<\mathrm{A})$ désignent les abscisses extrêmes des ordonnées rencontrant la courbe. Or, si nous considérons l'intégrale curviligne
\[
\int_{\mathrm{C}}\mathrm{P}\,dx,
\]
prise dans le sens positif, on aura
\[
\int_{\mathrm{C}}\mathrm{P}\,dx=\int_a^{\mathrm{A}}[\mathrm{P}(y_1,x)-\mathrm{P}(y_2,x)]\,dx.
\]

Nous avons donc
\[
\iint\frac{\partial\mathrm{P}}{\partial y}\,dx\,dy=-\int_{\mathrm{C}}\mathrm{P}\,dx.
\]

Un calcul analogue montre que
\[
\iint\frac{\partial\mathrm{Q}}{\partial x}\,dx\,dy=\int_{\mathrm{C}}\mathrm{Q}\,dy;
\]
\Folio{105}%
d'où la \emph{formule fondamentale} que nous voulions obtenir
\[
\iint\left(\frac{\partial\mathrm{P}}{\partial y}-\frac{\partial\mathrm{Q}}{\partial x}\right)dx\,dy
=-\int_{\mathrm{C}}\mathrm{P}\,dx+\mathrm{Q}\,dy,
\]
l'intégrale curviligne étant prise dans le sens positif (\S~6, Ch.~III).

On peut tirer de cette formule la condition pour que \emph{l'intégrale curviligne}, qui figure au second membre, \emph{soit nulle le long de tout contour fermé}; l'intégrale double du premier membre doit, dans ce cas, être nulle, quand on l'étend à une aire quelconque, ce qui entraîne
\[
\frac{\partial\mathrm{P}}{\partial y}=\frac{\partial\mathrm{Q}}{\partial x},
\]
condition que nous avons obtenue précédemment.

Faisons une application très particulière de la formule fondamentale, en faisant d'abord $\mathrm{P}=y$, $\mathrm{Q}=0$, puis $\mathrm{P}=0$, $\mathrm{Q}=x$; nous obtenons ainsi
\[
\iint dx\,dy=-\int_{\mathrm{C}}y\,dx,\qquad
\iint dx\,dy=\int_{\mathrm{C}}x\,dy;
\]
et par suite
\[
\iint dx\,dy=\frac{1}{2}\int_{\mathrm{C}}x\,dy-y\,dx,
\]
ce qui nous donne l'aire limitée par la courbe $\mathrm{C}$, au moyen d'une intégrale curviligne étendue à cette courbe, et prise dans le sens positif. Ainsi, par exemple, si la courbe $\mathrm{C}$ se réduit au périmètre d'un triangle, dont les sommets $a_1$, $a_2$, $a_3$ aient pour coordonnées $(x_1,y_1)$, $(x_2,y_2)$, $(x_3,y_3)$, l'aire $\mathrm{A}$ du triangle sera donnée par la formule
\[
\mathrm{A}=\frac{1}{2}
\begin{vmatrix}
x_1 & y_1 & 1\\
x_2 & y_2 & 1\\
x_3 & y_3 & 1
\end{vmatrix};
\]
ce déterminant représente en effet l'intégrale curviligne prise positivement le long du périmètre du triangle, si, en le parcourant dans ce sens, on rencontre les sommets dans l'ordre $a_1$, $a_2$, $a_3$.

\Para{12.} Passons maintenant à la définition des volumes limités par des surfaces.

\Folio{106}%
Étant donnés trois axes de coordonnées rectangulaires, $\mathrm{O}x$, $\mathrm{O}y$, $\mathrm{O}z$, on considère une surface représentée par l'équation $z=f(x,y)$, et dans le plan $x\mathrm{O}y$ une aire $\mathrm{A}$ limitée par une courbe $\mathrm{C}$. Construisons un cylindre parallèle à $\mathrm{O}z$ et ayant pour directrice $\mathrm{C}$; ce cylindre coupe la surface suivant une certaine courbe fermée. Le volume à définir est le volume limité par le cylindre, la surface et le plan $x\mathrm{O}y$. Découpons, comme précédemment, l'aire $\mathrm{A}$ en quadrilatères curvilignes au moyen de deux familles de courbes $\alpha$ et $\beta$, et soit $\omega$ l'aire de l'un quelconque de ces quadrilatères; prenons dans ce quadrilatère un point $(\xi,\eta)$; à ce point correspond sur la surface un point par lequel je mène un plan parallèle au plan des $xy$. Le volume cylindrique limité par ce plan, celui des $xy$ et la surface du cylindre parallèle à $\mathrm{O}z$ ayant pour directrice le périmètre du quadrilatère curviligne $\omega$, sera $\omega f(\xi,\eta)$. La somme de tous ces éléments
\[
\sum\sum\omega f(\xi,\eta)
\]
a une limite qui sera le volume cherché. Si l'on emploie $x$ et $y$ comme variables sommatoires, ce sera l'intégrale double
\[
\iint f(x,y)\,dx\,dy,
\]
étendue à l'aire $\mathrm{A}$.

On passe de là à la définition d'un volume fermé limité par une surface quelconque~: il suffit de le considérer comme une somme algébrique de volumes analogues au précédent.

Soit comme exemple l'équation $z=\dfrac{xy}{c}$, qui représente un paraboloïde hyperbolique tangent au plan $x\mathrm{O}y$ à l'origine. Si l'on prend les plans $x=a$, $x=\mathrm{A}$ et $y=b$, $y=\mathrm{B}$, le volume limité par la surface, le plan des $xy$ et ces quatre plans sera
\[
\int_a^{\mathrm{A}}\int_b^{\mathrm{B}}\frac{xy}{c}\,dx\,dy
=\frac{(\mathrm{A}^2-a^2)(\mathrm{B}^2-b^2)}{4c}.
\]

\Para{13.} Comme autre application de la notion d'intégrale double, nous définirons l'\emph{aire d'une surface courbe}.

Soit encore $z=f(x,y)$ l'équation d'une surface. Sur cette
\Folio{107}%
surface nous considérons une courbe fermée $\mathrm{C}$ qui en limite une partie. Que doit-on entendre par l'aire de cette portion de surface?

Projetons la courbe $\mathrm{C}$ sur le plan $x\mathrm{O}y$ suivant une certaine courbe $c$, et traçons dans ce plan les deux familles de courbes dont nous avons déjà fait bien souvent usage~: soit $\omega$ l'aire d'un des quadrilatères curvilignes élémentaires. Concevons le cylindre parallèle à $\mathrm{O}z$ et ayant pour directrice le périmètre de $\omega$~: il découpe sur la surface une petite courbe fermée $\Omega$; à l'intérieur de l'aire limitée par $\Omega$, je prends sur la surface un point arbitraire $(\xi,\eta,\zeta)$, et je mène en ce point le plan tangent à la surface.

Ce plan coupe le cylindre suivant une courbe enveloppant une aire $\pi$. Faisons maintenant la somme $\sum\pi$ de toutes ces aires planes élémentaires~: il est aisé de voir qu'elle tend vers une limite. Désignons, en effet, par $\mathrm{F}(x,y)$ le cosinus supposé positif, en prenant un sens convenable, de l'angle de la normale à la surface au point $(x,y,z)$ avec $\mathrm{O}z$. On aura
\[
\omega=\pi\,\mathrm{F}(\xi,\eta),
\]
puisque $\pi$ et $\omega$ sont des aires planes. Nous devons donc sommer
\[
\sum\sum\frac{\omega}{\mathrm{F}(\xi,\eta)},
\]
qui aura une limite si, comme nous l'admettons, il n'y a pas, dans la portion considérée de la surface, des points où le plan tangent soit parallèle à l'axe des $z$. On pourra représenter cette limite par l'intégrale
\[
\iint\frac{dx\,dy}{\mathrm{F}(x,y)},
\]
étendue à l'aire $c$, dans le plan des $xy$.

En introduisant les dérivées partielles
\[
\frac{\partial z}{\partial x}=p,\qquad \frac{\partial z}{\partial y}=q,
\]
on aura
\[
\mathrm{F}(x,y)=\frac{1}{\sqrt{1+p^2+q^2}},
\]
\Folio{108}%
et par suite l'aire sera représentée par l'intégrale double
\[
\iint\sqrt{1+p^2+q^2}\,dx\,dy.
\]

Soit, par exemple, à calculer dans une sphère ayant pour centre l'origine et pour rayon $\mathrm{R}$ l'aire de la zone limitée par un cercle de rayon $r$, parallèle au plan des $xy$ et inférieure à la demi-sphère. Nous nous servirons des coordonnées polaires $\rho$ et $\theta$ dans le plan; on aura alors
\[
\omega=\rho\,d\rho\,d\theta;
\]
et le cosinus de la normale, c'est-à-dire du rayon, avec $\mathrm{O}z$ sera $\dfrac{\sqrt{\mathrm{R}^2-\rho^2}}{\mathrm{R}}$. Nous devons calculer
\[
\iint\frac{\mathrm{R}\rho\,d\rho\,d\theta}{\sqrt{\mathrm{R}^2-\rho^2}},
\]
$\theta$ devant varier de $0$ à $2\pi$, et $\rho$ de $0$ à $r$~: on aura donc
\[
2\pi\mathrm{R}\int_0^r\frac{\rho\,d\rho}{\sqrt{\mathrm{R}^2-\rho^2}}
=2\pi\mathrm{R}\left(\mathrm{R}-\sqrt{\mathrm{R}^2-r^2}\right)=2\pi\mathrm{R}h.
\]
en désignant par $h$ la hauteur de la zone.

\Para{14.} Nous désignerons souvent, dans la suite, sous le nom d'\emph{élément de la surface}, l'aire plane élémentaire $\pi$. On a
\[
\omega=\pi\cos\gamma,
\]
en désignant par $\gamma$ l'angle de la normale à la surface avec l'axe des $z$. Les lettres $\omega$ et $\pi$ ont représenté essentiellement jusqu'ici des aires positives; la formule précédente suppose donc que $\gamma$ désigne un angle aigu. Si dans le plan des $xy$ on emploie les variables $x$ et $y$, $\omega$ est égale à $dx\,dy$; quant à $\pi$, nous le représenterons souvent par $d\sigma$ pour marquer qu'il représente un élément de surface~: nous pouvons alors écrire
\[
dx\,dy=\cos\gamma\,d\sigma,
\]
les éléments $d\sigma$ et $dx\,dy$ étant, je le répète, des quantités positives. Nous maintiendrons sans exception cette règle pour $d\sigma$; il
\Folio{109}%
n'en sera pas de même pour $dx\,dy$, comme nous allons le voir dans un moment en étendant encore le point de vue sous lequel nous envisageons les intégrales doubles.

Mais, auparavant, cherchons l'expression de $d\sigma$ dans le cas où la surface est représentée par les trois équations
\[
x=f(u,v),\qquad y=\varphi(u,v),\qquad z=\psi(u,v),
\]
$u$ et $v$ désignant deux paramètres arbitraires.

Pour bien préciser, nous supposerons que, quand le point $(u,v)$ décrit dans son plan une certaine aire $\Sigma$, le point $(x,y,z)$ décrive la surface $\mathrm{S}$, de telle sorte que les aires $\mathrm{S}$ et $\Sigma$ se correspondent uniformément. L'aire est représentée par
\[
\tag{7}
\iint\frac{dx\,dy}{\cos\gamma},
\]
en prenant $dx\,dy$ positivement et $\cos\gamma$ positivement. Or, d'après la théorie du changement de variable, nous avons
\[
dx\,dy=\varepsilon\left(\frac{\partial x}{\partial u}\frac{\partial y}{\partial v}
-\frac{\partial x}{\partial v}\frac{\partial y}{\partial u}\right)du\,dv
=\varepsilon\frac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}\,du\,dv,
\]
en employant une notation souvent adoptée pour le déterminant fonctionnel et en prenant pour $\varepsilon$ les valeurs $\pm1$, de telle sorte que le second membre soit positif. D'autre part, les cosinus directeurs de la normale à la surface sont proportionnels à
\[
\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)},\qquad
\frac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)},\qquad
\frac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}.
\]

La valeur de $\cos\gamma$, prise positivement, sera donc
\[
\frac{\varepsilon\dfrac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}}
{\sqrt{\left[\dfrac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}\right]^2
+\left[\dfrac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)}\right]^2
+\left[\dfrac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}\right]^2}},
\]
le radical étant pris positivement. Nous aurons, par suite, en substituant,
\[
d\sigma=\sqrt{\left[\dfrac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}\right]^2
+\left[\dfrac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)}\right]^2
+\left[\dfrac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}\right]^2}\,du\,dv,
\]
\Folio{110}%
et la surface sera alors représentée par l'intégrale double
\[
\tag{8}
\iint\sqrt{\left[\dfrac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}\right]^2
+\left[\dfrac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)}\right]^2
+\left[\dfrac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}\right]^2}\,du\,dv
\]
étendue, dans le plan $(u,v)$, à l'aire $\Sigma$.

Cette formule a une généralité que n'avait pas la formule (7). Elle est applicable, même dans le cas où, en certains points de la surface envisagée, le plan tangent serait parallèle à $\mathrm{O}z$. Elle définit par conséquent, dans tous les cas possibles, l'aire limitée sur une surface par une courbe fermée~: on peut, en effet, toujours découper cette aire en portions assez petites pour établir une correspondance uniforme entre chacune d'elles et une aire $\Sigma$ dans le plan $(u,v)$.

Ajoutons encore une remarque. Il est important de vérifier que l'expression trouvée pour l'aire d'une surface est indépendante du système d'axes de coordonnées employées. La vérification sera immédiate sur la formule (8). Soient
\[
\begin{aligned}
x&=a\mathrm{X}+a'\mathrm{Y}+a''\mathrm{Z},\\
y&=b\mathrm{X}+b'\mathrm{Y}+b''\mathrm{Z},\\
z&=c\mathrm{X}+c'\mathrm{Y}+c''\mathrm{Z}
\end{aligned}
\]
les formules de transformation de coordonnées; on pourra regarder $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ comme des fonctions de $u$ et $v$~: les déterminants fonctionnels
\[
\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)},\qquad
\frac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)},\qquad
\frac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}
\]
s'expriment à l'aide de
\[
\frac{\mathrm{D}(\mathrm{Y},\mathrm{Z})}{\mathrm{D}(u,v)},\qquad
\frac{\mathrm{D}(\mathrm{Z},\mathrm{X})}{\mathrm{D}(u,v)},\qquad
\frac{\mathrm{D}(\mathrm{X},\mathrm{Y})}{\mathrm{D}(u,v)},
\]
comme $x$, $y$, $z$ à l'aide de $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$. On voit donc que la somme des carrés de ces trois déterminants fonctionnels reste invariable.

\Unit{4.IV}
\begin{headc}
\textbf{IV. --- Définition des intégrales de surface.}
\end{headc}

\Para{15.} Nous avons généralisé précédemment la notion des intégrales simples définies, en étudiant les intégrales curvilignes.
\Folio{111}%
Nous allons pareillement définir les intégrales doubles étendues à une surface.

Quelques remarques sur les surfaces nous sont indispensables. Soit une portion de surface $\mathrm{S}$ limitée par une ou plusieurs courbes; on la suppose telle qu'on puisse distinguer sur elle deux côtés différents~: l'un de ces côtés, par exemple, peut être peint en rouge, l'autre en bleu, et l'on ne peut passer d'un point de l'un à un point de l'autre d'une manière continue sans traverser les courbes limites\footnote{Il existe cependant des surfaces sur lesquelles on ne peut distinguer deux côtés. On en réalisera facilement une de la manière suivante. Que l'on prenne un rectangle de papier $abcd$, dans lequel je suppose que $ab$ et $cd$ désignent deux côtés parallèles, de telle sorte que $a$ et $d$, ainsi que $b$ et $c$, désignent des sommets opposés. On contourne la feuille de papier de telle sorte que $ab$ vienne coïncider avec $dc$, en faisant coïncider par conséquent les sommets opposés. On réalise ainsi une surface limitée par un seul contour et \emph{qui n'a qu'un côté}. De telles surfaces sont exclues des considérations qui vont suivre.}. En un point $\mathrm{P}$ de l'un on fixe sur la normale une direction déterminée, et la direction opposée au point correspondant $\mathrm{P}'$ (qui coïncide géométriquement avec $\mathrm{P}$) de l'autre. La direction de la normale en chacun des points de l'un et l'autre côté se trouve alors déterminée sans ambiguïté si le point $\mathrm{P}$ ou le point $\mathrm{P}'$ se déplacent, sur les côtés correspondants, entraînant avec eux la direction choisie de la normale, qui varie d'une manière continue.

Considérons, par exemple, le cas simple d'une portion de surface que rencontre seulement en un point toute parallèle à l'axe $\mathrm{O}z$. On pourra sur cette surface distinguer deux côtés~: si l'on associe à un point $\mathrm{P}$ de l'un la direction de la normale qui fait un angle aigu avec $\mathrm{O}z$, et au point correspondant $\mathrm{P}'$ de l'autre la direction opposée qui fait un angle obtus, ces deux angles varieront respectivement d'une manière continue en restant l'un aigu, l'autre obtus, quand les points $\mathrm{P}$ et $\mathrm{P}'$ se déplaceront sur leurs côtés respectifs; ils suffiront par conséquent à les distinguer.

Soient maintenant $\mathrm{C}(x,y,z)$ une fonction de $x$, $y$, $z$ et une surface $\mathrm{S}$, $z=\varphi(x,y)$, limitée par une courbe $\mathrm{L}$, que je supposerai d'abord n'être rencontrée qu'en un point par une parallèle à $\mathrm{O}z$; $\mathrm{L}$ se projette sur $x\mathrm{O}y$ suivant une courbe $l$. Formons
\Folio{112}%
l'intégrale double
\[
\tag{9}
\iint \mathrm{C}(x,y,z)\,dx\,dy,
\]
étendue à l'aire $l$, en supposant que $z$ soit remplacé par sa valeur en fonction de $x$ et $y$. Cette intégrale a un sens précis quand le contour $\mathrm{L}$ et la surface $z=\varphi(x,y)$ passant par ce contour sont donnés. Introduisons les éléments $d\sigma$ de la surface; pour cela, remplaçons $dx\,dy$ par $\cos\gamma\,d\sigma$. L'intégrale (9) devient alors
\[
\tag{10}
\iint \mathrm{C}(x,y,z)\cos\gamma\,d\sigma.
\]

Cette dernière forme a une généralité que n'avait pas la première. Pour l'obtenir, nous avons supposé qu'à une valeur de $x$ et $y$ ne correspondait qu'un point de la surface; dans cette hypothèse, $\cos\gamma$ gardait sur l'aire envisagée un signe invariable, et c'est en supposant $\cos\gamma$ positif que nous avons pu remplacer $dx\,dy$ par $\cos\gamma\,d\sigma$. L'intégrale (9) ainsi comprise, en restant dans l'ordre d'idées où nous nous sommes jusqu'ici placé, sera dite \emph{prise sur la surface} $\mathrm{S}$, du côté de la surface où la normale, considérée comme demi-droite, fait avec l'axe des $z$ un angle aigu. Mais, comme nous l'avons dit, sur notre surface $\mathrm{S}$ nous pouvons envisager le second côté pour lequel ici la normale, considérée comme demi-droite, fait un angle obtus avec $\mathrm{O}z$~: l'intégrale (10) a toujours un sens précis; nous dirons alors qu'elle représente l'intégrale (9) prise sur le second côté de $\mathrm{S}$.

La définition s'étend d'elle-même. Quels que soient la surface que l'on envisage et le côté que l'on considère sur elle, l'intégrale (10) aura pour lui un sens parfaitement déterminé en mettant pour $\cos\gamma$ le cosinus de l'angle fait par $\mathrm{O}z$ et la direction de la normale correspondant à ce côté. On dira que cette intégrale (10) ainsi prise représente l'intégrale (9) étendue au côté considéré de la surface. Il y a là, comme on voit, une extension de la notion d'intégrale double, car, dans l'intégrale (9) ainsi généralisée, l'élément $dx\,dy$ n'est plus nécessairement positif.

Dans l'intégrale (9), l'élément d'intégration était $dx\,dy$; on peut de même considérer des intégrales telles que
\[
\iint \mathrm{A}(x,y,z)\,dy\,dz
\qquad\text{et}\qquad
\iint \mathrm{B}(x,y,z)\,dz\,dx
\]
\Folio{113}%
étendues à un côté déterminé d'une surface et dans lesquelles l'élément d'intégration est $dy\,dz$ ou $dz\,dx$. Elles seront représentées respectivement par
\[
\iint \mathrm{A}(x,y,z)\cos\alpha\,d\sigma
\qquad\text{et}\qquad
\iint \mathrm{B}(x,y,z)\cos\beta\,d\sigma,
\]
où $\alpha$ et $\beta$ désignent les angles faits par la direction de la normale correspondant au côté choisi avec les axes des $x$ et des $y$.

En faisant la somme des trois intégrales précédentes, on a encore \emph{une intégrale de surface}
\[
\tag{11}
\iint \mathrm{A}\,dy\,dz+\mathrm{B}\,dz\,dx+\mathrm{C}\,dx\,dy
\]
qui est souvent employée. On peut l'écrire sous la forme
\[
\iint(\mathrm{A}\cos\alpha+\mathrm{B}\cos\beta+\mathrm{C}\cos\gamma)\,d\sigma.
\]

\Para{16.} Il est important d'avoir l'expression de l'intégrale (11) quand on exprime $x$, $y$, $z$ en fonction de deux paramètres $u$ et $v$, comme nous l'avons fait au paragraphe (13). En se reportant à l'expression trouvée pour $d\sigma$, et en se rappelant que $\cos\alpha$, $\cos\beta$, $\cos\gamma$ sont proportionnels aux déterminants fonctionnels
\[
\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)},\qquad
\frac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)},\qquad
\frac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)},
\]
ces cosinus sont déterminés, au signe près~: on prendra un signe ou l'autre, suivant le côté envisagé de la surface. L'expression (11) est donc égale à
\[
\tag{12}
\iint\left[
\mathrm{A}\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}
+\mathrm{B}\frac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)}
+\mathrm{C}\frac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}
\right]du\,dv,
\]
ou à cette intégrale changée de signe, suivant qu'on prend un côté ou l'autre sur la surface. Cette intégrale double est une intégrale définie \emph{ordinaire}, étendue à l'aire $\Sigma$, dans le plan $(u,v)$ (\emph{voir} \S~13) qui correspond uniformément à $\mathrm{S}$.

\Unit{4.V}
\Folio{114}%
\begin{headc}
\textbf{V. --- Condition pour que l'intégrale de surface}
\[
\iint \mathrm{A}\,dy\,dz+\mathrm{B}\,dz\,dx+\mathrm{C}\,dx\,dy
\]
\textbf{ne dépende que du contour.}
\end{headc}

\Para{17.} Nous pouvons nous proposer, sur les intégrales de surface, une question analogue à celle que nous avons résolue (Chap.~III, \S~3) pour les intégrales curvilignes. A quelle condition l'intégrale de surface
\[
\mathrm{I}=\iint \mathrm{A}\,dy\,dz+\mathrm{B}\,dz\,dx+\mathrm{C}\,dx\,dy
\]
dépendra-t-elle seulement du contour limitant la surface à laquelle elle est étendue?

Nous supposons que, pour une surface $\mathrm{S}$, les coordonnées $x$, $y$, $z$ soient exprimées, comme il a été dit, en fonction de deux paramètres $u$ et $v$. Nous avons alors pour l'intégrale l'expression (12).

Or, considérons une famille de surfaces ayant la même limite et dépendant d'un paramètre arbitraire $\alpha$; pour ces surfaces, nous concevons que $x$, $y$, $z$ soient exprimées par des fonctions de $u$, $v$ et du paramètre $\alpha$. Chaque valeur de $\alpha$ détermine une portion de surface qui correspond à l'aire $\Sigma$ dans le plan $(u,v)$, et on peut choisir évidemment ces fonctions de manière que la courbe correspondant au périmètre de $\Sigma$ ne dépende pas de $\alpha$, et soit, par suite, la même pour toutes les surfaces. De plus, nous admettons que les limites entre lesquelles on fait varier $\alpha$ sont telles que dans tout l'espace, balayé par les surfaces correspondantes, les fonctions $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$ et leurs dérivées partielles du premier ordre restent continues.

Calculons la variation de $\mathrm{I}$, en réservant comme précédemment la lettre $\delta$ aux variations, c'est-à-dire aux différentielles prises par rapport à $\alpha$.

La variation de
\[
\iint \mathrm{A}\,dy\,dz
\qquad\text{ou}\qquad
\iint \mathrm{A}\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}\,du\,dv
\]
sera égale à
\[
\iint\left[
\delta\mathrm{A}\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}
+\mathrm{A}\,\delta\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}
\right]du\,dv,
\]
\Folio{115}%
ou, en développant, à
\[
\tag{13}
\left\{
\begin{aligned}
&\iint\left[
\frac{\partial\mathrm{A}}{\partial x}\delta x
+\frac{\partial\mathrm{A}}{\partial y}\delta y
+\frac{\partial\mathrm{A}}{\partial z}\delta z
\right]\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}\,du\,dv\\
&{}+\iint\mathrm{A}\left[
\frac{\partial\delta y}{\partial u}\frac{\partial z}{\partial v}
+\frac{\partial y}{\partial u}\frac{\partial\delta z}{\partial v}
-\frac{\partial\delta y}{\partial v}\frac{\partial z}{\partial u}
-\frac{\partial y}{\partial v}\frac{\partial\delta z}{\partial u}
\right]du\,dv.
\end{aligned}
\right.
\]

La seconde intégrale peut être transformée au moyen d'intégrations par parties~: ainsi l'on a
\[
\iint\mathrm{A}\frac{\partial z}{\partial v}\frac{\partial\delta y}{\partial u}\,du\,dv
=-\iint\frac{\partial}{\partial u}
\left(\mathrm{A}\frac{\partial z}{\partial v}\right)\delta y\,du\,dv,
\]
en se rappelant que la variation de $\delta y$ est nulle sur le bord; et chacune des intégrales qui composent le second terme de (13) peut être transformée de la même manière. Remplaçons ensuite, en développant les calculs,
\[
\frac{\partial\mathrm{A}}{\partial u}
\quad\text{par}\quad
\frac{\partial\mathrm{A}}{\partial x}\frac{\partial x}{\partial u}
+\frac{\partial\mathrm{A}}{\partial y}\frac{\partial y}{\partial u}
+\frac{\partial\mathrm{A}}{\partial z}\frac{\partial z}{\partial u},
\]
et pareillement pour $\dfrac{\partial\mathrm{A}}{\partial v}$~: l'expression (13), après des réductions qui se font d'elles-mêmes, se réduit à
\[
\iint\frac{\partial\mathrm{A}}{\partial x}\left[
\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}\delta x
+\frac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)}\delta y
+\frac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}\delta z
\right]du\,dv.
\]

Finalement, après des calculs analogues pour les deux autres intégrales qui forment $\mathrm{I}$, nous obtenons
\[
\delta\mathrm{I}=\iint
\left[\frac{\partial\mathrm{A}}{\partial x}
+\frac{\partial\mathrm{B}}{\partial y}
+\frac{\partial\mathrm{C}}{\partial z}\right]
\left[\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}\delta x
+\frac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)}\delta y
+\frac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}\delta z\right]du\,dv.
\]

Or, $\delta\mathrm{I}$ doit être nulle, et, comme les signes des variations $\delta x$, $\delta y$, $\delta z$ sont arbitraires, il en résulte que l'on doit avoir identiquement
\[
\tag{14}
\frac{\partial\mathrm{A}}{\partial x}+\frac{\partial\mathrm{B}}{\partial y}
+\frac{\partial\mathrm{C}}{\partial z}=0.
\]

Cette condition nécessaire est en même temps suffisante. Nous formerions en effet, étant données deux surfaces ayant même contour, une famille de surfaces avec ce même contour et dépendant d'un paramètre $\alpha$, et dont feraient partie ces deux surfaces~:
\Folio{116}%
et le mode de raisonnement employé au \S~5 (Chap.~III) est encore applicable.

Sans qu'il soit nécessaire d'insister et en se reportant toujours aux intégrales curvilignes, on voit que nous pouvons énoncer le théorème suivant~:

\emph{La relation} (14) \emph{exprime la condition nécessaire et suffisante pour que l'intégrale} $\mathrm{I}$, \emph{étendue à une surface fermée, à l'intérieur de laquelle} $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$ \emph{et leurs dérivées partielles du premier ordre sont continues, soit égale à zéro.}

\Para{18.} Il suffira aussi d'énoncer les conséquences de ce théorème. Si une surface fermée $\mathrm{S}$ contient à son intérieur des points où les fonctions $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$ cessent d'être continues, l'intégrale étendue à cette surface ne sera pas nulle en général, mais elle gardera une valeur constante quand on déformera la surface sans lui faire traverser aucun de ces points singuliers.

Je prends, comme exemple, l'intégrale
\[
\mathrm{I}=\frac{1}{4\pi}\iint
\frac{x\,dy\,dz+y\,dz\,dx+z\,dx\,dy}
{(x^2+y^2+z^2)^{\frac{3}{2}}}.
\]

La condition (14) sera vérifiée. L'intégrale étendue à une surface fermée est nulle, quand cette surface ne comprend pas l'origine à son intérieur. Cherchons sa valeur quand on intègre suivant une surface fermée (sans ligne double), comprenant l'origine à son intérieur. Nous supposerons que le \emph{côté} considéré sur la surface soit le côté extérieur à l'origine. Il suffira d'intégrer sur une sphère de rayon $\mathrm{R}$ ayant son centre en ce point; nous avons donc à calculer
\[
\frac{1}{4\pi}\iint
\frac{x\cos\alpha+y\cos\beta+z\cos\gamma}{\mathrm{R}^3}\,d\sigma,
\]
en désignant par $\alpha$, $\beta$, $\gamma$ les angles faits par la normale extérieure à la surface avec les axes de coordonnées~: on a, dans le cas actuel,
\[
\cos\alpha\frac{x}{\mathrm{R}}+\cos\beta\frac{y}{\mathrm{R}}
+\cos\gamma\frac{z}{\mathrm{R}}=1,
\]
et par suite
\[
\mathrm{I}=\frac{1}{4\pi\mathrm{R}^2}\iint d\sigma=1.
\]

\Unit{4.VI}
\Folio{117}%
\begin{headc}
\textbf{VI. --- Formule de Stokes.}
\end{headc}

\Para{19.} Nous venons de voir que l'intégrale de surface
\[
\iint \mathrm{A}\,dy\,dz+\mathrm{B}\,dz\,dx+\mathrm{C}\,dx\,dy,
\]
étendue à une surface limitée par un contour $\mathrm{L}$, ne dépendait que de ce contour, quand la condition
\[
\tag{15}
\frac{\partial\mathrm{A}}{\partial x}+\frac{\partial\mathrm{B}}{\partial y}+\frac{\partial\mathrm{C}}{\partial z}=0
\]
était satisfaite. On peut dans ce cas mettre l'intégrale double sous la forme d'une intégrale curviligne prise le long du contour $\mathrm{L}$.

Montrons d'abord que, étant données trois fonctions satisfaisant à l'identité précédente, on pourra trouver trois fonctions $\alpha$, $\beta$, $\gamma$ de $x$, $y$, $z$ telles que
\[
\tag{16}
\frac{\partial\beta}{\partial z}-\frac{\partial\gamma}{\partial y}=\mathrm{A},\qquad
\frac{\partial\gamma}{\partial x}-\frac{\partial\alpha}{\partial z}=\mathrm{B},\qquad
\frac{\partial\alpha}{\partial y}-\frac{\partial\beta}{\partial x}=\mathrm{C}.
\]
Prenons, par exemple, $\gamma=0$; nous satisferons aux deux premières équations en posant
\[
\alpha=-\int_{z_0}^{z} \mathrm{B}(x,y,z)\,dz,\qquad
\beta=\int_{z_0}^{z} \mathrm{A}(x,y,z)\,dz+\varphi(x,y),
\]
$z_0$ désignant une constante numérique et $\varphi$ étant une fonction arbitraire de $x$ et $y$. En portant ces valeurs dans la troisième équation, il vient, en se servant de l'identité (15),
\[
\frac{\partial\varphi}{\partial x}+\mathrm{C}(x,y,z_0)=0,
\]
et on pourra, par une quadrature, déterminer une fonction $\varphi(x,y)$ satisfaisant à cette équation. Il est clair d'ailleurs que, si $\alpha_1$, $\beta_1$, $\gamma_1$ désignent une solution particulière des équations (16), la solution la plus générale sera donnée par
\[
\alpha=\alpha_1+\frac{\partial\mathrm{F}}{\partial x},\qquad
\beta=\beta_1+\frac{\partial\mathrm{F}}{\partial y},\qquad
\gamma=\gamma_1+\frac{\partial\mathrm{F}}{\partial z},
\]
$\mathrm{F}$ étant une fonction arbitraire de $x$, $y$, $z$.

\Folio{118}%
Nous avons alors à considérer des intégrales de surface de la forme
\[
\tag{17}
\iint\left(\frac{\partial\beta}{\partial z}-\frac{\partial\gamma}{\partial y}\right)dy\,dz
+\left(\frac{\partial\gamma}{\partial x}-\frac{\partial\alpha}{\partial z}\right)dz\,dx
+\left(\frac{\partial\alpha}{\partial y}-\frac{\partial\beta}{\partial x}\right)dx\,dy.
\]

De telles intégrales se rencontrent dans plusieurs théories importantes de Physique mathématique. \emph{On peut exprimer cette intégrale au moyen de l'intégrale curviligne}
\[
\tag{18}
\int_{\mathrm{L}} \alpha\,dx+\beta\,dy+\gamma\,dz,
\]
\emph{prise le long du contour} $\mathrm{L}$.

Il importe de bien définir le sens dans lequel sera prise cette intégrale curviligne. L'intégrale (17) est étendue à un côté déterminé de la surface $\mathrm{S}$. A chaque point de $\mathrm{S}$ correspond une direction de la normale; traçons autour de $\mathrm{P}$ un élément de surface limité par le contour $\pi$. Le sens direct sur le contour $\pi$ sera le sens de gauche à droite pour un observateur placé sur la normale, ayant les pieds en $\mathrm{P}$ et la tête dans la direction de cette normale. Supposons maintenant que le point $\mathrm{P}$ soit voisin du contour $\mathrm{C}$ et qu'une partie du périmètre $\pi$ appartienne à ce contour. Un sens déterminé se trouvera alors fixé sur celui-ci, et ce sens sera évidemment toujours le même, de quelque partie du contour que se rapproche le point $\mathrm{P}$. Nous allons montrer que, le sens sur $\mathrm{L}$ se trouvant ainsi fixé, les intégrales (17) et (18) sont égales et de signe contraire, si le sens de rotation du trièdre $(\mathrm{O}xyz)$ est direct\footnote{Un trièdre $(\mathrm{O}xyz)$ où l'ordre de permutation circulaire des arêtes est donné a son sens de rotation direct, quand un observateur placé sur une quelconque des arêtes, les pieds en O, voit l'arête suivante coïncider avec la troisième au moyen d'une rotation d'un angle droit en tournant dans le sens direct de la Cinématique, c'est-à-dire dans le sens des aiguilles d'une montre, ou encore, de gauche à droite.}.

\Para{20.} Démontrons d'abord le théorème dans le cas où le contour $\mathrm{C}$ est plan; on passera ensuite immédiatement à un contour quelconque. Nous allons simplement faire un changement de coordonnées, en prenant un nouveau système d'axes $(\Omega\mathrm{XYZ})$ de
\Folio{119}%
même sens de rotation que le premier et tel que le plan $\mathrm{Z}=0$ soit le plan de la courbe plane $\mathrm{C}$. Supposons qu'on intègre sur le côté du plan correspondant à la direction de l'axe $\Omega\mathrm{Z}$; le sens direct sur la courbe C sera alors le sens de $\mathrm{OX}$ vers $\mathrm{OY}$, c'est-à-dire le sens positif tel que nous l'avons défini (Ch.~III, §~6). Si $a''$, $b''$, $c''$ désignent les cosinus directeurs de $\Omega\mathrm{Z}$, l'intégrale double (17) peut s'écrire
\[
\iint\left[
\left(\frac{\partial\beta}{\partial z}-\frac{\partial\gamma}{\partial y}\right)a''
+\left(\frac{\partial\gamma}{\partial x}-\frac{\partial\alpha}{\partial z}\right)b''
+\left(\frac{\partial\alpha}{\partial y}-\frac{\partial\beta}{\partial x}\right)c''
\right]d\sigma;
\]
d'autre part, les formules de transformation de coordonnées donnent
\[
\begin{aligned}
x&=a\mathrm{X}+a'\mathrm{Y}+a''\mathrm{Z}+p,\\
y&=b\mathrm{X}+b'\mathrm{Y}+b''\mathrm{Z}+q,\\
z&=c\mathrm{X}+c'\mathrm{Y}+c''\mathrm{Z}+r,
\end{aligned}
\]
et l'on sait que
\[
c''=ab'-ba',\qquad a''=bc'-cb',\qquad b''=ca'-ac'.
\]

Comme $d\mathrm{Z}=0$, l'intégrale curviligne se réduit à
\[
\int_{\mathrm{C}}(a\alpha+b\beta+c\gamma)\,d\mathrm{X}+(a'\alpha+b'\beta+c'\gamma)\,d\mathrm{Y},
\]
qui, d'après une formule démontrée plus haut (§~11) est égale à
\[
-\iint\left[
\left(a\frac{\partial\alpha}{\partial\mathrm{Y}}+b\frac{\partial\beta}{\partial\mathrm{Y}}+c\frac{\partial\gamma}{\partial\mathrm{Y}}\right)
-\left(a'\frac{\partial\alpha}{\partial\mathrm{X}}+b'\frac{\partial\beta}{\partial\mathrm{X}}+c'\frac{\partial\gamma}{\partial\mathrm{X}}\right)
\right]d\sigma,
\]
cette intégrale étant étendue à l'aire $\mathrm{L}$. Il faut calculer les dérivées partielles par rapport à $\mathrm{X}$ et à $\mathrm{Y}$ de $\alpha$, $\beta$, $\gamma$, qui sont des fonctions de $x$, $y$ et $z$. On aura
\[
\frac{\partial\alpha}{\partial\mathrm{X}}=\frac{\partial\alpha}{\partial x}a+\frac{\partial\alpha}{\partial y}b+\frac{\partial\alpha}{\partial z}c,\qquad
\frac{\partial\alpha}{\partial\mathrm{Y}}=\frac{\partial\alpha}{\partial x}a'+\frac{\partial\alpha}{\partial y}b'+\frac{\partial\alpha}{\partial z}c',
\]
et des formules analogues pour $\beta$ et $\gamma$. Par suite
\[
\begin{aligned}
&\left(a\frac{\partial\alpha}{\partial\mathrm{Y}}+b\frac{\partial\beta}{\partial\mathrm{Y}}+c\frac{\partial\gamma}{\partial\mathrm{Y}}\right)
-\left(a'\frac{\partial\alpha}{\partial\mathrm{X}}+b'\frac{\partial\beta}{\partial\mathrm{X}}+c'\frac{\partial\gamma}{\partial\mathrm{X}}\right)\\
&\quad=\left(\frac{\partial\beta}{\partial z}-\frac{\partial\gamma}{\partial y}\right)a''
+\left(\frac{\partial\gamma}{\partial x}-\frac{\partial\alpha}{\partial z}\right)b''
+\left(\frac{\partial\alpha}{\partial y}-\frac{\partial\beta}{\partial x}\right)c'';
\end{aligned}
\]
\Folio{120}%
et la formule
\[
\begin{aligned}
\iint\left(\frac{\partial\beta}{\partial z}-\frac{\partial\gamma}{\partial y}\right)dy\,dz
&+\left(\frac{\partial\gamma}{\partial x}-\frac{\partial\alpha}{\partial z}\right)dz\,dx\\
&+\left(\frac{\partial\alpha}{\partial y}-\frac{\partial\beta}{\partial x}\right)dx\,dy
=-\int_{\mathrm{L}} \alpha\,dx+\beta\,dy+\gamma\,dz
\end{aligned}
\]
est établie, dans le cas où la courbe est plane.

\Para{21.} Il est aisé maintenant de passer au cas où le contour est quelconque. Tout d'abord on peut réduire ce contour à être un contour polygonal, puisqu'il suffirait d'augmenter indéfiniment le nombre des côtés du polygone pour avoir une courbe quelconque. On peut ensuite par ce contour polygonal faire passer une surface polyédrale dont les faces soient des triangles. En appliquant la formule démontrée pour le cas des aires planes à chacun de ces triangles et, ajoutant les résultats obtenus, on aura évidemment la formule cherchée, qui est alors démontrée dans toute sa généralité, et que les géomètres anglais désignent sous le nom de formule de Stokes\footnote{La formule précédente, au moins dans un cas particulier, était connue d'Ampère, qui s'en est servi, sous une autre forme, en électromagnétisme.}.

Une application immédiate de cette formule est la recherche des conditions pour que l'intégrale curviligne
\[
\int \alpha\,dx+\beta\,dy+\gamma\,dz,
\]
prise le long d'une courbe fermée quelconque, soit nulle, problème tout à fait analogue à celui que nous avons traité dans le cas du plan. Les conditions nécessaires et suffisantes sont
\[
\frac{\partial\alpha}{\partial y}=\frac{\partial\beta}{\partial x},\qquad
\frac{\partial\beta}{\partial z}=\frac{\partial\gamma}{\partial y},\qquad
\frac{\partial\gamma}{\partial x}=\frac{\partial\alpha}{\partial z}.
\]

Si elles sont remplies, l'intégrale curviligne
\[
\int_{(x_0,y_0,z_0)}^{(x,y,z)}\alpha\,dx+\beta\,dy+\gamma\,dz
\]
\Folio{121}%
sera une fonction $u$ de $x$, $y$ et $z$, et l'on aura
\[
\frac{\partial u}{\partial x}=\alpha,\qquad
\frac{\partial u}{\partial y}=\beta,\qquad
\frac{\partial u}{\partial z}=\gamma.
\]

\Para{22.} Pour faire une seconde application de la formule de Stokes, considérons une courbe fermée $\mathrm{L}$ et un point $\mathrm{M}$ quelconque de coordonnées $a$, $b$, $c$ dans l'espace. Soit une surface quelconque $\mathrm{S}$ limitée par $\mathrm{L}$, et sur laquelle nous considérons deux côtés. Un élément $d\sigma$ de cette surface est vu sous un angle égal à
\[
\frac{\cos(r,n)}{r^2}\,d\sigma,
\]
en appelant $r$ la distance du point M à un point $\mathrm{P}(x,y,z)$ de l'élément, et en appelant $(r,n)$ l'angle fait par la direction $\overline{\mathrm{PM}}$ avec la direction de la normale en $\mathrm{P}$ à la surface. Ainsi compté, cet angle solide est positif ou négatif suivant que l'angle $(r,n)$ est aigu ou obtus. Or, en désignant par $\cos\alpha$, $\cos\beta$, $\cos\gamma$ les cosinus des angles de la normale avec les axes, nous aurons
\[
\cos(r,n)=\frac{a-x}{r}\cos\alpha+\frac{b-y}{r}\cos\beta+\frac{c-z}{r}\cos\gamma.
\]

La somme des angles solides pour tous les éléments $d\sigma$ de $\mathrm{S}$ sera donc
\[
\tag{19}
\mathrm{I}=\iint\left(\frac{a-x}{r^3}\cos\alpha+\frac{b-y}{r^3}\cos\beta+\frac{c-z}{r^3}\cos\gamma\right)d\sigma.
\]

Ce sera donc une intégrale de surface étendue à $\mathrm{S}$, et elle sera indépendante de $\mathrm{S}$, car on a
\[
\frac{\partial}{\partial x}\left(\frac{a-x}{r^3}\right)
+\frac{\partial}{\partial y}\left(\frac{b-y}{r^3}\right)
+\frac{\partial}{\partial z}\left(\frac{c-z}{r^3}\right)=0,
\]
\[
[r^2=(x-a)^2+(y-b)^2+(z-c)^2].
\]
On peut dire qu'elle représente l'angle solide (compté avec un signe) sous lequel du point $\mathrm{M}$ on voit le contour $\mathrm{C}$.

Cherchons d'abord, avant d'appliquer la formule de Stokes, quelle sera la valeur de l'intégrale (19) étendue à une surface fermée. Si le point $(a,b,c)$ est extérieur à la surface, cette intégrale sera nulle d'après le théorème fondamental (§~17). Supposons
\Folio{122}%
$(a,b,c)$ à l'intérieur de la surface, et intégrons sur le côté interne de celle-ci. L'intégrale est indépendante de la surface; prenons donc une sphère de rayon $\mathrm{R}$ ayant $(a,b,c)$ pour centre; l'intégrale devient
\[
\iint\frac{d\sigma}{\mathrm{R}^2}=4\pi.
\]

On a donc
\[
\iint\frac{\cos(r,n)\,d\sigma}{r^2}=4\pi,
\]
résultat bien simple, mais dont Gauss a tiré d'importantes conséquences, et dont la démonstration géométrique est immédiate.

Revenons maintenant à l'intégrale $\mathrm{I}$ étendue à une surface $\mathrm{S}$ limitée par un contour $\mathrm{C}$. D'après la formule de Stokes, on peut la remplacer par une intégrale curviligne prise le long de $\mathrm{C}$. Cette transformation serait compliquée et présenterait peu d'intérêt. Ce qui est au contraire d'une grande utilité dans diverses théories, et en particulier dans l'électromagnétisme, c'est d'exprimer les dérivées partielles de $\mathrm{I}$, considéré comme fonction de $a$, $b$ et $c$, par des intégrales curvilignes. Nous allons y parvenir immédiatement au moyen de la formule de Stokes.

Prenons, par exemple, la dérivée partielle de $\mathrm{I}$ par rapport à $a$, nous aurons
\[
\frac{\partial\mathrm{I}}{\partial a}=\iint\left[
\frac{\partial}{\partial a}\left(\frac{a-x}{r^3}\right)\cos\alpha+
\frac{\partial}{\partial a}\left(\frac{b-y}{r^3}\right)\cos\beta+
\frac{\partial}{\partial a}\left(\frac{c-z}{r^3}\right)\cos\gamma
\right]d\sigma.
\]
Nous devons chercher des fonctions $\alpha$, $\beta$, $\gamma$ de $x$, $y$, $z$ telles que
\[
\begin{aligned}
\frac{\partial\beta}{\partial z}-\frac{\partial\gamma}{\partial y}&=\frac{\partial}{\partial a}\left(\frac{a-x}{r^3}\right),\\[0.6em]
\frac{\partial\gamma}{\partial x}-\frac{\partial\alpha}{\partial z}&=\frac{\partial}{\partial a}\left(\frac{b-y}{r^3}\right),\\[0.6em]
\frac{\partial\alpha}{\partial y}-\frac{\partial\beta}{\partial x}&=\frac{\partial}{\partial a}\left(\frac{c-z}{r^3}\right).
\end{aligned}
\]

Or, prenons $\alpha=0$: nous devons choisir, s'il est possible, $\beta$ et $\gamma$ de manière à satisfaire aux équations
\[
\frac{\partial\gamma}{\partial x}=-\frac{3(b-y)(a-x)}{r^5},\qquad
\frac{\partial\beta}{\partial x}=+\frac{3(c-z)(a-x)}{r^5}
\]
\Folio{123}%
et
\[
\frac{\partial\beta}{\partial z}-\frac{\partial\gamma}{\partial y}=\frac{1}{r^3}-\frac{3(a-x)^2}{r^5}.
\]

Ces équations seront vérifiées si l'on prend
\[
\gamma=+\frac{y-b}{r^3},\qquad \beta=-\frac{z-c}{r^3},
\]
et, par suite, l'intégrale curviligne
\[
-\int_{\mathrm{C}}\alpha\,dx+\beta\,dy+\gamma\,dz
\]
se réduira ici à
\[
\int_{\mathrm{C}}\frac{(z-c)\,dy-(y-b)\,dz}{r^3}.
\]

On trouverait de la même manière
\[
\begin{aligned}
\frac{\partial \mathrm{I}}{\partial b}&=\int_{\mathrm{C}}\frac{(x-a)\,dz-(z-c)\,dx}{r^3},\\[0.7em]
\frac{\partial \mathrm{I}}{\partial c}&=\int_{\mathrm{C}}\frac{(y-b)\,dx-(x-a)\,dy}{r^3},
\end{aligned}
\]
formules d'un grand intérêt dans la théorie du magnétisme\footnote{On trouvera d'intéressantes applications géométriques de la formule de Stokes dans un Mémoire de M.~Kœnigs (\emph{Journal de Jordan}, 1889)}.

\Unit{4.VII}
\begin{headc}
\textbf{VII. --- Racines communes à trois équations.}
\end{headc}

\Para{23.} Nous ferons encore une application de la théorie des intégrales de surface, en cherchant une intégrale qui soit à rapprocher de l'intégrale curviligne étudiée au §~11 (Chap.~III). Prenons, à cet effet, trois fonctions continues $\mathrm{F}_1(x,y,z)$, $\mathrm{F}_2(x,y,z)$, $\mathrm{F}_3(x,y,z)$ des variables $x$, $y$, $z$, développables, dans le voisinage de toute valeur $x_0$, $y_0$, $z_0$ que nous aurons à considérer, en série ordonnée suivant les puissances croissantes de $x-x_0$, $y-y_0$ et $z-z_0$. Je forme l'intégrale de surface
\[
\mathrm{I}=\frac{1}{4\pi}\iint \mathrm{A}\,dy\,dz+\mathrm{B}\,dz\,dx+\mathrm{C}\,dx\,dy,
\]
\Folio{124}%
où
\[
\mathrm{A}=\frac{
\begin{vmatrix}
\mathrm{F}_1&\dfrac{\partial \mathrm{F}_1}{\partial y}&\dfrac{\partial \mathrm{F}_1}{\partial z}\\\noalign{\vskip 5pt}
\mathrm{F}_2&\dfrac{\partial \mathrm{F}_2}{\partial y}&\dfrac{\partial \mathrm{F}_2}{\partial z}\\\noalign{\vskip 5pt}
\mathrm{F}_3&\dfrac{\partial \mathrm{F}_3}{\partial y}&\dfrac{\partial \mathrm{F}_3}{\partial z}
\end{vmatrix}
}{(\mathrm{F}_1^2+\mathrm{F}_2^2+\mathrm{F}_3^2)^{\frac{3}{2}}},
\]
\[
\mathrm{B}=\frac{
\begin{vmatrix}
\mathrm{F}_1&\dfrac{\partial \mathrm{F}_1}{\partial z}&\dfrac{\partial \mathrm{F}_1}{\partial x}\\\noalign{\vskip 5pt}
\mathrm{F}_2&\dfrac{\partial \mathrm{F}_2}{\partial z}&\dfrac{\partial \mathrm{F}_2}{\partial x}\\\noalign{\vskip 5pt}
\mathrm{F}_3&\dfrac{\partial \mathrm{F}_3}{\partial z}&\dfrac{\partial \mathrm{F}_3}{\partial x}
\end{vmatrix}
}{(\mathrm{F}_1^2+\mathrm{F}_2^2+\mathrm{F}_3^2)^{\frac{3}{2}}},
\]
\[
\mathrm{C}=\frac{
\begin{vmatrix}
\mathrm{F}_1&\dfrac{\partial \mathrm{F}_1}{\partial x}&\dfrac{\partial \mathrm{F}_1}{\partial y}\\\noalign{\vskip 5pt}
\mathrm{F}_2&\dfrac{\partial \mathrm{F}_2}{\partial x}&\dfrac{\partial \mathrm{F}_2}{\partial y}\\\noalign{\vskip 5pt}
\mathrm{F}_3&\dfrac{\partial \mathrm{F}_3}{\partial x}&\dfrac{\partial \mathrm{F}_3}{\partial y}
\end{vmatrix}
}{(\mathrm{F}_1^2+\mathrm{F}_2^2+\mathrm{F}_3^2)^{\frac{3}{2}}}.
\]
Quelles que soient les fonctions $\mathrm{F}_1$, $\mathrm{F}_2$, $\mathrm{F}_3$, on aura l'identité
\[
\frac{\partial \mathrm{A}}{\partial x}+\frac{\partial \mathrm{B}}{\partial y}+\frac{\partial \mathrm{C}}{\partial z}=0,
\]
comme le montre un calcul un peu long, mais ne présentant aucune difficulté.

L'intégrale $\mathrm{I}$ étendue à une surface fermée ne change donc pas de valeur quand on déforme la surface $\mathrm{S}$ d'intégration sans rencontrer de points où $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$ cessent d'être continus. Il en résulte que l'intégrale $\mathrm{I}$ sera nulle, s'il n'y a pas de racines communes aux trois équations
\[
\begin{aligned}
\mathrm{F}_1(x,y,z)&=0,\\
\mathrm{F}_2(x,y,z)&=0,\\
\mathrm{F}_3(x,y,z)&=0
\end{aligned}
\]
à l'intérieur de $\mathrm{S}$.

\Folio{125}%
Supposons maintenant qu'il y ait à l'intérieur de $\mathrm{S}$ un point $\mathrm{P}$ correspondant à une racine commune aux trois équations. Au lieu de calculer $\mathrm{I}$ en intégrant le long de $\mathrm{S}$, nous pouvons intégrer le long d'une surface quelconque entourant le point $\mathrm{P}$. Or prenons ce point pour origine et développons $\mathrm{F}_1$, $\mathrm{F}_2$, $\mathrm{F}_3$ d'après la formule de Taylor,
\[
\begin{aligned}
\mathrm{F}_1(x,y,z)&=a_1x+b_1y+c_1z+\cdots,\\
\mathrm{F}_2(x,y,z)&=a_2x+b_2y+c_2z+\cdots,\\
\mathrm{F}_3(x,y,z)&=a_3x+b_3y+c_3z+\cdots.
\end{aligned}
\]

On montre, comme dans le cas de deux équations, que l'intégrale ne change pas de valeur, quand on réduit $\mathrm{F}_1$, $\mathrm{F}_2$, $\mathrm{F}_3$ aux termes du premier degré. L'intégrale $\mathrm{I}$ devient alors
\[
\mathrm{I}=\frac{\mathrm{D}}{4\pi}\iint
\frac{x\,dy\,dz+y\,dz\,dx+z\,dx\,dy}
{\left[(a_1x+b_1y+c_1z)^2+(a_2x+b_2y+c_2z)^2+(a_3x+b_3y+c_3z)^2\right]^{\frac{3}{2}}},
\]
en posant
\[
\mathrm{D}=\begin{vmatrix}
a_1&b_1&c_1\\
a_2&b_2&c_2\\
a_3&b_3&c_3
\end{vmatrix},
\]
qui est supposé différent de zéro et représente la valeur du déterminant fonctionnel
\[
\begin{vmatrix}
\dfrac{\partial \mathrm{F}_1}{\partial x}&\dfrac{\partial \mathrm{F}_1}{\partial y}&\dfrac{\partial \mathrm{F}_1}{\partial z}\\\noalign{\vskip 5pt}
\dfrac{\partial \mathrm{F}_2}{\partial x}&\dfrac{\partial \mathrm{F}_2}{\partial y}&\dfrac{\partial \mathrm{F}_2}{\partial z}\\\noalign{\vskip 5pt}
\dfrac{\partial \mathrm{F}_3}{\partial x}&\dfrac{\partial \mathrm{F}_3}{\partial y}&\dfrac{\partial \mathrm{F}_3}{\partial z}
\end{vmatrix}
\]
au point $\mathrm{P}$.

Pour calculer $\mathrm{I}$, prenons comme surface d'intégration l'ellipsoïde
\[
(a_1x+b_1y+c_1z)^2+(a_2x+b_2y+c_2z)^2+(a_3x+b_3y+c_3z)^2=1.
\]

En désignant par $\alpha$, $\beta$, $\gamma$ les angles faits par la normale extérieure à cette surface avec les axes, nous avons
\[
\mathrm{I}=\frac{\mathrm{D}}{4\pi}\iint(x\cos\alpha+y\cos\beta+z\cos\gamma)\,d\sigma,
\]
\Folio{126}%
ou, en appelant $r$ le rayon vecteur allant du centre de l'ellipsoïde à l'élément $d\sigma$, et $\varphi$ l'angle aigu fait par le rayon vecteur avec la normale,
\[
\mathrm{I}=\frac{\mathrm{D}}{4\pi}\iint r\cos\varphi\,d\sigma.
\]

Mais l'intégrale double, qui figure dans le second membre, est égale à trois fois la somme des pyramides élémentaires de sommet P et de base $d\sigma$, et par conséquent égale à trois fois le volume de l'ellipsoïde. Or celui-ci, comme on le reconnaît aisément, est égal à
\[
\frac{\dfrac{4}{3}\pi}{|\mathrm{D}|},
\]
$|\mathrm{D}|$ désignant la valeur absolue de $\mathrm{D}$. Nous aurons donc
\[
\mathrm{I}=\frac{\mathrm{D}}{|\mathrm{D}|}.
\]

D'où le résultat suivant, entièrement semblable à celui que nous avons obtenu dans le cas des deux équations:

\emph{L'intégrale} $\mathrm{I}$ \emph{est égale à la différence entre le nombre des racines contenues dans} $\mathrm{S}$, \emph{pour lesquelles le déterminant fonctionnel}
\[
\begin{vmatrix}
\dfrac{\partial \mathrm{F}_1}{\partial x}&\dfrac{\partial \mathrm{F}_1}{\partial y}&\dfrac{\partial \mathrm{F}_1}{\partial z}\\\noalign{\vskip 5pt}
\dfrac{\partial \mathrm{F}_2}{\partial x}&\dfrac{\partial \mathrm{F}_2}{\partial y}&\dfrac{\partial \mathrm{F}_2}{\partial z}\\\noalign{\vskip 5pt}
\dfrac{\partial \mathrm{F}_3}{\partial x}&\dfrac{\partial \mathrm{F}_3}{\partial y}&\dfrac{\partial \mathrm{F}_3}{\partial z}
\end{vmatrix}
\]
\emph{est positif, et le nombre des racines pour lesquelles ce déterminant est négatif.}

Le théorème précédent a été donné par M.~Kronecker, sous une forme différente, dans ses études sur les systèmes de fonctions de plusieurs variables (\emph{Monatsberichte der Academie der Wissenschaften zu Berlin}, 1869); il peut être étendu à un nombre quelconque d'équations.

On voit le rôle essentiel joué dans cette question par le signe
\Folio{127}%
du déterminant fonctionnel. Remarquons aussi que l'intégrale I prend une forme toute différente si, au lieu des trois équations primitives, on forme avec elles une combinaison linéaire. Par suite, l'intégrale qui, au signe près, ne devrait pas changer, ne se présente pas sous une forme invariante. Il semble donc que le résultat précédent, si intéressant qu'il soit, appelle encore de nouvelles recherches\Slp{p127a}.

\ornament

\clearpage
\Unit{c5}
\Folio{128}%
\ChapHead{CHAPITRE V.}{DES INTÉGRALES MULTIPLES.}

\Unit{5.I}
\begin{headc}
\textbf{I. --- Définition et propriétés fondamentales des intégrales multiples.}
\end{headc}

\Para{1.} D'une sommation double, on passe tout naturellement à une sommation d'un ordre $n$ de multiplicité étendue à $n$ variables. Prenons d'abord le cas de trois variables $x$, $y$, $z$ et considérons $x$, $y$, $z$ comme les coordonnées rectangulaires d'un point dans l'espace. Nous menons trois systèmes de plans respectivement parallèles aux plans de coordonnées. Ce réseau de plans découpe l'espace en parallélépipèdes rectangles. A chaque point $(x_i,y_k,z_l)$, nous associons le parallélépipède ayant pour côtés les expressions positives $(x_{i+1}-x_i)$, $(y_{k+1}-y_k)$, $(z_{l+1}-z_l)$. Soient maintenant un volume $\mathrm{V}$ et $f(x,y,z)$ une fonction continue de $x,y,z$; je forme la somme triple
\[
\sum\sum\sum f(x_i,y_k,z_l)(x_{i+1}-x_i)(y_{k+1}-y_k)(z_{l+1}-z_l),
\]
étendue à tous les points $(x_i,y_k,z_l)$ situés à l'intérieur du volume. On démontrera, comme dans le cas de deux dimensions (Chap.~IV), que cette somme a une limite toujours la même, quelle que soit la loi suivant laquelle les parallélépipèdes tendent vers zéro. Rien n'est à changer au mode de raisonnement. Nous aurons certains parallélépipèdes \emph{irréguliers}, c'est-à-dire sortant partiellement du volume $\mathrm{V}$, comme nous avions précédemment des rectangles irréguliers. La somme des volumes de ces parallélépipèdes irréguliers tend vers zéro; pour le voir, on pourrait étendre au cas actuel la première démonstration employée (Chap.~IV, \S~6),
\Folio{129}%
mais la discussion serait minutieuse. La seconde, au contraire, s'étendra d'elle-même; nous supposerons la surface $\mathrm{S}$ comprise dans le volume limité par deux surfaces polyédrales variables, l'une extérieure, l'autre intérieure à $\mathrm{S}$, ces surfaces étant telles que le volume compris puisse toujours être rendu moindre qu'une quantité $\varepsilon$ donnée à l'avance. Dans ces conditions, les parallélépipèdes irréguliers, à partir d'un certain moment, sont tous compris entre ces deux surfaces polyédrales et, par suite, la somme des volumes de ces parallélépipèdes tend vers zéro. La limite obtenue se représentera par
\[
\tag{1}
\iiint f(x,y,z)\,dx\,dy\,dz,
\]
et on dira que cette intégrale triple est étendue au volume $\mathrm{V}$.

Quand on passe à un nombre $n$ de dimensions, l'image géométrique fait défaut, mais l'extension n'en est pas moins possible. Dans une \emph{multiplicité} à $n$ dimensions, nous considérons l'ensemble continu des valeurs des $n$ grandeurs $x_1$, $x_2$, $\ldots$, $x_n$, satisfaisant à une ou plusieurs inégalités de la forme
\[
\tag{2}
\varphi(x_1,x_2,\ldots,x_n)>0,
\]
et nous supposons que les valeurs des $x$, satisfaisant à ces inégalités, restent inférieures, en valeur absolue, à un nombre fixe. Telle serait, par exemple, la multiplicité définie par l'unique inégalité
\[
x_1^2+x_2^2+\ldots+x_n^2<\mathrm{R}^2.
\]

Soit maintenant une succession de valeurs croissantes de $x_1$, puis de $x_2$, $\ldots$ et de $x_n$. Nous formons la somme multiple
\[
\sum\sum\cdots\sum f(x_1,x_2,\ldots,x_n)\,\Delta x_1\,\Delta x_2\ldots\Delta x_n,
\]
$\Delta x_1$ désignant l'accroissement positif de $x_1$ quand on passe de la valeur désignée d'une manière générale par $x_1$ à la suivante, et pareillement pour $\Delta x_2$, $\ldots$, $\Delta x_n$. Cette somme est étendue aux valeurs considérées de $x_1,x_2,\ldots,x_n$ satisfaisant aux inégalités (2). Elle a une limite que l'on représente par
\[
\int\!\int\cdots\int f(x_1,x_2,\ldots,x_n)\,dx_1\,dx_2\ldots dx_n:
\]
\Folio{130}%
c'est une intégrale multiple d'ordre $n$, étendue au \emph{continuum} défini par les inégalités (2).

\Para{2.} Revenons, pour plus de simplicité, aux intégrales triples. Le calcul de l'intégrale (1) se ramènera à un calcul d'intégrales simples. Effectuant d'abord la sommation en laissant $x$ et $y$ constants, et faisant tendre seulement les $dz$ vers zéro, nous écrirons l'intégrale sous la forme
\[
\iint dx\,dy\int f(x,y,z)\,dz.
\]

Une parallèle à l'axe des $z$ correspondant à un système de valeurs $(x,y)$ rencontrera la surface en un nombre pair de points, qui pourra être variable~: supposons qu'il y ait quatre points, et soient $z_1$, $z_2$, $z_3$, $z_4$ les valeurs correspondantes de $z$ $(z_1<z_2<z_3<z_4)$ qui sont, en général, des fonctions de $x$ et $y$.

On aura à prendre l'intégrale
\[
\int f(x,y,z)\,dz,
\]
entre $z_1$ et $z_2$, puis entre $z_3$ et $z_4$; c'est en effet pour ces valeurs de $z$ que l'on sera à l'intérieur du volume. Posons
\[
\int_{z_1}^{z_2} f(x,y,z)\,dz+\int_{z_3}^{z_4} f(x,y,z)\,dz=\Phi(x,y).
\]

Il nous reste à faire la sommation double
\[
\iint\Phi(x,y)\,dx\,dy,
\]
étendue, dans le plan des $(x,y)$, à l'aire limitée par le contour apparent de la surface sur ce plan.

\Para{3.} Le changement des variables de sommation se fera dans une intégrale triple, en suivant les mêmes principes que pour les intégrales doubles. On suppose que les trois équations
\[
\begin{aligned}
x&=f(u,v,w),\\
y&=\varphi(u,v,w),\\
z&=\psi(u,v,w)
\end{aligned}
\]
\Folio{131}%
établissent une correspondance uniforme entre un volume $\mathrm{V}$ rapporté aux axes $(x,y,z)$ et un volume $\mathrm{U}$ rapporté à des axes $(u,v,w)$. Dans ces conditions, le déterminant fonctionnel
\[
\mathrm{D}=
\begin{vmatrix}
\dfrac{\partial f}{\partial u}&\dfrac{\partial f}{\partial v}&\dfrac{\partial f}{\partial w}\\\noalign{\vskip 5pt}
\dfrac{\partial\varphi}{\partial u}&\dfrac{\partial\varphi}{\partial v}&\dfrac{\partial\varphi}{\partial w}\\\noalign{\vskip 5pt}
\dfrac{\partial\psi}{\partial u}&\dfrac{\partial\psi}{\partial v}&\dfrac{\partial\psi}{\partial w}
\end{vmatrix}
\]
est différent de zéro pour tous les points du volume $\mathrm{U}$.

Pour effectuer le changement de variable, on écrira l'intégrale sous la forme
\[
\int dz\iint\mathrm{F}(x,y,z)\,dx\,dy,
\]
et, laissant $z$ constant, on remplacera les variables $x$ et $y$ par $u$ et $v$.

Pour cela, nous calculerons le déterminant fonctionnel de $x$ et $y$ par rapport à $u$ et $v$, en considérant $w$ comme une fonction de ces variables satisfaisant à la relation
\[
z=\psi(u,v,w),
\]
où $z$ est, pour le moment, une constante. Remplaçant alors l'élément $dx\,dy$ par l'élément $\dfrac{\mathrm{D}}{\dfrac{\partial\psi}{\partial w}}\,du\,dv$, nous avons l'intégrale
\[
\iiint\mathrm{F}(x,y,z)\,\frac{\mathrm{D}}{\dfrac{\partial\psi}{\partial w}}\,dz\,du\,dv.
\]

Laissant ensuite $u$ et $v$ constant, on remplace $dz$ par $\dfrac{\partial\psi}{\partial w}\,dw$, et nous obtenons l'intégrale
\[
\iiint\mathrm{F}(x,y,z)\,\mathrm{D}\,du\,dv\,dw.
\]

Nous n'avons pas tenu compte des signes; le produit $dx\,dy\,dz$ dans l'intégrale proposée étant positif, si nous considérons auss\Sic{p131a} $du\,dv\,dw$ comme positif, il faut remplacer
\[
dx\,dy\,dz\qquad\text{par}\qquad\varepsilon\,\mathrm{D}\,du\,dv\,dw,
\]
\Folio{132}%
$\varepsilon$ étant $\pm1$, suivant que $\mathrm{D}$ est positif ou négatif. Finalement on a
\[
\iiint\mathrm{F}(x,y,z)\,dx\,dy\,dz=\iiint\mathrm{F}(f,\varphi,\psi)\,\varepsilon\,\mathrm{D}\,du\,dv\,dw,
\]
la seconde intégrale étant étendue au volume $\mathrm{U}$.

\Para{4.} Arrêtons-nous sur le cas où $\mathrm{F}=1$. L'intégrale
\[
\tag*{(3}
\iiint dx\,dy\,dz
\]
étendue à $\mathrm{V}$ sera, par définition, le volume contenu dans la surface qui limite $\mathrm{V}$. On peut la ramener à l'intégrale double
\[
\iint(z_2-z_1)\,dx\,dy,
\]
en nous bornant au cas où une parallèle à l'axe des $z$ rencontre la surface limite en deux points dont les $z$ sont $z_1$ et $z_2$ $(z_1<z_2)$.

L'intégrale (3) est indépendante du système d'axes de coordonnées rectangulaires, auquel est rapportée la surface. Si l'on fait en effet un changement d'axes, les nouvelles coordonnées $x'$, $y'$, $z'$ sont des fonctions linéaires des anciennes, et le déterminant fonctionnel est égal à $\pm1$; on a donc, d'après la règle relative au changement de variables,
\[
\iiint dx\,dy\,dz=\iiint dx'\,dy'\,dz'.
\]

On aura souvent à remplacer les coordonnées rectangulaires par les coordonnées polaires $\rho$, $\theta$, $\psi$. Les formules sont
\[
x=\rho\sin\theta\cos\psi,\qquad y=\rho\sin\theta\sin\psi,\qquad z=\rho\cos\theta,
\]
et, par suite,
\[
dx\,dy\,dz=\rho^2\sin\theta\,d\rho\,d\theta\,d\psi.
\]

Soit, par exemple, à calculer le volume $\mathrm{V}$ d'une sphère de rayon $\mathrm{R}$; on aura
\[
\mathrm{V}=\int_0^{\mathrm{R}}\int_0^\pi\int_0^{2\pi}\rho^2\sin\theta\,d\rho\,d\theta\,d\psi=\frac{4}{3}\pi\mathrm{R}^3.
\]

\Unit{5.II}
\Folio{133}%
\begin{headc}
\textbf{II. --- Cas où la fonction devient infinie ou indéterminée.}
\end{headc}

\Para{5.} Il a toujours été essentiellement supposé, dans tout ce qui précède, tant pour les intégrales doubles que pour les intégrales multiples, que la fonction qui figure sous le signe d'intégration restait finie et déterminée dans toute l'étendue du champ d'intégration. En prenant d'abord une intégrale double, supposons que la fonction $f(x,y)$ devienne infinie ou indéterminée en un point $(a,b)$ à l'intérieur du champ d'intégration $\mathrm{D}$~: dans quels cas y aura-t-il lieu d'attribuer un sens à l'intégrale
\[
\iint f(x,y)\,dx\,dy?
\]

Traçons autour du point $(a,b)$ une petite courbe fermée $\gamma$, et étendons l'intégrale précédente à la portion du domaine $\mathrm{D}$ extérieure à cette courbe. Si cette intégrale tend vers une limite toujours la même quand la courbe $\gamma$ tend vers zéro en se rapprochant indéfiniment du point $(a,b)$ \emph{suivant une loi quelconque}, on dira que l'intégrale a un sens et représente précisément cette limite. Le point $(a,b)$ peut d'ailleurs être sur le périmètre de $\mathrm{D}$~: on considérera un arc $\gamma$ autour de ce point et à l'intérieur de ce domaine.

Soit, par exemple, à calculer l'intégrale double
\[
\int_0^a\int_0^{a'}\frac{\partial^2\mathrm{V}}{\partial x\,\partial y}\,dx\,dy
\qquad(a>0,\quad a'>0),
\]
$\mathrm{V}(x,y)$ étant une fonction que je supposerai d'abord continue dans le rectangle d'intégration et sur son périmètre. L'intégrale se calcule immédiatement et l'on obtient
\[
\mathrm{V}(a,a')+\mathrm{V}(0,0)-\mathrm{V}(0,a')-\mathrm{V}(a,0).
\]

Supposons maintenant que $\mathrm{V}(x,y)$ soit infinie ou indéterminée pour $x=0$, $y=0$. Nous détacherons du rectangle $(a,a')$ un petit rectangle dont les côtés, suivant les axes, soient respectivement $\varepsilon$ et $\varepsilon'$.

L'intégrale
\[
\iint\frac{\partial^2\mathrm{V}}{\partial x\,\partial y}\,dx\,dy,
\]
\Folio{134}%
étendue au rectangle primitif diminué de ce petit rectangle sera, comme le donne un calcul immédiat,
\[
\mathrm{V}(a,a')-\mathrm{V}(a,0)-\mathrm{V}(0,a')+\mathrm{V}(\varepsilon,0)+\mathrm{V}(0,\varepsilon')-\mathrm{V}(\varepsilon,\varepsilon').
\]

Or, quand $\varepsilon$ et $\varepsilon'$ tendent vers zéro, l'expression
\[
\mathrm{V}(\varepsilon,0)+\mathrm{V}(0,\varepsilon')-\mathrm{V}(\varepsilon,\varepsilon')
\]
peut être ou infinie, ou avoir une limite variable avec la limite du rapport $\dfrac{\varepsilon'}{\varepsilon}$.

C'est ce que va nous montrer un exemple très simple. Soit
\[
\mathrm{V}=\arctang\frac{y}{x};
\]
nous aurons l'intégrale double
\[
\tag{4}
\iint\frac{(y^2-x^2)}{(x^2+y^2)^2}\,dx\,dy;
\]
sa valeur étendue au rectangle $(a,a')$ diminué du rectangle $(\varepsilon,\varepsilon')$ sera, en prenant des $\arctang$ compris entre $0$ et $\dfrac{\pi}{2}$,
\[
\arctang\frac{a'}{a}-\arctang\frac{\varepsilon'}{\varepsilon},
\]
qui dépend de la limite de $\dfrac{\varepsilon'}{\varepsilon}$. On doit donc considérer que l'intégrale (4) étendue au rectangle $(a,a')$ n'a aucun sens.

\Para{6.} Les considérations qui précèdent sont à rapprocher de la remarque faite dans le calcul des intégrales doubles, d'après laquelle on peut faire les intégrations dans un ordre arbitraire. Ce résultat suppose essentiellement que la fonction sous le signe d'intégration reste finie et bien déterminée. Prenons, par exemple, \emph{sans précaution}, l'intégrale
\[
\int_0^a\int_0^{a'}\frac{(y^2-x^2)\,dx\,dy}{(x^2+y^2)^2}.
\]

On peut la calculer en sommant d'abord par rapport à $y$ puis par rapport à $x$. Ceci revient, dans notre calcul précédent, à poser
\Folio{135}%
$\varepsilon'=a'$, puis à faire tendre $\varepsilon$ vers zéro. L'intégrale, ainsi calculée, sera donc égale à
\[
\arctang\frac{a'}{a}-\frac{\pi}{2}.
\]

Au contraire, faisons d'abord la sommation par rapport à $x$, puis par rapport à $y$. Ceci revient à faire $\varepsilon=a$ et à faire tendre $\varepsilon'$ vers zéro, ce qui nous donne
\[
\arctang\frac{a'}{a}.
\]

Les deux valeurs ainsi trouvées sont inégales.

\Para{7.} Pour les intégrales triples, on peut évidemment développer des considérations analogues.

Si, par exemple, la fonction devient infinie en un point, il faudra isoler ce point par un petit volume le comprenant, et étudier ensuite la limite de l'intégrale quand ce volume tend vers zéro. Soit, par exemple, l'intégrale
\[
\iiint\frac{dx\,dy\,dz}{\sqrt{x^2+y^2+z^2}},
\]
étendue à un volume $\mathrm{V}$ comprenant l'origine à son intérieur. Doit-on attribuer un sens à cette intégrale? L'emploi des coordonnées polaires nous permet de répondre immédiatement~: l'intégrale devient
\[
\iiint\rho\sin\theta\,d\rho\,d\theta\,d\psi
\]
et toute difficulté a disparu; l'intégrale aura un sens.

Des circonstances un peu différentes peuvent encore se présenter; la fonction sous le signe d'intégration pourrait devenir infinie ou indéterminée, non seulement en des points isolés, mais le long de certaines lignes ou de certaines surfaces. On isolera toujours les singularités, soit par une sorte de tube entourant la ligne singulière, soit par deux surfaces infiniment rapprochées de la surface singulière.

\Unit{5.III}
\Folio{136}%
\begin{headc}
\textbf{III. --- Quelques formules relatives aux intégrales triples.}
\end{headc}

\Para{8.} Soient $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$ trois fonctions de $x,y,z$ continues, ainsi que leurs dérivées partielles; j'envisage l'intégrale triple, étendue à un volume $\mathrm{V}$ limité par la surface $\mathrm{S}$,
\[
\iiint\left(\frac{\partial\mathrm{A}}{\partial x}+\frac{\partial\mathrm{B}}{\partial y}+\frac{\partial\mathrm{C}}{\partial z}\right)dx\,dy\,dz;
\]
nous nous proposons de montrer qu'on peut la remplacer par une intégrale de surface.

Prenons en effet le premier terme
\[
\iiint\frac{\partial\mathrm{A}}{\partial x}\,dx\,dy\,dz
=\iint dy\,dz\int\frac{\partial\mathrm{A}}{\partial x}\,dx.
\]

Pour simplifier, supposons la surface seulement rencontrée en deux points par une parallèle à l'axe des $x$; soient $x_1$ et $x_2$ $(x_1<x_2)$ les abscisses de ces points pour une valeur donnée de $y$ et $z$~: nous les appellerons le point \emph{un} et le point \emph{deux}. L'intégrale triple sera égale à l'intégrale double
\[
\tag{5}
\iint[\mathrm{A}(x_2,y,z)-\mathrm{A}(x_1,y,z)]\,dy\,dz,
\]
cette intégrale double étant étendue au contour apparent de la surface sur le plan des $yz$. Considérons, d'autre part, l'intégrale de surface
\[
\iint\mathrm{A}(x,y,z)\,dy\,dz,
\]
prise sur le côté extérieur de la surface $\mathrm{S}$. Cette intégrale de surface n'est autre chose que l'intégrale (5), car pour le point \emph{un} la normale extérieure à la surface fait un angle obtus avec l'axe des $x$, tandis qu'elle fait un angle aigu pour le point \emph{deux}. Nous aurons de la même manière
\[
\begin{aligned}
\iiint\frac{\partial\mathrm{B}}{\partial y}\,dx\,dy\,dz&=\iint\mathrm{B}\,dx\,dz,\\
\iiint\frac{\partial\mathrm{C}}{\partial z}\,dx\,dy\,dz&=\iint\mathrm{C}\,dy\,dx,
\end{aligned}
\]
les intégrales dans les seconds membres étant encore des intégrales
\Folio{137}%
de surface étendues au côté extérieur de la surface $\mathrm{S}$. \emph{De là résulte la formule importante et absolument générale que nous voulions obtenir}
\[
\tag{6}
\left\{
\begin{aligned}
&\iiint\left(\frac{\partial\mathrm{A}}{\partial x}+\frac{\partial\mathrm{B}}{\partial y}+\frac{\partial\mathrm{C}}{\partial z}\right)dx\,dy\,dz\\
&\qquad=\iint(\mathrm{A}\,dy\,dz+\mathrm{B}\,dz\,dx+\mathrm{C}\,dx\,dy).
\end{aligned}
\right.
\]

\Para{9.} La formule précédente permet de résoudre très simplement le problème suivant déjà traité~: \emph{Quelle est la condition pour qu'une intégrale de surface ne dépende que du contour limitant la surface sur laquelle on intègre?} Nous avons vu que cette question revient à déterminer la condition pour que l'intégrale
\[
\iint\mathrm{A}\,dy\,dz+\mathrm{B}\,dz\,dx+\mathrm{C}\,dx\,dy,
\]
prise le long de toute surface fermée, soit nulle. On a, par suite, en se reportant à la formule (6),
\[
\iiint\left(\frac{\partial\mathrm{A}}{\partial x}+\frac{\partial\mathrm{B}}{\partial y}+\frac{\partial\mathrm{C}}{\partial z}\right)dx\,dy\,dz=0,
\]
cette intégrale étant étendue à un volume quelconque, ce qui exige
\[
\frac{\partial\mathrm{A}}{\partial x}+\frac{\partial\mathrm{B}}{\partial y}+\frac{\partial\mathrm{C}}{\partial z}=0.
\]

Une autre application de la formule (6) s'obtient en faisant
\[
\mathrm{A}=x,\qquad\mathrm{B}=y,\qquad\mathrm{C}=z,
\]
ce qui donne
\[
\iiint dx\,dy\,dz=\frac{1}{3}\iint x\,dy\,dz+y\,dz\,dx+z\,dx\,dy.
\]

On peut, par conséquent, exprimer le volume limité par une surface fermée sous forme d'intégrale double étendue à cette surface, et ce résultat est à rapprocher de l'expression d'une aire plane à l'aide d'une intégrale curviligne.

\Para{10.} La formule (6) va nous conduire à une relation célèbre,
\Folio{138}%
connue sous le nom de théorème de Green. Envisageons l'intégrale
\[
\mathrm{I}=\iiint\left(
\frac{\partial\mathrm{U}}{\partial x}\frac{\partial\mathrm{V}}{\partial x}
+\frac{\partial\mathrm{U}}{\partial y}\frac{\partial\mathrm{V}}{\partial y}
+\frac{\partial\mathrm{U}}{\partial z}\frac{\partial\mathrm{V}}{\partial z}
\right)dx\,dy\,dz,
\]
$\mathrm{U}$ et $\mathrm{V}$ étant deux fonctions continues dans un volume limité par une surface fermée $\mathrm{S}$. De l'identité
\[
\frac{\partial\mathrm{U}}{\partial x}\frac{\partial\mathrm{V}}{\partial x}
=\frac{\partial}{\partial x}\left(\mathrm{U}\frac{\partial\mathrm{V}}{\partial x}\right)
-\mathrm{U}\frac{\partial^2\mathrm{V}}{\partial x^2},
\]
et des identités analogues obtenues en remplaçant successivement $x$ par $y$ et $z$, on déduit, en posant $\Delta\mathrm{V}=\dfrac{\partial^2\mathrm{V}}{\partial x^2}+\dfrac{\partial^2\mathrm{V}}{\partial y^2}+\dfrac{\partial^2\mathrm{V}}{\partial z^2}$,
\[
\begin{aligned}
\mathrm{I}={}&\iiint\left[
\frac{\partial}{\partial x}\left(\mathrm{U}\frac{\partial\mathrm{V}}{\partial x}\right)
+\frac{\partial}{\partial y}\left(\mathrm{U}\frac{\partial\mathrm{V}}{\partial y}\right)
+\frac{\partial}{\partial z}\left(\mathrm{U}\frac{\partial\mathrm{V}}{\partial z}\right)
\right]dx\,dy\,dz\\
&-\iiint\mathrm{U}\Delta\mathrm{V}\,dx\,dy\,dz.
\end{aligned}
\]

La formule (6) permet de remplacer la première de ces intégrales par l'intégrale de surface
\[
\iint\mathrm{U}\left(
\frac{\partial\mathrm{V}}{\partial x}\cos\alpha+
\frac{\partial\mathrm{V}}{\partial y}\cos\beta+
\frac{\partial\mathrm{V}}{\partial z}\cos\gamma
\right)d\sigma,
\]
en introduisant les angles $\alpha$, $\beta$, $\gamma$ faits par la direction de la normale extérieure à la surface avec les axes de coordonnées. Nous aurons donc
\[
\mathrm{I}=\iint\mathrm{U}\left(
\frac{\partial\mathrm{V}}{\partial x}\cos\alpha+
\frac{\partial\mathrm{V}}{\partial y}\cos\beta+
\frac{\partial\mathrm{V}}{\partial z}\cos\gamma
\right)d\sigma-\iiint\mathrm{U}\Delta\mathrm{V}\,dx\,dy\,dz.
\]

La quantité entre crochets dans l'intégrale double peut être écrite sous une forme plus condensée, en introduisant la dérivée dans le sens de la normale. Nous appellerons, d'une manière générale, dérivée d'une fonction $\mathrm{V}$ en un point $\mathrm{A}(x,y,z)$, dans la direction $\mathrm{A}n$ menée par le point $\mathrm{A}$, la limite du rapport de l'accroissement de la fonction, quand on passe du point $\mathrm{A}$ à un point infiniment voisin $\mathrm{A}'$ sur la direction $\mathrm{A}n$, à la distance positive $\mathrm{AA}'=dn$~: on désigne cette dérivée par $\dfrac{d\mathrm{V}}{dn}$. Soient $\alpha$, $\beta$, $\gamma$ les cosinus directeurs de la demi-droite $\mathrm{A}n$; on a évidemment
\[
\frac{d\mathrm{V}}{dn}
=\frac{\partial\mathrm{V}}{\partial x}\frac{dx}{dn}
+\frac{\partial\mathrm{V}}{\partial y}\frac{dy}{dn}
+\frac{\partial\mathrm{V}}{\partial z}\frac{dz}{dn}
=\frac{\partial\mathrm{V}}{\partial x}\cos\alpha
+\frac{\partial\mathrm{V}}{\partial y}\cos\beta
+\frac{\partial\mathrm{V}}{\partial z}\cos\gamma.
\]

\Folio{139}%
En chaque point de la surface $\mathrm{S}$, introduisons la dérivée de $\mathrm{V}$ par rapport à la normale extérieure au volume que limite $\mathrm{S}$, la valeur de $\mathrm{I}$ devient
\[
\mathrm{I}=\iint\mathrm{U}\frac{d\mathrm{V}}{dn}\,d\sigma-\iiint\mathrm{U}\Delta\mathrm{V}\,dx\,dy\,dz,
\]
formule intéressante en elle-même, mais surtout en ce qu'elle nous donne de suite, en permutant $\mathrm{U}$ et $\mathrm{V}$ et retranchant, la relation
\[
\iint\left(\mathrm{U}\frac{d\mathrm{V}}{dn}-\mathrm{V}\frac{d\mathrm{U}}{dn}\right)d\sigma
-\iiint(\mathrm{U}\Delta\mathrm{V}-\mathrm{V}\Delta\mathrm{U})\,dx\,dy\,dz=0.
\]

Si nous voulons introduire les dérivées dans la direction de la normale \emph{intérieure} à la surface, il suffira de changer le signe du premier terme, et on aura la formule définitive, dite \emph{formule de Green},
\[
\iint\left(\mathrm{U}\frac{d\mathrm{V}}{dn}-\mathrm{V}\frac{d\mathrm{U}}{dn}\right)d\sigma
+\iiint(\mathrm{U}\Delta\mathrm{V}-\mathrm{V}\Delta\mathrm{U})\,dx\,dy\,dz=0.
\]

Cette formule est générale; elle a lieu quel que soit le nombre des surfaces qui limitent le volume. Il importe seulement, dans son application, de prendre toujours les dérivées $\dfrac{d\mathrm{U}}{dn}$, $\dfrac{d\mathrm{V}}{dn}$ dans le sens de la normale \emph{intérieure au volume que l'on étudie}. Si, par exemple, nous considérons l'espace compris entre deux sphères concentriques, l'intégrale double qui figure dans la formule de Green se composera d'une somme de deux intégrales. Pour la sphère extérieure les dérivées devront être prises dans le sens de la normale intérieure à la sphère qui est en même temps la normale intérieure au volume étudié; pour la sphère intérieure, au contraire, les dérivées devront être prises dans le sens de la normale extérieure à cette sphère, qui est le sens de la normale intérieure au volume compris entre les deux sphères.

\ornament

\clearpage
\Unit{c6}
\Folio{141}%
\PartHead{DEUXIÈME PARTIE.}{L'ÉQUATION DE LAPLACE ET SES APPLICATIONS.\\DÉVELOPPEMENTS EN SÉRIES.}
\ChapHead{CHAPITRE VI.}{DE L'ÉQUATION DE LAPLACE.}

\Unit{6.I}
\begin{headc}\textbf{I. --- Formule fondamentale. Énoncé du principe de Dirichlet.}\end{headc}

\Para{1.} L'équation suivante
\[
\frac{\partial^2 \mathrm{U}}{\partial x^2}+\frac{\partial^2 \mathrm{U}}{\partial y^2}+\frac{\partial^2 \mathrm{U}}{\partial z^2}=0,
\]
qu'on peut appeler l'\emph{équation de Laplace}, joue dans plusieurs théories un rôle très important, et nous aurons, dans ce Livre même, l'occasion de la rencontrer en étudiant la théorie de l'attraction. Nous allons, comme application des transformations générales faites sur les intégrales multiples, étudier les principales propriétés des fonctions satisfaisant à cette équation.

Une première relation nous sera de suite fournie par l'application du théorème de Green.

Désignons par $\mathrm{U}$ et $\mathrm{V}$ deux fonctions continues, ainsi que leurs dérivées partielles des deux premiers ordres, dans un volume limité par une ou plusieurs surfaces. La formule de Green nous
\Folio{142}%
donne immédiatement, si $\mathrm{U}$ et $\mathrm{V}$ satisfont à l'équation de Laplace,
\[
\tag{1}\iint\left(\mathrm{U}\frac{d\mathrm{V}}{dn}-\mathrm{V}\frac{d\mathrm{U}}{dn}\right)d\sigma=0,
\]
et cette intégrale pourra être une somme d'intégrales prises comme il a été dit plus haut, si le volume envisagé est limité par plusieurs surfaces.

Avant de déduire une conséquence fondamentale de cette formule, faisons quelques remarques :

D'abord, si l'on fait dans la formule précédente $\mathrm{U}=1$, on aura
\[
\tag{2}\iint\frac{d\mathrm{V}}{dn}\,d\sigma=0.
\]

Ainsi, si une fonction continue $\mathrm{V}$ satisfait à l'équation $\Delta \mathrm{V}=0$, l'intégrale (2), prise pour toute surface fermée, est nulle.

En second lieu, une solution particulière de l'équation de Laplace nous est donnée par
\[
\mathrm{U}=\frac{1}{r},\qquad r=\sqrt{(x-a)^2+(y-b)^2+(z-c)^2},
\]
$a,b,c$ désignant trois constantes arbitraires ; c'est ce qui se vérifie immédiatement.

Enfin, en désignant d'une manière générale par $\mathrm{P}$ le point de coordonnées $x,y,z$, par $\mathrm{A}$ le point $(a,b,c)$, et par $\mathrm{P}n$ une droite menée par le point $\mathrm{P}$, cherchons quelle sera la dérivée de $\frac{1}{r}$ dans cette direction. On aura
\[
\frac{d\left(\frac{1}{r}\right)}{dn}=-\frac{1}{r^2}\frac{dr}{dn};
\]
or
\[
r^2=(x-a)^2+(y-b)^2+(z-c)^2;
\]
par suite,
\[
r\frac{dr}{dn}=(x-a)\frac{dx}{dn}+(y-b)\frac{dy}{dn}+(z-c)\frac{dz}{dn},
\]
d'où se conclut
\[
\frac{dr}{dn}=-\cos(r,n),
\]
\Folio{143}%
en désignant par $(r,n)$ l'angle fait par la direction $\overline{\mathrm{PA}}$ avec la direction $\overline{\mathrm{P}n}$. On a donc
\[
\frac{d\left(\frac{1}{r}\right)}{dn}=\frac{\cos(r,n)}{r^2}.
\]

\Para{2.} Ces remarques faites, soit $\mathrm{V}$ une solution quelconque de l'équation $\Delta \mathrm{V}=0$, continue dans un volume limité par une ou plusieurs surfaces $\mathrm{S}$ ; considérons la fonction
\[
\mathrm{U}=\frac{1}{r},
\]
le point $\mathrm{A}(a,b,c)$ étant à l'intérieur du volume.

La formule (1) n'est pas applicable aux deux fonctions $\frac{1}{r}$ et $\mathrm{V}$, puisque la première n'est pas continue dans le volume que nous étudions ; mais décrivons autour de $\mathrm{A}$ une sphère et envisageons le volume compris dans le volume initial et extérieur à cette sphère $\Sigma$. Nous pourrons alors appliquer la formule (1) qui s'écrira
\[
\iint\limits_{\mathrm{S}}\left(\frac{1}{r}\frac{d\mathrm{V}}{dn}-\mathrm{V}\frac{d\frac{1}{r}}{dn}\right)d\sigma+\iint\limits_\Sigma\left(\frac{1}{r}\frac{d\mathrm{V}}{dn}-\mathrm{V}\frac{d\frac{1}{r}}{dn}\right)d\sigma=0.
\]

La première intégrale est étendue aux surfaces $\mathrm{S}$ limitant le volume, et la seconde à la sphère $\Sigma$. Les dérivées qui figurent dans cette dernière sont prises dans la direction de la normale extérieure à la sphère ; si nous les supposons prises sur la normale intérieure à la sphère, nous devrons changer le signe de l'intégrale et écrire
\[
\tag{3}\iint\limits_\Sigma\left(\frac{1}{r}\frac{d\mathrm{V}}{dn}-\mathrm{V}\frac{d\frac{1}{r}}{dn}\right)d\sigma=\iint\limits_{\mathrm{S}}\left(\frac{1}{r}\frac{d\mathrm{V}}{dn}-\mathrm{V}\frac{d\frac{1}{r}}{dn}\right)d\sigma.
\]

La première intégrale ne doit pas dépendre du rayon de la sphère $\Sigma$ ; elle a une valeur très simple que nous allons calculer. Tout d'abord, $r$ étant constant sur $\Sigma$, le premier terme de cette intégrale est égal à
\[
\frac{1}{r}\iint\limits_\Sigma\frac{d\mathrm{V}}{dn}\,d\sigma,
\]
et par suite est nul, d'après ce que nous avons dit (\S~1).

\Folio{144}%
Le premier membre de (3) se réduit donc à
\[
\tag{4}-\iint\limits_\Sigma \mathrm{V}\frac{d\frac{1}{r}}{dn}\,d\sigma=-\frac{1}{r^2}\iint\limits_\Sigma \mathrm{V}\cos(r,n)\,d\sigma=-\frac{1}{r^2}\iint\limits_\Sigma \mathrm{V}\,d\sigma,
\]
puisque, sur la sphère, $\cos(r,n)=1$.

Soient, d'autre part, sur la sphère $\Sigma$ de rayon $r$, $\mathrm{M}$ et $m$ le maximum et le minimum de la fonction, l'intégrale double
\[
\iint \mathrm{V}\,d\sigma
\]
sera comprise entre $\mathrm{M}.4\pi r^2$ et $m.4\pi r^2$. L'intégrale (4) sera donc comprise entre
\[
-4\pi \mathrm{M}\quad\text{et}\quad-4\pi m.
\]

Mais le rayon $r$ est arbitraire et peut tendre vers zéro ; $\mathrm{M}$ et $m$ diffèrent donc aussi peu qu'on veut de $\mathrm{V}(a,b,c)$, et l'expression (4), d'ailleurs indépendante du rayon de la sphère $\Sigma$, a pour valeur
\[
-4\pi \mathrm{V}(a,b,c),
\]
\emph{ce qui nous conduit à la formule fondamentale}
\[
\tag{5}\mathrm{V}(a,b,c)=\frac{1}{4\pi}\iint\limits_{\mathrm{S}}\left(\mathrm{V}\frac{d\frac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{V}}{dn}\right)d\sigma,
\]
qui fait connaître la valeur de $\mathrm{V}$ en un point quelconque $(a,b,c)$ de l'intérieur du volume, en fonction des valeurs de $\mathrm{V}$ et de $\frac{d\mathrm{V}}{dn}$ à la surface.

On peut donner une formule analogue pour le cas où la fonction $\mathrm{V}$ satisferait à l'équation de Laplace en dehors de la surface $\mathrm{S}$ ; mais, ici, il est nécessaire de faire une hypothèse sur la manière dont $\mathrm{V}$ et ses dérivées du premier ordre se comportent à l'infini. Nous supposerons que, pour $(x,y,z)$ très grand, on ait
\[
|\mathrm{V}|<\frac{\mathrm{M}}{\mathrm{R}},\qquad\left|\frac{\partial \mathrm{V}}{\partial x}\right|,\quad\left|\frac{\partial \mathrm{V}}{\partial y}\right|\quad\text{et}\quad\left|\frac{\partial \mathrm{V}}{\partial z}\right|<\frac{\mathrm{M}}{\mathrm{R}^2}\qquad(x^2+y^2+z^2=\mathrm{R}^2),
\]
$\mathrm{M}$ désignant un nombre fixe.

\Folio{145}%
Ceci posé, décrivons, de l'origine comme centre, une sphère $\Sigma'$ de rayon très grand $\mathrm{R}$ : le point $\mathrm{A}$ sera compris entre la surface $\mathrm{S}$ et cette sphère ; nous considérons toujours la sphère $\Sigma$ de rayon $r$, ayant pour centre $\mathrm{A}$. Appliquons la formule de Green à l'espace limité par les surfaces $\mathrm{S}$, $\Sigma$ et $\Sigma'$. Faisant de suite tendre $r$ vers zéro, nous aurons, en raisonnant comme plus haut,
\[
\mathrm{V}_{\mathrm{A}}=\frac{1}{4\pi}\iint\limits_{\mathrm{S}}\left(\mathrm{V}\frac{d\frac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{V}}{dn}\right)d\sigma+\frac{1}{4\pi}\iint\limits_{\Sigma'}\left(\mathrm{V}\frac{d\frac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{V}}{dn}\right)d\sigma.
\]

La seconde intégrale est égale à zéro. En effet, elle peut s'écrire, en employant sur la sphère $\Sigma'$ les coordonnées polaires $\theta$ et $\psi$,
\[
\int_0^\pi\int_0^{2\pi}\left[\mathrm{V}\frac{\cos(r,n)}{r^2}-\frac{1}{r}\frac{d\mathrm{V}}{dn}\right]\mathrm{R}^2\sin\theta\,d\theta\,d\psi.
\]

Or $\frac{\mathrm{R}}{r}$ est très voisin de l'unité, $\mathrm{V}$ tend vers zéro et $\frac{d\mathrm{V}}{dn}$ a une valeur absolue moindre que $\frac{3\mathrm{M}}{\mathrm{R}^2}$. Cette intégrale est donc moindre en valeur absolue qu'une quantité donnée quelconque, quand le rayon $\mathrm{R}$ augmente indéfiniment. Or elle a une valeur indépendante de $\mathrm{R}$ : elle est rigoureusement nulle. Nous avons donc la formule
\[
\mathrm{V}_{\mathrm{A}}=\frac{1}{4\pi}\iint\limits_{\mathrm{S}}\left(\mathrm{V}\frac{d\frac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{V}}{dn}\right)d\sigma,
\]
les dérivées étant ici prises sur la normale \emph{extérieure} à la surface.

\Para{3.} Appliquons la formule (5) au cas très particulier où la surface $\mathrm{S}$ se réduit à une sphère $\Sigma$, de centre $(a,b,c)$ et de rayon $\mathrm{R}$ ; elle se réduira, d'après le calcul fait plus haut, à
\[
\mathrm{V}(a,b,c)=\frac{1}{4\pi \mathrm{R}^2}\iint\limits_\Sigma \mathrm{V}\,d\sigma.
\]

Nous allons en tirer avec Gauss un théorème de la plus haute importance :

\emph{Une fonction $\mathrm{V}(x,y,z)$ continue dans le voisinage d'un
\Folio{146}%
point $(a,b,c)$ et satisfaisant à l'équation}
\[
\Delta \mathrm{V}=0
\]
\emph{ne peut avoir au point $(a,b,c)$ ni maximum ni minimum.}

Supposons en effet que la fonction $\mathrm{V}$ possède en ce point un maximum ; en prenant $\mathrm{R}$ assez petit, on aura, pour tout point de la sphère $\Sigma$,
\[
\mathrm{V}(x,y,z)<\mathrm{V}(a,b,c),
\]
cette inégalité excluant l'égalité, d'où nous concluons, en multipliant par $\frac{d\sigma}{4\pi \mathrm{R}^2}$ et intégrant,
\[
\frac{1}{4\pi \mathrm{R}^2}\iint \mathrm{V}\,d\sigma<\mathrm{V}(a,b,c),
\]
inégalité absurde, puisque les deux membres sont précisément égaux.

On démontrerait de la même manière que la fonction $\mathrm{V}(x,y,z)$ ne peut avoir de minimum.

\Para{4.} Une conséquence immédiate de l'impossibilité d'un maximum ou d'un minimum est le théorème suivant :

\emph{Il ne peut exister deux fonctions $\mathrm{V}$, satisfaisant à l'équation de Laplace, continues ainsi que leurs dérivées partielles des deux premiers ordres à l'intérieur d'une surface, et prenant sur cette surface les mêmes valeurs.}

Supposons en effet qu'il existe deux telles fonctions, leur différence $\mathrm{W}$ satisfera à l'équation
\[
\Delta \mathrm{W}=0
\]
et s'annulera sur la surface. Elle devrait donc avoir à l'intérieur soit un maximum, soit un minimum, ce qui est en contradiction avec le théorème que nous venons d'établir. $\mathrm{W}$ doit donc être identiquement nulle, c'est-à-dire que les deux fonctions considérées sont identiques.

On peut démontrer, de la même manière, qu'il ne peut exister deux fonctions $\mathrm{V}$ continues à l'\emph{extérieur} d'une surface fermée $\mathrm{S}$, tendant vers zéro quand le point $(x,y,z)$ s'éloigne à l'infini d'une manière quelconque, et prenant la même succession de valeurs
\Folio{147}%
sur la surface $\mathrm{S}$. En effet, leur différence, s'annulant sur la surface et à l'infini, devrait avoir quelque part un maximum ou un minimum.

On voit le problème que suggère le théorème précédent :

Si l'on se donne, sur une surface fermée $\mathrm{S}$, une succession continue de valeurs associées chacune à un point de la surface, il ne peut exister qu'une seule fonction continue à l'intérieur de $\mathrm{S}$, satisfaisant à l'équation de Laplace, et prenant sur la surface $\mathrm{S}$ les valeurs données. \emph{Cette solution existe-t-elle toujours, et comment peut-on la déterminer ?}

C'est là un problème célèbre, désigné souvent sous le nom de \emph{problème} ou \emph{principe de Dirichlet}, et dont nous allons maintenant nous occuper. La formule fondamentale (5) n'en donne pas la solution, puisque sous le signe d'intégration se trouve, non seulement $\mathrm{V}$, mais aussi la dérivée $\frac{d\mathrm{V}}{dn}$ ; nous sommes assuré que les valeurs de ces deux expressions sur la surface sont liées les unes aux autres, mais nous ne pouvons que concevoir cette dépendance. Il y a un cas cependant où un artifice permet d'éliminer la dérivée $\frac{d\mathrm{V}}{dn}$ ; nous allons l'approfondir.

\Unit{6.II}
\begin{headc}\textbf{II. --- Problème de Dirichlet dans le cas d'une sphère.}\end{headc}

\Para{5.} C'est dans le cas où la surface $\mathrm{S}$ se réduit à une sphère que nous allons pouvoir éliminer de la formule (5) la dérivée $\frac{d\mathrm{V}}{dn}$. Rappelons à cet effet une propriété élémentaire de la sphère. Soit $\mathrm{A}$ un point intérieur à une sphère $\mathrm{S}$ de rayon $\mathrm{R}$ et de centre $\mathrm{O}$, le point conjugué $\mathrm{A}_1$ sera sur le diamètre $\overline{\mathrm{OA}}$, et l'on aura
\[
\overline{\mathrm{OA}}.\overline{\mathrm{O}\mathrm{A}_1}=\mathrm{R}^2.
\]

Le rapport des distances d'un point quelconque $\mathrm{M}$ de la sphère aux deux points $\mathrm{A}$ et $\mathrm{A}_1$ est constant, et l'on a
\[
\frac{\mathrm{MA}}{\mathrm{M}\mathrm{A}_1}=\frac{\mathrm{OA}}{\mathrm{R}}.
\]

Si $(a,b,c)$ et $(a_1,b_1,c_1)$ désignent les coordonnées de $\mathrm{A}$ et $\mathrm{A}_1$,
\Folio{148}%
je poserai
\[
\begin{aligned}r^2&=(x-a)^2+(y-b)^2+(z-c)^2,\\r_1^2&=(x-a_1)^2+(y-b_1)^2+(z-c_1)^2.\end{aligned}
\]

La formule (5) nous donne d'abord
\[
\mathrm{V}(a,b,c)=\frac{1}{4\pi}\iint\limits_{\mathrm{S}}\left(\mathrm{V}\frac{d\frac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{V}}{dn}\right)d\sigma.
\]

D'autre part, en appliquant la formule de Green aux fonctions $\mathrm{V}$ et $\frac{1}{r_1}$ continues toutes deux dans $\mathrm{S}$, puisque le point $\mathrm{A}_1$ est extérieur à la sphère, on a
\[
0=\frac{1}{4\pi}\iint\limits_{\mathrm{S}}\left(\mathrm{V}\frac{d\frac{1}{r_1}}{dn}-\frac{1}{r_1}\frac{d\mathrm{V}}{dn}\right)d\sigma.
\]

Posons $\overline{\mathrm{OA}}=l$ et $\overline{\mathrm{O}\mathrm{A}_1}=l_1$ ; nous multiplions la dernière égalité par $\frac{\mathrm{R}}{l}$ et nous la retranchons de la précédente. Il vient ainsi, puisque $\frac{1}{r}=\frac{\mathrm{R}}{l}\frac{1}{r_1}$ sur la sphère,
\[
\mathrm{V}(a,b,c)=\frac{1}{4\pi}\iint \mathrm{V}\left(\frac{d\frac{1}{r}}{dn}-\frac{\mathrm{R}}{l}\frac{d\frac{1}{r_1}}{dn}\right)d\sigma.
\]

L'artifice précédent nous a donc permis d'éliminer $\frac{d\mathrm{V}}{dn}$ et d'exprimer $\mathrm{V}$ en un point quelconque de l'intérieur de la sphère à l'aide de ses valeurs sur la surface.

Faisons explicitement le calcul de l'expression précédente. La quantité entre crochets sous le signe d'intégration peut s'écrire
\[
\frac{1}{r^2}\cos(r,n)-\frac{\mathrm{R}}{l}\frac{1}{r_1^2}\cos(r_1,n).
\]

Soit
\[
\varphi=(r,n)=\widehat{\mathrm{OMA}},\qquad\varphi_1=(r_1,n)=\widehat{\mathrm{OM}\mathrm{A}_1}.
\]

Or, dans les deux triangles $\mathrm{OMA}$ et $\mathrm{OM}\mathrm{A}_1$,
\[
\begin{aligned}l^2&=\mathrm{R}^2+r^2-2\mathrm{R}r\cos\varphi,\\l_1^2&=\mathrm{R}^2+r_1^2-2\mathrm{R}r_1\cos\varphi_1.\end{aligned}
\]

\Folio{149}%
On formera de suite la combinaison
\[
\frac{\cos\varphi}{r_2}\Sic{p149a}-\frac{\mathrm{R}}{l}\frac{\cos\varphi_1}{r_1^2}=\frac{\mathrm{R}^2-l^2}{\mathrm{R}r^3},
\]
en se rappelant que $ll_1=\mathrm{R}^2$ et $\frac{r}{r_1}=\frac{l}{\mathrm{R}}$.

La formule trouvée devient donc
\[
\tag{6}\mathrm{V}(a,b,c)=\frac{1}{4\pi \mathrm{R}}\iint\frac{(\mathrm{R}^2-l^2)\mathrm{V}\,d\sigma}{r^3},
\]
qui pourra encore s'écrire, en mettant en évidence l'angle $\gamma$ formé par $\overline{\mathrm{OA}}$ et $\overline{\mathrm{OM}}$,
\[
\tag{7}\mathrm{V}(a,b,c)=\frac{1}{4\pi \mathrm{R}}\iint\frac{(\mathrm{R}^2-l^2)\mathrm{V}\,d\sigma}{(\mathrm{R}^2-2l\mathrm{R}\cos\gamma+l^2)^{\frac{3}{2}}}.
\]

Si l'on introduit les coordonnées polaires $(l,\theta_0,\psi_0)$ du point $\mathrm{A}$, et $(\mathrm{R},\theta,\psi)$ du point $(x,y,z)$, on aura
\[
\cos\gamma=\cos\theta\cos\theta_0+\sin\theta\sin\theta_0\cos(\psi-\psi_0)
\]
et, si l'on veut prendre pour variables de sommation sur la sphère $\theta$ et $\psi$, on posera
\[
d\sigma=\mathrm{R}^2\sin\theta\,d\theta\,d\psi,
\]
$\theta$ variant de $0$ à $\pi$ et $\psi$ de $0$ à $2\pi$.

\Para{6.} Il nous faut traiter maintenant la question inverse.

En supposant que la fonction $\mathrm{V}$ sous le signe somme soit une fonction continue $\mathrm{V}(\theta,\psi)$ des angles $\theta$ et $\psi$ qui fixent la position d'un point sur la sphère, les formules (6) ou (7) représentent une fonction des coordonnées $a,b,c$ du point $\mathrm{A}$. Représentent-elles une fonction de $a,b,c$ satisfaisant à l'équation
\[
\frac{\partial^2 \mathrm{V}}{\partial a^2}+\frac{\partial^2 \mathrm{V}}{\partial b^2}+\frac{\partial^2 \mathrm{V}}{\partial c^2}=0,
\]
et prenant la valeur $\mathrm{V}(\theta,\psi)$, quand le point $\mathrm{A}$ se rapproche du point de la sphère correspondant aux coordonnées polaires $\theta$ et $\psi$ ?

Il en est bien ainsi, comme nous allons l'établir.

Tout d'abord, la fonction $\mathrm{V}(a,b,c)$ définie par la formule (6)
\Folio{150}%
satisfait à l'équation de Laplace. Cela résulte immédiatement de ce que
\[
\frac{\mathrm{R}^2-l^2}{r^3},
\]
considérée comme fonction de $a,b,c$, vérifie cette équation. Le calcul ne présente aucune difficulté, si l'on ne perd pas de vue les trois relations
\[
\begin{gathered}l^2=a^2+b^2+c^2,\qquad r^2=(a-x)^2+(b-y)^2+(c-z)^2,\\\mathrm{R}^2=x^2+y^2+z^2.\end{gathered}
\]

La dérivée seconde de l'expression précédente par rapport à $a$ est égale à
\[
-\frac{3(\mathrm{R}^2-l^2)}{r^5}+\frac{15(\mathrm{R}^2-l^2)(a-x)^2}{r^7}-\frac{2}{r^3}+\frac{12a(a-x)}{r^5},
\]
et l'on a des expressions analogues pour les deux autres dérivées partielles ; la somme de ces trois dérivées est identiquement nulle, car
\[
l^2+r^2-\mathrm{R}^2=2[a(a-x)+b(b-y)+c(c-z)].
\]

La démonstration du second point est plus délicate. Nous allons suivre une marche analogue à celle que suit M.~Schwarz dans le cas de l'équation de Laplace avec deux variables\footnote{\textsc{Schwarz}, \emph{Journal de Crelle}, t.~74.}.

\Para{7.} Commençons par une remarque préliminaire. Si la fonction donnée $\mathrm{V}(\theta,\psi)$ se réduit à une constante, l'unité, par exemple, il y aura certainement une fonction $\mathrm{V}$ satisfaisant à l'équation de Laplace et devenant égale à \emph{un} en tous les points de la sphère : ce sera la fonction $\mathrm{V}(a,b,c)=1$. D'autre part, cette fonction doit être donnée par la formule (7) ; on en conclut que
\[
\frac{1}{4\pi \mathrm{R}}\iint\frac{(\mathrm{R}^2-l^2)\,d\sigma}{(\mathrm{R}^2-2l\mathrm{R}\cos\gamma+l^2)^{\frac{3}{2}}}=1,
\]
quel que soit le point $(a,b,c)$ à l'intérieur de la sphère.

Ceci posé, soit $\mathrm{A}'$ le point où le rayon $\overline{\mathrm{OA}}$ rencontre la sphère ;
\Folio{151}%
du point $\mathrm{A}'$ comme pôle, je décris un petit cercle correspondant à l'arc trigonométrique $\delta$. Ce petit cercle divise la sphère en deux calottes $c$ et $\mathrm{C}$, dont l'une, $c$, comprend le point $\mathrm{A}'$. Partageons l'intégrale (7) en deux parties : l'une relative à la calotte $c$, l'autre à la calotte $\mathrm{C}$. Puisque la fonction $\mathrm{V}(\theta,\psi)$ est continue, on pourra, étant donné à l'avance un nombre $\varepsilon$, aussi petit qu'on voudra, choisir $\delta$ assez petit pour que la différence des valeurs de $\mathrm{V}(\theta,\psi)$ correspondant à deux points quelconques situés sur la calotte $c$ soit inférieure en valeur absolue à $\varepsilon$.

Prenons maintenant sur la sphère un point fixe $\mathrm{P}$, tel que l'arc $\mathrm{P}\mathrm{A}'$ soit moindre que $\delta$. J'écris l'intégrale (7), en désignant par $\mathrm{V}_{\mathrm{P}}$ la valeur de $\mathrm{V}(\theta,\psi)$ au point $\mathrm{P}$, sous la forme
\[
\frac{\mathrm{V}_{\mathrm{P}}}{4\pi \mathrm{R}}\iint\frac{(\mathrm{R}^2-l^2)\,d\sigma}{(\mathrm{R}^2-2l\mathrm{R}\cos\gamma+l^2)^{\frac{3}{2}}}+\frac{1}{4\pi \mathrm{R}}\iint\frac{(\mathrm{R}^2-l^2)(\mathrm{V}-\mathrm{V}_{\mathrm{P}})\,d\sigma}{(\mathrm{R}^2-2l\mathrm{R}\cos\gamma+l^2)^{\frac{3}{2}}};
\]
le premier terme se réduira à $\mathrm{V}_{\mathrm{P}}$ d'après la remarque faite précédemment ; nous allons chercher une limite supérieure de la valeur absolue du second.

Partageons ce second terme en deux parties, le champ d'intégration étant, pour l'une, la calotte $c$, pour l'autre, la calotte $\mathrm{C}$. Puisque sur la calotte $c$ on a $|\mathrm{V}-\mathrm{V}_{\mathrm{P}}|<\varepsilon$, la première partie a une valeur absolue inférieure à l'intégrale
\[
\frac{\varepsilon}{4\pi \mathrm{R}}\iint\frac{(\mathrm{R}^2-l^2)\,d\sigma}{(\mathrm{R}^2-2l\mathrm{R}\cos\gamma+l^2)^{\frac{3}{2}}}
\]
étendue à $c$, et, à plus forte raison, inférieure à cette intégrale étendue à la sphère entière ; elle est donc moindre que $\varepsilon$ en valeur absolue.

Passons à la seconde partie ; on aura, quand $\mathrm{M}$ est sur la calotte $\mathrm{C}$,
\[
\mathrm{R}^2-2l\mathrm{R}\cos\gamma+l^2>2l\mathrm{R}(1-\cos\delta),
\]
puisque $\cos\gamma<\cos\delta$. Si nous désignons par $g$ le maximum de la valeur absolue de $\mathrm{V}(\theta,\psi)$, notre seconde partie aura donc une valeur absolue moindre que
\[
\frac{2g}{4\pi \mathrm{R}}\frac{\mathrm{R}^2-l^2}{[2l\mathrm{R}(1-\cos\delta)]^{\frac{3}{2}}}\iint d\sigma,
\]
\Folio{152}%
moindre, par conséquent, que
\[
\frac{2g\mathrm{R}(\mathrm{R}^2-l^2)}{[2l\mathrm{R}(1-\cos\delta)]^{\frac{3}{2}}}.
\]

Or, on peut prendre $l$ suffisamment voisin de $\mathrm{R}$ pour que ce terme soit aussi voisin de zéro qu'on voudra : il en résulte que, quand le point $\mathrm{A}$, à l'intérieur de la sphère, tend d'une manière quelconque vers le point $\mathrm{P}$, la fonction $\mathrm{V}(a,b,c)$ tend vers $\mathrm{V}_{\mathrm{P}}$. On a, en effet, d'après ce qui précède,
\[
|\mathrm{V}(a,b,c)-\mathrm{V}_{\mathrm{P}}|<\varepsilon+\frac{2g\mathrm{R}(\mathrm{R}^2-l^2)}{[2l\mathrm{R}(1-\cos\delta)]^{\frac{3}{2}}};
\]
$\varepsilon$ est donné à l'avance aussi petit qu'on veut et $l$ est très voisin de $\mathrm{R}$.

\emph{Le problème de Dirichlet est donc complètement résolu pour le cas de la sphère ; on peut se donner arbitrairement la fonction $\mathrm{V}$ sur la surface, en la supposant seulement fonction continue des paramètres $\theta$ et $\psi$.} La formule (7) donne l'intégrale de l'équation de Laplace, continue à l'intérieur, et prenant les valeurs indiquées sur la surface.

\Para{8.} Avant de passer à un cas plus général, démontrons un théorème d'une application fréquente et qui se déduit immédiatement de la formule (6) :

\emph{Si une fonction $\mathrm{V}(x,y,z)$ satisfaisant à l'équation de Laplace est continue pour toute valeur finie de $x$, $y$ et $z$, et si sa valeur absolue est, quelles que soient les valeurs de ces variables, inférieure à un nombre fixe $\mathrm{M}$, cette fonction doit se réduire à une constante.}

De l'origine comme centre, avec un rayon $\mathrm{R}$, décrivons une sphère et appliquons la formule (6) pour l'origine $\mathrm{O}$ et le point intérieur $\mathrm{A}$, nous avons $\mathrm{V}_0$ et $\mathrm{V}_{\mathrm{A}}$ désignant les valeurs de $\mathrm{V}$ en $\mathrm{O}$ et $\mathrm{A}$,
\[
\begin{aligned}\mathrm{V}_0&=\frac{1}{4\pi \mathrm{R}}\iint\frac{\mathrm{V}\,d\sigma}{\mathrm{R}},\\\mathrm{V}_{\mathrm{A}}&=\frac{1}{4\pi \mathrm{R}}\iint\frac{\mathrm{R}^2-l^2}{r^3}\mathrm{V}\,d\sigma,\end{aligned}
\]
\Folio{153}%
et, par suite,
\[
\begin{aligned}\mathrm{V}_0-\mathrm{V}_{\mathrm{A}}&=\frac{1}{4\pi \mathrm{R}}\iint\left(\frac{1}{\mathrm{R}}-\frac{\mathrm{R}^2-l^2}{r^3}\right)\mathrm{V}\,d\sigma\\&=\frac{1}{4\pi}\int_0^\pi\int_0^{2\pi}\left[1-\frac{\mathrm{R}(\mathrm{R}^2-l^2)}{r^3}\right]\mathrm{V}\sin\theta\,d\theta\,d\psi.\end{aligned}
\]

Or, supposons que le rayon de $\mathrm{R}$ soit très grand, on a toujours, par hypothèse, $|\mathrm{V}|<\mathrm{M}$ ; mais $\frac{\mathrm{R}}{r}$ sera évidemment très voisin de l'unité pour tous les points de la sphère, puisque le point $\mathrm{A}$ reste fixe. La fraction
\[
\frac{\mathrm{R}(\mathrm{R}^2-l^2)}{r^3}
\]
sera donc aussi très voisine de l'unité. Il en résulte que la différence $\mathrm{V}_0-\mathrm{V}_{\mathrm{A}}$ a une valeur absolue moindre que toute quantité donnée ; or, c'est une quantité fixe : elle est donc rigoureusement nulle. On a ainsi
\[
\mathrm{V}_{\mathrm{A}}=\mathrm{V}_0.
\]

La fonction $\mathrm{V}$ en un point arbitraire $\mathrm{A}$ a la même valeur qu'à l'origine ; elle est constante, comme nous voulions l'établir.

\Unit{6.III}
\begin{headc}\textbf{III. --- Sur une généralisation de l'intégrale de Gauss.}\end{headc}

\Para{9.} Dans un Chapitre précédent (Chap.~IV, \S~22), nous avons considéré l'intégrale de Gauss
\[
\tag{8}\iint\frac{\cos(r,n)}{r^2}\,d\sigma
\]
étendue à une surface fermée, $r$ désignant la distance d'un point fixe $\mathrm{A}$ à un point $\mathrm{M}$ de l'élément variable $d\sigma$ de la surface, et l'angle $(r,n)$, que nous désignerons maintenant par $\varphi$, représentant l'angle de la direction $\overline{\mathrm{MA}}$ avec la normale intérieure à la surface au point $\mathrm{M}$. Nous avons démontré que cette intégrale était égale à $4\pi$ quand le point $\mathrm{A}$ était intérieur à la surface, et égale à zéro quand il est extérieur. Dans tout ce qui va suivre, nous supposerons que la surface donnée $\mathrm{S}$ est une surface convexe, ayant en chaque point un plan tangent déterminé : c'est le cas pour lequel nous traiterons, dans la Section suivante, le problème général de Dirichlet ;
\Folio{154}%
$\cos\varphi$ est alors toujours positif quand le point est à l'intérieur ou sur la surface.

Dans ces conditions, nous voyons de suite quelle sera la valeur de l'intégrale (8) en tout point de la surface. Elle est égale à $2\pi$, puisqu'elle représente la somme des ouvertures, évaluées sur la sphère de rayon \emph{un}, des angles solides sous lesquels, du point $\mathrm{A}$, on voit les éléments $d\sigma$ sur la surface. Cette somme correspondra donc à une demi-sphère, quand le point est sur la surface, c'est-à-dire à $2\pi$. L'intégrale de Gauss, considérée comme fonction des coordonnées $(a,b,c)$ du point $\mathrm{A}$, est donc une fonction discontinue de $(a,b,c)$, quand $\mathrm{A}$ traverse la surface. Elle est égale à $4\pi$, quand le point est à l'intérieur, égale à $2\pi$, quand il est sur la surface, et à zéro, quand il est à l'extérieur.

Envisageons maintenant, d'une manière plus générale, l'intégrale
\[
\mathrm{V}(a,b,c)=\iint\frac{\mu\cos\varphi}{r^2}\,d\sigma,
\]
où $\mu$ désigne une fonction continue des paramètres qui fixent la position d'un point sur la surface $\mathrm{S}$. Cette intégrale $\mathrm{V}$, considérée comme fonction de $(a,b,c)$ est une fonction continue, ainsi que ses dérivées partielles, quand le point $\mathrm{A}$ est à l'intérieur ou à l'extérieur de la surface ; elle éprouvera une discontinuité pour le passage par la surface. Pour étudier cette discontinuité, je prends un point fixe $s$ sur la surface $\mathrm{S}$, et, désignant par $\mu_s$ la valeur de $\mu$ en ce point, je forme la différence
\[
\mathrm{W}(a,b,c)=\iint\frac{\mu\cos\varphi}{r^2}\,d\sigma-\mu_s\iint\frac{\cos\varphi}{r^2}\,d\sigma,
\]
qui peut encore s'écrire
\[
\iint\frac{(\mu-\mu_s)\cos\varphi}{r^2}\,d\sigma.
\]

Montrons que \emph{la fonction $\mathrm{W}$ est une fonction continue de $(a,b,c)$ dans l'espace avoisinant le point $s$.}

Décrivons, à cet effet, de $s$ comme centre, une sphère de rayon $\rho$, qui découpe sur la surface une courbe $\gamma$ ; on peut prendre $\rho$ assez petit pour que la différence $\mu-\mu_s$ soit, en valeur absolue, moindre que $\varepsilon$, quand le point de la surface, pour lequel on prend la valeur
\Folio{155}%
de $\mu$, est intérieur à $\gamma$. Partageons alors l'intégrale en deux parties, l'une relative à l'aire intérieure à $\gamma$, l'autre à l'aire extérieure. La première intégrale sera, en valeur absolue, moindre que $4\pi\varepsilon$, quelle que soit la position de $\mathrm{A}$ dans l'espace. Quant à la seconde intégrale, elle est une fonction continue de $(a,b,c)$, pourvu que ce point, quand il est dans le voisinage de la surface, reste à une distance de $s$ inférieure à $\rho$. On peut donc trouver un rayon $\rho'<\rho$ tel que, à l'intérieur d'une sphère ayant $s$ pour centre et $\rho'$ pour rayon, la différence des valeurs que prend $\mathrm{W}$ en deux points quelconques soit moindre que $\varepsilon$ ; ce qui démontre la continuité de la fonction dans le voisinage de $\mathrm{S}$.

Ce point établi, nous avons à distinguer : $1^\circ$ la valeur de $\mathrm{V}$ au point $s$, nous la désignerons par $\mathrm{V}_s$ ; $2^\circ$ la limite de $\mathrm{V}(a,b,c)$ quand $\mathrm{A}$ tend vers $s$ en étant à l'intérieur de la surface, nous l'appellerons $\mathrm{V}_{is}$ ; $3^\circ$ la limite de $\mathrm{V}(a,b,c)$ quand $\mathrm{A}$ tend vers $s$ en étant à l'extérieur de la surface, nous la représenterons par $\mathrm{V}_{es}$. Le théorème précédent nous fournit immédiatement deux relations entre $\mathrm{V}_s,\mathrm{V}_{is},\mathrm{V}_{es}$. La fonction $\mathrm{W}$ étant continue, nous avons l'égalité
\[
\mathrm{V}_{is}-4\pi\mu_s=\mathrm{V}_s-2\pi\mu_s,
\]
qui exprime que la limite des valeurs de $\mathrm{W}(a,b,c)$, quand $\mathrm{A}$ tend vers $s$ en étant à l'intérieur de la surface, est égale à sa valeur au point $s$. Pareillement, nous aurons
\[
\mathrm{V}_{es}=\mathrm{V}_s-2\pi\mu_s.
\]

Ainsi, \emph{on a les deux formules très importantes}
\[
\mathrm{V}_{is}=\mathrm{V}_s+2\pi\mu_s,\qquad \mathrm{V}_{es}=\mathrm{V}_s-2\pi\mu_s.
\]

\Para{10.} Voici maintenant une remarque qui nous sera très utile dans un moment.

Partageons la surface $\mathrm{S}$ en deux parties $\alpha$ et $\beta$, et soient $s$ et $s'$ deux points quelconques de la surface ; nous désignerons d'une manière générale par $\mathrm{I}_s^\gamma$ l'intégrale
\[
\mathrm{I}_s^\gamma=\iint\limits_\gamma\frac{\cos\varphi}{r^2}\,d\sigma,
\]
relative au point $s$, et étendue à une portion $\gamma$ de la surface $\mathrm{S}$.

\Folio{156}%
Montrons que
\[
\tag{9}\frac{1}{4\pi}\left(\mathrm{I}_s^\alpha+\mathrm{I}_{s'}^\beta\right)
\]
est comprise entre l'unité et $\lambda$, $\lambda$ désignant un nombre positif fixe inférieur à \emph{un}. Supposons d'abord que $s$ et $s'$ aient des positions déterminées sur la surface.

En premier lieu, la somme (9) est inférieure ou au plus égale à l'unité, car
\[
\mathrm{I}_s^\alpha\leqq 2\pi,\qquad \mathrm{I}_{s'}^\beta\leqq 2\pi.
\]

En second lieu, pour montrer que cette somme est supérieure à une certaine limite positive \emph{différente} de zéro, décrivons de $s$ et $s'$ comme centres, avec un petit rayon $\rho$, des sphères découpant sur la surface deux aires $\Sigma$ et $\Sigma'$ autour de $s$ et $s'$. Dans toute la portion de l'aire $\alpha$ extérieure à $\Sigma$, la quantité toujours positive $\cos\varphi$, dans l'intégrale $\mathrm{I}_s^\alpha$, restera supérieure à un nombre $m$ et la distance $r$ sera inférieure à la longueur $\mathrm{D}$.

On aura donc
\[
\mathrm{I}_s^\alpha>\frac{m(\alpha-\Sigma)}{\mathrm{D}^2},
\]
$\alpha$ désignant l'aire de la partie $\alpha$, et $\Sigma$ l'aire de la portion $\Sigma$. De la même manière
\[
\mathrm{I}_{s'}^\beta>\frac{m(\beta-\Sigma')}{\mathrm{D}^2},
\]
en désignant par $m$ et $\mathrm{D}$ les minima et maxima correspondant à $s'$ et $\beta$ ; nous pouvons, bien entendu, prendre les mêmes valeurs pour $m$ et $\mathrm{D}$ dans l'une et l'autre inégalité. Par suite,
\[
\mathrm{I}_s^\alpha+\mathrm{I}_{s'}^\beta>\frac{m(\mathrm{S}-\Sigma-\Sigma')}{\mathrm{D}^2}\qquad(\alpha+\beta=\mathrm{S}),
\]
$\mathrm{S}$ désignant l'aire totale de la surface. La somme (9), qui est inférieure ou au plus égale à l'unité, ne descend donc pas au-dessous d'une certaine limite.

Quand $s$ et $s'$ se déplacent sur la surface, cette limite inférieure a certainement un minimum ; nous le désignons par $\lambda$, et il est manifestement compris entre \emph{zéro} et \emph{un}. Il existe donc un nombre
\Folio{157}%
$\lambda$ $(\lambda<1)$, tel que l'on ait
\[
0<\lambda<\frac{1}{4\pi}\left(\mathrm{I}_s^\alpha+\mathrm{I}_{s'}^\beta\right)\leqq 1,
\]
\emph{quelles que soient les positions de $s$ et $s'$ sur la surface.}

\Para{11.} La remarque précédente va nous permettre d'approfondir l'étude de l'intégrale
\[
\mathrm{V}_s=\frac{1}{2\pi}\iint\frac{\mu\cos\varphi}{r^2}\,d\sigma,
\]
prise pour un point $s$ de la surface $\mathrm{S}$.

Désignons par $\mathrm{M}$ et $m$ le maximum et le minimum de $\mu$, et partageons la surface en deux régions $\alpha$ et $\beta$, telles que, dans la première, la valeur de la fonction $\mu$ reste comprise entre $\mathrm{M}$ et $\frac{\mathrm{M}+m}{2}$, et soit comprise, dans la seconde, entre $m$ et $\frac{\mathrm{M}+m}{2}$ : ces régions pourront se composer de portions séparées. On aura évidemment
\[
\begin{aligned}2\pi \mathrm{V}_s&\leqq \mathrm{M}\mathrm{I}_s^\alpha+\frac{\mathrm{M}+m}{2}\mathrm{I}_s^\beta,\\2\pi \mathrm{V}_s&\geqq\frac{\mathrm{M}+m}{2}\mathrm{I}_s^\alpha+m\mathrm{I}_s^\beta,\end{aligned}
\]
inégalités qui pourront encore s'écrire, puisque $\mathrm{I}_s^\alpha+\mathrm{I}_s^\beta=2\pi$,
\[
\tag{10}\left\{\begin{aligned}\mathrm{V}_s&\leqq \mathrm{M}-\frac{\mathrm{M}-m}{4\pi}\mathrm{I}_s^\beta;\\\mathrm{V}_s&\geqq m+\frac{\mathrm{M}-m}{4\pi}\mathrm{I}_s^\alpha.\end{aligned}\right.
\]

Prenons maintenant un autre point $s_1$ sur la surface $\mathrm{S}$ ; on aura pareillement
\[
\tag{11}\left\{\begin{aligned}\mathrm{V}_{s_1}&\leqq \mathrm{M}-\frac{\mathrm{M}-m}{4\pi}\mathrm{I}_{s_1}^\beta,\\\mathrm{V}_{s_1}&\geqq m+\frac{\mathrm{M}-m}{4\pi}\mathrm{I}_{s_1}^\alpha.\end{aligned}\right.
\]

Donc, en retranchant membre à membre la seconde des inégalités (11) de la première des inégalités (10),
\[
\mathrm{V}_s-\mathrm{V}_{s_1}\leqq(\mathrm{M}-m)\left(1-\frac{\mathrm{I}_s^\beta+\mathrm{I}_{s_1}^\alpha}{4\pi}\right),
\]
\Folio{158}%
et, par suite, en introduisant la quantité $\lambda$ du paragraphe précédent,
\[
\mathrm{V}_s-\mathrm{V}_{s_1}\leqq(\mathrm{M}-m)(1-\lambda),
\]
ou enfin, en posant $1-\lambda=\rho$, \emph{on a, quelles que soient les positions des points $s$ et $s_1$ sur la surface,}
\[
\tag{12}\mathrm{V}_s-\mathrm{V}_{s_1}\leqq(\mathrm{M}-m)\rho,
\]
\emph{$\rho$ désignant un nombre positif fixe plus petit que l'unité.}

Cet important théorème est dû à M.~Neumann\footnote{\textsc{K.~Neumann}, \emph{Untersuchungen über das logarithmische und Newtonische potential\Sic{p158a}}. Leipzig, 1877.} qui en a fait la base de sa méthode de la moyenne arithmétique pour la solution du principe de Dirichlet. Nous nous sommes borné au cas où la surface convexe a, en chaque point, un plan tangent ; l'éminent géomètre se place dans des circonstances un peu plus générales, qu'il serait trop long d'examiner ici\footnote{On pourra encore consulter sur ce sujet l'excellente thèse de M.~Riquier sur l'extension à l'hyperespace de la méthode de M.~Neumann (Paris, Hermann, 1886).}.

Voici une conséquence immédiate de l'inégalité (12) : si $\mathrm{M}_1$ et $m_1$ désignent le maximum et le minimum de $\mathrm{V}_s$ sur $\mathrm{S}$, on aura
\[
\mathrm{M}_1-m_1\leqq(\mathrm{M}-m)\rho.
\]

\Unit{6.IV}
\begin{headc}\textbf{IV. --- Principe de Dirichlet pour une surface convexe.}\end{headc}

\Para{12.} On doit à M.~Neumann une méthode remarquable pour résoudre le problème de Dirichlet, dans le cas très étendu où la surface est rencontrée seulement en deux points par une droite et où, suivant l'expression de l'auteur, la surface n'est pas \emph{biétoilée}, c'est-à-dire, où tous les plans tangents ne vont pas passer par deux points fixes (tel serait le cas d'un cube).

Nous nous bornerons ici aux surfaces convexes, considérées dans la Section précédente, pour lesquelles il existe en chaque point un plan tangent déterminé. Nous suivrons une méthode indiquée par Kirchhoff et publiée par les soins de M\textsuperscript{me}~Kowalewsky dans les \emph{Acta mathematica} (t.~XIV, p.~179). Au fond, l'analyse
\Folio{159}%
de Kirchhoff n'est pas différente de celle de M.~Neumann : nous l'exposerons, en la rattachant à l'inégalité fondamentale de ce savant auteur.

Soit une fonction continue $\mathrm{U}$ définie sur la surface convexe $\mathrm{S}$ ; en désignant toujours par $\mathrm{U}_s$ la valeur d'une fonction $\mathrm{U}$ au point $s$, je forme l'intégrale
\[
\mathrm{U}^1(a,b,c)=-\frac{1}{4\pi}\iint\frac{\cos\varphi}{r^2}(\mathrm{U}-\mathrm{U}_s)\,d\sigma.
\]

Cette intégrale représente, comme nous l'avons vu (\S~9), une fonction continue de $a,b,c$ à l'extérieur et à l'intérieur de $s$\Sic{p159a}, dans l'espace avoisinant le point $s$. Lorsque le point $(a,b,c)$ est au point $s$, elle a une valeur déterminée $\mathrm{U}_s^1$. L'ensemble de ces valeurs, quand le point $s$ se déplace sur la surface $\mathrm{S}$, définit une fonction $\mathrm{U}^1$ sur cette surface.

Formons de même l'intégrale
\[
\mathrm{U}^2(a,b,c)=-\frac{1}{4\pi}\iint\frac{\cos\varphi}{r^2}(\mathrm{U}^1-\mathrm{U}_s^1)\,d\sigma,
\]
qui permettra de définir une nouvelle fonction $\mathrm{U}^2$ sur $\mathrm{S}$, au moyen des valeurs telles que $\mathrm{U}_s^2$ ; et ainsi de suite, ayant, d'une manière générale,
\[
\mathrm{U}^n(a,b,c)=-\frac{1}{4\pi}\iint\frac{\cos\varphi}{r^2}(\mathrm{U}^{n-1}-\mathrm{U}_s^{n-1})\,d\sigma,
\]
intégrale au moyen de laquelle on formera $\mathrm{U}_s^n$, et on définira $\mathrm{U}^n$ sur la surface $\mathrm{S}$.

Soient $\mathrm{M}$ et $m$ le maximum et le minimum de $\mathrm{U}$, $\mathrm{M}_n$ et $m_n$ les maxima et minima des $\mathrm{U}^n$ ; on aura (\S~11), puisque $\mathrm{U}-\mathrm{U}_s$ est compris entre $2\mathrm{M}$ et $2m$\Slp{p159b},
\[
\mathrm{M}_1-m_1<(\mathrm{M}-m)\rho,
\]
et, par suite, de proche en proche
\[
\mathrm{M}_n-m_n<(\mathrm{M}-m)\rho^n.
\]

\Para{13.} Ce point établi, cherchons une limite pour les fonctions $\mathrm{U}$ elles-mêmes. Nous avons vu précédemment (\S~9), que $\mathrm{U}_s^n$ est la limite vers laquelle tend l'intégrale
\[
-\frac{1}{4\pi}\iint\frac{\cos\varphi}{r^2}\mathrm{U}^{n-1}\,d\sigma.
\]
\Folio{160}%
quand le point $(a,b,c)$, supposé extérieur à la surface $\mathrm{S}$, se rapproche indéfiniment du point $s$.

Or, si nous envisageons cette intégrale pour un point extérieur $\mathrm{E}$, il est facile de trouver pour sa valeur absolue une limite supérieure. En effet, considérons le cône circonscrit à la surface ayant pour sommet $\mathrm{E}$ ; la courbe de contact partage la surface en deux parties. Pour l'une, $\cos\varphi$ est positif, et, pour l'autre, il est négatif. D'ailleurs les intégrales
\[
\iint\frac{\cos\varphi}{r^2}\,d\sigma,
\]
étendues à l'une et l'autre, sont égales, au signe près. Leur valeur absolue représente l'angle solide $\Omega$ sous lequel, du point $\mathrm{E}$, on voit la surface. Si donc nous appelons toujours $\mathrm{M}_{n-1}$ et $m_{n-1}$ le maximum et le minimum de $\mathrm{U}^{n-1}$, l'intégrale
\[
-\frac{1}{4\pi}\iint\frac{\cos\varphi}{r^2}\mathrm{U}^{n-1}\,d\sigma,
\]
prise pour le point extérieur $\mathrm{E}$, aura une valeur absolue moindre que
\[
\frac{\Omega(\mathrm{M}_{n-1}-m_{n-1})}{4\pi};
\]
car, pour trouver ces valeurs extrêmes, nous prenons le maximum de $\mathrm{U}^{n-1}$ dans la région où $\cos\varphi$ est négatif, et son minimum dans la région ou\Sic{p160a} il est positif. Quand $\mathrm{E}$ tend vers $s$, $\Omega$ tend vers $2\pi$. Nous avons donc
\[
|\mathrm{U}_s^n|<\frac{\mathrm{M}_{n-1}-m_{n-1}}{2},
\]
et, par conséquent, d'après l'inégalité du \S~12,
\[
|\mathrm{U}_s^n|<\frac{\mathrm{M}-m}{2}\rho^{n-1}\qquad(\rho<1).
\]

De là se tire la conséquence suivante : \emph{la série}
\[
\mathrm{U}+\mathrm{U}^1+\mathrm{U}^2+\ldots+\mathrm{U}^n+\ldots
\]
\emph{est convergente sur la surface $\mathrm{S}$.}

Ses termes sont moindres, en effet, en valeur absolue que ceux d'une progression géométrique décroissante.

\Folio{161}%
\Para{14.} Nous sommes maintenant en mesure de résoudre le problème de Dirichlet, pour une surface convexe $\mathrm{S}$. Soit $\mathrm{U}$ la fonction faisant connaître la succession des valeurs que doit prendre, sur $\mathrm{S}$, l'intégrale $\mathrm{V}$ de l'équation de Laplace. Nous formons, comme plus haut, la série
\[
\mathrm{U}+\mathrm{U}^1+\mathrm{U}^2+\ldots+\mathrm{U}^n+\ldots.
\]

\emph{Nous allons établir que l'intégrale}
\[
\mathrm{V}(a,b,c)=+\frac{1}{4\pi}\iint\frac{\cos\varphi}{r^2}(\mathrm{U}+\mathrm{U}^1+\ldots+\mathrm{U}^n+\ldots)\,d\sigma
\]
\emph{résout le problème de Dirichlet, c'est-à-dire qu'elle satisfait à l'équation de Laplace et que $\mathrm{V}(a,b,c)$ tend vers $\mathrm{U}_s$, quand le point $(a,b,c)$ intérieur à $\mathrm{S}$ tend vers le point $s$ de cette surface.}

Le premier point est évident. Pour démontrer le second, formons la différence
\[
\mathrm{V}_{is}-\mathrm{V}_{es},
\]
en adoptant les notations du \S~9 : on aura
\[
\mathrm{V}_{is}-\mathrm{V}_{es}=+\mathrm{U}_s+\mathrm{U}_s^1+\mathrm{U}_s^2+\ldots+\mathrm{U}_s^n+\ldots.
\]

Or, nous voulons établir que $\mathrm{V}_{is}=\mathrm{U}_s$ ; il faut donc montrer que
\[
-\mathrm{V}_{es}=\mathrm{U}_s^1+\mathrm{U}_s^2+\ldots+\mathrm{U}_s^n+\ldots.
\]

Nous avons vu que l'on peut écrire
\[
\mathrm{U}_s^n=-\frac{1}{4\pi}\iint\frac{\cos\varphi}{r^2}\mathrm{U}^{n-1}\,d\sigma,
\]
l'intégrale étant prise pour un point infiniment voisin de $s$ en dehors de la surface : il en résulte que
\[
\mathrm{U}_s^1+\mathrm{U}_s^2+\ldots+\mathrm{U}_s^n+\ldots=-\frac{1}{4\pi}\iint\frac{\cos\varphi}{r^2}(\mathrm{U}+\mathrm{U}^1+\ldots+\mathrm{U}^{n-1}+\ldots)\,d\sigma,
\]
l'intégrale étant prise dans les mêmes conditions, égalité qui revient à
\[
\mathrm{U}_s^1+\mathrm{U}_s^2+\mathrm{U}_s^3+\ldots+\mathrm{U}_s^n+\ldots=-\mathrm{V}_{es},
\]
\Folio{162}%
comme il fallait le démontrer. \emph{Nous avons donc}
\[
\mathrm{V}_{is}=\mathrm{U}_s:
\]
\emph{la fonction $\mathrm{V}(a,b,c)$ tend vers $\mathrm{U}_s$ quand le point $(a,b,c)$ tend vers $s$, en restant à l'intérieur de la surface.}

\Para{15.} Le problème de Dirichlet est ainsi complètement résolu pour le cas d'une surface convexe. Diverses méthodes permettent, dans des cas étendus, de passer d'un contour convexe à un contour plus compliqué ; nous aurons l'occasion de les étudier dans la théorie des équations aux dérivées partielles.

Dans ces derniers temps, M.~Poincaré a donné une remarquable méthode pour traiter le problème de Dirichlet. Cette méthode très générale suppose seulement que le plan tangent à la surface en chaque point soit déterminé, sauf en un nombre limité de points coniques ordinaires (\emph{American Journal of Mathematics}, t.~XII).

\clearpage
\Unit{c7}
\Folio{163}%
\ChapHead{CHAPITRE VII.}{ATTRACTION ET POTENTIEL.}

\Unit{7.I}
\begin{headc}
\textbf{I. --- Définitions et premières propriétés du potentiel.}
\end{headc}

\Para{1.} Nous ferons une dernière application des notions relatives aux intégrales multiples, en étudiant les propositions les plus simples de la théorie de l'attraction. Nous n'avons pas à expliquer ici comment, dans un corps attirant, on suppose la matière répartie d'une manière continue, de telle sorte que la densité $\rho$ soit une fonction continue des coordonnées $(a,b,c)$ d'un point variable de la masse attirante. Les trois composantes $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ de l'attraction exercée sur un point de coordonnées $(x,y,z)$ sont alors
\[
\begin{aligned}
\mathrm{X}&=\iiint\frac{(a-x)\rho\,dv}{r^3},\\
\mathrm{Y}&=\iiint\frac{(b-y)\rho\,dv}{r^3},\\
\mathrm{Z}&=\iiint\frac{(c-z)\rho\,dv}{r^3},
\end{aligned}
\]
où $r^2=(x-a)^2+(y-b)^2+(z-c)^2$ et $dv=da\,db\,dc$, ces intégrales triples étant étendues à la masse attirante. $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ sont à regarder comme des fonctions de $x$, $y$, $z$. Nous allons démontrer qu'elles sont les dérivées partielles par rapport à $x$, $y$, $z$ d'une même fonction représentée par l'intégrale
\[
\tag{1}
\mathrm{V}(x,y,z)=\iiint\frac{\rho\,dv}{r}
\]
étendue à la masse attirante et à laquelle on donne le nom de \emph{potentiel}.

\Folio{164}%
\Para{2.} Supposons d'abord que le point soit à l'extérieur des masses attirantes. $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ sont alors des fonctions continues de $x$, $y$, $z$, et les relations
\[
\tag{2}
\mathrm{X}=\frac{\partial\mathrm{V}}{\partial x},\qquad
\mathrm{Y}=\frac{\partial\mathrm{V}}{\partial y},\qquad
\mathrm{Z}=\frac{\partial\mathrm{V}}{\partial z}
\]
sont une conséquence immédiate de l'identité
\[
\frac{\partial\left(\dfrac{1}{r}\right)}{\partial x}=\frac{a-x}{r^3}
\]
et des identités analogues relatives à $y$ et $z$.

Remarquons de suite que $\mathrm{V}(x,y,z)$ et ses dérivées partielles $\dfrac{\partial\mathrm{V}}{\partial x}$, $\dfrac{\partial\mathrm{V}}{\partial y}$, $\dfrac{\partial\mathrm{V}}{\partial z}$ tendent vers zéro quand le point $(x,y,z)$ s'éloigne à l'infini d'une manière quelconque. Écrivons $\mathrm{V}$ sous la forme
\[
\mathrm{V}=\frac{1}{\mathrm{R}}\iiint\frac{\mathrm{R}}{r}\,\rho\,da\,db\,dc
\qquad (\mathrm{R}^2=x^2+y^2+z^2).
\]

Quand $(x,y,z)$ s'éloigne à l'infini, $\dfrac{\mathrm{R}}{r}$ a l'unité pour limite; on a donc
\[
\lim \mathrm{V}\mathrm{R}=\iiint\rho\,da\,db\,dc=\mathrm{M},
\]
$\mathrm{M}$ désignant la masse attirante. La fonction $\mathrm{V}$ devient donc nulle comme $\dfrac{\mathrm{M}}{\mathrm{R}}$. De la même manière on écrira
\[
\frac{\partial\mathrm{V}}{\partial x}
=\iiint\frac{(a-x)\rho\,da\,db\,dc}{r^3}
=\frac{1}{\mathrm{R}^2}\iiint\frac{a-x}{r}
\left(\frac{\mathrm{R}}{r}\right)^2\rho\,da\,db\,dc.
\]

Or $\dfrac{\mathrm{R}}{r}$ tend vers l'unité, $\dfrac{a-x}{r}$ reste inférieur à l'unité en valeur absolue; par suite on aura, en supposant que le point $(x,y,z)$ s'éloigne à l'infini dans une direction faisant avec les axes des angles $(\alpha,\beta,\gamma)$,
\[
\lim\left(\mathrm{R}^2\frac{\partial\mathrm{V}}{\partial x}\right)=-\mathrm{M}\cos\alpha,
\]
et deux formules analogues pour $\dfrac{\partial\mathrm{V}}{\partial y}$ et $\dfrac{\partial\mathrm{V}}{\partial z}$.

\Folio{165}%
On dit quelquefois qu'une fonction $\mathrm{V}$ et ses dérivées du premier ordre s'annulent à l'infini comme un potentiel si elles sont respectivement, pour $\mathrm{R}$ très grand, de l'ordre de $\dfrac{1}{\mathrm{R}}$ et de $\dfrac{1}{\mathrm{R}^2}$.

Passons aux dérivées secondes; on a
\[
\frac{\partial^2\mathrm{V}}{\partial x^2}
+\frac{\partial^2\mathrm{V}}{\partial y^2}
+\frac{\partial^2\mathrm{V}}{\partial z^2}=0;
\]
en effet,
\[
\frac{\partial^2\mathrm{V}}{\partial x^2}=\frac{\partial\mathrm{X}}{\partial x}
=\iiint\left[-\frac{1}{r^3}+\frac{3(a-x)^2}{r^5}\right]\rho\,dv,
\]
et en faisant la somme $\Delta\mathrm{V}$ on obtient zéro identiquement.

On n'oubliera pas que, dans ces calculs, le point $(x,y,z)$ est supposé extérieur aux masses attirantes. Les opérations que nous avons faites ne seraient plus légitimes, à cause des éléments devenant infinis, si le point était intérieur.

\Para{3.} C'est ce cas que nous allons maintenant examiner. Le point $\mathrm{A}(x,y,z)$ est donc à l'intérieur de la masse attirante. On s'assure d'abord immédiatement que $\mathrm{V}$, $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ n'en ont pas moins un sens parfaitement déterminé. Il suffit, en effet, de faire usage des coordonnées polaires $(r,\theta,\psi)$ en posant
\[
a=x+r\sin\theta\cos\psi,\qquad
b=y+r\sin\theta\sin\psi,\qquad
c=z+r\cos\theta;
\]
alors
\[
dv=r^2\sin\theta\,dr\,d\theta\,d\psi,
\]
et les éléments restent finis dans $\mathrm{V}$, $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ pour $r=0$; de plus, ces fonctions sont des fonctions continues dans tout l'espace.

Nous allons montrer que les relations (2) subsistent. Concevons autour de $\mathrm{A}$ un petit volume. Les masses attirantes sont alors partagées en deux parties, l'une \emph{un} intérieure à ce petit volume, l'autre \emph{deux} extérieure et dont nous désignerons respectivement les potentiels par $\mathrm{V}_1$ et $\mathrm{V}_2$. On aura
\[
\mathrm{V}=\mathrm{V}_1+\mathrm{V}_2\qquad\text{et aussi}\qquad
\mathrm{X}=\mathrm{X}_1+\mathrm{X}_2,
\]
en décomposant la composante $\mathrm{X}$ en deux parties, l'une $\mathrm{X}_1$ relative à la masse \emph{un} et l'autre $\mathrm{X}_2$ relative à la masse \emph{deux}.

On prend, dans le volume \emph{un}, un second point $\mathrm{A}'$ de coordonnées
\Folio{166}%
$(x+\Delta x,y,z)$; soient $\mathrm{V}'$, $\mathrm{V}'_1$, $\mathrm{V}'_2$ les valeurs du potentiel relatif à $\mathrm{A}'$ pour le volume total et les volumes \emph{un} et \emph{deux}. Nous avons
\[
\frac{\mathrm{V}'-\mathrm{V}}{\Delta x}
=\frac{\mathrm{V}'_1-\mathrm{V}_1}{\Delta x}
+\frac{\mathrm{V}'_2-\mathrm{V}_2}{\Delta x}.
\]

Or $\lim\dfrac{\mathrm{V}'_2-\mathrm{V}_2}{\Delta x}=\mathrm{X}_2$, quand $\Delta x$ tend vers zéro. Étudions le quotient
\[
\frac{\mathrm{V}'_1-\mathrm{V}_1}{\Delta x}.
\]

En désignant par $r$ et $r'$ les distances d'un point variable du volume \emph{un} à $\mathrm{A}$ et $\mathrm{A}'$, on a
\[
\frac{\mathrm{V}'_1-\mathrm{V}_1}{\Delta x}
=\iiint\frac{\rho\,dv}{\Delta x}\left(\frac{1}{r'}-\frac{1}{r}\right);
\]
et comme
\[
\begin{gathered}
\left|\frac{1}{\Delta x}\left(\frac{1}{r'}-\frac{1}{r}\right)\right|
<\frac{1}{rr'}<\frac{1}{2}\left(\frac{1}{r^2}+\frac{1}{{r'}^2}\right),\\
\text{car}\qquad |r'-r|<|\Delta x|,
\end{gathered}
\]
il s'ensuit que
\[
\left|\frac{\mathrm{V}'_1-\mathrm{V}_1}{\Delta x}\right|
<\frac{1}{2}\iiint\frac{\rho\,dv}{r^2}
+\frac{1}{2}\iiint\frac{\rho\,dv}{r'^2}.
\]

Or
\[
\iiint\frac{\rho\,dv}{r^2}=\iiint\rho\sin\theta\,dr\,d\theta\,d\psi<4\pi\rho_1 d,
\]
$\rho_1$ désignant une limite supérieure de la densité autour de $\mathrm{A}$, et $d$ la distance maxima de $\mathrm{A}$ à la surface limitant le volume \emph{un}. Si donc $\mathrm{D}$ désigne la plus grande corde de cette surface, on aura
\[
\left|\frac{\mathrm{V}'_1-\mathrm{V}_1}{\Delta x}\right|<4\pi\rho_1\mathrm{D},
\]
et l'on peut prendre le volume \emph{un} assez petit pour que $\mathrm{D}$ soit inférieur à toute quantité donnée. D'autre part, si ce volume est assez petit, $\mathrm{X}_2$ diffère de $\mathrm{X}$ d'aussi peu qu'on veut. Donc
\[
\frac{\mathrm{V}'-\mathrm{V}}{\Delta x}
\]
\Folio{167}%
a une limite, et cette limite est $\mathrm{X}$. \emph{Les relations}
\[
\frac{\partial\mathrm{V}}{\partial x}=\mathrm{X},\qquad
\frac{\partial\mathrm{V}}{\partial y}=\mathrm{Y},\qquad
\frac{\partial\mathrm{V}}{\partial z}=\mathrm{Z}
\]
\emph{subsistent donc pour le point intérieur}\footnote{Cette démonstration est due à M. Bouquet.}.

\Para{4.} Nous avons vu que la fonction $\mathrm{V}$ et ses dérivées partielles du premier ordre sont continues pour toute valeur de $x$, $y$ et $z$; il n'en est pas de même pour les dérivées du second ordre. Pour approfondir la nature de ces dérivées partielles, nous allons effectuer sur les dérivées du premier ordre la transformation employée par Riemann (\emph{Schwere, Electricität und Magnetismus}, Hannover, 1880).

Les dérivées du second ordre sont évidemment continues pour l'espace extérieur aux masses attirantes. Montrons qu'il en est de même à l'intérieur; c'est pour la surface de séparation seulement qu'il y aura une différence, au point de vue de la continuité, entre les dérivées du premier et du second ordre.

D'après ce que nous avons établi au paragraphe précédent,
\[
\frac{\partial\mathrm{V}}{\partial x}
=\iiint\frac{(a-x)}{r^3}\rho\,da\,db\,dc
=\iiint\rho\,\frac{\partial\left(-\dfrac{1}{r}\right)}{\partial a}\,da\,db\,dc.
\]

Décomposons le volume des masses attirantes en deux parties : l'un comprenant à son intérieur le point $(x,y,z)$ et n'ayant aucun point commun avec la surface de séparation, l'autre formée du reste du volume.

Soient $\mathrm{V}_1$ le potentiel dû à la première partie et $\mathrm{V}_2$ celui qui est dû à la seconde partie.

$\mathrm{V}_2$ et toutes ses dérivées partielles seront des fonctions continues de $x$, $y$, $z$; nous n'avons donc à nous occuper que de $\mathrm{V}_1$. Nous supposerons que $\rho$ ait des dérivées partielles du premier ordre par rapport à $a$, $b$, $c$, à l'intérieur du volume des masses attirantes. Nous ne faisons aucune hypothèse à cet égard pour la surface même; c'est pourquoi nous avons fait la décomposition des volumes \emph{un} et \emph{deux}. En intégrant par parties, on pourra
\Folio{168}%
écrire
\[
\frac{\partial\mathrm{V}_1}{\partial x}
=\iint\frac{\rho}{r}\cos\alpha\,d\sigma
+\iiint\frac{1}{r}\frac{\partial\rho}{\partial a}\,da\,db\,dc,
\]
$\alpha$ désignant l'angle de la normale intérieure avec l'axe des $x$.

L'intégrale double est étendue à la surface $\Sigma$ limitant le volume \emph{un}, et l'intégrale triple à ce volume lui-même. Sous cette forme, on voit que $\dfrac{\partial\mathrm{V}_1}{\partial x}$ aura des dérivées partielles du premier ordre, puisque l'intégrale triple, qui figure dans son expression, est un potentiel, la distribution de la matière correspondant seulement à la densité $\dfrac{\partial\rho}{\partial a}$ au lieu de correspondre à la densité $\rho$. Il en résulte que \emph{les dérivées secondes de la fonction $\mathrm{V}(x,y,z)$ sont continues à l'intérieur des masses attirantes}. Nous allons voir dans un moment qu'elles sont discontinues pour le passage à la surface de séparation.

\Unit{7.II}
\begin{headc}
\textbf{II. --- Formule de Poisson. --- Propriétés caractéristiques\\
du potentiel. --- Attraction d'un ellipsoïde.}
\end{headc}

\Para{5.} Nous avons vu que, pour un point extérieur aux masses attirantes, on a
\[
\Delta\mathrm{V}=0.
\]

Si le point est intérieur, on a, $\rho$ étant la densité au point $(x,y,z)$ pour lequel on prend le potentiel,
\[
\Delta\mathrm{V}=-4\pi\rho,
\]
\emph{formule célèbre due à Poisson}, et que nous nous proposons maintenant d'établir.

Reprenons le potentiel $\mathrm{V}_1$ du \S~4; on a
\[
\Delta\mathrm{V}=\Delta\mathrm{V}_1,
\]
puisque $\Delta\mathrm{V}_2=0$, le point $(x,y,z)$ étant extérieur au volume auquel se rapporte le potentiel $\mathrm{V}_2$. Or
\[
\frac{\partial\mathrm{V}_1}{\partial x}
=\iint\frac{\rho}{r}\cos\alpha\,d\sigma
+\iiint\frac{1}{r}\frac{\partial\rho}{\partial a}\,da\,db\,dc;
\]
\Folio{169}%
par suite,
\[
\frac{\partial^2\mathrm{V}_1}{\partial x^2}
=\iint\rho\,\frac{\partial\dfrac{1}{r}}{\partial x}\cos\alpha\,d\sigma
+\iiint\frac{\partial\dfrac{1}{r}}{\partial x}\frac{\partial\rho}{\partial a}\,da\,db\,dc,
\]
la seconde intégrale ayant un sens parfaitement déterminé.

On peut encore écrire, en remarquant que $\dfrac{\partial\frac{1}{r}}{\partial x}=-\dfrac{\partial\frac{1}{r}}{\partial a}$,
\[
\frac{\partial^2\mathrm{V}_1}{\partial x^2}
=-\iint\rho\,\frac{\partial\dfrac{1}{r}}{\partial a}\cos\alpha\,d\sigma
-\iiint\frac{\partial\dfrac{1}{r}}{\partial a}\frac{\partial\rho}{\partial a}\,da\,db\,dc,
\]
et, par suite,
\[
\begin{aligned}
\Delta\mathrm{V}_1={}&-\iint\rho\,\frac{d\dfrac{1}{r}}{dn}\,d\sigma\\
&-\iiint\left(
\frac{\partial\rho}{\partial a}\frac{\partial\dfrac{1}{r}}{\partial a}
+\frac{\partial\rho}{\partial b}\frac{\partial\dfrac{1}{r}}{\partial b}
+\frac{\partial\rho}{\partial c}\frac{\partial\dfrac{1}{r}}{\partial c}
\right)da\,db\,dc.
\end{aligned}
\]

Or, appliquons la formule préliminaire de Green (\S~10, Chap.~V) au volume limité par la surface $\Sigma$ du volume \emph{un}, qui ne contient aucun point de la surface de séparation, et par une petite sphère $\sigma$ ayant pour centre le point $(x,y,z)$; il viendra
\[
\begin{aligned}
&\iiint\left(
\frac{\partial\rho}{\partial a}\frac{\partial\dfrac{1}{r}}{\partial a}
+\frac{\partial\rho}{\partial b}\frac{\partial\dfrac{1}{r}}{\partial b}
+\frac{\partial\rho}{\partial c}\frac{\partial\dfrac{1}{r}}{\partial c}
\right)da\,db\,dc\\
&\qquad=-\iint\limits_{\Sigma}\rho\,\frac{d\dfrac{1}{r}}{dn}\,d\sigma
-\iint\limits_{\sigma}\rho\,\frac{d\dfrac{1}{r}}{dn}\,d\sigma,
\end{aligned}
\]
puisque $\dfrac{1}{r}$ satisfait à l'équation de Laplace.

La première intégrale double est étendue à la surface $\Sigma$ et la seconde à la sphère $\sigma$; dans cette dernière, la direction de la normale correspond à l'extérieur de la sphère. Mais nous avons déjà calculé cette dernière intégrale : on a
\[
\lim\iint\limits_{\sigma}\rho\,\frac{d\dfrac{1}{r}}{dn}\,d\sigma=-4\pi\rho(x,y,z)
\]
quand le rayon de la sphère $\sigma$ tend vers zéro.

\Folio{170}%
Revenant donc à l'expression de $\Delta\mathrm{V}_1$, nous voyons que
\[
\Delta\mathrm{V}_1=-4\pi\rho
\]
et, par suite,
\[
\Delta\mathrm{V}=-4\pi\rho,
\]
$\rho$ étant la densité au point $(x,y,z)$ pour lequel on prend le potentiel.

\Para{6.} Du théorème précédent, \emph{on peut conclure la valeur trouvée par Gauss de l'intégrale}
\[
\iint\frac{d\mathrm{V}}{dn}\,d\sigma,
\]
étendue à une surface fermée quelconque $\Sigma$, la dérivée $\dfrac{d\mathrm{V}}{dn}$ étant prise vers l'extérieur de la surface.

Supposons d'abord que le volume limité par cette surface fermée soit tout entier à l'intérieur des masses attirantes. Les dérivées secondes étant continues, on peut appliquer la formule de Green, qui donne
\[
\iint\frac{d\mathrm{V}}{dn}\,d\sigma=\iint\Delta\mathrm{V}\,dx\,dy\,dz\Sic{p170a}
\]
et, par suite,
\[
\iint\frac{d\mathrm{V}}{dn}\,d\sigma=-4\pi\mathrm{M},
\]
$\mathrm{M}$ étant la portion des masses contenues à l'intérieur de $\Sigma$.

Cette formule est générale à cause de la continuité des dérivées du premier ordre et de ce fait que l'intégrale
\[
\iint\frac{d\mathrm{V}}{dn}\,d\sigma
\]
ne change pas de valeur quand la surface $\Sigma$ d'intégration se déforme sans rencontrer de masses attirantes.

Pour le montrer bien nettement, supposons d'abord que la surface $\Sigma$, limitant toujours un volume intérieur aux masses attirantes, ait une ou plusieurs parties communes avec la surface de séparation. La formule subsiste, car, à cause de la continuité, on peut remplacer ces parties communes par une surface intérieure infiniment voisine.

Dans le cas général, que la surface soit extérieure aux masses
\Folio{171}%
attirantes ou les coupe, on peut, sans changer la valeur de l'intégrale, remplacer les portions de $\Sigma$ extérieures par les portions de surfaces qu'elles découpent sur la surface de séparation, et l'on est ramené alors au cas précédent.

\Para{7.} La formule de Poisson montre que, en général, les dérivées secondes seront discontinues pour le passage par la surface de séparation, puisque $\Delta\mathrm{V}$ passe brusquement de la valeur \emph{zéro} à la valeur $-4\pi\rho$. Nous allons vérifier ce résultat dans le cas particulier d'une sphère homogène. Soit une sphère homogène de centre $\mathrm{O}$ et de rayon $\mathrm{R}$. Calculons le potentiel dû à son attraction sur un point $\mathrm{A}$ placé à une distance $a$ du centre. Désignons par $\mathrm{M}$ un point quelconque de la sphère à la distance $r$ du centre; soient $\widehat{\mathrm{MOA}}=\theta$, $u=\overline{\mathrm{AM}}$, et $\psi$ l'angle fait par l'azimut $\mathrm{MOA}$ avec un plan fixe quelconque passant par $\mathrm{OA}$. Un élément de surface $r\,dr\,d\theta$ dans le plan $\mathrm{MOA}$, en tournant autour de $\mathrm{OA}$, engendre un anneau dont le potentiel sur $\mathrm{A}$ est
\[
\frac{\rho\cdot 2\pi r^2\,dr\sin\theta\,d\theta}{u}.
\]

Nous devons donc calculer l'intégrale double
\[
2\pi\rho\int_0^{\mathrm{R}}r^2\,dr\int_0^\pi\frac{\sin\theta\,d\theta}{u}.
\]

Or,
\[
u^2=a^2+r^2-2ar\cos\theta;
\]
par suite, quand $r$ reste constant,
\[
\frac{\sin\theta\,d\theta}{u}=\frac{du}{ar}.
\]

Nous aurons donc l'intégrale
\[
\mathrm{V}=\frac{2\pi\rho}{a}\int_0^{\mathrm{R}}r\,dr\int du.
\]

Je n'ai pas écrit les limites pour $u$. Nous avons, en effet, pour les fixer, besoin de distinguer le cas où le point est intérieur de celui où il est extérieur.

Soit d'abord le point extérieur. Pour une valeur de $r$, $u$ variera
\Folio{172}%
entre $a-r$ et $a+r$; donc
\[
\int du=2r,
\]
et le potentiel sera alors égal à $\dfrac{4\pi\rho\mathrm{R}^3}{3a}$.

Il est donc le même que si la masse attirante était concentrée au centre de la sphère.

Si le point est intérieur, nous séparerons la masse attirante en deux parties : l'une intérieure, l'autre extérieure à la sphère de rayon $\mathrm{OA}$. Pour la partie intérieure, le calcul est le même que plus haut, et l'on a $\frac{4}{3}\pi\rho a^2$ pour valeur correspondante du potentiel. Pour la partie extérieure, $u$ varie entre $r-a$ et $r+a$, ce qui donne le potentiel $2\pi\rho(\mathrm{R}^2-a^2)$. Donc, additionnant,
\[
\mathrm{V}=2\pi\rho\left(\mathrm{R}^2-\frac{a^2}{3}\right).
\]

Nous avons ainsi pour le potentiel deux expressions analytiques différentes. On a, en désignant par $x$, $y$, $z$ les coordonnées de $\mathrm{A}$, le centre de la sphère étant l'origine,
\[
\mathrm{V}(x,y,z)=2\pi\rho\left(\mathrm{R}^2-\frac{x^2+y^2+z^2}{3}\right),
\]
quand le point $(x,y,z)$ est à l'intérieur, et
\[
\mathrm{V}(x,y,z)=\frac{\dfrac{4}{3}\pi\rho\mathrm{R}^3}{\sqrt{x^2+y^2+z^2}}
\]
quand il est à l'extérieur. Les expressions et leurs dérivées partielles du premier ordre prennent respectivement les mêmes valeurs sur la sphère de rayon $\mathrm{R}$; il n'en est pas de même pour les dérivées partielles du second ordre.

\Para{8.} Résumons les propriétés générales du potentiel $\mathrm{V}(x,y,z)$, établies jusqu'ici. C'est une fonction continue dans tout l'espace, ainsi que ses dérivées partielles du premier ordre. Les dérivées secondes sont continues à l'intérieur et à l'extérieur des masses attirantes; la surface de séparation du milieu extérieur et des
\Folio{173}%
masses attirantes sera pour elles une surface de discontinuités. Nous avons en outre
\[
\Delta\mathrm{V}=0
\]
à l'extérieur, et
\[
\Delta\mathrm{V}=-4\pi\rho
\]
à l'intérieur des masses attirantes. De plus, $\mathrm{V}(x,y,z)$ tend vers zéro quand le point $(x,y,z)$ s'éloigne à l'infini d'une manière quelconque.

Nous allons établir maintenant que ces propriétés sont caractéristiques du potentiel. On suppose donc donnés un ou plusieurs volumes $v$ et une fonction $\mathrm{V}(x,y,z)$ satisfaisant à toutes les conditions précédentes; $\rho$ est une fonction également donnée de $(x,y,z)$ à l'intérieur de chaque volume. Montrons que :

\emph{$\mathrm{V}$ représentera nécessairement le potentiel en $(x,y,z)$ dû à l'attraction d'une matière répartie dans chacun des volumes, la loi de la densité étant représentée en chaque point par la fonction $\rho$.}

Les masses qui viennent d'être définies auront un potentiel $\mathrm{V}_1$ et l'on aura
\[
\Delta\mathrm{V}_1=0,\qquad\text{ou}\qquad \Delta\mathrm{V}_1=-4\pi\rho,
\]
suivant que $(x,y,z)$ sera à l'extérieur ou à l'intérieur. Par suite
\[
\Delta(\mathrm{V}-\mathrm{V}_1)=0,
\]
que le point soit à l'intérieur ou à l'extérieur des volumes $v$. Nous avons donc une fonction
\[
\mathrm{U}=\mathrm{V}-\mathrm{V}_1,
\]
continue dans tout l'espace, ainsi que ses dérivées partielles du premier ordre. Nous savons qu'elle a des dérivées secondes continues et qu'elle satisfait à l'équation de Laplace en tous les points de l'espace, en exceptant seulement les surfaces $\mathrm{E}$ limitant les volumes $v$. De plus $\mathrm{U}$ s'annule à l'infini.

Il est facile d'établir que \emph{les surfaces fermées $\mathrm{E}$ ne peuvent être pour les dérivées secondes des surfaces de discontinuité} et que l'équation $\Delta\mathrm{U}=0$ sera encore vérifiée pour les points de ces surfaces. Considérons, à cet effet, une surface quelconque $\mathrm{S}$ comprenant à son intérieur une de ces surfaces $\mathrm{E}$, et deux autres surfaces
\Folio{174}%
$\mathrm{E}'$ et $\mathrm{E}''$ très voisines de $\mathrm{E}$, l'une extérieure et l'autre intérieure à $\mathrm{E}$. Soit $\mathrm{M}$ un point de l'espace compris entre $\mathrm{S}$ et $\mathrm{E}'$; nous avons
\[
\begin{aligned}
\mathrm{U}_{\mathrm{M}}={}&\frac{1}{4\pi}\iint\limits_{\mathrm{S}}
\left(\mathrm{U}\frac{d\dfrac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{U}}{dn}\right)d\sigma\\
&-\frac{1}{4\pi}\iint\limits_{\mathrm{E}'}
\left(\mathrm{U}\frac{d\dfrac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{U}}{dn}\right)d\sigma,
\end{aligned}
\]
les dérivées étant prises dans les deux cas dans le sens des normales intérieures aux surfaces géométriques $\mathrm{S}$ et $\mathrm{E}'$. D'ailleurs (Ch.~VI, \S~1)
\[
0=\iint\limits_{\mathrm{E}''}
\left(\mathrm{U}\frac{d\dfrac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{U}}{dn}\right)d\sigma;
\]
par suite, on peut écrire
\[
\begin{aligned}
\mathrm{U}_{\mathrm{M}}={}&\frac{1}{4\pi}\iint\limits_{\mathrm{S}}
\left(\mathrm{U}\frac{d\dfrac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{U}}{dn}\right)d\sigma\\
&+\frac{1}{4\pi}\iint\limits_{\mathrm{E}''}
\left(\mathrm{U}\frac{d\dfrac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{U}}{dn}\right)d\sigma\\
&-\frac{1}{4\pi}\iint\limits_{\mathrm{E}'}
\left(\mathrm{U}\frac{d\dfrac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{U}}{dn}\right)d\sigma;
\end{aligned}
\]
mais, puisque $\mathrm{E}'$ et $\mathrm{E}''$ sont très voisines l'une de l'autre, les deux dernières intégrales, où ne figurent que $\mathrm{U}$ et ses dérivées premières supposées continues même pour les points de la surface $\mathrm{E}$, seront très peu différentes l'une de l'autre. Comme d'ailleurs leur différence est constante, elle doit être rigoureusement nulle. Donc
\[
\mathrm{U}_{\mathrm{M}}=\frac{1}{2\pi}\Sic{p174a}\iint\limits_{\mathrm{S}}
\left(\mathrm{U}\frac{d\dfrac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{U}}{dn}\right)d\sigma.
\]

Si le point $\mathrm{M}$ est à l'intérieur de $\mathrm{E}$, des calculs analogues établissent que $\mathrm{U}_{\mathrm{M}}$ est donnée par la même formule. Mais la fonction $\mathrm{U}$ du point $\mathrm{M}$, donnée par cette formule, est continue, ainsi que ses dérivées du premier et du second ordre, pour tous les points à l'intérieur de $\mathrm{S}$. La surface $\mathrm{E}$ n'est donc pas une surface de singularités, et l'on a, même pour les points de $\mathrm{E}$, $\Delta\mathrm{U}=0$. C'est ce que nous voulions démontrer.

\Folio{175}%
Revenant alors à la fonction $\mathrm{U}$, nous voyons que $\mathrm{U}$ et ses dérivées du premier et du second ordre sont continues dans tout l'espace, et de plus on a toujours
\[
\Delta\mathrm{U}=0.
\]

Donc d'après le théorème du \S~8 (Ch.~VI), $\mathrm{U}$ se réduit à une constante qui ne pourra être que zéro puisque la fonction devient nulle à l'infini. Nous avons alors
\[
\mathrm{V}=\mathrm{V}_1,
\]
et la fonction $\mathrm{V}$ coïncide avec le potentiel $\mathrm{V}_1$.

\Para{9.} D'après le théorème précédent, on connaîtra le potentiel dû à l'attraction d'un corps, si l'on a pu déterminer une fonction $\mathrm{V}$ satisfaisant à toutes les conditions précédentes. C'est ce qu'a fait Dirichlet dans un de ses Mémoires pour le cas de l'ellipsoïde\footnote{\emph{Journal de Crelle}, t.~32.}. Soit l'ellipsoïde représenté par l'équation
\[
\tag{E}
\frac{x^2}{a^2}+\frac{y^2}{b^2}+\frac{z^2}{c^2}=1.
\]

Supposons-le rempli d'une matière homogène de densité $\rho$. Nous allons former \emph{a priori} une fonction $\mathrm{V}(x,y,z)$, qui jouira des propriétés indiquées et devra, par suite, représenter le potentiel dû à l'attraction de cet ellipsoïde.

On sait que, si l'on considère l'équation en $u$,
\[
\tag{3}
\frac{x^2}{a^2+u}+\frac{y^2}{b^2+u}+\frac{z^2}{c^2+u}=1\qquad (a>b>c),
\]
elle a trois racines réelles comprises entre $-a^2$ et $-b^2$, $-b^2$ et $-c^2$, $-c^2$ et $+\infty$.

Si le point $(x,y,z)$ est à l'extérieur de l'ellipsoïde, la racine supérieure à $-c^2$ est positive. Nous allons désigner par $u$ une fonction de $x$, $y$, $z$, qui sera nulle quand ce point sera à l'intérieur de l'ellipsoïde et sera égale à la racine positive de l'équation (3) quand il sera à l'extérieur.

\Folio{176}%
Dans ces conditions formons l'intégrale
\[
\mathrm{V}=\pi abc\rho\int_u^\infty
\frac{1-\dfrac{x^2}{a^2+\lambda}-\dfrac{y^2}{b^2+\lambda}-\dfrac{z^2}{c^2+\lambda}}
{\sqrt{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}}\,d\lambda.
\]

$\mathrm{V}$ est une fonction de $x$, $y$ et $z$ : elle représente, nous allons l'établir, le potentiel dû à l'attraction de l'ellipsoïde.

Cette fonction est d'abord évidemment continue dans tout l'espace et s'annule à l'infini. La règle de différentiation sous le signe d'intégration donne de suite, si le point est extérieur,
\[
\begin{aligned}
\frac{\partial\mathrm{V}}{\partial x}
&=\pi abc\rho\int_u^\infty
\frac{\dfrac{-2x}{a^2+\lambda}\,d\lambda}{\sqrt{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}}\\
&\quad-\pi abc\rho
\frac{\left(1-\dfrac{x^2}{a^2+u}-\dfrac{y^2}{b^2+u}-\dfrac{z^2}{c^2+u}\right)\dfrac{\partial u}{\partial x}}
{\sqrt{(a^2+u)(b^2+u)(c^2+u)}}
\end{aligned}
\]
ou
\[
\frac{\partial\mathrm{V}}{\partial x}
=-2\pi abc\rho x\int_u^\infty
\frac{d\lambda}{(a^2+\lambda)\sqrt{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}}.
\]

La même formule convient pour le cas où le point est à l'intérieur, en prenant alors, comme nous l'avons dit, $u=0$. Cette dérivée est continue dans tout l'espace.

Passons aux dérivées secondes; on a, en supposant le point extérieur,
\[
\begin{aligned}
\frac{\partial^2\mathrm{V}}{\partial x^2}
=2\pi abc\rho\Biggl(&-\int_u^\infty
\frac{d\lambda}{(a^2+\lambda)\sqrt{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}}\\
&+\frac{\dfrac{x}{a^2+u}\dfrac{\partial u}{\partial x}}
{\sqrt{(a^2+u)(b^2+u)(c^2+u)}}\Biggr),
\end{aligned}
\]
et des expressions analogues pour $\dfrac{\partial^2\mathrm{V}}{\partial y^2}$ et $\dfrac{\partial^2\mathrm{V}}{\partial z^2}$.

En faisant la somme $\Delta\mathrm{V}$, on rencontre l'intégrale
\[
\int_u^\infty\left(\frac{1}{a^2+\lambda}+\frac{1}{b^2+\lambda}+\frac{1}{c^2+\lambda}\right)
\frac{d\lambda}{\sqrt{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}},
\]
\Folio{177}%
dont la valeur est trouvée de suite égale à $\dfrac{2}{\sqrt{(a^2+u)(b^2+u)(c^2+u)}}$, si l'on remarque que la quadrature indéfinie
\[
\begin{aligned}
&\int\left(\frac{1}{a^2+\lambda}+\frac{1}{b^2+\lambda}+\frac{1}{c^2+\lambda}\right)
\frac{d\lambda}{\sqrt{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}}\\
&\qquad=-\frac{2}{\sqrt{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}}.
\end{aligned}
\]

De plus,
\[
\frac{x}{a^2+u}\frac{\partial u}{\partial x}
+\frac{y}{b^2+u}\frac{\partial u}{\partial y}
+\frac{z}{c^2+u}\frac{\partial u}{\partial z}=+2,
\]
comme on le vérifie en dérivant successivement l'équation (3) par rapport à $x$, $y$, $z$, et en ajoutant après avoir multiplié respectivement ces équations dérivées par $\dfrac{x}{a^2+u}$, $\dfrac{y}{b^2+u}$, $\dfrac{z}{c^2+u}$. Nous aurons donc
\[
\begin{aligned}
\Delta\mathrm{V}=2\pi abc\rho\Biggl(&-\frac{2}{\sqrt{(a^2+u)(b^2+u)(c^2+u)}}\\
&+\frac{2}{\sqrt{(a^2+u)(b^2+u)(c^2+u)}}\Biggr)=0.
\end{aligned}
\]

Le point a été supposé extérieur. Si le point est intérieur, il faut supposer $\dfrac{\partial u}{\partial x}=\dfrac{\partial u}{\partial y}=\dfrac{\partial u}{\partial z}=0$ et faire $u=0$. On a alors de suite
\[
\Delta\mathrm{V}=-4\pi\rho.
\]

\emph{La fonction $\mathrm{V}$ représente donc le potentiel de l'attraction due à l'ellipsoïde $\mathrm{E}$.}

\Unit{7.III}
\begin{headc}
\textbf{III. --- Attraction d'une couche superficielle.\\
Théorème de M.~Bertrand.}
\end{headc}

\Para{10.} Nous terminons cette étude sur l'attraction par l'examen d'un cas qui se rencontre fréquemment dans les applications. Considérons une surface fermée $\mathrm{S}$, et une surface $\mathrm{S}'$ infiniment rapprochée de la première. Soit $d\sigma$ un élément de $\mathrm{S}$; menons la normale à cette surface en un point de l'élément $d\sigma$, et désignons par $\varepsilon$ la longueur de cette normale comprise entre $\mathrm{S}$ et $\mathrm{S}'$. Le cylindre ayant pour base $d\sigma$ et pour hauteur $\varepsilon$ a pour volume $\varepsilon\,d\sigma$; si $\delta$
\Folio{178}%
désigne la densité de la matière formant cet élément de volume, la masse de celui-ci sera
\[
\varepsilon\delta\,d\sigma.
\]

Nous poserons $\varepsilon\delta=\rho$, et, faisant tendre $\mathrm{S}'$ vers $\mathrm{S}$, nous allons supposer que le produit $\varepsilon\delta$ tende pour chaque point de la surface vers une limite déterminée. Nous concentrons ainsi la masse de l'élément de volume sur l'élément de surface $d\sigma$; c'est une fiction analogue à celle par laquelle on concentre une masse déterminée en un point matériel. La masse attirante va donc être supposée concentrée sur la surface $\mathrm{S}$, avec la \emph{densité superficielle} $\rho$. Il pourra être utile, dans certains cas, de revenir à l'origine même de cette notion.

Le potentiel dû à l'attraction d'une couche superficielle sera l'intégrale
\[
\mathrm{V}=\iint\frac{\rho\,d\sigma}{r},
\]
étendue à la surface $\mathrm{S}$, $r$ désignant toujours la distance du point attiré $\mathrm{A}$ de coordonnées $x,y,z$ à l'élément $d\sigma$. Quand le point $\mathrm{A}$ ne fait pas partie de la surface $\mathrm{S}$, $\mathrm{V}$ est évidemment continue ainsi que ses dérivées partielles, et l'on a
\[
\frac{\partial\mathrm{V}}{\partial x}=\mathrm{X},\qquad
\frac{\partial\mathrm{V}}{\partial y}=\mathrm{Y},\qquad
\frac{\partial\mathrm{V}}{\partial z}=\mathrm{Z},
\]
$\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ désignant les composantes de l'attraction de la couche sur $\mathrm{A}$. Le potentiel $\mathrm{V}$ est encore parfaitement déterminé quand le point est sur la surface et ne cesse pas d'être une fonction continue quand $\mathrm{A}$ traverse la surface. Pour le montrer, traçons sur la surface une petite courbe fermée $\gamma$, et supposons que le pied $\mathrm{M}$ de la normale menée du point $\mathrm{A}$ à la surface tombe à l'intérieur de cette courbe. Prenons comme axe des $z$ la droite $\mathrm{MA}$, le point $\mathrm{M}$ étant l'origine, et deux axes rectangulaires quelconques dans le plan tangent à la surface en $\mathrm{M}$. Le potentiel sera représenté par
\[
\iint\frac{\rho\,dx\,dy\,\sqrt{1+p^2+q^2}}{\sqrt{x^2+y^2+(z-h)^2}},
\]
en posant
\[
\mathrm{MA}=h,\qquad \frac{\partial z}{\partial x}=p,\qquad
\frac{\partial z}{\partial y}=q.
\]

\Folio{179}%
Nous n'avons à nous préoccuper que du potentiel dû à l'attraction de l'aire limitée par $\gamma$. L'intégrale précédente doit donc être étendue à la projection de cette aire sur le plan des $xy$; mais cette intégrale est moindre que
\[
\iint\frac{\rho\,dx\,dy\,\sqrt{1+p^2+q^2}}{\sqrt{x^2+y^2}},
\]
et, par suite, en prenant les coordonnées polaires $\mathrm{R}$ et $\theta$ dans le plan $(xy)$, moindre que
\[
\iint\rho\,d\mathrm{R}\,d\theta\,\sqrt{1+p^2+q^2},
\]
intégrale qui sera très petite si l'aire limitée par $\gamma$ est très petite. Donc, quand le point $\mathrm{A}$ traverse la surface, le potentiel $\mathrm{V}$ ne cesse pas d'être une fonction continue.

Il n'en est pas de même pour les dérivées partielles, qui cessent d'avoir un sens quand le point est sur la surface. Sans m'arrêter sur cette question, je veux seulement faire connaître à ce sujet une formule essentielle qui va être très utile dans la démonstration de deux théorèmes qui termineront ce Chapitre.

\Para{11.} Considérons une surface fermée $\mathrm{S}$ et une couche étendue sur sa surface; on la suppose telle que l'attraction, sur tout point intérieur, soit nulle. Dans ces conditions, le potentiel dû à l'attraction de cette couche sera constant à l'intérieur et, par conséquent, sur la surface $\mathrm{S}$ qui est dite alors une surface de \emph{niveau}, c'est-à-dire une surface où le potentiel est constant. Soit $\mathrm{C}$ la valeur constante du potentiel sur $\mathrm{S}$; à l'extérieur, le potentiel est une fonction variable avec la position du point $(x,y,z)$ et qui varie depuis la valeur $\mathrm{C}$ jusqu'à zéro, quand le point s'éloigne indéfiniment. Envisageons une surface de niveau $\mathrm{S}'$ infiniment voisine de $\mathrm{S}$ et un élément $d\sigma$ sur celle-ci. Par les points du contour de cet élément, menons des courbes orthogonales aux surfaces de niveau; ces courbes formeront une sorte de surface cylindrique, et je considère le volume limité par ce petit cylindre et les deux surfaces $\mathrm{S}$ et $\mathrm{S}'$. Appliquons à ce volume la relation générale de Gauss (§~6)
\[
\iint\frac{d\mathrm{V}}{dn}\,d\sigma=-4\pi\mathrm{M}.
\]

\Folio{180}%
Les termes de l'intégrale relatifs à la surface latérale et à l'élément $d\sigma$ sont nuls, puisque le cylindre a ses génératrices normales aux surfaces de niveau et que, d'autre part, $\mathrm{V}$ reste constant quand on pénètre dans la surface. L'intégrale se réduit donc à l'élément $\dfrac{d\mathrm{V}}{dn}\,d\sigma'$ relatif à l'élément $d\sigma'$ découpé sur la surface $\mathrm{S}'$ par le cylindre. D'ailleurs, on a (§~10)
\[
\mathrm{M}=\varepsilon\delta\,d\sigma=\rho\,d\sigma,
\]
et, par suite, l'égalité précédente se réduit ici à
\[
\frac{d\mathrm{V}}{dn}\,d\sigma'=-4\pi\rho\,d\sigma.
\]

Or, faisons tendre $\mathrm{S}'$ vers $\mathrm{S}$, le rapport $\dfrac{d\sigma'}{d\sigma}$ tend vers l'unité, et il nous reste
\[
\rho=-\frac{1}{4\pi}\frac{d\mathrm{V}}{dn},
\]
\emph{formule capitale} où il faut bien entendre que $\dfrac{d\mathrm{V}}{dn}$ représente la limite de la dérivée relative à la normale extérieure pour la surface de niveau $\mathrm{S}'$, quand celle-ci se rapproche indéfiniment de $\mathrm{S}$.

Voici une conséquence intéressante de cette formule. Supposons que l'on ait, sur la surface $\mathrm{S}$, deux couches différentes n'exerçant aucune action à l'intérieur. Soient, en chaque point, $\rho$ et $\rho_1$ les densités superficielles pour ces deux couches, $\mathrm{V}$ et $\mathrm{V}_1$ les potentiels qui leur correspondent. $\mathrm{V}$ et $\mathrm{V}_1$ auront chacun une valeur constante sur la surface, soit $m$ le rapport de ces deux constantes. Les deux potentiels
\[
\mathrm{V},\quad m\mathrm{V}_1
\]
auront la même valeur sur $\mathrm{S}$; ils devront donc coïncider à l'extérieur (§~7). Donc, pour chaque élément, nous avons
\[
\frac{d\mathrm{V}}{dn}=m\frac{d\mathrm{V}_1}{dn},
\]
et, par suite,
\[
\rho=m\rho_1.
\]

\emph{Les deux densités sont dans le même rapport en tous les points de la surface.}

\Folio{181}%
\Para{12.} Je considère maintenant une famille de surfaces
\[
\mathrm{V}(x,y,z)=\mathrm{const.},
\]
la fonction $\mathrm{V}$ satisfaisant à l'équation $\Delta\mathrm{V}=0$, à l'extérieur d'un certain volume $\mathrm{P}$, et s'annulant à l'infini ainsi que ses dérivées partielles comme un potentiel. On suppose, de plus, que, $\mathrm{C}$ variant depuis une certaine valeur $\gamma$ jusqu'à zéro, les surfaces
\[
\tag{4}
\mathrm{V}(x,y,z)=\mathrm{C}
\]
soient des surfaces fermées, enveloppant entièrement le volume $\mathrm{P}$. Prenons une de ces surfaces et étalons sur elle une couche dont la densité en chaque point soit inversement proportionnelle à la distance à la surface infiniment voisine. Nous allons établir que~:

\emph{L'action de cette couche, pour tout point qui lui est intérieur, est nulle, et que, pour les points extérieurs, les surfaces de niveau sont les surfaces de la famille considérée.}

Tout d'abord, nous pouvons prendre comme expression de la densité
\[
\rho=-\frac{1}{4\pi}\frac{d\mathrm{V}}{dn},
\]
expression inversement proportionnelle à $dn$, puisque, quand on passe d'une surface à la surface voisine, $d\mathrm{V}$ est constant. Soit $\mathrm{A}$ un point intérieur à la surface $\mathrm{S}$ définie par l'équation (4), la formule de Green, appliquée pour le volume indéfini extérieur à cette surface, nous donne
\[
\iint\left(\frac{1}{r}\frac{d\mathrm{V}}{dn}-\mathrm{V}\frac{d\dfrac{1}{r}}{dn}\right)d\sigma=0.
\]

Or, sur la surface, $\mathrm{V}$ a la valeur constante $\mathrm{C}$; donc
\[
\mathrm{C}=-\frac{1}{4\pi}\iint\frac{1}{r}\frac{d\mathrm{V}}{dn}\,d\sigma
=\iint\frac{\rho\,d\sigma}{r}.
\]

Ainsi, quel que soit le point $\mathrm{A}$ intérieur à $\mathrm{S}$, le potentiel dû à l'attraction de la couche étendue sur $\mathrm{S}$ est égale à la constante $\mathrm{C}$. L'attraction de cette couche est donc nulle sur tout point intérieur.

\Folio{182}%
Appliquons encore la formule de Green, mais en supposant le point $\mathrm{A}$ extérieur à $\mathrm{S}$. Nous aurons
\[
\begin{aligned}
\mathrm{V}_{\mathrm{A}}&=-\frac{1}{4\pi}\iint\left(\frac{1}{r}\frac{d\mathrm{V}}{dn}-\mathrm{V}\frac{d\dfrac{1}{r}}{dn}\right)d\sigma\\
&=-\frac{1}{4\pi}\iint\frac{1}{r}\frac{d\mathrm{V}}{dn}\,d\sigma
=\iint\frac{\rho\,d\sigma}{r},
\end{aligned}
\]
ce qui montre que le potentiel dû à l'attraction de la couche est égal, au point $\mathrm{A}$, à la valeur $\mathrm{V}_{\mathrm{A}}$ de la fonction $\mathrm{V}(x,y,z)$ en ce point. La famille des surfaces, dont nous sommes parti, donne donc les surfaces de niveau.

Le théorème précédent est un cas particulier d'une proposition plus générale donnée par Green dans le Mémoire que nous avons déjà cité. Elle a été retrouvée postérieurement par Chasles.

\Para{13.} On doit à M.~Bertrand un théorème qui est, en quelque sorte, l'inverse de la question précédente et que des considérations géométriques avaient conduit l'éminent géomètre à énoncer comme très vraisemblable. On peut l'établir comme il suit\footnote{\emph{Comptes rendus}, t.~CVII, p.~984.}~:

On a, je le suppose, une famille de surfaces fermées telles que, si l'on couvre une quelconque d'entre elles d'une couche dont la densité soit en chaque point inversement proportionnelle à la distance à la surface infiniment voisine, l'attraction de cette couche sur tout point intérieur soit nulle. Nous allons établir que, dans ces conditions, \emph{les surfaces extérieures à la couche seront pour elles des surfaces de niveau}.

Désignons par
\[
f(x,y,z)=\lambda
\]
l'une quelconque des surfaces. Si $\mathrm{A}$ désigne un point intérieur à $\mathrm{S}$ et $r$ sa distance à l'élément variable $d\sigma$ de cette surface, l'intégrale
\[
\iint\frac{1}{r}\left(\frac{\partial f}{\partial x}\cos\alpha+\frac{\partial f}{\partial y}\cos\beta+\frac{\partial f}{\partial z}\cos\gamma\right)d\sigma
\]
ou encore
\[
\tag{5}
\iint\frac{1}{r}\left(\frac{\partial f}{\partial x}\,dy\,dz+\frac{\partial f}{\partial y}\,dz\,dx+\frac{\partial f}{\partial z}\,dx\,dy\right),
\]
\Folio{183}%
étendue à $\mathrm{S}$, ne dépend pas de la position de $\mathrm{A}$; le multiplicateur de $\dfrac{d\sigma}{r}$ est, en effet, dans la première intégrale $\dfrac{df}{dn}$ et est bien, par suite, inversement proportionnel à $dn$. Or prenons deux surfaces $\mathrm{S}$ et $\mathrm{S}'$ ($\mathrm{S}'$ étant extérieur à $\mathrm{S}$ et correspondant à la valeur $\lambda'$ du paramètre); nous pouvons dire que l'intégrale (5), étendue à la surface intérieure de $\mathrm{S}$ et à la surface extérieure de $\mathrm{S}'$, est indépendante de la position de $\mathrm{A}$. Or cette intégrale, comme nous le savons, peut se remplacer par l'intégrale triple
\[
\iiint\left[
\frac{\partial}{\partial x}\left(\frac{1}{r}\frac{\partial f}{\partial x}\right)
+\frac{\partial}{\partial y}\left(\frac{1}{r}\frac{\partial f}{\partial y}\right)
+\frac{\partial}{\partial z}\left(\frac{1}{r}\frac{\partial f}{\partial z}\right)
\right]dx\,dy\,dz,
\]
étendue au volume compris entre $\mathrm{S}$ et $\mathrm{S}'$, laquelle est la somme de l'intégrale
\[
\tag{6}
\iiint\frac{1}{r}\left(\frac{\partial^2f}{\partial x^2}+\frac{\partial^2f}{\partial y^2}+\frac{\partial^2f}{\partial z^2}\right)dx\,dy\,dz
\]
et de l'intégrale
\[
\iiint\left[
\frac{\partial\left(\frac{1}{r}\right)}{\partial x}\frac{\partial f}{\partial x}
+\frac{\partial\left(\frac{1}{r}\right)}{\partial y}\frac{\partial f}{\partial y}
+\frac{\partial\left(\frac{1}{r}\right)}{\partial z}\frac{\partial f}{\partial z}
\right]dx\,dy\,dz,
\]
qui, d'après la formule préliminaire de Green, se réduit à
\[
-\iint f\frac{d\dfrac{1}{r}}{dn}\,d\sigma
\]
et est par suite égale à $4\pi(\lambda'-\lambda)$; car, $f$ étant constant sur les deux surfaces d'intégration, nous sommes ramené à l'intégrale de Gauss.

De là résulte que l'intégrale (6) ne dépend pas de la position de $\mathrm{A}$. Or supposons maintenant $\lambda'=\lambda+d\lambda$, l'élément de volume $dx\,dy\,dz$ se réduit à
\[
d\sigma\,dn=\frac{d\sigma\,d\lambda}{\sqrt{\left(\frac{\partial f}{\partial x}\right)^2+\left(\frac{\partial f}{\partial y}\right)^2+\left(\frac{\partial f}{\partial z}\right)^2}},
\]
car
\[
\frac{df}{dn}=\sqrt{\left(\frac{\partial f}{\partial x}\right)^2+\left(\frac{\partial f}{\partial y}\right)^2+\left(\frac{\partial f}{\partial z}\right)^2}.
\]

\Folio{184}%
L'intégrale (6), en supprimant le facteur $d\lambda$, se réduit alors à
\[
\tag{7}
\iint\frac{\dfrac{\partial^2f}{\partial x^2}+\dfrac{\partial^2f}{\partial y^2}+\dfrac{\partial^2f}{\partial z^2}}{\sqrt{\left(\dfrac{\partial f}{\partial x}\right)^2+\left(\dfrac{\partial f}{\partial y}\right)^2+\left(\dfrac{\partial f}{\partial z}\right)^2}}\,\frac{d\sigma}{r}.
\]

D'autre part, l'intégrale (5) peut aussi s'écrire
\[
\tag{8}
\iint\sqrt{\left(\frac{\partial f}{\partial x}\right)^2+\left(\frac{\partial f}{\partial y}\right)^2+\left(\frac{\partial f}{\partial z}\right)^2}\,\frac{d\sigma}{r}.
\]

Les intégrales (7) et (8) ne dépendent donc pas de la position de $\mathrm{A}$ à l'intérieur de $\mathrm{S}$; il en résulte que (§~11) le quotient
\[
\frac{\dfrac{\partial^2f}{\partial x^2}+\dfrac{\partial^2f}{\partial y^2}+\dfrac{\partial^2f}{\partial z^2}}{\left(\dfrac{\partial f}{\partial x}\right)^2+\left(\dfrac{\partial f}{\partial y}\right)^2+\left(\dfrac{\partial f}{\partial z}\right)^2}
\]
reste constant sur chaque surface; il est donc une fonction de $f(x,y,z)$.

La démonstration va maintenant s'achever facilement~: de la relation
\[
\tag{9}
\frac{\Delta f}{\left(\dfrac{\partial f}{\partial x}\right)^2+\left(\dfrac{\partial f}{\partial y}\right)^2+\left(\dfrac{\partial f}{\partial z}\right)^2}=\mathrm{F}(f),
\]
on déduit immédiatement qu'il existe une fonction $\mathrm{V}$ de $f$ satisfaisant à l'équation de Laplace. Soit, en effet,
\[
\mathrm{V}=\psi(f);
\]
le calcul de $\Delta\mathrm{V}$ donne de suite
\[
\Delta\mathrm{V}=\frac{d^2\psi}{df^2}\left[
\left(\frac{\partial f}{\partial x}\right)^2+\left(\frac{\partial f}{\partial y}\right)^2+\left(\frac{\partial f}{\partial z}\right)^2\right]
+\frac{d\psi}{df}\Delta f.
\]

L'équation $\Delta\mathrm{V}=0$ revient donc à
\[
\frac{\Delta f}{\left(\dfrac{\partial f}{\partial x}\right)^2+\left(\dfrac{\partial f}{\partial y}\right)^2+\left(\dfrac{\partial f}{\partial z}\right)^2}
=-\frac{\dfrac{d^2\psi}{df^2}}{\dfrac{d\psi}{df}},
\]
et la condition nécessaire et suffisante pour qu'on puisse trouver
\Folio{185}%
une fonction $\psi(f)$ vérifiant cette relation est que l'on ait l'identité (9).

L'équation de la famille de surfaces
\[
f(x,y,z)=\lambda
\]
peut donc se mettre sous la forme
\[
\mathrm{V}(x,y,z)=\mathrm{C},
\]
et, par suite, nous nous trouvons ramené au théorème précédent. Toutefois une objection se présente; dans le cas actuel, nous ne savons rien sur la façon dont se comporte la fonction $\mathrm{V}(x,y,z)$ à l'infini. Mais cela importe peu, si l'on a soin de modifier de la manière suivante le raisonnement fait au paragraphe précédent. Considérons deux surfaces fermées $\mathrm{S}$ et $\mathrm{S}'$
\[
\mathrm{V}(x,y,z)=\mathrm{C},\qquad \mathrm{V}(x,y,z)=\mathrm{C}';
\]
on suppose $\mathrm{S}$ intérieur à $\mathrm{S}'$.

Soit $\mathrm{A}$ un point compris entre ces deux surfaces. On aura, d'après la formule classique,
\[
\begin{aligned}
\mathrm{V}_{\mathrm{A}}={}&\frac{1}{4\pi}\iint\limits_{\mathrm{S}}\left(\mathrm{V}\frac{d\dfrac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{V}}{dn}\right)d\sigma\\
&+\frac{1}{4\pi}\iint\limits_{\mathrm{S}'}\left(\mathrm{V}\frac{d\dfrac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{V}}{dn}\right)d\sigma;
\end{aligned}
\]
pour la première intégrale, la dérivée est prise vers l'extérieur de la surface; elle est prise vers l'intérieur dans la seconde. Mais $\mathrm{V}$ étant constant sur les surfaces d'intégration, la formule précédente se réduit à
\[
\mathrm{V}_{\mathrm{A}}=-\frac{1}{4\pi}\iint\limits_{\mathrm{S}}\frac{1}{r}\frac{d\mathrm{V}}{dn}\,d\sigma+\mathrm{C}'
-\frac{1}{4\pi}\iint\limits_{\mathrm{S}'}\frac{1}{r}\frac{d\mathrm{V}}{dn}\,d\sigma,
\]

Or la seconde intégrale, celle qui est relative à la surface $\mathrm{S}'$, est indépendante par hypothèse de la position de $\mathrm{A}$. Donc $\mathrm{V}_{\mathrm{A}}$ qui, à une constante près, se réduit à
\[
-\frac{1}{4\pi}\iint\frac{1}{r}\frac{d\mathrm{V}}{dn}\,d\sigma,
\]
représente le potentiel au point $\mathrm{A}$ de l'action exercée par la
\Folio{186}%
couche de densité $-\dfrac{1}{4\pi}\dfrac{d\mathrm{V}}{dn}$ étalée sur $\mathrm{S}$. Les surfaces
\[
\mathrm{V}(x,y,z)=\mathrm{const.}
\]
extérieures à la surface $\mathrm{S}$ sont donc les surfaces de niveau pour cette couche. C'est ce que nous voulions établir.

\Para{14.} Faisons une application au cas où la famille considérée de surfaces est une famille d'ellipsoïdes homofocaux,
\[
\frac{x^2}{a^2+\lambda}+\frac{y^2}{b^2+\lambda}+\frac{z^2}{c^2+\lambda}=1.
\]

En désignant, pour des valeurs données de $x$, $y$, $z$, la plus grande racine de cette équation par $\lambda$, nous devons calculer
\[
\sqrt{\left(\frac{\partial\lambda}{\partial x}\right)^2+\left(\frac{\partial\lambda}{\partial y}\right)^2+\left(\frac{\partial\lambda}{\partial z}\right)^2}.
\]

Or, en différentiant successivement par rapport à $x$, $y$, $z$, on trouve immédiatement $\dfrac{\partial\lambda}{\partial x}$, $\dfrac{\partial\lambda}{\partial y}$, $\dfrac{\partial\lambda}{\partial z}$ et finalement, pour l'expression précédente,
\[
\frac{2}{\sqrt{\dfrac{x^2}{(a^2+\lambda)^2}+\dfrac{y^2}{(b^2+\lambda)^2}+\dfrac{z^2}{(c^2+\lambda)^2}}}.
\]

En particulier, pour l'ellipsoïde correspondant à $\lambda=0$, la loi de la densité, en supposant celle-ci inversement proportionnelle à la distance à la surface infiniment voisine, pourra être représentée par
\[
\frac{1}{\sqrt{\dfrac{x^2}{a^4}+\dfrac{y^2}{b^4}+\dfrac{z^2}{c^4}}}.
\]

Je dis que pour une telle couche l'action sur un point intérieur est nulle. Pour l'établir, nous aurons recours à l'artifice suivant~: Imaginons un second ellipsoïde homothétique, concentrique au premier et extérieur, et supposons que l'espace compris entre ces deux surfaces soit rempli d'une matière de densité constante $\delta$. Cette masse n'exercera aucune action sur un point intérieur $\mathrm{A}$. Pour le voir, il suffit de considérer un cône d'ouverture infiniment
\Folio{187}%
petite $d\Sigma$, ayant pour sommet le point $\mathrm{A}$. On sait que deux ellipsoïdes homothétiques détachent sur une même sécante des portions égales, c'est-à-dire qu'en désignant par $r_1$ et $r'_1$, $r_2$ et $r'_2$ les distances respectives du point $\mathrm{A}$ aux points de rencontre d'une sécante, passant par ce point, avec les deux ellipsoïdes, on aura $r_1-r_2=r'_1-r'_2$. De cette propriété résulte immédiatement que les deux masses, découpées par le cône élémentaire dans le volume attirant, exerceront sur le point $\mathrm{A}$ une même attraction, qui aura pour expression
\[
\delta\,d\Sigma\int dr=\delta\,d\Sigma(r_1-r_2)=\delta\,d\Sigma(r'_1-r'_2).
\]

Soit maintenant $1+\alpha$ le rapport de similitude des deux ellipsoïdes, $\alpha$ étant très petit. Appelons $p$ la perpendiculaire abaissée du centre sur le plan tangent à l'élément $d\sigma$ du premier ellipsoïde; le cône ayant $\mathrm{A}$ pour sommet et pour base $d\sigma$ découpera dans le volume attirant un volume élémentaire égal à
\[
p\alpha\,d\sigma,
\]
car $p\alpha$ représentera la distance de deux plans tangents correspondants dans les deux ellipsoïdes homothétiques. La masse de cet élément sera donc
\[
p\alpha\varepsilon\,d\sigma\Sic{p187a},
\]
et la densité superficielle sur l'ellipsoïde, comme il a été expliqué (§~10), sera proportionnelle à $p$. Or on a
\[
p=\frac{1}{\sqrt{\dfrac{x^2}{a^4}+\dfrac{y^2}{b^4}+\dfrac{z^2}{c^4}}}.
\]

Nous retombons donc sur la couche que nous avons obtenue plus haut. Pour une telle couche, dont l'action sur un point intérieur est nulle, les surfaces de niveau à l'extérieur seront, d'après le théorème de M.~Bertrand, des ellipsoïdes homofocaux à l'ellipsoïde sur lequel est étalée la couche considérée. Cette remarquable proposition est due à Poisson.

\Unit{7.IV}
\Folio{188}%
\begin{headc}
\textbf{IV. --- Méthode de M.~Robin pour la recherche d'une couche\\
sans action sur un point intérieur.}
\end{headc}

\Para{15.} Nous terminerons ce Chapitre en faisant la recherche de la couche étalée sur une surface convexe et sans action sur un point intérieur. D'après ce que nous avons dit plus haut (§~11), cette couche est unique si l'on fait abstraction d'un facteur constant par lequel on peut multiplier la densité en chaque point de la surface. Ce problème est du plus grand intérêt, car il revient au problème de la distribution de l'électricité. Parmi les diverses méthodes proposées pour le résoudre, une des plus élégantes est celle de M.~Robin (\emph{Comptes rendus des séances de l'Académie des Sciences}, t.~CIV, p.~1834). Nous allons l'exposer, en démontrant d'abord une formule préliminaire, obtenue par cet auteur dans sa remarquable Thèse sur le problème de la distribution de l'électricité\footnote{G.~\textsc{Robin}, \emph{Annales de l'École Normale}, 1886 (supplément).}.

\Para{16.} Nous considérons donc une couche étalée sur une surface fermée convexe et n'exerçant aucune action sur un point intérieur. En un point fixe $m$ sur la surface, je mène la normale $n$ et je prends sur cette droite, à l'\emph{intérieur} de la surface, un point $m_1$ infiniment voisin de $m$. L'action exercée par la couche sur le point $m_1$ est nulle. Évaluons la composante suivant $mm_1$ de l'action exercée par la couche sur le point $m$; elle sera représentée par l'intégrale
\[
\tag{10}
\iint\frac{\rho\cos\varphi}{r^2}\,d\sigma,
\]
où $\varphi$ désigne l'angle fait avec la normale $mm_1$ par la droite joignant le point $m$ à l'élément $d\sigma$. (On aura soin de ne pas confondre cet angle avec celui qui a été désigné par la même lettre dans un Chapitre précédent.) L'intégrale précédente a un sens parfaitement déterminé; on s'en assure en prenant le point $m$ pour origine et introduisant les coordonnées polaires avec lesquelles l'élément ne devient plus infini. En désignant de même par $\varphi_1$ l'angle que fait avec $m_1m$ la droite joignant le point $m_1$ à l'élément $d\sigma$, l'intégrale
\Folio{189}%
\[
\tag{11}
\iint\frac{\rho\cos\varphi_1}{r_1^2}\,d\sigma
\]
représentera la projection sur $m_1m$ de l'action de la couche en $m_1$; cette intégrale sera donc nulle par hypothèse. Formons la somme des intégrales (10) et (11); il est facile de l'évaluer. Partageons, en effet, la surface en deux parties, dont l'une est l'aire $\Sigma$ infiniment petite, découpée autour de $m$ par une sphère de rayon infiniment petit $r'$, ce rayon étant toutefois infiniment grand par rapport à la distance $mm_1$. La somme des intégrales (10) et (11), relatives à la portion de la surface extérieure à l'aire $\Sigma$, est infiniment petite; car, le rayon $r$\Sic{p189a} une fois fixé, l'action exercée sur $m_1$ par cette portion de surface varie d'une manière continue quand $m_1$ se rapproche indéfiniment de $m$. Il reste à évaluer la somme pour l'aire $\Sigma$. L'intégrale (10) a évidemment une valeur infiniment petite; l'intégrale (11) représente, à un infiniment petit près, le produit par $\rho_m$ de l'angle solide sous lequel on voit du point $m_1$ l'aire $\Sigma$~: c'est ce qu'on voit nettement en introduisant l'angle $\psi$ fait par la normale à l'élément $d\sigma$ et la droite joignant cet élément au point $m_1$. L'intégrale peut s'écrire
\[
\iint\rho\,\frac{\cos\varphi_1}{\cos\psi}\,\frac{\cos\psi\,d\sigma}{r_1^2}
\]
et, si l'on appelle $\rho_m$ la valeur de $\rho$ au point $m$, cette expression différera très peu de
\[
\rho_m\iint\frac{\cos\varphi_1}{\cos\psi}\,\frac{\cos\psi\,d\sigma}{r_1^2}.
\]

Or $\dfrac{\cos\varphi_1}{\cos\psi}$ est très voisin de l'unité; nous sommes donc ramené à
\[
\rho_m\iint\frac{\cos\psi\,d\sigma}{r_1^2}.
\]

Nous avons cette fois l'intégrale de Gauss. Le multiplicateur de $\rho_m$ est l'angle solide sous lequel du point $m_1$ on voit l'aire $\Sigma$; il est donc très voisin de $2\pi$, et nous arrivons enfin à la formule
\[
\tag{12}
\rho_m=\frac{1}{2\pi}\iint\frac{\rho\cos\varphi}{r^2}\,d\sigma,
\]
puisque, comme il a été dit, l'intégrale (11) est nulle. C'est une
\Folio{190}%
équation fonctionnelle à laquelle satisfait la densité $\rho$, considérée comme fonction de point sur la surface, quand cette densité correspond à une couche sans action sur un point intérieur.

\emph{Cette équation fonctionnelle définit complètement, à un facteur constant près, la densité} $\rho$. Pour le voir, reprenons le raisonnement précédent, sans nous appuyer, bien entendu, sur ce que l'intégrale (11) est nulle. De l'existence supposée de l'équation (12), on tire précisément la conclusion que l'intégrale (11) est nulle ou, pour parler plus rigoureusement, qu'elle est infiniment petite si le point $m_1$ est infiniment voisin de la surface. Ceci suffit à établir que $\rho$ représente la densité d'une couche sans action sur un point intérieur. En effet, considérons la surface $\mathrm{S}'$, parallèle à la surface convexe donnée $\mathrm{S}$, obtenue en portant sur la normale intérieure une longueur constante infiniment petite. En chaque point de $\mathrm{S}'$, la dérivée $\dfrac{d\mathrm{V}}{dn}$ du potentiel dû à la couche étalée sur $\mathrm{S}$, est infiniment petite; or on a, d'après la formule préliminaire de Green, où l'on fait $\mathrm{U}=\mathrm{V}$,
\[
\iiint\left[
\left(\frac{\partial\mathrm{V}}{\partial x}\right)^2+
\left(\frac{\partial\mathrm{V}}{\partial y}\right)^2+
\left(\frac{\partial\mathrm{V}}{\partial z}\right)^2\right]dx\,dy\,dz
=-\iint\mathrm{V}\frac{d\mathrm{V}}{dn}\,d\sigma,
\]
l'intégrale triple étant étendue au volume limité par $\mathrm{S}'$ et l'intégrale double étant étendue à cette surface. Or $\dfrac{d\mathrm{V}}{dn}$ est infiniment petit; il en sera, par suite, de même des dérivées partielles $\dfrac{\partial\mathrm{V}}{\partial x}$, $\dfrac{\partial\mathrm{V}}{\partial y}$, $\dfrac{\partial\mathrm{V}}{\partial z}$ en tous les points de l'intérieur. Ces expressions, indépendantes de la surface $\mathrm{S}'$, étant aussi petites que l'on veut, sont rigoureusement nulles, et, par suite, $\mathrm{V}$ est constant à l'intérieur. La couche de densité $\rho$ étendue sur $\mathrm{S}$ est donc sans action sur un point intérieur; c'est ce que nous voulions démontrer.

Faisons encore la remarque importante que la densité $\rho$ d'une couche sans action sur un point intérieur ne peut s'annuler en aucun point de la surface convexe $\mathrm{S}$. C'est ce que montre l'équation fonctionnelle de M.~Robin. En effet, $\cos\varphi$ étant toujours positif, les éléments de l'intégrale (12) sont tous positifs et l'on ne peut avoir, par suite, $\rho_m=0$. Il y aura certainement un certain nombre positif, au-dessous duquel ne descendra pas la densité $\rho$.

\Folio{191}%
\Para{17.} Nous sommes maintenant en mesure de résoudre le problème proposé. Donnons-nous une fonction \emph{quelconque} $f$, bien déterminée, finie et continue en tout point de $\mathrm{S}$; pour fixer les idées, nous supposerons cette fonction positive en tous les points de la surface. Je forme la suite d'intégrales
\[
\begin{array}{r@{}l}
f_1&\displaystyle{}=\frac{1}{2\pi}\iint\frac{f\cos\varphi}{r^2}\,d\sigma,\\\noalign{\vskip 5pt}
f_2&\displaystyle{}=\frac{1}{2\pi}\iint\frac{f_1\cos\varphi}{r^2}\,d\sigma,\\\noalign{\vskip 5pt}
\multicolumn{2}{c}{\makebox[8.0em]{\dotfill,}}\\\noalign{\vskip 5pt}
f_n&\displaystyle{}=\frac{1}{2\pi}\iint\frac{f_{n-1}\cos\varphi}{r^2}\,d\sigma.
\end{array}
\]

La première équation donne une fonction $f_1$ du point arbitraire $m$ sur la surface; avec cette fonction, on forme la seconde intégrale, et ainsi de suite. L'angle $\varphi$ a la même signification qu'au paragraphe précédent, c'est l'angle formé par la droite $r$ qui va de $m$ à l'élément $d\sigma$ avec la normale intérieure en $m$. On va démontrer que \emph{$f_n$ tend vers la densité $\rho$ d'une couche sans action sur un point intérieur}.

On peut écrire
\[
f_1=\frac{1}{2\pi}\iint\frac{f}{\rho}\,\frac{\rho\cos\varphi}{r^2}\,d\sigma.
\]

Soient $\mathrm{A}$ le maximum, $\mathrm{B}$ le minimum du rapport $\dfrac{f}{\rho}$. En suivant la même idée que plus haut avec M.~C.~Neumann, partageons la surface $\mathrm{S}$ en deux parties~: l'une, $\alpha$, pour laquelle la valeur de $\dfrac{f}{\rho}$ est supérieure à $\dfrac{\mathrm{A}+\mathrm{B}}{2}$; l'autre, $\beta$, pour laquelle cette valeur sera inférieure ou égale à $\dfrac{\mathrm{A}+\mathrm{B}}{2}$. On aura
\[
\begin{aligned}
2\pi f_1&\leqq\mathrm{A}\iint\limits_\alpha\frac{\rho\cos\varphi}{r^2}\,d\sigma
+\frac{\mathrm{A}+\mathrm{B}}{2}\iint\limits_\beta\frac{\rho\cos\varphi}{r^2}\,d\sigma,\\
2\pi f_1&\geqq\frac{\mathrm{A}+\mathrm{B}}{2}\iint\limits_\alpha\frac{\rho\cos\varphi}{r^2}\,d\sigma
+\mathrm{B}\iint\limits_\beta\frac{\rho\cos\varphi}{r^2}\,d\sigma,
\end{aligned}
\]
\Folio{192}%
ce qui peut encore s'écrire
\[
\begin{aligned}
2\pi f_1&\leqq\mathrm{A}\iint\limits_{\mathrm{S}}\frac{\rho\cos\varphi}{r^2}\,d\sigma
-\frac{\mathrm{A}-\mathrm{B}}{2}\iint\limits_\beta\frac{\rho\cos\varphi}{r^2}\,d\sigma,\\
2\pi f_1&\geqq\mathrm{B}\iint\limits_{\mathrm{S}}\frac{\rho\cos\varphi}{r^2}\,d\sigma
+\frac{\mathrm{A}-\mathrm{B}}{2}\iint\limits_\alpha\frac{\rho\cos\varphi}{r^2}\,d\sigma.
\end{aligned}
\]

Or nous avons vu que $\displaystyle\iint\limits_{\mathrm{S}}\frac{\rho\cos\varphi}{r^2}\,d\sigma=2\pi\rho$.

Posons
\[
\iint\limits_\alpha\frac{\rho\cos\varphi}{r^2}\,d\sigma=\theta_\alpha,
\qquad \iint\limits_\beta\frac{\rho\cos\varphi}{r^2}\,d\sigma=\theta_\beta.
\]

On aura donc
\[
\begin{aligned}
\frac{f_1}{\rho}&\leqq\mathrm{A}-\frac{\mathrm{A}-\mathrm{B}}{2}\,\frac{\theta_\beta}{2\pi\rho},\\
\frac{f_1}{\rho}&\geqq\mathrm{B}+\frac{\mathrm{A}-\mathrm{B}}{2}\,\frac{\theta_\alpha}{2\pi\rho}.
\end{aligned}
\]

Nous avons deux limites entre lesquelles est comprise $\dfrac{f_1}{\rho}$ pour un point $m$ de la surface. Pour un autre point $m'$, nous aurions des inégalités analogues
\[
\begin{aligned}
\frac{f'_1}{\rho'}&\leqq\mathrm{A}-\frac{\mathrm{A}-\mathrm{B}}{2}\,\frac{\theta'_\beta}{2\pi\rho'},\\
\frac{f'_1}{\rho'}&\geqq\mathrm{B}+\frac{\mathrm{A}-\mathrm{B}}{2}\,\frac{\theta'_\alpha}{2\pi\rho'},
\end{aligned}
\]
les accents indiquant que les fonctions et les intégrales $\theta$ sont prises pour le point $m'$.

Nous tirons des inégalités qui précèdent
\[
\begin{aligned}
\frac{f_1}{\rho}-\frac{f'_1}{\rho'}&\leqq\mathrm{A}-\mathrm{B}-\frac{\mathrm{A}-\mathrm{B}}{2}\left(\frac{\theta_\beta}{2\pi\rho}+\frac{\theta'_\alpha}{2\pi\rho'}\right),\\
\frac{f_1}{\rho}-\frac{f'_1}{\rho'}&\geqq\mathrm{B}-\mathrm{A}+\frac{\mathrm{A}-\mathrm{B}}{2}\left(\frac{\theta_\alpha}{2\pi\rho}+\frac{\theta'_\beta}{2\pi\rho'}\right).
\end{aligned}
\]

Or il est évident que
\[
\frac{\theta_\beta}{4\pi\rho}+\frac{\theta'_\alpha}{4\pi\rho'}<1
\qquad(\alpha+\beta=\mathrm{S}),
\]
\Folio{193}%
car chacun des termes est moindre que $\dfrac{1}{2}$; de plus, cette somme restera supérieure à un nombre positif plus petit que l'unité. Il en est de même de
\[
\frac{\theta_\alpha}{4\pi\rho}+\frac{\theta'_\beta}{4\pi\rho'}.
\]

Nous en concluons, enfin,
\[
\left|\frac{f_1}{\rho}-\frac{f'_1}{\rho'}\right|<\mu(\mathrm{A}-\mathrm{B})
\qquad(0<\mu<1).
\]

Si donc on désigne par $\mathrm{A}_1$ et $\mathrm{B}_1$ le maximum et le minimum de $\dfrac{f_1}{\rho}$, on aura
\[
\mathrm{A}_1-\mathrm{B}_1<\mu(\mathrm{A}-\mathrm{B}),
\]
et, en général, $\mathrm{A}_n$, $\mathrm{B}_n$ désignant le maximum et le minimum de $\dfrac{f_n}{\rho}$, on a
\[
\mathrm{A}_n-\mathrm{B}_n<\mu^n(\mathrm{A}-\mathrm{B}).
\]

Si donc $f_n$ tend vers une limite pour chaque point $m$ de la surface, il est manifeste que le quotient
\[
\frac{f_n}{\rho}
\]
tend vers une constante, puisque la différence entre son maximum et son minimum tend vers zéro quand $n$ augmente infiniment.

Or l'inégalité précédente elle-même \emph{montre que $f_n$ tend vers une limite}; on peut, en effet, écrire
\[
f_n=\frac{1}{2\pi}\iint\frac{f'_{n-1}}{\rho'}\,\frac{\rho'\cos\varphi}{r^2}\,d\sigma,
\]
en mettant explicitement en évidence, sous le signe d'intégration, au moyen des accents, que les fonctions se rapportent à l'élément $d\sigma$. Par suite,
\[
f_n-f_{n-1}=\frac{1}{2\pi}\iint\left[\frac{f'_{n-1}}{\rho'}-\frac{f_{n-1}}{\rho}\right]\frac{\rho'\cos\varphi}{r^2}\,d\sigma,
\]
puisque
\[
\rho=\frac{1}{2\pi}\iint\frac{\rho'\cos\varphi}{r^2}\,d\sigma;
\]
mais
\[
\left|\frac{f'_{n-1}}{\rho'}-\frac{f_{n-1}}{\rho}\right|<\mu^{n-1}(\mathrm{A}-\mathrm{B});
\]
\Folio{194}%
nous avons donc
\[
|f_n-f_{n-1}|<\mu^{n-1}\rho(\mathrm{A}-\mathrm{B})<\mu^{n-1}\rho_0(\mathrm{A}-\mathrm{B}),
\]
en désignant par $\rho_0$ le maximum de $\rho$.

Si l'on écrit alors
\[
f_n=f_0+(f_1-f_0)+\ldots+(f_n-f_{n-1}),
\]
on voit que la limite de $f_n$ existe bien et peut être regardée comme la somme d'une série, dont les termes décroissent à la façon d'une progression géométrique décroissante.

Il est donc démontré que
\[
\lim f_n=\mathrm{C}\rho\qquad(\text{pour }n=\infty),
\]
$\mathrm{C}$ étant une constante. Cette constante $\mathrm{C}$ ne peut d'ailleurs être nulle, quelle que soit la fonction initiale $f$, puisque, en particulier, si l'on prenait $f=\rho$, on aurait $\mathrm{C}=1$. La méthode précédente permet donc d'obtenir la densité de la couche sans action sur un point intérieur.

\ornament

\clearpage
\Unit{c8}
\Folio{195}%
\ChapHead{CHAPITRE VIII.}{INTÉGRATION DES SÉRIES. --- SÉRIES ENTIÈRES.}

\Unit{8.I}
\begin{headc}\textbf{I. --- Des séries uniformément convergentes.}\end{headc}

\Para{1.} Les fonctions se présentant souvent en Analyse sous forme de séries, il serait extrêmement utile d'avoir des règles qui permissent d'effectuer l'intégration ou la différentiation d'une fonction ainsi représentée. On sait malheureusement peu de chose de général sur ce sujet. Toutefois l'étude de ces questions a conduit à bien préciser la nature particulière de convergence de certaines séries dépendant d'un paramètre arbitraire. Soit
\[
u_0(x)+u_1(x)+\ldots+u_n(x)+\ldots
\]
une série dont les termes sont des fonctions continues d'une variable $x$~; la série est supposée convergente quand
\[
a\leqq x\leqq b.
\]

On la dira \emph{uniformément convergente dans cet intervalle}, quand, étant donné à l'avance un nombre $\varepsilon$, on peut prendre $n$ assez grand pour que le reste de la série
\[
\mathrm{R}_n(x)=u_{n+1}(x)+\ldots
\]
correspondant au nombre $n$, soit inférieur en valeur absolue à $\varepsilon$, \emph{quelle que soit la valeur de $x$ dans l'intervalle $(a,b)$}. En d'autres termes, l'approximation ne doit pas dépendre de la valeur particulière de $x$ que l'on considère.

Il est facile d'indiquer des séries, convergentes dans un intervalle, mais non uniformément convergentes~; soit, par exemple, la
\Folio{196}%
série
\[
x^2+\frac{x^2}{1+x^2}+\frac{x^2}{(1+x^2)^2}+\ldots+\frac{x^2}{(1+x^2)^n}+\ldots;
\]
elle est convergente pour toute valeur de $x$, mais elle n'est pas uniformément convergente dans un intervalle comprenant la valeur $x=0$. On a, en effet,
\[
\mathrm{R}_n(x)=\frac{1}{(1+x^2)^{n-1}},
\]
et on ne peut pas fixer $n$ de telle sorte que $\mathrm{R}_n(x)$ soit inférieur à $\varepsilon$, $x$ étant aussi voisin de zéro qu'on voudra.

\Para{2.} La notion de convergence uniforme étant établie, on peut faire, sur la fonction représentée par la série, quelques remarques aussi simples qu'importantes.

Tout d'abord \emph{la fonction $f(x)$ représentée par la série, uniformément convergente dans l'intervalle $(a,b)$,}
\[
f(x)=u_0(x)+u_1(x)+\ldots+u_n(x)+\ldots,
\]
\emph{où les termes sont des fonctions continues de $x$, sera elle-même une fonction continue dans cet intervalle.}

Écrivons
\[
f(x)=u_0+u_1+\ldots+u_n+\mathrm{R}_n.
\]

Nous pouvons, par hypothèse, prendre $n$ assez grand pour que $\lvert\mathrm{R}_n\rvert<\varepsilon$, $x$ étant quelconque dans l'intervalle $(a,b)$, et $\varepsilon$ désignant une quantité donnée à l'avance aussi petite que l'on voudra. On aura donc
\[
f(x')-f(x)=u'_0+u'_1+\ldots+u'_n-(u_0+u_1+\ldots+u_n)+\mathrm{R}'_n-\mathrm{R}_n,
\]
quels que soient $x$ et $x'$, avec
\[
\lvert\mathrm{R}'_n-\mathrm{R}_n\rvert<2\varepsilon.
\]

D'autre part, la fonction $u_0+u_1+\ldots+u_n$, formée d'un nombre limité de termes, est continue~; par suite, on peut prendre $x'$ suffisamment voisin de $x$ pour que la différence
\[
(u'_0+u'_1+\ldots+u'_n)-(u_0+u_1+\ldots+u_n)
\]
\Folio{197}%
soit inférieure en valeur absolue à $\varepsilon$, et, par conséquent,
\[
\lvert f(x')-f(x)\rvert<3\varepsilon,
\]
si $x'$ est suffisamment voisin de $x$~; la fonction est donc continue.

\Para{3.} Montrons, en second lieu, que \emph{la fonction pourra être intégrée en faisant la somme des intégrales de chaque terme de la série}.

On a d'abord
\[
\int_\alpha^\beta f(x)\,dx=\int_\alpha^\beta u_0\,dx+\ldots+\int_\alpha^\beta u_n\,dx+\int_\alpha^\beta\mathrm{R}_n(x)\,dx,
\]
$\alpha$ et $\beta$ étant compris dans l'intervalle $(a,b)$. Mais, $n$ étant toujours fixé de la même manière,
\[
\left|\int_\alpha^\beta\mathrm{R}_n(x)\,dx\right|<\varepsilon\lvert\beta-\alpha\rvert,
\]
$\varepsilon$ étant aussi petit que l'on veut~; il en résulte que la série
\[
\int_\alpha^\beta u_0\,dx+\ldots+\int_\alpha^\beta u_n\,dx+\ldots
\]
est convergente et a pour limite $\displaystyle\int_\alpha^\beta f(x)\,dx$. On pourra donc faire l'intégration en intégrant chaque terme de la série et en faisant la somme de ces intégrales.

Relativement à \emph{la dérivation de $f(x)$}, la règle n'est plus aussi simple. Supposons que les fonctions $u$ aient des dérivées elles-même\Sic{p197a} continues~; la série
\[
\frac{du_0}{dx}+\frac{du_1}{dx}+\ldots+\frac{du_n}{dx}+\ldots
\]
ne sera pas nécessairement convergente~; telle est, par exemple, la série correspondante à $u_n=\dfrac{\sin(n^2x)}{n^2}$~; mais, \emph{si elle est uniformément convergente dans l'intervalle $(a,b)$, on peut affirmer qu'elle représente, dans cet intervalle, la dérivée de la fonction $f(x)$.}

\Folio{198}%
Soit, en effet,
\[
\varphi(x)=\frac{du_0}{dx}+\frac{du_1}{dx}+\ldots+\frac{du_n}{dx}+\ldots;
\]
on aura, d'après le théorème qui vient d'être établi,
\[
\int_\alpha^x\varphi(x)\,dx=(u_0-u_0^\alpha)+(u_1-u_1^\alpha)+\ldots+(u_n-u_n^\alpha)+\ldots,
\]
$u_n^\alpha$ désignant la valeur de $u_n(x)$ pour $x=\alpha$~; or la série dans le second membre représente la différence des séries
\[
u_0+u_1+\ldots+u_n+\ldots
\]
et
\[
u_0^\alpha+u_1^\alpha+\ldots+u_n^\alpha+\ldots.
\]

On a, par suite,
\[
f(x)-\int_\alpha^x\varphi(x)\,dx=u_0^\alpha+u_1^\alpha+\ldots+u_n^\alpha+\ldots,
\]
ce qui montre bien que $f(x)$ a pour dérivée $\varphi(x)$.

La notion de la convergence uniforme s'applique aux fonctions d'un nombre quelconque de variables. Soit, par exemple,
\[
u(x,y)=u_0(x,y)+u_1(x,y)+\ldots+u_n(x,y)+\ldots
\]
une série dont les termes sont des fonctions continues des deux variables $x$ et $y$ quand le point $(x,y)$ est à l'intérieur d'un contour $\mathrm{A}$. La série sera uniformément convergente dans ce contour, si l'on peut prendre $n$ assez grand pour que le reste de la série, relatif au nombre $n$, soit moindre qu'une quantité donnée à l'avance $\varepsilon$, quel que soit le point $(x,y)$ dans le contour $\mathrm{A}$. Le théorème relatif à l'intégration s'étend de lui-même~; si $\Sigma$ désigne une aire contenue dans $\mathrm{A}$, on aura
\[
\iint u(x,y)\,dx\,dy=\iint u_0(x,y)\,dx\,dy+\ldots+\iint u_n(x,y)\,dx\,dy+\ldots,
\]
les intégrales doubles étant étendues à l'aire $\Sigma$.

Nous nous bornerons à ces généralités~; nous allons les appliquer à une classe de séries qui jouent, dans la théorie des fonctions,
\Folio{199}%
un rôle capital, je veux parler des séries ordonnées suivant les puissances entières et positives de la variable.

\Unit{8.II}
\begin{headc}\textbf{II. --- Des séries ordonnées suivant les puissances entières et croissantes de la variable.}\end{headc}

\Para{5.}\Slp{p199a} La formule de Mac-Laurin conduit à considérer des séries ordonnées suivant les puissances positives et entières de la variable. Prenons, \emph{a priori}, une telle série
\[
\tag{1}
a_0+a_1x+a_2x^2+\ldots+a_nx^n+\ldots,
\]
où les $a$ désignent des constantes. Abel a donné, relativement à ces séries, deux propositions importantes. Désignons, d'une manière générale, par $\mathrm{A}$, la valeur absolue de $a$ et, par $\mathrm{X}$, la valeur absolue de $x$. Le premier théorème d'Abel est le suivant~:

\emph{Si, pour une valeur $x_0$ de $x$, on a, quel que soit $n$,}
\[
\mathrm{A}_n\mathrm{X}_0^n<\mathrm{M},
\]
\emph{$\mathrm{M}$ étant un nombre fixe, la série sera convergente pour toute valeur de $x$ inférieure à $\mathrm{X}_0$ en valeur absolue.}

Je dis, en effet, que la série à termes positifs
\[
\mathrm{A}_0+\mathrm{A}_1\mathrm{X}+\ldots+\mathrm{A}_n\mathrm{X}^n+\ldots
\]
sera convergente, si $\mathrm{X}<\mathrm{X}_0$. On le voit de suite, en remarquant que les termes de cette série sont moindres que ceux de la série
\[
\mathrm{M}+\mathrm{M}\left(\frac{\mathrm{X}}{\mathrm{X}_0}\right)+\ldots+\mathrm{M}\left(\frac{\mathrm{X}}{\mathrm{X}_0}\right)^n+\ldots,
\]
évidemment convergente. La série (1) est donc convergente quand on remplace chaque terme par sa valeur absolue, si
\[
\lvert x\rvert<\mathrm{X}_0;
\]
elle est donc elle-même convergente. En entendant par série \emph{absolument} convergente une série dans laquelle la série des valeurs absolues des termes est convergente, nous pouvons dire que la série est absolument convergente pour toute valeur de $x$ de module moindre que $\mathrm{X}_0$.

\Folio{200}%
Un cas particulier intéressant est celui où la série convergerait pour $x=x_0$~; dans ce cas, $\mathrm{A}_n\mathrm{X}_0^n$ tend manifestement vers zéro quand $n$ augmente indéfiniment, et nous pouvons appliquer le théorème précédent. Si donc la série converge pour $x=x_0$, elle converge pour toute valeur de $x$ telle que $\lvert x\rvert<\lvert x_0\rvert$.

Soit, pour fixer les idées, $x_0$ positif~; si la série (1) converge pour $x=x_0$, elle convergera, d'après ce qui précède, pour toute valeur positive de $x$ inférieur à $x_0$. Nous allons montrer, d'après Abel\footnote{\textsc{Abel}, \emph{Œuvres complètes}, t.~I (Mémoire sur la formule du binôme).}, que \emph{cette série est uniformément convergente dans l'intervalle $(-l,x_0)$}, la quantité positive $l$ étant inférieure à $x_0$.

\Para{6.} Pour établir cet important théorème, établissons d'abord un lemme préliminaire~:

\emph{Soient un nombre quelconque de quantités positives décroissantes}
\[
\varepsilon_0,\quad\varepsilon_1,\quad\ldots,\quad\varepsilon_p,
\]
\emph{et un même nombre de quantités réelles quelconques}
\[
u_0,\quad u_1,\quad\ldots,\quad u_p.
\]

\emph{Supposons que les sommes}
\[
\begin{array}{@{}l@{}}
s_0=u_0,\\
s_1=u_0+u_1,\\
s_2=u_0+u_1+u_2,\\
\dotfill,\\
s_p=u_0+u_1+\ldots+u_p
\end{array}
\]
\emph{soient toutes comprises entre deux nombres $\mathrm{A}$ et $\mathrm{B}$, je dis que la somme}
\[
\tag{2}
\varepsilon_0u_0+\varepsilon_1u_1+\ldots+\varepsilon_pu_p
\]
\emph{sera comprise entre $\mathrm{A}\varepsilon_0$ et $\mathrm{B}\varepsilon_0$.}

En effet, nous pouvons écrire
\[
u_0=s_0,\qquad u_1=s_1-s_0,\qquad\ldots,\qquad u_p=s_p-s_{p-1};
\]
\Folio{201}%
la somme (2) sera donc égale à
\[
s_0(\varepsilon_0-\varepsilon_1)+s_1(\varepsilon_1-\varepsilon_2)+\ldots+s_{p-1}(\varepsilon_{p-1}-\varepsilon_p)+s_p\varepsilon_p.
\]

Toutes les différences entre parenthèses sont positives~; si, à la place des $s$, on met $\mathrm{A}$ ou $\mathrm{B}$, on aura des limites inférieure et supérieure de la somme (2), ce qui nous donne
\[
\mathrm{A}\varepsilon_0<\varepsilon_0u_0+\ldots+\varepsilon_pu_p<\mathrm{B}\varepsilon_0,
\]
ce qui démontre le lemme énoncé\footnote{De ce lemme d'Abel, M.~Bonnet a déduit une forme importante de l'intégrale
\[
\int_a^b f(x)\varphi(x)\,dx\qquad(a<b),
\]
en supposant que $\varphi(x)$ varie dans le même sens de $a$ à $b$. Supposons $\varphi(x)$ positif et décroissant quand $x$ varie de $a$ à $b$.\par
Cette intégrale est la limite de la somme
\[
f(a)\varphi(a)(x_1-a)+\ldots.
\]
Or cette somme, d'après le lemme d'Abel, est comprise entre
\[
\mathrm{A}\varphi(a)\quad\text{et}\quad\mathrm{B}\varphi(a),
\]
en désignant par $\mathrm{A}$ et $\mathrm{B}$ la plus petite et la plus grande des sommes
\[
\begin{array}{@{}l@{}}
f(a)(x_1-a),\\
f(a)(x_1-a)+f(x_1)(x_2-x_1),\\
\dotfill,\\
f(a)(x_1-a)+\ldots+f(x_{n-1})(b-x_{n-1}).
\end{array}
\]
Passons à la limite~; on voit que l'intégrale proposée sera comprise entre
\[
\mathrm{A}_1\varphi(a)\quad\text{et}\quad\mathrm{B}_1\varphi(a),
\]
$\mathrm{A}_1$ et $\mathrm{B}_1$ désignant le minimum et le maximum de
\[
\int_a^x f(x)\,dx,
\]
quand $x$ varie entre $a$ et $b$. On peut donc écrire, et c'est le théorème de M.~Bonnet,
\[
\int_a^b f(x)\varphi(x)\,dx=\varphi(a)\int_a^\xi f(x)\,dx\qquad(a<\xi<b).
\]
Dans le cas où $\varphi(x)$ serait positif et croissant, on démontrerait de la même manière la formule
\[
\int_a^b f(x)\varphi(x)\,dx=\varphi(b)\int_\xi^b f(x)\,dx\qquad(a<\xi<b).
\]}.

\Folio{202}%
Arrivons maintenant à la démonstration du théorème~; il suffira évidemment de l'établir pour l'intervalle $(0,x_0)$. Par hypothèse, la série
\[
a_0+a_1x_0+\ldots+a_nx_0^n+\ldots
\]
est convergente~; on peut donc prendre $n$ assez grand pour que
\[
a_nx_0^n+\ldots+a_{n+p}x_0^{n+p}
\]
soit compris entre $-\alpha$ et $+\alpha$, quel que soit $p$, $\alpha$ étant une quantité donnée à l'avance aussi petite que l'on voudra. Or, dans la série
\[
a_0+a_1x+\ldots+a_nx^n+\ldots,
\]
la somme de $p+1$ termes, à la suite du $n^{\text{ième}}$, peut s'écrire
\[
\tag{3}
a^nx_0^n\Sic{p202a}\left(\frac{x}{x_0}\right)^n+a_{n+1}x_0^{n+1}\left(\frac{x}{x_0}\right)^{n+1}+\ldots+a_{n+p}x_0^{n+p}\left(\frac{x}{x_0}\right)^{n+p}.
\]

Appliquons le lemme précédent, en supposant que les $\varepsilon$ soient les puissances successives $\left(\dfrac{x}{x_0}\right)^n$, $\left(\dfrac{x}{x_0}\right)^{n+1}$, $\ldots$ et que $u_0=a_nx_0^n$, $u_1=a_{n+1}x_0^{n+1}$, $\ldots$. Les sommes $s_0$, $s_1$, $\ldots$ correspondantes seront toutes comprises entre $-\alpha$ et $+\alpha$. La somme (3) est donc comprise entre
\[
-\alpha\left(\frac{x}{x_0}\right)^n\quad\text{et}\quad+\alpha\left(\frac{x}{x_0}\right)^n,
\]
et, par conséquent, entre $-\alpha$ et $+\alpha$. Donc, \emph{quel que soit $x$ dans l'intervalle $(0,x_0)$}, le reste
\[
\mathrm{R}_n(x)=a_nx^n+a_{n+1}x^{n+1}+\ldots
\]
de la série
\[
a_0+a_1x+\ldots+a_nx^n+\ldots
\]
sera compris entre $-\alpha$ et $+\alpha$. La série est par suite \emph{uniformément convergente dans cet intervalle}. C'est le théorème d'Abel~; l'illustre géomètre l'énonce autrement, en insistant particulièrement sur le point suivant~: lorsque $x$ tend vers $x_0$, la limite des valeurs que prend la série entière est précisément la valeur de la série pour $x=x_0$. Avec nos locutions, ceci revient à dire que la convergence uniforme s'étend jusqu'à la valeur limite $x_0$ elle-même~; c'est ce que nous venons d'établir.

Le théorème d'Abel est d'un grand intérêt~; la remarque
\Folio{203}%
suivante en fera bien comprendre toute la valeur. Dans une série, dont les termes sont des fonctions continues de $x$,
\[
u_0+u_1+\ldots+u_n+\ldots,
\]
et qui converge pour les valeurs voisines de $x_0$ et pour $x_0$ elle-même, il peut arriver que la limite des valeurs de la série quand $x$ tend vers $x_0$ ne soit pas égale à la valeur de la série pour $x=x_0$. Ainsi prenons la série
\[
\sin x-\frac{\sin 2x}{2}+\frac{\sin 3x}{3}-\ldots;
\]
on démontrera, dans le Chapitre suivant, qu'elle représente $\dfrac{x}{2}$ lorsque $x$ est compris entre $-\pi$ et $+\pi$. Lorsque $x$ tend vers $\pi$, il est évident que la limite des valeurs de la série est $\dfrac{\pi}{2}$, et cette valeur n'est pas égale à la valeur même de la série qui est \emph{zéro} pour $x=\pi$.

\Para{7.} Indiquons quelques applications du théorème précédent. Lorsque $x$ est compris entre $-1$ et $+1$, la formule de Taylor donne le développement
\[
\begin{aligned}
(1+x)^m={}&1+mx+\frac{m(m-1)}{1\mathbin{.}2}x^2+\ldots\\
&+\frac{m(m-1)\ldots(m-n+1)}{1\mathbin{.}2\ldots n}x^n+\ldots.
\end{aligned}
\]

Lorsque $x$ tend vers \emph{un}, le premier membre tend vers $2^m$. La série du second membre, pour $x=1$, représentera donc $2^m$ quand elle sera convergente~; c'est ce qui résulte du théorème d'Abel. Nous avons donc à chercher dans quels cas la série
\[
\tag{4}
1+m+\frac{m(m-1)}{1\mathbin{.}2}+\ldots+\frac{m(m-1)\ldots(m-n+1)}{1\mathbin{.}2\ldots n}+\ldots
\]
est convergente.

Le rapport d'un terme au précédent est
\[
\frac{m-n+1}{n}=\frac{m+1}{n}-1.
\]

\Folio{204}%
Si donc $m+1\leq 0$, les termes ne peuvent décroître indéfiniment et la série diverge.

Soit donc $m>-1$. A partir d'une valeur suffisamment grande de $n$, la valeur absolue du rapport d'un terme au précédent sera
\[
1-\frac{m+1}{n};
\]
la valeur absolue des termes ira donc en diminuant~; de plus, les termes seront alternativement positifs et négatifs. Nous aurons donc montré que la série est convergente si nous établissons que le terme général tend vers \emph{zéro}. Prenons la série des valeurs absolues des termes, soit
\[
\mathrm{U}_0,\quad\mathrm{U}_1,\quad\ldots,\quad\mathrm{U}_n,\quad\ldots:
\]
on a
\[
\frac{\mathrm{U}_{n+1}}{\mathrm{U}_n}=1-\frac{m+1}{n}.
\]

Considérons, d'autre part, la série
\[
\mathrm{V}_0,\quad\mathrm{V}_1,\quad\ldots,\quad\mathrm{V}_n,\quad\ldots,
\]
où $\mathrm{V}_n=\dfrac{1}{n^{m+1}}$~: dans cette série, le rapport d'un terme au précédent est
\[
\begin{aligned}
\frac{\mathrm{V}_{n+1}}{\mathrm{V}_n}&=\left(1+\frac{1}{n}\right)^{-(m+1)}\\
&=1-\frac{m+1}{n}+\frac{(m+1)(m+2)}{1\mathbin{.}2}\,\frac{1}{n^2}\left(1+\frac{\theta}{n}\right)^{-m-3},
\end{aligned}
\]
en développant par la formule de Taylor et s'arrêtant au second terme. Le reste est positif, donc
\[
\frac{\mathrm{V}_{n+1}}{\mathrm{V}_n}>\frac{\mathrm{U}_{n+1}}{\mathrm{U}_n},
\]
inégalité d'où l'on conclut de suite
\[
\mathrm{U}_{n+p}<\mathrm{V}_{n+p}\frac{\mathrm{U}_n}{\mathrm{V}_n}.
\]

Laissons $n$ fixe et faisons croître $p$ indéfiniment, $\mathrm{V}_{n+p}$ tend vers zéro et par suite $\mathrm{U}_{n+p}$.

Donc le terme général
\[
\frac{m(m-1)\ldots(m-n+1)}{1\mathbin{.}2\ldots n}\qquad(m+1>0)
\]
\Folio{205}%
tend vers zéro quand $n$ augmente indéfiniment. En résumé, la série (4) est convergente et représente $2^m$ quand $m$ est supérieur à $-1$.

On établira, par des considérations analogues, que la série du binôme est convergente pour $x=-1$, quand $m$ est positif. La somme de la série est alors égale à \emph{zéro}.

\Para{8.} Abel a donné une règle intéressante concernant la multiplication des séries~; elle se déduit très élégamment de son théorème relatif aux séries entières.

Rappelons d'abord le théorème suivant, dû à Cauchy~:

Si on a deux séries \emph{absolument} convergentes
\[
\begin{aligned}
\mathrm{S}&=u_0+u_1+u_2+\ldots+u_n+\ldots,\\
\mathrm{S}'&=v_0+v_1+v_2+\ldots+v_n+\ldots,
\end{aligned}
\]
la série
\[
\mathrm{S}''=u_0v_0+(u_0v_1+u_1v_0)+\ldots+(u_0v_n+u_1v_{n-1}+\ldots+u_nv_0)+\ldots
\]
sera convergente et égale au produit des deux premières. Ce théorème est même exact, si l'on suppose seulement qu'une des deux séries soit absolument convergente~; c'est ce qu'a fait voir M.~Mertens (\emph{Journal de Crelle}, t.~79).

Abel, dans son énoncé, ne suppose pas que les deux séries $(\mathrm{S})$ et $(\mathrm{S}')$ soient absolument convergentes. La série $\mathrm{S}''$ pourrait alors être divergente~; mais, et c'est là le théorème, \emph{si elle converge, elle représentera le produit des deux premières}.

Formons en effet les deux séries
\[
\begin{aligned}
\Sigma&=u_0+u_1x+\ldots+u_nx^n+\ldots,\\
\Sigma'&=v_0+v_1x+\ldots+v_nx^n+\ldots,
\end{aligned}
\]
elles sont convergentes, par hypothèse, pour $x=1$, et elles sont absolument convergentes quand $\lvert x\rvert<1$. En appliquant la règle de multiplication de Cauchy, on a
\[
\Sigma\Sigma'=u_0v_0+(u_0v_1+u_1v_0)x+\ldots+(u_0v_n+\ldots+u_nv_0)x^n+\ldots.
\]

On suppose que cette dernière série converge pour $x=1$. Sa valeur $\mathrm{S}''$ pour $x=1$ est donc la limite des valeurs qu'elle prend
\Folio{206}%
quand $x$ tend vers \emph{un}. Mais $\Sigma\Sigma'$ tend vers $\mathrm{S}\mathrm{S}'$~: on aura donc
\[
\mathrm{S}\mathrm{S}'=\mathrm{S}''.
\]

La troisième série est bien le produit des deux premières.

\Para{9.} Revenons à la théorie générale des séries entières. Une telle série
\[
f(x)=a_0+a_1x+\ldots+a_nx^n+\ldots
\]
converge nécessairement dans un certain intervalle $(-\mathrm{L},+\mathrm{L})$, les deux valeurs limites étant exclues. De plus, dans tout intervalle $(\alpha,\beta)$ compris dans celui-là ($\alpha$ et $\beta$ étant distincts de $-\mathrm{L}$ et $+\mathrm{L}$), la convergence est uniforme. Soit, en particulier, l'intervalle $(0,x)$, où $\lvert x\rvert<\mathrm{L}$~; le théorème du paragraphe (3) nous permet d'écrire
\[
\int_0^x f(x)\,dx=a_0x+\frac{a_1x^2}{2}+\ldots+\frac{a_nx^{n+1}}{n+1}+\ldots.
\]

Considérons maintenant la série formée avec les dérivées
\[
\tag{5}
a_1+2a_2x+\ldots+na_nx^{n-1}+\ldots.
\]

Je dis que cette série est convergente entre $-\mathrm{L}$ et $+\mathrm{L}$. Soit en effet $x_0$ distinct de la limite $+\mathrm{L}$, mais aussi voisin d'elle que l'on voudra, on aura
\[
\mathrm{A}_nx_0^n<\mathrm{M},
\]
$\mathrm{M}$ étant indépendant de $n$. La série
\[
\mathrm{A}_1+2\mathrm{A}_2\mathrm{X}+\ldots+n\mathrm{A}_n\mathrm{X}^{n-1}+\ldots
\]
sera convergente si $\mathrm{X}<x_0$. En effet, ses termes sont moindres que ceux de la série évidemment convergente
\[
\frac{\mathrm{M}}{x_0}\left[1+2\,\frac{\mathrm{X}}{x_0}+\ldots+n\left(\frac{\mathrm{X}}{x_0}\right)^n+\ldots\right].
\]

La série (5) est donc absolument convergente pour toute valeur de $x$ moindre que $\mathrm{L}$ en valeur absolue, et, d'après les propriétés des séries entières, elle sera uniformément convergente dans l'intervalle $(\alpha,\beta)$. Donc, en appliquant le second théorème établi au \S~3, nous sommes assuré que \emph{la série (5) représente la dérivée de la fonction $f(x)$}.

\Folio{207}%
Nous avons donc établi ce théorème très important~:

\emph{La série}
\[
a_0+a_1x+\ldots+a_nx^n+\ldots,
\]
\emph{convergente dans l'intervalle $(-\mathrm{L},+\mathrm{L})$, définit dans cet intervalle une fonction continue, ayant une dérivée~; celle-ci peut être représentée par la série}
\[
a_1+2a_2x+\ldots+na_nx^{n-1}+\ldots.
\]

Considérons, comme application, la série
\[
f(x)=x-\frac{x^3}{3}+\frac{x^5}{5}-\frac{x^7}{7}+\ldots;
\]
elle est convergente entre $-1$ et $+1$~: nous aurons
\[
f'(x)=1-x^2+x^4-x^6+\ldots;
\]
cette dernière série est une progression géométrique décroissante dont la raison est $-x^2$. On a donc
\[
f'(x)=\frac{1}{1+x^2},
\]
et de là se conclut le développement
\[
\arctang x=x-\frac{x^3}{3}+\frac{x^5}{5}-\frac{x^7}{7}+\ldots,
\]
en prenant pour $\arctang x$ l'arc compris entre $-\dfrac{\pi}{2}$ et $+\dfrac{\pi}{2}$. Ce développement est valable pour $x$ compris entre $-1$ et $+1$. Pour $x=1$, la série du second membre, étant convergente, représentera $\arctang 1$, c'est-à-dire $\dfrac{\pi}{4}$.

\Para{10.} Examinons quelques cas particuliers où la série diverge pour la limite de l'intervalle de convergence. Soit la série
\[
\mathrm{F}(x)=1+\frac{x}{1^p}+\frac{x^2}{2^p}+\ldots+\frac{x^n}{n^p}+\ldots,
\]
$p$ étant un nombre positif. Cette série sera convergente pour toute valeur de $x$ comprise entre $-1$ et $+1$, car le rapport d'un terme au précédent a $x$ pour limite. Pour $x=1$, la série sera
\Folio{208}%
convergente si $p$ est supérieur à l'unité, elle sera au contraire divergente si $p$ est inférieur à l'unité. Dans ce dernier cas, quand $x$ tend vers l'unité, la série précédente augmente indéfiniment.

Nous plaçant dans l'hypothèse $p<1$, considérons le produit
\[
(1-x)^{1-p}\mathrm{F}(x).
\]

Nous allons montrer que \emph{ce produit tend vers une limite quand $x$ tend vers} un, \emph{en lui étant inférieur}. On a
\[
(1-x)^{1-p}\mathrm{F}(x)=(1-x)^{1-p}+\frac{x(1-x)^{1-p}}{1^p}+\ldots+\frac{x^n(1-x)^{1-p}}{n^p}+\ldots.
\]

Or considérons, pour une valeur fixe de $x$, la courbe, rapportée aux axes $\mathrm{X}$ et $\mathrm{Y}$, représentée par l'équation
\[
\mathrm{Y}=\frac{x^{\mathrm{X}}(1-x)^{1-p}}{\mathrm{X}^p}.
\]

D'après ce que nous avons expliqué (Ch.~I, \S~17), la série
\[
\frac{x^2(1-x)^{1-p}}{2^p}+\ldots+\frac{x^n(1-x)^{1-p}}{n^p}+\ldots
\]
sera comprise entre
\[
\int_1^\infty\frac{x^{\mathrm{X}}(1-x)^{1-p}}{\mathrm{X}^p}\,d\mathrm{X},\qquad\text{et}\qquad\int_1^\infty\frac{x^{\mathrm{X}}(1-x)^{1-p}}{\mathrm{X}^p}\,d\mathrm{X}-x(1-x)^{1-p}.
\]

Si donc l'intégrale
\[
\tag{6}
\int_1^\infty\frac{x^{\mathrm{X}}(1-x)^{1-p}}{\mathrm{X}^p}\,d\mathrm{X}
\]
tend vers une limite quand $x$ tend vers l'unité, cette limite sera celle du produit
\[
(1-x)^{1-p}\mathrm{F}(x).
\]

Or l'expression (6) a une limite que nous allons facilement trouver. Au lieu de l'intégrale précédente, nous pouvons prendre l'intégrale
\[
\tag{7}
\int_0^\infty\frac{x^{\mathrm{X}}(1-x)^{1-p}}{\mathrm{X}^p}\,d\mathrm{X},
\]
\Folio{209}%
qui n'en diffère que par la valeur
\[
(1-x)^{1-p}\int_0^1\frac{x^{\mathrm{X}}}{\mathrm{X}^p}\,d\mathrm{X},
\]
qui a un sens parfaitement déterminé, puisque $p<1$, et qui tend vers zéro pour $x=1$. Posons, dans l'intégrale (7), $x=e^{-\alpha}$~; $\alpha$ sera positif et tendra vers zéro.

Nous aurons alors à étudier l'intégrale
\[
(1-e^{-\alpha})^{1-p}\int_0^\infty e^{-\alpha\mathrm{X}}\mathrm{X}^{-p}\,d\mathrm{X};
\]
faisons enfin $\alpha\mathrm{X}=\mathrm{Y}$, il vient
\[
\frac{(1-e^{-\alpha})^{1-p}}{\alpha^{1-p}}\int_0^\infty e^{-\mathrm{Y}}\mathrm{Y}^{-p}\,d\mathrm{Y}.
\]

L'intégrale qui est en facteur ne dépend plus de $\alpha$~; elle a une valeur parfaitement déterminée, car, pour $\mathrm{Y}=0$, la fonction sous le signe d'intégration est de l'ordre de $\dfrac{1}{\mathrm{Y}^p}$, $p$ étant plus petit que l'unité~; et pour $\mathrm{Y}$ très grand, la fonction $e^{-\mathrm{Y}}$ est inférieure à toute puissance $\dfrac{1}{\mathrm{Y}^m}$, $m$ étant une quantité positive quelconque.

Quand on fait tendre $\alpha$ vers zéro, le premier facteur tend vers l'unité~; nous avons donc
\[
\lim_{x=1}(1-x)^{1-p}\mathrm{F}(x)=\int_0^\infty e^{-\mathrm{Y}}\mathrm{Y}^{-p}\,d\mathrm{Y}.
\]

Si nous introduisons l'intégrale
\[
\Gamma(p)=\int_0^\infty e^{-x}x^{p-1}\,dx,
\]
dont le sens est déterminé quand $p>0$, et que l'on désigne sous le nom d'\emph{intégrale eulérienne de seconde espèce}, nous pourrons écrire
\[
\lim_{x=1}(1-x)^{1-p}\mathrm{F}(x)=\Gamma(1-p).
\]

\Para{11.} Du résultat précédent nous allons déduire un théorème démontré par M.~Appell (\emph{Sur certaines séries ordonnées par
\Folio{210}%
rapport aux puissances croissantes d'une variable} (\emph{Comptes rendus}, t.~LXXXVII).

Soit une série
\[
f(x)=a_0+a_1x+\ldots+a_nx^n+\ldots,
\]
dans laquelle les coefficients $a$ sont positifs. On suppose que
\[
\lim_{n=\infty}a_n n^p=k,
\]
$k$ étant une constante différente de zéro, et $p$ un nombre positif. La série est évidemment convergente quand $x$ est compris entre $+1$ et $-1$. Elle diverge pour $x=1$, si $p$ est inférieur à l'unité, comme la série de terme général $\dfrac{1}{n^p}$.

Mais \emph{le produit}
\[
(1-x)^{1-p}f(x),
\]
\emph{tend vers une limite}, comme nous allons le montrer.

La solution sera immédiate, en se reportant au paragraphe précédent.

Nous avons, en effet, à partir d'une certaine valeur de $n$,
\[
\frac{k_1}{n^p}<a_n<\frac{k_2}{n^p},
\]
en désignant par $k_1$ et $k_2$ deux nombres tels que la suite
\[
0,\quad k_1,\quad k,\quad k_2
\]
soit rangée par ordre croissant de grandeur.

Prenons dans $f(x)$ les termes à partir du $n^{\text{ième}}$ seulement, et posons
\[
\varphi(x)=a_nx^n+\ldots.
\]

Si l'on considère les deux séries
\[
\begin{aligned}
\varphi_1(x)&=\frac{k_1x^n}{n^p}+\frac{k_1x^{n+1}}{(n+1)^p}+\ldots,\\
\varphi_2(x)&=\frac{k_2x^n}{n^p}+\frac{k_2x^{n+1}}{(n+1)^p}+\ldots,
\end{aligned}
\]
on aura
\[
\varphi_1(x)(1-x)^{1-p}<\varphi(x)(1-x)^{1-p}<\varphi_2(x)(1-x)^{1-p};
\]
\Folio{211}%
mais le premier et le dernier terme ont respectivement pour limites, quand $x$ tend vers \emph{un},
\[
k_1\Gamma(1-p)\qquad\text{et}\qquad k_2\Gamma(1-p).
\]

Par suite, le produit $f(x)(1-x)^{1-p}$ sera compris, quand $x$ sera infiniment voisin de l'unité, entre deux limites infiniment voisines des deux limites précédentes. D'autre part, on peut prendre $k_1$ et $k_2$ aussi voisins qu'on veut de $k$~; par conséquent, nous pouvons conclure que
\[
\lim_{x=1}(1-x)^{1-p}f(x)=k\Gamma(1-p).
\]

\Para{12.} C'est dans la théorie des fonctions d'une variable complexe que nous verrons surtout l'intérêt des séries procédant suivant les puissances entières et croissantes de la variable. Nous terminerons ce Chapitre en indiquant une proposition générale due à M.~Hadamard\footnote{\emph{Sur le rayon de convergence des séries ordonnées suivant les puissances d'une variable}, par M.~Hadamard (\emph{Comptes rendus}, t.~CVI).}, qui peut être utile pour déterminer l'intervalle de convergence de la série
\[
a_0+a_1x+\ldots+a_nx^n+\ldots.
\]

Faisons d'abord quelques remarques préliminaires. Soit une suite infinie de nombres positifs
\[
\tag{\ensuremath{\Sigma}
}u_0,\quad u_1,\quad\ldots,\quad u_m,\quad\ldots.
\]
Il peut arriver que cette suite contienne des termes supérieurs à tout nombre donné, si grand qu'il soit. Supposons qu'il n'en soit pas ainsi, c'est-à-dire que tous ces nombres restent inférieurs à une quantité assignable $\mathrm{L}$. On pourra alors distinguer deux classes de nombres. Dans la première, on mettra tout nombre $\mathrm{A}$ tel qu'il existe toujours dans la suite $\Sigma$, à partir d'un rang aussi élevé que l'on veut, des termes supérieurs à $\mathrm{A}$~; on mettra dans la seconde tout nombre $\mathrm{B}$, tel que tous les termes de la suite $\Sigma$, à partir d'un certain rang, soient moindres que $\mathrm{B}$. Ceci posé, considérons deux de ces nombres $\mathrm{A}$ et $\mathrm{B}$ ($\mathrm{A}<\mathrm{B}$)~; on peut prendre, par exemple, $\mathrm{A}=0$ et $\mathrm{B}=\mathrm{L}$. Partageons l'intervalle $(\mathrm{A},\mathrm{B})$ en deux parties égales~; si le point de subdivision est de seconde classe, nous le
\Folio{212}%
substituerons à $\mathrm{B}$, sinon nous le substituerons à $\mathrm{A}$. Dans l'un et l'autre cas, nous aurons un intervalle réduit de moitié, dans lequel la limite supérieure sera un nombre de la seconde classe, et la limite inférieure un nombre de la première. On opérera de la même manière sur ce second intervalle, et ainsi de suite. Tous ces intervalles étant compris les uns dans les autres et tendant vers zéro, leurs limites inférieure et supérieure tendront vers une limite $\alpha$. La quantité positive $\varepsilon$ étant aussi petite qu'on voudra, $\alpha-\varepsilon$ appartiendra à la première classe et $\alpha+\varepsilon$ à la seconde.

Cela posé, supposons que la suite des $u$ soit formée des quantités
\[
\tag{S}
\lvert a_1\rvert,\quad\sqrt[2]{\lvert a_2\rvert},\quad\ldots,\quad\sqrt[m]{\lvert a_m\rvert},\quad\ldots,
\]
et admettons que $\sqrt[m]{a_m}$ soit, quel que soit $m$, inférieur à une quantité déterminée. Soit toujours $\alpha$ le nombre correspondant à cette suite. \emph{Nous allons démontrer que la série}
\[
a_0+a_1x+\ldots+a_nx^n+\ldots
\]
\emph{converge si $\lvert x\rvert<\dfrac{1}{\alpha}$ et qu'elle diverge si $\lvert x\rvert>\dfrac{1}{\alpha}$.}

En effet, à partir d'une certaine valeur de $n$, le nombre positif $\varepsilon$ étant donné à l'avance, on a
\[
\sqrt[n]{\lvert a_n\rvert}<\alpha+\varepsilon,
\]
donc
\[
\sqrt[n]{\lvert a_n\rvert}\cdot\lvert x\rvert<(\alpha+\varepsilon)\cdot\lvert x\rvert;
\]
par suite, la série sera convergente si $(\alpha+\varepsilon)\cdot\lvert x\rvert$ est plus petit qu'un nombre plus petit que l'unité~; donc si
\[
\lvert x\rvert<\frac{1-\eta}{\alpha+\varepsilon}\qquad(\eta>0),
\]
la série convergera. Mais $\varepsilon$ et $\eta$ sont des quantités arbitraires aussi petites que l'on voudra~; la série convergera donc tant que
\[
\lvert x\rvert<\frac{1}{\alpha}.
\]

De la même manière, on peut trouver dans la suite $(\mathrm{S})$, à partir
\Folio{213}%
d'un rang aussi élevé qu'on voudra, un terme $\sqrt[n]{a_n}$ tel que
\[
\sqrt[n]{\lvert a_n\rvert}>\alpha-\varepsilon;
\]
donc
\[
\lvert a_nx^n\rvert>(\alpha-\varepsilon)^n\lvert x\rvert^n.
\]

Par suite, si
\[
\lvert x\rvert=\frac{1}{\alpha-\varepsilon}>\frac{1}{\alpha},
\]
on aura
\[
\lvert a_nx^n\rvert>1.
\]

La série contiendra donc des termes, d'un rang aussi élevé qu'on voudra, supérieurs à l'unité~; elle sera divergente. Le théorème est complètement établi.

\Para{13.} Quand on passe d'une variable à deux variables, les séries analogues aux séries ordonnées suivant les puissances entières et croissantes, que nous venons d'étudier, sont les séries de la forme
\[
u_0+u_1(x,y)+\ldots+u_n(x,y)+\ldots,
\]
où $u_n(x,y)$ désigne un polynôme homogène de degré $n$ en $x$ et $y$. Il n'existe pas de théorème analogue à celui qui est la base de la théorie des séries entières~: si une série de la forme précédente converge pour $x=x_0$, $y=y_0$, elle ne convergera pas nécessairement pour
\[
\lvert x\rvert<\lvert x_0\rvert,\qquad\lvert y\rvert<\lvert y_0\rvert.
\]

On peut cependant faire la remarque suivante, dans laquelle nous imitons ce qui a été fait pour le cas d'une variable. Écrivons
\[
u_n(x,y)=a_0x^n+a_1x^{n-1}y+\ldots+a_ny^n.
\]

Supposons que les termes
\[
a_ix_0^{n-i}y_0^i\qquad(i=0,1,2,\ldots,n)
\]
des polynômes $u_n$ soient inférieurs en valeurs absolues à un nombre fixe $\mathrm{K}$. La valeur absolue de $u_n(x,y)$ sera moindre que
\[
\mathrm{K}\left(\left|\frac{x}{x_0}\right|^n+\left|\frac{x}{x_0}\right|^{n-1}\left|\frac{y}{y_0}\right|+\ldots+\left|\frac{y}{y_0}\right|^n\right).
\]

\Folio{214}%
Soit $\alpha$ la plus grande des deux valeurs $\left|\dfrac{x}{x_0}\right|$ et $\left|\dfrac{y}{y_0}\right|$~; ce terme sera moindre que
\[
\mathrm{K}(n+1)\alpha^n.
\]

Si donc $\alpha$ est plus petit que l'unité, la série proposée sera convergente. Ainsi, sous l'hypothèse faite, la série convergera pour
\[
\lvert x\rvert<\lvert x_0\rvert,\qquad\lvert y\rvert<\lvert y_0\rvert.
\]

Soit $a<\lvert x_0\rvert$ et $b<\lvert y_0\rvert$~; la série sera \emph{uniformément} convergente à l'intérieur du rectangle ayant pour centre l'origine et ses côtés parallèles aux axes avec les longueurs respectives $2a$ et $2b$.

\ornament

\clearpage
\Unit{c9}
\Folio{215}%
\ChapHead{CHAPITRE IX.}{DES SÉRIES TRIGONOMÉTRIQUES.}

\Unit{9.I}
\begin{headc}\textbf{I. --- Généralités. --- Intégrales de Dirichlet.}\end{headc}

\Para{1.} Des séries trigonométriques paraissent avoir été considérées pour la première fois par Daniel Bernoulli, à propos du problème des cordes vibrantes. Euler a le premier indiqué le procédé de détermination des coefficients d'une série trigonométrique.

Dans un Mémoire de 1777, publié dans les \emph{Acta nova Acad. Scient. Petrop.}, t.~XI, 1798, Euler dit incidemment que, si l'on a le développement valable entre $0$ et $2\pi$,
\[
\tag{1}f(x)=a_0+\sum_{m=1}^{m=\infty}(a_m\cos mx+b_m\sin mx)\qquad(m\ \text{entier positif}),
\]
les $a$ et les $b$ étant des constantes, développement auquel on donne le nom de \emph{série trigonométrique}, on pourra déterminer les coefficients de la manière suivante. Remarquons d'abord que l'on a
\[
\begin{aligned}\int_0^{2\pi}\cos mx\cos nx\,dx&=0,\qquad&&\text{si }m\ne n;\\
\int_0^{2\pi}\cos mx\sin nx\,dx&=0,&&\text{même si }m=n;\\
\int_0^{2\pi}\sin mx\sin nx\,dx&=0,&&\text{si }m\ne n;\end{aligned}
\]
\[
\int_0^{2\pi}\cos^2mx\,dx=\int_0^{2\pi}\sin^2mx\,dx=\pi\qquad\text{et}\qquad\int_0^{2\pi}dx=2\pi.
\]

Multiplions maintenant les deux membres du développement~(1),
\Folio{216}%
dans lequel on remplace $x$ par $\alpha$, par $\cos m\alpha\,d\alpha$, et intégrons entre $0$ et $2\pi$; on trouve
\[
a_m=\frac{1}{\pi}\int_0^{2\pi}f(\alpha)\cos m\alpha\,d\alpha.
\]

De la même manière, en multipliant par $\sin m\alpha\,d\alpha$, on trouve
\[
b_m=\frac{1}{\pi}\int_0^{2\pi}f(\alpha)\sin m\alpha\,d\alpha;
\]
enfin, pour $m=0$, on a
\[
a_0=\frac{1}{2\pi}\int_0^{2\pi}f(\alpha)\,d\alpha.
\]

Les séries (1), où les coefficients sont exprimés par la loi précédente, sont généralement désignées sous le nom de \emph{séries de Fourier}. Ce grand géomètre a, en effet, montré dans sa \emph{Théorie de la chaleur} leur extrême importance en Analyse; il a le premier osé affirmer que toute fonction pouvait être représentée par un développement de ce genre, valable entre $0$ et $2\pi$, et qu'un même développement pouvait, entre ces limites, représenter des fonctions qu'on considérait comme distinctes, c'est-à-dire représentées graphiquement par des arcs de courbes différentes. Il y a plus, Fourier, sans traiter cette question d'une manière absolument rigoureuse, a trouvé les véritables bases de la théorie\footnote{\emph{Voir} en particulier, dans la \emph{Théorie analytique de la chaleur}, de Fourier, le Chapitre IX et la Note de M.~Darboux, à la p.~511 de son édition de Fourier.}, développée par Dirichlet dans un Mémoire que nous aurons tout à l'heure à étudier.

\Para{2.} Si l'on se reporte au Chapitre précédent sur les séries uniformément convergentes, une objection immédiate se présente relative à la détermination des coefficients. Celle-ci n'est rigoureuse que si la série (1) est supposée \emph{uniformément} convergente entre $0$ et $2\pi$. Ne nous préoccupons pas, pour le moment, de cette objection et, prenant les coefficients tels qu'ils ont été déterminés, cherchons si la série ainsi obtenue est convergente et représente $f(x)$.

\Folio{217}%
La somme $\mathrm{S}_m$ des $m+1$ premiers termes de la série peut s'écrire
\[
\mathrm{S}_m=\frac{1}{\pi}\int_0^{2\pi}\left[\frac12+\cos(\alpha-x)+\ldots+\cos m(\alpha-x)\right]f(\alpha)\,d\alpha;
\]
le terme général est, en effet,
\[
\frac{1}{\pi}\int_0^{2\pi}f(\alpha)(\cos p\alpha\cos px+\sin p\alpha\sin px)\,d\alpha=\frac{1}{\pi}\int_0^{2\pi}\cos p(\alpha-x)f(\alpha)\,d\alpha.
\]

La suite
\[
\frac12+\cos(\alpha-x)+\ldots+\cos m(\alpha-x)
\]
est facile à sommer; elle est égale à
\[
\frac{\sin\left[(2m+1)\dfrac{\alpha-x}{2}\right]}{2\sin\dfrac{\alpha-x}{2}},
\]
comme on le voit de suite en remplaçant les cosinus par leurs valeurs au moyen d'exponentielles. Nous avons donc
\[
\mathrm{S}_m=\frac{1}{\pi}\int_0^{2\pi}\frac{\sin\left[(2m+1)\dfrac{\alpha-x}{2}\right]}{2\sin\dfrac{\alpha-x}{2}}f(\alpha)\,d\alpha
\]
ou, en posant $\dfrac{\alpha-x}{2}=\gamma$,
\[
\mathrm{S}_m=\frac{1}{\pi}\int_{-\frac{x}{2}}^{\pi-\frac{x}{2}}\frac{\sin(2m+1)\gamma}{\sin\gamma}f(x+2\gamma)\,d\gamma.
\]

Nous devons chercher si $\mathrm{S}_m$ a une limite quand $m$ augmente indéfiniment.

\Para{3.} L'intégrale précédente se ramène, comme nous le verrons bientôt, à des intégrales de la forme
\[
\mathrm{J}=\int_0^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx,\qquad\frac{\pi}{2}\geqq h>0,
\]
$h$ étant une constante et $k$ étant un entier impair $2n+1$, qui va
\Folio{218}%
croître indéfiniment. Nous allons d'abord nous occuper de cette intégrale et chercher si elle tend vers une limite quand $k$ augmente indéfiniment. Cette étude a été faite pour la première fois d'une manière entièrement rigoureuse par Dirichlet (\emph{Journal de Crelle}, t.~4; 1829). Nous suivrons l'analyse de l'illustre auteur.

Commençons par calculer l'intégrale
\[
\int_0^{\frac{\pi}{2}}\frac{\sin(2n+1)x}{\sin x}\,dx:
\]
on a
\[
\frac{\sin(2n+1)x}{\sin x}=2\left(\frac12+\cos 2x+\ldots+\cos 2nx\right):
\]
de là résulte immédiatement
\[
\int_0^{\frac{\pi}{2}}\frac{\sin(2n+1)x}{\sin x}\,dx=\frac{\pi}{2}.
\]

Revenons à l'intégrale proposée en supposant d'abord que la fonction $\varphi(x)$ reste continue et positive entre $0$ et $h$, \emph{et n'aille jamais en croissant}. Nous partageons le champ d'intégration en intervalles
\[
0,\quad\frac{\pi}{k},\quad\frac{2\pi}{k},\quad\ldots,\quad\frac{m\pi}{k},\quad\ldots,\quad\frac{r\pi}{k}\quad h,
\]
$r$ désignant le plus grand multiple de $\dfrac{\pi}{k}$ contenu dans $h$. Nous avons ainsi la somme d'intégrales
\[
\begin{aligned}{}&\int_0^{\frac{\pi}{k}}\frac{\sin kx}{\sin x}\,\varphi(x)\,dx+\ldots+\int_{\frac{m\pi}{k}}^{\frac{(m+1)\pi}{k}}\frac{\sin kx}{\sin x}\,\varphi(x)\,dx\\
&{}\kern12em\relax +\ldots+\int_{\frac{r\pi}{k}}^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx.\end{aligned}
\]

Les termes de cette somme sont alternativement positifs et négatifs, et décroissent en valeur absolue. En effet, soient deux intégrales consécutives
\[
\int_{\frac{m\pi}{k}}^{\frac{(m+1)\pi}{k}}\frac{\sin kx}{\sin x}\,\varphi(x)\,dx\qquad\text{et}\qquad\int_{\frac{(m+1)\pi}{k}}^{\frac{(m+2)\pi}{k}}\frac{\sin kx}{\sin x}\,\varphi(x)\,dx;
\]
\Folio{219}%
on ramène la seconde à avoir mêmes limites que la première, en posant $x=\dfrac{\pi}{k}+x'$; elle devient ainsi
\[
-\int_{\frac{m\pi}{k}}^{\frac{(m+1)\pi}{k}}\frac{\sin kx}{\sin\left(\dfrac{\pi}{k}+x\right)}\varphi\left(\frac{\pi}{k}+x\right)\,dx.
\]

Or, en vertu des hypothèses faites, le facteur $\dfrac{\varphi\left(x+\dfrac{\pi}{k}\right)}{\sin\left(\dfrac{\pi}{k}+x\right)}$ est moindre que le facteur $\dfrac{\varphi(x)}{\sin x}$ de la première intégrale; les deux intégrales sont donc de signes contraires et la seconde est moindre en valeur absolue que la première. Nous pouvons donc écrire
\[
\tag{2}\mathrm{J}=u_0-u_1+u_2-\ldots,
\]
chaque terme $u$ étant moindre que le précédent et le terme général étant
\[
u_m=(-1)^m\int_{\frac{m\pi}{k}}^{\frac{(m+1)\pi}{k}}\frac{\sin kx}{\sin x}\,\varphi(x)\,dx.
\]

Effectuons le même partage pour l'intégrale auxiliaire
\[
\int_0^{\frac{\pi}{2}}\frac{\sin kx}{\sin x}\,dx\qquad(k=2n+1).
\]
Nous aurons
\[
\tag{3}\frac{\pi}{2}=\rho_0-\rho_1+\rho_2-\ldots,
\]
en posant
\[
\rho_m=(-1)^m\int_{\frac{m\pi}{k}}^{\frac{(m+1)\pi}{k}}\frac{\sin kx}{\sin x}\,dx.
\]

De (2) et (3), on conclut
\[
\tag{4}u_0-u_1+\ldots-u_{2m-1}<\mathrm{J}<u_0-u_1+\ldots+u_{2m},
\]
\[
\tag{5}\rho_0-\rho_1+\ldots-\rho_{2m-1}<\frac{\pi}{2}<\rho_0-\rho_1+\ldots+\rho_{2m}.
\]

Si maintenant, dans le terme général $u_m$, nous remplaçons $\varphi(x)$
\Folio{220}%
par sa limite supérieure $\varphi\left(\dfrac{m\pi}{k}\right)$, puis par sa limite inférieure $\varphi\left[\dfrac{(m+1)\pi}{k}\right]$, nous aurons
\[
\varphi\left(\frac{m\pi}{k}\right)\rho_m>u_m>\varphi\left[\frac{(m+1)\pi}{k}\right]\rho_m.
\]

Nous allons nous servir de ces inégalités pour trouver deux limites de $\mathrm{J}$. Dans le premier membre de l'inégalité (4), remplaçons les termes d'indice impair par des termes plus grands et ceux d'indice pair par des termes plus petits; dans le second membre, remplaçons les termes d'indice pair par des termes plus grands et ceux d'indice impair par des termes plus petits~: les inégalités subsisteront. Ceci nous donne
\[
\begin{aligned}\mathrm{J} &> \varphi\left(\frac{\pi}{k}\right)\rho_0-\varphi\left(\frac{\pi}{k}\right)\rho_1+\ldots\\
&\quad+\varphi\left[\frac{(2m-1)\pi}{k}\right]\rho_{2m-2}-\varphi\left[\frac{(2m-1)\pi}{k}\right]\rho_{2m-1},\\
\mathrm{J} &< \varphi(0)\rho_0-\varphi\left(\frac{2\pi}{k}\right)\rho_1+\ldots\\
&\quad-\varphi\left(\frac{2m\pi}{k}\right)\rho_{2m-1}+\varphi\left(\frac{2m\pi}{k}\right)\rho_{2m}.\end{aligned}
\]

La seconde de ces inégalités peut s'écrire
\[
\mathrm{J}<\varphi(0)\rho_0-\varphi\left(\frac{2\pi}{k}\right)(\rho_1-\rho_2)-\ldots-\varphi\left(\frac{2m\pi}{k}\right)(\rho_{2m-1}-\rho_{2m}),
\]
et \emph{a fortiori}
\[
\mathrm{J}<\varphi(0)\rho_0-\varphi\left(\frac{2m\pi}{k}\right)(\rho_1-\rho_2+\ldots+\rho_{2m-1}-\rho_{2m}),
\]
et enfin
\[
\mathrm{J}<\left[\varphi(0)-\varphi\left(\frac{2m\pi}{k}\right)\right]\rho_0+\varphi\left(\frac{2m\pi}{k}\right)(\rho_0-\rho_1+\rho_2-\ldots+\rho_{2m}).
\]

Quant à la première inégalité, on la met immédiatement sous la forme
\[
\mathrm{J}>\varphi\left(\frac{2m\pi}{k}\right)(\rho_0-\rho_1+\ldots-\rho_{2m-1}).
\]

Les deux inégalités précédentes peuvent, en vertu de l'inégalité (5), s'écrire
\[
\begin{aligned}{}&\varphi\left(\frac{2m\pi}{k}\right)\frac{\pi}{2}-\varphi\left(\frac{2m\pi}{k}\right)\rho_{2m}\\
&\quad<\mathrm{J}<\left[\varphi(0)-\varphi\left(\frac{2m\pi}{k}\right)\right]\rho_0+\varphi\left(\frac{2m\pi}{k}\right)\frac{\pi}{2}+\varphi\left(\frac{2m\pi}{k}\right)\rho_{2m}.\end{aligned}
\]

\Folio{221}%
Il est d'autre part facile de trouver une limite pour $\rho_m$. On a
\[
\rho_m<\frac{(-1)^m}{\sin\dfrac{m\pi}{k}}\int_{\frac{m\pi}{k}}^{\frac{(m+1)\pi}{k}}\sin kx\,dx,
\]
ou bien
\[
\rho_m<\frac{1}{\sin\dfrac{m\pi}{k}}\frac{2}{k}=\frac{\dfrac{m\pi}{k}}{\sin\dfrac{m\pi}{k}}\frac{2}{m\pi}.
\]

Nous devons maintenant faire croître $k$ indéfiniment. Faisons en même temps croître $m$ indéfiniment, de manière que $\lim\dfrac{m}{k}=0$ (il suffira, par exemple, que $m$ soit le plus grand entier contenu dans $\sqrt{k}$); $\rho_m$ tendra vers zéro, d'après l'inégalité précédente. De plus $\rho_0$ reste fini, puisque
\[
\rho_0<\frac{\pi}{2}+\rho_1<\frac{\pi}{2}+\frac{\dfrac{\pi}{k}}{\sin\dfrac{\pi}{k}}\frac{2}{\pi}.
\]

On voit alors que l'intégrale $\mathrm{J}$ reste constamment comprise entre deux quantités qui tendent vers $\dfrac{\pi}{2}\varphi(0)$.

Nous arrivons donc à la conclusion suivante
\[
\lim_{k=\infty}\mathrm{J}=\frac{\pi}{2}\varphi(0).
\]

\Para{4.} Pour arriver au résultat précédent nous avons fait quelques hypothèses, dont il est possible de s'affranchir. Nous avons supposé que la fonction continue $\varphi(x)$ était positive et n'allait jamais en croissant dans l'intervalle de $0$ à $h$.

Tout d'abord la fonction $\varphi(x)$, en gardant la seconde hypothèse, peut être négative, car si $\mathrm{C}$ est une constante telle que $\mathrm{C}+\varphi(x)$ soit positif, comme le théorème est démontré quand la fonction $\varphi$ se réduit à une constante, du théorème relatif à $\mathrm{C}+\varphi(x)$ on déduira le théorème pour $\varphi(x)$.

Supposons maintenant que $\varphi(x)$, ayant un signe arbitraire, n'aille jamais en décroissant de $0$ à $h$, on pourra appliquer le théorème à $-\varphi(x)$ et par conséquent, en changeant les signes, à $\varphi(x)$.

\Folio{222}%
Ainsi $\varphi(x)$ peut avoir un signe quelconque, pourvu qu'elle varie constamment dans le même sens.

On peut aller plus loin. Considérons d'abord, $g$ étant compris entre $0$ et $h$, l'intégrale
\[
\tag{6}\int_g^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx,\qquad 0<g<h\leqq\frac{\pi}{2}.
\]

Je dis que sa limite sera zéro quand $k$ augmentera indéfiniment, si $\varphi(x)$ varie dans le même sens de $g$ à $h$. Considérons en effet une fonction $\varphi_1(x)$ qui coïncide avec $\varphi(g)$, $x$ variant de $0$ à $g$, et avec $\varphi(x)$ quand $x$ varie de $g$ à $h$. D'après ce qui précède, les limites des deux intégrales
\[
\int_0^g\frac{\sin kx}{\sin x}\,\varphi_1(x)\,dx\qquad\text{et}\qquad\int_0^h\frac{\sin kx}{\sin x}\,\varphi_1(x)\,dx
\]
seront toutes deux égales à $\dfrac{\pi}{2}\varphi_1(0)$~: leur différence (6) tendra donc vers zéro.

Ceci posé, admettons que, dans l'intégrale
\[
\int_0^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx,
\]
$\varphi(x)$ ne varie plus constamment dans le même sens, mais \emph{qu'elle ait entre $0$ et $h$ un nombre fini de maxima et de minima}. On pourra évidemment partager l'intégrale en une somme d'intégrales, entre les limites desquelles la fonction variera dans le même sens. Celle de ces intégrales qui a zéro pour limite tend vers $\dfrac{\pi}{2}\varphi(0)$, les autres tendront vers zéro.

Nous avons donc en résumé
\[
\lim_{k=\infty}\int_0^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx=\frac{\pi}{2}\varphi(0),
\]
sous la condition que la fonction continue $\varphi(x)$ n'ait qu'un nombre limité de maxima et minima.

Il y a des fonctions continues qui, dans un intervalle limité, peuvent avoir un nombre infini de maxima et de minima; telle est,
\Folio{223}%
par exemple, la fonction $x\sin\dfrac{1}{x}$ dans le voisinage de $x=0$. De telles fonctions sont exclues de notre analyse.

Nous avons suivi dans l'étude de l'intégrale $\mathrm{J}$ la méthode de Dirichlet. On trouvera encore une étude rigoureuse de cette intégrale dans le beau Mémoire de M.~O.~Bonnet couronné par l'Académie royale de Belgique (\emph{Mémoires des Savants étrangers publiés par l'Académie de Belgique}, t.~XXIII).

\Para{5.} Nous avons jusqu'ici supposé $h$ compris entre $0$ et $\dfrac{\pi}{2}$. Quand $h$ est compris entre $\dfrac{\pi}{2}$ et $\pi$, les résultats précédents subsistent. Pour le montrer, il suffira d'écrire
\[
\mathrm{J}=\int_0^{\frac{\pi}{2}}\frac{\sin kx}{\sin x}\,\varphi(x)\,dx+\int_{\frac{\pi}{2}}^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx.
\]

Faisons dans la dernière intégrale $x=\pi-x'$; elle deviendra
\[
\int_{\pi-h}^{\frac{\pi}{2}}\frac{\sin kx'}{\sin x'}\,\varphi(\pi-x')\,dx',
\]
dont la limite (§~4) est \emph{zéro}. Donc nous avons encore
\[
\lim\mathrm{J}=\frac{\pi}{2}\varphi(0).
\]

Cette extension suppose que $h$ ne se confond pas avec $\pi$. Si $h=\pi$, la seconde intégrale donnera $\dfrac{\pi}{2}\varphi(\pi)$ et on aura alors
\[
\lim_{k=\infty}\int_0^\pi\frac{\sin kx}{\sin x}\,\varphi(x)\,dx=\frac{\pi}{2}[\varphi(0)+\varphi(\pi)].
\]

J'ajoute une dernière remarque. Il peut se faire que la valeur de la fonction $\varphi(x)$, supposée continue entre $0$ et $h$, ne soit pas, pour $x=0$, égale à la limite des valeurs que prend $\varphi(x)$ quand $x$ tend vers zéro. La fonction $\varphi(x)$, en général continue, pourrait être discontinue pour le passage par \emph{zéro}, de telle sorte que $\varphi(+\alpha)$ tende vers une certaine limite, quand $\alpha$ tend vers zéro, et que $\varphi(-\alpha)$ ait également une limite, mais différente de la première.
\Folio{224}%
Ce genre de discontinuités ne doit pas être exclu de notre analyse; il suffit de remplacer $\varphi(0)$, partout où nous l'avons écrit, par $\varphi(+\varepsilon)$, en désignant ainsi, avec Dirichlet, la limite de $\varphi(+\alpha)$ quand la quantité positive $\alpha$ tend vers zéro. On aura alors
\[
\lim_{k=\infty}\int_0^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx=\frac{\pi}{2}\varphi(+\varepsilon).
\]

D'une manière générale, on aura aussi
\[
\lim_{k=\infty}\int_0^\pi\frac{\sin kx}{\sin x}\,\varphi(x)\,dx=\frac{\pi}{2}[\varphi(+\varepsilon)+\varphi(\pi-\varepsilon)],
\]
en désignant par $\varphi(\pi-\varepsilon)$ la limite de $\varphi(\pi-\alpha)$ quand la quantité positive $\alpha$ tend vers zéro.

Il est d'ailleurs bien évident que la fonction $\varphi(x)$ peut avoir entre $0$ et $h$ un nombre fini de discontinuités par sauts brusques de valeurs; nous avons déjà parlé de ces discontinuités (Chap.~I\textsuperscript{er}, §~7).

Ainsi, en résumé, les hypothèses faites sur la fonction $\varphi(x)$ sont les suivantes~: \emph{elle reste finie, est en général continue, peut posséder un nombre limité de points de discontinuité de la nature indiquée, et enfin n'a qu'un nombre limité de maxima et de minima dans l'intervalle considéré.}

Les conditions précédentes représentent des conditions suffisantes pour que
\[
\lim\mathrm{J}=\frac{\pi}{2}\varphi(+\varepsilon);
\]
elles ne sont nullement nécessaires. La recherche de conditions suffisantes de plus en plus étendues, pour que le résultat précédent subsiste, a fait l'objet de travaux très nombreux et d'un grand intérêt. Nous ne pouvons même pas songer à les énumérer ici\footnote{Un Essai historique sur la représentation des fonctions par une série trigonométrique a été publié par M.~Arnold Sachse (\emph{Bulletin des Sciences mathématiques}, 1880).}. Citons seulement un résultat très général dû à Lipschitz, relatif aux fonctions ayant un nombre infini de maxima et minima, les autres conditions étant satisfaites (\emph{Journal de Crelle}, t.~63). La condition suffisante de M.~Lipschitz est la suivante~: il suppose
\Folio{225}%
que, pour toute valeur $\beta$ dans le voisinage de laquelle la fonction $\varphi(x)$ a une infinité de maxima et de minima, on ait, pour $\delta$ suffisamment petit,
\[
\lvert\varphi(\beta+\delta)-\varphi(\beta)\rvert<\mathrm{A}\delta^\alpha,
\]
$\mathrm{A}$ étant une constante et $\alpha$ un exposant positif\footnote{Remarquons que, dans tous les cas, on a
\[
\lim_{k=\infty}\int_0^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx=\frac{\pi}{2}\varphi(0),
\]
même quand la fonction continue $\varphi(x)$ a une infinité de maxima et de minima, pourvu que les points correspondant à ces maxima et minima aient un nombre fini de points limites et qu'\emph{aucun de ceux-ci ne coïncident avec le point $x=0$}. \par
Il suffira, pour l'établir, de considérer le cas où il y aurait entre $0$ et $h$, un seul de ces points limites, soit $x=\alpha$. Nous partagerons l'intégrale en trois parties~:
\[
\int_0^{\alpha-\varepsilon}\frac{\sin kx}{\sin x}\,\varphi(x)\,dx+\int_{\alpha-\varepsilon}^{\alpha+\varepsilon}\frac{\sin kx}{\sin x}\,\varphi(x)\,dx+\int_{\alpha+\varepsilon}^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx,
\]
$\varepsilon$ étant une quantité donnée à l'avance, d'ailleurs aussi petite qu'on voudra; c'est seulement dans l'intervalle $(\alpha-\varepsilon,\alpha+\varepsilon)$ que la fonction aura une infinité de maxima et de minima. Ceci posé, la première et la troisième intégrale tendront respectivement vers $\dfrac{\pi}{2}\varphi(0)$ et $0$, quand $k$ augmentera indéfiniment. Quant à la seconde, on peut l'écrire
\[
\frac{\sin k\xi}{\sin\xi}\,\varphi(\xi).2\varepsilon,
\]
$\xi$ étant compris entre $\alpha-\varepsilon$ et $\alpha+\varepsilon$. Donc, quel que soit $k$, elle est moindre que $\mathrm{A}\varepsilon$, $\mathrm{A}$ étant un nombre fixe, et comme $\varepsilon$ est aussi petit qu'on veut, on en conclut l'égalité annoncée.}.

Mentionnons encore les recherches de M.~Jordan (\emph{Comptes rendus}, 1881), où l'éminent géomètre introduit la notion de fonction à variation limitée.

Dans la suite, nous ne considérerons que des fonctions satisfaisant aux conditions indiqués plus haut, en faisant toutefois une exception pour la première de ces conditions. Dans un cas étendu, en effet, on peut s'affranchir de la condition que la fonction $\varphi(x)$ reste finie, comme nous allons le montrer.

\Para{6.} Considérons donc une fonction $\varphi(x)$ devenant infinie pour $x=x_0$. On suppose que, de $x_0-\varepsilon$ à $x_0$ et de $x_0$ à $x_0+\varepsilon$, la
\Folio{226}%
fonction conserve un signe constant. De plus, l'intégrale
\[
\int^x\varphi(x)\,dx
\]
tend vers une limite quand $x$ tend vers $x_0$ en lui étant inférieur ou supérieur. On va démontrer que, dans ces conditions, la formule fondamentale subsiste. Reprenons l'intégrale
\[
\int_0^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx,
\]
$x_0$ étant supposé compris entre $0$ et $h$. Partageons l'intégrale en quatre parties
\[
\int_0^{x_0-\varepsilon}+\int_{x_0-\varepsilon}^{x_0}+\int_{x_0}^{x_0+\varepsilon}+\int_{x_0+\varepsilon}^h,
\]
l'élément, que nous n'avons pas écrit, étant toujours
\[
\frac{\sin kx}{\sin x}\,\varphi(x)\,dx.
\]

En appliquant le théorème de la moyenne, la seconde intégrale peut s'écrire
\[
\frac{\sin k\xi}{\sin\xi}\int_{x_0-\varepsilon}^{x_0}\varphi(x)\,dx,
\]
$\xi$ étant compris entre $x_0-\varepsilon$ et $x_0$. On peut choisir $\varepsilon$ assez petit pour que
\[
\int_{x_0-\varepsilon}^{x_0}\varphi(x)\,dx
\]
soit moindre qu'une quantité $\eta$ donnée à l'avance, aussi petite qu'on voudra; c'est ce qui résulte de l'hypothèse faite sur $\varphi(x)$. La même remarque s'applique à la troisième intégrale. Par conséquent, \emph{quel que soit $k$}, la somme de ces deux intégrales est moindre en valeur absolue que toute quantité donnée à l'avance, si l'on a pris $\varepsilon$ assez petit. Faisons croître $k$ indéfiniment; la quatrième intégrale tend vers \emph{zéro}, la première vers $\dfrac{\pi}{2}\varphi(+\varepsilon)$.

Nous avons donc encore
\[
\lim_{k=\infty}\int_0^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx=\frac{\pi}{2}\varphi(+\varepsilon),
\]
\Folio{227}%
si $\varphi(x)$ devient infini de la manière indiquée pour $x_0$ compris entre $0$ et $h$.

Nous dirons, dans la suite, qu'une fonction satisfait \emph{aux conditions de Dirichlet}, quand elle satisfait aux conditions énumérées au §~5, sauf qu'elle peut devenir infinie, mais de la manière qui vient d'être indiquée.

\Unit{9.II}
\begin{headc}\textbf{II. --- Série de Fourier. --- Ordre de ses coefficients.\\
Sa convergence uniforme.}\end{headc}

\Para{7.} Revenons maintenant à la série de Fourier, c'est-à-dire à la série trigonométrique où les coefficients sont exprimés par les intégrales définies données au §~2 de ce Chapitre. En faisant la somme des $m+1$ premiers termes, nous avons trouvé
\[
\mathrm{S}_m=\frac{1}{\pi}\int_{-\frac{x}{2}}^{\pi-\frac{x}{2}}\frac{\sin(2m+1)\gamma}{\sin\gamma}f(x+2\gamma)\,d\gamma.
\]

C'est la limite de $\mathrm{S}_m$ pour $m=\infty$ que nous nous proposons de trouver, en supposant que la fonction $f(x)$ satisfasse entre $0$ et $2\pi$ aux conditions de Dirichlet.

Supposons d'abord que $x$, qui va rester compris entre $0$ et $2\pi$, ne soit égal à aucune de ces limites, ni à une valeur de $x$ où $f(x)$ devienne infinie. Écrivons
\[
\begin{aligned}\mathrm{S}_m={}&\frac{1}{\pi}\int_{-\frac{x}{2}}^0\frac{\sin(2m+1)\gamma}{\sin\gamma}f(x+2\gamma)\,d\gamma\\
&+\frac{1}{\pi}\int_0^{\pi-\frac{x}{2}}\frac{\sin(2m+1)\gamma}{\sin\gamma}f(x+2\gamma)\,d\gamma.\end{aligned}
\]

La seconde intégrale est de la forme de celles qui ont été étudiées au §~5; sa limite sera donc
\[
\frac12f(x+\varepsilon);
\]
ce sera $\dfrac12f(x)$ si la valeur $x$ ne correspond pas à une discontinuité de la fonction. Quant à la première intégrale, il suffit d'y changer
\Folio{228}%
$\gamma$ en $-\gamma$, et l'on est ramené au type étudié. La limite pour $m=\infty$ sera
\[
\frac12f(x-\varepsilon).
\]

Ainsi donc, pour la valeur considérée de $x$, la série de Fourier converge et a pour limite
\[
\tag{7}\frac12[f(x+\varepsilon)+f(x-\varepsilon)].
\]

Cette limite sera $f(x)$, si $x$ n'est pas une de ces valeurs, par hypothèse en nombre limité, pour lesquelles la fonction soit discontinue. Ainsi soit, par exemple, une fonction $f(x)$ représentée par la \emph{fig.}~13; on suppose que la courbe
\[
y=f(x)
\]
corresponde à l'arc continu $\overline{\mathrm{AB}}$, $x$ étant compris entre $0$ et $\alpha$, puis à l'arc $\overline{\mathrm{CD}}$, $x$ variant entre $\alpha$ et $\beta$, et enfin à l'arc $\overline{\mathrm{EF}}$ entre $\beta$ et $2\pi$.

\begin{center} {\small Fig. 13.}\par\nobreak\vspace{0.15em} \begin{tikzpicture}[x=1cm,y=1cm,scale=0.93,line cap=round,line join=round] \coordinate (A) at (0,1.52); \coordinate (B) at (1.90,1.96); \coordinate (C) at (1.90,3.38); \coordinate (D) at (3.40,2.28); \coordinate (E) at (3.40,3.03); \coordinate (F) at (4.58,3.82); \draw[line width=0.45pt] (0,4.76) -- (0,0) -- (6.48,0); \draw[line width=0.40pt] (1.90,0) -- (C) (3.40,0) -- (E) (4.58,0) -- (F); \draw[line width=0.54pt] (A) .. controls (0.50,1.78) and (1.39,1.95) .. (B); \draw[line width=0.54pt] (C) .. controls (2.37,3.26) and (2.98,2.77) .. (D); \draw[line width=0.54pt] (E) .. controls (3.70,3.36) and (4.09,3.68) .. (F); \node[below] at (0,0) {$0$}; \node[below] at (1.90,0) {$\alpha$}; \node[below] at (3.40,0) {$\beta$}; \node[below] at (4.58,0) {$2\pi$}; \node[below] at (6.31,0) {$x$}; \node[left] at (0,4.69) {$y$}; \node[left] at (A) {$\mathrm{A}$}; \node[right] at (B) {$\mathrm{B}$}; \node[above] at (C) {$\mathrm{C}$}; \node[right] at (D) {$\mathrm{D}$}; \node[above left,inner sep=1.3pt] at (E) {$\mathrm{E}$}; \node[above right,inner sep=1.3pt] at (F) {$\mathrm{F}$}; \end{tikzpicture} \end{center}

Pour toute valeur de $x$ distincte de $0$, $\alpha$, $\beta$, $2\pi$, la série trigonométrique représentera l'ordonnée correspondante de la courbe. Pour $x=\alpha$, que représentera la série trigonométrique? Ce ne sera ni $\overline{\alpha\mathrm{B}}$, ni $\overline{\alpha\mathrm{C}}$, mais, d'après la formule (6)\Sic{p228a}, leur demi-somme, car on a évidemment
\[
f(\alpha-\varepsilon)=\overline{\alpha\mathrm{B}},\qquad f(\alpha+\varepsilon)=\overline{\alpha\mathrm{C}}.
\]

Supposons maintenant $x=0$ ou $2\pi$, ce qui doit donner nécessairement
\Folio{229}%
le même résultat. On aura
\[
\mathrm{S}_m=\frac{1}{\pi}\int_0^\pi\frac{\sin(2m+1)\gamma}{\sin\gamma}f(2\gamma)\,d\gamma;
\]
nous aurons donc, comme limite, d'après le §~5,
\[
\frac12[f(0)+f(2\pi)].
\]

Ce cas est à considérer, en quelque sorte, comme un cas de discontinuité. Si l'on enroule, en effet, la figure sur un cylindre, la longueur $(0,2\pi)$ devenant une circonférence, rien ne distinguera plus le passage brusque de $\mathrm{A}$ à $\mathrm{F}$ des autres discontinuités de la fonction.

\Para{8.} Prenons quelques exemples. Supposons que $f(x)$ se réduise à $\dfrac{x}{2}$. On aura
\[
a_0=\frac{\pi}{2},
\]
\[
a_m=\frac{1}{\pi}\int_0^{2\pi}\cos mx\,\frac{x}{2}\,dx=\frac{1}{\pi}\left(\frac{x}{2}\frac{\sin mx}{m}\right)_0^{2\pi}-\frac{1}{\pi}\int_0^{2\pi}\frac{\sin mx}{2m}\,dx,
\]
par conséquent $a_m=0$, $m\ne0$.

Pour $b_m$, on aura
\[
\begin{aligned}b_m&=\frac{1}{\pi}\int_0^{2\pi}\sin mx\,\frac{x}{2}\,dx\\
&=\frac{1}{2\pi}\left(-x\frac{\cos mx}{m}\right)_0^{2\pi}+\frac{1}{2\pi}\int_0^{2\pi}\frac{\cos mx}{m}\,dx=-\frac{1}{m}.\end{aligned}
\]

Nous aurons donc, pour $x$ compris entre $0$ et $2\pi$,
\[
\frac{x}{2}=\frac{\pi}{2}-\frac{\sin x}{1}-\frac{\sin 2x}{2}-\ldots-\frac{\sin mx}{m}-\ldots;
\]

Pour $x=0$, le second membre est égal à $\dfrac{\pi}{2}$, qui est bien la moyenne entre les valeurs de $\dfrac{x}{2}$ pour $0$ et $2\pi$.

Prenons un exemple de fonction présentant une discontinuité. Imaginons qu'une fonction soit égale à $\dfrac{\pi}{4}$ de $0$ à $\pi$ et à $-\dfrac{\pi}{4}$ de $\pi$ à
\Folio{230}%
$2\pi$. On aura ici
\[
a_m=\frac14\int_0^\pi\cos mx\,dx-\frac14\int_\pi^{2\pi}\cos mx\,dx=0,
\]
et ce résultat est valable aussi pour $m=0$. D'autre part
\[
b_m=\frac14\int_0^\pi\sin mx\,dx-\frac14\int_\pi^{2\pi}\sin mx\,dx=\frac{1}{2m}(1-\cos m\pi);
\]
donc pour $m$ pair, $b_m=0$; pour $m$ impair, $b_m=\dfrac{1}{m}$. Le développement cherché est donc
\[
\frac{\sin x}{1}+\frac{\sin 3x}{3}+\frac{\sin 5x}{5}+\ldots.
\]

Pour $x=\pi$, point de discontinuité, la somme de la série est nulle; c'est bien la demi-somme des deux valeurs correspondantes de la fonction.

Comme exemple de fonction devenant infinie entre $0$ et $2\pi$, prenons la fonction
\[
f(x)=\log\cos^2\frac{x}{2}.
\]

Elle devient infinie pour $x=\pi$, mais l'intégrale
\[
\int^x\log\cos^2\frac{x}{2}\,dx
\]
a une limite quand $x$ tend vers $\pi$. Pour s'en assurer, il suffit de poser $\cos\dfrac{x}{2}=y$ et on a l'intégrale
\[
\int^y\frac{\log y^2\,dy}{\sqrt{1-y^2}},
\]
dans laquelle $y$ tend vers zéro par des valeurs qu'on peut supposer positives; l'intégrale
\[
\int^y\frac{\log y\,dy}{\sqrt{1-y^2}},
\]
comparable à l'intégrale
\[
\int^y\log y\,dy=y\log y-y,
\]
a nécessairement une limite pour $y=0$.

\Folio{231}%
Le développement
\[
\log\cos^2\frac{x}{2}=a_0+\sum_{m=1}^{m=\infty}(a_m\cos mx+b_m\sin mx)
\]
aura pour coefficients
\[
\begin{aligned}a_0&=\frac{1}{\pi}\Sic{p231a}\int_0^{2\pi}\log\cos^2\frac{x}{2}\,dx,\\
a_m&=\frac{1}{\pi}\int_0^{2\pi}\log\cos^2\frac{x}{2}\cos mx\,dx,\\
b_m&=\frac{1}{\pi}\int_0^{2\pi}\log\cos^2\frac{x}{2}\sin mx\,dx.\end{aligned}
\]

La valeur de $b_m$ est nulle, car les éléments correspondant à $x$ et à $2\pi-x$ se détruisent deux à deux.

Quant à la valeur de $a_m$, elle se calcule sans peine en se débarrassant du logarithme, qui figure sous le signe d'intégration, au moyen d'une intégration par partie. On trouve ainsi
\[
a_m=2\frac{(-1)^m}{m}\Sic{p231b}\qquad(m\ne0)
\]
et
\[
a_0=-2\log 2.
\]

\Para{9.} Les séries trigonométriques auxquelles nous sommes parvenu dans les exemples précédents, en appliquant la règle de Fourier, sont de la forme
\[
\mathrm{A}=a_0+a_1\cos\theta+a_2\cos 2\theta+\ldots+a_n\cos n\theta+\ldots,
\]
les coefficients, dans ce développement, étant tous ou de même signe, ou alternativement positifs et négatifs. Il est facile de démontrer qu'une pareille série est convergente, lorsque les coefficients vont en décroissant en valeur absolue et que la limite de $a_n$ est nulle.

Admettons d'abord que tous les coefficients soient positifs, et posons
\[
\mathrm{A}_n=a_0+a_1\cos\theta+a_2\cos 2\theta+\ldots+a_n\cos n\theta.
\]

En multipliant les deux membres de cette égalité par $2\sin\dfrac{\theta}{2}$,
\Folio{232}%
qui est différent de zéro, si $\theta$ n'est pas égal à un multiple de $2\pi$, on obtient
\[
\begin{aligned}2\mathrm{A}_n\sin\frac{\theta}{2}&=\sum_{m=0}^{m=n}2a_m\cos m\theta\sin\frac{\theta}{2}\\
&=\sum_{m=0}^{m=n}a_m\left(\sin\frac{2m+1}{2}\theta-\sin\frac{2m-1}{2}\theta\right),\end{aligned}
\]
d'où, en ordonnant par rapport aux sinus,
\[
\begin{aligned}2\mathrm{A}_n\sin\frac{\theta}{2}&=a_0\sin\frac{\theta}{2}+(a_0-a_1)\sin\frac{\theta}{2}+\ldots\\
&\quad+(a_{n-1}-a_n)\sin\frac{2n-1}{2}\theta+a_n\sin\frac{2n+1}{2}\theta.\end{aligned}
\]

Laissant de côté le premier terme de cette formule et le dernier qui a pour limite zéro, nous remarquerons que la série à termes positifs
\[
\mathrm{S}=(a_0-a_1)+(a_1-a_2)+\ldots+(a_{n-1}-a_n)+\ldots
\]
est convergente et a $a_0$ pour somme, puisque
\[
\mathrm{S}_n=a_0-a_n
\]
et que la limite de $a_n$ est zéro. Cette série sera encore convergente quand on multipliera respectivement ses différents termes par $\sin\dfrac{\theta}{2}$, $\sin\dfrac{3\theta}{2}$, $\ldots$, $\sin\dfrac{2n-1}{2}\theta$, $\ldots$, qui sont des quantités moindres que \emph{un} en valeur absolue. Donc la série $\mathrm{A}\sin\dfrac{\theta}{2}$ est convergente, et par suite la série $\mathrm{A}$, sauf peut-être pour $\theta=2k\pi$.

Si la série $\mathrm{A}$ était à termes alternativement positifs et négatifs, il suffirait de changer $\theta$ en $\pi-\theta$ pour être ramené au cas précédent.

On démontrerait de même la convergence de la série
\[
\mathrm{B}=b_0+b_1\sin\theta+b_2\sin 2\theta+\ldots+b_n\sin n\theta+\ldots,
\]
les conditions étant les mêmes que pour la série $\mathrm{A}$.

\Para{10.} Revenons à la série de Fourier; une question capitale se pose. Peut-on, d'une manière générale, avoir une limite supérieure de la valeur absolue des coefficients $a_m$ et $b_m$?

La fonction $f(x)$ satisfait toujours aux conditions de Dirichlet;
\Folio{233}%
supposons d'abord qu'elle reste finie. Nous considérons
\[
a_m=\frac{1}{\pi}\int_0^{2\pi}f(x)\cos mx\,dx.
\]

Partageons l'intervalle $(0,2\pi)$ en intervalles tels que, dans chacun d'eux, la fonction soit continue et varie toujours dans le même sens. Soit
\[
\frac{1}{\pi}\int_\alpha^\beta f(x)\cos mx\,dx
\]
l'intégrale correspondant à un de ces intervalles et soit, par exemple, $f(x)$ non croissant de $\alpha$ à $\beta$; on aura, d'après le théorème de M.~Bonnet (Chap.~VIII, §~6, en note),
\[
\int_\alpha^\beta f(x)\cos mx\,dx=f(\alpha)\int_\alpha^\xi\cos mx\,dx=f(\alpha)\frac{\sin m\xi-\sin m\alpha}{m},
\]
$\xi$ étant compris entre $\alpha$ et $\beta$. Une formule analogue se calcule si $f(x)$ ne décroît pas de $\alpha$ à $\beta$. Dans les deux cas, le point capital est la présence de $m$ au dénominateur, tandis que le multiplicateur de $\dfrac{1}{m}$ reste fini. En groupant les intégrales précédentes, qui, par hypothèse, sont en nombre limité, on aura
\[
\lvert a_m\rvert<\frac{\mathrm{A}}{m},
\]
$\mathrm{A}$ étant une constante fixe convenable, indépendante de $m$, et on a pour $b_m$ une formule analogue. Ainsi $a_m$ et $b_m$ tendent vers zéro et l'on voit clairement, dans le cas général, leur degré de petitesse pour $m$ très grand. Le résultat précédent est bien digne de remarque~: puisque la série de terme général $\dfrac{1}{m}$ est divergente, \emph{la convergence des séries de Fourier est due, en général, aux variations de signe que présentent leurs termes}.

\Para{11.} Les choses sont un peu moins simples quand la fonction $f(x)$, satisfaisant aux conditions de Dirichlet, devient infinie. Nous allons faire une hypothèse particulière sur la manière dont $f(x)$ devient infinie. Soit $x_0$ une valeur entre $0$ et $2\pi$, pour
\Folio{234}%
laquelle $f(x)$ soit infinie; on supposera que, dans l'intervalle de $\alpha$ à $x_0$ ($\alpha<x_0$), $f(x)$ puisse se mettre sous la forme
\[
\tag{8}f(x)=\frac{\varphi(x)}{(x_0-x)^\nu},\qquad\nu<1,
\]
$\varphi(x)$ variant dans le même sens de $\alpha$ à $x_0$ et $\varphi(x_0)$ ayant une valeur déterminée différente de zéro. On aura une expression analogue pour l'intervalle de $x_0$ à $\beta$ ($\beta>x_0$). Pour tout intervalle ne comprenant pas le point $x_0$, la part de l'intégrale est de l'ordre de $\dfrac{1}{n}$\Sic{p234a}. Considérons maintenant l'intégrale
\[
\tag{9}\int_\alpha^{x_0-\varepsilon}\frac{\varphi(x)}{(x_0-x)^\nu}\cos mx\,dx.
\]

La valeur de cette intégrale, en supposant, pour fixer les idées, que $\varphi(x)$ ne croisse jamais de $\alpha$ à $x_0$, sera de la forme
\[
\varphi(\alpha)\int_\alpha^\xi\frac{\cos mx}{(x_0-x)^\nu}\,dx,\qquad\alpha<\xi<x_0-\varepsilon.
\]

Posons $m(x_0-x)=y$; on aura
\[
\int_\alpha^\xi\frac{\cos mx}{(x_0-x)^\nu}\,dx=\frac{1}{m^{1-\nu}}\int_{m(x_0-\alpha)}^{m(x_0-\xi)}\frac{\cos(y-mx_0)}{y^\nu}\,dy.
\]

Or les deux intégrales
\[
\int_{m(x_0-\alpha)}^{m(x_0-\xi)}\frac{\cos y}{y^\nu}\,dy\qquad\text{et}\qquad\int_{m(x_0-\alpha)}^{m(x_0-\xi)}\frac{\sin y}{y^\nu}\,dy
\]
ont, quels que soient $m$ et $\xi$, des valeurs absolues inférieures à un nombre fixe; en effet les deux intégrales
\[
\int_0^\infty\frac{\cos y}{y^\nu}\,dy\qquad\text{et}\qquad\int_0^\infty\frac{\sin y}{y^\nu}\,dy\qquad(0<\nu<1)
\]
ont un sens parfaitement déterminé, comme on le voit, par une méthode analogue à celle que nous avons suivie au §~17, Chap.~I.

Donc, en faisant tendre dans (9) $\varepsilon$ vers zéro, on voit que l'intégrale
\[
\int_\alpha^{x_0}\frac{\varphi(x)}{(x_0-x)^\nu}\cos mx\,dx,
\]
\Folio{235}%
sera moindre que le produit de $\dfrac{1}{m^{1-\nu}}$ par une constante indépendante de $m$.

Il en résulte
\[
\lvert a_m\rvert\qquad\text{et}\qquad\lvert b_m\rvert<\frac{\mathrm{B}}{m^{1-\nu}},
\]
$\mathrm{B}$ étant un nombre positif convenable indépendant de $m$.

La condition précédente, relative au cas où la fonction devient infinie, n'est d'ailleurs nullement nécessaire. Une fonction peut devenir infinie d'une tout autre manière et n'en être pas moins développable en série de Fourier. Que l'on prenne, par exemple, la série divergente à termes positifs
\[
a_0+a_1+\ldots+a_m+\ldots,
\]
dans laquelle les coefficients satisfont aux conditions du §~9; la série
\[
f(\theta)=a_0+a_1\cos\theta+\ldots+a_m\cos m\theta+\ldots
\]
convergera pour toute valeur de $\theta$, sauf $\theta=2k\pi$, valeurs pour lesquelles elle deviendra infinie d'une manière évidemment arbitraire. On peut, de plus, remarquer qu'aucun ordre ne peut être assigné aux coefficients $a_m$ de cette série trigonométrique convergente.

\Para{12.} Dans bien des cas particuliers, on pourra avoir une approximation différente pour les coefficients. Supposons, par exemple, que la fonction $f(x)$ n'ait aucune discontinuité, qu'elle admette $2\pi$ comme période et qu'elle ait une dérivée restant finie et satisfaisant d'ailleurs aux conditions de Dirichlet. Nous aurons, pour cette fonction
\[
a_m=\frac{1}{\pi}\int_0^{2\pi}f(x)\cos mx\,dx
\]
et
\[
b_m=\frac{1}{\pi}\int_0^{2\pi}f(x)\sin mx\,dx,
\]
et, en intégrant par parties,
\[
a_m=-\frac{1}{m\pi}\int_0^{2\pi}f'(x)\sin mx\,dx
\]
\Folio{236}%
et
\[
b_m=\frac{1}{m\pi}\int_0^{2\pi}f'(x)\cos mx\,dx,
\]
puisque $f(0)=f(2\pi)$. En appliquant alors à l'intégrale précédente le résultat du §~10, nous voyons que
\[
\lvert a_m\rvert\qquad\text{et}\qquad\lvert b_m\rvert<\frac{\mathrm{A}}{m^2},
\]
$\mathrm{A}$ étant indépendant de $m$; par conséquent, dans ce cas, la série de Fourier correspondant à la fonction $f(x)$ sera \emph{absolument} et \emph{uniformément} convergente.

La remarque précédente peut évidemment être généralisée. Si la fonction $f(x)$ et ses dérivées jusqu'à l'ordre $p-1$ sont continues et périodiques (la période étant $2\pi$), et que la dérivée d'ordre $p$ reste finie, on trouvera en intégrant $p$ fois successivement, par parties, et appliquant le théorème du §~10,
\[
\lvert a_m\rvert\qquad\text{et}\qquad\lvert b_m\rvert<\frac{\mathrm{A}}{m^{p+1}},
\]
$\mathrm{A}$ étant toujours indépendant de $m$.

\Para{13.} Nous avons encore une question très intéressante à nous poser sur les séries de Fourier. Le calcul des coefficients, nous l'avons dit, a été fait en supposant la série uniformément convergente. En fait, la série de Fourier, que nous venons d'étudier, converge-t-elle uniformément? Il est évident qu'il n'en peut être ainsi dans un intervalle comprenant un point de discontinuité. Nous devons donc nous borner à considérer un intervalle $(a,b)$ compris de $0$ à $2\pi$ dans lequel ne se trouve aucun point de discontinuité.

Commençons par supposer que la fonction $f(x)$ varie d'une manière continue dans le même sens de $a$ à $b$, et aussi un peu au delà de $b$ et en deçà de $a$ ($a<b$), de telle sorte que $a$ et $b$ ne correspondent ni à un maximum, ni à un minimum; la fonction $f(x)$ sera, de plus, supposée positive, ce qui peut toujours être réalisé par l'addition d'une constante. De l'hypothèse faite résulte qu'on peut trouver un nombre positif $h$ tel que la fonction de $\gamma$
\[
f(x+2\gamma),
\]
\Folio{237}%
pour une valeur fixe $x$ \emph{quelconque} comprise dans l'intervalle $(a,b)$, varie dans le même sens, $\gamma$ allant de $-h$ à $+h$.

Ceci posé, nous allons démontrer que la série de Fourier correspondant à $f(x)$ converge uniformément dans l'intervalle $(a,b)$. Reprenons à cet effet l'intégrale
\[
\mathrm{S}_{\frac{k-1}{2}}=\frac{1}{\pi}\int_{-\frac{x}{2}}^{\pi-\frac{x}{2}}\frac{\sin k\gamma}{\sin\gamma}f(x+2\gamma)\,d\gamma.
\]

Il faut établir qu'on peut prendre l'entier impair $k$ assez grand pour que $\mathrm{S}_{\frac{k-1}{2}}$ diffère de $f(x)$ de moins de $\varepsilon$ ($\varepsilon$ étant donné à l'avance), \emph{quel que soit $x$ dans l'intervalle $(a,b)$}. Nous partageons, comme plus haut, l'intégrale en deux parties~: nous allons montrer que chacune d'elles tend uniformément vers $\dfrac{f(x)}{2}$; il suffira de prendre l'une d'elles, soit
\[
\frac{1}{\pi}\int_0^{\pi-\frac{x}{2}}\frac{\sin k\gamma}{\sin\gamma}f(x+2\gamma)\,d\gamma,
\]
nous la partageons elle-même en deux intégrales
\[
\tag{10}\frac{1}{\pi}\int_0^h+\frac{1}{\pi}\int_h^{\pi-\frac{x}{2}},
\]
$h$ étant le nombre fixé plus haut. La fonction de $\gamma$, $f(x+2\gamma)$, varie dans le même sens quand $\gamma$ va de $0$ à $h$; supposons, pour fixer les idées, qu'elle n'aille jamais en croissant. En nous reportant alors au §~3, nous avons, en posant
\[
\mathrm{J}=\int_0^h\frac{\sin k\gamma}{\sin\gamma}f(x+2\gamma)\,d\gamma
\]
et entendant par $m$ le même entier que dans ce paragraphe, soit le plus grand entier contenu dans $\sqrt{k}$,
\[
\begin{aligned}\mathrm{J}&<\left[f(x)-f\left(x+\frac{4m\pi}{k}\right)\right]\rho_0+f\left(x+\frac{4m\pi}{k}\right)\frac{\pi}{2}+f\left(x+\frac{4m\pi}{k}\right)\rho_{2m},\\
\mathrm{J}&>f\left(x+\frac{4m\pi}{k}\right)\frac{\pi}{2}-f\left(x+\frac{4m\pi}{k}\right)\rho_{2m}.\end{aligned}
\]

De ces deux inégalités résulte bien que $\mathrm{J}$ converge
\Folio{238}%
\emph{uniformément} vers sa limite $\dfrac{\pi}{2}f(x)$, $x$ étant dans l'intervalle $(a,b)$, c'est-à-dire que l'on peut prendre $k$ assez grand pour que $\mathrm{J}$ diffère de $\dfrac{\pi}{2}f(x)$ de moins de $\varepsilon$, quel que soit $x$ dans l'intervalle indiqué.

Nous avons maintenant à considérer la seconde des intégrales (10); elle est de la forme
\[
\int_h^g\frac{\sin k\gamma}{\sin\gamma}\varphi(\gamma)\,d\gamma,\qquad 0<h<g<\pi.
\]

Il est bien facile de voir qu'elle est de l'ordre de $\dfrac{1}{k}$; il suffit de raisonner comme nous l'avons fait (§~11) pour déterminer l'ordre des coefficients. On en conclut que la seconde des intégrales (10) est moindre, en valeur absolue, que
\[
\frac{\mathrm{A}}{k},
\]
$\mathrm{A}$ étant une constante fixe convenable, et cela, quel que soit $x$ dans l'intervalle $(a,b)$.

Il est donc établi que l'intégrale
\[
\frac{1}{\pi}\int_{-\frac{x}{2}}^{\pi-\frac{x}{2}}\frac{\sin k\gamma}{\sin\gamma}f(x+2\gamma)\,d\gamma\qquad(k\ \text{impair}),
\]
qui représente la somme des $\dfrac{k+1}{2}$ premiers termes de la série de Fourier, diffère de $f(x)$, pour $k$ suffisamment grand, de moins de $\varepsilon$, \emph{quel que soit $x$ dans l'intervalle $(a,b)$}.

Les raisonnements précédents supposent essentiellement que la fonction $f(x)$ n'ait ni maximum, ni minimum dans l'intervalle $(a,b)$, y compris les deux extrémités. Il est aisé de lever ces restrictions. Les maxima et les minima étant, par hypothèse, isolés, puisqu'ils sont en nombre fini, considérons l'un deux\Sic{p238a}. Soit, par exemple, $x=x_0$ correspondant à un maximum $y_0=f(x_0)$ de la fonction $f(x)$ positive dans le voisinage de $x_0$; $f(x)$ croît de $x_0-\alpha$ à $x_0$ et décroît de $x_0$ à $x_0+\alpha$. Je considère la fonction continue $\mathrm{Q}(x)$ ainsi définie dans l'intervalle $(x_0-\alpha,x_0+\alpha)$,
\[
\begin{array}{llcll}\mathrm{Q}(x)=f(x)&\text{de}&x_0-\alpha&\text{à}&x_0,\\
\mathrm{Q}(x)=y_0+\mu[y_0-f(x)]&\text{de}&x_0&\text{à}&x_0+\alpha\qquad(\mu>1).\end{array}
\]

Cette fonction ira en croissant de $x_0-\alpha$ à $x_0+\alpha$.

\Folio{239}%
Considérons maintenant la fonction
\[
\mathrm{P}(x)=\mathrm{Q}(x)+f(x),
\]
on a
\[
\begin{array}{llcll}\mathrm{P}(x)=2f(x)&\text{de}&x_0-\alpha&\text{à}&x_0,\\
\mathrm{P}(x)=y_0(1+\mu)-(\mu-1)f(x)&\text{de}&x_0&\text{à}&x_0+\alpha;\end{array}
\]
$\mathrm{P}(x)$ ira aussi en croissant de $x_0-\alpha$ à $x_0+\alpha$. Or
\[
f(x)=\mathrm{P}(x)-\mathrm{Q}(x).
\]

Par suite, la fonction $f(x)$ est la différence de deux fonctions variant dans le même sens de part et d'autre de $x_0$. Si donc on développe $\mathrm{P}(x)$ et $\mathrm{Q}(x)$ en séries de Fourier, il n'y aura aucune difficulté relativement à la valeur $x_0$. L'intervalle $(a,b)$ peut donc contenir des valeurs de $x$ correspondant à des maxima ou des minima.

En résumé, nous pouvons énoncer le théorème suivant~:

\emph{La série de Fourier, représentant une fonction $f(x)$ satisfaisant aux conditions de Dirichlet, est uniformément convergente dans tout intervalle $(a,b)$ à l'intérieur duquel la fonction ne présente pas de discontinuités.}

\Unit{9.III}
\begin{headc}
\textbf{III. --- Sur les séries trigonométriques les plus générales.\\
Théorème de M.~Cantor.}
\end{headc}

\Para{14.} Quand nous avons cherché les coefficients du développement
\[
f(x)=a_0+\sum_{m=1}^{m=\infty}(a_m\cos mx+b_m\sin mx),
\tag{11}
\]
nous avons fait des intégrations qui supposaient la série uniformément convergente dans l'intervalle de $0$ à $2\pi$.

Si l'on veut que la série (11) soit uniformément convergente de $0$ à $2\pi$, il est clair que le développement ne peut se faire que d'une seule manière. Mais, si on laisse de côté l'hypothèse de la convergence uniforme, on peut se demander s'il n'existe pas, pour représenter $f(x)$, un développement trigonométrique différent de celui de Fourier.

Nous bornant toujours aux fonctions satisfaisant aux conditions de Dirichlet, nous supposons qu'il y a égalité entre les deux
\Folio{240}%
membres de (11) pour toute valeur de $x$ qui ne rend pas la fonction $f$ infinie ou discontinue. On aura donc l'identité (11), sauf peut-être pour un nombre limité de points entre $0$ et $2\pi$. Si deux développements de cette forme et dans ces conditions sont possibles, on aura évidemment, en les retranchant, une identité de la forme
\[
\alpha_0+\sum_{m=1}^{m=\infty}(\alpha_m\cos mx+\beta_m\sin mx)=0,
\tag{12}
\]
pour toute valeur de $x$, comprise entre $0$ et $2\pi$, sauf peut-être pour un nombre limité de points.

Si on peut établir que tous les $\alpha$ et $\beta$ sont nuls, l'identité des deux développements supposés sera démontrée. M.~Cantor a, le premier, démontré que l'identité (12) ne peut avoir lieu que si tous les coefficients sont nuls (\emph{Journal de Crelle}, t.~\textbf{72}, et \emph{Acta mathematica}, t.~II). Son analyse s'appuie sur un théorème de Riemann, très intéressant en lui-même et que nous allons d'abord exposer.

\Para{15.} Considérons avec Riemann [\emph{Œuvres complètes} (\emph{Ueber die Darstellbarkeit einer Function durch eine trigonometrische Reihe}, \S~8)] une série trigonométrique
\[
\frac{1}{2}a_0+a_1\cos x+b_1\sin x+\ldots+a_n\cos nx+b_n\sin nx+\ldots;
\tag{\(\Sigma\)}
\]
on suppose que
\[
\lim_{n=\infty}a_n=0,\qquad \lim_{n=\infty}b_n=0.
\]

Dans ces conditions, si l'on écrit
\[
\mathrm{A}_0=\frac{1}{2}a_0,\qquad \mathrm{A}_n=a_n\cos nx+b_n\sin nx,
\]
la série
\[
\mathrm{A}_0\frac{x^2}{2}-\mathrm{A}_1-\frac{\mathrm{A}_2}{4}-\ldots-\frac{\mathrm{A}_n}{n^2}-\ldots,
\]
que l'on déduit de la série initiale, en intégrant deux fois chaque terme, sera uniformément convergente de $0$ à $2\pi$, puisque $\mathrm{A}_n$ reste finie quel que soit $x$, et représentera une fonction continue
\Folio{241}%
$\mathrm{F}(x)$. Riemann considère le rapport
\[
\frac{\mathrm{F}(x+2\alpha)+\mathrm{F}(x-2\alpha)-2\mathrm{F}(x)}{4\alpha^2}
\]

\emph{Si la série $\Sigma$ converge pour une certaine valeur de $x$, et a $f(x)$ pour somme, le rapport précédent tend vers $f(x)$, quand $\alpha$ tend vers zéro.} Tel est le théorème que nous allons établir.

En remarquant que
\[
\begin{aligned}
&a_n\cos n(x+2\alpha)+a_n\cos n(x-2\alpha)-2a_n\cos nx\\
&\qquad=2a_n\cos nx(\cos 2n\alpha-1)=-4a_n\cos nx\sin^2 n\alpha,\\[.4ex]
&b_n\sin n(x+2\alpha)+b_n\sin n(x-2\alpha)-2b_n\sin nx\\
&\qquad=2b_n\sin nx(\cos 2n\alpha-1)=-4b_n\sin nx\sin^2 n\alpha,
\end{aligned}
\]
on peut écrire
\[
\left\{
\begin{aligned}
&\frac{\mathrm{F}(x+2\alpha)+\mathrm{F}(x-2\alpha)-2\mathrm{F}(x)}{4\alpha^2}
=\mathrm{A}_0+\mathrm{A}_1\left(\frac{\sin\alpha}{\alpha}\right)^2+\ldots\\
&{}\kern18em\relax +\mathrm{A}_n\left(\frac{\sin n\alpha}{n\alpha}\right)^2+\ldots.
\end{aligned}
\right.
\tag{13}
\]

Or, $x$ ayant la valeur particulière considérée, on a
\[
\mathrm{A}_0+\mathrm{A}_1+\ldots+\mathrm{A}_{n-1}=f(x)+\varepsilon_n,
\]
et, $\delta$ étant une quantité donnée à l'avance aussi petite qu'on voudra, on peut trouver $m$ tel que l'on ait
\[
|\varepsilon_n|<\delta,\qquad \text{si}\qquad n\geqq m.
\]

De plus nous prendrons dans (13) $\alpha$ assez petit pour que $m\alpha<\pi$.

En remplaçant d'une manière générale $\mathrm{A}_n$ par $\varepsilon_{n+1}-\varepsilon_n$, la série (13) peut s'écrire
\[
f(x)+\sum_{n=1}^{n=\infty}\varepsilon_n
\left\{\left[\frac{\sin(n-1)\alpha}{(n-1)\alpha}\right]^2
-\left(\frac{\sin n\alpha}{n\alpha}\right)^2\right\}.
\]

Partageons maintenant cette série en trois parties. Dans la première, on fait croître $n$ de $1$ à $m$; dans la seconde, $n$ variera de $m+1$ au plus grand entier $s$ inférieur à $\frac{\pi}{\alpha}$; enfin, dans la troisième, $n$ variera de $s+1$ à l'infini.

\Folio{242}%
La \emph{première partie} se compose de termes en nombre fini, et tendra évidemment vers zéro si $\alpha$ a été pris suffisamment petit.

La \emph{seconde partie} est moindre que
\[
\delta\left[\left(\frac{\sin m\alpha}{m\alpha}\right)^2-\left(\frac{\sin s\alpha}{s\alpha}\right)^2\right],
\]
les quantités entre crochets, dans la somme, étant toutes positives, car $\dfrac{\sin x}{x}$ décroît constamment de $0$ à $\pi$, et l'on a précisément
\[
s<\frac{\pi}{\alpha}\qquad \text{ou}\qquad s\alpha<\pi.
\]

Passons enfin à la \emph{troisième partie}. Décomposons le terme général de la manière suivante
\[
\begin{aligned}
&\varepsilon_n\left\{\left[\frac{\sin(n-1)\alpha}{(n-1)\alpha}\right]^2-
\left[\frac{\sin(n-1)\alpha}{n\alpha}\right]^2\right\}\\
&\quad+\varepsilon_n\left\{\left[\frac{\sin(n-1)\alpha}{n\alpha}\right]^2-
\left(\frac{\sin n\alpha}{n\alpha}\right)^2\right\}.
\end{aligned}
\]

Le second terme peut s'écrire
\[
-\varepsilon_n\frac{\sin(2n-1)\alpha\sin\alpha}{n^2\alpha^2}.
\]

Le terme général sera donc moindre, en valeur absolue, que
\[
\delta\left[\frac{1}{(n-1)^2\alpha^2}-\frac{1}{n^2\alpha^2}\right]+\frac{\delta}{n^2\alpha}.
\]

La troisième partie, comprenant la sommation de $s+1$ à l'infini, aura donc une valeur absolue moindre que
\[
\frac{\delta}{s^2\alpha^2}+\frac{\delta}{\alpha}\left[\frac{1}{(s+1)^2}+\ldots\right],
\]
la somme entre parenthèses étant une série convergente.

Mais on a\footnote{Cette inégalité peut en effet s'écrire
\[
\frac{1}{(s+1)^2}+\ldots<\int_s^\infty\frac{dx}{x^2},
\]
\Folio{243}%
et elle se vérifie immédiatement en considérant les rectangles intérieurs inscrits dans la courbe $y=\dfrac{1}{x^2}$, comme nous l'avons déjà fait à différentes reprises (Chap.~I, \S~\textbf{17}).}
\[
\frac{1}{(s+1)^2}+\ldots<\frac{1}{s}:
\tag{14}
\]
nous avons donc, comme limite supérieure,
\[
\frac{\delta}{s^2\alpha^2}+\frac{\delta}{s\alpha}.
\]

Or $s$ est le plus grand entier inférieur à $\dfrac{\pi}{\alpha}$, c'est-à-dire que
\[
s\geqq\frac{\pi}{\alpha}-1\qquad \text{ou}\qquad s\alpha\geqq\pi-\alpha:
\]
la limite précédente sera donc moindre que
\[
\delta\left[\frac{1}{(\pi-\alpha)^2}+\frac{1}{\pi-\alpha}\right].
\]

Elle est infiniment petite avec $\delta$ : l'expression (13) diffère donc de $f(x)$, d'aussi peu qu'on veut, pour $\alpha$ suffisamment petit. Le théorème est démontré.

\Para{16.} A ce théorème je joindrai, avec Riemann, la remarque suivante :

\emph{Le quotient
\[
\frac{\mathrm{F}(x+2\alpha)+\mathrm{F}(x-2\alpha)-2\mathrm{F}(x)}{2\alpha}
\]
tend, quel que soit $x$, vers zéro, quand $\alpha$ tend vers zéro.}

Partageons, en effet, la série qui représente l'expression précédente
\[
2\alpha\sum\mathrm{A}_n\left(\frac{\sin n\alpha}{n\alpha}\right)^2
\]
en trois parties. Dans la première, $n$ variera jusqu'à un nombre fixe $m$, tel que, pour $n>m$, on ait $|\mathrm{A}_n|<\varepsilon$; dans la seconde, on fait varier $n$ depuis $(m+1)$ jusqu'à la plus grande valeur satisfaisant à l'inégalité $n\alpha\leqq c$, $c$ désignant une constante fixe; enfin, la troisième partie comprendra le reste de la série.

La première partie donne une somme inférieure à $2\mathrm{Q}\alpha$, $\mathrm{Q}$ étant
\Folio{244}%
une quantité fixe; la seconde est moindre en valeur absolue que
\[
2\alpha.n\varepsilon<2c\varepsilon;
\]
enfin, la troisième partie est moindre que
\[
2\alpha\varepsilon\sum_{n>\frac{c}{\alpha}}
\left[\frac{\sin(n\alpha)}{n\alpha}\right]^2
<2\alpha\varepsilon\sum\frac{1}{n^2\alpha^2}
<\frac{2\varepsilon}{\alpha}\frac{1}{\dfrac{c}{\alpha}}
=\frac{2\varepsilon}{c},
\]
en se reportant, pour la dernière inégalité, à l'égalité (14).

Nous avons donc
\[
\left|\frac{\mathrm{F}(x+2\alpha)+\mathrm{F}(x-2\alpha)-2\mathrm{F}(x)}{2\alpha}\right|
<2\left[\mathrm{Q}\alpha+\varepsilon\left(c+\frac{1}{c}\right)\right];
\]
d'où suit immédiatement que le premier membre tend vers zéro en même temps que $\alpha$.

\Para{17.} Avant d'aborder la démonstration du théorème de M.~Cantor, relatif aux séries trigonométriques, faisons encore une remarque essentielle, due à M.~Schwarz.

\emph{Soit $\mathrm{F}(x)$ une fonction continue dans un intervalle $(a,b)$, et telle que, pour toute valeur de $x$ dans cet intervalle, on ait
\[
\lim_{\alpha=0}\frac{\mathrm{F}(x+\alpha)-2\mathrm{F}(x)+\mathrm{F}(x-\alpha)}{\alpha^2}=0.
\]}

\emph{Nous allons montrer que $\mathrm{F}(x)$ est une fonction linéaire de $x$.}

Supposant $a<b$, nous considérons la fonction
\[
\varphi(x)=i\left\{\mathrm{F}(x)-\mathrm{F}(a)-\frac{x-a}{b-a}[\mathrm{F}(b)-\mathrm{F}(a)]\right\}
-\frac{h^2}{2}(x-a)(b-x),
\]
$i$ désignant $\pm1$, et $h$ une constante quelconque. La fonction $\varphi(x)$ est continue dans l'intervalle $(a,b)$, et l'on a
\[
\lim_{\alpha=0}\frac{\varphi(x+\alpha)-2\varphi(x)+\varphi(x-\alpha)}{\alpha^2}=h^2.
\]

Donc, si $\alpha$ est assez petit, l'expression
\[
\varphi(x+\alpha)-2\varphi(x)+\varphi(x-\alpha)
\]
\Folio{245}%
est positive. Je dis qu'il en résulte que $\varphi(x)$ ne peut être positive pour aucune valeur de $x$ dans l'intervalle $(a,b)$. Si, en effet, $\varphi(x)$ était positive pour certaines valeurs de $x$, elle aurait un \emph{maximum} pour une certaine valeur $x_0$ de $x$, puisque $\varphi(a)=\varphi(b)=0$. Par conséquent, pour $\alpha$ assez petit, on aurait
\[
\begin{aligned}
\varphi(x_0+\alpha)-\varphi(x_0)&\leqq0,\\
\varphi(x_0-\alpha)-\varphi(x_0)&\leqq0;
\end{aligned}
\]
par suite,
\[
\varphi(x_0+\alpha)+\varphi(x_0-\alpha)-2\varphi(x_0)
\]
serait négatif.

Ainsi donc, quel que soit $h$, et pour $i=\pm1$, la fonction $\varphi(x)$ est \emph{négative ou nulle} dans l'intervalle $(a,b)$; mais nous pouvons prendre $h$ très petit et donner à $i$ un signe tel que, pour une valeur de $x$, $\varphi(x)$ soit positif, si l'on n'a pas identiquement
\[
\mathrm{F}(x)-\mathrm{F}(a)-\frac{x-a}{b-a}[\mathrm{F}(b)-\mathrm{F}(a)]=0.
\]

\emph{Cette identité est donc nécessaire.} Il en résulte bien que $\mathrm{F}(x)$ est une fonction linéaire de $x$.

On remarquera que la proposition précédente serait évidente si l'on supposait que la fonction $\mathrm{F}(x)$ admet des dérivées première et seconde continues dans l'intervalle $(a,b)$.

\Para{18.} Nous pouvons maintenant démontrer le théorème de M.~Cantor. On suppose, comme nous l'avons dit, que l'on ait
\[
\alpha_0+(\alpha_1\cos x+\beta_1\sin x)+\ldots+(\alpha_n\cos nx+\beta_n\sin nx)+\ldots=0,
\]
cette égalité ayant lieu pour toute valeur de $x$, sauf peut-être pour un nombre limité de valeurs dans un intervalle égal à $2\pi$. On ne fait d'ailleurs aucune hypothèse sur la façon dont se comporte la série pour ces valeurs exceptionnelles.

Remplaçons successivement, dans la série précédente, $x$ par $x+\delta$ et $x-\delta$, et ajoutons; il viendra
\[
\left\{
\begin{aligned}
&\alpha_0+(\alpha_1\cos x+\beta_1\sin x)\cos\delta+\ldots\\
&\quad+(\alpha_n\cos nx+\beta_n\sin nx)\cos n\delta+\ldots=0,
\end{aligned}
\right.
\tag{15}
\]
$x$ ayant une valeur fixe (différente des valeurs singulières). La
\Folio{246}%
relation précédente aura lieu pour toute valeur de $\delta$, sauf peut-être un nombre limité de valeurs dans un intervalle égal à $2\pi$. C'est une série trigonométrique en $\delta$; elle ne renferme que des cosinus, mais ceci nous importe peu; ce qu'elle présente d'intéressant pour nous, c'est que le coefficient de $\cos n\delta$ tend vers zéro avec $\dfrac{1}{n}$. Nous allons donc pouvoir nous borner, dans la démonstration du théorème de M.~Cantor, au cas où les coefficients des cosinus et sinus tendent vers zéro avec $\dfrac{1}{n}$. Si l'on suppose, en effet, le théorème démontré dans cette hypothèse, la série (15) montre que l'on a
\[
\alpha_n\cos nx+\beta_n\sin nx=0,
\]
quel que soit $x$ (sauf peut-être un nombre limité de valeurs dans un intervalle $2\pi$); on en conclut $\alpha_n=\beta_n=0$.

Ces préliminaires étant bien compris, nous partirons maintenant de l'identité
\[
\frac{a_0}{2}+a_1\cos x+b_1\sin x+\ldots+a_n\cos nx+b_n\sin nx+\ldots=0,
\]
qui a lieu dans les conditions indiquées, et nous faisons l'hypothèse légitime
\[
\lim_{n=\infty}a_n=0,\qquad \lim_{n=\infty}b_n=0.
\]

Nous pouvons alors appliquer le théorème de Riemann et former la fonction $\mathrm{F}(x)$ du \S~\textbf{15}, fonction continue pour toute valeur de $x$, \emph{sans aucune exception}. Nous avons, d'après ce théorème,
\[
\lim_{\alpha=0}\frac{\mathrm{F}(x+\alpha)-2\mathrm{F}(x)+\mathrm{F}(x-\alpha)}{\alpha^2}=0,
\]
pour toute valeur de $x$ distincte des valeurs exceptionnelles. Donc (\S~\textbf{17}) la fonction $\mathrm{F}(x)$, entre deux valeurs exceptionnelles consécutives, sera une fonction linéaire de $x$. La courbe
\[
y=\mathrm{F}(x)
\]
forme donc une ligne polygonale continue, les sommets de la ligne correspondant aux valeurs singulières, si elles existent. Mais considérons une telle valeur $x_0$; la fonction $\mathrm{F}(x)$ ne cesse pas
\Folio{247}%
d'être continue pour $x=x_0$, et (\S~\textbf{16})
\[
\lim_{\alpha=0}\frac{\mathrm{F}(x_0+\alpha)+\mathrm{F}(x_0-\alpha)-2\mathrm{F}(x_0)}{\alpha}=0.
\]

Or les deux quotients
\[
\frac{\mathrm{F}(x_0+\alpha)-\mathrm{F}(x_0)}{\alpha}
\quad \text{et}\quad
\frac{\mathrm{F}(x_0-\alpha)-\mathrm{F}(x_0)}{-\alpha}
\]
représentent les coefficients angulaires des deux côtés de la ligne polygonale ayant pour sommet le point considéré. Ces deux coefficients angulaires sont donc égaux et les deux côtés sont le prolongement l'un de l'autre. Nous en concluons que la courbe
\[
y=\mathrm{F}(x)
\]
\emph{représente une ligne droite indéfinie.} Soit $y=cx+c'$ cette droite; on aura, pour \emph{toute valeur de $x$}, la relation
\[
\mathrm{A}_0\frac{x^2}{2}-\mathrm{A}_1-\ldots-\frac{\mathrm{A}_n}{n^2}-\ldots=cx+c',
\]
que nous écrirons
\[
\mathrm{A}_0\frac{x^2}{2}-cx-c'=\mathrm{A}_1+\frac{\mathrm{A}_2}{4}+\ldots+\frac{\mathrm{A}_n}{n^2}+\ldots.
\]

Le second membre admet la période $2\pi$; pour que le premier l'admette, il faut que
\[
c=0,\qquad \mathrm{A}_0=0.
\]

Il reste alors
\[
-c'=a_1\cos x+b_1\sin x+\ldots+\frac{a_n\cos nx+b_n\sin nx}{n^2}+\ldots;
\]
mais la série du second membre est \emph{uniformément} convergente; on peut donc appliquer, en toute rigueur, la méthode classique pour la détermination des coefficients, ce qui donne immédiatement
\[
a_n=0,\qquad b_n=0,
\]
et le théorème est démontré.

\Unit{9.IV}
\Folio{248}%
\begin{headc}
\textbf{IV. --- L'intégrale de Poisson. --- Représentation approchée\\
des fonctions.}
\end{headc}

\Para{19.} Nous terminerons ce Chapitre en faisant l'étude d'une intégrale célèbre, considérée par Poisson, et qui se rattache étroitement à la théorie des séries trigonométriques.

Soit $f(\varphi)$ une fonction développable entre $0$ et $2\pi$ en série de Fourier,
\[
f(\varphi)=\frac{a_0}{2}+a_1\cos\varphi+b_1\sin\varphi+\ldots+a_m\cos m\varphi+b_m\sin m\varphi+\ldots.
\]

Envisageons la série ordonnée suivant les puissances croissantes de $r$,
\[
\frac{a_0}{2}+r(a_1\cos\varphi+b_1\sin\varphi)+\ldots+r^m(a_m\cos m\varphi+b_m\sin m\varphi)+\ldots,
\]
qui est convergente pour $r\leqq1$. \emph{Nous allons montrer qu'on peut la mettre sous la forme d'une intégrale définie.}

Formons, en effet, l'intégrale
\[
\mathrm{I}=\frac{1}{2\pi}\int_0^{2\pi}f(\psi)\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi.
\]

Il est facile de la développer suivant les puissances croissantes de $r$ : nous retomberons sur la série qui précède. Partons de la formule
\[
\frac{1-r^2}{1-2r\cos\theta+r^2}=-1+\frac{1}{1-re^{i\theta}}+\frac{1}{1-re^{-i\theta}};
\]
on a
\[
\frac{1}{1-re^{i\theta}}=1+re^{i\theta}+\ldots+r^ne^{ni\theta}
+\frac{r^{n+1}e^{(n+1)i\theta}}{1-re^{i\theta}}
\]
et une identité analogue en changeant $i$ en $-i$. On aura donc
\[
\begin{aligned}
\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}
&=1+2\sum_1^n r^n\cos n(\psi-\varphi)\\
&\quad+r^{n+1}\left[\frac{e^{(n+1)i(\psi-\varphi)}}{1-re^{i(\psi-\varphi)}}
+\frac{e^{-(n+1)i(\psi-\varphi)}}{1-re^{-i(\psi-\varphi)}}\right].
\end{aligned}
\]

\Folio{249}%
Substituant dans l'intégrale $\mathrm{I}$ et remarquant que le reste tend vers zéro, puisque $r$ est plus petit que l'unité, on obtient la relation
\[
\mathrm{I}=\frac{1}{2\pi}\int_0^{2\pi}f(\psi)\,d\psi+
\frac{1}{\pi}\sum_{n=1}^{n=\infty}r^n\int_0^{2\pi}f(\psi)\cos n(\psi-\varphi)\,d\psi
\]
et, enfin,
\[
\mathrm{I}=\frac{a_0}{2}+\sum_{n=1}^{n=\infty}r^n(a_n\cos n\varphi+b_n\sin n\varphi),
\tag{16}
\]
en posant
\[
a_n=\frac{1}{\pi}\int_0^{2\pi}f(\psi)\cos n\psi\,d\psi,\qquad
b_n=\frac{1}{\pi}\int_0^{2\pi}f(\psi)\sin n\psi\,d\psi.
\]

C'est bien le développement que nous avons écrit plus haut; il n'est valable, \emph{a priori}, que pour $r<1$, de sorte qu'on ne peut en déduire la série de Fourier, comme nous le verrons d'ailleurs plus en détail au \S~\textbf{24}.

\Para{20.} L'intégrale $\mathrm{I}$ est une fonction de $r$ et de $\varphi$, qu'on peut considérer comme fonction des coordonnées polaires. Nous avons supposé $r<1$; le point $(r,\varphi)$ restera donc à l'intérieur du cercle de rayon \emph{un}. \emph{Quand ce point se rapproche d'un point de la circonférence $\mathrm{C}$ de ce cercle, l'intégrale tend-elle vers une limite?}

La réponse n'est pas immédiate, car une circonstance singulière se présente. Puisque $r$ tend vers \emph{un}, tous les éléments de l'intégrale tendent vers zéro, sauf un seul correspondant à $r=1$, $\psi=\varphi$, pour lequel il y a indétermination. On ne voit donc pas de suite ce que devient l'intégrale. Au surplus, nous avons déjà rencontré un exemple de cette nature quand nous avons traité le problème de Dirichlet pour le cas d'une sphère (Chap.~VI, Section~II). L'intégrale que nous avons alors obtenue est entièrement analogue à l'intégrale de Poisson qui nous occupe maintenant.

Le développement en série, suivant les puissances croissantes de $r$, donne, sinon une réponse entièrement satisfaisante, du moins une indication sur la solution. Quand $r$ tend vers l'unité, $\varphi$ restant constant, la série (16) tend vers $f(\varphi)$. On sait, en effet, puisqu'on a supposé que $f(\varphi)$ est développable en série de Fourier, que cette série est convergente pour $r=1$ et représente $f(\varphi)$; il suffit alors
\Folio{250}%
de se reporter au théorème d'Abel sur les séries entières pour en conclure que la limite de la série (16), pour $r=1$, est égale à $f(\varphi)$. Ce mode de raisonnement a l'inconvénient grave de nous obliger à faire tendre le point $(r,\varphi)$ vers le point $(1,\varphi)$ de la circonférence $\mathrm{C}$ en suivant le rayon qui passe par ce point. Nous allons suivre, avec M.~Schwarz\footnote{\emph{Voir} deux Mémoires de M.~Schwarz : \emph{Ueber die Integration der partiellen Differentialgleichung $\Delta u=0$ für die Fläche eines Kreises} (\emph{Gesammelte mathematische Abhandlungen}, zweiter Band).}, une tout autre marche en étudiant directement l'intégrale $\mathrm{I}$; cette méthode aura de plus l'avantage de ne pas nous obliger à supposer que $f(\psi)$ est développable en série trigonométrique.

\Para{21.} Considérons d'abord le cas où la fonction $f(\psi)$, étant toujours continue et admettant la période $2\pi$, peut être considérée comme une fonction continue et bien déterminée de la position d'un point sur la circonférence $\mathrm{C}$.

Nous avons besoin, pour faire cette étude, de la valeur de l'intégrale $\mathrm{I}$ pour $f(\psi)=1$. Elle se calcule immédiatement : la fonction sous le signe d'intégration est une fonction rationnelle de $\cos(\psi-\varphi)$, et l'intégrale indéfinie est l'expression à détermination multiple
\[
\frac{1}{\pi}\arctang\left(\frac{1+r}{1-r}\tang\frac{\psi-\varphi}{2}\right);
\]
appliquant la règle donnée précédemment à ce sujet (Chap.~I, \S~\textbf{6}), on trouve que la valeur de $\mathrm{I}$, pour $r<1$, est égale à $+1$.

Cela posé, désignons par $\mathrm{A}$ un point $(r,\varphi)$ pris à l'intérieur de la circonférence $\mathrm{C}$ de centre $\mathrm{O}$, et soit $\mathrm{M}_0$ un point fixe $(1,\varphi_0)$ sur cette circonférence. Il s'agit de trouver la limite vers laquelle tend l'intégrale $\mathrm{I}$ correspondant au point $(r,\varphi)$ quand ce point se rapproche du point $(1,\varphi_0)$ en suivant une direction quelconque. L'intégrale $\mathrm{I}$ peut s'écrire
\[
\mathrm{I}=\frac{1}{2\pi}\int[f(\varphi_0)+f(\psi)-f(\varphi_0)]
\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi.
\]
intégrale étendue à la circonférence, c'est-à-dire l'intégration étant
\Folio{251}%
faite entre deux valeurs de $\psi$ différentes de $2\pi$. Par suite, on aura
\[
\mathrm{I}=f(\varphi_0)+\frac{1}{2\pi}\int[f(\psi)-f(\varphi_0)]
\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi.
\]

Or, la fonction $f(\psi)$ étant continue, on peut trouver une quantité positive $2\delta$ telle que, sur tout arc de la circonférence $\mathrm{C}$ inférieur à $2\delta$, l'oscillation de la fonction soit inférieure à une quantité positive $\varepsilon$, donnée à l'avance, aussi petite qu'on voudra. On aura donc
\[
|f(\psi)-f(\varphi_0)|<\varepsilon,
\]
pourvu que l'arc qui sépare le point $(1,\psi)$ du point $(1,\varphi_0)$ soit inférieur à $\delta$, et cela d'ailleurs quelle que soit la position du point $\mathrm{M}_0$ sur la circonférence $\mathrm{C}$; $\delta$ étant ainsi fixé va rester constant. D'autre part, le point $\mathrm{A}$, en se rapprochant du point $\mathrm{M}_0$, restera, à partir d'une certaine valeur de $\varphi$, à l'intérieur de l'angle au centre, correspondant à l'arc $2\delta$, ayant $\mathrm{M}_0$ pour milieu. Désignons par $\mathrm{A}_1$ le point où le rayon prolongé $\mathrm{OA}$ rencontre la circonférence $\mathrm{C}$ et prenons de part et d'autre de $\mathrm{A}_1$ un arc égal à $\delta$. Soient $s$ l'arc égal à $2\delta$ ainsi formé, lequel contient le point $\mathrm{M}_0$, et $\mathrm{S}$ le reste de la circonférence. Nous partagerons l'intégrale qui figure dans $\mathrm{I}$ en deux parties : l'une relative à $s$, l'autre à $\mathrm{S}$. La valeur absolue de la première sera moindre, quel que soit $r$, que
\[
\varepsilon\frac{1}{2\pi}\int_s\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi
<\varepsilon\frac{1}{2\pi}\int_0^{2\pi}\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi=\varepsilon.
\]

Passons à la seconde intégrale. On a, pour l'arc $\mathrm{S}$,
\[
1-2r\cos(\psi-\varphi)+r^2>2r-2r\cos\delta=2r(1-\cos\delta),
\]
et, si $g$ désigne le maximum de $|f(\psi)|$, on voit que la seconde intégrale aura une valeur absolue moindre que
\[
\frac{g(1-r^2)}{r(1-\cos\delta)}.
\]

Cette quantité tend vers zéro quand $r$ se rapproche de l'unité; remarquons d'ailleurs qu'elle est indépendante de la position du point $\mathrm{M}_0$ sur $\mathrm{C}$.

Ainsi donc, étant donné le point $\mathrm{M}_0$ sur la circonférence $\mathrm{C}$ et
\Folio{252}%
une quantité $\eta$ fixe, mais aussi petite que l'on veut, on peut tracer, de part et d'autre de $\mathrm{M}_0$, un arc de longueur $\delta$ tel que, le point $\mathrm{A}$ restant à l'intérieur de l'angle au centre correspondant à cet arc $2\delta$ et étant suffisamment rapproché de la circonférence, la valeur de l'intégrale correspondante diffère de $f(\varphi_0)$ de moins de $\eta$ : c'est dire que l'intégrale $\mathrm{I}$, correspondant au point $(r,\varphi)$, tend vers $f(\varphi_0)$ quand ce point se rapproche d'une manière quelconque du point $(1,\varphi_0)$ de la circonférence $\mathrm{C}$ (en restant intérieur à cette circonférence).

\Para{22.} Il ne sera pas sans intérêt d'étudier maintenant le cas où la fonction $f(\psi)$ n'est pas partout continue, mais présente pour certaines valeurs isolées de $\psi$ des discontinuités du genre de celles qui ont été étudiées dans la théorie des séries trigonométriques.

Nous supposerons donc que, pour une certaine valeur $\varphi_0$, la fonction $f(\varphi)$ ait, de part et d'autre du point correspondant, des valeurs limites différentes. \emph{Vers quelle valeur tendra l'intégrale $\mathrm{I}$ quand le point $(r,\varphi)$ tendra vers le point $(1,\varphi_0)$?}

Pour traiter cette question, prenons d'abord un exemple particulier : si l'on fait $f(\psi)=\psi$, on se trouve bien, sur la circonférence $\mathrm{C}$, dans le cas indiqué; on peut, en effet, considérer qu'on a, sur cette circonférence, une succession de valeurs données par la loi précédente en faisant varier $\psi$ entre $0$ et $2\pi$. Pour $\psi=0$ et $\psi=2\pi$, on obtient la même position $\mathrm{M}_0$, et la différence des valeurs limites de la fonction, de part et d'autre de $\mathrm{M}_0$, est visiblement égale à $2\pi$. Formons, pour ce cas particulier, l'intégrale $\mathrm{I}$,
\[
\frac{1}{2\pi}\int_0^{2\pi}\psi\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi.
\]

Sa valeur est facile à calculer au moyen d'un développement en série, ordonné suivant les puissances croissantes de $r$. Les coefficients du développement
\[
\frac{a_0}{2}+\sum_{n=1}^{n=\infty}r^n(a_n\cos n\varphi+b_n\sin n\varphi),\qquad r<1,
\]
dans lequel
\[
a_n=\frac{1}{\pi}\int_0^{2\pi}\psi\cos n\psi\,d\psi,\qquad
b_n=\frac{1}{\pi}\int_0^{2\pi}\psi\sin n\psi\,d\psi,
\]
\Folio{253}%
sont ici
\[
a_0=2\pi,\qquad a_n=0\quad(n\geqq1),\qquad b_n=-\frac{2}{n}.
\]

On a donc le développement
\[
\pi-2\sum_{n=1}^{n=\infty}\frac{r^n\sin n\varphi}{n}.
\]

Pour calculer
\[
\sum_{n=1}^{n=\infty}\frac{r^n\sin n\varphi}{n},
\]
prenons sa dérivée par rapport à $r$, qui est
\[
\sum_{n=1}^{n=\infty}r^{n-1}\sin n\varphi.
\]

Or cette série est égale au coefficient de $i=\sqrt{-1}$ dans
\[
\frac{1}{r}\sum_{n=1}^{\infty}r^ne^{n\varphi i}=\frac{1}{r}\frac{re^{\varphi i}}{1-re^{\varphi i}}.
\]

On aura, par suite,
\[
\sum_{n=1}^{n=\infty}r^{n-1}\sin n\varphi=
\frac{\sin\varphi}{1-2r\cos\varphi+r^2}
\]
et, en intégrant,
\[
\sum_{n=1}^{n=\infty}\frac{r^n\sin n\varphi}{n}=\arctang\frac{r\sin\varphi}{1-r\cos\varphi},
\]
l'arc tangente, dans le second membre, étant l'arc compris entre $-\dfrac{\pi}{2}$ et $+\dfrac{\pi}{2}$, qui s'annule pour $r=0$. Nous avons donc
\[
\frac{1}{2\pi}\int_0^{2\pi}\psi\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi
=\pi-2\arctang\frac{r\sin\varphi}{1-r\cos\varphi}.
\]

L'arc tangente qui figure dans cette formule est susceptible d'une représentation géométrique très simple. Soient la circonférence $\mathrm{C}$ de rayon \emph{un} et $\mathrm{M}_0$ le point correspondant à $\psi=0$, situé sur $\overline{\mathrm{OX}}$
\Folio{254}%
(\emph{fig.}~14). $\mathrm{A}$ étant le point $(r,\varphi)$, on aura
\[
\arctang\frac{r\sin\varphi}{1-r\cos\varphi}=\text{angle}\,(\mathrm{OM}_0\mathrm{A}),
\]
cet angle étant compris entre $-\dfrac{\pi}{2}$ et $+\dfrac{\pi}{2}$. On a donc, en appelant $\alpha$ cet angle,
\[
\pi-2\alpha
\]
comme valeur de l'intégrale. Quand le point $\mathrm{A}$ se rapproche de $\mathrm{M}_0$, la valeur limite de cette intégrale dépend de la direction suivant laquelle $\mathrm{A}$ se rapproche de $\mathrm{M}_0$; cette valeur limite peut prendre toutes les valeurs entre $0$ et $2\pi$ qui répondent aux valeurs extrêmes $\alpha=\dfrac{\pi}{2}$, $\alpha=-\dfrac{\pi}{2}$.

\begin{center}
{\small Fig.~14.}\par\nobreak\vspace{0.15em}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\coordinate (O) at (0,0);
\coordinate (M) at (2.1,0);
\coordinate (A) at (0.798,0.693);
\draw[line width=0.45pt] (O) circle[radius=2.1cm];
\draw[line width=0.45pt] (O)--(3.96,0);
\draw[line width=0.45pt] (M)--(A);
\draw[line width=0.35pt] (1.36,0) arc[start angle=180,end angle=152,radius=0.74cm];
\fill (O) circle[radius=1.6pt];
\fill (A) circle[radius=1.6pt];
\node[below] at (O) {$\mathrm{O}$};
\node[above] at (A) {$\mathrm{A}$};
\node[above right,inner sep=1.5pt] at (M) {$\mathrm{M}_0$};
\node[below left,inner sep=1.5pt] at (3.96,0) {$x$};
\node at (1.08,0.245) {$\alpha$};
\node[above left,inner sep=1.5pt] at (127:2.1) {$(\mathrm{C})$};
\end{tikzpicture}
\end{center}

\Para{23.} Après l'étude de ce cas particulier, nous n'aurons aucune peine à traiter le cas général. Il suffira de se borner au cas où la fonction $f(\psi)$ a un seul point $\mathrm{M}_0$ de discontinuité, que nous supposerons correspondre à $\psi=0$ où\Sic{p254a} $2\pi$, de telle sorte que
\[
f(+\varepsilon)\ne f(2\pi-\varepsilon).
\]

Désignons par $\mu$ la différence $f(+\varepsilon)-f(2\pi-\varepsilon)$. Nous avons à étudier l'intégrale
\[
\mathrm{I}=\frac{1}{2\pi}\int_0^{2\pi}f(\psi)\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi,
\]
quand le point $\mathrm{A}(r,\varphi)$ se rapproche de $\mathrm{M}_0$.

Formons, à cet effet, l'expression
\[
f(\psi)+\frac{\psi}{2\pi}\mu,
\]
\Folio{255}%
en considérant, comme tout à l'heure, $\psi$ comme une fonction d'un point variable sur la circonférence $\mathrm{C}$ avec le point $\mathrm{M}_0$ comme point de discontinuité. L'expression précédente sera alors une fonction continue; car les deux limites, suivant qu'on se rapproche de $\mathrm{M}_0$ d'un côté ou de l'autre, sont
\[
f(+\varepsilon)\quad\text{et}\quad f(2\pi-\varepsilon)+\mu.
\]

L'intégrale
\[
\frac{1}{2\pi}\int\left[f(\psi)+\frac{\psi}{2\pi}\mu\right]
\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi
\]
tend donc vers $f(+\varepsilon)$ quand le point $\mathrm{A}$ se rapproche d'une manière quelconque de $\mathrm{M}_0$. Nous aurons, par suite,
\[
\begin{aligned}
&\frac{1}{2\pi}\int f(\psi)\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi\\
&\qquad=-\frac{\mu}{2\pi}\left(\pi-2\arctang\frac{r\sin\varphi}{1-r\cos\varphi}\right)+\lambda,
\end{aligned}
\]
$\lambda$ tendant vers $f(+\varepsilon)$, de quelque manière que $\mathrm{A}$ se rapproche de $\mathrm{M}_0$. De là, nous concluons
\[
\lim\mathrm{I}=f(+\varepsilon)-\frac{\mu}{2}+\frac{\mu}{\pi}\alpha,
\]
en désignant par $\alpha$ la direction limite suivant laquelle $\mathrm{A}$ se rapproche de $\mathrm{M}_0$. On voit ainsi que $\lim\mathrm{I}$ pourra prendre toutes les valeurs comprises entre
\[
f(+\varepsilon)\quad\text{et}\quad f(2\pi-\varepsilon).
\]

En particulier,
\[
\begin{array}{lll}
\text{pour }\alpha=\dfrac{\pi}{2}, & \text{on aura} & \lim\mathrm{I}=f(+\varepsilon);\\\noalign{\vskip 5pt}
\text{pour }\alpha=-\dfrac{\pi}{2}, & \text{»} & \lim\mathrm{I}=f(2\pi-\varepsilon).
\end{array}
\]

Quand le point $\mathrm{A}$ se rapprochera de $\mathrm{M}_0$ en suivant le rayon $\mathrm{OM}_0$, la limite correspondante sera la demi-somme
\[
\frac{f(+\varepsilon)+f(2\pi-\varepsilon)}{2}.
\]

\Para{24.} On a essayé de déduire de l'étude de l'intégrale de Poisson une démonstration du développement de Fourier. Si l'on était
\Folio{256}%
assuré que ce développement est convergent, l'intégrale de Poisson montrerait bien, en faisant tendre $r$ vers l'unité, que la valeur de ce développement supposé convergent est égal à $f(\varphi)$. Mais on ne peut démontrer \emph{a priori} la convergence de la série de Fourier; il y a plus, en prenant même pour $f(\varphi)$ une fonction toujours continue, ce développement peut, pour certaines valeurs de $\varphi$, ne pas converger, car on sait aujourd'hui qu'il existe des fonctions continues, pour lesquelles la série de Fourier n'est pas partout convergente.

Je vais montrer cependant que l'on peut déduire de l'intégrale de Poisson un théorème intéressant relativement à \emph{la représentation approchée d'une fonction au moyen d'une suite finie de Fourier}. Reprenons l'identité
\[
\begin{aligned}
\mathrm{I}&=\frac{1}{2\pi}\int_0^{2\pi}f(\psi)\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi\\
&=\frac{a_0}{2}+r(a_1\cos\varphi+b_1\sin\varphi)+\ldots\\
&\qquad+r^m(a_m\cos m\varphi+b_m\sin m\varphi)+\ldots,\qquad r<1,
\end{aligned}
\]
en supposant seulement la fonction $f(\psi)$ continue et possédant la période $2\pi$. D'après le raisonnement du \S~\textbf{21} et en employant les mêmes notations, on peut, étant donné à l'avance un nombre $\varepsilon$ fixe, mais aussi petit qu'on veut, trouver un angle suffisamment petit $\delta$, tel que
\[
|\mathrm{I}-f(\varphi)|<\varepsilon+\frac{g(1-r^2)}{r(1-\cos\delta)},
\]
et cela, quel que soit $r$ et quel que soit $\varphi$. Or on peut choisir $r$ suffisamment voisin de \emph{un} pour que
\[
\frac{g(1-r^2)}{r(1-\cos\delta)}<\varepsilon.
\]

Soit $r_1<1$ une valeur de $r$ satisfaisant à cette inégalité; $r_1$ étant ainsi choisi va rester fixe. Nous avons, quel que soit $\varphi$,
\[
|\mathrm{I}_1-f(\varphi)|<2\varepsilon,
\]
$\mathrm{I}_1$ désignant la valeur de $\mathrm{I}$ pour $r=r_1$. Or la série
\[
\begin{aligned}
\mathrm{I}_1&=\frac{a_0}{2}+r_1(a_1\cos\varphi+b_1\sin\varphi)+\ldots\\
&\qquad+r_1^m(a_m\cos m\varphi+b_m\sin m\varphi)+\ldots,
\end{aligned}
\]
\Folio{257}%
dont les termes sont des fonctions de $\varphi$, est une série \emph{uniformément} convergente. En effet, $|a_m|$ et $|b_m|$ étant moindres que $2g$, le coefficient de $r_1^m$ reste inférieur au nombre fixe $4g$. En prenant $m$ assez grand pour que le reste de la série
\[
4g\sum r_1^m,
\]
à partir du rang $m$, soit moindre que $\varepsilon$, le reste de la série qui représente $\mathrm{I}_1$ sera aussi moindre, en valeur absolue, que $\varepsilon$, \emph{quel que soit $\varphi$}. La valeur de $m$ étant ainsi choisie, on aura alors une certaine suite \emph{finie} de Fourier
\[
\begin{gathered}
\mathrm{F}(\varphi)=\mathrm{A}_0+\mathrm{A}_1\cos\varphi+\mathrm{B}_1\sin\varphi+\ldots+
\mathrm{A}_m\cos m\varphi+\mathrm{B}_m\sin\varphi m\\
(\mathrm{A}_m=a_mr_1^m,\qquad \mathrm{B}_m=b_mr_1^m),
\end{gathered}
\]
telle que
\[
|\mathrm{I}_1-\mathrm{F}(\varphi)|<\varepsilon,
\]
et par suite
\[
|f(\varphi)-\mathrm{F}(\varphi)|<3\varepsilon.
\]

\emph{On peut donc trouver une suite finie de Fourier $\mathrm{F}(\varphi)$ telle que $f(\varphi)$ puisse être représentée par $\mathrm{F}(\varphi)$ pour toute valeur de $\varphi$ avec l'approximation donnée à l'avance $3\varepsilon$.}

\Para{25.} Nous avons supposé, dans ce qui précède, que la fonction $f(\varphi)$ était continue de $0$ à $2\pi$ et admettait la période $2\pi$. Soit maintenant $f(\varphi)$ une fonction déterminée et continue dans un intervalle $(\alpha,\beta)$ moindre que $2\pi$; on pourra, sur la portion de la circonférence de rayon \emph{un} où la fonction $f(\varphi)$ n'est pas déterminée, prendre une fonction continue quelconque se raccordant avec la première en $\alpha$ et $\beta$. A la fonction qui se trouve ainsi déterminée sur toute la circonférence, on peut appliquer les considérations précédentes, et notre fonction $f(\varphi)$, déterminée entre $\alpha$ et $\beta$, se trouve alors représentée par la suite \emph{finie} de Fourier
\[
\mathrm{F}(\varphi)=\mathrm{A}_0+\mathrm{A}_1\cos\varphi+\mathrm{B}_1\sin\varphi+\ldots+
\mathrm{A}_m\cos m\varphi+\mathrm{B}_m\sin m\varphi,
\]
avec une approximation supérieure à une quantité donnée à l'avance, pour toute valeur de $\varphi$ entre $\alpha$ et $\beta$.

De ce théorème nous pouvons conclure une proposition intéressante démontrée par M.~Weierstrass, qui y est arrivé par des
\Folio{258}%
considérations entièrement différentes\footnote{Voir dans le \emph{Journal de Mathématiques}, 1886, un Mémoire de M.~Weierstrass, traduit par M.~Laugel (\emph{Sur la possibilité d'une représentation analytique des fonctions dites arbitraires d'une variable réelle}), et ma Note \emph{Sur la représentation approchée des fonctions} (\emph{Comptes rendus}, t.~CXII; 1891).}. La fonction $\mathrm{F}(\varphi)$ peut être développée en série ordonnée suivant les puissances croissantes de $\varphi$
\[
\mathrm{F}(\varphi)=\alpha_0+\alpha_1\varphi+\ldots+\alpha_n\varphi^n+\ldots,
\]
puisque chaque terme de $\mathrm{F}(\varphi)$ est susceptible d'un tel développement. La série précédente est uniformément convergente dans l'intervalle $(\alpha,\beta)$; on peut donc prendre $n$ assez grand pour que, en posant
\[
\mathrm{P}(\varphi)=\alpha_0+\alpha_1\varphi+\ldots+\alpha_n\varphi^n,
\]
on ait, \emph{quel que soit $\varphi$, entre $\alpha$ et $\beta$},
\[
|\mathrm{F}(\varphi)-\mathrm{P}(\varphi)|<\varepsilon,
\]
et, par conséquent, d'après l'inégalité analogue du paragraphe précédent,
\[
|f(\varphi)-\mathrm{P}(\varphi)|<4\varepsilon.
\]

\emph{Ainsi, $\varepsilon$ étant donné à l'avance, on peut représenter la fonction $f(\varphi)$, continue dans l'intervalle $(\alpha,\beta)$, à l'aide d'un polynôme $\mathrm{P}(\varphi)$, avec l'approximation donnée à l'avance $4\varepsilon$.}

De ce théorème, M.~Weierstrass a déduit une proposition extrêmement remarquable et qui permet de donner une représentation analytique, sous forme de développement en série, d'une fonction quelconque $f(x)$ de la variable réelle $x$ continue dans un intervalle $(\alpha,\beta)$.

Soit, en effet,
\[
\varepsilon_1,\quad\varepsilon_2,\quad\ldots,\quad\varepsilon_n,\quad\ldots
\]
une suite de quantités positives décroissantes, formant une série convergente. On peut alors, conformément à ce qui précède, déterminer une suite de polynômes
\[
\mathrm{P}_1(x),\quad\mathrm{P}_2(x),\quad\ldots,\quad\mathrm{P}_n(x),\quad\ldots,
\]
\Folio{259}%
tels que, pour $n=1,2,\ldots$, on ait
\[
|f(x)-\mathrm{P}_n(x)|<\varepsilon_n
\]
pour toute valeur de $x$ entre $\alpha$ et $\beta$. Or posons
\[
f_0(x)=\mathrm{P}_1(x),\quad\ldots,\quad f_n(x)=\mathrm{P}_{n+1}(x)-\mathrm{P}_n(x);
\]
on aura
\[
f_0(x)+f_1(x)+\ldots+f_n(x)=\mathrm{P}_{n+1}(x).
\]

Par conséquent
\[
f(x)=f_0(x)+f_1(x)+\ldots+f_n(x)+\eta_n,
\]
avec
\[
|\eta_n|<\varepsilon_{n+1}.
\]

La série
\[
f_0(x)+f_1(x)+\ldots+f_n(x)+\ldots,
\]
dont les termes sont des polynômes en $x$, sera donc convergente et représentera $f(x)$. Nous ne nous sommes servi jusqu'ici que de ce que $\displaystyle\lim_{n=\infty}\varepsilon_n=0$. Démontrons maintenant, sous la condition indiquée pour les $\varepsilon$, que la série précédente est absolument convergente, c'est-à-dire que la série
\[
|f_0(x)|+|f_1(x)|+\ldots+|f_n(x)|+\ldots
\]
est convergente. On a
\[
\begin{aligned}
|f(x)-\mathrm{P}_n(x)|&<\varepsilon_n\\
|f(x)-\mathrm{P}_{n+1}(x)|&<\varepsilon_{n+1},
\end{aligned}
\]
donc
\[
|\mathrm{P}_{n+1}(x)-\mathrm{P}_n(x)|=|f_n(x)|<\varepsilon_n+\varepsilon_{n+1}.
\]

Or la série de terme général $(\varepsilon_n+\varepsilon_{n+1})$ étant convergente, l'assertion est établie et il en résulte aussi qu'elle est uniformément convergente.

En définitive, \emph{nous pouvons représenter $f(x)$ par la série de polynômes
\[
f_0(x)+f_1(x)+\ldots+f_n(x)+\ldots,
\]
absolument et uniformément convergente dans l'intervalle $(\alpha,\beta)$.}

Il est clair que cette représentation pourra être faite d'une infinité de façons.

\Folio{260}%
\Para{26.} Les considérations que nous venons de développer peuvent s'étendre à des fonctions d'un nombre quelconque de variables. Nous nous bornerons au cas de deux variables. En étudiant l'équation $\Delta\mathrm{V}=0$ à trois termes, nous avons rencontré une intégrale tout à fait analogue à celle de Poisson, et à laquelle nous pouvons étendre les considérations précédentes. Reprenons donc l'intégrale (Chap.~VI, \S~\textbf{7})
\[
\mathrm{I}=\frac{1}{4\pi}\int_0^\pi\int_0^{2\pi}
\frac{1-r^2}{(1-2r\cos\gamma+r^2)^{\frac{3}{2}}}f(\theta',\psi')\sin\theta'\,d\theta'\,d\psi',
\]
où nous supposons que $f(\theta',\psi')$ représente une fonction continue, et que $\cos\gamma$ a pour expression
\[
\cos\gamma=\cos\theta\cos\theta'+\sin\theta\sin\theta'\cos(\psi'-\psi).
\]

$\mathrm{I}$ est une fonction de $r$, $\theta$ et $\psi$. Nous allons développer cette fonction suivant les puissances croissantes de $r$, comme nous l'avons fait pour l'intégrale de Poisson; mais, auparavant, il nous faut faire quelques remarques sur le développement de l'expression
\[
\frac{1}{\sqrt{1-2r\cos\gamma+r^2}}.
\]

Cette fonction peut être développée suivant les puissances croissantes de $r$. Ce développement est convergent pour $r<1$; on a en effet
\[
1-2r\cos\gamma+r^2=(1-re^{\gamma i})(1-re^{-\gamma i}).
\]

Chacune des expressions
\[
\frac{1}{\sqrt{1-re^{\gamma i}}}\qquad \text{et}\qquad \frac{1}{\sqrt{1-re^{-\gamma i}}}
\]
peut être développée suivant les puissances de $r$, pour $r<1$. On a ainsi, d'après la formule du binôme,
\[
\begin{aligned}
(1-re^{\gamma i})^{-\frac{1}{2}}&=1+\frac{1}{2}re^{i\gamma}+\frac{1.3}{2.4}r^2e^{2i\gamma}+\ldots,\\
(1-re^{-\gamma i})^{-\frac{1}{2}}&=1+\frac{1}{2}re^{-i\gamma}+\frac{1.3}{2.4}r^2e^{-2i\gamma}+\ldots,
\end{aligned}
\]
\Folio{261}%
et, par suite, en posant
\[
\frac{1}{\sqrt{1-2r\cos\gamma+r^2}}=\mathrm{P}_0+\mathrm{P}_1r+\ldots+\mathrm{P}_nr^n+\ldots,
\]
on aura
\[
\begin{aligned}
\mathrm{P}_n={}&\frac{1.3\ldots(2n-1)}{2.4\ldots 2n}e^{ni\gamma}
+\frac{1}{2}.\frac{1.3\ldots(2n-3)}{2.4\ldots(2n-2)}e^{(n-2)i\gamma}\\
&+\frac{1.3}{2.4}.\frac{1.3\ldots(2n-5)}{2.4\ldots(2n-4)}e^{(n-4)i\gamma}
+\ldots+\frac{1.3\ldots(2n-1)}{2.4\ldots 2n}e^{-ni\gamma}.
\end{aligned}
\]

On voit que $\mathrm{P}_n$, qui est nécessairement réel, sera un polynôme de degré $n$ en $\cos\gamma$; aussi le désignerons-nous par $\mathrm{P}_n(\cos\gamma)$. D'après la forme précédente, $\mathrm{P}_n(\cos\gamma)$ atteint sa plus grande valeur pour $\gamma=0$; or, pour $\cos\gamma=1$, on a $\mathrm{P}_n=1$, comme le montre le développement de
\[
\frac{1}{\sqrt{1-2r+r^2}}=\frac{1}{1-r}.
\]

Nous avons donc l'inégalité suivante, dont nous aurons à faire usage dans un moment,
\[
|\mathrm{P}_n(\cos\gamma)|\leqq1.
\]

Ceci posé, du développement valable, pour $r<1$,
\[
\frac{1}{\sqrt{1-2r\cos\gamma+r^2}}=\mathrm{P}_0+\mathrm{P}_1(\cos\gamma).r+\ldots+\mathrm{P}_n(\cos\gamma).r^n+\ldots,
\]
nous déduisons, en dérivant par rapport à $r$,
\[
\frac{\cos\gamma-r}{(1-2r\cos\gamma+r^2)^{\frac{3}{2}}}
=\mathrm{P}_1(\cos\gamma)+\ldots+n\mathrm{P}_n(\cos\gamma).r^{n-1}+\ldots,
\]
et, par suite,
\[
\frac{1-r^2}{(1-2r\cos\gamma+r^2)^{\frac{3}{2}}}
=\mathrm{P}_0+3\mathrm{P}_1(\cos\gamma).r+\ldots+(2n+1)\mathrm{P}_n(\cos\gamma).r^n+\ldots,
\]
et cette série peut être considérée comme une série en $\theta'$ et $\psi'$ uniformément convergente. Par suite, en substituant dans l'intégrale $\mathrm{I}$, il vient
\[
\mathrm{I}=\sum_{n=0}^{n=\infty}\frac{2n+1}{4\pi}r^n\int_0^\pi\int_0^{2\pi}
\mathrm{P}_n(\cos\gamma).f(\theta',\psi')\sin\theta'\,d\theta'\,d\psi',
\]
\Folio{262}%
développement dans lequel le coefficient de $r^n$ est une fonction entière et de degré $n$ en $\cos\theta$, $\sin\theta\cos\psi$ et $\sin\theta\sin\psi$. Désignant par $(2n+1)\mathrm{Y}_n$ ce coefficient, nous écrirons
\[
\mathrm{I}=\sum_{n=0}^{n=\infty}(2n+1).\mathrm{Y}_n.r^n,
\]
et l'on a, d'après ce que nous venons de dire relativement à $|\mathrm{P}_n(\cos\gamma)|$,
\[
|\mathrm{Y}_n|<g,
\]
en désignant par $g$ une limite supérieure de $|f(\theta',\psi')|$.

\Para{27.} Après ces préliminaires, nous avons peu de choses à faire pour démontrer qu'une fonction $f(\theta,\psi)$, continue sur la sphère de rayon \emph{un}, peut être représentée, avec l'approximation $\varepsilon$, par une suite limitée
\[
\mathrm{Y}_0+\mathrm{Y}_1+\ldots+\mathrm{Y}_m,
\]
où l'on désigne d'une manière générale par $\mathrm{Y}_m$ un polynôme de degré $m$ en $\cos\theta$, $\sin\theta\cos\psi$ et $\sin\theta\sin\psi$. On a en effet le développement
\[
\mathrm{I}(r,\theta,\psi)=\sum_{n=0}^{n=\infty}(2n+1)\mathrm{Y}_nr^n.
\]

En se reportant à l'étude que nous avons faite (\emph{loc. cit.}) de l'intégrale $\mathrm{I}$, on verra, comme pour le cas d'une fonction d'une seule variable, que l'on peut choisir $r_1<1$, tel que la série
\[
\sum_{n=0}^{n=\infty}(2n+1)\mathrm{Y}_n r_1^n
\]
diffère de $f(\theta,\psi)$, quels que soient $\theta$ et $\psi$, de moins de $\varepsilon$. D'autre part, la série précédente est uniformément convergente, puisque $|\mathrm{Y}_n|<g$ et que la série
\[
\sum_{n=0}^{n=\infty}(2n+1)r_1^n
\]
est convergente. En prenant donc un nombre suffisamment grand $m$
\Folio{263}%
de termes pour que le reste de cette dernière série soit moindre que $\varepsilon$, nous aurons la suite finie
\[
\sum_{n=0}^{n=m}(2n+1)\mathrm{Y}_n r_1^n,
\]
qui différera de $f(\theta,\psi)$ de moins de $2\varepsilon$. Le théorème est donc démontré.

Les conséquences sont évidemment les mêmes que plus haut. Si la fonction $f(\theta,\psi)$, au lieu d'être déterminée sur toute la sphère de rayon \emph{un}, n'est déterminée que sur une partie, on complétera cette détermination sur le reste de la sphère d'une manière arbitraire, en respectant seulement la continuité, et la conclusion relative à la représentation approchée de la fonction subsistera.

De la même manière, en développant $\cos\theta$, $\sin\theta\cos\psi$ et $\sin\theta\sin\psi$, suivant les puissances de $\theta$ et $\psi$, nous aurons une représentation approchée (à moins de $\varepsilon$) de la fonction à l'aide d'un polynôme en $\theta$ et $\psi$. D'où nous conclurons enfin le théorème suivant :

\emph{Toute fonction $f(x,y)$ des deux variables réelles $x$ et $y$, continue dans une aire $\mathrm{A}$, peut être développée en une série
\[
f_0(x,y)+f_1(x,y)+\ldots+f_n(x,y)+\ldots,
\]
les termes de cette série étant des polynômes en $x$ et $y$.}

\ornament

\clearpage
\Unit{c10}
\Folio{264}%
\ChapHead{CHAPITRE X.}{SÉRIES MULTIPLES.}

\Unit{10.I}
\begin{headc}
\textbf{I. --- Généralités sur les séries multiples. Théorème de Cauchy.}
\end{headc}

\Para{1.} Les développements en séries que nous avons considérés dans les deux Chapitres précédents étaient des séries \emph{simples}, c'est-à-dire que les termes dépendaient d'un seul nombre entier. On a souvent à considérer, en Analyse, des séries \emph{multiples} dont le terme général dépend de plusieurs nombres entiers~; ceux-ci peuvent d'ailleurs être arbitraires ou satisfaire à certaines relations. Sans nous arrêter longtemps sur ce sujet, nous ferons sur les séries à double entrée quelques remarques générales, qui s'étendront d'elles-mêmes aux séries d'un degré quelconque de multiplicité.

Une série double, ou à double entrée, aura son terme général $u_{m,n}$ dépendant de deux entiers $m$ et $n$ positifs ou négatifs. On peut imaginer les points $(m,n)$ marqués sur un plan, en les rapportant à deux axes de coordonnées~; à chaque point $(m,n)$ on associera le terme correspondant $u_{m,n}$. Nous dirons qu'une série à double entrée est convergente lorsque la somme des termes, correspondant aux points enveloppés par une courbe de forme quelconque, tend vers une limite déterminée, quand cette courbe s'étend à l'infini dans tous les sens, en suivant une loi arbitraire.

Quelques remarques sont immédiates. Tout d'abord, si une série à termes positifs est convergente pour une première suite de courbes, s'étendant à l'infini dans tous les sens suivant une certaine loi, elle l'est aussi pour toute autre suite de courbes, et la limite est la même. On peut toujours, en effet, imaginer qu'une
\Folio{265}%
courbe de la seconde suite soit comprise entre deux courbes de la première, et la remarque est évidente. En second lieu, étant donnée une série à double entrée, à termes positifs ou négatifs, lorsque la série que l'on obtient, en remplaçant chaque terme par sa valeur absolue, est convergente, la série proposée est aussi convergente~; la démonstration est la même que dans le cas des séries simples. Enfin, si les termes d'une série à double entrée sont imaginaires, la série sera certainement convergente quand la série des modules de ses termes sera convergente.

\Para{2.} Il est clair qu'on ne peut songer à indiquer une règle générale pour décider de la convergence des séries doubles. Le théorème suivant, généralisation immédiate du théorème de Cauchy étudié précédemment (Chap.~I, \S~17), sera souvent d'une application facile. Soit $f(x,y)$ une fonction toujours positive~; on suppose que, pour les valeurs de $x$ et $y$, correspondant à tout point extérieur à une courbe fermée $\mathrm{C}$, la fonction $f$ diminue quand la valeur absolue de $x$ et la valeur absolue de $y$ augmentent, et qu'enfin elle tend vers zéro quand les valeurs absolues de $x$ ou de $y$ grandissent indéfiniment. Dans ces conditions, \emph{la série à double entrée dont le terme général est}
\[
f(m,n)
\]
\emph{sera convergente ou divergente} [quand on donnera à $m$ et $n$ toutes les valeurs entières possibles, le point $(m,n)$ étant seulement extérieur à la courbe $\mathrm{C}$], \emph{suivant que l'intégrale double}
\[
\tag{1}
\iint f(x,y)\,dx\,dy,
\]
\emph{étendue à la portion du plan extérieur à $\mathrm{C}$, aura ou non un sens.}

Pour l'établir, nous n'avons qu'à considérer l'intégrale précédente comme un volume $\mathrm{V}$ limité par la surface $z=f(x,y)$, le plan $xy$, et le cylindre ayant $\mathrm{C}$ pour section droite~; de même la série
\[
\tag{2}
\sum_{m,n}f(m,n)
\]
\Folio{266}%
peut être regardée comme représentant une somme de volumes de parallélépipèdes rectangles ayant pour base un carré de côté égal à l'unité et pour hauteur $f(m,n)$. Si, à chaque carré dans le plan, l'on fait correspondre celui de ses sommets $(m,n)$ pour lequel $x$ et $y$ ont à la fois la plus grande valeur absolue, la somme (2) ainsi effectuée sera une somme de parallélépipèdes intérieurs au volume $\mathrm{V}$~; la série (2) sera donc convergente, quand l'intégrale (1) aura un sens. Au contraire, si, à chaque carré, on fait correspondre celui de ses sommets $(m,n)$, pour lequel $x$ et $y$ ont à la fois leur moindre valeur absolue, la somme (2) sera une somme de parallélépipèdes extérieurs au volume $\mathrm{V}$ et, par suite, la série (2) divergera si l'intégrale (1) est infinie.

\Para{3.} Prenons comme exemple la série de terme général
\[
\frac{1}{(m^2+n^2)^\mu}\qquad(\mu>0),
\]
$m$ et $n$ recevant toutes les valeurs entières, sauf $m=n=0$.

Nous pouvons appliquer le théorème de Cauchy~: il faut étudier l'intégrale double
\[
\iint\frac{dx\,dy}{(x^2+y^2)^\mu},
\]
quand on l'étend à tout le plan, sauf à une région, de forme d'ailleurs quelconque, comprenant l'origine. En prenant les coordonnées polaires $\rho$ et $\theta$, cette intégrale devient
\[
\iint\frac{d\rho\,d\theta}{\rho^{2\mu-1}}.
\]

Cette intégrale restera finie, $\rho$ croissant indéfiniment, si
\[
2\mu-1>1\qquad\text{ou}\qquad\mu>1.
\]

Ainsi la série double de terme général $\dfrac{1}{(m^2+n^2)^\mu}$ sera convergente si $\mu>1$.

D'une manière plus générale, soit
\[
ax^2+2bxy+cy^2
\]
une forme quadratique définie et positive, c'est-à-dire où $b^2-ac<0$
\Folio{267}%
et $a>0$~; considérons la série de terme général
\[
\frac{1}{(am^2+2bmn+cn^2)^\mu}\qquad\mu>0,
\]
en donnant toujours à $m$ et $n$ toutes les valeurs entières possibles, sauf $m=n=0$.

Ce cas se ramène immédiatement au précédent, car le quotient positif
\[
\frac{am^2+2bmn+cn^2}{m^2+n^2},
\]
quels que soient les entiers $m$ et $n$, reste toujours compris entre deux limites déterminées différentes de zéro. Ainsi, $k$ étant un nombre fixe, on a
\[
am^2+2bmn+cn^2>k(m^2+n^2),
\]
et, par suite la série proposée aura ses termes moindres que la série de terme général
\[
\frac{1}{k^\mu(m^2+n^2)^\mu}
\]
et sera donc convergente si $\mu$ est supérieur à l'unité.

\Para{4.} On peut facilement généraliser le théorème de Cauchy. Si la fonction $f(x,y,z)$ est toujours positive et que, pour tout point $x,y,z$ extérieur à une surface fermée $\mathrm{S}$, cette fonction diminue quand la valeur absolue de $x$, de $y$ ou de $z$ va en augmentant, et qu'enfin elle tende vers zéro quand les valeurs absolues de $x$, $y$ ou $z$ grandissent indéfiniment, la série triple
\[
\sum_{m,n,p} f(m,n,p),
\]
étendue à toutes les valeurs entières, positives ou négatives, de $m$, $n$ et $p$, extérieures à la surface $\mathrm{S}$, convergera ou divergera suivant que l'intégrale triple
\[
\iiint f(x,y,z)\,dx\,dy\,dz,
\]
étendue à tout l'espace, moins le volume limité par $\mathrm{S}$, aura ou non un sens.

\Folio{268}%
En particulier, la série triple de terme général
\[
\frac{1}{(m^2+n^2+p^2)^\mu}\qquad(\text{en laissant de côté}\ m=n=p=0)
\]
sera convergente si
\[
2\mu>3,
\]
comme on le voit en transformant l'intégrale correspondante par l'emploi des coordonnées polaires.

D'une manière plus générale, si $\varphi(x,y,z)$ désigne une forme quadratique ternaire, toujours positive (sauf pour $x=y=z=0$, système pour lequel elle s'annule), la série de terme général
\[
\frac{1}{[\varphi(m,n,p)]^\mu}
\]
sera convergente si $\mu$ est supérieur à $\dfrac{3}{2}$.

On peut enfin, d'une manière tout à fait générale, considérer une série d'ordre $p$. La série de terme général
\[
\frac{1}{(m_1^2+m_2^2+\ldots+m_p^2)^\mu},
\]
où l'on exclut seulement $m_1=m_2=\ldots=m_p=0$, sera convergente si
\[
2\mu>p.
\]

En effet, d'après le théorème de Cauchy, il faut étudier l'intégrale multiple
\[
\int\frac{dx_1\,dx_2\ldots dx_p}{(x_1^2+x_2^2+\ldots+x_p^2)^\mu}
\]
quand le champ d'intégration grandit indéfiniment dans tous les sens. Or, si l'on pose
\[
\begin{aligned}
x_1&=\rho\sin\theta_{p-1}\sin\theta_{p-2}\ldots\sin\theta_2\cos\theta_1,\\
x_2&=\rho\sin\theta_{p-1}\sin\theta_{p-2}\ldots\sin\theta_2\sin\theta_1,\\
x_3&=\rho\sin\theta_{p-1}\ldots\sin\theta_3\cos\theta_2,\\
&\hbox to 13em{\dotfill},\\
x_p&=\rho\cos\theta_{p-1},
\end{aligned}
\]
qui donne une transformation en coordonnées polaires dans l'espace à $p$ dimensions $(x_1,x_2,\ldots,x_p)$, on voit que $dx_1\,dx_2\ldots dx_p$,
\Folio{269}%
après la transformation, aura en facteur $\rho^{p-1}$~; or
\[
x_1^2+x_2^2+\ldots+x_p^2=\rho^2;
\]
la partie de l'élément relative à $\rho$ sera donc $\dfrac{d\rho}{\rho^{2\mu-p+1}}$.

L'intégrale, pour $\rho$ infini, restera donc finie si
\[
2\mu-p+1>1\qquad\text{ou}\qquad 2\mu>p.
\]

On en conclura que, dans les mêmes conditions, la forme quadratique $f(x_1,x_2,\ldots,x_p)$ étant définie et positive, la série multiple de terme général
\[
\frac{1}{[f(m_1,m_2,\ldots,m_p)]^\mu}
\]
sera convergente.

\Para{5.} Le résultat précédent peut être généralisé de la manière suivante, que j'emprunte au \emph{Cours d'Analyse} de M.~Jordan (t.~I\textsuperscript{er}, p.~163). Soit
\[
\mathrm{F}(x_1,x_2,\ldots,x_p)
\]
un polynôme de degré $2n$ en $x_1,x_2,\ldots,x_p$~; on suppose que l'ensemble des termes homogènes de degré $2n$ dans ce polynôme ne puisse s'annuler que pour $x_1=x_2=\ldots=x_p=0$.

Remarquons d'abord que, dans ces conditions, l'équation
\[
\tag{3}
\mathrm{F}(m_1,m_2,\ldots,m_p)=0,
\]
où les $m$ représentent des nombres entiers, n'aura qu'un nombre limité de solutions, car, d'après l'hypothèse faite sur les termes du plus haut degré, les valeurs de $x_1,x_2,\ldots,x_p$ satisfaisant à l'équation
\[
\mathrm{F}(x_1,x_2,\ldots,x_p)=0
\]
doivent rester finies.

Ceci posé, considérons la série multiple
\[
\sum\frac{1}{[\mathrm{F}(m_1,m_2,\ldots,m_p)]^\mu},
\]
étendue à toutes les valeurs entières, positives ou négatives, de $m_1,m_2,\ldots,m_p$, sauf, s'il en existe, aux systèmes de valeurs en
\Folio{270}%
nombre limité satisfaisant à l'équation (3). Le rapport
\[
\frac{\mathrm{F}(m_1,m_2,\ldots,m_p)}{(m_1^2+m_2^2+\ldots+m_p^2)^n}
\]
restera manifestement entre deux limites déterminées, quelles que soient les valeurs entières de $m_1,m_2,\ldots,m_p$, sauf
\[
m_1=m_2=\ldots=m_p=0.
\]

Donc, en désignant par $k$ une constante convenable, les valeurs absolues des termes de la série sont moindres que les termes de la série suivante
\[
\sum\frac{1}{k^\mu(m_1^2+m_2^2+\ldots+m_p^2)^{n\mu}}.
\]

\emph{Elle sera donc convergente si}
\[
2n\mu>p,
\]
et cette règle sera d'une application facile.

\Unit{10.II}
\begin{headc}
\textbf{II. --- Quelques applications}
\end{headc}

\Para{6.} Un exemple très général de série multiple nous est fourni par le développement en série trigonométrique d'une fonction de deux variables. Soit $f(x,y)$ une fonction continue des deux variables $x$ et $y$ et telle que
\[
f(x+2\pi,y)=f(x,y),\qquad f(x,y+2\pi)=f(x,y).
\]

On peut développer cette fonction en une série double trigonométrique. Pour éviter toute discussion, nous supposerons que la fonction ait des dérivées partielles des quatre premiers ordres elles-mêmes continues et périodiques. En considérant $f$ comme fonction de $x$, nous aurons le développement
\[
f(x,y)=\frac{a_0}{2}+\sum_{m=1}^{m=\infty}(a_m\cos mx+b_m\sin mx);
\]
dans lequel
\[
a_m=\frac{1}{\pi}\int_0^{2\pi} f(x,y)\cos mx\,dx,\qquad b_m=\frac{1}{\pi}\int_0^{2\pi} f(x,y)\sin mx\,dx.
\]

\Folio{271}%
$a_m$ et $b_m$ sont des fonctions continues de $y$, admettant la période $2\pi$~: elles pourront être développées en séries trigonométriques, et l'on aura
\[
a_m=\frac{\alpha_{0,m}}{2}+\sum_{n=1}^{n=\infty}(\alpha_{n,m}\cos ny+\beta_{n,m}\sin ny),
\]
où
\[
\begin{aligned}
\alpha_{n,m}&=\frac{1}{\pi}\int_0^{2\pi}a_m\cos ny\,dy=\frac{1}{\pi^2}\int_0^{2\pi}\int_0^{2\pi}f(x,y)\cos mx\cos ny\,dx\,dy,\\
\beta_{n,m}&=\frac{1}{\pi}\int_0^{2\pi}a_m\sin ny\,dy=\frac{1}{\pi^2}\int_0^{2\pi}\int_0^{2\pi}f(x,y)\cos mx\sin ny\,dx\,dy.
\end{aligned}
\]

On développpera\Sic{p271a} de la même manière $b_m$ en série trigonométrique avec les coefficients $\alpha'_{n,m}$ et $\beta'_{n,m}$.

Nous obtenons donc une série double trigonométrique, mais les termes sont groupés d'une manière déterminée. Peut-on les disposer d'une manière quelconque? Pour s'assurer que l'ordre des termes est arbitraire, sous les hypothèses faites, nous n'avons qu'à chercher l'ordre de $\alpha_{n,m}$ et $\beta_{n,m}$ par rapport à $n$ et à $m$. Or, en intégrant successivement par parties, et tenant compte de la périodicité de $f$ et de ses dérivées, on a
\[
\alpha_{n,m}=\frac{1}{m^2n^2\pi^2}\int_0^{2\pi}\int_0^{2\pi}\frac{\partial^4f}{\partial x^2\,\partial y^2}\cos mx\cos ny\,dx\,dy,
\]
et on a une expression analogue pour $\beta_{n,m}$, $\alpha'_{n,m}$, $\beta'_{n,m}$. Les coefficients de
\[
\cos mx\cos ny,\quad\cos mx\sin ny,\quad\sin mx\cos ny,\quad\sin mx\sin ny,
\]
sont donc de l'ordre de $\dfrac{1}{m^2n^2}$ (pour $n=0$, $\dfrac{1}{m^2n^2}$ est à remplacer par $\dfrac{1}{m^2}$). Or la série double de terme général $\dfrac{1}{m^2n^2}$ est évidemment convergente~; on aura donc, sous les conditions indiquées, le développement absolument et uniformément convergent
\[
\begin{aligned}
f(x,y)=\sum_{m=0}^{m=\infty}\sum_{n=0}^{n=\infty}(\,&\alpha_{n,m}\cos mx\cos ny+\beta_{n,m}\cos mx\sin ny\\
&+\alpha'_{n,m}\sin mx\cos ny+\beta'_{n,m}\sin mx\sin ny).
\end{aligned}
\]

\Folio{272}%
\Para{7.} Comme application particulière, je considère la série double
\[
\sum\sum\frac{1}{(z+m\omega+n\omega')^\mu}\qquad(\mu\ \text{entier positif});
\]
$z$ est une quantité imaginaire quelconque, ainsi que $\omega$ et $\omega'$~; le rapport $\dfrac{\omega'}{\omega}$ n'est pas réel. Les points représentés par les quantités imaginaires
\[
m\omega+n\omega'
\]
forment, dans le plan, les sommets d'un réseau de parallélogrammes qui couvre entièrement le plan~; nous supposerons que $z$ ne coïncide avec aucun de ces sommets. Nous allons montrer que la série précédente est convergente si $\mu$ est supérieur à \emph{deux}.

Soient
\[
z=x+iy,\qquad\omega=\alpha+i\beta,\qquad\omega'=\gamma+i\delta,\qquad(\alpha\delta-\beta\gamma\ne0).
\]

La série des modules des termes sera
\[
\sum\frac{1}{[(x+m\alpha+n\gamma)^2+(y+m\beta+n\delta)^2]^{\frac{\mu}{2}}}.
\]

Or, d'après le théorème du \S~5, cette série sera convergente si $\mu>2$. Ce théorème est, en effet, applicable~; car, dans le polynôme
\[
\mathrm{F}(m,n)=(x+m\alpha+n\gamma)^2+(y+m\beta+n\delta)^2,
\]
l'ensemble des termes du second degré
\[
(m\alpha+n\gamma)^2+(m\beta+n\delta)^2
\]
ne peut s'annuler que pour $m=n=0$.

La fonction $f(z)$ de la variable complexe $z$, définie par la série précédente,
\[
f(z)=\sum_{m=-\infty}^{m=+\infty}\sum_{n=-\infty}^{n=+\infty}\frac{1}{(z+m\omega+n\omega')^\mu}\qquad(\mu>2),
\]
joue, dans la théorie des fonctions elliptiques, un rôle très important~; elle ne change pas, en effet, quand on remplace $z$ par $z+\omega$ et par $z+\omega'$. Nous aurons l'occasion d'y revenir.

\Folio{273}%
\Para{8.} Ce sont des séries simples qui donnent le plus facilement des exemples de fonctions doublement périodiques, c'est-à-dire restant invariables quand on remplace la variable $x$ par $x+\omega$ et par $x+\omega'$. Soit, par exemple, la série
\[
\tag{4}
f(x)=\sum_{m=-\infty}^{m=+\infty}\frac{e^{x+m\omega}}{(1+e^{x+m\omega})^2}\qquad(\omega'=2\pi i)~:
\]
pour toute valeur de $x$, qui n'est pas de la forme
\[
x=-m\omega+(2n+1)\pi i\qquad(m\ \text{et}\ n\ \text{entiers}),
\]
cette série sera convergente~; on suppose que la partie réelle de $\omega$ n'est pas nulle.

On peut former des séries de deux variables $x$ et $y$ possédant quatre couples de périodes, et, quoiqu'elles présentent beaucoup moins d'intérêt que la précédente, je m'y arrêterai un moment\footnote{E.~\textsc{Picard}, \emph{Sur certaines expressions quadruplement périodiques} (\emph{Bulletin de la Société mathématique}, 1889.)}.

Soient $\alpha,\beta,\alpha',\beta'$ quatre quantités \emph{réelles} $(\alpha\beta'-\alpha'\beta\ne0)$~; formons la série à double entrée
\[
\tag{5}
\sum_{m=-\infty}^{m=+\infty}\sum_{n=-\infty}^{n=+\infty}\frac{e^{x+m\alpha+n\beta}}{(1+e^{x+m\alpha+n\beta})^2}\frac{e^{y+m\alpha'+n\beta'}}{(1+e^{y+m\alpha'+n\beta'})^2},
\]
et cherchons si elle est convergente. Posons
\[
u=e^x,\quad v=e^y,\quad a=e^\alpha,\quad b=e^\beta,\quad a'=e^{\alpha'},\quad b'=e^{\beta'};
\]
la série deviendra
\[
uv\sum\sum\frac{a^mb^n}{(ua^mb^n+1)^2}\,\frac{a'^mb'^n}{(va'^mb'^n+1)^2}.
\]

\emph{Je dis qu'elle est convergente pour toute valeur de $u$ et $v$, à l'exception des valeurs réelles et négatives.}

Considérons d'abord la série pour $u=v=1$. Nous avons
\[
\tag{6}
\sum\frac{a^mb^n}{(1+a^mb^n)^2}\,\frac{a'^mb'^n}{(1+a'^mb'^n)^2};
\]
c'est une série à termes positifs~; montrons qu'elle est convergente.

\Folio{274}%
Je considère le quotient
\[
\frac{e^x}{(1+e^x)^2};
\]
cette expression ne change pas quand on change $x$ en $-x$~; on a donc, $x$ étant positif,
\[
\frac{e^x}{(1+e^x)^2}=\frac{e^{-x}}{(1+e^{-x})^2}<e^{-x}.
\]

Donc, pour $x$ de signe quelconque, nous pouvons écrire
\[
\frac{e^x}{(1+e^x)^2}<e^{-|x|},
\]
et par suite
\[
\frac{a^mb^n}{(1+a^mb^n)^2}\,\frac{a'^mb'^n}{(1+a'^mb'^n)^2}<e^{-|m\alpha+n\beta|-|m\alpha'+n\beta'|}.
\]

Mais, $x$ et $y$ désignant deux nombres positifs, on a
\[
e^{-x-y}<e^{-\sqrt{x^2+y^2}}.
\]

Comme, d'autre part, pour $x$ positif et suffisamment grand,
\[
e^{-x}<\frac{1}{x^\mu},
\]
$\mu$ étant un entier positif qui peut être pris arbitrairement, il en résulte que
\[
e^{-x-y}<\frac{1}{(x^2+y^2)^\mu};
\]
et, enfin, nous voyons que le terme général de notre série est moindre que
\[
\frac{1}{[(m\alpha+n\beta)^2+(m\alpha'+n\beta')^2]^\mu}.
\]

La série (6) sera donc une série convergente.

Donnons maintenant à $u$ et $v$ des valeurs quelconques pourvu qu'elles ne soient pas réelles et négatives~; en changeant $m$ en $-m$ et $n$ en $-n$, nous pouvons écrire le terme général de notre série
\Folio{275}%
sous la forme
\[
\frac{a^mb^n}{(1+a^mb^n)^2}\,\frac{a'^mb'^n}{(1+a'^mb'^n)^2}\left(\frac{1+a^mb^n}{u+a^mb^n}\right)^2\left(\frac{1+a'^mb'^n}{v+a'^mb'^n}\right)^2.
\]

Or le module du quotient $\dfrac{1+a^mb^n}{u+a^mb^n}$ représente le rapport des distances des points $1$ et $u$ au point $-a^mb^n$, c'est-à-dire à un point situé sur la partie négative de l'axe réel. Ce rapport restera donc compris entre deux limites finies~; il en sera de même pour $\dfrac{1+a'^mb'^n}{v+a'^mb'^n}$. Par suite, la série (5) sera absolument convergente, sauf pour les valeurs de $e^x$ et $e^y$ réelles et négatives, c'est-à-dire, en posant $x=x'+ix''$, $y=y'+iy''$, quand
\[
x''=(2k+1)\pi i\Sic{p275a},\qquad y''=(2k'+1)\pi i\Sic{p275a}\qquad(k\ \text{et}\ k'\ \text{entiers}).
\]

L'expression (5) ne change pas quand on remplace
\[
\begin{aligned}
x&\ \text{par}\ x+2\pi i,\\
y&\ \text{par}\ y+2\pi i,
\end{aligned}
\]
et, d'une part, simultanément,
\[
x\ \text{par}\ x+\alpha\quad\text{et}\quad y\ \text{par}\ y+\alpha';
\]
d'autre part,
\[
x\ \text{par}\ x+\beta\quad\text{et}\quad y\ \text{par}\ y+\beta'.
\]

C'est donc une \emph{expression} quadruplement périodique~; la présence des valeurs de $x$ et de $y$, pour lesquelles l'expression n'a aucun sens, ne nous permet pas de la regarder comme une \emph{fonction} de $x$ et $y$, dont on puisse suivre toujours d'une manière continue la valeur entre deux systèmes $(x_1,y_1)$ et $(x_2,y_2)$.

\Para{9.} L'expression précédente va nous fournir un exemple de développement en série trigonométrique~; changeons seulement un peu les notations. Je considère la série
\[
\begin{aligned}
\mathfrak{F}(x,y)=\sum_{m=-\infty}^{m=+\infty}\sum_{n=-\infty}^{n=+\infty}&\frac{e^{\alpha(x+m\omega)+\beta(y+n\omega')}}{[1+e^{\alpha(x+m\omega)+\beta(y+n\omega')}]^2}\\
&{}\times\frac{e^{\alpha'(x+m\omega)+\beta'(y+n\omega')}}{[1+e^{\alpha'(x+m\omega)+\beta'(y+n\omega')}]^2},
\end{aligned}
\]
$\omega$, $\omega'$, $\alpha$, $\alpha'$, $\beta$ et $\beta'$ étant toujours réels, et $\alpha\beta'-\alpha'\beta$ différent de
\Folio{276}%
zéro. Il est clair que cette expression ne diffère de celle que nous avons considérée plus haut qu'en ce qu'une substitution linéaire a été effectuée sur les variables. Le Tableau des périodes est, pour l'expression précédente,
\[
\begin{array}{|c|c|}
\hline x&y\\
\hline \omega&0\\
0&\omega'\\
\mathrm{G}i&\mathrm{G}'i\\
\mathrm{H}i&\mathrm{H}'i\\
\hline
\end{array}
\]

$\mathrm{G}$, $\mathrm{G}'$, $\mathrm{H}$ et $\mathrm{H}'$ sont définies par les deux systèmes d'équations
\[
\begin{aligned}
\alpha\mathrm{G}+\beta\mathrm{G}'&=2\pi,&\alpha\mathrm{H}+\beta\mathrm{H}'&=0;\\
\alpha'\mathrm{G}+\beta'\mathrm{G}'&=0,&\alpha'\mathrm{H}+\beta'\mathrm{H}'&=2\pi.
\end{aligned}
\]

L'expression n'a aucun sens pour les valeurs correspondant d'une part à
\[
\alpha x''+\beta y''=(2k+1)\pi,
\]
d'autre part à
\[
\alpha'x''+\beta'y''=(2h+1)\pi,
\]
en posant toujours
\[
x=x'+ix'',\qquad y=y'+iy''.
\]

La fonction $\mathfrak{F}(x,y)$ est donc déterminée, en particulier, pour toute valeur réelle de $x$ et $y$, et elle admet les périodes $\omega$ et $\omega'$. Nous pouvons donc la développer en série trigonométrique~; ce sont les coefficients de ce développement que nous allons chercher.

\Para{10.} Avant de prendre le cas de deux variables, je traiterai le cas d'une seule variable, c'est-à-dire du développement de $f(x)$ du \S~8,
\[
f(x)=\sum_{m=-\infty}^{m=+\infty}\frac{e^{x+m\omega}}{(1+e^{x+m\omega})^2},
\]
$\omega$ étant réel.

\Folio{277}%
La fonction $f(x)$ étant paire, nous aurons\footnote{Dans la théorie des séries trigonométriques, nous avons supposé la fonction $f(x)$ définie dans l'intervalle $(0,2\pi)$~; le développement en série procédait alors suivant les sinus et cosinus des multiples de $x$. Si la fonction $f(x)$ est définie dans l'intervalle $(0,\omega)$, le développement procédera suivant les sinus et cosinus de $\dfrac{2\pi x}{\omega}$, comme on le voit de suite en faisant le changement de variable
\[
x'=\frac{2\pi x}{\omega},
\]
qui transforme l'intervalle $(0,\omega)$ en l'intervalle $(0,2\pi)$.}
\[
f(x)=\sum\mathrm{A}_p\cos\frac{2p\pi x}{\omega}.
\]

Calculons les coefficients $\mathrm{A}_p$~: on aura
\[
\mathrm{A}_p=\frac{2}{\omega}\int_0^\omega\left[\sum_{m=-\infty}^{m=+\infty}\frac{e^{x+m\omega}}{(1+e^{x+m\omega})^2}\right]\cos\frac{2p\pi x}{\omega}\,dx,
\]
que l'on transforme de suite en
\[
\begin{aligned}
\mathrm{A}_p&=\frac{2}{\omega}\int_{-\infty}^{+\infty}\frac{e^x}{(1+e^x)^2}\cos\frac{2p\pi x}{\omega}\,dx\\
&=\frac{4}{\omega}\int_0^\infty\frac{e^x}{(1+e^x)^2}\cos\frac{2p\pi x}{\omega}\,dx.
\end{aligned}
\]

Il nous faut calculer l'intégrale précédente. En posant $\dfrac{2p\pi}{\omega}=a$, nous avons l'intégrale
\[
\int_0^\infty\frac{e^x}{(1+e^x)^2}\cos ax\,dx
\]
qui, en intégrant par parties, peut s'écrire
\[
\frac{1}{2}-a\int_0^\infty\frac{\sin ax}{(1+e^x)}\,dx;
\]
mais
\[
\frac{1}{1+e^x}=e^{-x}-e^{-2x}+\ldots+(-1)^{n-1}e^{-nx}+\frac{(-1)^ne^{-(n+1)x}}{1+e^{-x}};
\]
donc
\[
\begin{aligned}
\int_0^\infty\frac{\sin ax\,dx}{1+e^x}={}&\frac{a}{1+a^2}-\frac{a}{2^2+a^2}+\ldots\\
&+(-1)^{n-1}\frac{a}{n^2+a^2}+(-1)^n\int_0^\infty\frac{e^{-(n+1)x}}{1+e^{-x}}\sin ax\,dx,
\end{aligned}
\]
\Folio{278}%
si l'on remarque que
\[
\int_0^\infty\sin ax\,e^{-nx}\,dx=\frac{a}{n^2+a^2}.
\]

Or il est aisé de voir que le reste
\[
\int_0^\infty\frac{e^{-(n+1)x}}{1+e^{-x}}\sin ax\,dx
\]
tend vers zéro, quand $n$ augmente indéfiniment. La valeur absolue de cette intégrale est moindre en effet que
\[
\int_0^\infty e^{-(n+1)x}\,dx=\frac{1}{n+1}.
\]

On aura, par conséquent,
\[
\int_0^\infty\frac{e^x}{(1+e^x)^2}\cos ax\,dx=\frac{1}{2}+\sum_{n=1}^{n=\infty}(-1)^n\frac{a^2}{n^2+a^2}.
\]

Or on a l'identité
\[
\frac{1}{2}+\sum_{n=1}^{n=\infty}\frac{(-1)^n a^2}{n^2+a^2}=\frac{\pi ai}{2\sin\pi ai}\qquad(i=\sqrt{-1})\quad\mbox{\footnotemark};
\]
\footnotetext{Cette formule résulte du développement
\[
\frac{1}{\sin z}=\frac{1}{z}+2z\sum_{m=1}^{m=\infty}\frac{(-1)^m}{z^2-m^2\pi^2}.
\]
(\emph{Voir}, par exemple, \textsc{Briot} et \textsc{Bouquet}, \emph{Fonctions elliptiques}, p.~284.)}

On en conclut
\[
\mathrm{A}_p=\frac{4\pi a}{\omega(e^{\pi a}-e^{-\pi a})}.
\]

Le développement cherché est, par suite,
\[
f(x)=\frac{2}{\omega}\Sic{p278a}+\frac{4\pi}{\omega}\sum_{p=1}^{p=\infty}\frac{a}{e^{\pi a}-e^{-\pi a}}\cos ax
\]
où l'on a
\[
a=\frac{2p\pi}{\omega}.
\]

\Folio{279}%
\Para{11.} Revenons maintenant à la fonction de deux variables $\mathfrak{F}(x,y)$, pour la développer en série trigonométrique. Cette fonction satisfaisant à la relation
\[
\mathfrak{F}(x,y)=\mathfrak{F}(-x,-y),
\]
son développement sera évidemment de la forme
\[
\sum\sum\mathrm{A}_{p,q}\cos\frac{2p\pi x}{\omega}\cos\frac{2q\pi y}{\omega'}+\mathrm{B}_{p,q}\sin\frac{2p\pi x}{\omega}\sin\frac{2q\pi y}{\omega'}.
\]

Calculons d'abord $\mathrm{A}_{p,q}$. On a
\[
\mathrm{A}_{p,q}=\frac{4}{\omega\omega'}\int_0^\omega\int_0^{\omega'}\mathfrak{F}(x,y)\cos\frac{2p\pi x}{\omega}\cos\frac{2q\pi y}{\omega'}\,dx\,dy
\]
qui se transforme de suite en
\[
\begin{aligned}
\mathrm{A}_{p,q}=\frac{4}{\omega\omega'}\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}&\frac{e^{\alpha x+\beta y}}{(1+e^{\alpha x+\beta y})^2}\frac{e^{\alpha'x+\beta'y}}{(1+e^{\alpha'x+\beta'y})^2}\\
&{}\times\cos\frac{2p\pi x}{\omega}\cos\frac{2q\pi y}{\omega'}\,dx\,dy.
\end{aligned}
\]

Posons
\[
\alpha x+\beta y=u,\qquad \alpha'x+\beta'y=v,
\]
d'où se tirent
\[
x=\lambda u+\mu v,\qquad y=\lambda'u+\mu'v.
\]
En posant
\[
\begin{aligned}
\lambda&=\frac{\beta}{\alpha\beta'-\alpha'\beta}\Sic{p279a},& \lambda'&=\frac{-\alpha'}{\alpha\beta'-\alpha'\beta},\\
\mu&=\frac{-\beta'}{\alpha\beta'-\alpha'\beta}\Sic{p279a},& \mu'&=\frac{\alpha}{\alpha\beta'-\alpha'\beta},
\end{aligned}
\]
on aura
\[
\begin{aligned}
\mathrm{A}_{p,q}={}&\frac{4(\lambda\mu'-\lambda'\mu)}{\omega\omega'}\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}\frac{e^u}{(1+e^u)^2}\,\frac{e^v}{(1+e^v)^2}\\
&{}\times\cos a(\lambda u+\mu v)\cos b(\lambda'u+\mu'v)\,du\,dv,
\end{aligned}
\]
où
\[
a=\frac{2p\pi}{\omega},\qquad b=\frac{2q\pi}{\omega'}.
\]

Remplaçons maintenant
\[
2\cos a(\lambda u+\mu v)\cos b(\lambda'u+\mu'v)
\]
par
\[
\begin{aligned}
&\cos(a\lambda+b\lambda')u\mathbin{.}\cos(a\mu+b\mu')v-\sin(a\lambda+b\lambda')u\sin(a\mu+b\mu')v\\
{}+{}&\cos(a\lambda-b\lambda')u\mathbin{.}\cos(a\mu-b\mu')v-\sin(a\lambda-b\lambda')u\sin(a\mu-b\mu')v.
\end{aligned}
\]

\Folio{280}%
La partie relative aux sinus disparaît dans l'intégration. Il reste une somme de deux intégrales doubles~; chacune d'elles est un produit de deux intégrales simples rentrant dans le type correspondant à une seule variable. Toute réduction faite, on a
\[
\mathrm{A}_{p,q}=\frac{8}{\omega\omega'(\alpha\beta'-\alpha'\beta)}\left[\frac{\mathrm{A}}{e^{\mathrm{A}}-e^{-\mathrm{A}}}\,\frac{\mathrm{B}}{e^{\mathrm{B}}-e^{-\mathrm{B}}}+\frac{\mathrm{A}'}{e^{\mathrm{A}'}-e^{-\mathrm{A}'}}\,\frac{\mathrm{B}'}{e^{\mathrm{B}'}-e^{-\mathrm{B}'}}\right],
\]
en posant
\[
\begin{aligned}
\mathrm{A}&=\frac{2\pi^2}{\alpha\beta'-\alpha'\beta}\left(\frac{p\beta'}{\omega}-\frac{q\alpha'}{\omega'}\right),& \mathrm{B}&=\frac{2\pi^2}{\alpha\beta'-\alpha'\beta}\left(-\frac{p\beta}{\omega}+\frac{q\alpha}{\omega'}\right),\\
\mathrm{A}'&=\frac{2\pi^2}{\alpha\beta'-\alpha'\beta}\left(\frac{p\beta'}{\omega}+\frac{q\alpha'}{\omega'}\right),& \mathrm{B}'&=\frac{2\pi^2}{\alpha\beta'-\alpha'\beta}\left(-\frac{p\beta}{\omega}-\frac{q\alpha}{\omega'}\right).
\end{aligned}
\]

Le second coefficient $\mathrm{B}_{p,q}$ s'obtient par un calcul tout semblable~: on a seulement, entre parenthèses, une différence au lieu d'une somme. On trouve ainsi
\[
\mathrm{B}_{p,q}=\frac{8}{\omega\omega'(\alpha\beta'-\alpha'\beta)}\left(-\frac{\mathrm{A}}{e^{\mathrm{A}}-e^{-\mathrm{A}}}\,\frac{\mathrm{B}}{e^{\mathrm{B}}-e^{-\mathrm{B}}}+\frac{\mathrm{A}'}{e^{\mathrm{A}'}-e^{-\mathrm{A}'}}\,\frac{\mathrm{B}'}{e^{\mathrm{B}'}-e^{-\mathrm{B}'}}\right).
\]

Tel est ce développement en série trigonométrique~: il présente, comme on voit, quelque analogie avec le développement en série trigonométrique de la fonction elliptique considérée plus haut et il peut être regardé comme en étant, à un certain point de vue, une extension au cas de deux variables.

\Unit{10.III}
\begin{headc}
\textbf{III. --- Exemple de séries multiples où les entiers ne sont pas arbitraires.}
\end{headc}

\Para{12.} Dans les séries multiples dont nous nous sommes occupé jusqu'ici, les nombres entiers, dont dépendait le terme général de la série, étaient arbitraires et prenaient toutes les valeurs entre $-\infty$ et $+\infty$. Il en sera souvent autrement~; je vais en indiquer un exemple\footnote{\emph{Voir} mon Mémoire~: \emph{Sur une classe de groupes discontinus de substitutions linéaires} (\emph{Acta math.}, t.~I).}. Partons de la forme quadratique ternaire
\[
u^2+v^2-w^2.
\]

\Folio{281}%
Je considère les substitutions à coefficients entiers
\[
\begin{aligned}
u&=\mathrm{M}_1\mathrm{U}+\mathrm{P}_1\mathrm{V}+\mathrm{R}_1\mathrm{W},\\
v&=\mathrm{M}_2\mathrm{U}+\mathrm{P}_2\mathrm{V}+\mathrm{R}_2\mathrm{W},\\
w&=\mathrm{M}_3\mathrm{U}+\mathrm{P}_3\mathrm{V}+\mathrm{R}_3\mathrm{W}
\end{aligned}
\]
qui transforment la forme en elle-même, c'est-à-dire telles que l'on ait identiquement
\[
u^2+v^2-w^2=\mathrm{U}^2+\mathrm{V}^2-\mathrm{W}^2;
\]
on aura les relations
\[
\tag{7}
\left\{\begin{aligned}
\mathrm{M}_1^2+\mathrm{M}_2^2-\mathrm{M}_3^2&=1,\\
\mathrm{P}_1^2+\mathrm{P}_2^2-\mathrm{P}_3^2&=1,\\
\mathrm{R}_1^2+\mathrm{R}_2^2-\mathrm{R}_3^2&=-1,\\
\mathrm{P}_1\mathrm{M}_1+\mathrm{P}_2\mathrm{M}_2-\mathrm{P}_3\mathrm{M}_3&=0,\\
\mathrm{M}_1\mathrm{R}_1+\mathrm{M}_2\mathrm{R}_2-\mathrm{M}_3\mathrm{R}_3&=0,\\
\mathrm{P}_1\mathrm{R}_1+\mathrm{P}_2\mathrm{R}_2-\mathrm{P}_3\mathrm{R}_3&=0.
\end{aligned}\right.
\]

Telles sont les équations auxquelles doivent satisfaire les neuf entiers $(\mathrm{M},\mathrm{P},\mathrm{R})$. En tenant compte de ces relations, les formules de substitution se résolvent immédiatement par rapport à $\mathrm{U}$, $\mathrm{V}$ et $\mathrm{W}$~; on trouve ainsi
\[
\begin{aligned}
\mathrm{U}&=\phantom{-}\mathrm{M}_1u+\mathrm{M}_2v-\mathrm{M}_3w,\\
\mathrm{V}&=\phantom{-}\mathrm{P}_1u+\mathrm{P}_2v-\mathrm{P}_3w,\\
\mathrm{W}&=-\mathrm{R}_1u-\mathrm{R}_2v+\mathrm{R}_3w,
\end{aligned}
\]
d'où l'on conclut que le système (7) est entièrement équivalent au suivant
\[
\tag{8}
\left\{\begin{aligned}
\mathrm{M}_1^2+\mathrm{P}_1^2-\mathrm{R}_1^2&=1,\\
\mathrm{M}_2^2+\mathrm{P}_2^2-\mathrm{R}_2^2&=1,\\
\mathrm{M}_3^2+\mathrm{P}_3^2-\mathrm{R}_3^2&=-1,\\
\mathrm{M}_1\mathrm{M}_2+\mathrm{P}_1\mathrm{P}_2-\mathrm{R}_1\mathrm{R}_2&=0,\\
\mathrm{M}_2\mathrm{M}_3+\mathrm{P}_2\mathrm{P}_3-\mathrm{R}_2\mathrm{R}_3&=0,\\
\mathrm{M}_3\mathrm{M}_1+\mathrm{P}_3\mathrm{P}_1-\mathrm{R}_3\mathrm{R}_1&=0.
\end{aligned}\right.
\]

Il y a une \emph{infinité} de nombres entiers $(\mathrm{M},\mathrm{P},\mathrm{R})$ satisfaisant aux équations (7) ou au système équivalent (8).

Cela posé, considérons l'\emph{ensemble des substitutions effectuées
\Folio{282}%
sur les variables $x$ et $y$}
\[
\tag{S}
\mathrm{X}=\frac{\mathrm{M}_1x+\mathrm{P}_1y+\mathrm{R}_1}{\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3},\qquad \mathrm{Y}=\frac{\mathrm{M}_2x+\mathrm{P}_2y+\mathrm{R}_2}{\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3}.
\]

Ces substitutions forment un \emph{groupe}~: par là on entend que deux substitutions de cette forme, faites successivement, donnent une nouvelle substitution rentrant dans le même type~; c'est là un point évident, puisque le produit de deux substitutions, qui transforment respectivement une forme en elle-même, sera une substitution jouissant nécessairement de la même propriété.

\emph{Nous allons montrer que le groupe des substitutions $\mathrm{S}$ est discontinu pour les points $(x,y)$ situés à l'intérieur du cercle}
\[
\tag{\ensuremath{\Gamma}}
x^2+y^2=1,
\]
c'est-à-dire qu'à chaque point $\mathrm{A}$ de l'intérieur de ce cercle ne correspond, par les substitutions du groupe, que le point $\mathrm{A}$ lui-même dans une aire suffisamment petite décrite autour de ce point.

\Para{13.} Remarquons d'abord que, de l'identité
\[
\mathrm{U}^2+\mathrm{V}^2-\mathrm{W}^2=u^2+v^2-w^2,
\]
on déduit de suite
\[
\mathrm{X}^2+\mathrm{Y}^2-1=\frac{1}{(\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3)^2}(x^2+y^2-1).
\]

Il en résulte que, si le point $(x,y)$ est à l'intérieur du cercle $\Gamma$, il en sera de même du point $(\mathrm{X},\mathrm{Y})$. Observons maintenant qu'il ne peut y avoir qu'un nombre \emph{fini} de substitutions du groupe pour lesquelles $|\mathrm{R}_3|$ soit moindre qu'une quantité donnée~; c'est ce qui résulte des équations (7) et (8). L'équation
\[
\mathrm{M}_3^2+\mathrm{P}_3^2=\mathrm{R}_3^2-1,
\]
par exemple, montre que les valeurs absolues de $\mathrm{M}_3$ et $\mathrm{P}_3$ sont limitées en fonction de $|\mathrm{R}_3|$, et les trois premières équations (7) apprennent successivement qu'il en est de même de $\mathrm{M}_1$, $\mathrm{P}_1$, $\mathrm{R}_1$ et $\mathrm{M}_2$, $\mathrm{P}_2$, $\mathrm{R}_2$.

Montrons encore, et c'est là le point essentiel, que, quand la
\Folio{283}%
valeur absolue de $\mathrm{R}_3$ grandit indéfiniment, le point $(x,y)$ restant à l'intérieur du cercle $\Gamma$, l'expression
\[
|\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3|
\]
\emph{grandit elle-même indéfiniment}. On a, en effet,
\[
\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3=\mathrm{R}_3\left(1+\frac{\mathrm{M}_3}{\mathrm{R}_3}x+\frac{\mathrm{P}_3}{\mathrm{R}_3}y\right),
\]
et, en posant
\[
\left|\frac{\mathrm{M}_3}{\mathrm{R}_3}\right|=\mu,\qquad \left|\frac{\mathrm{P}_3}{\mathrm{R}_3}\right|=\nu,\qquad |x|=x',\qquad |y|=y',
\]
on aura
\[
\left|1+\frac{\mathrm{M}_3}{\mathrm{R}_3}x+\frac{\mathrm{P}_3}{\mathrm{R}_3}y\right|>1-\mu x'-\nu y',
\]
le second membre étant positif, comme nous allons le montrer. Il peut, en effet, s'écrire
\[
\frac{1-(\mu x'+\nu y')^2}{1+\mu x'+\nu y'};
\]
or, puisque
\[
\mu^2+\nu^2\leqq 1,
\]
l'identité
\[
(\mu x'+\nu y')^2=(\mu^2+\nu^2)(x'^2+y'^2)-(\mu y'-\nu x')^2
\]
montre que
\[
(\mu x'+\nu y')^2<x'^2+y'^2.
\]

Il en résulte que
\[
\left|1+\frac{\mathrm{M}_3}{\mathrm{R}_3}x+\frac{\mathrm{P}_3}{\mathrm{R}_3}y\right|>\frac{1-x'^2-y'^2}{2};
\]
et de l'inégalité
\[
|\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3|>|\mathrm{R}_3|\frac{1-x^2-y^2}{2},
\]
se conclut de suite le résultat énoncé. $|\mathrm{R}_3|$ étant d'ailleurs au moins égal à l'unité, le dénominateur $\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3$ ne pourra s'annuler, et, par suite, la substitution
\[
\mathrm{X}=\frac{\mathrm{M}_1x+\mathrm{P}_1y+\mathrm{R}_1}{\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3},\qquad \mathrm{Y}=\frac{\mathrm{M}_2x+\mathrm{P}_2y+\mathrm{R}_2}{\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3}
\]
\Folio{284}%
donne toujours une valeur déterminée pour $\mathrm{X}$ et $\mathrm{Y}$, \emph{quand le point $(x,y)$ est à l'intérieur du cercle $\Gamma$}.

\Para{14.} Ces remarques faites, la discontinuité du groupe se démontre immédiatement. En effet, la relation
\[
1-\mathrm{X}^2-\mathrm{Y}^2=\frac{1}{(\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3)^2}(1-x^2-y^2)
\]
montre que
\[
1-\mathrm{X}^2-\mathrm{Y}^2<\frac{4}{\mathrm{R}_3^2(1-x^2-y^2)};
\]
donc, quand, dans la suite des substitutions, la valeur absolue de $\mathrm{R}_3$ augmente indéfiniment, le point $(\mathrm{X},\mathrm{Y})$ se rapproche indéfiniment de la circonférence $\Gamma$. Il en résulte que les points correspondants au point $(x,y)$ sont nécessairement distants de ce point d'une quantité finie~; donc, dans une région suffisamment petite autour du point $(x,y)$, il n'y a, en dehors de ce point lui-même, aucun point qui lui corresponde par les substitutions du groupe. \emph{Celui-ci est discontinu.}

\Para{15.} Le déterminant de la substitution
\[
\begin{vmatrix}
\mathrm{M}_1&\mathrm{P}_1&\mathrm{R}_1\\
\mathrm{M}_2&\mathrm{P}_2&\mathrm{R}_2\\
\mathrm{M}_3&\mathrm{P}_3&\mathrm{R}_3
\end{vmatrix}
\]
est nécessairement égal à $\pm1$. Nous allons, dans la suite, considérer uniquement les substitutions pour lesquelles ce déterminant est égal à $+1$~; elles forment un sous-groupe dans le groupe général étudié jusqu'ici.

Il sera utile de calculer le déterminant fonctionnel
\[
\frac{\mathrm{D}(\mathrm{X},\mathrm{Y})}{\mathrm{D}(x,y)}=\frac{\partial \mathrm{X}}{\partial x}\frac{\partial \mathrm{Y}}{\partial y}-\frac{\partial \mathrm{X}}{\partial y}\frac{\partial \mathrm{Y}}{\partial x}~:
\]
un calcul facile donne
\[
\frac{\mathrm{D}(\mathrm{X},\mathrm{Y})}{\mathrm{D}(x,y)}=\frac{1}{(\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3)^3}.
\]

\Folio{285}%
Ceci posé, nous allons établir que \emph{la série multiple}
\[
\sum\frac{1}{|\mathrm{M}_3x_0+\mathrm{P}_3y_0+\mathrm{R}_3|^3},
\]
\emph{étendue à toutes les substitutions du groupe, est convergente}, le point $(x_0,y_0)$ étant toujours à l'intérieur du cercle $\Gamma$.

Pour l'établir, supposons \emph{d'abord} le point $(x_0,y_0)$ tel que la substitution unité (c'est-à-dire $\mathrm{X}=x$, $\mathrm{Y}=y$) soit la seule qui le transforme en lui-même~: c'est ce qui arrive évidemment pour un point pris arbitrairement. Traçons autour du point $(x_0,y_0)$ une petite aire $\delta_0$~; les substitutions du groupe transformeront cette aire en une suite indéfinie $\delta_1,\delta_2,\ldots$. Si l'aire $\delta_0$ est assez petite, les aires $\delta$ seront toutes extérieures les unes aux autres et n'auront pas de parties communes~; c'est là une conséquence immédiate de la discontinuité du groupe, et de ce que le point $(x_0,y_0)$ et, par suite tous les points de $\delta_0$, ne peuvent être transformés en eux-mêmes que par la substitution unité. La somme des aires $\delta$ est évidemment finie, puisqu'elle est moindre que l'aire du cercle $\Gamma$~; or cette somme est
\[
\iint d\mathrm{X}\,d\mathrm{Y},
\]
étendue à toutes les aires $\delta$.

Mais l'intégrale
\[
\iint d\mathrm{X}\,d\mathrm{Y},
\]
étendue à une aire $\delta$ transformée de $\delta_0$ par la substitution $(\mathrm{S})$, peut s'écrire
\[
\iint\frac{dx\,dy}{|\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3|^3}
\]
étendue à $\delta_0$. La somme des aires $\delta$ peut donc se mettre sous la forme
\[
\iint\sum\frac{1}{|\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3|^3}\,dx\,dy,
\]
la somme $\sum$ étant étendue à toutes les substitutions du groupe et l'intégrale double à l'aire $\delta_0$. Celle-ci étant arbitraire, il est
\Folio{286}%
manifeste que l'intégrale précédente ne pourra avoir une valeur finie que si la série
\[
\sum\frac{1}{|\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3|^3}
\]
est convergente. Si l'on veut préciser davantage, on peut remarquer que, d'après ce qui a été dit plus haut,
\[
\frac{1}{|\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3|}=\frac{\mathrm{A}}{|\mathrm{R}_3|},
\]
$\mathrm{A}$ étant une quantité positive, dépendant de $x$ et $y$, mais restant, quand $(x,y)$ est à l'intérieur d'une aire n'ayant pas de point commun avec la circonférence $\Gamma$, comprise entre deux limites \emph{fixes}, positives et différentes de zéro. L'intégrale précédente s'écrit alors
\[
\sum\frac{1}{|\mathrm{R}_3|^3}\iint\mathrm{A}^3\,dx\,dy.
\]

Or, comme l'intégrale double est finie et différente de zéro, il faut que
\[
\sum\frac{1}{|\mathrm{R}_3|^3},
\]
étendue à toutes les substitutions du groupe, soit finie (on ne doit pas oublier que, dans l'évaluation de la somme précédente, plusieurs termes peuvent correspondre à la même valeur de $\mathrm{R}_3$). De la convergence de la série précédente, il résulte bien que la série
\[
\sum\frac{1}{|\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3|^3}
\]
converge pour tout point $(x,y)$ à l'intérieur du cercle $\Gamma$, non seulement pour une position arbitraire de ce point dans $\Gamma$, mais même quand il y aura plusieurs substitutions transformant ce point en lui-même.

\Para{16.} Le résultat précédent permet de former un grand nombre de séries multiples absolument convergentes et représentant des fonctions remarquables de $x$ et $y$. Soit $\mathrm{R}(x,y)$ une fonction rationnelle de $x$ et $y$ restant continue à l'intérieur du cercle $\Gamma$, sauf tout au plus en un nombre limité de points~; de plus, sur la
\Folio{287}%
circonférence même de ce cercle, on suppose essentiellement qu'elle reste finie. Telle serait, par exemple, la fonction
\[
\frac{1}{x^2+y^2}.
\]

Telle serait encore la fonction
\[
\frac{1}{a-x-y},
\]
$a$ étant une quantité positive supérieure à $\sqrt{2}$ (pour que la droite $a-x-y=0$ ne coupe pas le cercle $\Gamma$).

Formons alors la série
\[
\sum\mathrm{R}\left(\frac{\mathrm{M}_1x+\mathrm{P}_1y+\mathrm{R}_1}{\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3},\frac{\mathrm{M}_2x+\mathrm{P}_2y+\mathrm{R}_2}{\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3}\right)\frac{1}{(\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3)^3},
\]
la sommation étant étendue à toutes les substitutions du groupe. La fonction $\mathrm{R}$, par hypothèse, ne devient discontinue que pour un nombre limité de points~; considérons l'ensemble $\mathrm{E}$ des points qui leur correspondent par les substitutions du groupe.

Supposons que $x$ ne soit pas un point de cet ensemble~; la série précédente sera convergente, car la valeur absolue de
\[
\mathrm{R}\left(\frac{\mathrm{M}_1x+\mathrm{P}_1y+\mathrm{R}_1}{\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3},\frac{\mathrm{M}_2x+\mathrm{P}_2y+\mathrm{R}_2}{\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3}\right)
\]
restera toujours moindre qu'un nombre fixe~; et de ce que la série
\[
\sum\frac{1}{|\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3|^3}
\]
est convergente, on conclut de suite que la série proposée est convergente. Si $(x,y)$ coïncidait avec un point de l'ensemble $\mathrm{E}$, il y aurait un terme ou un nombre limité de termes qui deviendraient infinis dans la série, les autres formeraient une série convergente.

La série précédente représente une fonction $\mathrm{F}(x,y)$ jouissant d'une propriété remarquable. Supposons qu'on effectue sur $(x,y)$ une substitution du groupe
\[
\left(x,y,\frac{\mu_1x+\pi_1y+\rho_1}{\mu_3x+\pi_3y+\rho_3},\frac{\mu_2x+\pi_2y+\rho_2}{\mu_3x+\pi_3y+\rho_3}\right),
\]
\Folio{288}%
chaque terme de la nouvelle série devient égal à un terme de la première, multiplié par le dénominateur des formules de substitution élevé à la troisième puissance.

On a donc
\[
\mathrm{F}\left(\frac{\mu_1x+\pi_1y+\rho_1}{\mu_3x+\pi_3y+\rho_3},\frac{\mu_2x+\pi_2y+\rho_2}{\mu_3x+\pi_3y+\rho_3}\right)=(\mu_3x+\pi_3y+\rho_3)^3\mathrm{F}(x,y).
\]

Ces fonctions sont les analogues des fonctions d'une variable, appelées thétafuchsiennes par M.~Poincaré, et qui jouent un rôle si important dans sa théorie des fonctions fuchsiennes [\textsc{Poincaré}, \emph{Mémoire sur les fonctions fuchsiennes} (\emph{Acta mathematica}, t.~I)].

\clearpage
\Unit{c11}
\Folio{289}%
\PartHead{TROISIÈME PARTIE.}{APPLICATIONS GÉOMÉTRIQUES DU CALCUL INFINITÉSIMAL.}
\ChapHead{CHAPITRE XI.}{THÉORIE DES ENVELOPPES. --- SURFACES RÉGLÉES.\\CONGRUENCES ET COMPLEXES.}

\Unit{11.I}
\begin{headc}\textbf{I. --- Théorie des enveloppes. --- Surfaces développables.}\end{headc}

\Para{1.} Rappelons d'abord quelques formules relatives aux courbes gauches et aux surfaces. Nous avons vu que le carré de la différentielle d'un arc de courbe est donné par la formule
\[
ds^2=dx^2+dy^2+dz^2.
\]

Sur une courbe gauche, on peut fixer, arbitrairement d'ailleurs, un sens correspondant aux arcs croissants; la tangente menée en un point arbitraire $\mathrm{M}$ de la courbe dans le sens des arcs croissants est alors une demi-droite parfaitement déterminée. Nous désignerons toujours dans la suite par $\alpha$, $\beta$, $\gamma$ les cosinus des angles que fait cette direction avec les axes de coordonnées; dans ces conditions on aura
\[
\alpha=\frac{dx}{ds},\qquad \beta=\frac{dy}{ds},\qquad \gamma=\frac{dz}{ds}.
\]

Relativement aux surfaces, en désignant par $p$ et $q$ les dérivées
\Folio{290}%
partielles $\dfrac{\partial z}{\partial x}$ et $\dfrac{\partial z}{\partial y}$, l'équation du plan tangent en un point $(x,y,z)$ est
\[
\mathrm{Z}-z=p(\mathrm{X}-x)+q(\mathrm{Y}-y).
\]

Si, au lieu d'être définie par la valeur de $z$ en fonction de $x$ et $y$, la surface est donnée par les trois équations
\[
x=f(u,v),\qquad y=\varphi(u,v),\qquad z=\psi(u,v),
\]
$u$ et $v$ étant des paramètres arbitraires, l'équation du plan tangent sera
\[
(\mathrm{X}-x)\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}+(\mathrm{Y}-y)\frac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)}+(\mathrm{Z}-z)\frac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}=0,
\]
en posant, comme nous l'avons fait précédemment,
\[
\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}=\frac{\partial y}{\partial u}\frac{\partial z}{\partial v}-\frac{\partial y}{\partial v}\frac{\partial z}{\partial u}.
\]

Si le point considéré est un point simple de la surface, correspondant aux valeurs $u_0$ et $v_0$ de $u$ et $v$, on peut toujours supposer la représentation paramétrique telle que les trois déterminants fonctionnels qui figurent dans l'équation précédente ne s'annulent pas simultanément pour $u=u_0$, $v=v_0$; nous ferons toujours cette hypothèse dans la suite.

\Para{2.} Étant donnée une famille de courbes représentée par l'équation
\[
f(x,y,a)=0,
\]
où figure un paramètre arbitraire $a$, on sait que l'enveloppe de cette famille de courbes s'obtient en éliminant $a$ entre l'équation précédente et l'équation dérivée
\[
\frac{\partial f}{\partial a}=0.
\]

De plus l'enveloppe est tangente à chacune des enveloppées.

Pareillement étant donnée la famille de surfaces
\[
f(x,y,z,a)=0,\tag{1}
\]
l'enveloppe de cette surface, c'est-à-dire le lieu des intersections limites de chaque surface avec la surface infiniment voisine, s'obtient
\Folio{291}%
en éliminant $a$ entre cette équation et
\[
\frac{\partial f}{\partial a}=0.\tag{2}
\]

La courbe définie par les équations (1) et (2), qui est la limite de l'intersection de la surface (1) avec une surface infiniment voisine, s'appelle la \emph{caractéristique} de la surface. La surface enveloppe est le lieu des caractéristiques; chaque enveloppée est tangente à l'enveloppe en tous les points de la caractéristique correspondante. Nous nous contentons de rappeler ces propositions tout à fait élémentaires.

\Para{3.} Au lieu d'une famille de surfaces dépendant d'un seul paramètre arbitraire, considérons maintenant une famille de surfaces
\[
f(x,y,z,a,b)=0,\tag{3}
\]
dépendant de deux paramètres $a$ et $b$.

En donnant à ces paramètres, à partir de deux valeurs déterminées $a$ et $b$, des accroissements $\Delta a$ et $\Delta b$, nous aurons une surface voisine
\[
f(x,y,z,a+\Delta a,b+\Delta b)=0,
\]
qui coupera la première suivant une certaine courbe $\mathrm{C}$. Lorsque $\Delta a$ et $\Delta b$ tendront vers zéro, la position limite de la courbe $\mathrm{C}$ dépendra de la limite du rapport $\dfrac{\Delta b}{\Delta a}$. Pour préciser, considérons $b$ comme fonction de $a$, soit $b=\varphi(a)$; la courbe limite sera alors représentée par les équations (3) et
\[
\frac{\partial f}{\partial a}+\frac{\partial f}{\partial b}\varphi'(a)=0.\tag{4}
\]

Quelle que soit la fonction arbitraire $\varphi(a)$, les courbes définies par les équations (3) et (4) auront en commun les points définis, pour chaque système de valeurs de $a$ et $b$, par les équations
\[
\left\{\begin{aligned}{}&f(x,y,z,a,b)=0,\\&\frac{\partial f}{\partial a}=0,\\&\frac{\partial f}{\partial b}=0.\end{aligned}\right.\tag{5}
\]

\Folio{292}%
Nous supposons, ce qui est le cas général, que, pour des valeurs arbitraires de $a$ et $b$, ces trois équations déterminent des points isolés $(x,y,z)$. Les trois équations (5), par l'élimination de $a$ et $b$, définissent une surface $\mathrm{S}$ qui est dite \emph{l'enveloppe} de la famille de surfaces à \emph{deux} paramètres représentée par l'équation (3).

Prenons un point arbitraire $(x,y,z)$ sur la surface $\mathrm{S}$; pour cette valeur de $x,y,z$ les équations (5) admettront une solution commune en $a$ et $b$. \emph{La surface} (3) \emph{correspondant à ces valeurs de $a$ et $b$ et la surface $\mathrm{S}$ sont tangentes en $(x,y,z)$.} En effet, les coefficients $p$ et $q$ de l'équation du plan tangent à la surface (3) sont donnés par les équations
\[
\frac{\partial f}{\partial x}+p\frac{\partial f}{\partial z}=0,\qquad \frac{\partial f}{\partial y}+q\frac{\partial f}{\partial z}=0.
\]

Pour obtenir les coefficients $p$ et $q$ de l'équation du plan tangent à la surface $\mathrm{S}$, on peut imaginer qu'on ait tiré $a$ et $b$ en fonction de $x,y,z$ des deux dernières équations (5) et porté ces expressions dans la première; ce qui donnera
\[
\begin{aligned}\frac{\partial f}{\partial x}+p\frac{\partial f}{\partial z}+\frac{\partial f}{\partial a}\left(\frac{\partial a}{\partial x}+p\frac{\partial a}{\partial z}\right)+\frac{\partial f}{\partial b}\left(\frac{\partial b}{\partial x}+p\frac{\partial b}{\partial z}\right)&=0,\\\frac{\partial f}{\partial y}+q\frac{\partial f}{\partial z}+\frac{\partial f}{\partial a}\left(\frac{\partial a}{\partial y}+q\frac{\partial a}{\partial z}\right)+\frac{\partial f}{\partial b}\left(\frac{\partial b}{\partial y}+q\frac{\partial b}{\partial z}\right)&=0,\end{aligned}
\]
qui se réduisent aux précédentes puisque $\dfrac{\partial f}{\partial b}=\dfrac{\partial f}{\partial a}=0$. Le théorème est donc démontré.

Remarquons que l'équation du plan tangent à une surface dépendant, en général, de deux paramètres arbitraires, toute surface peut, au point de vue précédent, être regardée comme l'enveloppe de ses plans tangents.

\Para{4.} Considérons maintenant une famille de courbes gauches représentées par deux équations
\[
\left\{\begin{aligned}{}&f(x,y,z,a)=0,\\&\varphi(x,y,z,a)=0,\end{aligned}\right.\tag{C}
\]
qui renferment un paramètre arbitraire $a$. Cherchons si ces courbes gauches ont une enveloppe, c'est-à-dire s'il existe une courbe $\Gamma$ à
\Folio{293}%
laquelle les courbes $\mathrm{C}$ restent tangentes. S'il en est ainsi, on aura sur chaque courbe $\mathrm{C}$ un point de contact, et les coordonnées de ce point seront des fonctions de $a$. Désignons par la lettre $d$ les différentielles relatives à un déplacement sur la courbe $\mathrm{C}$. On aura
\[
\begin{aligned}\frac{\partial f}{\partial x}dx+\frac{\partial f}{\partial y}dy+\frac{\partial f}{\partial z}dz&=0,\\\frac{\partial\varphi}{\partial x}dx+\frac{\partial\varphi}{\partial y}dy+\frac{\partial\varphi}{\partial z}dz&=0.\end{aligned}
\]

Soit $\delta$ une différentielle relative à un déplacement sur la courbe $\Gamma$; nous aurons
\[
\begin{aligned}\frac{\partial f}{\partial x}\delta x+\frac{\partial f}{\partial y}\delta y+\frac{\partial f}{\partial z}\delta z+\frac{\partial f}{\partial a}\delta a&=0,\\\frac{\partial\varphi}{\partial x}\delta x+\frac{\partial\varphi}{\partial y}\delta y+\frac{\partial\varphi}{\partial z}\delta z+\frac{\partial f}{\partial a}\Sic{p293a}\delta a&=0.\end{aligned}
\]

Or les courbes $\mathrm{C}$ et $\Gamma$ étant tangentes, il faut que
\[
\frac{dx}{\delta x}=\frac{dy}{\delta y}=\frac{dz}{\delta z};
\]
nous en concluons
\[
\frac{\partial f}{\partial a}=0,\qquad \frac{\partial\varphi}{\partial a}=0.
\]

Ainsi, les trois fonctions $x,y,z$ de $a$, correspondant au point de contact, doivent vérifier les \emph{quatre} équations
\[
f(x,y,z,a)=0,\qquad \varphi(x,y,z,a)=0,\qquad \frac{\partial f}{\partial a}=0,\qquad \frac{\partial\varphi}{\partial a}=0.
\]

Ces quatre équations \emph{devront donc avoir une solution commune en $x,y,z$}, quel que soit $a$. Cette condition nécessaire est bien évidemment suffisante.

Dans certains cas, la famille de courbes pourra être donnée par les équations
\[
\begin{aligned}x&=f(t,\alpha),\\y&=\varphi(t,\alpha),\\z&=\psi(t,\alpha);\end{aligned}
\]
pour une valeur fixe donnée à $\alpha$, en faisant varier le paramètre $t$, on aura une courbe de la famille. La courbe enveloppe, si elle existe, sera déterminée par l'expression de $t$ en fonction de $\alpha$. Les
\Folio{294}%
deux directions
\[
\frac{\partial f}{\partial t}\delta t,\qquad \frac{\partial\varphi}{\partial t}\delta t,\qquad \frac{\partial\psi}{\partial t}\delta t
\]
et
\[
\frac{\partial f}{\partial t}\delta t+\frac{\partial f}{\partial\alpha}\delta\alpha,\qquad \frac{\partial\varphi}{\partial t}\delta t+\frac{\partial\varphi}{\partial\alpha}\delta\alpha,\qquad \frac{\partial\psi}{\partial t}\delta t+\frac{\partial\psi}{\partial\alpha}\delta\alpha
\]
devront coïncider. On devra donc avoir
\[
\frac{\dfrac{\partial f}{\partial t}}{\dfrac{\partial f}{\partial\alpha}}=\frac{\dfrac{\partial\varphi}{\partial t}}{\dfrac{\partial\varphi}{\partial\alpha}}=\frac{\dfrac{\partial\psi}{\partial t}}{\dfrac{\partial\psi}{\partial\alpha}}.
\]

Ces deux équations devront avoir une solution commune en $t$, quel que soit $\alpha$.

Une classe importante de courbes gauches, ayant une enveloppe, est celle des caractéristiques des surfaces dépendant d'un paramètre, dont nous avons parlé au \S~\textbf{2}; les quatre équations sont, en effet, dans ce cas,
\[
f(x,y,z,a)=0,\qquad \frac{\partial f}{\partial a}=0,\qquad \frac{\partial f}{\partial a}=0,\qquad \frac{\partial^2f}{\partial a^2}=0;
\]
elles se réduisent à trois,
\[
f=0,\qquad \frac{\partial f}{\partial a}=0,\qquad \frac{\partial^2f}{\partial^2a}=0.
\]

Les valeurs de $x,y,z$ en fonction de $a$, qu'on tire de ces trois équations, définissent la courbe à laquelle restent tangentes les caractéristiques.

\Para{5.} Un cas particulièrement intéressant est celui où la surface $f$ se réduit à un plan. Soit donc le plan mobile
\[
\mathrm{A}x+\mathrm{B}y+\mathrm{C}z+\mathrm{D}=0,
\]
où $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$ et $\mathrm{D}$ dépendent d'un paramètre $a$. La caractéristique de ce plan s'obtient en adjoignant à l'équation précédente l'équation
\[
\mathrm{A}'x+\mathrm{B}'y+\mathrm{C}'z+\mathrm{D}'=0,
\]
les accents étant relatifs aux dérivées par rapport à $a$. Cette caractéristique est une droite, et le lieu de ces droites est une surface
\Folio{295}%
réglée dont toutes les génératrices resteront tangentes à une courbe gauche. Celle-ci sera définie par les deux équations précédentes et la suivante
\[
\mathrm{A}''x+\mathrm{B}''y+\mathrm{C}''z+\mathrm{D}''=0.
\]

Ces trois équations définissent $x,y,z$ en fonction de $a$, et l'on a ainsi la courbe à laquelle toutes les droites considérées restent tangentes.

On appelle \emph{surface développable} toute surface enveloppe d'un plan mobile qui dépend d'un seul paramètre arbitraire. D'après ce qui précède, une surface développable est le lieu des tangentes à une certaine courbe gauche.

Réciproquement, le lieu des tangentes à toute courbe gauche est une surface développable; nous allons, en effet, prouver que, par chaque tangente à une courbe gauche $\Gamma$, on peut faire passer un plan
\[
\mathrm{A}(\mathrm{X}-x)+\mathrm{B}(\mathrm{Y}-y)+\mathrm{C}(\mathrm{Z}-z)=0\tag{6}
\]
dépendant du seul paramètre $t$, en fonction duquel sont exprimés $x,y,z$ pour la courbe gauche, et tel que sa caractéristique soit précisément la tangente à la courbe $\Gamma$ au point $(x,y,z)$.

La caractéristique de ce plan est donnée par l'équation (6) et la suivante
\[
\frac{d\mathrm{A}}{dt}(\mathrm{X}-x)+\frac{d\mathrm{B}}{dt}(\mathrm{Y}-y)+\frac{d\mathrm{C}}{dt}(\mathrm{Z}-z)-\mathrm{A}\frac{dx}{dt}-\mathrm{B}\frac{dy}{dt}-\mathrm{C}\frac{dz}{dt}=0.
\]

Ces équations représenteront la tangente si
\[
\begin{aligned}\mathrm{A}\,dx+\mathrm{B}\,dy+\mathrm{C}\,dz&=0,\\d\mathrm{A}\,dx+d\mathrm{B}\,dy+d\mathrm{C}\,dz&=0.\end{aligned}
\]

Telles sont les deux équations auxquelles doivent satisfaire les fonctions inconnues $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$ de $t$. On peut les remplacer par les deux suivantes, entièrement équivalentes,
\[
\begin{aligned}\mathrm{A}\,dx+\mathrm{B}\,dy+\mathrm{C}\,dz&=0,\\\mathrm{A}\,d^2x+\mathrm{B}\,d^2y+\mathrm{C}\,d^2z&=0,\end{aligned}
\]
qui déterminent des quantités proportionnelles à $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$, et, par
\Folio{296}%
suite, l'équation du plan (6) est déterminée. Nous retrouverons ce plan plus loin sous le nom de \emph{plan osculateur}.

\Para{6.} Toutes les surfaces développables satisfont à une équation aux dérivées partielles qui les caractérise. Les coefficients de l'équation du plan tangent à une surface développable ne dépendent, par définition, que d'un seul paramètre. Or l'équation du plan tangent étant mise sous la forme
\[
\mathrm{Z}-z=p(\mathrm{X}-x)+q(\mathrm{Y}-y)\qquad \left(p=\frac{\partial z}{\partial x},\quad q=\frac{\partial z}{\partial y}\right),
\]
on voit que les dérivées partielles $p$ et $q$, fonctions des deux variables indépendantes $x$ et $y$, sont fonctions d'un seul paramètre, et, par conséquent, fonctions l'une de l'autre, soit
\[
p=\varphi(q).
\]

Or introduisons les dérivées partielles du second ordre
\[
\frac{\partial^2z}{\partial x^2}=r,\qquad \frac{\partial^2z}{\partial x\,\partial y}=s,\qquad \frac{\partial^2z}{\partial y^2}=t;
\]
en différentiant l'identité précédente successivement par rapport à $x$ et à $y$, on a
\[
r=\varphi'(q)s,\qquad s=\varphi'(q)t
\]
et, par suite,
\[
rt-s^2=0.
\]

Ainsi, pour toute surface développable, quand on considère $z$ comme fonction de $x$ et $y$, l'équation précédente aux dérivées partielles est vérifiée.

Nous allons établir la réciproque, c'est-à-dire qu'à toute fonction $z$ de $x$ et $y$, vérifiant l'équation
\[
rt-s^2=0,
\]
correspond une surface développable.

Reprenons l'équation du plan tangent
\[
\mathrm{Z}-p\mathrm{X}-q\mathrm{Y}-(z-px-qy)=0.
\]

Je dis d'abord que les trois coefficients
\[
p,\quad q,\quad z-px-qy
\]
\Folio{297}%
sont fonctions de l'un d'eux. De l'équation $rt-s^2=0$, qui peut s'écrire
\[
\frac{\partial p}{\partial x}\frac{\partial q}{\partial y}-\frac{\partial p}{\partial y}\frac{\partial q}{\partial x}=0,
\]
on conclut d'abord que $p$ est fonction de $q$, soit $p=\varphi(q)$. Ensuite, le déterminant fonctionnel de
\[
z-px-qy\quad\text{et}\quad q,
\]
se réduisant à $x(rt-s^2)$, sera également nul; donc $z-px-qy$ est aussi fonction de $q$, soit
\[
z-px-qy=\mathrm{F}(q).\tag{7}
\]

Ceci posé, les lignes de la surface, représentées par l'équation
\[
q=\mathrm{const.},
\]
sont telles qu'en un point quelconque de chacune d'elles le plan tangent est le même. Nous allons voir que ce sont des lignes droites.

Prenons, à cet effet, la différentielle totale des deux membres de l'identité (7); nous aurons
\[
-x\,dp-y\,dq=\mathrm{F}'(q)\,dq
\]
ou
\[
-x\varphi'(q)-y=\mathrm{F}'(q).\tag{8}
\]

Cette seconde identité (8) montre, avec l'identité (7), que le lieu des points de la surface où $q$ a une valeur constante est une ligne droite; celle-ci est donnée par les deux équations
\[
\begin{aligned}z-x\varphi(q)-qy&=\mathrm{F}(q),\\-x\varphi'(q)-y&=\mathrm{F}'(q),\end{aligned}
\]
et l'on voit, de plus, que la surface est l'enveloppe d'un plan mobile dépendant d'un paramètre arbitraire.

Il est clair que le calcul précédent suppose que $q$ est une fonction de $x$ et $y$, qui ne se réduit pas à une constante; s'il en était ainsi, on raisonnerait sur $p$ au lieu de raisonner sur $q$. Dans le cas où $p$ et $q$ seraient des constantes, la surface serait évidemment plane.

\Folio{298}%
\Para{7.} La courbe à laquelle restent tangentes les génératrices d'une surface développable s'appelle l'\emph{arête de rebroussement} de cette surface. La raison de cette dénomination est la suivante : un plan quelconque, rencontrant en un point $\mathrm{M}$ l'arête de rebroussement, coupe la surface suivant une courbe qui a en $\mathrm{M}$ un point de rebroussement.

Pour l'établir, prenons le point $\mathrm{M}$ comme origine, la tangente en $\mathrm{M}$ à la courbe comme axe des $x$, et le plan sécant comme plan des $zy$, les axes n'étant pas nécessairement rectangulaires. On aura pour la courbe, en exprimant $y$ et $z$ en fonction de $x$ et développant par la formule de Taylor,
\[
\begin{aligned}y&=ax^2+bx^3+\ldots,\\z&=a'x^2+b'x^3+\ldots.\end{aligned}
\]

Une tangente quelconque sera donc représentée par les équations
\[
\begin{aligned}\mathrm{Y}-y&=(2ax+3bx^2+\ldots)(\mathrm{X}-x),\\\mathrm{Z}-z&=(2a'x+3b'x^2+\ldots)(\mathrm{X}-x).\end{aligned}
\]

Nous coupons par le plan $\mathrm{X}=0$, on aura donc
\[
\begin{aligned}\mathrm{Y}&=y-x(2ax+3bx^2+\ldots)=-ax^2+\ldots,\\\mathrm{Z}&=z-x(2a'x+3b'x^2+\ldots)=-a'x^2+\ldots.\end{aligned}
\]

Nous avons donc une courbe plane pour laquelle les coordonnées d'un point quelconque sont exprimées à l'aide d'un paramètre $x$. Les expressions de $\mathrm{Y}$ et $\mathrm{Z}$ commençant par un terme en $x^2$, à la valeur $x=0$ du paramètre correspondra en général un point de rebroussement de la courbe.

\Para{8.} Supposons que les génératrices d'une surface développable soient représentées par les deux équations
\[
x=az+p,\qquad y=bz+q,
\]
$a$, $p$, $b$, $q$ dépendant d'un paramètre $\alpha$. Ces quatre fonctions ne peuvent être arbitraires; on trouve de suite la relation à laquelle elles doivent satisfaire en écrivant que ces droites ont une enveloppe. Les deux équations
\[
a'z+p'=0,\qquad b'z+q'=0
\]
\Folio{299}%
doivent donner la même valeur pour $z$; on a donc
\[
a'q'-b'p'=0.
\]

Cherchons l'ordre de la plus courte distance de deux tangentes infiniment voisines d'une courbe gauche. Les deux droites
\[
\begin{aligned}x&=az+p,& y&=bz+q,\\x&=(a+\Delta a)z+p+\Delta p,& y&=(b+\Delta b)z+q+\Delta q\end{aligned}
\]
ont pour plus courte distance
\[
\delta=\frac{\Delta a\,\Delta q-\Delta b\,\Delta p}{\sqrt{(\Delta a)^2+(\Delta b)^2+(a\Delta b-b\Delta a)^2}};
\]
or, en remplaçant
\[
\Delta a\qquad\text{par}\qquad da+\frac{1}{2}\,d^2a+\frac{1}{6}\,d^3a+\ldots,
\]
et pareillement, pour $\Delta b$, $\Delta p$, $\Delta q$, on a
\[
\begin{aligned}{}&\Delta a\,\Delta q-\Delta b\,\Delta p\\&\quad=da\,dq-db\,dp+\tfrac{1}{2}(d^2a\,dq+d^2q\,da-d^2b\,dp-d^2p\,db)+\ldots,\end{aligned}
\]
les termes non écrits étant d'ordre supérieur au troisième. Or le second terme est la différentielle du premier qui est nul, d'après la condition trouvée plus haut. Le numérateur, dans la plus courte distance $\delta$, est donc du quatrième ordre au moins; comme le dénominateur est du premier, il en résulte que $\delta$ est au moins du troisième ordre. Cette intéressante remarque est due à M.~Bouquet, qui l'a complétée en montrant que la distance ne peut être constamment du quatrième ordre, si ce n'est dans le cas des courbes planes, où elle est rigoureusement nulle, et dans le cas d'une surface conique.

Les termes du quatrième ordre sont, en effet, au numérateur
\[
\tfrac{1}{6}(d^3a\,dq+d^3q\,da-d^3b\,dp-d^3p\,db)+\tfrac{1}{4}(d^2a\,d^2q-d^2b\,d^2p).
\]

Supposons que cette expression soit identiquement nulle; comme on a, par hypothèse,
\[
d^2a\,dq+d^2q\,da-d^2b\,dp-d^2p\,db=0,
\]
\Folio{300}%
qui donne, par différentiation
\[
d^3a\,dq+d^3q\,da-d^3b\,dp-d^3p\,db=2(d^2b\,d^2p-d^2a\,d^2q),
\]
on en conclut
\[
d^2a\,d^2q-d^2b\,d^2p=0.
\]

Or on peut écrire
\[
dq=\lambda\,db,\qquad dp=\lambda\,da,
\]
puisque
\[
da\,dq-db\,dp=0,
\]
et, en substituant dans l'identité précédente, on trouve
\[
d\lambda\,(db\,d^2a-da\,d^2b)=0.\tag{9}
\]

Supposons d'abord $d\lambda=0$, $\lambda$ sera constant, et nous aurons
\[
q=\lambda b+\mu,\qquad p=\lambda a+\mu',
\]
$\mu$ et $\mu'$ étant des constantes. La droite aura donc pour équations
\[
x-\mu'=a(z+\lambda),\qquad y-\mu=b(z+\lambda);
\]
la surface sera un cône ayant pour sommet le point
\[
(x=\mu',y=\mu,z=-\lambda).
\]

Laissant ce cas de côté, nous aurons, en prenant le second facteur dans (9),
\[
\frac{d^2a}{da}=\frac{d^2b}{db}.
\]

Si $\alpha$ est le paramètre dont dépendent $a$ et $b$, nous aurons donc
\[
\log\frac{da}{d\alpha}=\log\frac{db}{d\alpha}+\log\mathrm{C},
\]
$\mathrm{C}$ étant une constante, et enfin
\[
a=\mathrm{C}b+\mathrm{C}',
\]
$\mathrm{C}'$ étant encore une constante.

Or soient $(x,y,z)$ les coordonnées du point de contact de la droite avec son enveloppe; on a
\[
\frac{dx}{a}=\frac{dy}{b}=\frac{dz}{1},
\]
\Folio{301}%
donc
\[
dx=\mathrm{C}\,dy+\mathrm{C}'\,dz,
\]
et par suite
\[
x=\mathrm{C}y+\mathrm{C}'z+\mathrm{C}'',
\]
c'est-à-dire que la courbe, dont nous avons considéré les tangentes, est une courbe plane.

Au lieu d'une famille de droites restant tangentes à une courbe, on peut considérer, comme nous l'avons fait (\textbf{4}), une famille de courbes gauches ayant une enveloppe. Le théorème de M.~Bouquet peut s'étendre à ce cas général, c'est-à-dire que la plus courte distance entre deux courbes infiniment voisines est au moins du troisième ordre.

Nous entendons par plus courte distance de deux courbes infiniment voisines la plus courte distance de deux points très voisins des points de contact sur l'une et l'autre courbe.

On trouvera cette extension du théorème de M.~Bouquet dans le Mémoire de M.~Darboux, \emph{Sur les solutions singulières des équations aux dérivées partielles} (\emph{Savants étrangers}, t.~XXVII, 2\textsuperscript{e}~série, p.~41). La remarque additionnelle n'a d'ailleurs pas d'analogue dans le cas général.

\Unit{11.II}
\begin{headc}\textbf{II. --- Surfaces réglées. --- Congruences de droites.}\end{headc}

\Para{9.} Nous venons d'étudier les surfaces réglées dont les génératrices ont une enveloppe. Prenons maintenant d'une manière générale une droite mobile
\[
x=az+p,\qquad y=bz+q,
\]
dont les coefficients $a$, $b$, $p$, $q$ dépendent d'un paramètre arbitraire $\alpha$. Cette droite engendre une surface réglée. Soit $\mathrm{D}$ une génératrice correspondant à la valeur $\alpha$ du paramètre; cherchons l'équation du plan tangent à la surface en un point $\mathrm{M}$ de $\mathrm{D}$, qui sera déterminé par la valeur de $z$. L'équation du plan tangent est de la forme
\[
\mathrm{X}-a\mathrm{Z}-p+\lambda(\mathrm{Y}-b\mathrm{Z}-q)=0.
\]

Il sera déterminé par la tangente à une courbe quelconque tracée sur la surface et passant par $\mathrm{M}$. Considérons la section faite par le plan $\mathrm{Z}=z$. Les cosinus directeurs de sa tangente sont proportionnels
\Folio{302}%
à $a'z+p'$, $b'z+q'$ et $0$; nous aurons donc
\[
a'z+p'+\lambda(b'z+q')=0,
\]
et l'équation du plan tangent est par suite
\[
(b'z+q')(\mathrm{X}-a\mathrm{Z}-p)-(a'z+p')(\mathrm{Y}-b\mathrm{Z}-q)=0,
\]
où, bien entendu, les lettres accentuées représentent les dérivées par rapport à $\alpha$.

En particulier, nous pouvons retrouver de suite la condition pour que le plan tangent soit le même en tous les points de la génératrice. Le quotient $\dfrac{b'z+q'}{a'z+p'}$ ne devra pas dépendre de $z$ et on retombe bien sur la condition
\[
b'p'-a'q'=0.
\]

Revenant au cas général, étudions la variation du plan tangent lorsque $\mathrm{M}$ se déplace sur la génératrice $\mathrm{D}$. Pour cela, supposons que $\mathrm{D}$ coïncide avec l'axe des $z$, c'est-à-dire que $a$, $b$, $p$, $q$ soient nuls pour la valeur de $\alpha$ correspondant à la génératrice. L'équation du plan tangent devient
\[
\mathrm{X}(b'z+q')-\mathrm{Y}(a'z+p')=0.
\]

Si $\psi$ désigne l'angle de ce plan avec le plan $\widehat{z\mathrm{O}x}$ au point $\mathrm{M}$, on a
\[
\tang\psi=\frac{b'z+q'}{a'z+p'}.
\]

Pareillement pour le plan tangent au point $\mathrm{M}_1(0,0,z_1)$, on a
\[
\tang\psi'=\frac{b'z_1+q'}{a'z_1+p'},
\]
et l'angle de ces deux plans tangents a pour tangente
\[
\tang(\psi-\psi')=\frac{(z-z_1)(b'p'-a'q')}{(a'z+p')(a'z_1+p')+(b'z+q')(b'z_1+q')}.
\]

Au numérateur figure $b'p'-a'q'$ qui est supposé différent de zéro. Le dénominateur sera indépendant de $z$, si
\[
z_1(a'^2+b'^2)+a'p'+b'q'=0.
\]

\Folio{303}%
Soit, sur la génératrice $\mathrm{D}$, $\mathrm{I}$ le point correspondant à cette valeur de $z_1$; en appelant $\theta$ l'angle que fait le plan tangent en $\mathrm{M}$ avec le plan tangent en $\mathrm{I}$, on a
\[
\tang\theta=\mathrm{K}.\overline{\mathrm{IM}},
\]
$\mathrm{K}$ étant une constante, c'est-à-dire ne dépendant pas de la position de $\mathrm{M}$ sur $\mathrm{D}$. Cette loi de variation du plan tangent est due à Chasles.

\Para{10.} Le point $\mathrm{I}$ s'appelle le point \emph{central} sur la génératrice $\mathrm{D}$. Le calcul précédent nous y a conduit tout naturellement. On peut le définir géométriquement de la manière suivante. La génératrice $\mathrm{D}$ étant toujours l'axe $\mathrm{O}z$, la génératrice infiniment voisine $\mathrm{D}'$ sera
\[
\begin{aligned}x&=z\,da+dp,\\y&=z\,db+dq.\end{aligned}
\]

La perpendiculaire commune à $\mathrm{D}$ et à $\mathrm{D}'$ se projette sur le plan des $xy$ suivant une droite passant par l'origine et perpendiculaire à la projection de $\mathrm{D}'$; elle aura donc pour équation
\[
\frac{y}{x}=-\frac{da}{db}.
\]

D'autre part, cette dernière équation représente un plan contenant $\mathrm{O}z$ et qui coupe $\mathrm{D}'$ en un point dont le $z$ est donné par l'égalité
\[
-\frac{da}{db}=\frac{z\,db+dq}{z\,da+dp},
\]
ou bien
\[
z(da^2+db^2)+da\,dp+db\,dq=0,
\]
c'est-à-dire
\[
z(a'^2+b'^2)+a'p'+b'q'=0.
\]

Cette relation est celle qui définit la coordonnée $z_1$ du point central. Donc ce point est la limite sur $\mathrm{D}$ du pied de la perpendiculaire commune à $\mathrm{D}$ et à la génératrice infiniment voisine.

\Para{11.} Comme exemple de surfaces réglées, étudions la surface réglée la plus générale du troisième ordre. Par un point quelconque d'une telle surface ne passe qu'une seule génératrice rectiligne,
\Folio{304}%
sinon toute génératrice rencontrerait trois génératrices fixes et la surface serait alors une quadrique. Or on peut tracer sur la surface une infinité de coniques, puisque un plan quelconque passant par une génératrice coupe la surface suivant une courbe du deuxième degré; les points d'une telle conique se déterminent individuellement. Donc, les génératrices de la surface, qui rencontrent cette conique, se déterminent aussi individuellement, c'est-à-dire que la surface est une surface réglée unicursale, ou, en d'autres termes, les équations de la génératrice mobile peuvent se mettre sous la forme
\[
x=az+p,\qquad y=bz+q,
\]
$a$, $p$, $b$, $q$ étant des fonctions \emph{rationnelles} d'un paramètre.

Toute section plane de la surface est une courbe unicursale, car, si l'on joint aux deux équations précédentes l'équation d'un plan, ces trois équations détermineront $x,y,z$ en fonction rationnelle d'un paramètre. Cette section est donc une cubique avec un point double. Il y a donc sur la surface une infinité de points doubles, formant une courbe; par cette ligne, qui est une courbe double de la surface, se croisent deux nappes de la surface. Cette courbe double ne peut évidemment être qu'une ligne droite, car, autrement, toute section plane aurait au moins deux points doubles et, par suite, se décomposerait. Ainsi nous arrivons à la conclusion suivante : la surface a une courbe double rectiligne $\mathrm{D}$.

Ceci posé, une génératrice quelconque rencontre la droite $\mathrm{D}$; en effet, s'il n'en était pas ainsi, nous pourrions considérer deux génératrices arbitraires et la droite $\mathrm{D}$. Il y aurait une infinité de droites rencontrant ces trois droites et formant une surface du second degré; or, chacune des génératrices du second système, dans cette quadrique, rencontrerait notre surface gauche du troisième ordre en quatre points, et, par conséquent, lui appartiendrait; celle-ci serait donc décomposable. Soient alors quatre génératrices arbitraires qui, nous venons de le voir, rencontrent $\mathrm{D}$. On peut mener deux droites rencontrant ces quatre génératrices; l'une d'elles sera $\mathrm{D}$, désignons par $\mathrm{G}$ la seconde. Elle appartiendra à la surface qu'elle rencontre en quatre points. Ainsi, outre la droite singulière $\mathrm{D}$, nous avons une seconde directrice rectiligne
\Folio{305}%
$\mathrm{G}$. Ces deux droites ne se rencontrent pas (nous laissons de côté le cas exceptionnel où elles se confondraient). Toutes les génératrices de la surface rencontrent $\mathrm{D}$ et $\mathrm{G}$; nous l'avons établi pour $\mathrm{D}$. On le voit de suite pour $\mathrm{G}$, en remarquant que la génératrice passant en un point arbitraire de la surface est nécessairement la droite passant par ce point et s'appuyant sur $\mathrm{D}$ et $\mathrm{G}$. Nous avons maintenant l'idée la plus nette de la surface; tout plan passant par $\mathrm{G}$ coupe la surface suivant deux génératrices qui se rencontrent sur $\mathrm{D}$. L'ensemble de ces couples de droites forme la surface, dont deux nappes se coupent visiblement le long de $\mathrm{D}$.

Par une transformation homographique, on peut s'arranger de manière que la droite $\mathrm{G}$ s'en aille à l'infini dans une direction de plan déterminée. La surface ainsi transformée est alors un \emph{conoïde}. En prenant comme plan des $xy$ un plan auquel restent parallèles toutes les génératrices, et l'axe des $z$ étant la directrice du conoïde, l'équation de la surface se réduira à
\[
z=f\left(\frac{y}{x}\right),
\]
et, la surface devant être du troisième degré, son équation sera de la forme
\[
z(a'x^2+2b'xy+c'y^2)=ax^2+2bxy+cy^2.
\]

Telle est la forme à laquelle on peut réduire l'équation d'une surface réglée du troisième ordre. L'axe des $z$ est ici la droite double de la surface.

\Para{12.} Sans nous arrêter plus longtemps sur les surfaces réglées, passons aux systèmes de droites dépendant de deux paramètres arbitraires. On considère donc l'ensemble des droites
\[
x=az+p,\qquad y=bz+q,
\]
$a$, $b$, $p$, $q$ dépendant de deux paramètres arbitraires $\alpha$ et $\beta$. Cet ensemble s'appelle une \emph{congruence de droites}.

Prenant une génératrice quelconque $\mathrm{D}$ de la congruence, correspondant aux valeurs $\alpha_0$ et $\beta_0$ des paramètres, proposons-nous d'abord le problème suivant : \emph{Peut-on faire passer par $\mathrm{D}$ une
\Folio{306}%
surface développable, dont les génératrices appartiennent à la congruence?} Il faut chercher, pour cela, si l'on peut établir, entre $\alpha$ et $\beta$, une relation, soit $\beta=\varphi(\alpha)$, telle que la surface réglée correspondante soit développable et que, de plus, $\beta_0=\varphi(\alpha_0)$. Écrivons la condition pour que la surface réglée, correspondant à une relation entre $\alpha$ et $\beta$, soit développable.

On a
\[
da\,dq-db\,dp=0
\]
ou, en développant,
\[
\left\{\begin{aligned}{}&\quad\left(\frac{\partial a}{\partial\alpha}d\alpha+\frac{\partial a}{\partial\beta}d\beta\right)\left(\frac{\partial q}{\partial\alpha}d\alpha+\frac{\partial q}{\partial\beta}d\beta\right)\\&-\left(\frac{\partial b}{\partial\alpha}d\alpha+\frac{\partial b}{\partial\beta}d\beta\right)\left(\frac{\partial p}{\partial\alpha}d\alpha+\frac{\partial p}{\partial\beta}d\beta\right)=0,\end{aligned}\right.\tag{8}
\]
équation de la forme
\[
\mathrm{P}\left(\frac{d\beta}{d\alpha}\right)^2+\mathrm{Q}\frac{d\beta}{d\alpha}+\mathrm{R}=0,
\]
où $\mathrm{P}$, $\mathrm{Q}$, $\mathrm{R}$ sont des fonctions connues de $\alpha$ et $\beta$. Cette équation du second degré a, en général, deux racines fonctions continues de $\alpha$ et $\beta$ dans le voisinage d'un système de valeurs $\alpha_0$ et $\beta_0$, soit
\[
\frac{d\beta}{d\alpha}=\varphi_1(\alpha,\beta),\qquad \frac{d\beta}{d\alpha}=\varphi_2(\alpha,\beta).
\]

Considérons l'une de ces équations, la première, par exemple. En faisant quelques hypothèses, d'un caractère très général d'ailleurs, sur la fonction $\varphi_1(\alpha,\beta)$, il sera démontré plus tard qu'il existe une fonction $\beta$ de $\alpha$ satisfaisant à la première équation et prenant pour $\alpha=\alpha_0$ la valeur $\beta_0$. A cette fonction correspondra une développable; il en sera de même pour la seconde équation différentielle. Nous pouvons, dès lors, énoncer le théorème suivant :

\emph{Il existe deux surfaces développables, formées par des droites de la congruence, et passant par une génératrice arbitraire $\mathrm{D}$ de cette congruence.}

Suivant que l'on considérera la droite $\mathrm{D}$ comme appartenant à l'une ou à l'autre de ces développables, on aura un point de
\Folio{307}%
contact avec l'arête de rebroussement de chacune de ces développables. Ces deux points $\mathrm{F}_1$ et $\mathrm{F}_2$ sont dits les \emph{foyers relatifs à la génératrice} $\mathrm{D}$. Pour les trouver, il n'est pas besoin d'avoir obtenu les développables, c'est-à-dire intégré les deux équations différentielles écrites plus haut. Le $z$ du point de contact de la génératrice avec son enveloppe sera en effet donné, pour la première développable, par
\[
z=-\frac{dp}{da}=-\frac{\dfrac{\partial p}{\partial\alpha}d\alpha+\dfrac{\partial p}{\partial\beta}d\beta}{\dfrac{\partial a}{\partial\alpha}d\alpha+\dfrac{\partial a}{\partial\beta}d\beta}=-\frac{\dfrac{\partial p}{\partial\alpha}+\dfrac{\partial p}{\partial\beta}\varphi_1(\alpha,\beta)}{\dfrac{\partial a}{\partial\alpha}+\dfrac{\partial a}{\partial\beta}\varphi_1(\alpha,\beta)}.
\]

Ce dernier rapport ne dépend que de $\alpha$ et $\beta$. En y faisant $\alpha=\alpha_0$, $\beta=\beta_0$, on aura le $z$ du point $\mathrm{F}_1$; on trouverait de même le $z$ du second foyer $\mathrm{F}_2$.

Les points $\mathrm{F}_1$ et $\mathrm{F}_2$ décrivent deux surfaces $\mathrm{S}_1$ et $\mathrm{S}_2$. Il est clair qu'en général ces deux surfaces ne seront pas analytiquement distinctes : ce seront deux nappes d'une même surface, qu'on appelle la \emph{surface focale de la congruence}.

\begin{center}{\small Fig.~15.}\par\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]\coordinate (FxiA) at (4.72,2.50);\coordinate (FxiB) at (0.84,0.445);\draw[line width=0.48pt] (0,0)--(6.50,3.443) node[above left,inner sep=1pt] {$\mathrm{D}$};\draw[line width=0.44pt] (4.12,1.50) .. controls (4.14,1.99) and (4.34,2.299) .. (FxiA) .. controls (5.24,2.775) and (5.88,2.53) .. (6.11,2.13) node[right,inner sep=1pt] {$\mathrm{A}_1$};\draw[line width=0.44pt] (1.11,2.25) node[left,inner sep=1pt] {$\mathrm{B}_2$} .. controls (0.69,1.56) and (0.72,0.82) .. (FxiB) .. controls (0.92,0.20) and (1.06,-0.23) .. (1.30,-0.48);\draw[fill=white,line width=0.55pt] (FxiA) circle (0.052);\node[below right,inner sep=1pt] at (FxiA) {$\mathrm{F}_1$};\node[above left,inner sep=1.5pt] at (FxiB) {$\mathrm{F}_2$};\end{tikzpicture}\end{center}

Voici, au sujet de ces deux surfaces, une remarque extrêmement importante : \emph{la droite $\mathrm{D}$ sera tangente aux surfaces $\mathrm{S}_1$ et $\mathrm{S}_2$.} Les arêtes de rebroussements $\mathrm{A}_1$ et $\mathrm{A}_2$ des deux développables sont, en effet, situées sur $\mathrm{S}_1$ et $\mathrm{S}_2$; la droite $\mathrm{D}$, tangente à une courbe de chacune de ces surfaces est donc tangente à ces surfaces. Il est facile d'étudier la disposition des plans tangents aux deux développables. Déplaçons la génératrice $\mathrm{D}$ en la laissant tangente à l'arête de rebroussement $\mathrm{A}_1$ de la première développable (\emph{fig.}~15); le point de contact $\mathrm{F}_2$ de $\mathrm{D}$ avec la surface $\mathrm{S}_2$ décrira sur cette surface une courbe $\mathrm{B}_2$, distincte nécessairement de l'arête de rebroussement $\mathrm{A}_2$. Donc le plan tangent à la
\Folio{308}%
première développable en $\mathrm{F}_2$ et, par conséquent, tout le long de $\mathrm{D}$, sera le plan tangent en $\mathrm{F}_2$ à la surface $\mathrm{S}_2$. Ainsi, le plan tangent à la \emph{première} développable (celle qui correspond à l'indice \emph{un}) est le plan tangent à la \emph{seconde} surface $\mathrm{S}_2$, et inversement. Il peut paraître singulier, au premier abord, que le plan tangent à la surface $\mathrm{S}_1$ ne soit pas tangent à la première développable; toute difficulté disparaît si l'on remarque qu'il n'y a pas à considérer de plan tangent à une développable pour les points de son arête de rebroussement qui est une ligne singulière.

\Para{13.} On peut se placer à un point de vue un peu différent pour définir la surface focale. Reprenant la génératrice $\mathrm{D}$ de la congruence, je considère toutes les surfaces réglées appartenant à la congruence et passant par $\mathrm{D}$. Cherchons si l'on peut trouver sur $\mathrm{D}$ un point tel que toutes ces surfaces soient tangentes en ce point. Il faudra, en se reportant à l'équation du plan tangent à une surface réglée, que le rapport
\[
\frac{z\,da+dp}{z\,db+dq}
\]
soit indépendant de $\dfrac{d\beta}{d\alpha}$; ce qui nous donne
\[
\frac{z\dfrac{\partial a}{\partial\alpha}+\dfrac{\partial p}{\partial\alpha}}{z\dfrac{\partial b}{\partial\alpha}+\dfrac{\partial q}{\partial\alpha}}=\frac{z\dfrac{\partial a}{\partial\beta}+\dfrac{\partial p}{\partial\beta}}{z\dfrac{\partial b}{\partial\beta}+\dfrac{\partial q}{\partial\beta}}.\tag{9}
\]

C'est une équation du second degré en $z$ qui nous donnera donc deux points $\mathrm{A}_1$ et $\mathrm{A}_2$ sur la génératrice $\mathrm{D}$. Or les deux foyers $\mathrm{F}_1$ et $\mathrm{F}_2$ obtenus précédemment jouissent bien de la propriété trouvée pour $\mathrm{A}_1$ et $\mathrm{A}_2$. En effet, si nous considérons une surface réglée quelconque appartenant à la congruence et passant par $\mathrm{D}$, le plan tangent à cette surface en $\mathrm{F}_1$ sera le plan tangent à la surface $\mathrm{S}_1$ au même point, puisque la droite reste tangente à $\mathrm{S}_1$ dans son déplacement. Toutes les surfaces réglées envisagées ont donc en $\mathrm{F}_1$ le même plan tangent, et il en est de même pour le point $\mathrm{F}_2$. Donc les points $\mathrm{A}_1$ et $\mathrm{A}_2$ ne sont autre chose que les points $\mathrm{F}_1$ et $\mathrm{F}_2$. On peut, d'ailleurs, faire une vérification analytique immédiate, en remarquant que l'équation (9) se transforme en l'équation (8), si
\Folio{309}%
l'on pose
\[
z=-\frac{\dfrac{\partial p}{\partial\alpha}d\alpha+\dfrac{\partial p}{\partial\beta}d\beta}{\dfrac{\partial a}{\partial\alpha}d\alpha+\dfrac{\partial a}{\partial\beta}d\beta}.
\]

\Para{14.} Nous allons étudier maintenant un cas particulier. On peut d'abord se demander si les droites d'une congruence arbitraire restent normales à une certaine surface. S'il en est ainsi, le $z$ du pied de la normale sur la surface est une fonction déterminée de $\alpha$ et $\beta$, et l'on a, pour toute variation $d\alpha$ et $d\beta$ de $\alpha$ et $\beta$,
\[
a\,dx+b\,dy+dz=0
\]
ou, en remplaçant $dx$ et $dy$ par leurs valeurs tirées de
\[
\begin{gathered}x=az+p,\qquad y=bz+q,\\(a^2+b^2+1)\,dz+z(a\,da+b\,db)+a\,dp+b\,dq=0.\end{gathered}
\]

Pour voir si l'on peut trouver une fonction $z$ de $\alpha$ et $\beta$ satisfaisant à cette équation aux différentielles totales, posons
\[
z=\frac{l}{\sqrt{1+a^2+b^2}};
\]
on aura, pour $l$, l'équation
\[
dl=-\frac{a\,dp+b\,dq}{\sqrt{a^2+b^2+1}}
\]
ou
\[
dl=-\frac{a\dfrac{\partial p}{\partial\alpha}+b\dfrac{\partial q}{\partial\alpha}}{\sqrt{a^2+b^2+1}}d\alpha-\frac{a\dfrac{\partial p}{\partial\beta}+b\dfrac{\partial q}{\partial\beta}}{\sqrt{a^2+b^2+1}}d\beta.
\]

Le second membre doit donc être une différentielle totale exacte, ce qui entraînera une relation qu'il est inutile d'écrire entre les quatre fonctions $a$, $b$, $p$, $q$ de $\alpha$ et $\beta$. Donc, \emph{il n'existe pas, en général, de surface normale aux droites d'une congruence donnée.}

On peut donner une forme géométrique très remarquable à la condition que nous venons de trouver. Pour simplifier le calcul, supposons que $p$ et $q$ soient les deux variables indépendantes que nous avons désignées par $\alpha$ et $\beta$; nous n'introduisons d'ailleurs
\Folio{310}%
ainsi aucune condition limitative si nous supposons que les axes de coordonnées n'occupent pas de position spéciale par rapport à la congruence. La condition pour que les droites soient normales à une surface s'écrit alors
\[
\frac{\partial}{\partial q}\left(\frac{a}{\sqrt{a^2+b^2+1}}\right)=\frac{\partial}{\partial p}\left(\frac{b}{\sqrt{a^2+b^2+1}}\right).
\]

Or considérons les plans tangents aux deux nappes de la surface focale, correspondant à une génératrice arbitraire; on les obtiendra en formant d'abord l'équation différentielle correspondant aux développables passant par cette génératrice. Ce sera
\[
da\,dq-db\,dp=0
\]
ou
\[
\left(\frac{dp}{dq}\right)^2\frac{\partial b}{\partial p}-\frac{dp}{dq}\left(\frac{\partial a}{\partial p}-\frac{\partial b}{\partial q}\right)-\frac{\partial a}{\partial q}=0.
\]

Si $m$ et $m'$ sont les deux racines de cette équation du second degré en $\dfrac{dp}{dq}$, les plans tangents ont pour équations
\[
\begin{aligned}\mathrm{X}-a\mathrm{Z}-p-(\mathrm{Y}-b\mathrm{Z}-q)m&=0,\\\mathrm{X}-a\mathrm{Z}-p-(\mathrm{Y}-b\mathrm{Z}-q)m'&=0.\end{aligned}
\]

Cherchons à quelle condition ils seront rectangulaires; cette condition s'écrira
\[
1+a^2-ab(m+m')+mm'(1+b^2)=0
\]
ou, en remplaçant $m$ et $m'$ qui sont racines de l'équation du second degré écrite plus haut,
\[
\frac{\partial b}{\partial p}(1+a^2)-ab\left(\frac{\partial a}{\partial q}-\frac{\partial b}{\partial p}\right)\Sic{p310a}-\frac{\partial a}{\partial q}(1+b^2)=0.
\]

Or cette condition coïncide avec celle que nous avons trouvée pour exprimer que les droites de la congruence étaient normales à une surface. Nous sommes donc ainsi conduit à ce remarquable théorème qui paraît dû à Dupin :

\emph{La condition nécessaire et suffisante pour que les droites d'une congruence restent normales à une surface est que les
\Folio{311}%
plans tangents aux deux nappes de la surface focale, correspondant à une génératrice quelconque, soient rectangulaires.}

\Para{15.} Du théorème précédent se tirent d'importantes conséquences pour la théorie des surfaces. Considérons une surface $\mathrm{S}$ et l'ensemble de ses normales. Par chaque génératrice de cette congruence passent deux surfaces développables ayant, comme génératrices, des normales à la surface. Les pieds de ces normales forment sur $\mathrm{S}$ deux courbes; nous pourrons donc dire que, par chaque point d'une surface, passent deux courbes sur la surface, pour les points desquels les normales forment des surfaces développables. Nous aurons à reprendre avec détail l'étude de ces courbes, qu'on appelle les \emph{lignes de courbure} de la surface. Les deux lignes de courbure qui passent en un point sont à angle droit, d'après le théorème du paragraphe précédent, car l'angle de ces deux courbes mesure évidemment l'angle dièdre des plans tangents aux deux développables passant par la normale. Les points où cette droite, considérée comme appartenant à l'une ou l'autre des développables, touche son enveloppe, jouent aussi un rôle important dans la théorie des surfaces.

\Unit{11.III}
\begin{headc}\textbf{III. --- Généralités sur les complexes. --- Complexes linéaires.}\end{headc}

\Para{16.} On donne le nom de \emph{complexes de droites} à l'ensemble des droites de l'espace
\[
x=az+p,\qquad y=bz+q,
\]
$a$, $b$, $p$, $q$ dépendant de trois paramètres arbitraires $\alpha$, $\beta$, $\gamma$. Il est clair que, par un point arbitraire de l'espace, passeront en général une infinité de droites du complexe, formant un cône.

Proposons-nous une question analogue à celle que nous avons traitée (\S~\textbf{13}) pour les congruences : une droite $\mathrm{D}$ du complexe étant considérée, peut-on trouver un point sur cette droite tel qu'en ce point toutes les surfaces réglées passant par cette droite et ayant pour génératrices des droites du complexe aient même plan tangent? Il faudrait que
\[
\frac{z\,da+dp}{z\,db+dq}
\]
\Folio{312}%
fût indépendant de $\dfrac{d\beta}{d\alpha}$ et $\dfrac{d\gamma}{d\alpha}$, ce qui donne
\[
\frac{z\dfrac{\partial a}{\partial\alpha}+\dfrac{\partial p}{\partial\alpha}}{z\dfrac{\partial b}{\partial\alpha}+\dfrac{\partial q}{\partial\alpha}}=\frac{z\dfrac{\partial a}{\partial\beta}+\dfrac{\partial p}{\partial\beta}}{z\dfrac{\partial b}{\partial\beta}+\dfrac{\partial q}{\partial\beta}}=\frac{z\dfrac{\partial a}{\partial\gamma}+\dfrac{\partial p}{\partial\gamma}}{z\dfrac{\partial b}{\partial\gamma}+\dfrac{\partial q}{\partial\gamma}}.
\]

Nous avons donc ici, pour déterminer $z$, deux équations du second degré. En éliminant $z$ entre ces deux équations, on aura une relation
\[
\mathrm{R}(\alpha,\beta,\gamma)=0
\]
entre $\alpha$, $\beta$ et $\gamma$. Le problème proposé n'a donc de solutions que pour les droites $\mathrm{D}$ satisfaisant à cette relation. On les appelle les \emph{droites singulières} du complexe. Elles forment une congruence qui est dite la \emph{congruence des droites singulières}.

Sur une droite singulière $\mathrm{D}$, il y a un point $\mathrm{F}$ satisfaisant à la question posée et dont le $z$ est la racine commune aux deux équations écrites plus haut. En ce point $\mathrm{F}$, toutes les surfaces réglées passant par $\mathrm{D}$ et appartenant au complexe ont même plan tangent $\mathrm{P}$. Les points $\mathrm{F}$ forment une surface : on l'appelle la \emph{surface des singularités du complexe}. Cette surface des singularités est une nappe de la surface focale de la congruence des droites singulières. Au point $\mathrm{F}$, la surface des singularités a pour plan tangent le plan $\mathrm{P}$.

\Para{17.} Les complexes algébriques sont particulièrement intéressants; on les a classés d'après leur degré. Quelques explications préliminaires sont indispensables, relativement au mode de représentation d'une droite. Une droite étant donnée, nous pouvons écrire les équations de ses projections sur les plans de coordonnées sous la forme
\[
\left\{\begin{aligned}\mathrm{L}&=y\mathrm{Z}-z\mathrm{Y},\\\mathrm{M}&=z\mathrm{X}-x\mathrm{Z},\\\mathrm{N}&=x\mathrm{Y}-y\mathrm{X},\end{aligned}\right.\tag{10}
\]
$x,y,z$ désignant les coordonnées courantes. Les \emph{six} constantes $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$, $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ peuvent être dites les coordonnées de la droite. Elles ne sont d'ailleurs pas indépendantes, puisqu'on a évidemment
\Folio{313}%
la relation
\[
\mathrm{LX}+\mathrm{MY}+\mathrm{NZ}=0.
\]

Réciproquement, étant données six quantités $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$, $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ liées par la relation précédente, on peut dire qu'elles définissent une droite; cette droite est celle que représentent les équations (10), qui se réduisent alors à deux. Nous avons donc de cette façon un système de \emph{six} coordonnées liées par une relation, et, comme ces coordonnées sont homogènes, nous avons bien le degré d'indétermination représenté, comme il doit être, par le nombre \emph{quatre}.

Ceci posé, un complexe algébrique sera représenté par une équation de la forme
\[
\mathrm{F}(\mathrm{L},\mathrm{M},\mathrm{N},\mathrm{X},\mathrm{Y},\mathrm{Z})=0,
\]
$\mathrm{F}$ étant un polynôme homogène en $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$, $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$. Si ce polynôme est de degré $m$, le complexe sera dit d'ordre $m$.

Deux remarques sont évidentes. Les droites du complexe passant par un point arbitraire $(x_0,y_0,z_0)$ forment un cône, et, puisqu'on a
\[
\mathrm{F}(y_0\mathrm{Z}-z_0\mathrm{Y},\,z_0\mathrm{X}-x_0\mathrm{Z},\,x_0\mathrm{Y}-y_0\mathrm{X},\,\mathrm{X},\mathrm{Y},\mathrm{Z})=0
\]
et que $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ sont les coefficients de direction de la droite du complexe, le cône sera évidemment d'ordre $m$. En second lieu, les droites du complexe situées dans un plan enveloppent une courbe de classe $m$; car, par un point du plan, on peut mener à cette courbe $m$ tangentes, qui sont les intersections du plan avec le cône d'ordre $m$ correspondant au point.

\Para{18.} Après ces généralités, considérons en particulier le cas où le complexe est \emph{linéaire}, c'est-à-dire du premier ordre. Son équation sera alors
\[
\mathrm{AL}+\mathrm{BM}+\mathrm{CN}+\mathrm{DX}+\mathrm{EY}+\mathrm{FZ}=0,\tag{11}
\]
$\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$, $\mathrm{D}$, $\mathrm{E}$, $\mathrm{F}$ désignant des constantes.

Toutes les droites du complexe passant par un point seront alors dans un plan, et, inversement, toutes les droites du complexe situées dans un plan passeront par un même point de ce plan; ce sont des conséquences immédiates des deux remarques faites à la
\Folio{314}%
fin du paragraphe précédent. Un complexe linéaire établit donc une relation entre les points et les plans de l'espace : à chaque point correspond un plan passant par le point et, inversement, à chaque plan correspond un point situé dans le plan.

Étant donné le point $(x_0,y_0,z_0)$, cherchons l'équation du plan correspondant; la relation entre $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ sera alors
\[
\mathrm{A}(y_0\mathrm{Z}-z_0\mathrm{Y})+\mathrm{B}(z_0\mathrm{X}-x_0\mathrm{Z})+\mathrm{C}(x_0\mathrm{Y}-y_0\mathrm{X})+\mathrm{DX}+\mathrm{EY}+\mathrm{FZ}=0,
\]
et nous aurons l'équation du plan en remplaçant $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ par $x-x_0,y-y_0,z-z_0$. On a ainsi
\[
\begin{aligned}(x-x_0)(\mathrm{B}z_0-\mathrm{C}y_0+\mathrm{D})&+(y-y_0)(\mathrm{C}x_0-\mathrm{A}z_0+\mathrm{E})\\&+(z-z_0)(\mathrm{A}y_0-\mathrm{B}x_0+\mathrm{F})=0.\end{aligned}
\]

Telle est l'équation du plan correspondant au point $(x_0,y_0,z_0)$. On dit que ce plan a ce point pour \emph{pôle} ou pour \emph{foyer}, et inversement le plan est dit le \emph{plan polaire} du point.

Une notion importante dans la théorie des complexes linéaires est celle des droites conjuguées. Soit $\mathrm{D}$ une droite n'appartenant pas au complexe; cherchons le lieu des foyers des plans passant par $\mathrm{D}$. Appelons $\mathrm{F}$ et $\mathrm{F}'$ les foyers de deux plans particuliers, d'ailleurs quelconques, passant par $\mathrm{D}$; je dis que la droite $\Delta$ joignant $\mathrm{F}$ et $\mathrm{F}'$ sera le lieu cherché. En effet, tout plan passant par $\Delta$ aura nécessairement pour foyer son point de rencontre $\varphi$ avec $\mathrm{D}$, puisque les droites $\varphi\mathrm{F}$ et $\varphi\mathrm{F}'$ sont des droites du complexe. Il en résulte que toute droite rencontrant $\mathrm{D}$ et $\Delta$ appartient au complexe, et enfin qu'un plan quelconque passant par $\mathrm{D}$ a pour foyer son point de rencontre avec $\Delta$. Le lieu cherché est donc la droite $\Delta$. Les droites $\mathrm{D}$ et $\Delta$ sont dites \emph{droites conjuguées}; il y a évidemment entre elles réciprocité.

\Para{19.} La correspondance entre points et plans, que nous venons d'indiquer, comme résultant de la notion de complexe linéaire, se rencontre dans plusieurs théories de Mécanique. Prenons, par exemple, la théorie cinématique du mouvement d'un corps solide; l'équation
\[
\begin{aligned}(x-x_0)(\mathrm{B}z_0-\mathrm{C}y_0+\mathrm{D})&+(y-y_0)(\mathrm{C}x_0-\mathrm{A}z_0+\mathrm{E})\\&+(z-z_0)(\mathrm{A}y_0-\mathrm{B}x_0+\mathrm{F})=0\end{aligned}
\]
\Folio{315}%
du plan correspondant au point $(x_0,y_0,z_0)$ est susceptible d'une interprétation immédiate.

Si l'on considère un solide en mouvement, à un moment déterminé, les composantes de la vitesse $v_x$, $v_y$, $v_z$ d'un point quelconque $(x,y,z)$ sont données par des expressions de la forme
\[
\begin{aligned}v_x&=\mathrm{D}+\mathrm{B}z-\mathrm{C}y,\\v_y&=\mathrm{E}+\mathrm{C}x-\mathrm{A}z,\\v_z&=\mathrm{F}+\mathrm{A}y-\mathrm{B}x.\end{aligned}
\]

Le plan considéré sera donc le plan passant par $(x_0,y_0,z_0)$ et perpendiculaire à la vitesse de ce point. L'identité est donc complète entre la théorie des complexes linéaires et l'étude cinématique des vitesses, à un moment déterminé, des divers points d'un solide invariable. Il suffit de signaler cette analogie, qu'il serait facile d'approfondir davantage; ainsi on verra aisément que les droites du complexe sont les droites normales aux trajectoires de tous leurs points.

Nous remarquerons seulement que, si l'on se reporte à la théorie du mouvement d'un solide, on peut obtenir une forme réduite très simple de l'équation du complexe. Faisons en effet un changement d'axes de coordonnées, en prenant comme axe des $z$ l'axe du mouvement hélicoïdal : on aura, dans ce cas, pour $v_x$, $v_y$, $v_z$ des expressions de la forme
\[
v_x=-\mathrm{C}y,\qquad v_y=\mathrm{C}x,\qquad v_z=\mathrm{F}
\]
et, par conséquent,
\[
\mathrm{A}=\mathrm{B}=\mathrm{D}=\mathrm{E}=0.
\]

L'équation du complexe se réduira alors à
\[
\mathrm{CN}+\mathrm{FZ}=0.
\]

Revenant au cas général, ajoutons enfin que l'on n'aura pas entre les constantes $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$, $\mathrm{D}$, $\mathrm{E}$ la relation
\[
\mathrm{AD}+\mathrm{BE}+\mathrm{CF}=0,
\]
si ce n'est dans le cas particulier où la vitesse d'un point quelconque
\Folio{316}%
du corps est perpendiculaire à la direction
\[
\frac{x}{\mathrm{A}}=\frac{y}{\mathrm{B}}=\frac{z}{\mathrm{C}},
\]
c'est-à-dire où le mouvement se réduit à une rotation.

\Para{20.} Une classe intéressante de courbes gauches est formée par les courbes dont les tangentes appartiennent à un complexe linéaire donné. Nous les rencontrerons plusieurs fois dans la suite. En supposant les coordonnées $x,y,z$ d'un point quelconque de la courbe exprimées en fonction d'un paramètre, les tangentes de cette courbe appartiendront au complexe linéaire représenté par l'équation (11) si
\[
\left\{\begin{aligned}{}&\mathrm{A}(y\,dz-z\,dy)+\mathrm{B}(z\,dx-x\,dz)\\&\qquad+\mathrm{C}(x\,dy-y\,dx)+\mathrm{D}\,dx+\mathrm{E}\,dy+\mathrm{F}\,dz=0,\end{aligned}\right.\tag{12}
\]
puisque $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ sont en chaque point de la courbe proportionnels à $dx$, $dy$, $dz$. Un exemple de courbes dont les tangentes appartiennent à un complexe linéaire nous est fourni par la cubique gauche. On sait que la cubique gauche est l'intersection de deux surfaces du second degré ayant une génératrice commune. Prenons deux quadriques ayant en commun l'axe des $z$,
\[
\begin{aligned}\mathrm{A}x^2+\mathrm{A}'y^2+2\mathrm{B}yz+2\mathrm{B}'zx+2\mathrm{B}''xy+2\mathrm{D}x+2\mathrm{E}y&=0,\\ax^2+a'y^2+2byz+2b'zx+2b''xy+2dx+2ey&=0;\end{aligned}
\]
coupons la cubique par le plan $y=\alpha x$. On voit que les coordonnées $x,y,z$ s'exprimeront en fonctions rationnelles de $\alpha$, sous la forme suivante
\[
x=\frac{\mathrm{P}_2(\alpha)}{\mathrm{P}_1(\alpha)},\qquad y=\frac{\mathrm{P}_3(\alpha)}{\mathrm{P}_1(\alpha)},\qquad z=\frac{\mathrm{P}_4(\alpha)}{\mathrm{P}_1(\alpha)},
\]
les $\mathrm{P}$ désignant des polynômes du troisième degré en $\alpha$. Réciproquement d'ailleurs, une courbe gauche donnée par les équations précédentes sera une cubique gauche.

Montrons que les tangentes de cette courbe appartiennent à un complexe linéaire. Pour cela, il faut faire voir que l'on peut
\Folio{317}%
trouver six constantes $\mathrm{A}$, $\mathrm{B}$, $\ldots$, $\mathrm{F}$ telles que la relation (12) soit vérifiée. Or on a
\[
dx=\frac{\mathrm{P}'_2\mathrm{P}_1-\mathrm{P}_2\mathrm{P}'_1}{\mathrm{P}_1^2}\,d\alpha;
\]
le numérateur sera un polynôme du quatrième degré en $\alpha$. Pareillement
\[
x\,dy-y\,dx=\frac{\mathrm{P}_2\mathrm{P}'_3-\mathrm{P}'_2\mathrm{P}_3}{\mathrm{P}_1^2}\,d\alpha,
\]
le numérateur étant toujours au plus du quatrième degré en $\alpha$. En faisant les substitutions de ces expressions et des analogues dans le premier membre de (12), nous avons à égaler identiquement à \emph{zéro} un polynôme du quatrième degré. Nous aurons ainsi \emph{cinq} relations homogènes et linéaires entre $\mathrm{A}$, $\mathrm{B}$, $\ldots$, $\mathrm{F}$ dont les rapports pourront par suite être déterminés. Nous pouvons donc dire que \emph{les tangentes à une cubique gauche appartiennent à un complexe linéaire.} Ce résultat a été donné, sous une forme différente, par Chasles.

\ornament

\clearpage
\Unit{c12}
\Folio{318}%
\ChapHead{CHAPITRE XII.}{THÉORIE DU CONTACT. --- COURBURE.}

\Unit{12.I}
\begin{headc}
\textbf{I. --- Contact des courbes planes}
\end{headc}

\Para{1.} Soient $\mathrm{C}$ et $\mathrm{C}'$ deux courbes planes ayant un point commun $\mathrm{M}$ qui est pour l'une et l'autre un point simple. On dit que ces deux courbes ont, au point $\mathrm{M}$, un contact d'ordre $n$, lorsque, à un point $\mathrm{A}$ de $\mathrm{C}$ infiniment voisin de $\mathrm{M}$, on peut faire correspondre sur $\mathrm{C}'$ un point $\mathrm{A}'$ infiniment voisin de $\mathrm{M}$ et tel que la distance $\mathrm{AA}'$ soit un infiniment petit d'ordre $n+1$ relativement à l'arc $\mathrm{MA}$, ou, ce qui revient au même, à la corde $\mathrm{MA}$.

Cherchons les conditions qui expriment que les deux courbes $\mathrm{C}$ et $\mathrm{C}'$ ont, au point $\mathrm{M}$, un contact d'ordre $n$. Soit la première courbe représentée par les deux équations
\[
x=f(t),\qquad y=\mathrm{F}(t),
\]
le point $\mathrm{M}(x_0,y_0)$ correspondant à $t=t_0$. On suppose la représentation telle que $f'(t_0)$ et $\mathrm{F}'(t_0)$ ne soient pas nuls tous les deux, ce qui est permis puisque le point $\mathrm{M}$ est, par hypothèse, un point simple de la courbe. Semblablement la courbe $\mathrm{C}'$ sera définie par les équations
\[
x=\varphi(u),\qquad y=\Phi(u);
\]
on a $x_0=\varphi(u_0)$, $y_0=\Phi(u_0)$, et on suppose que $\varphi'(u_0)$ et $\Phi'(u_0)$ ne sont pas nuls tous deux.

Pour établir une correspondance entre les points de $\mathrm{C}$ et de $\mathrm{C}'$ voisins de $\mathrm{M}$, considérons $u-u_0$ comme fonction de $t-t_0$, et supposons qu'on puisse développer $u-u_0$ suivant la formule de
\Folio{319}%
Taylor
\[
\tag{1}
u-u_0=\lambda_1(t-t_0)+\lambda_2(t-t_0)^2+\ldots+\lambda_n(t-t_0)^n+\ldots.
\]

Tout d'abord la corde $\mathrm{MA}$ est d'ordre de $t-t_0$. On a en effet
\[
\overline{\mathrm{MA}}^2=[f(t)-f(t_0)]^2+[\mathrm{F}(t)-\mathrm{F}(t_0)]^2;
\]
la partie principale du second membre sera donc, en développant chaque terme par la formule de Taylor,
\[
(t-t_0)^2[{f'}^2(t_0)+{\mathrm{F}'}^2(t_0)]:
\]
le coefficient de $t-t_0$ n'étant pas nul, $\overline{\mathrm{MA}}$ sera de l'ordre de $t-t_0$. Nous avons donc à exprimer que $\overline{\mathrm{AA}'}$ est d'ordre $n+1$ par rapport à $t-t_0$.

Cela étant, puisque
\[
\overline{\mathrm{AA}'}^2=(x'-x^2)\Sic{p319a}+(y'-y)^2,
\]
nous devons écrire que $x'-x$ et $y'-y$ sont d'ordre $n+1$ relativement à $t-t_0$; ces conditions nécessaires sont évidemment suffisantes. Or les coordonnées $x$ et $y$, ainsi que $x'$ et $y'$, peuvent être développées suivant la formule de Taylor
\[
\begin{aligned}
x&=f(t_0)+(t-t_0)f'(t_0)+\frac{1}{1\mathbin{.}2}(t-t_0)^2f''(t_0)+\ldots,\\
x'&=\varphi(u_0)+(u-u_0)\varphi'(u_0)+\frac{1}{1\mathbin{.}2}(u-u_0)^2\varphi''(u_0)+\ldots.
\end{aligned}
\]
Remplaçons dans la seconde ligne $u-u_0$ par son développement (1), et exprimons que les $n$ premiers coefficients dans la différence $x'-x$ sont nuls, en remarquant que le premier terme disparaît de lui-même puisque $f(t_0)=\varphi(u_0)$. Nous avons ainsi $n$ équations où figurent les $n$ inconnues $\lambda_1,\lambda_2,\ldots,\lambda_n$. Ce sont
\[
\begin{array}{l}
\displaystyle \lambda_1\varphi'(u_0)-f'(t_0)=0,\\\noalign{\vskip 5pt}
\displaystyle \frac{\lambda_1^2}{1\mathbin{.}2}\varphi''(u_0)-\frac{1}{1\mathbin{.}2}f''(t_0)+\lambda_2\varphi'(u_0)=0,\\\noalign{\vskip 5pt}
\hdotsfor{1}
\end{array}
\]
La différence $y'-y$ nous donne aussi $n$ équations qui ne diffèrent de celles-ci que par le changement de $f$ et $\varphi$ en $\mathrm{F}$ et $\Phi$. On a
\Folio{320}%
donc
\[
\begin{array}{l}
\displaystyle \lambda_1\Phi'(u_0)-\mathrm{F}'(t_0)=0,\\\noalign{\vskip 5pt}
\displaystyle \frac{\lambda_1^2}{1\mathbin{.}2}\Phi''(u_0)-\frac{1}{1\mathbin{.}2}\mathrm{F}''(t_0)+\lambda_2\Phi'(u_0)=0,\\\noalign{\vskip 5pt}
\hdotsfor{1}
\end{array}
\]

En résumé, nous avons $2n$ équations, pour déterminer les $n$ inconnues $\lambda_1,\lambda_2,\ldots,\lambda_n$.

Il y a donc $n$ équations de condition qui doivent être vérifiées par les $n$ premières dérivées des fonctions $f$, $\mathrm{F}$ et $\varphi$, $\Phi$, pour $t=t_0$ et $u=u_0$. Ces conditions peuvent s'obtenir par un calcul très régulier. Comme $\varphi'(u_0)$ et $\Phi'(u_0)$ ne sont pas nuls à la fois, nous supposerons, pour fixer les idées, $\varphi'(u_0)\ne0$. On considère alors le premier système d'équations; la première équation donne $\lambda_1$, la seconde donnera $\lambda_2$ et ainsi de suite, sans qu'on soit jamais arrêté, car le coefficient du nouveau $\lambda$ qu'on veut déterminer est toujours $\varphi'(u_0)$. On portera ensuite les valeurs trouvées de $\lambda_1,\lambda_2,\ldots,\lambda_n$ dans le second système et on aura les $n$ conditions cherchées.

Telle est, sous la forme la plus générale, la solution du problème du contact.

\Para{2.} Faisons à ce sujet diverses remarques. En comparant les premières équations de chaque groupe, on trouve
\[
\frac{\mathrm{F}'(t_0)}{f'(t_0)}=\frac{\Phi'(u_0)}{\varphi'(u_0)};
\]
ainsi les deux courbes ont en $\mathrm{M}$ la même tangente; ce résultat était évident \emph{a priori}.

Comparons maintenant les arcs $\overline{\mathrm{MA}}$ et $\overline{\mathrm{MA}'}$. Les parties principales de $\overline{\mathrm{MA}}^2$ et $\overline{\mathrm{MA}'}^2$ sont
\[
(t-t_0)^2[{f'}^2(t_0)+{\mathrm{F}'}^2(t_0)],\qquad
(u-u_0)^2[{\varphi'}^2(u_0)+{\Phi'}^2(u_0)].
\]
La dernière expression peut se remplacer par
\[
\lambda_1^2(t-t_0)^2[{\varphi'}^2(u_0)+{\Phi'}^2(u_0)];
\]
le rapport de ces deux expressions est donc
\[
\frac{\lambda_1^2[{\varphi'}^2(u_0)+{\Phi'}^2(u_0)]}{{f'}^2(t_0)+{\mathrm{F}'}^2(t_0)},
\]
\Folio{321}%
qui est égal à l'unité, d'après la première équation de l'un et l'autre système écrit plus haut. Nous en concluons que
\[
\lim\frac{\mathrm{MA}}{\mathrm{MA}'}=1.
\]
Il en résulte, ce qui d'ailleurs devait être par raison de symétrie, que $\overline{\mathrm{AA}'}$ est du même ordre infinitésimal par rapport à $\mathrm{MA}$ et à $\mathrm{MA}'$.

\Para{3.} Dans les applications, il arrivera rarement que les courbes $\mathrm{C}$ et $\mathrm{C}'$ soient données sous la forme très générale que nous avons adoptée. Un premier cas particulier est celui où la fonction $\varphi(u)$ n'est autre chose que $f(u)$, avec $u_0=t_0$. Les deux courbes sont alors données par les équations
\[
\tag{C}
\begin{cases}
x=f(t),\\
y=\mathrm{F}(t).
\end{cases}
\]
\[
\tag{$\mathrm{C}'$}
\begin{cases}
x=f(u),\\
y=\Phi(u).
\end{cases}
\]
Les conditions de contact vont se simplifier. En supposant $f'(t_0)\ne0$, la première équation du premier système donne $\lambda_1=1$ et les autres
\[
\lambda_2=\lambda_3=\ldots=\lambda_n=0.
\]
Les équations de condition sont alors
\[
\mathrm{F}'(t_0)=\Phi'(t_0),\quad
\mathrm{F}''(t_0)=\Phi''(t_0),\quad\ldots,\quad
\mathrm{F}^{(n)}(t_0)=\Phi^{(n)}(t_0).
\]
Donc, pour que les deux courbes aient au point $\mathrm{M}$ un contact d'ordre $n$, il faut et il suffit que les deux fonctions $\mathrm{F}$ et $\Phi$ et leurs $n$ premières dérivées soient égales pour $t=u=t_0$.

Un cas plus simple encore est celui où les deux courbes sont définies par les deux équations
\[
y=\mathrm{F}(x),\qquad y=\Phi(x).
\]
Les conditions pour que le contact soit d'ordre $n$ se réduisent à
\[
\mathrm{F}(x_0)=\Phi(x_0),\quad
\mathrm{F}'(x_0)=\Phi'(x_0),\quad\ldots,\quad
\mathrm{F}^{(n)}(x_0)=\Phi^{(n)}(x_0).
\]

C'est sous cette forme que Lagrange a traité la question du
\Folio{322}%
contact des courbes. Considérons les deux courbes $\mathrm{C}$ et $\mathrm{C}'$ passant par le point $\mathrm{M}(x_0,y_0)$. Si nous donnons à $x$ à partir de $x_0$ un accroissement $x-x_0$, les coordonnées des points des deux courbes, qui ont pour abscisse $x$, sont exprimées par les développements
\[
\begin{aligned}
y&=\mathrm{F}(x_0)+(x-x_0)\mathrm{F}'(x_0)+\ldots+\frac{(x-x_0)^n}{1\mathbin{.}2\ldots n}\mathrm{F}^{(n)}(x_0)+\ldots,\\
\mathrm{Y}&=\Phi(x_0)+(x-x_0)\Phi'(x_0)+\ldots+\frac{(x-x_0)^n}{1\mathbin{.}2\ldots n}\Phi^{(n)}(x_0)+\ldots.
\end{aligned}
\]
Dans ces deux séries les $n$ premiers coefficients sont les mêmes; la différence $\mathrm{Y}-y$ des ordonnées est donc un infiniment petit d'ordre $n+1$ par rapport à $x-x_0$. Ainsi, dans le mode de correspondance actuel, que Lagrange se donnait \emph{a priori}, on prend pour points correspondants des deux courbes les points qui ont même abscisse (on suppose, bien entendu, que la tangente en $\mathrm{M}$ n'est pas parallèle à l'axe des $y$). Remarquons que, si $n$ est pair, la différence $\mathrm{Y}-y$ change de signe avec $x-x_0$; donc, si deux courbes ont en un point un contact d'ordre pair, elles se traversent. Le contraire a lieu quand le contact est d'ordre impair.

\Para{4.} Voici une dernière forme des conditions de contact qui est d'un usage fréquent. Supposons que la première courbe soit définie par l'équation
\[
\lambda(x,y)=0,
\]
l'autre par les relations
\[
x=f(t),\qquad y=\mathrm{F}(t),
\]
et que les deux courbes aient le point commun $(x_0,y_0)$ correspondant à $t=t_0$.

Si nous remplaçons $x$ par $f(t)$ dans $\lambda(x,y)$, l'équation
\[
\lambda[f(t),y]=0
\]
définit une certaine fonction $y=\Phi(t)$, se réduisant à $y_0$ pour $t=t_0$. On peut alors concevoir la première courbe comme définie par les équations
\[
x=f(t),\qquad y=\Phi(t)
\]
et appliquer les conditions de contact trouvées précédemment~: les deux fonctions $\mathrm{F}(t)$ et $\Phi(t)$ auront mêmes dérivées jusqu'à
\Folio{323}%
l'ordre $n$, pour $t=t_0$, d'où résulte que les deux fonctions
\[
\lambda[f(t),\mathrm{F}(t)]\qquad\text{et}\qquad\lambda[f(t),\Phi(t)]
\]
auront aussi mêmes dérivées jusqu'à l'ordre $n$ pour $t=t_0$. Or, cette dernière fonction étant identiquement nulle, il en sera de même de ses dérivées. Par conséquent, \emph{la fonction $\lambda[f(t),\mathrm{F}(t)]$ et ses dérivées jusqu'à l'ordre $n$ s'annulent pour $t=t_0$}, et ces conditions nécessaires pour le contact d'ordre $n$ sont en même temps suffisantes. La remarque précédente sera d'une application constante.

\Para{5.} Une notion importante est celle des courbes osculatrices. Supposons que nous ayons une famille de courbes
\[
\lambda(x,y,a_1,a_2,\ldots,a_r)=0,
\]
dépendant de $r$ paramètres arbitraires $a$. On peut se proposer de déterminer ces paramètres de façon que la courbe précédente ait, en un point donné d'une courbe donnée, le contact d'ordre le plus élevé possible avec cette dernière. Si $n$ est l'ordre de contact, il faudra satisfaire à $n+1$ équations de conditions; donc, on choisira, dans le cas général, $n+1=r$, pour déterminer tous les paramètres. Le contact est alors de l'ordre $r-1$; la courbe ainsi déterminée est dite \emph{osculatrice} à la courbe donnée.

En premier lieu, prenons les droites
\[
y-a_1x-a_2=0.
\]
La courbe est donnée par les expressions de $x$ et $y$ en fonction d'un paramètre $t$. Pour le point de cette courbe correspondant à la valeur $t$ du paramètre, le contact sera du premier ordre si
\[
\begin{aligned}
y-a_1x-a_2&=0,\\
\frac{dy}{dt}-a_1\frac{dx}{dt}&=0;
\end{aligned}
\]
la droite obtenue est la tangente à la courbe. Le contact, en général, sera du premier ordre; à quelle condition serait-il du second ordre? Il faudra, en plus des équations précédentes, que
\[
\frac{d^2y}{dt^2}-a_1\frac{d^2x}{dt^2}=0,
\]
\Folio{324}%
et, par conséquent, on aura
\[
\begin{vmatrix}
\dfrac{dx}{dt} & \dfrac{dy}{dt}\\ \noalign{\vskip .5em}
\dfrac{d^2x}{dt^2} & \dfrac{d^2y}{dt^2}
\end{vmatrix}=0
\]
C'est donc seulement pour les points de la courbe, vérifiant la relation précédente, que le contact de la tangente sera du second ordre; \emph{ce sont les points d'inflexion}.

Considérons, en second lieu, l'équation générale d'un cercle
\[
(x-a)^2+(y-b)^2-\mathrm{R}^2=0,
\]
avec les trois paramètres $a$, $b$, $\mathrm{R}$. On pourra les choisir de manière à avoir, en un point arbitrairement donné sur la courbe, un contact du second ordre. On devra avoir
\[
\begin{aligned}
(x-a)^2+(y-b)^2-\mathrm{R}^2&=0,\\
(x-a)\frac{dx}{dt}+(y-b)\frac{dy}{dt}&=0,\\
(x-a)\frac{d^2x}{dt^2}+(y-b)\frac{d^2y}{dt^2}+
\left(\frac{dx}{dt}\right)^2+\left(\frac{dy}{dt}\right)^2&=0.
\end{aligned}
\]
Les deux dernières équations donnent les coordonnées $(a,b)$ du centre du cercle osculateur, et la première fait connaître son rayon.

\emph{Le centre du cercle osculateur est situé sur la normale, au point où cette droite touche son enveloppe.} Prenons, en effet, l'équation de la normale
\[
(\mathrm{X}-x)\frac{dx}{dt}+(\mathrm{Y}-y)\frac{dy}{dt}=0.
\]

On obtiendra le point où elle touche son enveloppe en joignant à cette équation l'équation dérivée par rapport à $t$,
\[
(\mathrm{X}-x)\frac{d^2x}{dt^2}+(\mathrm{Y}-y)\frac{d^2y}{dt^2}
-\left(\frac{dx}{dt}\right)^2-\left(\frac{dy}{dt}\right)^2=0.
\]
Ces équations sont les mêmes que les précédentes en y faisant $\mathrm{X}=a$, $\mathrm{Y}=b$, ce qui démontre le théorème.

Si, en particulier, la courbe est donnée sous la forme
\[
y=\mathrm{F}(x),
\]
\Folio{325}%
on aura, pour les coordonnées $a$ et $b$ du centre du cercle osculateur au point $x_0$,
\[
\begin{aligned}
x_0-a+(y_0-b)\mathrm{F}'(x_0)&=0,\\
(y_0-b)\mathrm{F}''(x_0)+1+[\mathrm{F}'(x_0)]^2&=0.
\end{aligned}
\]
La dernière équation montre que $y_0-b$ est de signe contraire à $\mathrm{F}''(x_0)$. Or, si $\mathrm{F}''(x_0)>0$, la courbe tourne sa concavité vers les $y$ positifs; $y_0-b$ est alors négatif, c'est-à-dire que le point $(a,b)$ est du même côté que la courbe par rapport à la tangente dans le voisinage du point considéré. La même conclusion subsiste si $\mathrm{F}''(x_0)<0$.

Démontrons enfin que \emph{le cercle osculateur en un point $(x_0,y_0)$ d'une courbe est la position limite d'un cercle passant par ce point, et deux autres points infiniment voisins}. Soient, en effet, $t_0$, $t_0+h_1$, $t_0+h_2$ les valeurs de $t$ correspondant à ces trois points; $h_1$ et $h_2$ tendront vers zéro d'une manière arbitraire. En posant
\[
\lambda(t)=(x-a)^2+(y-b)^2-\mathrm{R}^2,
\]
on a
\[
\lambda(t_0)=0,\qquad\lambda(t_0+h_1)=0,\qquad\lambda(t_0+h_2)=0,
\]
équations qui peuvent s'écrire
\[
\begin{aligned}
\lambda(t_0)&=0,\\
\frac{\lambda(t_0+h_1)-\lambda(t_0)}{h_1}&=0,\\
\frac{1}{h_1-h_2}\left[\frac{\lambda(t_0+h_1)-\lambda(t_0)}{h_1}
-\frac{\lambda(t_0+h_2)-\lambda(t_0)}{h_2}\right]&=0.
\end{aligned}
\]
Elles deviennent, en développant,
\[
\begin{aligned}
\lambda(t_0)&=0,\\
\lambda'(t_0)+\frac{h_1}{1\mathbin{.}2}\lambda''(t_0)+\ldots&=0,\\
\lambda''(t_0)+\frac{h_1+h_2}{3}\lambda'''(t_0)+\ldots&=0;
\end{aligned}
\]
et pour $h_1=h_2=0$, on a
\[
\lambda(t_0)=0,\qquad\lambda'(t_0)=0,\qquad\lambda''(t_0)=0.
\]

Nous retrouvons ainsi les équations qui donnent le cercle osculateur.

\Para{6.} Cherchons l'expression du rayon du cercle osculateur. En
\Folio{326}%
résolvant les deux équations en $x-a$ et $y-b$ et portant dans l'expression de $\mathrm{R}^2$, on trouve de suite
\[
\mathrm{R}^2=\frac{\left[1+\left(\dfrac{dy}{dx}\right)^2\right]^3}
{\left(\dfrac{d^2y}{dx^2}\right)^2}.
\]

En un point d'inflexion, $\mathrm{R}$ est infini; le cercle osculateur se réduit à la tangente, qui a alors, comme nous l'avons dit, un contact du second ordre avec la courbe.

\Unit{12.II}
\begin{headc}
\textbf{II. --- Courbure des courbes planes. --- Développées\\et développantes.}
\end{headc}

\Para{7.} Au cercle osculateur se rattache immédiatement la notion de la courbure d'une courbe plane. Reprenons auparavant les formules précédemment obtenues, en introduisant explicitement les cosinus directeurs de la tangente et de la normale à la courbe.

On a, comme nous l'avons dit,
\[
\alpha=\frac{dx}{ds},\qquad\beta=\frac{dy}{ds},
\]
$\alpha$ et $\beta$ désignant les cosinus des angles faits par la tangente à la courbe, prise dans le sens des arcs croissants, avec les axes de coordonnées. L'équation de la normale s'écrit alors
\[
(\mathrm{X}-x)\alpha+(\mathrm{Y}-y)\beta=0;
\]
et, pour avoir les coordonnées du centre du cercle osculateur, il faut adjoindre l'équation
\[
(\mathrm{X}-x)\,d\alpha+(\mathrm{Y}-y)\,d\beta-ds=0.
\]
Puisque $\alpha\,d\alpha+\beta\,d\beta=0$, nous pouvons modifier la première équation, et nous avons alors le système
\[
\tag*{(2}
\left\{
\begin{aligned}
(\mathrm{X}-x)\,d\beta-(\mathrm{Y}-y)\,d\alpha&=0,\\
(\mathrm{X}-x)\,d\alpha+(\mathrm{Y}-y)\,d\beta&=ds;
\end{aligned}
\right.
\]
et, par suite, en faisant la somme des carrés,
\[
\mathrm{R}^2[(d\alpha)^2+(d\beta)^2]=ds^2\qquad\text{ou}\qquad
\frac{1}{\mathrm{R}^2}=\left(\frac{d\alpha}{ds}\right)^2+\left(\frac{d\beta}{ds}\right)^2.
\]

\Folio{327}%
Dans les calculs qui vont suivre, $\mathrm{R}$ va être considéré comme une quantité essentiellement positive. Introduisons maintenant les cosinus directeurs $\alpha'$ et $\beta'$ de la demi-droite $\mathrm{MI}$ qui va du point $\mathrm{M}$ de la courbe au centre $\mathrm{I}$ du cercle osculateur; nous aurons, $\mathrm{X}$, $\mathrm{Y}$ désignant toujours les coordonnées du centre $\mathrm{I}$,
\[
\frac{\mathrm{X}-x}{\mathrm{R}}=\alpha',\qquad\frac{\mathrm{Y}-y}{\mathrm{R}}=\beta';
\]
en substituant ces valeurs dans les équations (2), il vient
\[
\begin{aligned}
\beta'\,d\alpha-\alpha'\,d\beta&=0,\\
\alpha'\,d\alpha+\beta'\,d\beta&=\frac{ds}{\mathrm{R}};
\end{aligned}
\]
d'où
\[
\tag{3}
\frac{d\alpha}{ds}=\frac{\alpha'}{\mathrm{R}},\qquad
\frac{d\beta}{ds}=\frac{\beta'}{\mathrm{R}}.
\]

Aux deux formules précédentes, il est utile d'en adjoindre deux autres, donnant les différentielles de $\alpha'$ et $\beta'$. Les deux équations
\[
{\alpha'}^2+{\beta'}^2=1,\qquad\alpha\alpha'+\beta\beta'=0
\]
donnent en effet immédiatement
\[
\alpha'=\lambda\beta,\qquad\beta'=-\lambda\alpha,\qquad(\lambda=\pm1);
\]
par suite
\[
\tag{4}
\frac{d\alpha'}{ds}=-\frac{\alpha}{\mathrm{R}},\qquad
\frac{d\beta'}{ds}=-\frac{\beta}{\mathrm{R}}.
\]

Remarquons que la quantité désignée par $\lambda$ sera tantôt égale à $+1$, tantôt à $-1$~: elle sera égale à $+1$\Slp{p327a} quand, $\mathrm{MT}$ coïncidant avec $\mathrm{O}x$, $\mathrm{MI}$ coïncidera avec $\mathrm{O}y$; elle sera égale à $-1$ si, dans les mêmes conditions, $\mathrm{MI}$ coïncide avec le prolongement de $\mathrm{O}y$.

\Para{8.} Les formules fondamentales (3) et (4) obtenues, passons à la définition de la courbure d'une ligne plane. Soient le point $\mathrm{M}$ sur la courbe et $\mathrm{M}'$ un point infiniment voisin; nous menons les tangentes $\mathrm{MT}$ et $\mathrm{M}'\mathrm{T}'$; soit $\varepsilon$ leur angle infiniment petit. Le rapport
\[
\frac{\varepsilon}{\operatorname{arc}\mathrm{MM}'}
\]
\Folio{328}%
est dit \emph{la courbure moyenne de l'arc $\mathrm{MM}'$}, et sa limite est dite \emph{la courbure de la courbe en $\mathrm{M}$}.

La courbure est l'inverse d'une ligne. On appelle celle-ci le rayon de courbure $\rho$ de la courbe au point $\mathrm{M}$. Calculons $\frac{\varepsilon}{\Delta s}$, ou, ce qui reviendra au même pour passer à la limite, $\frac{\sin\varepsilon}{\Delta s}$. Les cosinus directeurs de la tangente en $\mathrm{M}'$ seront $\alpha+\Delta\alpha$ et $\beta+\Delta\beta$; donc
\[
\frac{\sin^2\varepsilon}{\Delta s^2}=\frac{(\alpha\,\Delta\beta-\beta\,\Delta\alpha)^2}{\Delta s^2}
\]
et, par suite,
\[
\frac{1}{\rho^2}=\frac{(\alpha\,d\beta-\beta\,d\alpha)^2}{ds^2}.
\]

Nous transformerons le second membre en employant l'identité
\[
(\alpha\,d\beta-\beta\,d\alpha)^2 =(\alpha^2+\beta^2)(d\alpha^2+d\beta^2)-(\alpha\,d\alpha+\beta\,d\beta)^2,
\]
et, comme $\alpha^2+\beta^2=1$, il en résulte
\[
\frac{1}{\rho^2}=\left(\frac{d\alpha}{ds}\right)^2+\left(\frac{d\beta}{ds}\right)^2.
\]

En nous reportant à l'expression du rayon du cercle osculateur, nous voyons que \emph{le rayon de courbure est égal au rayon du cercle osculateur}. Aussi le centre du cercle osculateur en un point est-il appelé le centre de courbure de la courbe en ce point.

\Para{9.} Les centres de courbure d'une courbe plane forment une courbe remarquable étudiée par Huygens, qui lui a donné le nom de \emph{développée}. La développée, d'après ce qui a été vu plus haut, est aussi l'enveloppe des normales. Une propriété fondamentale de la développée est relative à la longueur de son arc. Soient $(x_1,y_1)$ les coordonnées du centre de courbure au point $\mathrm{M}(x,y)$ de la courbe; on a
\[
x_1=x+\mathrm{R}\alpha',\qquad y_1=y+\mathrm{R}\beta',
\]
d'où, en différentiant et tenant compte des formules (4),
\[
dx_1=\alpha'\,d\mathrm{R},\qquad dy_1=\beta'\,d\mathrm{R};
\]
\Folio{329}%
donc, en appelant $s_1$ l'arc de la développée,
\[
ds_1^2=d\mathrm{R}^2.
\]

Tant que le rayon $\mathrm{R}$ varie dans le même sens, en comptant les arcs dans un sens convenable sur la développée $\Gamma$, on aura
\[
ds_1=d\mathrm{R}.
\]

Ainsi, si, de $\mathrm{M}$ en $\mathrm{M}'$, $\mathrm{R}$ varie dans le même sens,
\[
s'_1-s_1=\mathrm{R}'-\mathrm{R}.
\]
L'arc $\overline{\mathrm{II}'}$ de la développée est donc rectifiable (\emph{fig.}~16); il est égal à la différence $\overline{\mathrm{M}'\mathrm{I}'}-\overline{\mathrm{MI}}$. On ne devra pas oublier que le résultat précédent suppose essentiellement que le rayon de courbure varie dans le même sens quand on va de $\mathrm{M}$ en $\mathrm{M}'$.

\begin{center}
{\small Fig. 16.}\par\nobreak\smallskip
\begin{tikzpicture}[x=0.69cm,y=0.69cm,line cap=round,line join=round]
  \coordinate (M) at (1.96,6.06);
  \coordinate (Mp) at (5.02,8.06);
  \coordinate (I) at (5.70,3.10);
  \coordinate (Ip) at (6.68,1.58);
  \draw[line width=0.56pt]
    (1.12,4.59).. controls (1.34,5.17) and (1.60,5.60)..(M)
    .. controls (2.65,6.93) and (3.85,7.75)..(Mp)
    .. controls (5.66,8.23) and (6.34,8.27)..(6.99,8.22);
  \draw[line width=0.56pt]
    (4.02,3.68).. controls (4.65,3.68) and (5.22,3.48)..(I)
    .. controls (6.17,2.73) and (6.51,2.24)..(Ip)
    .. controls (6.82,1.04) and (6.81,0.48)..(6.66,-0.02);
  \draw[line width=0.40pt] (M)--(I) (Mp)--(Ip);
  \draw[line width=0.40pt] (1.93,6.02)--(1.99,6.10)
    (4.97,8.05)--(5.07,8.07) (5.67,3.06)--(5.73,3.14)
    (6.63,1.57)--(6.73,1.59);
  \node[above left,inner sep=0.5pt] at (M) {$\mathrm{M}$};
  \node[above left,inner sep=0.5pt] at (Mp) {$\mathrm{M}'$};
  \node[below left,inner sep=1pt] at (I) {$\mathrm{I}$};
  \node[left,inner sep=2pt] at (Ip) {$\mathrm{I}'$};
  \node[right,inner sep=1pt] at (1.12,4.59) {$(\mathrm{C})$};
  \node[left,inner sep=2pt] at (4.02,3.68) {$(\Gamma)$};
\end{tikzpicture}
\end{center}

On peut encore traduire la propriété de la développée sous la forme géométrique suivante. Imaginons qu'un fil soit enroulé sur la développée $\Gamma$, à partir d'un point arbitraire $\mathrm{A}$, et s'en détache au point $\mathrm{I}'$ pour suivre la tangente $\mathrm{I}'\mathrm{M}'$. On coupe ce fil en $\mathrm{M}'$ et on l'enroule sur la courbe $\Gamma$ en le maintenant toujours tendu; son extrémité libre décrira la courbe $\mathrm{C}$.

Réciproquement, la courbe $\mathrm{C}$ est dite la \emph{développante} de la courbe $\Gamma$. Prenant une courbe arbitraire $\Gamma$, si l'on porte sur chaque tangente à cette courbe une longueur $\overline{\mathrm{IM}}=l$, $l$ étant définie par la relation
\Folio{330}%
\[
l+s=\mathrm{const.},
\]
où $s$ est l'arc $\widehat{\mathrm{AI}}$ de la courbe comptée à partir d'une origine $\mathrm{A}$ arbitraire, le lieu du point $\mathrm{M}$ sera une courbe normale aux tangentes de la courbe $\Gamma$.

Une courbe a une infinité de développantes qui correspondent aux diverses valeurs de la constante; ces développantes sont des courbes parallèles.

\Para{10.} Nous avons trouvé, pour le rayon de courbure, l'expression
\[
\mathrm{R}=\frac{\left[1+\left(\dfrac{dy}{dx}\right)^2\right]^{\frac{3}{2}}}{\dfrac{d^2y}{dx^2}},
\]
en prenant pour $\mathrm{R}$ la valeur absolue du second membre. Nous avons dit que cette expression offre une particularité intéressante pour un point d'inflexion; le dénominateur s'annulant, le rayon de courbure est infini. Le cas où le point considéré de la courbe est un point de rebroussement de première espèce est digne aussi de remarque. Pour un tel point supposé placé à l'origine des coordonnées, avec l'axe des $x$ pour tangente, on a
\[
y=ax^{\frac{3}{2}}+bx^2+\ldots\qquad(a\ne0).
\]
$\frac{dy}{dx}$ restera donc fini pour $x=0$, mais $\frac{d^2y}{dx^2}$ deviendra infini. On a donc, en un point de rebroussement de première espèce, $\mathrm{R}=0$. La développée d'une courbe passe donc par ses points de rebroussement de première espèce.

Cherchons, d'une manière générale, la relation entre le rayon de courbure d'une courbe et celui de sa développée au point correspondant. Les angles dont tournent les tangentes à l'une et l'autre courbe étant les mêmes, on a, en désignant par $\rho$ le rayon de courbure de la développée,
\[
\frac{\rho}{\mathrm{R}}=\frac{ds_1}{ds},
\]
en prenant la valeur absolue du second membre; mais, puisque
\Folio{331}%
$ds_1=d\mathrm{R}$, nous pouvons écrire
\[
\rho=\mathrm{R}\frac{d\mathrm{R}}{ds},
\]
en prenant, dans le second membre, la valeur absolue de $\frac{d\mathrm{R}}{ds}$, si l'on veut avoir $\rho$ positif. Une conclusion intéressante découle immédiatement de cette formule. Quand le rayon de courbure passe par un maximum ou un minimum, on a
\[
\frac{d\mathrm{R}}{ds}=0
\]
et, par suite,
\[
\rho=0.
\]
La développée, ayant un rayon de courbure nul, aura donc, en général, un point de rebroussement de première espèce. On peut vérifier cette conclusion sur la développée de l'ellipse; pour les sommets de l'ellipse, son rayon de courbure passe par un maximum ou un minimum, et dans la développée correspond un point de rebroussement. On vérifiera aussi que l'arc de la développée, qui comprend un point de rebroussement, n'est plus égal à la différence des rayons de courbure extrêmes de la courbe initiale, ce qui justifie la restriction sur laquelle nous avons insisté plus haut.

\Para{11.} Reprenons les formules (3) et (4) du \S~7~:
\[
\begin{aligned}
\frac{d\alpha}{ds}&=\frac{\alpha'}{\mathrm{R}},&
\frac{d\beta}{ds}&=\frac{\beta'}{\mathrm{R}};\\
\frac{d\alpha'}{ds}&=-\frac{\alpha}{\mathrm{R}},&
\frac{d\beta'}{ds}&=-\frac{\beta}{\mathrm{R}}.
\end{aligned}
\]
On a d'ailleurs
\[
\alpha'=\pm\beta,\qquad\beta'=\mp\alpha,
\]
les signes se correspondant.

Ces formules permettent de traiter un problème intéressant. Supposons que l'on se donne l'expression du rayon de courbure $\mathrm{R}$ en fonction de l'arc $s$, et cherchons à déterminer la courbe. On aura
\[
\frac{d(\alpha+i\alpha')}{ds}=\frac{\alpha'-i\alpha}{\mathrm{R}}\qquad(i=\sqrt{-1}),
\]
\Folio{332}%
ou, en posant $\alpha+i\alpha'=u$,
\[
\frac{du}{ds}=-\frac{iu}{\mathrm{R}};
\]
donc
\[
\frac{du}{u}=-i\frac{ds}{\mathrm{R}},
\]
par suite
\[
u=\mathrm{C}e^{-i\int\frac{ds}{\mathrm{R}}}\qquad
\text{($\mathrm{C}$ désignant une constante)}
\]
et, en posant $\mathrm{C}=\mathrm{A}+\mathrm{B}i$ et $\int_0^s\frac{ds}{\mathrm{R}}=\sigma$ ($\sigma$ sera une fonction déterminée de $s$),
\[
\alpha+i\alpha'=(\mathrm{A}+i\mathrm{B})(\cos\sigma-i\sin\sigma).
\]

Nous obtenons donc
\[
\begin{aligned}
\alpha&=\mathrm{A}\cos\sigma+\mathrm{B}\sin\sigma,\\
\alpha'&=\mathrm{B}\cos\sigma-\mathrm{A}\sin\sigma;
\end{aligned}
\]
et, puisque $\alpha^2+{\alpha'}^2=1$, il faudra que $\mathrm{A}^2+\mathrm{B}^2=1$.

Telle est la solution générale du problème; pour $\beta$ et $\beta'$, on prendra
\[
\beta=\pm\alpha',\qquad\beta'=\mp\alpha.
\]

Prenons pour origine des coordonnées un point de la courbe, pour axe des $x$ la tangente et pour axe des $y$ la normale~: on aura
\[
\alpha=1,\qquad\alpha'=0\qquad\text{pour}\qquad s=\sigma=0;
\]
nous prendrons alors
\[
\mathrm{A}=1,\qquad\mathrm{B}=0,
\]
et par suite
\[
\alpha=\cos\sigma,\qquad\alpha'=-\sin\sigma.
\]

Si, de plus, on veut que
\[
\beta=0,\qquad\beta'=1\qquad\text{pour}\qquad s=0,
\]
on devra prendre
\[
\beta=\sin\sigma,\qquad\beta'=\cos\sigma.
\]

Cherchons enfin les valeurs de $x$ et $y$. Des relations
\[
dx=\alpha\,ds,\qquad dy=\beta\,ds
\]
\Folio{333}%
on conclut
\[
x=\int_0^s\cos\sigma\,ds,\qquad y=\int_0^s\sin\sigma\,ds,
\]
formules qui résolvent le problème à l'aide de trois quadratures.

Soit, comme application, $\mathrm{R}$ constant et égal à $\mathrm{R}_0$; on aura alors
\[
\sigma=\frac{s}{\mathrm{R}};\qquad
x=\int_0^s\cos\frac{s}{\mathrm{R}}\,ds,\qquad
y=\int_0^s\sin\frac{s}{\mathrm{R}}\,ds;
\]
donc
\[
x=\mathrm{R}\sin\frac{s}{\mathrm{R}},\qquad
y=-\mathrm{R}\cos\frac{s}{\mathrm{R}}+\mathrm{R}:
\]
la courbe sera le cercle représenté par l'équation
\[
x^2+(y-\mathrm{R})^2=\mathrm{R}^2.
\]
Le cercle est donc la seule courbe plane dont le rayon de courbure soit constant, résultat que donnerait immédiatement d'ailleurs le théorème relatif à la développée. Dans celle-ci, en effet, la longueur de l'arc sera nulle et elle se réduira à un point.

Comme seconde application, soit $\frac{1}{\mathrm{R}}=2\mu s$. Nous aurons $\sigma=\mu s^2$, et
\[
x=\int_0^s\cos(\mu s^2)\,ds,\qquad y=\int_0^s\sin(\mu s^2)\,ds.
\]

Ces quadratures ne peuvent être effectuées, mais il est néanmoins facile de construire la courbe en se rappelant que, lorsque $s$ augmente indéfiniment, ces deux intégrales tendent vers une limite (Chap.~I, \S~16). La courbe se compose de deux branches symétriques relativement à l'origine et tournant chacune autour d'un point asymptote.

\Para{12.} Nous terminerons ce que nous avons à dire sur la courbure des courbes planes, en donnant une construction géométrique du centre de courbure en un point d'une ellipse (\emph{fig.}~17). Menons les normales en $\mathrm{M}$ et au point infiniment voisin $\mathrm{M}'$; soit $\mathrm{O}$ leur point de rencontre. En posant
\[
\widehat{\mathrm{FMO}}=\widehat{\mathrm{F}'\mathrm{MO}}=\alpha\qquad\text{et}\qquad
\widehat{\mathrm{F}'\mathrm{M}'\mathrm{O}}=\alpha',
\]
\Folio{334}%
et désignant par $\widehat{\mathrm{O}}$, $\widehat{\mathrm{F}}$ et $\widehat{\mathrm{F}'}$ les angles $\widehat{\mathrm{MOM}'}$, $\widehat{\mathrm{MFM}'}$, $\widehat{\mathrm{M}'\mathrm{F}'\mathrm{M}}$, on a
\[
\begin{aligned}
\widehat{\mathrm{F}}+\alpha&=\widehat{\mathrm{O}}+\alpha',\\
\widehat{\mathrm{F}'}+\alpha'&=\widehat{\mathrm{O}}+\alpha,
\end{aligned}
\]
d'où
\[
\widehat{\mathrm{F}}+\widehat{\mathrm{F}'}=2\widehat{\mathrm{O}},
\]
et, en divisant par $\Delta s=\operatorname{arc}\mathrm{MM}'$,
\[
\frac{\widehat{\mathrm{F}}}{\Delta s}+\frac{\widehat{\mathrm{F}'}}{\Delta s} =\frac{\widehat{2\mathrm{O}}}{\Delta s}.
\]

Quand $\mathrm{M}'$ se rapproche de $\mathrm{M}$, le second membre tend vers $\frac{2}{\mathrm{R}}$,
\begin{center}
{\small Fig. 17.}\par\nobreak\smallskip
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \coordinate (F) at (-2.66963,0);
  \coordinate (Fp) at (2.66963,0);
  \coordinate (M) at (1.66115,2.06801);
  \coordinate (Mp) at (2.37541,1.73896);
  \coordinate (N) at (0.93941,0);
  \coordinate (K) at (-1.14568,0.72771);
  \coordinate (O) at (0.20569,-2.10231);
  \draw[line width=0.55pt] (0,0) ellipse (3.55 and 2.34);
  \draw[line width=0.40pt] (-3.55,0)--(3.55,0)
    (F)--(M)--(Fp)--(Mp)--(F)
    (M)--(O) (Mp)--(O)--(0.07170,-2.33952)
    (N)--(K)--(O);
  \draw[densely dotted] (M) ++(-154.47:0.51)
    arc[start angle=-154.47,end angle=-109.24,radius=0.51];
  \draw[densely dotted] (Mp) ++(-141.29:0.43)
    arc[start angle=-141.29,end angle=-80.40,radius=0.43];
  \node at (1.18,1.61) {$\alpha$};
  \node at (2.35,0.96) {$\alpha'$};
  \node[below,inner sep=1.5pt] at (F) {$\mathrm{F}$};
  \node[below,inner sep=1.5pt] at (Fp) {$\mathrm{F}'$};
  \node[above,inner sep=1pt] at (M) {$\mathrm{M}$};
  \node[above right,inner sep=0.8pt] at (Mp) {$\mathrm{M}'$};
  \node[above left,inner sep=1pt] at (N) {$\mathrm{N}$};
  \node[above left,inner sep=1pt] at (K) {$\mathrm{K}$};
  \node[right,inner sep=1.2pt] at (O) {$\mathrm{O}$};
\end{tikzpicture}
\end{center}
$\mathrm{R}$ étant le rayon de courbure de l'ellipse en $\mathrm{M}$. D'autre part, la considération du triangle $\mathrm{FMM}'$ donne de suite
\[
\lim\frac{\widehat{\mathrm{F}}}{\Delta s}=\frac{\cos\alpha}{r}
\qquad(\overline{\mathrm{FM}}=r),
\]
et pareillement on a
\[
\lim\frac{\widehat{\mathrm{F}'}}{\Delta s}=\frac{\cos\alpha'}{r'}
\qquad(\overline{\mathrm{F}'\mathrm{M}}=r').
\]

Nous avons donc la formule
\[
\frac{2}{\mathrm{R}}=\cos\alpha\left(\frac{1}{r}+\frac{1}{r'}\right),
\]
ou enfin
\[
\frac{1}{\mathrm{R}}=\frac{a\cos\alpha}{rr'},
\]
$2a$ désignant le grand axe de l'ellipse.

\Folio{335}%
A la place du produit $rr'$, introduisons la longueur $\overline{\mathrm{MN}}$, $\mathrm{N}$ étant le point de rencontre de la normale avec le grand axe. On a immédiatement
\[
\frac{\overline{\mathrm{MN}}}{r}=\frac{2r'\cos\alpha}{2a},
\]
et, par suite, on obtient la formule
\[
\mathrm{R}=\frac{\overline{\mathrm{MN}}}{\cos^2\alpha}.
\]

A l'aide de cette formule, on justifiera aisément la construction suivante du centre de courbure au point $\mathrm{M}$; on élève en $\mathrm{N}$ la perpendiculaire à $\mathrm{MN}$, et, au point de rencontre $\mathrm{K}$ de cette perpendiculaire avec $\mathrm{MF}$, on élève la perpendiculaire $\mathrm{KO}$ au rayon vecteur $\mathrm{MF}$; le point de rencontre $\mathrm{O}$ de cette droite $\mathrm{KO}$ avec la normale $\mathrm{MN}$ est le centre de courbure cherché.

\Unit{12.III}
\begin{headc}\textbf{III. --- Contact des courbes gauches. --- Contact des courbes et des surfaces.}\end{headc}

\Para{13.} La théorie du contact de deux courbes gauches est entièrement semblable à celle du contact des courbes planes. Soient $\mathrm{C}$ et $\mathrm{C}'$ deux courbes gauches ayant un point commun $\mathrm{M}$; on dira qu'elles ont en $\mathrm{M}$ un contact d'ordre $n$, lorsqu'à un point $\mathrm{A}$ de $\mathrm{C}$ infiniment voisin de $\mathrm{M}$, on pourra faire correspondre sur $\mathrm{C}'$ un point $\mathrm{A}'$ infiniment voisin de $\mathrm{M}$ tel que la distance $\mathrm{AA}'$ soit d'ordre $n+1$ relativement à la corde ou à l'arc $\mathrm{MA}$.

Prenons d'abord d'une manière générale les deux courbes représentées par les équations
\[
\begin{array}{l@{\qquad}lll}(\mathrm{C})&x=f(t),&y=\varphi(t),&z=\psi(t);\\(\mathrm{C}')&x=\mathrm{F}(u),&y=\Phi(u),&z=\Psi(u);\end{array}
\]
le point commun $\mathrm{M}$ correspond à $t=t_0$, $u=u_0$. On suppose, comme il est permis, que les trois dérivées $f'$, $\varphi'$ et $\psi'$ ne s'annulent pas simultanément pour $t=t_0$, et de même pour $\mathrm{F}'(u_0)$, $\Phi'(u_0)$ et $\Psi'(u_0)$.

Nous suivons maintenant la même marche que pour les courbes planes; soit encore
\[
u-u_0=\lambda_1(t-t_0)+\lambda_2(t-t_0)^2+\ldots+\lambda_n(t-t_0)^n+\ldots
\]
\Folio{336}%
la relation entre $u$ et $t$ qui définira la correspondance entre $\mathrm{A}$ et $\mathrm{A}'$. Nous devons déterminer les coefficients $\lambda$ de manière que $x'-x$, $y'-y$, $z'-z$ soient infiniment petits d'ordre $n+1$ par rapport à $t-t_0$. Nous avons ainsi trois groupes de $n$ équations, dont j'écris le premier
\[
\begin{array}{@{}l@{}}\lambda_1 \mathrm{F}'(u_0)-f'(t_0)=0,\\\noalign{\vskip 5pt}\displaystyle\lambda_2 \mathrm{F}'(u_0)+\frac{\lambda_1^2}{1.2}\mathrm{F}''(u_0)-\frac{1}{1.2}f''(t_0)=0,\\\noalign{\vskip 5pt}\hbox to 16em{\dotfill},\end{array}
\]
les deux autres s'obtenant en remplaçant respectivement $\mathrm{F}$ et $f$ par $\Phi$ et $\varphi$, puis par $\Psi$ et $\psi$.

Les trois dérivées $\mathrm{F}'(u_0)$, $\Phi'(u_0)$, $\Psi'(u_0)$ n'étant pas nulles à la fois, il y aura au moins un de ces groupes qu'on pourra résoudre par rapport à $\lambda_1,\lambda_2,\ldots,\lambda_n$. Si, par exemple, $\mathrm{F}'(u_0)$ est différent de zéro, on pourra se servir du premier groupe : la première équation donnera $\lambda_1$, la seconde $\lambda_2$, et ainsi de suite, le coefficient de la nouvelle inconnue à déterminer n'étant jamais nul, puisqu'il est toujours égal à $\mathrm{F}'(u_0)$.

En substituant les valeurs ainsi trouvées de $\lambda_1,\lambda_2,\ldots,\lambda_n$ dans les deux autres groupes, \emph{on aura les $2n$ conditions nécessaires et suffisantes pour que les deux courbes aient au point commun $\mathrm{M}$ un contact d'ordre $n$}. Le même calcul que plus haut montre que le rapport $\dfrac{\mathrm{MA}}{\mathrm{MA}'}$ a l'unité pour limite.

Dans la pratique, les équations des deux courbes pourront être données sous une forme plus simple. Supposons, par exemple, que la fonction $\mathrm{F}$ coïncide avec la fonction $f$ et que $t_0=u_0$. Les équations des deux courbes sont alors
\[
\begin{array}{lll}x=f(t),&y=\varphi(t),&z=\psi(t);\\x=\mathrm{F}(u),&y=\Phi(u),&z=\Psi(u).\end{array}
\]

On a d'ailleurs
\[
\varphi(t_0)=\Phi(t_0)\qquad\text{et}\qquad\psi(t_0)=\Psi(t_0).
\]

Le premier groupe d'équations donne alors
\[
\lambda_1=1,\qquad\lambda_2=\lambda_3=\ldots=\lambda_n=0.
\]

\Folio{337}%
Par conséquent
\[
u-u_0=t-t_0+\lambda_{n+1}(t-t_0)^{n+1}+\ldots.
\]

Pour que les différences $y'-y$ et $z'-z$ soient d'ordre $n+1$, on voit donc de suite qu'il est nécessaire et suffisant que les fonctions $\Phi(u)$ et $\varphi(t)$ aient mêmes dérivées jusqu'à l'ordre $n$ pour $u=t=t_0$, et de même pour $\Psi(u)$ et $\psi(t)$.

Supposons, en second lieu, que la courbe $\mathrm{C}'$ soit définie par les deux équations
\[
\begin{gathered}\mathrm{F}_1(x,y,z)=0,\\\mathrm{F}_2(x,y,z)=0.\end{gathered}
\]

Les conditions de contact d'ordre $n$ avec la courbe $\mathrm{C}$,
\[
x=f(t),\qquad y=\varphi(t),\qquad z=\psi(t),
\]
au point $(x_0,y_0,z_0)$ correspondant à $t=t_0$, s'obtiennent par la même règle pratique que nous avons donnée pour les courbes planes : dans $\mathrm{F}_1$ et $\mathrm{F}_2$ on remplace $x,y,z$ par $f(t)$, $\varphi(t)$ et $\psi(t)$; \emph{les deux fonctions ainsi obtenues}
\[
\mathrm{F}_1[f(t),\varphi(t),\psi(t)]\qquad\text{et}\qquad \mathrm{F}_2[f(t),\varphi(t),\psi(t)]
\]
\emph{doivent s'annuler pour $t=t_0$ ainsi que leurs $n$ premières dérivées.}

\Para{14.} Passons maintenant au contact d'une courbe et d'une surface. Étant données une courbe $\mathrm{C}$ et une surface $\mathrm{S}$ ayant un point commun $\mathrm{M}$, nous dirons que la courbe et la surface ont en ce point un contact d'ordre $n$, lorsqu'à un point $\mathrm{A}$ de la courbe $\mathrm{C}$ infiniment voisin de $\mathrm{M}$ on pourra faire correspondre sur la surface un point $\mathrm{A}'$ infiniment voisin de $\mathrm{M}$, tel que la distance $\mathrm{AA}'$ soit un infiniment petit d'ordre $n+1$ par rapport à $\mathrm{MA}$.

Suivons toujours la même méthode. Soient la courbe $\mathrm{C}$ définie par les équations
\[
x=f(t),\qquad y=\varphi(t),\qquad z=\psi(t)
\]
et la surface par les équations
\[
x=\mathrm{F}(u,v),\qquad y=\Phi(u,v),\qquad z=\Psi(u,v).
\]

\Folio{338}%
Soient $t=t_0$, $u=u_0$, $v=v_0$ les valeurs des paramètres donnant le point commun $\mathrm{M}$. On suppose que $f'(t_0)$, $\varphi'(t_0)$ et $\psi'(t_0)$ ne sont pas nuls à la fois et que les trois déterminants fonctionnels (\emph{voir} Chap.~XI, \S~\textbf{1})
\[
\frac{\mathrm{D}(\mathrm{F},\Phi)}{\mathrm{D}(u,v)},\qquad\frac{\mathrm{D}(\Phi,\Psi)}{\mathrm{D}(u,v)},\qquad\frac{\mathrm{D}(\Psi,\mathrm{F})}{\mathrm{D}(u,v)}
\]
ne s'annulent pas tous trois pour $u=u_0$, $v=v_0$.

Pour établir une correspondance entre $\mathrm{A}$ et $\mathrm{A}'$, nous devons définir $u$ et $v$ en fonction de $t$. Soient donc les développements
\[
\begin{aligned}u-u_0&=\lambda_1(t-t_0)+\lambda_2(t-t_0)^2+\ldots+\lambda_n(t-t_0)^n+\ldots,\\v-v_0&=\mu_1(t-t_0)+\mu_2(t-t_0)^2+\ldots+\mu_n(t-t_0)^n+\ldots.\end{aligned}
\]

Écrivons encore que chacune des différences $x'-x$, $y'-y$ et $z'-z$ est un infiniment petit d'ordre $n+1$ par rapport à $t-t_0$. Or on a
\[
\begin{aligned}x&=f(t_0)+(t-t_0)f'(t_0)+\frac{(t-t_0)^2}{1.2}f''(t_0)+\ldots,\\x'&=\mathrm{F}(u_0,v_0)+\left[(u-u_0)\frac{\partial \mathrm{F}}{\partial u_0}+(v-v_0)\frac{\partial \mathrm{F}}{\partial v_0}\right]+\ldots,\end{aligned}
\]
et, en remplaçant $u-u_0$ et $v-v_0$ par leurs développements, nous avons à annuler dans $x'-x$ les coefficients des $n$ premières puissances de $t-t_0$. Il vient ainsi un premier groupe de $n$ équations entre les $2n$ inconnues $\lambda_1,\ldots,\lambda_n,\mu_1,\ldots,\mu_n$,
\[
\begin{array}{@{}l@{}}\displaystyle\lambda_1\frac{\partial \mathrm{F}}{\partial u_0}+\mu_1\frac{\partial \mathrm{F}}{\partial v_0}-f'(t_0)=0,\\\noalign{\vskip 5pt}\displaystyle\lambda_2\frac{\partial \mathrm{F}}{\partial u_0}+\mu_2\frac{\partial \mathrm{F}}{\partial v_0}+\frac{1}{1.2}\left(\lambda_1^2\frac{\partial^2 \mathrm{F}}{\partial u_0^2}+2\lambda_1\mu_1\frac{\partial^2 \mathrm{F}}{\partial u_0\,\partial v_0}+\mu_1^2\frac{\partial^2 \mathrm{F}}{\partial v_0^2}\right)-f''(t_0)=0.\Sic{p338a}\\\noalign{\vskip 5pt}\hbox to 16em{\dotfill}\end{array}
\]

On a de la même manière deux autres groupes relatifs à $y'-y$ et à $z'-z$.

Nous avons donc $3n$ équations entre $2n$ inconnues. Supposons, par exemple, que le déterminant fonctionnel $\dfrac{\mathrm{D}(\mathrm{F},\Phi)}{\mathrm{D}(u,v)}$ ne s'annule pas pour $u=u_0$, $v=v_0$. Les deux premiers groupes permettront de déterminer les $\lambda$ et les $\mu$; en effet, la première équation du premier groupe et la première du second groupe permettent de
\Folio{339}%
déterminer $\lambda_1$ et $\mu_1$, les secondes nous donneront $\lambda_2$ et $\mu_2$ et ainsi de suite, sans qu'on soit jamais arrêté puisque le déterminant des équations du premier degré en $\lambda_i$ et $\mu_i$ ($i$ étant quelconque) qu'on a à résoudre est toujours $\dfrac{\mathrm{D}(\mathrm{F},\Phi)}{\mathrm{D}(u_0,v_0)}$. En portant les valeurs trouvées dans le troisième groupe, \emph{on aura les $n$ conditions nécessaires et suffisantes pour que $\mathrm{C}$ et $\mathrm{S}$ aient au point commun $\mathrm{M}$ un contact d'ordre $n$}; la solution de la question est donc complète.

\Para{15.} Les résultats sont particulièrement simples lorsque, la courbe étant définie par les équations
\[
x=f(t),\qquad y=\varphi(t),\qquad z=\psi(t),
\]
la surface est définie par
\[
x=f(u),\qquad y=\varphi(v),\qquad z=\Psi(u,v),
\]
le point commun correspondant à des valeurs $t_0=u_0=v_0$ des paramètres. Les deux premiers groupes donnent dans ce cas
\[
\begin{aligned}\lambda_1&=1,\qquad\lambda_2=\lambda_3=\ldots=\lambda_n=0,\\\mu_1&=1,\qquad\mu_2=\mu_3=\ldots=\mu_n=0.\end{aligned}
\]

Si on le préfère, on peut vérifier immédiatement que ces valeurs prises \emph{a priori} satisfont à la question; ce seront les seules, puisque les équations en $\lambda$ et $\mu$ n'admettent qu'un système de solutions. On a donc
\[
\begin{aligned}u-u_0&=t-t_0+\lambda_{n+1}(t-t_0)^{n+1}+\ldots,\\v-v_0&=t-t_0+\mu_{n+1}(t-t_0)^{n+1}+\ldots;\end{aligned}
\]
en portant ces valeurs dans
\[
\Psi(u,v)-\psi(t),
\]
les termes en $t-t_0$ jusqu'à la puissance $n$ disparaîtront, si
\[
\Psi(t,t)-\psi(t),
\]
qui s'annule pour $t=t_0$, a en outre ses $n$ premières dérivées nulles pour cette valeur de $t$.

Supposons enfin la surface représentée par l'équation
\[
\mathrm{F}(x,y,z)=0.
\]

\Folio{340}%
Les conditions de contact s'obtiennent par la même règle pratique que nous avons donnée pour les courbes planes : dans $\mathrm{F}$ on remplace $x,y,z$ par les fonctions $f(t)$, $\varphi(t)$ et $\psi(t)$.

La fonction de $t$ ainsi obtenue s'annule ainsi que ses $n$ premières dérivées pour $t=t_0$, si la courbe et la surface ont en $(x_0,y_0,z_0)$ un contact d'ordre $n$.

\Para{16.} Faisons quelques applications de cette théorie du contact de deux courbes ou d'une courbe et d'une surface. Pour une courbe gauche donnée et en un point donné de cette courbe, la notion de courbe ou de surface osculatrice appartenant à une famille dépendant d'un certain nombre de paramètres arbitraires ne diffère pas de la notion correspondante pour les courbes planes. On cherchera à déterminer les paramètres arbitraires de manière que l'ordre de contact soit le plus élevé possible : la courbe ou la surface sera dite alors \emph{osculatrice}.

Prenons l'équation générale d'un plan
\[
\mathrm{A}x+\mathrm{B}y+\mathrm{C}z+\mathrm{D}=0;
\]
il dépend de trois paramètres arbitraires. On pourra donc, en général, déterminer un plan ayant avec une courbe donnée en un point donné un contact du second ordre. En appliquant la règle du paragraphe précédent, on aura
\[
\tag{6}\left\{\begin{aligned}{}&\mathrm{A}\frac{dx}{dt}+\mathrm{B}\frac{dy}{dt}+\mathrm{C}\frac{dz}{dt}=0,\\[3pt]&\mathrm{A}\frac{d^2x}{dt^2}+\mathrm{B}\frac{d^2y}{dt^2}+\mathrm{C}\frac{d^2z}{dt^2}=0,\end{aligned}\right.
\]
le paramètre $t$ ayant la valeur correspondant au point considéré $\mathrm{M}$ sur la courbe. Ces deux équations donneront des quantités proportionnelles à $\mathrm{A},\mathrm{B},\mathrm{C}$, et, par conséquent, la direction du plan osculateur qui, passant par $\mathrm{M}$, se trouve ainsi complètement déterminé. Nous avons déjà rencontré ce plan (Chap.~XI, \S~\textbf{5}), en cherchant à faire passer par chaque point d'une courbe gauche un plan dont la caractéristique soit la tangente. Nous pouvons donc dire que \emph{la surface enveloppe des plans osculateurs d'une courbe gauche est la développable formée par ses tangentes.}

Le contact du plan osculateur avec la courbe en un point
\Folio{341}%
quelconque est du second ordre. Ce contact peut-il être d'ordre supérieur? Il faudrait pour cela que l'on eût
\[
\mathrm{A}\frac{d^3x}{dt^3}+\mathrm{B}\frac{d^3y}{dt^3}+\mathrm{C}\frac{d^3z}{dt^3}=0.
\]

Cette équation, rapprochée des équations (6), donne
\[
\tag{7}\begin{vmatrix}dx&dy&dz\\d^2x&d^2y&d^2z\\d^3x&d^3y&d^3z\end{vmatrix}=0,
\]
relation qui ne sera vérifiée que pour certaines valeurs du paramètre $t$. Les valeurs de $t$ satisfaisant à cette équation donnent sur la courbe des points où le contact du plan osculateur est du troisième ordre. Ces points sont analogues aux points d'inflexion des courbes planes; on les appelle \emph{les points où le plan osculateur est stationnaire}.

En général, le plan osculateur à une courbe en un point est traversé par la courbe. En effet, désignons par $\mathrm{A},\mathrm{B},\mathrm{C}$ les coefficients du plan osculateur tirés des équations (6), c'est-à-dire
\[
\mathrm{A}=\frac{dy}{dt}\frac{d^2z}{dt^2}-\frac{dz}{dt}\frac{d^2y}{dt^2},
\]
et les expressions analogues pour $\mathrm{B}$ et $\mathrm{C}$. Les coordonnées $x,y,z$ d'un point quelconque de la courbe sont des fonctions du paramètre; si l'on donne à $t$ un accroissement très petit $h$, on aura, pour des valeurs de $h$ de signes différents, des points qui seront sur la courbe de part et d'autre du point correspondant à la valeur $t$ du paramètre. Ceci posé, soit l'équation du plan osculateur
\[
\mathrm{A}(\mathrm{X}-x)+\mathrm{B}(\mathrm{Y}-y)+\mathrm{C}(\mathrm{Z}-z)=0.
\]

Substituons dans le premier membre de l'équation de ce plan aux coordonnées $\mathrm{X},\mathrm{Y},\mathrm{Z}$ les coordonnées d'un point de la courbe infiniment voisin du point $(x,y,z)$, à savoir
\[
\mathrm{X}=x+h\frac{dx}{dt}+\frac{h^2}{1.2}\frac{d^2x}{dt^2}+\frac{h^3}{1.2.3}\frac{d^3x}{dt^3}+\ldots,
\]
et de même pour $\mathrm{Y}$ et $\mathrm{Z}$; le résultat de substitution sera
\[
\frac{h^3}{6}\left(\mathrm{A}\frac{d^3x}{dt^3}+\mathrm{B}\frac{d^3y}{dt^3}+\mathrm{C}\frac{d^3z}{dt^3}\right)+\ldots.
\]

\Folio{342}%
Si le point n'est pas un point où le plan osculateur soit stationnaire, le coefficient de $h^3$ ne sera pas nul et, par conséquent, le signe de ce résultat de substitution sera variable avec le signe de $h$, \emph{c'est-à-dire que le plan osculateur traverse la courbe}.

Du calcul précédent résulte encore que la distance au plan osculateur d'un point de la courbe, infiniment voisin du point de contact, est du troisième ordre.

Démontrons, enfin, une dernière propriété du plan osculateur qui pourrait lui servir de définition. Ce plan peut être considéré comme la limite d'un plan passant par un point $\mathrm{M}$ d'une courbe gauche et deux points infiniment voisins $\mathrm{M}'$ et $\mathrm{M}''$ de la courbe, qui tendent vers $\mathrm{M}$ d'une manière quelconque. Soit, en effet,
\[
\mathrm{A}x+\mathrm{B}y+\mathrm{C}z+\mathrm{D}=0
\]
l'équation d'un plan. Désignons par $\lambda(t)$ le résultat de la substitution dans le premier membre des coordonnées du point $\mathrm{M}$. Si $t+h$ et $t+h'$ désignent les coordonnées\Sic{p342a} de $\mathrm{M}'$ et $\mathrm{M}''$, les résultats de la substitution des coordonnées des points $\mathrm{M}'$ et $\mathrm{M}''$ seront $\lambda(t+h)$ et $\lambda(t+h')$. Nous avons donc les trois équations
\[
\lambda(t)=0,\qquad\lambda(t+h)=0,\qquad\lambda(t+h')=0.
\]

Par des combinaisons analogues à celles que nous avons faites pour démontrer une propriété semblable du cercle osculateur (Chap.~XII, \S~\textbf{6}\Sic{p342b}), on déduit de là, en faisant tendre $h$ et $h'$ vers zéro,
\[
\lambda(t)=0,\qquad\lambda'(t)=0,\qquad\lambda''(t)=0.
\]

Les deux dernières relations sont précisément les deux équations
\[
\begin{gathered}\mathrm{A}\,dx+\mathrm{B}\,dy+\mathrm{C}\,dz=0,\\\mathrm{A}\,d^2x+\mathrm{B}\,d^2y+\mathrm{C}\,d^2z=0,\end{gathered}
\]
qui caractérisent le plan osculateur.

Ainsi le plan osculateur jouit d'une propriété analogue à celle de la tangente d'une courbe plane, qui est la limite d'une droite passant par un point de la courbe et un point infiniment voisin. De même que la tangente à une courbe plane rencontre, en général, la courbe en deux points confondus au point de contact, pareillement
\Folio{343}%
le plan osculateur, pour un point arbitraire d'une courbe gauche, la rencontre en \emph{trois} points confondus en ce point. En un point d'inflexion d'une courbe plane, il y a avec la tangente trois points confondus; de même, en un point où le plan osculateur est stationnaire, il y aura quatre points de rencontre avec le plan osculateur.

\Para{17.} Pourrait-il arriver que, pour tous les points d'une courbe, le plan osculateur fût stationnaire? Le déterminant (7) serait alors identiquement nul. Il est aisé de voir que, dans ce cas, la courbe est plane. Laissant de côté le cas où la courbe serait dans un plan parallèle au plan des $yz$, nous pouvons prendre $x$ comme variable indépendante, et l'identité (7) se réduit à
\[
\frac{d^2y}{dx^2}\frac{d^3z}{dx^3}-\frac{d^2z}{dx^2}\frac{d^3y}{dx^3}=0.
\]

En l'écrivant sous la forme
\[
\frac{\dfrac{d^2y}{dx^2}}{\dfrac{d^3y}{dx^3}}=\frac{\dfrac{d^2z}{dx^2}}{\dfrac{d^3z}{dx^3}}
\]
et en intégrant, on obtient
\[
\frac{d^2y}{dx^2}=\mathrm{C}\frac{d^2z}{dx^2};
\]
d'où l'on conclut, en intégrant encore deux fois,
\[
y=\mathrm{C}z+\mathrm{C}'x+\mathrm{C}'',
\]
les $\mathrm{C}$ étant des constantes. \emph{La courbe est donc plane.}

\Para{18.} Une seconde application de la théorie du contact nous sera fournie par la recherche de la sphère osculatrice. L'équation d'une sphère
\[
(x-a)^2+(y-b)^2+(z-c)^2-\mathrm{R}^2=0
\]
renfermant quatre paramètres arbitraires, on peut choisir ces paramètres de façon que la sphère ait un contact du troisième ordre avec une courbe gauche donnée en un point donné. En remplaçant $x,y,z$ par leur valeur en fonction de $t$, nous aurons, pour le point
\Folio{344}%
considéré,
\[
(x-a)^2+(y-b)^2+(z-c)^2-\mathrm{R}^2=0
\]
et, en posant
\[
\mu(t)=(x-a)\frac{dx}{dt}+(y-b)\frac{dy}{dt}+(z-c)\frac{dz}{dt},
\]
les équations
\[
\mu(t)=0,\qquad\mu'(t)=0,\qquad\mu''(t)=0.
\]

Ces trois équations déterminent le centre de la sphère osculatrice, et l'on peut définir d'un mot sa position. L'équation $\mu(t)=0$, en y regardant $a,b,c$ comme des coordonnées courantes, représente, en effet, le plan normal à la courbe au point $(x,y,z)$; en se déplaçant, le plan normal enveloppe une surface développable, et les trois équations précédentes déterminent le point où la caractéristique du plan normal touche son enveloppe (Chap.~XI). Nous avons donc la proposition suivante :

\emph{Le centre de la sphère osculatrice est sur la caractéristique du plan normal et au point où cette caractéristique touche son enveloppe.}

La caractéristique du plan normal pour un point $\mathrm{M}$ d'une courbe gauche est souvent appelée la \emph{droite polaire} du point $\mathrm{M}$. Cette droite polaire est perpendiculaire au plan osculateur, comme le montrent les deux équations
\[
\begin{aligned}(\mathrm{X}-x)\,dx+(\mathrm{Y}-y)\,dy+(\mathrm{Z}-z)\,dz&=0,\\(\mathrm{X}-x)\,d^2x+(\mathrm{Y}-y)\,d^2y+(\mathrm{Z}-z)\,d^2z-ds^2&=0,\end{aligned}
\]
qui la définissent, car cette droite est manifestement parallèle à la droite
\[
\frac{\mathrm{X}}{\mathrm{A}}=\frac{\mathrm{Y}}{\mathrm{B}}=\frac{\mathrm{Z}}{\mathrm{C}},
\]
et, par suite, normale au plan osculateur.

\Para{19.} Comme exemple de courbes osculatrices à une courbe gauche, prenons d'abord la droite. Les équations d'une droite
\[
x=az+p,\qquad y=bz+q
\]
dépendant de quatre paramètres, le contact pourra être seulement
\Folio{345}%
du premier ordre. On aura les quatre équations
\[
x=az+p,\qquad y=bz+q,\qquad dx=a\,dz,\qquad dy=b\,dz,
\]
qui déterminent les quatre coefficients. La droite ainsi trouvée est évidemment la tangente. Pour que le conctact\Sic{p345a} soit du second ordre, il faudrait encore avoir
\[
d^2x=a\,d^2z,\qquad d^2y=b\,d^2z.
\]

Le contact de la tangente avec la courbe sera donc du second ordre seulement pour les points vérifiant les relations
\[
\frac{d^2x}{dx}=\frac{d^2y}{dy}=\frac{d^2z}{dz}.
\]

Si l'on prend pour $x,y,z$ trois fonctions arbitraires d'un paramètre $t$, il n'y a pas, en général, sur la courbe correspondante, de points où le contact avec la tangente soit du second ordre. Pour un tel point, quand il existe, l'équation du plan osculateur est indéterminée, puisque les trois coefficients désignés par $\mathrm{A},\mathrm{B},\mathrm{C}$ sont nuls; tout plan passant par la tangente en ce point rencontre la courbe en trois points confondus au point de contact.

Comme dernière application, cherchons, enfin, le cercle osculateur à une courbe gauche en un point $\mathrm{M}$ de cette courbe. Le plan d'un cercle dépend de trois paramètres, et, dans ce plan, le cercle est déterminé si l'on donne son centre et son rayon. Ainsi les équations d'un cercle renferment \emph{six} paramètres; donc on pourra déterminer un cercle ayant, avec une courbe donnée en un point donné, un contact du \emph{second} ordre. Le cercle peut être défini comme intersection du plan
\[
\tag{P}\mathrm{A}x+\mathrm{B}y+\mathrm{C}z+\mathrm{D}=0
\]
et d'une sphère
\[
\tag{S}(x-a)^2+(y-b)^2+(z-c)^2-\rho^2=0.
\]

Cette sphère ne peut être d'ailleurs complètement déterminée; les deux équations précédentes contiennent un paramètre de trop, car, par un cercle, on peut faire passer une infinité de sphères dépendant d'un paramètre arbitraire.

\Folio{346}%
Appliquons la théorie du contact. Aux deux équations précédentes, nous devons adjoindre, d'une part, les deux équations
\[
\begin{gathered}\mathrm{A}\,dx+\mathrm{B} y\Sic{p346a}+\mathrm{C}\,dz=0,\\\mathrm{A}\,d^2x+\mathrm{B}^2y\Sic{p346a}+\mathrm{C}\,d^2z=0;\end{gathered}
\]
elles montrent que le plan (P) est le plan osculateur à la courbe. D'autre part, en différentiant deux fois l'équation (S), nous obtenons deux équations qui représentent la \emph{droite polaire}, si l'on y regarde $a,b,c$ comme des coordonnées courantes. Donc le centre de la sphère se trouve sur la droite polaire. Comme, d'autre part, cette droite est perpendiculaire au plan osculateur, on voit que le cercle osculateur est complètement déterminé comme intersection du plan osculateur avec une sphère quelconque ayant son centre sur la droite polaire et passant en $\mathrm{M}$. On peut encore dire que \emph{le cercle osculateur est le cercle du plan osculateur passant en $\mathrm{M}$ et ayant pour centre le point où la droite polaire, correspondant à $\mathrm{M}$, rencontre le plan osculateur}.

\Para{20.} Je dirai peu de chose sur le contact de deux surfaces. En nous plaçant toujours, pour commencer, dans les conditions les plus générales, prenons les équations des deux surfaces sous la forme
\[
\tag{S}x=f(u,v),\qquad y=\varphi(u,v),\qquad z=\psi(u,v)
\]
et
\[
\tag{\ensuremath{\mathrm{S}'}}x=\mathrm{F}(\mathrm{U},\mathrm{V}),\qquad y=\Phi(\mathrm{U},\mathrm{V}),\qquad z=\Psi(\mathrm{U},\mathrm{V}),
\]
et supposons que ces surfaces aient un point commun $\mathrm{A}(x_0,y_0,z_0)$ correspondant respectivement à $(u_0,v_0)$ et $(\mathrm{U}_0,\mathrm{V}_0)$. On dira que ces deux surfaces ont au point $\mathrm{A}$ un contact d'ordre $n$, si à tout point $\mathrm{M}$ de $\mathrm{S}$, infiniment voisin de $\mathrm{A}$, on peut faire correspondre un point $\mathrm{M}'$ sur $\mathrm{S}'$ tel que la distance $\mathrm{MM}'$ soit infiniment petite d'ordre $n+1$ par rapport à $\mathrm{AM}$. Comme il y a ici deux variables indépendantes, il est nécessaire de préciser les conditions dans lesquelles nous prenons les infiniment petits. Les coordonnées du point $\mathrm{M}$ s'obtiendront en donnant à $u_0$ et $v_0$ deux accroissements $u-u_0$ et $v-v_0$; nous regarderons ces deux accroissements comme des infiniment petits arbitraires, mais de même ordre. La distance $\mathrm{AM}$ sera alors de l'ordre de $u-u_0$ ou $v-v_0$, et nous
\Folio{347}%
devons écrire que $\mathrm{MM}'$ et, par suite, $(x'-x)$, $(y'-y)$ et $(z'-z)$ sont des infiniment petits d'ordre $n+1$. La correspondance entre $\mathrm{M}$ et $\mathrm{M}'$ sera définie par deux relations de la forme
\[
\begin{aligned}\mathrm{U}-\mathrm{U}_0&=\lambda_1(u-u_0)+\mu_1(v-v_0)+\ldots,\\\mathrm{V}-\mathrm{V}_0&=\lambda_2(u-u_0)+\mu_2(v-v_0)+\ldots.\end{aligned}
\]

En substituant dans
\[
x'=\mathrm{F}(\mathrm{U},\mathrm{V}),\qquad y'=\Phi(\mathrm{U},\mathrm{V}),\qquad z'=\Psi(\mathrm{U},\mathrm{V})
\]
ces valeurs de $\mathrm{U}$ et $\mathrm{V}$, nous écrirons que les développements de $x'-x$, $y'-y$ et $z'-z$ commencent par des termes de degré $n+1$ en $u-u_0$ et $v-v_0$. On a ainsi à écrire
\[
3\left[\frac{(n+1)(n+2)}{2}-1\right]
\]
équations. Celles-ci renferment des $\lambda$ et des $\mu$, coefficients des termes en $u-u_0$ et $v_0-v_0$\Sic{p347a} jusqu'au rang $n$, qui sont en nombre
\[
2\left[\frac{(n+1)(n+2)}{2}-1\right].
\]

On a donc $\dfrac{(n+1)(n+2)}{2}-1$ équations de condition pour qu'en un point $\mathrm{A}$, qui est supposé appartenir à deux surfaces $\mathrm{S}$ et $\mathrm{S}'$, celles-ci aient en $\mathrm{A}$ un contact d'ordre $n$.

Prenons le cas très simple et toujours réalisable où les surfaces sont données par les deux équations
\[
\begin{array}{lll}x=f(u,v),&y=\varphi(u,v),&z=\psi(u,v),\\x=f(\mathrm{U},\mathrm{V}),&y=\varphi(\mathrm{U},\mathrm{V}),&z=\Psi(\mathrm{U},\mathrm{V}),\end{array}
\]
les fonctions $f$, $\mathrm{F}$ et $\varphi$, $\Phi$ coïncidant; de plus $\mathrm{U}_0=u_0$, $\mathrm{V}_0=v_0$.

On vérifiera facilement que, dans ce cas, la correspondance entre $\mathrm{U}$ et $\mathrm{V}$ est donnée par les équations de la forme
\[
\begin{aligned}\mathrm{U}-\mathrm{U}_0&=u-u_0+\ldots,\\\mathrm{V}-\mathrm{V}_0&=v-v_0+\ldots,\end{aligned}
\]
les termes non écrits étant de degrés supérieurs au $n$\textsuperscript{ième} en $u-u_0$ et $v-v_0$; les conditions de contact s'obtiennent en écrivant que
\Folio{348}%
les dérivées partielles des deux fonctions $\psi$ et $\Psi$ jusqu'au $n$\textsuperscript{ième} ordre, inclusivement, sont égales pour $(u_0,v_0)$.

En particulier, si les deux surfaces sont données par les équations
\[
z=\psi(x,y),\qquad z=\Psi(x,y),
\]
les deux surfaces auront, au point correspondant à $(x_0,y_0)$, un contact d'ordre $n$, si les fonctions $\psi$ et $\Psi$ sont égales, ainsi que leurs dérivées partielles jusqu'au rang $n$, pour $x=x_0$, $y=y_0$. Le nombre de ces conditions, où se trouve exprimé que la seconde surface passe en $(x_0,y_0,z_0)$, est donc supérieur d'une unité au nombre trouvé plus haut; il est, par suite, égal à
\[
\frac{(n+1)(n+2)}{2}.
\]

Ce nombre donne à la théorie qui nous occupe un caractère propre, et la rend très différente de celle du contact d'une courbe et d'une surface, particulièrement en ce qui concerne les surfaces osculatrices à une surface donnée. Nous renverrons, pour ce point, au \emph{Cours d'Analyse} de M.~Hermite (p.~139), où on trouvera les particularités curieuses que présentent les surfaces osculatrices du second degré. Je renverrai aussi à un intéressant Mémoire d'Halphen, qui fait suite aux recherches de M.~Hermite [\emph{Sur le contact des surfaces} (\emph{Bulletin de la Société mathématique}, t.~III)].

\Unit{12.IV}
\begin{headc}\textbf{IV. --- Remarques sur les courbes gauches algébriques; formules de Cayley. --- Courbes dont les tangentes appartiennent à un complexe linéaire.}\end{headc}

\Para{21.} Nous avons appelé l'attention (\S~\textbf{16}) sur les points d'une courbe gauche où le plan osculateur est stationnaire : ce sont les points où le plan osculateur a, avec la courbe, un contact du troisième ordre. Si l'on se donne une courbe gauche quelconque, \emph{en coordonnées ponctuelles}, c'est-à-dire si l'on prend, pour les coordonnées $x,y,z$, des fonctions arbitraires d'un paramètre $t$, la courbe possédera des points de la nature indiquée, car la condition qui leur correspond s'exprime par une équation unique en $t$. Nous allons nous borner aux courbes gauches algébriques : $x,y,z$
\Folio{349}%
seront alors des fonctions algébriques arbitraires d'un paramètre $t$.

D'autres singularités se présenteront d'une manière normale si, au lieu de se donner la courbe en coordonnées ponctuelles, on se la donne en coordonnées tangentielles, c'est-à-dire si l'on se donne la courbe comme arête de rebroussement de la surface développable enveloppe d'un plan mobile
\[
\mathrm{A}x+\mathrm{B}y+\mathrm{C}z+\mathrm{D}=0,
\]
où $\mathrm{A},\mathrm{B},\mathrm{C},\mathrm{D}$ sont des fonctions d'un paramètre $\alpha$. Il va se présenter ici ce qu'on a rencontré dans l'étude des courbes planes, où les points d'inflexion se rencontrent d'une manière normale dans les courbes données arbitrairement par une équation en coordonnées ponctuelles, tandis que ce sont, au contraire, les points de rebroussement qui se présentent d'une manière normale dans les courbes données arbitrairement par une équation en coordonnées tangentielles.

Reprenons le plan mobile dont l'équation est écrite ci-dessus. La courbe sera donnée par les trois équations
\[
\tag{8}\left\{\begin{aligned}\mathrm{A}x+\mathrm{B}y+\mathrm{C}z+\mathrm{D}&=0,\\\mathrm{A}'x+\mathrm{B}'y+\mathrm{C}'z+\mathrm{D}'&=0,\\\mathrm{A}''x+\mathrm{B}''y+\mathrm{C}''z+\mathrm{D}''&=0\end{aligned}\right.
\]
qui donnent $x,y,z$ en fonction du paramètre $\alpha$. A ces équations, adjoignons la suivante
\[
\tag{9}\mathrm{A}'''x+\mathrm{B}'''y+\mathrm{C}'''z+\mathrm{D}'''=0.
\]

Pour $\alpha$ arbitraire, il n'y aura pas de valeur de $x,y,z$ satisfaisant à ces quatre équations. Mais \emph{une seule} relation en $\alpha$ exprime que ces quatre équations ont une solution commune.

Soit $\alpha_0$ une valeur de $\alpha$ vérifiant cette relation. Le point correspondant est dit un point \emph{stationnaire} de la courbe. Il ne faut pas confondre les points \emph{stationnaires} avec les points considérés précédemment où le plan osculateur est stationnaire.

En général, c'est-à-dire si $\mathrm{A},\mathrm{B},\mathrm{C},\mathrm{D}$ sont des fonctions quelconques de $\alpha$, un point stationnaire n'est pas un point simple de la courbe, mais est à considérer comme l'analogue du point de rebroussement de première espèce dans les courbes planes. Pour
\Folio{350}%
le démontrer, nous allons faire voir que, pour ce point, on aura, en général,
\[
dx=dy=dz=0,
\]
les quotients $\dfrac{dy}{dx}$ et $\dfrac{dz}{dx}$ ayant une valeur unique; il en résultera bien que le point stationnaire pourra être regardé comme un point de rebroussement de la courbe gauche.

Les deux premières équations (8) donnent, quel que soit $\alpha$,
\[
\begin{aligned}\mathrm{A}\,dx+\mathrm{B}\,dy+\mathrm{C}\,dz&=0,\\\mathrm{A}'\,dx+\mathrm{B}'\,dy+\mathrm{C}'\,dz&=0.\end{aligned}
\]

On a, d'autre part, $\alpha$ étant toujours arbitraire,
\[
\mathrm{A}''\,dx+\mathrm{B}''\,dy+\mathrm{C}''\,dz+d\alpha\,(\mathrm{A}'''x+\mathrm{B}'''y+\mathrm{C}'''z+\mathrm{D}''')=0;
\]
faisons maintenant $\alpha=\alpha_0$, on aura
\[
\mathrm{A}''\,dx+\mathrm{B}''\,dy+\mathrm{C}''\,dz=0.
\]

Nous avons donc trois équations homogènes en $dx,dy,dz$, dont le déterminant ne sera pas nul en général pour $\alpha=\alpha_0$, et l'on a bien, par suite,
\[
dx=dy=dz=0
\]
pour le point stationnaire; quant aux rapports de $dx,dy,dz$, ils sont, en général, déterminés par les deux équations écrites plus haut.

\Para{22.} Il résulte de ce qui précède que, si l'on veut introduire, dans l'étude des courbes gauches algébriques, les singularités qui se rencontrent nécessairement dans une courbe ou dans sa transformée par polaires réciproques, on doit envisager à la fois les points où le plan tangent est stationnaire et les points stationnaires. C'est ce que l'on fait en Géométrie plane dans les formules de Plücker; M.~Cayley a donné pour les courbes gauches algébriques des formules très intéressantes qui sont les analogues de celles de Plücker : nous allons les établir\footnote{\emph{Mémoire sur les courbes à double courbure et les surfaces développables}, par A.~Cayley (\emph{Journal de Liouville}, t.~X; 1845). --- \emph{Voir} aussi la \emph{Géométrie à trois dimensions} de Salmon.}.

\Folio{351}%
Introduisons d'abord certains nombres entiers qui vont jouer un rôle essentiel. Les tangentes à la courbe gauche $\mathrm{C}$ forment une surface développable dont nous désignerons le degré par $r$. Représentons ensuite par $n$ le nombre des plans osculateurs que l'on peut mener à la courbe par un point arbitraire de l'espace. On appelle $r$ le \emph{rang} et $n$ la \emph{classe} de la courbe gauche. Nous désignerons par $\alpha$ le nombre des points où le plan osculateur est stationnaire et par $\beta$ le nombre des points stationnaires.

Nous avons encore quatre nombres à définir. Le plus important est le nombre des sécantes doubles de la courbe qui passent par un point arbitraire de l'espace; désignons-le par $h$. Il représente le nombre des points doubles \emph{apparents} de la courbe, c'est-à-dire le nombre des points doubles de la perspective de la courbe quand on la projette coniquement d'un point de vue arbitraire sur un plan quelconque.

Prenons ensuite un plan arbitraire; il y aura dans ce plan un certain nombre de droites par lesquelles on pourra mener \emph{deux} plans osculateurs à la courbe gauche; leur nombre est $g$.

Un plan arbitraire peut contenir un certain nombre $x$ de points qui soient à la rencontre de deux tangentes à la courbe gauche.

Enfin, par un point arbitraire, on peut mener un certain nombre de plans tangents en \emph{deux} points à la courbe : $y$ représentera leur nombre.

\Para{23.} Commençons par rappeler les formules de Plücker relatives aux courbes planes. En représentant par $\mu$ l'ordre d'une courbe, par $\nu$ sa classe, par $\delta$ le nombre de ses points doubles, $\kappa$ de ses points de rebroussement, $\tau$ de ses tangentes doubles, $i$ de ses points d'inflexion, on a les deux équations
\[
\begin{aligned}\nu&=\mu(\mu-1)-2\delta-3\kappa,\\i&=3\mu(\mu-2)-6\delta-8\kappa,\end{aligned}
\]
auxquelles il faut joindre les deux suivantes
\[
\begin{aligned}\mu&=\nu(\nu-1)-2\tau-3i,\\\kappa&=3\nu(\nu-2)-6\tau-8i.\end{aligned}
\]

Ces formules se réduisent d'ailleurs à \emph{trois}, car les deux premières
\Folio{352}%
et les deux dernières conduisent à la même relation
\[
i-3\nu=\kappa-3\mu.
\]

\Para{24.} Ceci posé, considérons la surface développable, formée par les tangentes à la courbe $\mathrm{C}$, et son intersection avec un plan quelconque $\mathrm{P}$. Cette intersection $\Gamma$ est une courbe d'ordre $r$; sa classe est évidemment égale à $n$. Un point double de $\Gamma$ correspond à deux tangentes de $\mathrm{C}$ se coupant sur le plan $\mathrm{P}$; $\Gamma$ aura donc $x$ points doubles.

D'autre part, le nombre des tangentes doubles de cette courbe est égal à $g$, puisque une tangente double doit provenir de l'intersection de deux plans osculateurs de la courbe située dans $\mathrm{P}$. Enfin la courbe $\Gamma$ possède $m$ points de rebroussement qui sont les intersections de $\mathrm{C}$ avec le plan $\mathrm{P}$, et elle a $\alpha$ points d'inflexion.

Nous aurons donc
\[
\begin{aligned}n&=r(r-1)-2x-3m,&r&=n(n-1)-2g-3\alpha,\\\alpha&=3r(r-2)-6x-8m,&m&=3n(n-2)-6g-8\alpha,\end{aligned}
\]
et ces équations se réduisent à trois relations distinctes.

Un autre système d'équations est fourni par la considération du cône ayant pour sommet un point arbitraire et passant par la courbe. Considérons une section plane quelconque $\Sigma$ de ce cône. Son degré sera égal à $m$; sa classe sera égale au nombre des plans tangents qu'on peut mener à la courbe $\mathrm{C}$ par une droite arbitraire, et sera par conséquent égal au nombre des tangentes de $\mathrm{C}$ rencontrant cette droite, c'est-à-dire $r$. Les points doubles de $\Sigma$ correspondront aux droites doubles du cône, et par suite aux sécantes doubles de $\mathrm{C}$; leur nombre est $h$. Le nombre des tangentes doubles sera $y$, d'après la définition même de $y$. Les points de rebroussement de $\Sigma$ proviendront des points stationnaires : leur nombre sera $\beta$. Enfin les points d'inflexion correspondent aux $n$ plans osculateurs menés par le sommet à la courbe $\mathrm{C}$. On a par suite les formules
\[
\begin{aligned}r&=m(m-1)-2h-3\beta,&m&=r(r-1)-2y-3n,\\n&=3m(m-2)-6h-8\beta,&\beta&=3r(r-2)-6y-8n,\end{aligned}
\]
et nous avons là seulement trois relations distinctes.

\Folio{353}%
En résumé, nous avons \emph{six} relations entre les neuf quantités
\[
r,\quad m,\quad n,\quad g,\quad h,\quad\alpha,\quad\beta,\quad x,\quad y.
\]

Six d'entre elles peuvent être déterminées en fonction des trois autres.

\Para{25.} Cherchons ce que nous donneront les formules précédentes pour une cubique gauche.

On sait qu'on appelle ainsi l'intersection incomplète de deux surfaces $\mathrm{S}$ et $\mathrm{S}'$ du second degré ayant une génératrice commune $\mathrm{D}$.

Soit $\mathrm{A}$ un point quelconque de l'espace; considérons la surface du second degré, représentée par l'équation
\[
\mathrm{S}+\lambda \mathrm{S}'=0,
\]
passant en $\mathrm{A}$. En ce point on peut mener sur la surface deux génératrices rectilignes; la génératrice de même système que $\mathrm{D}$ rencontrera la cubique en deux points.

Ce sera donc une sécante double de la cubique, passant par $\mathrm{A}$, et ce sera évidemment la seule, car toute autre sécante double ayant trois points communs avec la surface $\mathrm{S}+\lambda \mathrm{S}'=0$ doit coïncider avec la génératrice considérée. On aura donc $h=1$.

D'autre part $\alpha$ est nécessairement nul, car un plan osculateur ne peut rencontrer la cubique gauche en quatre points.

Ayant
\[
m=3,\qquad h=1,\qquad\alpha=0,
\]
nous pouvons trouver les six autres nombres. On obtient ainsi
\[
r=4,\qquad\beta=x=y=0,\qquad n=3,\qquad g=1.
\]

La solution $\beta=0$ était évidente \emph{a priori}, une cubique ne pouvant avoir de point stationnaire. La développable formée par les tangentes à une cubique gauche est du quatrième degré ($r=4$), et enfin par un point quelconque de l'espace on peut mener trois plans osculateurs à une cubique gauche ($n=3$).

Au sujet des plans osculateurs menés par un point $\mathrm{A}$, Chasles a établi une proposition élégante, dont la démonstration se rattache d'ailleurs aux considérations précédentes. En prenant le point $\mathrm{A}$ comme point de vue, projetons la cubique gauche sur un plan
\Folio{354}%
quelconque. Cette perspective sera une courbe du troisième degré avec un point double; les projections des points de contact et des plans osculateurs menés de $\mathrm{A}$ à la cubique seront les points d'inflexion de cette courbe plane. Or celle-ci, ayant un point double, a trois points d'inflexion situés en ligne droite. Nous avons donc le théorème suivant :

\emph{Les trois points de contact des plans osculateurs menés d'un point arbitraire $\mathrm{A}$ à une cubique gauche sont dans un plan passant par le point $\mathrm{A}$.}

\Para{26.} Nous avons considéré (Chap.~XI, \S~\textbf{20}) les courbes dont les tangentes appartiennent à un complexe linéaire. En désignant par
\[
\mathrm{AL}+\mathrm{BM}+\mathrm{CN}+\mathrm{DX}+\mathrm{EY}+\mathrm{FZ}=0
\]
l'équation du complexe, les courbes dont les tangentes appartiennent au complexe doivent vérifier la relation
\[
\tag{\ensuremath{\alpha}}\left\{\begin{aligned}{}&\mathrm{A}(y\,dz-z\,dy)+\mathrm{B}(z\,dx-x\,dz)\\&\qquad\qquad{}+\mathrm{C}(x\,dy-y\,dx)+\mathrm{D}\,dx+\mathrm{E}\,dy+\mathrm{F}\,dz=0.\end{aligned}\right.
\]

Leurs plans osculateurs possèdent une propriété remarquable. M.~Appell a en effet montré que le plan osculateur en chaque point d'une telle courbe est le plan correspondant au point dans le complexe\footnote{P.~\textsc{Appell}, \emph{Sur les cubiques gauches et le mouvement hélicoïdal d'un corps solide} (\emph{Annales de l'École Normale supérieure}, 1876).}. Ce théorème peut s'établir de la manière suivante.

Le plan correspondant au point $(x,y,z)$ dans le complexe est
\[
\begin{aligned}{}&(\mathrm{X}-x)(\mathrm{B}z-\mathrm{C}y+\mathrm{D})+(\mathrm{Y}-y)(\mathrm{C}x-\mathrm{A}z+\mathrm{E})\\&{}\kern9em\relax {}+(\mathrm{Z}-z)(\mathrm{A}y-\mathrm{B}x+\mathrm{F})=0.\end{aligned}
\]

Ce plan coïncidera avec le plan osculateur si l'on a les relations
\[
\frac{\mathrm{B}z-\mathrm{C}y+\mathrm{D}}{dy\,d^2z-dz\,d^2y}=\frac{\mathrm{C}x-\mathrm{A}z+\mathrm{E}}{dz\,d^2x-dx\,d^2z}=\frac{\mathrm{A}y-\mathrm{B}x+\mathrm{F}}{dx\,d^2y-dy\,d^2x}.
\]

\Folio{355}%
Or, en différentiant l'équation $(\alpha)$, on a
\[
\tag{\ensuremath{\beta}}\left\{\begin{aligned}{}&\mathrm{A}(y\,d^2z-z\,d^2y)+\mathrm{B}(z\,d^2x-x\,d^2z)\\&\qquad{}+\mathrm{C}(x\,d^2y-y\,d^2x)+\mathrm{D}\,d^2x+\mathrm{E}\,d^2y+\mathrm{F}\,d^2z=0,\end{aligned}\right.
\]

Mais ces équations $(\alpha)$ et $(\beta)$ peuvent s'écrire
\[
\tag{10}\left\{\begin{gathered}dx\,(\mathrm{B}z-\mathrm{C}y+\mathrm{D})+dy\,(\mathrm{C}x-\mathrm{A}z+\mathrm{E})+dz\,(\mathrm{A}y-\mathrm{B}x+\mathrm{F})=0,\\d^2x(\mathrm{B}z-\mathrm{C}y+\mathrm{D})+d^2y(\mathrm{C}x-\mathrm{A}z+\mathrm{E})+d^2z(\mathrm{A}y-\mathrm{B}x+\mathrm{F})=0,\end{gathered}\right.
\]
d'où résultent de suite les relations cherchées.

De ce théorème on peut déduire une propriété des plans osculateurs menés par un point aux courbes dont les tangentes appartiennent à un complexe linéaire. Soit $\mathrm{C}$ une telle courbe et $\mathrm{A}$ un point quelconque de l'espace. Je considère un plan osculateur de la courbe passant en $\mathrm{A}$; $\mathrm{M}$ étant le point de contact de ce plan, la droite $\mathrm{MA}$ appartiendra au complexe puisque $\mathrm{M}$ est le foyer du plan osculateur. Cette droite sera donc dans le plan correspondant au point $\mathrm{A}$ dans le complexe. Par suite les points de contact $\mathrm{M}$ des plans osculateurs menés par $\mathrm{A}$ à la courbe sont dans un même plan passant par $\mathrm{A}$. Réciproquement d'ailleurs, si $\mathrm{M}$ désigne un point de rencontre du plan polaire de $\mathrm{A}$ avec la courbe $\mathrm{C}$, le plan polaire du point $\mathrm{M}$ passe par $\mathrm{MA}$, qui appartient alors au complexe; il est d'autre part le plan osculateur à $\mathrm{C}$ en $\mathrm{M}$ : par conséquent, le plan osculateur en ce point passe par $\mathrm{A}$. Ainsi par le point $\mathrm{A}$ on peut mener à la courbe autant de plans osculateurs qu'il y a de points de rencontre, avec la courbe, du plan polaire de $\mathrm{A}$ dans le complexe. En particulier, si la courbe gauche est algébrique, \emph{son ordre sera égal à sa classe, et tous les points de contact des plans osculateurs passant par $\mathrm{A}$ seront dans un plan contenant ce point}. Le théorème de Chasles relatif aux cubiques gauches (\S~\textbf{24}\Sic{p355a}) est un cas particulier de cette proposition générale : nous avons vu en effet (Chap.~XI, \S~\textbf{20}) que les tangentes d'une cubique gauche appartiennent à un complexe linéaire.

\Para{27.} Cherchons, sur une courbe gauche dont les tangentes appartiennent à un complexe linéaire, les points où le plan osculateur
\Folio{356}%
est stationnaire. Il faut calculer le déterminant
\[
\delta=\begin{vmatrix}dx&dy&dz\\d^2x&d^2y&d^2z\\d^3x&d^3y&d^3z\end{vmatrix}.
\]

A cet effet, joignons aux équations (10) l'équation obtenue en différentiant la seconde de ces équations; ce sera
\[
\tag{11}\left\{\begin{aligned}{}&d^3x(\mathrm{B}z-\mathrm{C}y+\mathrm{D})+d^3y(\mathrm{C}x-\mathrm{A}z+\mathrm{E})\\&\qquad\qquad{}+d^3z(\mathrm{A}y-\mathrm{B}x+\mathrm{F})=\mathrm{A}\alpha+\mathrm{B}\beta+\mathrm{C}\gamma,\end{aligned}\right.
\]
en posant
\[
\alpha=d^2y\,dz-d^2z\,dy,\qquad\beta=d^2z\,ax\Sic{p356a}-d^2x\,dz,\qquad\gamma=d^2x\,dy-d^2y\,dx.
\]

Les équations (10) et l'équation (11) donnent
\[
\begin{aligned}\mathrm{B}z-\mathrm{C}y+\mathrm{D}&=-\frac{(\mathrm{A}\alpha+\mathrm{B}\gamma\Sic{p356b}+\mathrm{C}\gamma)\alpha}{\delta},\\[3pt]\mathrm{C}x-\mathrm{A}z+\mathrm{E}&=-\frac{(\mathrm{A}\alpha+\mathrm{B}\beta+\mathrm{C}\gamma)\beta}{\delta},\\[3pt]\mathrm{A}y-\mathrm{B}x+\mathrm{F}&=-\frac{(\mathrm{A}\alpha+\mathrm{B}\beta+\mathrm{C}\gamma)\gamma}{\delta}.\end{aligned}
\]

En multipliant ces équations par $\mathrm{A},\mathrm{B},\mathrm{C}$ et ajoutant, nous avons
\[
(\mathrm{AD}+\mathrm{BE}+\mathrm{CF})\delta=-(\mathrm{A}\alpha+\mathrm{B}\beta+\mathrm{C}\gamma)^2.
\]

La constante $\mathrm{AD}+\mathrm{BE}+\mathrm{CF}$ n'étant pas nulle (Chap.~XI, \S~\textbf{19}), on voit qu'alors l'équation $\delta=0$ se met sous la forme d'une équation qui est un carré parfait
\[
\begin{aligned}{}&[\mathrm{A}(d^2y\,dz-d^2z\,dy)+\mathrm{B}(d^2z\,dx-d^2x\,dz)\\&\qquad\qquad\qquad{}+\mathrm{C}(d^2x\,dy-dx\,d^2y)]^2=0.\end{aligned}
\]

Il est facile d'aller plus loin. On a en effet (\S~\textbf{26})
\[
\begin{aligned}dy\,d^2z-dz\,d^2y&=\lambda(\mathrm{B}z-\mathrm{C}y+\mathrm{D}),\\dz\,d^2x-dx\,d^2z&=\lambda(\mathrm{C}x-\mathrm{A}z+\mathrm{E}),\\dx\,d^2y-dy\,d^2x&=\lambda(\mathrm{A}y-\mathrm{B}x+\mathrm{F});\end{aligned}
\]
\Folio{357}%
et, par suite, en substituant dans l'équation précédente, $\lambda=0$ pour les points où le plan osculateur est stationnaire. On aura donc pour ces points
\[
\frac{d^2x}{dx}=\frac{d^2y}{dy}=\frac{d^2z}{dz}.
\]

Ainsi, dans les courbes que nous venons d'étudier, les points où le plan osculateur est stationnaire sont en même temps des points où la tangente a avec la courbe un contact du second ordre.

\Para{28.} Nous allons considérer, pour terminer, les courbes \emph{unicursales} les plus générales dont les tangentes appartiennent à un complexe linéaire. On suppose que l'axe des $z$ soit l'axe du complexe; l'équation $(\alpha)$ à laquelle satisfont $x,y,z$ se réduit à
\[
x\,dy-y\,dx=k\,dz.
\]

Les axes étant ainsi choisis, soient
\[
x=\frac{\mathrm{P}}{\mathrm{R}},\qquad y=\frac{\mathrm{Q}}{\mathrm{R}},\qquad z=\frac{\mathrm{S}}{\mathrm{R}}
\]
les équations de la courbe, $\mathrm{P},\mathrm{Q},\mathrm{R},\mathrm{S}$ désignant des polynômes de degré $m$ en $\alpha$. On a
\[
x\,dy-y\,dx=\frac{\mathrm{PQ}'-\mathrm{P}'\mathrm{Q}}{\mathrm{R}^2}\,d\alpha.
\]

Si $\mathrm{R}=(\alpha-\alpha_1)(\alpha-\alpha_2)\ldots(\alpha-\alpha_m)$, en décomposant la fraction rationnelle en fractions simples, nous avons
\[
\frac{\mathrm{PQ}'-\mathrm{P}'\mathrm{Q}}{\mathrm{R}^2}=\frac{\mathrm{K}}{(\alpha-\alpha_1)^2}+\frac{\mathrm{K}_1}{(\alpha-\alpha_1)}+\ldots+\frac{\mathrm{L}}{(\alpha-\alpha_m)^2}+\frac{\mathrm{L}_1}{(\alpha-\alpha_m)}.
\]

Les coefficients $\mathrm{K}_1,\ldots,\mathrm{L}_1$ doivent être nuls, pour que $z$ soit fonction rationnelle de $\alpha$. Or on peut écrire cette identité de la manière suivante
\[
\frac{\mathrm{PQ}'-\mathrm{P}'\mathrm{Q}}{\left(\dfrac{\mathrm{R}}{\alpha-\alpha_1}\right)^2}=\mathrm{K}+\mathrm{K}_1(\alpha-\alpha_1)+\ldots.
\]

En différentiant, et faisant ensuite $\alpha=\alpha_1$, il ne restera dans le second membre que $\mathrm{K}_1$.

\Folio{358}%
On trouve ainsi, puisque $\mathrm{K}_1$ doit être nul,
\[
(\mathrm{PQ}''-\mathrm{P}''\mathrm{Q})\mathrm{R}'+(\mathrm{P}'\mathrm{Q}-\mathrm{PQ}')\mathrm{R}''=0,\qquad\text{pour}\qquad\alpha=\alpha_1.
\]

De même, cette relation doit être vérifiée pour $\alpha=\alpha_2,\ldots,\alpha_m$.

D'autre part, les points d'inflexion de la courbe unicursale représentée par les équations
\[
x=\frac{\mathrm{P}}{\mathrm{R}},\qquad y=\frac{\mathrm{Q}}{\mathrm{R}}
\]
sont données par l'équation du degré $3(m-2)$
\[
\mathrm{R}(\mathrm{P}'\mathrm{Q}''-\mathrm{P}''\mathrm{Q}')+\mathrm{R}'(\mathrm{P}''\mathrm{Q}-\mathrm{PQ}'')+\mathrm{R}''(\mathrm{PQ}'-\mathrm{P}'\mathrm{Q})=0.
\]

D'après ce qui précède, cette équation admet pour racines $\alpha_1,\alpha_2,\ldots,\alpha_m$. Par conséquent, la projection de la courbe sur le plan des $xy$ a $m$ points d'inflexion à l'infini.

Nous avons dit plus haut qu'une courbe dont les tangentes appartiennent à un complexe linéaire possède un certain nombre de points où le contact de la tangente avec la courbe est du second ordre. Cherchons ces points : des relations
\[
\begin{aligned}x\,dy-y\,dx&=k\,dz,\\x\,d^2y-y\,d^2x&=k\,d^2z,\end{aligned}
\]
on conclut
\[
\frac{dx\,d^2z-dz\,d^2x}{x}=\frac{dy\,d^2x-dx\,d^2y}{-k}=\frac{dz\,d^2y-d^2z\,dy}{y}\Sic{p358a};
\]
donc l'équation
\[
dx\,d^2y-dy\,d^2x=0
\]
entraînera
\[
dx\,d^2z-dz\,d^2x=0,\qquad dz\,d^2y-d^2z\,dy=0,
\]
le point $(x,y,z)$ étant à distance finie. Les points d'inflexion à distance finie de la courbe plane
\[
x=\frac{\mathrm{P}}{\mathrm{R}},\qquad y=\frac{\mathrm{Q}}{\mathrm{R}}
\]
seront donc les projections des points cherchés de la courbe gauche. Or une courbe unicursale d'ordre $m$ possède $3(m-2)$
\Folio{359}%
points d'inflexion; nous devons retrancher de ce nombre les $m$ points d'inflexion à l'infini, et nous avons le théorème suivant\footnote{\emph{Application de la théorie des complexes linéaires à l'étude des surfaces et des courbes gauches} (\emph{Annales de l'École Normale}, 1877).} :

\emph{La courbe gauche unicursale d'ordre $m$, la plus générale, dont les tangentes appartiennent à un complexe linéaire, possède $2(m-3)$ points où la tangente a avec elle un contact du second ordre.}

\ornament

\clearpage
\Unit{c13}
\Folio{360}%
\ChapHead{CHAPITRE XIII.}{COURBURE ET TORSION DES COURBES GAUCHES.\\FORMULES FONDAMENTALES.}

\Unit{13.I}
\begin{headc}\textbf{I. --- Courbure et torsion des courbes gauches.}\par\textbf{Centre de courbure.}\end{headc}

\Para{1.} Considérons une courbe gauche sur laquelle est fixé un sens pour les arcs croissants et menons dans ce sens les tangentes en deux points voisins $\mathrm{M}$ et $\mathrm{M}'$. L'angle $\varepsilon$ de ces deux directions s'appelle la \emph{courbure de l'arc} $\mathrm{M}\mathrm{M}'$; le rapport $\dfrac{\varepsilon}{\Delta s}$ représente la courbure moyenne de cet arc, et la limite de ce rapport, quand $\mathrm{M}'$ tend vers $\mathrm{M}$, la \emph{courbure de la courbe} au point $\mathrm{M}$. L'inverse de ce rapport, qui est une ligne, est dit le \emph{rayon de courbure} de la courbe au point $\mathrm{M}$.

Nous allons chercher l'expression du rayon de courbure. Au lieu de la limite de $\dfrac{\varepsilon}{\Delta s}$, nous pouvons considérer évidemment la limite de $\dfrac{\sin\varepsilon}{\Delta s}$. Les cosinus directeurs des deux tangentes étant respectivement $\alpha$, $\beta$, $\gamma$ et $\alpha+\Delta\alpha$, $\beta+\Delta\beta$, $\gamma+\Delta\gamma$, nous avons
\[
\sin^2\varepsilon=(\alpha\,\Delta\beta-\beta\,\Delta\alpha)^2+(\beta\,\Delta\gamma-\gamma\,\Delta\beta)^2+(\gamma\,\Delta\alpha-\alpha\,\Delta\gamma)^2.
\]

Divisons les deux membres par $\Delta s^2$ et faisons tendre le point $\mathrm{M}'$ vers le point $\mathrm{M}$; il vient
\[
\begin{aligned}
\frac{1}{\mathrm{R}^2}&=\lim\frac{\sin^2\varepsilon}{\Delta s^2}
=\frac{(\alpha\,d\beta-\beta\,d\alpha)^2+(\beta\,d\gamma-\gamma\,d\beta)^2+(\gamma\,d\alpha-\alpha\,d\gamma)^2}{ds^2}\\
&=\frac{d\alpha^2+d\beta^2+d\gamma^2}{ds^2},
\end{aligned}
\]
\Folio{361}%
en désignant par $\mathrm{R}$ le rayon de courbure. Dans toute cette théorie des courbes gauches, la ligne $\mathrm{R}$ représentera une ligne essentiellement positive.

Il est utile de donner l'expression de $\mathrm{R}$ en fonction de $x$, $y$, $z$. En posant
\[
\mathrm{A}=dy\,d^2z-dz\,d^2y,\qquad \mathrm{B}=dz\,d^2x-dx\,d^2z,\qquad \mathrm{C}=dx\,d^2y-dy\,d^2x,
\]
on déduit des équations $\alpha=\dfrac{dx}{ds}$, $\beta=\dfrac{dy}{ds}$, $\gamma=\dfrac{dz}{ds}$ les relations
\[
\begin{aligned}
\beta\,d\gamma-\gamma\,d\beta&=\frac{\mathrm{A}}{ds^2},\\
\gamma\,d\alpha-\alpha\,d\gamma&=\frac{\mathrm{B}}{ds^2},\\
\alpha\,d\beta-\beta\,d\alpha&=\frac{\mathrm{C}}{ds^2}.
\end{aligned}
\]

On aura donc
\[
\frac{1}{\mathrm{R}^2}=\frac{\mathrm{A}^2+\mathrm{B}^2+\mathrm{C}^2}{ds^6}.
\]

Remarquons que, si l'on prend l'arc $s$ comme variable indépendante, le rayon de courbure est donné par la formule très simple
\[
\frac{1}{\mathrm{R}^2}=\left(\frac{d^2x}{ds^2}\right)^2+\left(\frac{d^2y}{ds^2}\right)^2+\left(\frac{d^2z}{ds^2}\right)^2,
\]
qui résulte immédiatement de la première expression trouvée pour $\dfrac{1}{\mathrm{R}^2}$.

\Para{2.} Nous avons déjà vu (Chap.~XII, \S~18) que la caractéristique du plan normal était perpendiculaire au plan osculateur. Cette droite a été appelée la droite \emph{polaire}, qui correspond au point $\mathrm{M}$ considéré sur la courbe. On désigne sous le nom de \emph{normale principale} la normale à la courbe située dans le plan osculateur. La normale principale et la droite polaire sont perpendiculaires l'une à l'autre; en désignant par $\mathrm{O}$ leur point de rencontre, qui est le centre du cercle osculateur à la courbe, cherchons la distance $\mathrm{MO}$. L'équation du plan normal au point $\mathrm{M}(x,y,z)$ étant
\[
(\mathrm{X}-x)\alpha+(\mathrm{Y}-y)\beta+(\mathrm{Z}-z)\gamma=0,\tag{P}
\]
\Folio{362}%
il faut, pour avoir sa caractéristique, adjoindre à cette équation la suivante,
\[
(\mathrm{X}-x)\,d\alpha+(\mathrm{Y}-y)\,d\beta+(\mathrm{Z}-z)\,d\gamma-ds=0.\tag{Q}
\]

Les deux plans $(\mathrm{P})$ et $(\mathrm{Q})$ sont perpendiculaires l'un à l'autre, puisque $\alpha\,d\alpha+\beta\,d\beta+\gamma\,d\gamma=0$. Pour évaluer la distance $\mathrm{MO}$, il suffira donc de calculer la distance du point $\mathrm{M}$ au plan $(\mathrm{Q})$. On a donc
\[
\overline{\mathrm{MO}}^{\,2}=\frac{ds^2}{d\alpha^2+d\beta^2+d\gamma^2}.
\]

Il en résulte que la distance $\overline{\mathrm{MO}}$ est égale au rayon de courbure $\mathrm{R}$. Nous pouvons donc dire que \emph{le rayon de courbure est égal au rayon du cercle osculateur}. Le point $\mathrm{O}$, centre du cercle osculateur, est dit \emph{le centre de courbure} de la courbe en $\mathrm{M}$.

Désignons par $\alpha'$, $\beta'$, $\gamma'$ les cosinus directeurs de la direction $\mathrm{MO}$, allant du point $\mathrm{M}$ au centre de courbure~: ce seront les cosinus directeurs d'une direction déterminée sur la normale principale. Le plan $\mathrm{Q}$ étant perpendiculaire au plan $\mathrm{P}$ est perpendiculaire à la normale principale, et l'on a, par suite,
\[
\frac{d\alpha}{\alpha'}=\frac{d\beta}{\beta'}=\frac{d\gamma}{\gamma'}.
\]

D'autre part, les coordonnées du point $\mathrm{O}$ étant $x+\mathrm{R}\alpha'$, $y+\mathrm{R}\beta'$, $z+\mathrm{R}\gamma'$, et ce point étant dans le plan $\mathrm{Q}$, on a
\[
\mathrm{R}(\alpha'\,d\alpha+\beta'\,d\beta+\gamma'\,d\gamma)=ds.
\]

La valeur commune des rapports précédents est donc $\dfrac{ds}{\mathrm{R}}$, puisque $\alpha'^2+\beta'^2+\gamma'^2=1$. \emph{Nous obtenons ainsi les formules très importantes}
\[
\frac{d\alpha}{ds}=\frac{\alpha'}{\mathrm{R}},\qquad \frac{d\beta}{ds}=\frac{\beta'}{\mathrm{R}},\qquad \frac{d\gamma}{ds}=\frac{\gamma'}{\mathrm{R}}.
\]

\Para{3.} Un plan quelconque passant par la tangente en $\mathrm{M}$, sauf le plan osculateur, laisse du même côté la courbe dans le voisinage de ce point. Il est intéressant de remarquer que la direction $\mathrm{MO}$ sera, par rapport à ce plan, du même côté que la courbe. Il suffira de le vérifier dans un cas particulier. Prenons, par exemple, le plan
\[
(\mathrm{X}-x)\alpha'+(\mathrm{Y}-y)\beta'+(\mathrm{Z}-z)\gamma'=0
\]
\Folio{363}%
perpendiculaire à la normale principale. En substituant les coordonnées du point $\mathrm{O}$ dans le premier membre de l'équation de ce plan, le résultat de la substitution, $\mathrm{R}$, est positif. D'autre part, en prenant l'arc $s$ comme variable indépendante, les coordonnées $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ d'un point de la courbe voisin de $\mathrm{M}$ sont données par les développements
\[
\mathrm{X}=x+\frac{dx}{ds}\Delta s+\frac{1}{1.2}\frac{d^2x}{ds^2}\Delta s^2+\ldots,
\]
et les formules analogues pour $\mathrm{Y}$ et $\mathrm{Z}$. En substituant dans le premier membre de l'équation du plan précédent, on a de suite, en remplaçant $\alpha'$ par $\mathrm{R}\dfrac{d^2x}{ds^2}$, et pareillement pour $\beta'$ et $\gamma'$,
\[
\frac{1}{1.2}\frac{1}{\mathrm{R}}\Delta s^2+\ldots.
\]

Le résultat de la substitution est donc aussi positif, ce qui justifie la remarque que nous avons énoncée.

\Para{4.} Après avoir considéré l'angle des tangentes en deux points voisins, il est naturel d'étudier l'angle de deux plans osculateurs; on arrive ainsi à la notion de \emph{seconde courbure} ou \emph{torsion}.

Menons les plans osculateurs en deux points $\mathrm{M}$ et $\mathrm{M}'$ d'une courbe gauche, et les normales à ces plans. Ces normales font un angle $\tau$; le rapport $\dfrac{\tau}{\Delta s}$ est la torsion moyenne de l'arc $\mathrm{M}\mathrm{M}'=\Delta s$, et la \emph{torsion} au point $\mathrm{M}$ est la limite de ce rapport quand $\mathrm{M}'$ tend vers $\mathrm{M}$.

Pour évaluer cette limite, nous désignerons par $\alpha''$, $\beta''$, $\gamma''$ les cosinus directeurs de l'une des deux directions sur la normale au plan osculateur. Le calcul à faire est identique à celui qui nous a donné, pour le rayon de courbure, la formule
\[
\frac{1}{\mathrm{R}^2}=\frac{d\alpha^2+d\beta^2+d\gamma^2}{ds^2}.
\]

Désignons par $\dfrac{1}{\mathrm{T}}$ la limite cherchée; on appellera $\mathrm{T}$ le \emph{rayon de torsion} au point $\mathrm{M}$. Il vient
\[
\frac{1}{\mathrm{T}^2}=\frac{d\alpha^{\prime\prime 2}+d\beta^{\prime\prime 2}+d\gamma^{\prime\prime 2}}{ds^2}.
\]

\Folio{364}%
Si l'on veut avoir $\mathrm{T}$ en fonction des coordonnées du point $\mathrm{M}$, il vaut mieux partir des deux normales au plan osculateur
\[
\frac{x}{\mathrm{A}}=\frac{y}{\mathrm{B}}=\frac{z}{\mathrm{C}}
\]
et
\[
\frac{x}{\mathrm{A}+\Delta \mathrm{A}}=\frac{y}{\mathrm{B}+\Delta \mathrm{B}}=\frac{z}{\mathrm{C}+\Delta \mathrm{C}}.
\]

Soit $\varepsilon$ l'angle infiniment petit de ces deux droites; on a
\[
\sin^2\varepsilon=\frac{(\mathrm{A}\,\Delta \mathrm{B}-\mathrm{B}\,\Delta \mathrm{A})^2+(\mathrm{B}\,\Delta \mathrm{C}-\mathrm{C}\,\Delta \mathrm{B})^2+(\mathrm{C}\,\Delta \mathrm{A}-\mathrm{A}\,\Delta \mathrm{C})^2}{(\mathrm{A}^2+\mathrm{B}^2+\mathrm{C}^2)[(\mathrm{A}+\Delta \mathrm{A})^2+(\mathrm{B}+\Delta \mathrm{B})^2+(\mathrm{C}+\Delta \mathrm{C})^2]}
\]
et, par suite,
\[
\frac{1}{\mathrm{T}^2}=\frac{(\mathrm{A}\,d\mathrm{B}-\mathrm{B}\,d\mathrm{A})^2+(\mathrm{B}\,d\mathrm{C}-\mathrm{C}\,d\mathrm{B})^2+(\mathrm{C}\,d\mathrm{A}-\mathrm{A}\,d\mathrm{C})^2}{ds^2(\mathrm{A}^2+\mathrm{B}^2+\mathrm{C}^2)^2}.
\]

Or $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$ vérifient les deux équations
\[
\begin{aligned}
\mathrm{A}\,dx+\mathrm{B}\,dy+\mathrm{C}\,dz&=0,\\
\mathrm{A}\,d^2x+\mathrm{B}\,d^2y+\mathrm{C}\,d^2z&=0.
\end{aligned}
\]

On peut substituer à la seconde de ces deux équations la suivante
\[
d\mathrm{A}\,dx+d\mathrm{B}\,dy+d\mathrm{C}\,dz=0;
\]
on en conclut
\[
\frac{dx}{\mathrm{B}\,d\mathrm{C}-\mathrm{C}\,d\mathrm{B}}=\frac{dy}{\mathrm{C}\,d\mathrm{A}-\mathrm{A}\,d\mathrm{C}}=\frac{dz}{\mathrm{A}\,d\mathrm{B}-\mathrm{B}\,d\mathrm{A}}.
\]

Soit $\dfrac{1}{\delta}$ la valeur commune de ces rapports; nous aurons
\[
\frac{1}{\mathrm{T}}=\frac{\delta}{\mathrm{A}^2+\mathrm{B}^2+\mathrm{C}^2}.\tag{1}
\]

Pour calculer $\delta$, prenons, par exemple, l'égalité
\[
\delta\,dz=\mathrm{A}\,d\mathrm{B}-\mathrm{B}\,d\mathrm{A}.
\]

En remplaçant $\mathrm{A}$ et $\mathrm{B}$ par $dy\,d^2z-dz\,d^2y$ et $dz\,d^2x-dx\,d^2z$, on a de suite
\[
\delta=\begin{vmatrix}
dx&dy&dz\\
d^2x&d^2y&d^2z\\
d^3y\Sic{p364a}&d^3y&d^3z
\end{vmatrix}.
\]

\Folio{365}%
Nous avons donc l'expression de la torsion $\dfrac{1}{\mathrm{T}}$ donnée par la formule (1).

Dans une courbe plane, la torsion est nulle en chaque point, et inversement, si $\dfrac{1}{\mathrm{T}}=0$, il faudra que $\delta=0$, c'est-à-dire que la courbe sera plane.

\Unit{13.II}
\begin{headc}\textbf{II. --- Formules de Frenet. --- Quelques applications.}\end{headc}

\Para{5.} Nous avons trouvé précédemment les formules
\[
\frac{d\alpha}{ds}=\frac{\alpha'}{\mathrm{R}},\qquad \frac{d\beta}{ds}=\frac{\beta'}{\mathrm{R}},\qquad \frac{d\gamma}{ds}=\frac{\gamma'}{\mathrm{R}}.
\]

A ce système de formules, nous allons en adjoindre deux autres qui sont fondamentaux dans la théorie des courbes gauches.

Des formules précédentes, il résulte que
\[
\frac{d\alpha}{\alpha'}=\frac{d\beta}{\beta'}=\frac{d\gamma}{\gamma'}.\tag{2}
\]

Or considérons la courbe gauche $\Gamma$ à laquelle restent tangentes les droites polaires, c'est-à-dire l'arête de rebroussement de la développable enveloppe des plans normaux. Le plan osculateur à la courbe $\Gamma$ est le plan normal de la courbe initiale; on peut donc prendre comme cosinus directeurs de la normale au plan osculateur de $\Gamma$ les cosinus $\alpha$, $\beta$, $\gamma$; d'ailleurs, la droite polaire étant la tangente de $\Gamma$, en appliquant à cette courbe les relations (2), nous avons
\[
\frac{d\alpha''}{\alpha'}=\frac{d\beta''}{\beta'}=\frac{d\gamma''}{\gamma'}.
\]

Or, en se reportant à la formule
\[
\frac{1}{\mathrm{T}^2}=\frac{d\alpha^{\prime\prime 2}+d\beta^{\prime\prime 2}+d\gamma^{\prime\prime 2}}{ds^2},
\]
on voit que la valeur commune de ces rapports est $\pm\dfrac{ds}{\mathrm{T}}$. Mais $\mathrm{T}$ est une longueur qui n'a été définie jusqu'ici que par son carré; donnons-lui un signe tel que l'on doive prendre le signe \emph{plus} dans
\Folio{366}%
l'expression précédente. On pourra alors écrire
\[
\frac{d\alpha''}{ds}=\frac{\alpha'}{\mathrm{T}},\qquad \frac{d\beta''}{ds}=\frac{\beta'}{\mathrm{T}},\qquad \frac{d\gamma''}{ds}=\frac{\gamma'}{\mathrm{T}}.
\]

Quand on aura sur la normale au plan osculateur, souvent appelée la \emph{binormale}, choisi une direction déterminée, le signe de $\mathrm{T}$ s'ensuivra. Ainsi, tandis que le rayon de courbure $\mathrm{R}$ dans nos formules est une quantité essentiellement positive, le rayon de torsion $\mathrm{T}$ a un signe variable~: ce signe varie avec la direction que l'on veut considérer sur la binormale. Pour bien fixer les idées, il est simple de convenir que l'on prend, sur la binormale, la direction $\mathrm{MB}$, telle que le trièdre $(\mathrm{MTNB})$, $\mathrm{MT}$ désignant la tangente et $\mathrm{MN}$ la normale principale (sur ces deux droites, nous avons des directions parfaitement déterminées), soit de même sens de rotation que le trièdre des coordonnées, ce qui revient à dire que
\[
\begin{vmatrix}
\alpha&\beta&\gamma\\
\alpha'&\beta'&\gamma'\\
\alpha''&\beta''&\gamma''
\end{vmatrix}=+1.
\]

\Para{6.} Au second système de formules, que nous venons de trouver, adjoignons-en un troisième. Je partirai, à cet effet, de la relation
\[
\alpha'\,d\alpha'+\beta'\,d\beta'+\gamma'\,d\gamma'=0,
\]
que l'on peut écrire
\[
\begin{vmatrix}
\alpha&\alpha''&d\alpha'\\
\beta&\beta''&d\beta'\\
\gamma&\gamma''&d\gamma'
\end{vmatrix}=0;
\]
on aura donc
\[
\begin{aligned}
d\alpha'&=\lambda\alpha+\mu\alpha'',\\
d\beta'&=\lambda\beta+\mu\beta'',\\
d\gamma'&=\lambda\gamma+\mu\gamma''.
\end{aligned}
\]

$\lambda$ et $\mu$ ont des valeurs très simples, qui se calculent de suite~: différentions, en effet, l'identité
\[
\alpha\alpha'+\beta\beta'+\gamma\gamma'=0,
\]
on a
\[
\alpha\,d\alpha'+\beta\,d\beta'+\gamma\,d\gamma'=-\frac{ds}{\mathrm{R}},
\]
\Folio{367}%
et, par suite,
\[
\lambda=-\frac{ds}{\mathrm{R}}.
\]

En partant de l'identité
\[
\alpha'\alpha''+\beta'\beta''+\gamma'\gamma''=0,
\]
on trouve de même
\[
\mu=-\frac{ds}{\mathrm{T}},
\]
et nous avons, par suite, les formules
\[
\frac{d\alpha'}{ds}=-\frac{\alpha}{\mathrm{R}}-\frac{\alpha''}{\mathrm{T}},\quad
\frac{d\beta'}{ds}=-\frac{\beta}{\mathrm{R}}-\frac{\beta''}{\mathrm{T}},\quad
\frac{d\gamma'}{ds}=-\frac{\gamma}{\mathrm{R}}-\frac{\gamma''}{\mathrm{T}},
\]
auxquelles nous voulions parvenir.

En résumé, nous avons le système des neuf formules, dues à Frenet, et qui sont fort importantes dans la théorie des courbes gauches. Elles permettent d'exprimer les différentielles des neuf cosinus en fonction des cosinus eux-mêmes, de la courbure et de la torsion. J'écris de nouveau la première formule de chaque groupe
\[
\frac{d\alpha}{ds}=\frac{\alpha'}{\mathrm{R}},\qquad
\frac{d\alpha'}{ds}=-\frac{\alpha}{\mathrm{R}}-\frac{\alpha''}{\mathrm{T}},\qquad
\frac{d\alpha''}{ds}=\frac{\alpha'}{\mathrm{T}},
\]
les autres s'en déduisant en remplaçant les $\alpha$ respectivement par les $\beta$ et les $\gamma$.

\Para{7.} Faisons de ces formules quelques applications. Cherchons d'abord une expression du rayon de la sphère osculatrice au point $\mathrm{M}$. Il faut, pour avoir les coordonnées du centre $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ du centre de la sphère osculatrice, adjoindre à l'équation
\[
(\mathrm{X}-x)\alpha+(\mathrm{Y}-y)\beta+(\mathrm{Z}-z)\gamma=0
\]
les résultats obtenus en la différentiant deux fois. Une première différentiation donne, en faisant usage des formules de Frenet,
\[
(\mathrm{X}-x)\alpha'+(\mathrm{Y}-y)\beta'+(\mathrm{Z}-z)\gamma'=\mathrm{R}
\]
et, en différentiant une seconde fois,
\[
(\mathrm{X}-x)\alpha''+(\mathrm{Y}-y)\beta''+(\mathrm{Z}-z)\gamma''=-\mathrm{T}\frac{d\mathrm{R}}{ds}.
\]

\Folio{368}%
Nous aurons de suite le rayon $\rho$ de la sphère osculatrice, en faisant la somme des carrés de ces trois équations,
\[
\rho^2=(\mathrm{X}-x)^2+(\mathrm{Y}-y)^2+(\mathrm{Z}-z)^2=\mathrm{R}^2+\mathrm{T}^2\left(\frac{d\mathrm{R}}{ds}\right)^2.
\]

Arrêtons-nous un moment sur un cas particulier intéressant. Supposons que la courbe proposée ait son rayon de courbure $\mathrm{R}$ constant. On a, dans ce cas,
\[
\rho=\mathrm{R}.
\]

Le centre de la sphère osculatrice est alors au centre de courbure $\mathrm{O}$ de la courbe. Le lieu de ce point est une courbe $\Gamma$ tangente en chaque point à la droite polaire. Le plan osculateur en $\mathrm{O}$ à $\Gamma$ sera le plan normal à la courbe proposée en $\mathrm{M}$; d'autre part, le plan normal en $\mathrm{O}$ à $\Gamma$ sera le plan osculateur à $\mathrm{C}$ en $\mathrm{M}$. Il en résulte que la droite polaire correspondant au point $\mathrm{O}$ de la courbe $\Gamma$ sera la tangente en $\mathrm{M}$ à $\mathrm{C}$. Il y a donc réciprocité entre les courbes $\mathrm{C}$ et $\Gamma$~: elles ont même rayon de courbure aux points correspondants, et la tangente de l'une est la droite polaire de l'autre.

\Para{8.} Comme seconde application, demandons-nous, avec M.~Bertrand, \emph{si les normales principales d'une courbe $\mathrm{C}$ peuvent être les normales principales d'une autre courbe}. Soit $\mathrm{M}$ un point quelconque de $\mathrm{C}$ et $\mathrm{MN}$ la normale principale en ce point. Soit $\mathrm{M}_1$ un point situé sur $\mathrm{MN}$~: le lieu des points $\mathrm{M}_1$ forme une courbe $\mathrm{C}_1$. Peut-on choisir $\mathrm{M}\mathrm{M}_1=a$, de telle sorte que $\mathrm{MN}$ soit la normale principale de la courbe $\mathrm{C}_1$? Les coordonnées $(x_1,y_1,z_1)$ de $\mathrm{M}_1$ sont
\[
x_1=x+a\alpha',\qquad y_1=y+a\beta',\qquad z_1=z+a\gamma':
\]
$a$ sera nécessairement constant, car on devra avoir
\[
\alpha'\,dx_1+\beta'\,dy_1+\gamma'\,dz_1=0,
\]
qui conduit à
\[
da=0.
\]

Nous aurons
\[
dx_1=dx+a\,d\alpha'=\left[\alpha\left(1-\frac{a}{\mathrm{R}}\right)-\frac{a}{\mathrm{T}}\alpha''\right]ds.
\]

En désignant donc par $\alpha_1$, $\beta_1$, $\gamma_1$ les cosinus directeurs de la
\Folio{369}%
tangente en $\mathrm{M}_1$ à la courbe $\mathrm{C}_1$, on doit avoir
\[
\left\{\begin{aligned}
\alpha_1&=\lambda\left[\alpha\left(1-\frac{a}{\mathrm{R}}\right)-\frac{a}{\mathrm{T}}\alpha''\right],\\
\beta_1&=\lambda\left[\beta\left(1-\frac{a}{\mathrm{R}}\right)-\frac{a}{\mathrm{T}}\beta''\right],\\
\gamma_1&=\lambda\left[\gamma\left(1-\frac{a}{\mathrm{R}}\right)-\frac{a}{\mathrm{T}}\gamma''\right],
\end{aligned}\right.\tag{3}
\]
$\lambda$ étant un facteur de proportionnalité.

D'après l'hypothèse faite, $d\alpha_1$, $d\beta_1$, $d\gamma_1$, qui sont proportionnels aux cosinus directeurs de la normale principale de $\mathrm{C}_1$, doivent être proportionnels à $\alpha'$, $\beta'$, $\gamma'$, c'est-à-dire que
\[
d\alpha_1=\mu\alpha',\qquad d\beta_1=\mu\beta',\qquad d\gamma_1=\mu\gamma'.
\]

En remplaçant $\alpha_1$, $\beta_1$, $\gamma_1$ par leurs valeurs, il vient
\[
\begin{aligned}
&d\lambda\left[\alpha\left(1-\frac{a}{\mathrm{R}}\right)-\frac{a}{\mathrm{T}}\alpha''\right]\\
&\quad+\lambda\left\{\left[\frac{\alpha'}{\mathrm{R}}\left(1-\frac{a}{\mathrm{R}}\right)-\frac{a}{\mathrm{T}}\frac{\alpha'}{\mathrm{T}}\right]ds
-a\alpha\,d\left(\frac{1}{\mathrm{R}}\right)-a\alpha''\,d\left(\frac{1}{\mathrm{T}}\right)\right\}-\mu\alpha'=0
\end{aligned}
\]
et deux autres équations analogues, où les $\alpha$ sont remplacés par les $\beta$ et les $\gamma$. Nous avons donc trois équations de la forme
\[
\begin{aligned}
\mathrm{L}\alpha+\mathrm{M}\alpha'+\mathrm{N}\alpha''&=0,\\
\mathrm{L}\beta+\mathrm{M}\beta'+\mathrm{N}\beta''&=0,\\
\mathrm{L}\gamma+\mathrm{M}\gamma'+\mathrm{N}\gamma''&=0,
\end{aligned}
\]
ce qui entraîne nécessairement $\mathrm{L}=\mathrm{M}=\mathrm{N}=0$; par suite, en laissant de côté l'équation contenant $\mu$,
\[
\begin{aligned}
d\lambda\left(1-\frac{a}{\mathrm{R}}\right)-a\lambda\,d\left(\frac{1}{\mathrm{R}}\right)&=0,\\
-\frac{a}{\mathrm{T}}d\lambda-a\lambda\,d\left(\frac{1}{\mathrm{T}}\right)&=0.
\end{aligned}
\]

Donc
\[
\frac{d\lambda}{\lambda}=\frac{a\,d\left(\dfrac{1}{\mathrm{R}}\right)}{1-\dfrac{a}{\mathrm{R}}}=-\frac{d\left(\dfrac{1}{\mathrm{T}}\right)}{\dfrac{1}{\mathrm{T}}}
\]
\Folio{370}%
et, en intégrant,
\[
-\log\left(1-\frac{a}{\mathrm{R}}\right)+\log\frac{1}{\mathrm{T}}+\log \mathrm{C}=0,\tag{4}
\]
$\mathrm{C}$ étant une constante. On a enfin
\[
1-\frac{a}{\mathrm{R}}-\frac{\mathrm{C}}{\mathrm{T}}=0.
\]

\emph{Il y a par suite une relation linéaire entre $\dfrac{1}{\mathrm{R}}$ et $\dfrac{1}{\mathrm{T}}$, c'est-à-dire entre la courbure et la torsion.} Réciproquement, si cette relation est vérifiée, en portant sur chaque normale principale une longueur $a$, on aura une courbe ayant mêmes normales principales que la proposée. On peut, en effet, trouver alors des valeurs de $\lambda$ et de $\mu$ satisfaisant aux trois équations
\[
\mathrm{L}=0,\qquad \mathrm{M}=0,\qquad \mathrm{N}=0,
\]
et, par conséquent, $d\alpha_1$, $d\beta_1$, $d\gamma_1$ sont proportionnels à $\alpha'$, $\beta'$, $\gamma'$, ce qui montre que les deux courbes ont mêmes normales principales.

La valeur de $\lambda$ est complètement déterminée par la condition
\[
\alpha_1^2+\beta_1^2+\gamma_1^2=1.
\]

Les équations (3) donnent alors
\[
\lambda=\frac{1}{\sqrt{\left(1-\dfrac{a}{\mathrm{R}}\right)^2+\dfrac{a^2}{\mathrm{T}^2}}}=\frac{\mathrm{T}}{\sqrt{\mathrm{C}^2+a^2}}.
\]

Cherchons l'angle $\mathrm{V}$ des deux tangentes aux courbes $\mathrm{C}$ et $\mathrm{C}_1$; son cosinus sera donné par la formule
\[
\cos \mathrm{V}=\alpha\alpha_1+\beta\beta_1+\gamma\gamma_1=\lambda\left(1-\frac{a}{\mathrm{R}}\right)=\frac{\mathrm{C}}{\sqrt{\mathrm{C}^2+a^2}}.
\]

\emph{L'angle $\mathrm{V}$ est donc constant.} On peut encore dire que les plans osculateurs aux deux courbes aux points correspondants font un angle constant.

Dans le calcul général qui précède, on a supposé que l'on n'avait constamment ni $a=\mathrm{R}$, ni $\dfrac{1}{\mathrm{T}}=0$. Le second cas donnant une
\Folio{371}%
courbe plane est sans intérêt; il n'en est pas de même du premier. Les courbes, dont le rayon de courbure est constant, satisfont à la question proposée~: c'est ce que montre le calcul précédent, puisque les trois équations en $\lambda$ et $\mu$ se réduisent à deux. Nous avons considéré ces courbes (\S~7); elles rentrent dans le cas général pour $\mathrm{C}=0$~: l'angle $\mathrm{V}$ est alors égal à $\dfrac{\pi}{2}$.

\Unit{13.III}
\begin{headc}\textbf{III. --- Développées des courbes gauches. --- Hélices.}\par\textbf{Courbes sphériques.}\end{headc}

\Para{9.} Pour étendre aux courbes gauches la théorie des développées, proposons-nous de chercher si l'on peut grouper les normales d'une courbe gauche de manière qu'elles soient tangentes à une même courbe.

Soit $\mathrm{M}$ un point quelconque d'une courbe $\mathrm{C}$; nous désignons par $\mathrm{MN}$ la normale principale, et par $\mathrm{M}\mathrm{N}'$ une normale engendrant une surface développable. Soit $\mathrm{I}$ le point où cette dernière droite touche son enveloppe. Désignons par $a$ et $b$ les coordonnées du point $\mathrm{I}$ dans le plan normal, rapportées à la normale principale et à la binormale. Les coordonnées de $\mathrm{M}$ étant $x$, $y$, $z$ et celles de $\mathrm{I}$ $x_1$, $y_1$, $z_1$, on aura
\[
\begin{aligned}
x_1&=x+a\alpha'+b\alpha'',\\
y_1&=y+a\beta'+b\beta'',\\
z_1&=z+a\gamma'+b\gamma''.
\end{aligned}
\]

Écrivons que $dx_1$, $dy_1$, $dz_1$ sont proportionnels aux différences $x_1-x$, $y_1-y$, $z_1-z$~: on exprimera ainsi que la courbe lieu du point $\mathrm{I}$ est tangente à $\mathrm{MI}$. Il vient
\[
\alpha\,ds+\alpha'\,da+\alpha''\,db+a\left(-\frac{\alpha}{\mathrm{R}}-\frac{\alpha''}{\mathrm{T}}\right)ds+b\alpha'\frac{ds}{\mathrm{T}}=\lambda(a\alpha'+b\alpha'')
\]
ou, en ordonnant,
\[
\alpha\,ds\left(1-\frac{a}{\mathrm{R}}\right)+\alpha'\left(da+\frac{b\,ds}{\mathrm{T}}-a\lambda\right)+\alpha''\left(db-\frac{a\,ds}{\mathrm{T}}-b\lambda\right)=0
\]
et deux équations analogues en remplaçant les $\alpha$ par les $\beta$ et les $\gamma$. De ces trois équations on conclut nécessairement que les
\Folio{372}%
coefficients de $\alpha$, $\alpha'$, $\alpha''$ sont nuls. On a donc
\[
\left\{\begin{aligned}
1-\frac{a}{\mathrm{R}}&=0,\\
da+\frac{b\,ds}{\mathrm{T}}-a\lambda&=0,\\
db-\frac{a\,ds}{\mathrm{T}}-b\lambda&=0.
\end{aligned}\right.\tag{5}
\]

La première équation $a=\mathrm{R}$ montre que \emph{le point $\mathrm{I}$ est situé sur la droite polaire.} En éliminant $\lambda$ entre les deux dernières équations, nous avons
\[
b\,da-a\,db+(a^2+b^2)\frac{ds}{\mathrm{T}}=0,
\]
que l'on peut écrire
\[
\frac{a\,db-b\,da}{a_2+b^2}\Sic{p372a}=\frac{ds}{\mathrm{T}}.
\]

Soit
\[
\int\frac{ds}{\mathrm{T}}=\tau,
\]
$\tau$ étant une fonction du paramètre dont dépend la position du point $\mathrm{M}$ sur la courbe; l'équation précédente donne, en intégrant,
\[
b=a\tang(\tau+\mathrm{C}),
\]
$\mathrm{C}$ étant une constante arbitraire. En prenant donc
\[
x_1=x+\mathrm{R}\alpha'+\mathrm{R}\alpha''\tang(\tau+\mathrm{C})
\]
et les deux équations analogues, on obtient \emph{une développée de la courbe gauche}, c'est-à-dire une courbe dont les tangentes sont normales à la courbe gauche. Il y a une infinité de développées, puisqu'il figure dans la formule une constante arbitraire $\mathrm{C}$. Toutes ces développées sont situées sur la surface polaire.

Il est aisé de voir qu'un arc de développée s'exprime, comme dans le cas des courbes planes, par la différence de deux lignes droites. On a, en effet,
\[
ds_1^2=dx_1^2+dy_1^2+dz_1^2=\lambda^2[(a\alpha'+b\alpha'')^2+\ldots]=\lambda^2(a^2+b^2).
\]

Pour calculer $\lambda$, éliminons $\dfrac{ds}{\mathrm{T}}$ entre les deux équations (5); il
\Folio{373}%
vient
\[
a\,da+b\,db=\lambda(a^2+b^2),
\]
donc
\[
ds_1^2=\frac{(a\,da+b\,db)^2}{a^2+b^2},
\]
ou encore
\[
ds_1=\frac{a\,da+b\,db}{\sqrt{a^2+b^2}}=d\left(\sqrt{a^2+b^2}\right).
\]

Mais $\mathrm{MI}=\sqrt{a^2+b^2}$. Donc si $\mathrm{MI}$ varie dans le même sens quand on passe de $\mathrm{I}$ à $\mathrm{I}'$ l'arc $\mathrm{I}\mathrm{I}'$ de la développée sera égale à la différence $\mathrm{M}'\mathrm{I}'-\mathrm{MI}$. \emph{C'est le même théorème que pour les courbes planes.}

\Para{10.} Les normales principales d'une courbe gauche peuvent-elles former une surface développable? Il faudrait pour cela
\[
b=0,
\]
c'est-à-dire
\[
\tau+\mathrm{C}=0,
\]
et par suite
\[
\frac{1}{\mathrm{T}}=0,\qquad \text{puisque}\qquad d\tau=\frac{ds}{\mathrm{T}}.
\]

La torsion de la courbe étant constamment nulle, la courbe serait plane.

Ce résultat peut d'ailleurs s'établir immédiatement sans calcul. En effet, si $\mathrm{MN}$ était génératrice d'une surface développable, le plan tangent en $\mathrm{M}$ à cette surface serait le plan $\mathrm{MNT}$, $\mathrm{MT}$ étant la tangente. Cette développable serait donc l'enveloppe du plan osculateur à la courbe en $\mathrm{M}$; la caractéristique du plan osculateur serait alors la normale principale~: résultat inadmissible, puisque nous avons vu que cette caractéristique est la tangente $\mathrm{MT}$.

Une courbe plane a, comme toute courbe, une infinité de développées. Pour une courbe plane, $\tau$ se réduisant à une constante, l'angle, formé par la normale principale $\mathrm{MN}$ et la normale $\mathrm{M}\mathrm{N}'$ engendrant une développable, sera constant. Les développées d'une courbe plane seront donc des courbes dont les tangentes font un angle constant avec le plan de la courbe, ou encore seront des courbes dont les tangentes font un angle constant avec une
\Folio{374}%
direction fixe. On donne le nom d'\emph{hélices} aux courbes jouissant de cette propriété~: nous allons les étudier avec quelques détails.

\Para{11.} Prenons donc une courbe $\mathrm{C}$ dont la tangente fasse, avec une direction fixe que nous prendrons comme axe des $z$, un angle constant, dont $\gamma$ représentera le cosinus. On a
\[
\frac{dz}{ds}=\gamma,
\]
donc
\[
z=\gamma s,
\]
en supposant, comme il est possible, que $z=0$ pour $s=0$.

En exprimant les coordonnées $x$, $y$, $z$ en fonction de l'arc $s$, nous aurons
\[
\begin{aligned}
x&=f(s),\\
y&=\varphi(s),\\
z&=\gamma s,
\end{aligned}
\]
et puisque
\[
dx^2+dy^2+dz^2=ds^2,
\]
on aura
\[
f'^2(s)+\varphi'^2(s)=1-\gamma^2.
\]

Considérons le cylindre parallèle à $\mathrm{O}z$ et passant par la courbe $\mathrm{C}$. Soit $\mathrm{C}_1$ sa section droite~: l'arc $s_1$ de cette section droite sera donné par la formule
\[
ds_1^2=dx^2+dy^2=[f'^2(s)+\varphi'^2(s)]\,ds^2=(1-\gamma^2)\,ds^2:
\]
donc, en comptant $s_1$ à partir du point où l'hélice rencontre le plan des $xy$,
\[
s_1=s\sqrt{1-\gamma^2}.
\]

Les cosinus directeurs de la normale principale à une courbe sont proportionnels à
\[
\frac{d^2x}{ds^2},\qquad \frac{d^2y}{ds^2},\qquad \frac{d^2z}{ds^2}.
\]

Or ici $\dfrac{d^2z}{ds^2}=0$~: la normale principale sera parallèle au plan des $xy$, et par suite \emph{normale au cylindre projetant la courbe sur ce plan}.

Soit $\mathrm{M}$ un point de $\mathrm{C}$ et $\mathrm{M}_1$ sa projection sur $\mathrm{C}_1$. Calculons le
\Folio{375}%
rayon de courbure $\mathrm{R}$ de $\mathrm{C}$ en $\mathrm{M}$, et celui $\mathrm{R}_1$ de $\mathrm{C}_1$ en $\mathrm{M}_1$,
\[
\frac{1}{\mathrm{R}^2}=\left(\frac{d^2x}{ds^2}\right)^2+\left(\frac{d^2y}{ds^2}\right)^2,
\]
et
\[
\frac{1}{\mathrm{R}_1^2}=\left(\frac{d^2x}{ds_1^2}\right)^2+\left(\frac{d^2y}{ds_1^2}\right)^2.
\]

Puisque $s_1=s\sqrt{1-\gamma^2}$, on a
\[
\frac{d^2x}{ds_1^2}=\frac{1}{1-\gamma^2}\frac{d^2x}{ds^2},\qquad
\frac{d^2y}{ds_1^2}=\frac{1}{1-\gamma^2}\frac{d^2y}{ds^2},
\]
donc
\[
\frac{1}{\mathrm{R}_1^2}=\frac{1}{(1-\gamma^2)^2}\frac{1}{\mathrm{R}^2},
\]
ou
\[
\mathrm{R}=\frac{\mathrm{R}_1}{1-\gamma^2}.
\]

Les deux rayons de courbure sont dans un rapport constant.

En particulier, si l'hélice est circulaire, c'est-à-dire si la section droite $\mathrm{C}_1$ est un cercle, son rayon de courbure sera constant.

\Para{12.} Considérons la binormale en un point quelconque $\mathrm{M}$ de l'hélice~: elle est située dans le plan tangent au cylindre en $\mathrm{M}$, et, dans ce plan, elle est perpendiculaire à la tangente $\mathrm{MT}$.

Elle fait donc un angle constant avec l'axe des $z$, et le cosinus de cet angle est $\sqrt{1-\gamma^2}$. Or une des formules de Frenet s'écrit
\[
\frac{d\gamma'}{ds}=-\frac{\gamma}{\mathrm{R}}-\frac{\gamma''}{\mathrm{T}},
\]
et, puisque $\gamma'=0$, nous avons
\[
\frac{\mathrm{R}}{\mathrm{T}}=-\frac{\gamma}{\gamma''}=-\frac{\gamma}{\sqrt{1-\gamma^2}}=\text{const.}
\]

\emph{Le rapport entre le rayon de courbure et le rayon de torsion est constant dans une hélice.}

M.~Bertrand a montré que, réciproquement, toute courbe, pour laquelle $\dfrac{\mathrm{R}}{\mathrm{T}}$ est constant, est une hélice. Les formules de Frenet vont
\Folio{376}%
nous conduire de suite à ce théorème. Des relations
\[
\frac{d\alpha}{ds}=\frac{\alpha'}{\mathrm{R}},\qquad \frac{d\alpha''}{ds}=\frac{\alpha'}{\mathrm{T}},
\]
on tire
\[
\frac{d\alpha''}{d\alpha}=\frac{d\beta''}{d\beta}=\frac{d\gamma''}{d\gamma}=\frac{\mathrm{R}}{\mathrm{T}}=k,
\]
$k$ désignant, par hypothèse, une constante.

Donc
\[
\begin{aligned}
\alpha''&=k\alpha+\mathrm{C},\\
\beta''&=k\beta+\mathrm{C}',\\
\gamma''&=k\gamma+\mathrm{C}'',
\end{aligned}
\]
$\mathrm{C}$, $\mathrm{C}'$ et $\mathrm{C}''$ étant trois constantes. Celles-ci ne peuvent être nulles à la fois, car, des équations précédentes, on conclut
\[
\mathrm{C}\alpha''+\mathrm{C}'\beta''+\mathrm{C}''\gamma''=1.
\]

Multiplions les trois équations par $d\alpha$, $d\beta$, $d\gamma$ et ajoutons~: il vient
\[
\mathrm{C}\,d\alpha+\mathrm{C}'\,d\beta+\mathrm{C}''\,d\gamma=0,
\]
et enfin
\[
\mathrm{C}\alpha+\mathrm{C}'\beta+\mathrm{C}''\gamma=\text{const.}
\]

Ceci montre que la tangente à la courbe fait un angle constant avec la direction qui a pour cosinus directeurs
\[
\frac{\mathrm{C}}{\sqrt{\mathrm{C}^2+\mathrm{C}'^2+\mathrm{C}''^2}},\qquad
\frac{\mathrm{C}'}{\sqrt{\mathrm{C}^2+\mathrm{C}'^2+\mathrm{C}''^2}},\qquad
\frac{\mathrm{C}''}{\sqrt{\mathrm{C}^2+\mathrm{C}'^2+\mathrm{C}''^2}}.
\]

\emph{La courbe est donc une hélice}\footnote{La fin du raisonnement précédent suppose essentiellement que la courbe soit \emph{réelle}. C'est seulement dans ce cas qu'on peut être assuré que la somme
\[
\mathrm{C}^2+\mathrm{C}'^2+\mathrm{C}''^2
\]
est différente de zéro. Considérons, par exemple, les courbes dont le rayon de courbure et dont le rayon de torsion soient constants. Si $\mathrm{C}^2+\mathrm{C}'^2+\mathrm{C}''^2\ne0$, la courbe sera une hélice circulaire. Mais plaçons-nous maintenant dans l'hypothèse $\mathrm{C}^2+\mathrm{C}'^2+\mathrm{C}''^2=0$. L'égalité
\[
(\alpha''-k\alpha)^2+(\beta''-k\beta)^2+(\gamma''-k\gamma)^2=0
\]
donne
\[
1+k^2=0.
\]
On a donc $k=\pm i$, $(i=\sqrt{-1})$; soit, par exemple, $k=i$. Il faudra que $\dfrac{\mathrm{R}}{\mathrm{T}}=i$. Dans la formule
\[
\frac{d\alpha'}{ds}=-\frac{\alpha}{\mathrm{R}}-\frac{\alpha''}{\mathrm{T}},
\]
remplaçons $\alpha''$ par sa valeur $i\alpha+\mathrm{C}$ et $\alpha'$ par $\mathrm{R}\dfrac{d\alpha}{ds}$, il vient
\[
\mathrm{R}\frac{d^2\alpha}{ds^2}=-\frac{\mathrm{C}}{\mathrm{T}};
\]
$\alpha$ sera donc un polynôme du second degré en $s$, et $x$ sera par conséquent un polynôme du troisième degré en $s$. Il en est de même pour $y$ et $z$, et l'on obtiendrait ainsi \emph{une cubique gauche imaginaire}, pour laquelle le rayon de courbure et le rayon de torsion sont constants, leur rapport étant égal à $i$. L'existence de cette cubique gauche imaginaire, ayant courbure et torsion constantes, a été signalée par M.~Lyon dans sa thèse \emph{Sur les courbes à torsion constante}, 1890.}.

\Para{13.} Nous terminerons ce Chapitre, en considérant les courbes tracées sur une sphère. On peut introduire dans l'étude de ces courbes une notion importante, susceptible d'ailleurs d'être étendue
\Folio{377}%
à une surface quelconque. Prenons, sur la courbe sphérique $\mathrm{C}$, deux points $\mathrm{M}$ et $\mathrm{M}'$ et menons les arcs de grand cercle tangents à la courbe en ces points. Soit $\varepsilon$ l'angle de ces deux arcs de grand cercle, angle voisin de zéro si $\mathrm{M}'$ est voisin de $\mathrm{M}$. On donne le nom de \emph{courbure géodésique} à la limite du rapport
\[
\frac{\varepsilon}{\Delta s}\qquad(\Delta s=\operatorname{arc} \mathrm{M}\mathrm{M}'),
\]
quand $\mathrm{M}'$ tend vers $\mathrm{M}$. Si nous posons
\[
\frac{1}{\mathrm{G}}=\lim\frac{\varepsilon}{\Delta s},
\]
$\mathrm{G}$ sera dit le \emph{rayon de courbure géodésique} de la courbe au point $\mathrm{M}$.

Nous allons donc calculer $\lim\dfrac{\varepsilon}{\Delta s}$, et il est clair que $\varepsilon$ représente l'angle des normales au plan des deux grands cercles.

Si donc $\alpha_1$, $\beta_1$, $\gamma_1$ désignent les cosinus directeurs de la normale au plan du grand cercle tangent en $\mathrm{M}$ à la courbe $\mathrm{C}$, on
\Folio{378}%
aura, en raisonnant comme dans le calcul du rayon de courbure,
\[
\frac{1}{\mathrm{G}^2}=\frac{(d\alpha_1)^2+(d\beta_1)^2+(d\gamma_1)^2}{ds^2}.
\]

Or on a évidemment
\[
\alpha_1=\frac{\gamma y-\beta z}{a},\qquad
\beta_1=\frac{\alpha z-\gamma x}{a},\qquad
\gamma_1=\frac{\beta x-\alpha y}{a},
\]
en se rappelant que $x^2+y^2+z^2=a^2$.

Il vient alors
\[
\begin{aligned}
\frac{1}{\mathrm{G}^2}&=\frac{(y\,d\gamma-z\,d\beta)^2+(z\,d\alpha-x\,d\gamma)^2+(x\,d\beta-y\,d\alpha)^2}{a^2\,ds^2}\\
&=\frac{(x^2+y^2+z^2)(d\alpha^2+d\beta^2+d\gamma^2)-(x\,d\alpha+y\,d\beta+z\,d\gamma)^2}{a^2\,ds^2}
\end{aligned}
\]
ou
\[
\frac{1}{\mathrm{G}^2}=\frac{1}{\mathrm{R}^2}-\frac{(\alpha'x+\beta'y+\gamma'z)^2}{a^2\mathrm{R}^2},
\]
$\mathrm{R}$ étant le rayon de courbure de $\mathrm{C}$ en $\mathrm{M}$. Ceci posé, considérons la droite polaire $\mathrm{D}$ (\emph{fig.}~18), correspondant au point $\mathrm{M}$~: elle
\[
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\node[font=\small] at (0,4.67) {Fig.~18.};
\coordinate (O) at (0,0);
\coordinate (D) at (-2.02,3.88);
\coordinate (M) at (0.94,3.30);
\coordinate (N) at (-2.19,0.26);
\coordinate (I) at (-0.826,1.587);
\draw[line width=0.43pt] (D)--(O)--(M);
\draw[line width=0.43pt] (N)--(M);
\draw[line width=0.55pt] (-0.52,4.24) .. controls (-0.04,4.04) and (0.52,3.71) .. (M)
  .. controls (1.63,2.64) and (2.00,1.75) .. (2.05,0.76);
\draw[line width=0.35pt] (74.1:0.66) arc[start angle=74.1,end angle=117.5,radius=0.66];
\draw[fill=white,line width=0.35pt] (M) circle (0.038);
\draw[fill=white,line width=0.35pt] (I) circle (0.028);
\fill (O) circle (0.035);
\node[above right,inner sep=1pt] at (M) {$\mathrm{M}$};
\node[right,inner sep=2pt] at (I) {$\mathrm{I}$};
\node[right,inner sep=1pt] at (D) {$\mathrm{D}$};
\node[above left,inner sep=1pt] at (N) {$\mathrm{N}$};
\node[below right,inner sep=1pt] at (O) {$\mathrm{O}$};
\node at (-0.055,0.865) {$\mathrm{V}$};
\node at (1.70,1.04) {$(\mathrm{C})$};
\end{tikzpicture}
\]
passe évidemment par le centre de la sphère; soit, d'autre part, $\mathrm{MN}$ la normale principale rencontrant la droite polaire en $\mathrm{I}$, point qui est le centre de courbure. Appelons enfin $\mathrm{V}$ l'angle $\mathrm{DOM}$, on aura
\[
\frac{\alpha'x+\beta'y+\gamma'z}{a}=\sin \mathrm{V}
\]
et, par suite,
\[
\frac{1}{\mathrm{G}^2}=\frac{1}{a^2\tang^2 \mathrm{V}}.
\]

\Folio{379}%
C'est la formule que nous voulions obtenir pour la courbure géodésique. On peut aussi en conclure
\[
\mathrm{G}=a\tang \mathrm{V}=\frac{a\mathrm{R}}{\sqrt{a^2-\mathrm{R}^2}},
\]
formule simple reliant le rayon de courbure géodésique au rayon de courbure de la courbe.

\Para{14.} Cherchons, comme application, les courbes de la sphère dont le rayon de courbure géodésique est constant. D'après la formule précédente, ceci revient à chercher les courbes de la sphère ayant une courbure constante. Or nous avons vu que le carré du rayon de la sphère osculatrice était donné en général par l'expression
\[
\mathrm{R}^2+\mathrm{T}^2\left(\frac{d\mathrm{R}}{ds}\right)^2.
\]

La sphère osculatrice d'une courbe tracée sur une sphère étant manifestement cette sphère elle-même, on aura, pour toute courbe de notre sphère,
\[
a^2=\mathrm{R}^2+\mathrm{T}^2\left(\frac{d\mathrm{R}}{ds}\right)^2.
\]

Supposons que la courbe ne soit pas plane, alors $\mathrm{T}$ ne sera pas constamment infini et $\dfrac{d\mathrm{R}}{d\mathrm{S}}$\Sic{p379a} étant nul, on aura
\[
a^2=\mathrm{R}^2.
\]

Or $\mathrm{MI}=\mathrm{R}$~: il faudra donc que toutes les normales principales de la courbe passent par le centre. Ces normales formant une surface développable, la courbe devra être plane, résultat contradictoire avec l'hypothèse faite. Par suite, les courbes cherchées sont des courbes planes~: ce sont nécessairement des cercles de la sphère.

\clearpage
\Unit{c14}
\Folio{380}%
\ChapHead{CHAPITRE XIV.}{DES COURBES TRACÉES SUR UNE SURFACE.}

\Unit{14.I}
\begin{headc}
\textbf{I. --- De la courbure des courbes tracées sur une surface.\\
Théorème d'Euler et de Meusnier.}
\end{headc}

\Para{1.} Nous allons étudier la courbure des lignes tracées sur une surface quelconque. Soit
\[
z=f(x,y)
\]
l'équation de cette surface. Pour toutes les valeurs de $x$ et $y$ que nous considérons, il sera supposé que la fonction a des dérivées partielles du premier et du second ordre déterminées et continues. Nous avons déjà posé
\[
p=\frac{\partial z}{\partial x},\qquad q=\frac{\partial z}{\partial y},\qquad
r=\frac{\partial^2 z}{\partial x^2},\qquad s=\frac{\partial^2 z}{\partial x\,\partial y},\qquad t=\frac{\partial^2 z}{\partial y^2}.
\]

Menons la normale au point $\mathrm{M}(x,y,z)$ de la surface. Nous définirons sur cette droite géométrique une direction déterminée $\mathrm{M}\nu$, en considérant la direction qui fait avec l'axe $\mathrm{O}z$ un angle aigu; les cosinus des angles de cette direction avec les axes seront
\[
\frac{-p}{\sqrt{1+p^2+q^2}},\qquad
\frac{-q}{\sqrt{1+p^2+q^2}},\qquad
\frac{+1}{\sqrt{1+p^2+q^2}},
\]
le radical étant pris positivement.

Ceci posé, considérons une courbe $\mathrm{C}$ sur la surface. En désignant toujours par $\alpha$, $\beta$, $\gamma$ les cosinus directeurs de la tangente à cette courbe, on a
\[
p\alpha+q\beta-\gamma=0,
\]
\Folio{381}%
d'où, en différentiant, pour un déplacement sur la courbe,
\[
p\,d\alpha+q\,d\beta-d\gamma+\alpha\,dp+\beta\,dq=0,
\]
relation qui, en se servant des premières formules de Frenet et remplaçant $dp$ et $dq$ par $r\,dx+s\,dy$ et $s\,dx+t\,dy$, devient
\[
\frac{p\alpha'+q\beta'-\gamma'}{\mathrm{R}}+r\alpha^2+2s\alpha\beta+t\beta^2=0.
\]

Or, si $\theta$ désigne l'angle que fait la normale principale $\mathrm{MN}$ à la courbe avec la direction $\mathrm{M}\nu$ de la normale à la surface, on aura
\[
\cos\theta=\frac{\gamma'-p\alpha'-q\beta'}{\sqrt{1+p^2+q^2}},
\]
et \emph{nous avons alors la formule fondamentale}
\[
\frac{\cos\theta}{\mathrm{R}}=\frac{r\alpha^2+2s\alpha\beta+t\beta^2}{\sqrt{1+p^2+q^2}}.
\]

\Para{2.} La relation précédente donne tout ce qui est relatif à la courbure des lignes tracées sur une surface. Nous pouvons en déduire immédiatement le théorème de Meusnier qui ramène la recherche de la courbure des courbes quelconques passant en un point d'une surface à celle des sections normales passant par ce point.

Soient, en effet, deux courbes tracées sur la surface, $\mathrm{MC}$ et $\mathrm{MC}'$ ayant même tangente en $\mathrm{M}$; nous aurons
\[
\frac{\cos\theta}{\mathrm{R}}=\frac{\cos\theta'}{\mathrm{R}'},
\]
$\mathrm{R}'$ et $\theta'$ ayant les mêmes significations pour la seconde courbe que $\mathrm{R}$ et $\theta$ pour la première.

Supposons, de plus, que les deux courbes aient même plan osculateur~: leurs normales principales coïncideront, et l'on aura
\[
\text{soit}\quad\theta=\theta',\qquad\text{soit}\quad\theta=\theta'+\pi;
\]
mais ce second cas est impossible, car $\mathrm{R}$ et $\mathrm{R}'$ sont positifs. On a donc $\theta=\theta'$ et, par suite $\mathrm{R}=\mathrm{R}'$.

Ainsi, une courbe quelconque a en $\mathrm{M}$ même rayon de courbure que la section plane déterminée dans la surface par son plan osculateur.

\Folio{382}%
Il suffira donc de considérer les sections planes passant par $\mathrm{M}$. Comparons d'abord les sections planes ayant même tangente $\mathrm{MT}$. En particulier, soit une section plane passant par $\mathrm{MT}$ et par la normale $\mathrm{M}\nu$, section que nous appellerons \emph{section normale}. Pour cette section, on ne peut avoir que
\[
\theta'=0\qquad\text{ou}\qquad\theta'=\pi.
\]

On aura $\theta'=0$ si le centre de courbure de la section normale est sur $\mathrm{M}\nu$, et $\theta'=\pi$ s'il est sur le prolongement de $\mathrm{M}\nu$. Or on peut toujours supposer qu'on se trouve dans le premier cas en choisissant convenablement la direction positive de l'axe $\mathrm{O}z$. On a alors
\[
\frac{\cos\theta}{\mathrm{R}}=\frac{1}{\mathrm{R}'}.
\]

Cette formule exprime le théorème de Meusnier. Elle montre que \emph{le centre de courbure $\mathrm{O}$ de la section oblique est la projection sur le plan de cette section du centre de courbure $\mathrm{O}'$ de la section normale ayant même tangente.}

\Para{3.} Nous sommes donc enfin ramené à l'étude de la variation du rayon de courbure d'une section normale dont le plan tourne autour de $\mathrm{M}\nu$~: cette étude a été faite par Euler.

Reprenons la formule fondamentale du \S~1. Puisqu'il s'agit d'une section normale, il faut y faire $\theta=0$ ou $\theta=\pi$. Pour n'avoir qu'un cas à considérer, nous allons faire une convention relative à $\mathrm{R}$; jusqu'ici $\mathrm{R}$ a toujours désigné une quantité essentiellement positive. Dans la suite, $\mathrm{R}$ \emph{va être susceptible d'un signe}~: pour une section normale, $\mathrm{R}$ sera positif, quand l'angle $\theta$ correspondant à cette section sera nul; il sera négatif quand l'angle $\theta$ sera égal à $\pi$. En d'autres termes, $\mathrm{R}$ sera positif si la direction allant de $\mathrm{M}$ au centre de courbure de la section coïncide avec $\mathrm{M}\nu$; il sera négatif si cette direction coïncide avec le prolongement de $\mathrm{M}\nu$. Avec cette convention, on aura la valeur de $\mathrm{R}$ en faisant, dans tous les cas, $\theta=0$ dans la forme fondamentale. Celle-ci nous donne donc, pour les sections normales,
\[
\frac{1}{\mathrm{R}}=\frac{r\alpha^2+2s\alpha\beta+t\beta^2}{\sqrt{1+p^2+q^2}}.
\]

\Folio{383}%
Pour étudier la variation de $\dfrac{1}{\mathrm{R}}$, prenons comme origine le point $\mathrm{M}$, la direction $\mathrm{M}\nu$ comme axe des $z$; le plan tangent en $\mathrm{M}$ sera alors le plan $xy$. On a $p=q=0$, et la formule devient
\[
\frac{1}{\mathrm{R}}=r\alpha^2+2s\alpha\beta+t\beta^2.
\]

Or soit $\omega$ l'angle de la tangente $\mathrm{MT}$ avec l'axe $\mathrm{M}x$; il vient
\[
\frac{1}{\mathrm{R}}=r\cos^2\omega+2s\cos\omega\sin\omega+t\sin^2\omega.
\]
On a donc seulement à discuter une forme quadratique en $\cos\omega$ et $\sin\omega$.

Les maxima et minima de $\dfrac{1}{\mathrm{R}}$ ont lieu pour les valeurs de $\omega$ qui annulent sa dérivée, c'est-à-dire, comme le donne un calcul facile, pour les racines de l'équation
\[
\operatorname{tang}2\omega=\frac{2s}{r-t}.
\]

Cette équation donne pour $\omega$ deux directions rectangulaires. Si l'on prend pour axes des $x$ et des $y$ ces deux directions, la valeur de $s$ correspondant à ces nouveaux actes\Sic{p383a} devra être nulle, puisque l'équation admettra les racines $\omega=0,\dfrac{\pi}{2}$, et l'on aura
\[
\frac{1}{\mathrm{R}}=r_1\cos^2\omega+t_1\sin^2\omega.
\]
En désignant par $\mathrm{R}_1$ le rayon de courbure correspondant à la section $\omega=0$ et par $\mathrm{R}_2$ le rayon de courbure de la section $\omega=\dfrac{\pi}{2}$, on a $\dfrac{1}{\mathrm{R}_1}=r_1$ et de même $\dfrac{1}{\mathrm{R}_2}=r_2$\Sic{p383b}. Nous avons donc la relation due à Euler
\[
\frac{1}{\mathrm{R}}=\frac{\cos^2\omega}{\mathrm{R}_1}+\frac{\sin^2\omega}{\mathrm{R}_2}.
\]

Les deux sections normales, que nous venons de signaler, sont dites les \emph{sections normales principales}. Ce sont les sections correspondant aux maximum et minimum des rayons de courbure. $\mathrm{R}_1$ et $\mathrm{R}_2$ sont les \emph{rayons de courbure principaux} de la surface en $\mathrm{M}$.

\Folio{384}%
\Para{4.} Au point de vue de la forme de la surface dans le voisinage de $\mathrm{M}$, deux cas sont à distinguer. Soit d'abord $\mathrm{R}_1$ et $\mathrm{R}_2$ de même signe; $\mathrm{R}$ a un signe invariable. La surface est alors, dans le voisinage de $\mathrm{M}$, d'un même côté de son plan tangent; les centres de courbure des sections normales sont compris entre les deux centres de courbure $\mathrm{O}_1$ et $\mathrm{O}_2$ des sections principales.

Il en est tout autrement si $\mathrm{R}_1$ et $\mathrm{R}_2$ sont de signes contraires~: $\mathrm{R}$ a un signe variable. Les deux valeurs de $\omega$, correspondant à
\[
\operatorname{tang}\omega=\pm\sqrt{-\frac{\mathrm{R}_2}{\mathrm{R}_1}},
\]
donnent $\dfrac{1}{\mathrm{R}}=0$, et les deux sections normales, correspondant à ces tangentes, ont en $\mathrm{M}$ une inflexion. La surface n'est pas tout entière d'un même côté de son plan tangent dans le voisinage de $\mathrm{M}$~: elle est dite alors \emph{à courbures opposées au point $\mathrm{M}$}. Un hyperboloïde à une nappe nous offre, en un quelconque de ses points, l'exemple d'une telle surface.

Un cas intermédiaire est celui où une des quantités $\dfrac{1}{\mathrm{R}_1}$, $\dfrac{1}{\mathrm{R}_2}$ serait nulle~: on aurait, par exemple,
\[
\frac{1}{\mathrm{R}}=\frac{\sin^2\omega}{\mathrm{R}_2};
\]
$\mathrm{R}$ serait de signe invariable, s'annulant\Slp{p384a} seulement pour $\omega=0$.

Signalons encore le cas particulier où $\mathrm{R}_1=\mathrm{R}_2$~: on aura
\[
\frac{1}{\mathrm{R}}=\frac{1}{\mathrm{R}_1}.
\]
Toutes les sections normales ont alors même courbure; le point est dit un \emph{ombilic} de la surface. En un tel point, les sections principales sont indéterminées.

Si, sans particulariser les axes des $x$ et des $y$, nous revenons à la formule
\[
\frac{1}{\mathrm{R}}=r\alpha^2+2s\alpha\beta+t\beta^2,
\]
les deux grandes distinctions que nous avons faites correspondent à $s^2-rt<0$ et à $s^2-rt>0$. Dans cette dernière hypothèse, les directions de tangentes, pour lesquelles la section normale
\Folio{385}%
correspondante a une inflexion, sont données par l'équation
\[
rx^2+2sxy+ty^2=0.
\]

Les tangentes des sections normales pour lesquelles $\dfrac{1}{\mathrm{R}}=0$ sont appelées les \emph{tangentes principales} de la surface en $\mathrm{M}$. Il ne faut pas confondre, comme on voit, les tangentes principales avec les tangentes des sections normales principales.

Les tangentes principales peuvent être définies d'une autre manière. Considérons, en effet, le développement de $z$ suivant les puissances de $x$ et $y$, d'après la formule de Taylor; on aura
\[
z=\frac{1}{1.2}(rx^2+2sxy+ty^2)+\ldots,
\]
les termes non écrits étant de degrés supérieurs à \emph{deux}. Coupons la surface par le plan $z=0$, l'équation de la section sera
\[
0=rx^2+2sxy+ty^2+\ldots,
\]
ce qui montre qu'elle a en $\mathrm{M}$ un point double, et les tangentes en ce point double sont les tangentes principales. Ainsi les tangentes principales à une surface en un point $\mathrm{M}$ sont les tangentes, en ce point, de la section plane déterminée dans la surface par le plan tangent en $\mathrm{M}$.

Prenons, par exemple, un point d'un hyperboloïde à une nappe~: les deux tangentes principales en ce point sont les deux génératrices rectilignes qui y passent.

\Para{5.} Revenons à la formule générale
\[
\frac{\sqrt{1+p^2+q^2}}{\mathrm{R}}=r\alpha^2+2s\alpha\beta+t\beta^2,
\]
les axes de coordonnées étant quelconques, mais, bien entendu, rectangulaires. Cherchons l'équation du second degré en $\dfrac{\alpha}{\beta}$ déterminant les traces des sections principales sur le plan tangent. Nous savons qu'elles correspondent au maximum et au minimum de $\dfrac{1}{\mathrm{R}}$ ou bien de $\dfrac{\sqrt{1+p^2+q^2}}{\mathrm{R}}$.

\Folio{386}%
Nous devons égaler à zéro la différentielle de cette expression, ce qui donne
\[
\tag{1}
r\alpha\,d\alpha+s(\alpha\,d\beta+\beta\,d\alpha)+t\beta\,d\beta=0.
\]
Or $\alpha$ et $\beta$ sont liées par la relation
\[
\alpha^2+\beta^2+(p\alpha+q\beta)^2=1\qquad(\text{puisque }\gamma=p\alpha+q\beta);
\]
en différentiant cette dernière relation, il vient
\[
\tag{2}
\alpha\,d\alpha+\beta\,d\beta+(p\alpha+q\beta)(p\,d\alpha+q\,d\beta)=0.
\]

On aura donc, en éliminant $d\alpha$ et $d\beta$ entre (1) et (2),
\[
\alpha^2[s(1+p^2)-pqr]+\alpha\beta[t(1+p^2)-r(1+q^2)]-\beta^2[s(1+q^2)-pqs]\Sic{p386a}=0.
\]
Telle est l'équation faisant connaître les deux tangentes aux sections normales principales en un point $(x,y,z)$ de la surface.

Cherchons, en particulier, les équations qui caractériseront un ombilic. En un tel point, les sections normales principales sont indéterminées; l'équation précédente doit être identiquement vérifiée, ce qui entraîne
\[
\frac{r}{1+p^2}=\frac{s}{pq}=\frac{t}{1+q^2}.
\]
Il y a donc deux conditions pour exprimer qu'un point est un ombilic.

\Para{6.} Cherchons maintenant l'équation du second degré donnant les deux rayons de courbure principaux. L'élimination $d\alpha$ et $d\beta$ entre les équations (1) et (2) nous a conduit à l'équation
\[
\frac{\alpha(1+p^2)+pq\,\beta}{r\alpha+s\beta}=\frac{\beta(1+q^2)+pq\,\alpha}{s\alpha+t\beta},
\]
que j'ai donnée plus haut sous forme entière; on peut encore écrire, comme valeur commune de ces rapports, en multipliant les deux termes du premier rapport par $\alpha$ et les deux termes du second par $\beta$,
\[
\frac{\alpha^2(1+p^2)+2pq\,\alpha\beta+\beta^2(1+q^2)}{r\alpha^2+2s\alpha\beta+t\beta^2},
\]
c'est-à-dire $\dfrac{1}{r\alpha^2+2s\alpha\beta+t\beta^2}$ ou $\dfrac{\mathrm{R}}{\sqrt{1+p^2+q^2}}$.

\Folio{387}%
Posant donc
\[
\rho=\frac{\sqrt{1+p^2+q^2}}{\mathrm{R}},
\]
nous aurons
\[
\rho=\frac{r\alpha+s\beta}{\alpha(1+p^2)+pq\,\beta}=\frac{s\alpha+t\beta}{\beta(1+q^2)+pq\,\alpha}.
\]

L'élimination de $\dfrac{\alpha}{\beta}$ entre ces deux équations conduit à l'équation cherchée
\[
\rho^2(1+p^2+q^2)-\rho\,[r(1+q^2)+t(1+p^2)-2pqs]+rt-s^2=0,
\]
qui donne, en remplaçant $\rho$ par $\dfrac{\sqrt{1+p^2+q^2}}{\mathrm{R}}$, les deux rayons de courbure principaux au point considéré.

Cette équation en $\rho$ aura toujours ses racines réelles; si elles sont de même signe, la surface est convexe dans le voisinage du point $(x,y,z)$; elle est à courbures opposées, dans le cas contraire. Le signe de $rt-s^2$ permet donc de décider de la nature de la surface dans le voisinage d'un point.

On peut, avec l'équation précédente, exprimer qu'un point est un ombilic~: il suffira d'écrire qu'elle a une racine double. Il semble donc, au premier abord, qu'il y ait contradiction avec le résultat trouvé plus haut, où nous avons trouvé deux équations, tandis qu'ici une seule équation exprimera que les deux valeurs de $\rho$ sont égales. L'explication est facile~: le discriminant de l'équation en $\rho$, on le vérifiera aisément, est une somme de deux carrés, et, comme la surface est supposée réelle, il faut annuler chacun des carrés, ce qui donne les équations précédemment trouvées.

\Unit{14.II}
\begin{headc}
\textbf{II. --- Lignes de courbure. --- Propriétés et équations générales.}
\end{headc}

\Para{7.} En étudiant les congruences de droites (Chap.~XI, \S~15), nous avons déjà défini incidemment les lignes de courbure d'une surface. Les normales à une surface forment une congruence. Soient $\mathrm{M}$ un point quelconque de la surface et $\mathrm{MN}$ la normale en ce point; par $\mathrm{MN}$ passent deux surfaces développables ayant pour génératrices des normales à la surface. Ces deux surfaces se coupent à angles droits. Nous en avons conclu que par chaque point
\Folio{388}%
$\mathrm{M}$ d'une surface passent deux courbes sur la surface, telles que les normales aux divers points de ces courbes forment deux surfaces développables~: ces deux courbes, qu'on appelle \emph{lignes de courbure de la surface}, sont à angle droit. Pour les trouver, il faut intégrer une équation différentielle du premier ordre et du second degré.

Traitons la question directement. Les équations de la normale à la surface au point $(x,y,z)$ sont
\[
\begin{aligned}
\mathrm{X}&=-p\mathrm{Z}+x+pz,\\
\mathrm{Y}&=-q\mathrm{Z}+y+qz.
\end{aligned}
\]

Cette droite engendrera une surface développable si
\[
\frac{d(x+pz)}{dp}=\frac{d(y+qz)}{dq}
\]
ou bien
\[
\frac{dx+p\,dz}{dp}=\frac{dy+q\,dz}{dq},
\]
et, en remplaçant $dz$ par $p\,dx+q\,dy$,
\[
\frac{(1+p^2)\,dx+pq\,dy}{r\,dx+s\,dy}=\frac{pq\,dx+(1+q^2)\,dy}{s\,dx+t\,dy}.
\]

Cette équation du second degré en $\dfrac{dy}{dx}$ est l'équation différentielle des projections des lignes de courbure sur le plan des $xy$. Nous en déduisons un théorème très important~: la relation précédente coïncide en effet avec l'équation en $\alpha$ et $\beta$ trouvée plus haut, relative aux tangentes des sections normales principales.

On en conclut que \emph{les lignes de courbure en chaque point sont tangentes aux sections normales principales.}

Voici une seconde propriété fondamentale des lignes de courbure. Soit $\mathrm{C}$ une ligne de courbure de la surface~: les normales menées à la surface par tous les points de cette ligne, formant une surface développable, sont tangentes à une courbe gauche. Cherchons le point de contact de l'une d'elles avec son enveloppe; les coordonnées de ce point vérifient les équations de la normale en $\mathrm{M}$, $(x,y,z)$,
\[
\begin{aligned}
\mathrm{X}&=-p\mathrm{Z}+x+pz,\\
\mathrm{Y}&=-q\mathrm{Z}+y+qz
\end{aligned}
\]
\Folio{389}%
et les deux équations obtenues par différentiation
\[
\begin{aligned}
-dp\,\mathrm{Z}+dx+p\,dz+z\,dp&=0,\\
-dq\,\mathrm{Z}+dy+q\,dz+z\,dq&=0.
\end{aligned}
\]
Ces quatre équations sont compatibles, d'après la définition même de $\mathrm{C}$, et l'on a
\[
\mathrm{Z}-z=\frac{dx+p\,dz}{dp}=\frac{dy+q\,dz}{dq}.
\]

Or $dx$ et $dy$ sont proportionnels aux cosinus $\alpha$ et $\beta$ relatifs à la tangente d'une des sections principales en $\mathrm{M}$. On a donc
\[
\mathrm{Z}-z=\frac{\alpha(1+p^2)+pq\,\beta}{r\alpha+s\beta}=\frac{pq\,\alpha+(1+q^2)\beta}{s\alpha+t\beta}
\]
et, par conséquent, d'après une combinaison faite plus haut,
\[
\mathrm{Z}-z=\frac{1}{r\alpha^2+2s\alpha\beta+t\beta^2}.
\]
Mais $\mathrm{R}$ désignant le rayon de courbure principal, correspondant à $(\alpha,\beta)$, le second membre est égal à $\dfrac{\mathrm{R}}{\sqrt{1+p^2+q^2}}$; on a, par suite,
\[
\mathrm{Z}=z+\frac{\mathrm{R}}{\sqrt{1+p^2+q^2}},
\]
ce qui montre que le point de contact considéré est au centre de courbure principal ou, sous une autre forme, \emph{la normale en tout point d'une surface touche les deux nappes de la surface focale de la congruence des normales aux deux centres de courbure principaux relatifs à ce point.}

\Para{8.} L'équation différentielle des lignes de courbure est susceptible de formes diverses. Des formules intéressantes, équivalentes à cette équation différentielle, ont été données par Olinde Rodrigue\Sic{p389a}. Désignons par $a$, $b$, $c$ les cosinus directeurs de la normale en un point arbitraire d'une surface, et soit $\mathrm{R}$ le rayon de courbure principal correspondant à une des sections principales, les coordonnées du centre de courbure seront
\[
x+\mathrm{R}a,\qquad y+\mathrm{R}b,\qquad z+\mathrm{R}c.
\]

\Folio{390}%
Pour un déplacement sur la ligne de courbure tangente à la section principale, on aura donc
\[
\frac{d(x+\mathrm{R}a)}{a}=\frac{d(y+\mathrm{R}b)}{b}=\frac{d(z+\mathrm{R}c)}{c},
\]
ce qui exprime que le centre de courbure décrit une courbe tangente à la normale de la surface. Ces équations peuvent s'écrire
\[
\frac{dx+\mathrm{R}\,da}{a}=\frac{dy+\mathrm{R}\,db}{b}=\frac{dz+\mathrm{R}\,dc}{c},
\]
et la valeur commune de ces rapports sera \emph{zéro}, comme on le voit en les multipliant respectivement par $a$, $b$, $c$. On a donc
\[
\begin{aligned}
dx+\mathrm{R}\,da&=0,\\
dy+\mathrm{R}\,db&=0,\\
dz+\mathrm{R}\,dc&=0.
\end{aligned}
\]

\emph{Telles sont les formules de Rodrigue\Sic{p390a}.} Elles reviennent à \emph{deux}, puisqu'en les multipliant respectivement par $a$, $b$, $c$ et ajoutant on obtient une identité. Comme elles renferment $\mathrm{R}$, elles sont équivalentes à l'équation différentielle des lignes de courbure. Leur intérêt provient de leur symétrie et de ce qu'elles font connaître en même temps une expression simple de $\mathrm{R}$.

Si l'on veut en tirer l'équation différentielle, trouvée plus haut, des lignes de courbure, il suffit d'éliminer $\mathrm{R}$ entre les deux premières, ce qui donne
\[
dx\,db-dy\,da=0.
\]
Or
\[
a=\frac{p}{\sqrt{1+p^2+q^2}},\qquad b=\frac{q}{\sqrt{1+p^2+q^2}};
\]
donc, en substituant,
\[
(dp\,dy-dq\,dx)(1+p^2+q^2)+(p\,dy-q\,dx)(p\,dp+q\,dq)=0.
\]

L'équation étant écrite sous cette forme, on peut en conclure immédiatement une remarque intéressante. La courbe imaginaire donnée par l'équation
\[
1+p^2+q^2=0
\]
est une ligne de courbure, puisqu'on a pour elle $p\,dp+q\,dq=0$.

\Folio{391}%
On peut donc toujours trouver sur une surface une ligne de courbure, sans aucune intégration~: cette ligne de courbure est d'ailleurs imaginaire. Ce résultat est dû à M.~Darboux\footnote{G.~\textsc{Darboux}, \emph{Recherches sur les surfaces orthogonales} (\emph{Annales de l'École Normale}, 1865).}, qui y est arrivé de la manière la plus simple en considérant sur la surface les points où le plan tangent est parallèle à un plan tangent au cône asymptote de la sphère. Le lieu de ces points forme bien la courbe obtenue plus haut.

\Para{9.} L'équation des lignes de courbure peut encore se mettre sous la forme suivante, très utile dans les applications. Désignons par $u$, $v$, $w$, non plus les cosinus directeurs de la normale, mais seulement des quantités proportionnelles à ces cosinus, et considérons une ligne de courbure.

Soient
\[
\begin{aligned}
\mathrm{X}&=x+ul,\\
\mathrm{Y}&=y+vl,\\
\mathrm{Z}&=z+wl
\end{aligned}
\]
les coordonnées du point où la normale touche son enveloppe. On aura
\[
\frac{d(x+ul)}{u}=\frac{d(y+vl)}{v}=\frac{d(z+wl)}{w},
\]
équations qui reviennent à
\[
\frac{dx+l\,du}{u}=\frac{dy+l\,dv}{v}=\frac{dz+l\,dw}{w},
\]
d'où, en désignant par $-l'$ la valeur de ces rapports,
\[
\begin{aligned}
dx+l\,du+ul'&=0,\\
dy+l\,dv+vl'&=0,\\
dz+l\,dw+wl'&=0,
\end{aligned}
\]
et, en éliminant $l$ et $l'$,
\[
\begin{vmatrix}
dx&u&du\\
dy&v&dv\\
dz&w&dw
\end{vmatrix}=0.
\]

\Folio{392}%
C'est, dans toute sa généralité, l'\emph{équation différentielle des lignes de courbure}. Si, par exemple, les coordonnées $x$, $y$, $z$ d'un point quelconque de la surface sont données en fonction de deux paramètres $\alpha$ et $\beta$, on pourra prendre pour $u$, $v$, $w$ les trois déterminants fonctionnels
\[
\frac{\mathrm{D}(y,z)}{\mathrm{D}(\alpha,\beta)},\qquad
\frac{\mathrm{D}(z,x)}{\mathrm{D}(\alpha,\beta)},\qquad
\frac{\mathrm{D}(x,y)}{\mathrm{D}(\alpha,\beta)};
\]
et, en substituant, on aura l'équation différentielle en $\dfrac{d\beta}{d\alpha}$ des lignes de courbure de cette surface.

\Para{10.} La recherche des lignes de courbure d'une surface revient, d'après ce qui précède, à la détermination de l'intégrale générale d'une équation différentielle du premier ordre; nous indiquerons seulement, pour le moment, deux classes de surfaces dont on obtient immédiatement les lignes de courbure.

Sur une surface de révolution, les lignes de courbure sont les parallèles et les méridiens. En effet, les normales à la surface menées aux différents points d'un méridien sont situées dans un même plan et forment, par suite, une développable; d'autre part, les normales en tous les points d'un parallèle forment un cône de révolution qui est aussi une surface développable. On trouverait facilement le même résultat par le calcul, en prenant l'équation de la surface sous la forme
\[
z=f(x^2+y^2),
\]
l'axe des $z$ étant l'axe de la surface. On n'a qu'à substituer, dans l'équation du paragraphe précédent,
\[
u=2x\,f'(x^2+y^2),\qquad v=2y\,f'(x^2+y^2),\qquad w=-1;
\]
le déterminant se réduit à l'équation
\[
(x\,dx+y\,dy)(x\,dy-y\,dx)=0,
\]
qui donne les parallèles et les méridiens.

Considérons, en second lieu, une surface développable. Les génératrices rectilignes de cette surface constituent un premier système de lignes de courbure, car, le plan tangent étant le même
\Folio{393}%
en tous les points d'une génératrice, les normales à la surface en tous les points de celle-ci sont toutes dans un même plan. Le second système est formé par les trajectoires orthogonales des génératrices, c'est-à-dire par les développantes de l'arête de rebroussement.

Cherchons les rayons de courbure principaux en un point $\mathrm{P}$ d'une surface développable. L'un de ces rayons est manifestement infini, puisqu'une des sections normales principales est une ligne droite. Menons la génératrice passant par le point $\mathrm{P}$ et soit $\mathrm{M}$ le point où elle touche l'arête de rebroussement. Désignons par $(x_1,y_1,z_1)$ les coordonnées de $\mathrm{P}$ et par $a_1$, $b_1$, $c_1$ les cosinus directeurs de la normale en $\mathrm{P}$ à la surface; soit enfin $\mathrm{R}_1$ le second rayon de courbure principal cherché. On a, d'après les formules de Rodrigue,
\[
\mathrm{R}_1=-\frac{dx_1}{da_1},
\]
les différentielles étant relatives à un déplacement sur la seconde ligne de courbure. En appelant $(x,y,z)$ les coordonnées de $\mathrm{M}$ et adoptant pour l'arête de rebroussement nos notations habituelles, on a
\[
\begin{aligned}
x_1&=x+l\alpha\qquad(l=\overline{\mathrm{MP}}),\\
a_1&=\alpha''.
\end{aligned}
\]

Or, quand on se déplace sur une trajectoire orthogonale des génératrices, $dx_1=l\,d\alpha$ puisque $ds+dl=0$.

Par conséquent
\[
\mathrm{R}_1=-\frac{l\,d\alpha}{d\alpha''}.
\]

Les formules de Frenet donnant $\dfrac{d\alpha}{d\alpha''}=\dfrac{\mathrm{T}}{\mathrm{R}}$, nous avons finalement
\[
\mathrm{R}_1=-l\,\frac{\mathrm{T}}{\mathrm{R}},
\]
$\mathrm{T}$ et $\mathrm{R}$ désignant les rayons de torsion et de courbure en $\mathrm{M}$ de l'arête de rebroussement.

\Unit{14.III}
\Folio{394}%
\begin{headc}
\textbf{III. --- Théorème de Joachimstal\Sic{p394a}. --- Théorème de Dupin.}
\end{headc}

\Para{11.} On doit à Joachimstal\Sic{p394a} une proposition élégante relative à deux surfaces ayant une ligne de courbure commune. Nous allons montrer que, \emph{si deux surfaces ont une ligne de courbure commune, elles se coupent sous le même angle en tous les points de cette courbe.}

En un point quelconque $\mathrm{M}$ de cette courbe commune $\mathrm{L}$, menons les normales $\mathrm{MN}$ et $\mathrm{MN}'$ aux deux surfaces $\mathrm{S}$ et $\mathrm{S}'$, et soit $\mathrm{M}\nu$ la normale principale à la courbe $\mathrm{L}$. Si $\varphi$ et $\varphi'$ désignent les angles de $\mathrm{M}\nu$ avec $\mathrm{MN}$ et $\mathrm{MN}'$, on aura (Chap.~XIII, \S~9)
\[
\begin{aligned}
\varphi&=\tau+\mathrm{C},\\
\varphi'&=\tau+\mathrm{C}'
\end{aligned}
\]
($\mathrm{C}$ et $\mathrm{C}'$ étant des constantes), puisque les normales $\mathrm{MN}$ et les normales $\mathrm{MN}'$ restent tangentes à deux développées de la courbe, conséquence immédiate de ce que $\mathrm{L}$ est une ligne de courbure de $\mathrm{S}$ et de $\mathrm{S}'$.

On a donc
\[
\varphi'-\varphi=\mathrm{C}'-\mathrm{C}:
\]
l'angle $\varphi'-\varphi$ de $\mathrm{MN}$ et de $\mathrm{MN}'$ est constant.

A ce théorème on peut joindre une réciproque~: \emph{Si deux surfaces se coupent sous un angle constant en tous les points d'une courbe $\mathrm{L}$ et que celle-ci soit une ligne de courbure pour la première surface, elle sera aussi ligne de courbure pour la seconde.} En effet, l'angle $\mathrm{NMN}'$ étant constant, on aura
\[
\varphi'-\varphi=\mathrm{C}''
\]
($\mathrm{C}''$ étant une constante); or, puisque, pour la surface $\mathrm{S}$, la ligne $\mathrm{L}$ est une ligne de courbure, la normale $\mathrm{MN}$ restera tangente à une développée de cette courbe. Donc
\[
\varphi=\tau+\mathrm{C},
\]
et par suite
\[
\varphi'=\tau+\mathrm{C}+\mathrm{C}''=\tau+\mathrm{C}',
\]
$\mathrm{C}'$ étant une constante, c'est-à-dire que $\mathrm{MN}'$ reste tangente à une
\Folio{395}%
courbe gauche. La ligne $\mathrm{L}$ est alors une ligne de courbure pour la surface $\mathrm{S}'$.

L'application de ces théorèmes est particulièrement intéressante pour les lignes planes et sphériques.

Toute ligne plane est une ligne de courbure de son plan et toute ligne tracée sur une sphère est une ligne de courbure de cette sphère. Donc, si un plan ou une sphère coupe une surface suivant une de ses lignes de courbure, l'intersection a lieu sous un angle constant tout le long de cette ligne.

Réciproquement, si un plan ou une sphère coupe une surface sous un angle constant tout le long d'une ligne, celle-ci sera une ligne de courbure pour la surface.

\Para{12.} Passons maintenant à un théorème célèbre dû à Dupin et qui a été l'origine d'une théorie considérable, celle des surfaces orthogonales. Nous considérons trois familles de surfaces dont les équations renferment chacune un paramètre arbitraire
\[
\begin{aligned}
f(x,y,z)&=\lambda,\\
\varphi(x,y,z)&=\mu,\\
\psi(x,y,z)&=\nu,
\end{aligned}
\]
$\lambda$, $\mu$, $\nu$ étant les trois constantes arbitraires. Par un point quelconque de l'espace passe une surface de chacune de ces familles. Supposons que deux surfaces quelconques prises dans ces trois familles se coupent à angle droit~: on dit que ces surfaces forment un \emph{système triple orthogonal}.

Le théorème de Dupin s'énonce ainsi~:

\emph{Les surfaces d'un système triple orthogonal se coupent suivant leurs lignes de courbure.}

\Para{13.} La démonstration de ce théorème va résulter de quelques identités que je commence par établir.

Soient $\mathrm{P}$ un point quelconque de l'espace, et $\mathrm{PL}$, $\mathrm{PM}$, $\mathrm{PN}$ les trois normales aux surfaces précédentes passant en $\mathrm{P}$~: $\mathrm{PL}$ est normal à la surface $f=\lambda$, et ainsi des autres (\emph{fig.}~19). Ces trois droites forment, par hypothèse, un trièdre trirectangle; de plus chacune d'elles sera évidemment tangente à l'intersection des deux surfaces auxquelles elle ne correspond pas. Nous désignerons par
\Folio{396}%
$(\lambda)$ l'intersection des surfaces $\varphi=\mu$, $\psi=\nu$~: la courbe $(\lambda)$ sera tangente à $\mathrm{PL}$; et pareillement pour les autres.

\begin{center}
{\small Fig. 19.}\par\nobreak\vspace{0.15em}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \coordinate (P) at (0,0);
  \coordinate (L) at (2.09,1.07);
  \coordinate (M) at (-0.76,-2.39);
  \coordinate (N) at (-1.24,2.15);
  \draw[line width=0.48pt] (N)--(P)--(L) (P)--(M);
  \draw[line width=0.40pt] (P) .. controls (0.66,0.34) and (1.38,0.37) .. (2.06,0.13);
  \draw[line width=0.40pt] (P) .. controls (-0.22,-0.69) and (-0.06,-1.47) .. (0.28,-2.10);
  \draw[line width=0.40pt] (P) .. controls (-0.36,0.62) and (-0.49,1.36) .. (-0.47,2.02);
  \node[inner sep=0pt] at (-0.215,-0.05) {$\mathrm{P}$};
  \node[inner sep=1pt,above left] at (L) {$\mathrm{L}$};
  \node[inner sep=1pt,above left] at (M) {$\mathrm{M}$};
  \node[inner sep=1pt,below left] at (N) {$\mathrm{N}$};
  \node[inner sep=1pt,below] at (2.00,0.13) {$(\lambda)$};
  \node[inner sep=1pt,right] at (0.28,-2.10) {$(\mu)$};
  \node[inner sep=1pt,right] at (-0.47,2.02) {$(\nu)$};
\end{tikzpicture}
\end{center}

Ceci posé, les équations du système triple orthogonal permettent d'exprimer $x$, $y$, $z$ en fonction de $\lambda$, $\mu$, $\nu$. Si, dans ces expressions, on donne à $\mu$ et $\nu$ les valeurs correspondant au point $\mathrm{P}$, et qu'on fasse varier $\lambda$, le point $(x,y,z)$ décrira la courbe $(\lambda)$. L'orthogonalité du système sera alors exprimée par les identités
\[
\tag{3}
\left\{
\begin{aligned}
\sum\frac{\partial x}{\partial\lambda}\frac{\partial x}{\partial\mu}&=0,\\[.4em]
\sum\frac{\partial x}{\partial\mu}\frac{\partial x}{\partial\nu}&=0,\\[.4em]
\sum\frac{\partial x}{\partial\nu}\frac{\partial x}{\partial\lambda}&=0,
\end{aligned}
\right.
\]
où il faut entendre par $\displaystyle\sum\frac{\partial x}{\partial\lambda}\frac{\partial x}{\partial\mu}$ la somme
\[
\frac{\partial x}{\partial\lambda}\frac{\partial x}{\partial\mu}
+\frac{\partial y}{\partial\lambda}\frac{\partial y}{\partial\mu}
+\frac{\partial z}{\partial\lambda}\frac{\partial z}{\partial\mu}.
\]

Ces trois identités expriment que les tangentes aux courbes $(\lambda)$, $(\mu)$, $(\nu)$ sont deux à deux rectangulaires.

En différentiant respectivement par rapport à $\nu$, $\lambda$ et $\mu$ les identités (3), nous avons
\[
\begin{aligned}
\sum\frac{\partial x}{\partial\lambda}\frac{\partial^2 x}{\partial\mu\,\partial\nu}
+\sum\frac{\partial x}{\partial\mu}\frac{\partial^2 x}{\partial\lambda\,\partial\nu}&=0,\\[.4em]
\sum\frac{\partial x}{\partial\mu}\frac{\partial^2 x}{\partial\nu\,\partial\lambda}
+\sum\frac{\partial x}{\partial\nu}\frac{\partial^2 x}{\partial\mu\,\partial\lambda}&=0,\\[.4em]
\sum\frac{\partial x}{\partial\nu}\frac{\partial^2 x}{\partial\lambda\,\partial\mu}
+\sum\frac{\partial x}{\partial\lambda}\frac{\partial^2 x}{\partial\nu\,\partial\mu}&=0.
\end{aligned}
\]

\Folio{397}%
On en conclut de suite
\[
\sum\frac{\partial x}{\partial\lambda}\frac{\partial^2 x}{\partial\mu\,\partial\nu}
=\sum\frac{\partial x}{\partial\mu}\frac{\partial^2 x}{\partial\lambda\,\partial\nu}
=\sum\frac{\partial x}{\partial\nu}\frac{\partial^2 x}{\partial\lambda\,\partial\mu}=0.
\]

Remarquons encore, pour avoir sous les yeux tous les résultats nécessaires à la démonstration, que, d'après les identités (3), les expressions
\[
\frac{\mathrm{D}(y,z)}{\mathrm{D}(\lambda,\nu)},\qquad
\frac{\mathrm{D}(z,x)}{\mathrm{D}(\lambda,\nu)},\qquad
\frac{\mathrm{D}(x,y)}{\mathrm{D}(\lambda,\nu)}
\]
sont proportionnelles à
\[
\frac{\partial x}{\partial\mu},\qquad\frac{\partial y}{\partial\mu},\qquad\frac{\partial z}{\partial\mu}.
\]

\Para{14.} Ces remarques faites, la démonstration est immédiate. Montrons, par exemple, que la courbe $(\lambda)$ est une ligne de courbure pour la surface $\psi(x,y,z)=\nu$. En appelant $u$, $v$, $w$ des quantités proportionnelles aux cosinus directeurs de la normale à cette surface, nous pouvons prendre
\[
u=\frac{\partial x}{\partial\nu},\qquad v=\frac{\partial y}{\partial\nu},\qquad w=\frac{\partial z}{\partial\nu};
\]
or, d'après le \S~9, il nous faut vérifier que
\[
\begin{vmatrix}
dx&u&du\\
dy&v&dv\\
dz&w&dw
\end{vmatrix}=0,
\]
le $d$ étant relatif à la variation de $\lambda$ puisqu'il s'agit de la courbe $(\lambda)$. Nous devons donc avoir
\[
\begin{vmatrix}
\dfrac{\partial x}{\partial\lambda}&\dfrac{\partial x}{\partial\nu}&\dfrac{\partial^2 x}{\partial\nu\,\partial\lambda}\\\noalign{\vskip 5pt}
\dfrac{\partial y}{\partial\lambda}&\dfrac{\partial y}{\partial\nu}&\dfrac{\partial^2 y}{\partial\nu\,\partial\lambda}\\\noalign{\vskip 5pt}
\dfrac{\partial z}{\partial\lambda}&\dfrac{\partial z}{\partial\nu}&\dfrac{\partial^2 z}{\partial\nu\,\partial\lambda}
\end{vmatrix}=0.
\]
Mais cette égalité se réduit à
\[
\sum\frac{\partial^2 x}{\partial\nu\,\partial\lambda}\frac{\partial x}{\partial\mu}=0.
\]
\Folio{398}%
C'est une des identités établies plus haut. \emph{Le théorème de Dupin est démontré.}

\Para{15.} Les surfaces homofocales du second degré offrent l'application la plus simple du théorème précédent.

Considérons les surfaces homofocales du second degré représentées par l'équation
\[
\tag{4}
\frac{x^2}{a^2+\lambda}+\frac{y^2}{b^2+\lambda}+\frac{z^2}{c^2+\lambda}=1\qquad(a>b>c).
\]

Par un point quelconque de l'espace passent trois de ces surfaces; on vérifie facilement, en effet, que cette équation du troisième degré en $\lambda$ admet trois racines réelles séparées par $-a^2$, $-b^2$, $-c^2$ et $+\infty$, et auxquelles correspondent respectivement un hyperboloïde à deux nappes, un hyperboloïde à une nappe et un ellipsoïde. Nous formons donc ainsi trois familles de surfaces; elles rentrent dans le même type analytique, mais elles sont géométriquement distinctes et par chaque point de l'espace passe une surface de chacune des familles. Ce système triple est orthogonal, car deux surfaces homofocales quelconques, les surfaces (4) et (5) par exemple
\[
\tag{5}
\frac{x^2}{a^2+\mu}+\frac{y^2}{b^2+\mu}+\frac{z^2}{c^2+\mu}=1,
\]
se coupent à angle droit. En retranchant en effet membre à membre les équations (4) et (5), on obtient la relation
\[
\frac{x^2}{(a^2+\lambda)(a^2+\mu)}+\frac{y^2}{(b^2+\lambda)(b^2+\mu)}+\frac{z^2}{(c^2+\lambda)(c^2+\mu)}=0,
\]
qui exprime précisément l'orthogonalité des surfaces en un point commun $(x,y,z)$.

Il est facile maintenant de trouver les lignes de courbure de l'ellipsoïde
\[
\frac{x^2}{a^2}+\frac{y^2}{b^2}+\frac{z^2}{c^2}=1.
\]
Ce seront les intersections de cette surface avec l'hyperboloïde
\Folio{399}%
à deux nappes
\[
\frac{x^2}{a^2+\lambda}+\frac{y^2}{b^2+\lambda}+\frac{z^2}{c^2+\lambda}=1\qquad(-a^2<\lambda<-b^2),
\]
et avec l'hyperboloïde à une nappe
\[
\frac{x^2}{a^2+\mu}+\frac{y^2}{b^2+\mu}+\frac{z^2}{c^2+\mu}=1\qquad(-b^2<\mu<-c^2).
\]

Je n'indiquerai pas d'autres systèmes triplement orthogonaux. Cette théorie a fait l'objet de travaux considérables. Après les quadriques, le système orthogonal le plus simple est formé de surfaces du quatrième degré ayant pour ligne double le cercle imaginaire de l'infini~: il a été découvert par M.~Moutard et par M.~Darboux. On consultera avec grand intérêt, sur cette question, l'Ouvrage de M.~Darboux~: \emph{Sur une classe de surfaces algébriques} (Paris, Gauthier-Villars, 1873).

\Unit{14.IV}
\begin{headc}\textbf{IV. --- Surface enveloppe de sphères. --- Cyclide de Dupin.}\end{headc}

\Para{16.} Considérons une surface enveloppe d'une sphère dépendant d'un paramètre arbitraire, soit
\[
(x-a)^2+(y-b)^2+(z-c)^2=\mathrm{R}^2,
\]
$a$, $b$, $c$ et $\mathrm{R}$ étant fonctions d'un paramètre $\alpha$. La caractéristique de cette sphère est évidemment un cercle. La surface peut donc être considérée comme engendrée par une circonférence mobile. Ces circonférences forment un système de lignes de courbure de la surface, car les normales à la sphère en tous les points de sa caractéristique sont aussi des normales à la surface~; celles-ci forment, par suite, une surface développable. Nous obtenons donc ainsi une surface dont un des systèmes de lignes de courbure est circulaire.

Réciproquement, toute surface ayant un système de lignes de courbures circulaires est l'enveloppe d'une sphère dépendant d'un paramètre arbitraire. En effet, si $\mathrm{C}$ représente un de ces cercles, son plan fera, avec la surface, un angle constant, d'après le théorème de Joachimstal\Sic{p399a}~; les normales à la surface en tous les points de $\mathrm{C}$ iront donc toutes passer par un même point $\mathrm{O}$.
\Folio{400}%
La surface sera l'enveloppe de la sphère ayant $\mathrm{O}$ pour centre et passant par $\mathrm{C}$~: cette sphère dépend, comme le cercle $\mathrm{C}$ lui-même, d'un paramètre arbitraire.

En général, dans la congruence des normales à une surface, comme dans toute congruence de droites, il existe une surface focale formée de deux nappes. Pour la surface que nous venons d'étudier, l'une de ces nappes se réduit à une courbe. Toutes les normales à la surface rencontrent, en effet, la courbe lieu du centre $\mathrm{O}$ de la sphère~: cette courbe est donc une des nappes de la surface focale de la congruence des normales.

Un cas particulier intéressant est celui où le rayon $\mathrm{R}$ de la sphère est constant~; la surface est dite une \emph{surface canal}. Le plan de la caractéristique passera alors constamment par le centre de la sphère correspondante et sera normal à la trajectoire de ce centre. La surface possédera la propriété remarquable d'avoir, en chaque point un de ses rayons de courbure principaux constant~; cette valeur constante sera évidemment égale à $\mathrm{R}$.

Montrons que, réciproquement, toute surface ayant un de ses rayons de courbure principaux constant est une surface canal. En effet, considérons une ligne de courbure $\mathrm{C}$ correspondant au rayon de courbure principal constant~; la développée de cette courbe, enveloppe des normales à la surface en tous ses points, devra se réduire à un point puisque son arc aura une longueur nulle. Soit $\mathrm{O}$ ce point, la sphère ayant $\mathrm{O}$ pour centre et passant par $\mathrm{C}$ sera tangente à la surface en tous les points de $\mathrm{C}$~: la surface est donc l'enveloppe d'une sphère de rayon constant dépendant d'un paramètre arbitraire.

\Para{17.} Cherchons si une surface peut avoir, en chaque point, ses deux rayons de courbure principaux constants. Nous supposerons d'abord ces deux rayons différents. D'après le raisonnement fait plus haut, la surface pourra être considérée de deux manières différentes comme une surface canal. La surface focale de la congruence des normales se composera de deux courbes $\Gamma$ et $\Gamma'$. Soient $\mathrm{O}$ et $\mathrm{O}'$ les centres de courbure correspondant à un point $\mathrm{M}$ de la surface~; les courbes $\Gamma$ et $\Gamma'$ seront normales à $\mathrm{OO}'$ et, de plus, leurs tangentes en $\mathrm{O}$ et $\mathrm{O}'$ doivent être à angle droit, puisque ces tangentes sont perpendiculaires aux plans des deux lignes de
\Folio{401}%
courbure circulaires de la surface passant en $\mathrm{M}$. Or cela est impossible, car, $\mathrm{OO}'$ étant constant, les deux lignes $\Gamma$ et $\Gamma'$ sont parallèles. Il ne peut donc y avoir de surface ayant ses deux rayons de courbure principaux constants et différents\footnote{\emph{Voir}, pour le même théorème, \textsc{Bertrand}, \emph{Traité de Calcul différentiel}, p.~724.}.

Nous avons maintenant à supposer que les deux rayons de courbure principaux sont égaux.

Montrons, d'une manière plus générale, qu'une surface dont tous les points sont des ombilics est nécessairement une sphère. J'emprunte la démonstration de ce théorème au Cours de Calcul différentiel de M.~Serret. Nous devrons avoir, pour tous les points de la surface cherchée,
\[
\tag{6} \frac{r}{1+p^2}=\frac{s}{pq}=\frac{t}{1+q^2}.
\]

Or désignons par $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ les cosinus directeurs de la normale
\[
\mathrm{X}=\frac{-p}{\sqrt{1+p^2+q^2}},\qquad \mathrm{Y}=\frac{-q}{\sqrt{1+p^2+q^2}},\qquad \mathrm{Z}=\frac{1}{\sqrt{1+p^2+q^2}}.
\]

On a, comme conséquence immédiate des équations (6),
\[
\frac{\partial \mathrm{X}}{\partial y}=0,\qquad \frac{\partial \mathrm{Y}}{\partial x}=0,\qquad \frac{\partial \mathrm{X}}{\partial x}=\frac{\partial \mathrm{Y}}{\partial y}.
\]

Il en résulte que $\mathrm{X}$ ne dépend que de $x$, et $\mathrm{Y}$ de $y$~; donc $\dfrac{\partial \mathrm{X}}{\partial x}$ et $\dfrac{\partial \mathrm{Y}}{\partial y}$, qui sont fonctions, l'une de $x$, l'autre de $y$, ne peuvent être identiques que si leur valeur commune est une constante~; désignons-la par $\dfrac{1}{a}$. On aura donc
\[
\mathrm{X}=\frac{x-x_0}{a},\qquad \mathrm{Y}=\frac{y-y_0}{a},
\]
$x_0$ et $y_0$ étant des constantes. Le cosinus $\mathrm{Z}$ sera, dès lors,
\[
\mathrm{Z}=\frac{1}{a}\sqrt{a^2-(x-x_0)^2-(y-y_0)^2}.
\]

\Folio{402}%
Maintenant les valeurs de $p$ et $q$ étant $-\dfrac{\mathrm{X}}{\mathrm{Z}}$, $-\dfrac{\mathrm{Y}}{\mathrm{Z}}$, la formule
\[
dz=p\,dx+q\,dy
\]
devient
\[
dz=-\frac{(x-x_0)\,dx+(y-y_0)\,dy}{\sqrt{a^2-(x-x_0)^2-(y-y_0)^2}},
\]
et enfin
\[
z-z_0=\sqrt{a^2-(x-x_0)^2-(y-y_0)^2}\qquad(z_0\ \text{étant une constante})
\]
ou
\[
(x-x_0)^2+(y-y_0)^2+(z-z_0)^2=a^2,
\]
ce qui est bien l'équation d'une sphère.

\Para{18.} Nous avons étudié les surfaces dont un des systèmes de lignes de courbure est circulaire. Cherchons maintenant \emph{les surfaces dont les deux systèmes de lignes de courbure sont circulaires}. Ces surfaces remarquables ont été étudiées par Dupin.

Considérons donc une surface ayant toutes ses lignes de courbure circulaires. Elle sera d'abord (\S~16) l'enveloppe d'une première famille de sphères correspondant au premier système de lignes de courbure circulaires~; mais elle pourra aussi, d'une autre manière, être regardée comme l'enveloppe d'une seconde famille de sphères correspondant au second système de lignes de courbure. Or une sphère quelconque de la première famille est tangente à une sphère quelconque de la seconde, car, si l'on considère deux lignes de courbure de systèmes différents se coupant en un point $\mathrm{M}$, les deux sphères correspondantes seront évidemment tangentes en $\mathrm{M}$. Si donc on prend trois sphères quelconques de la première famille, les sphères de la seconde lui étant tangentes, nous pouvons dire que la surface, si elle existe, est l'\emph{enveloppe d'une sphère restant tangente à trois sphères données}.

Nous sommes ainsi conduits à étudier la surface enveloppe d'une sphère tangente à trois sphères données. La position de cette sphère ne dépend que d'un seul paramètre arbitraire~: c'est ce qu'on voit de suite en cherchant le lieu de son centre. Soient $\mathrm{C}$, $\mathrm{C}'$, $\mathrm{C}''$ les centres de trois sphères données $\mathrm{S}$, $\mathrm{S}'$, $\mathrm{S}''$, et $\mathrm{O}$ le centre d'une sphère $\Sigma$ tangente à ces trois sphères. Le point $\mathrm{O}$ sera sur un hyperboloïde de révolution obtenu en faisant tourner autour de
\Folio{403}%
$\mathrm{CC}'$ une hyperbole convenable ayant $\mathrm{C}$ et $\mathrm{C}'$ pour foyers~; de même le point $\mathrm{O}$ sera un\Sic{p403a} hyperboloïde de révolution obtenu en faisant tourner, autour de $\mathrm{CC}''$, une hyperbole ayant $\mathrm{C}$ et $\mathrm{C}''$ pour foyers. Ces deux hyperboloïdes se coupent suivant deux courbes planes, conséquence immédiate de ce que, $\mathrm{F}$ étant un foyer commun des hyperboles méridiennes, les deux surfaces sont tangentes le long d'une ligne à la sphère de rayon nul ayant pour centre $\mathrm{F}$. Le lieu du centre $\mathrm{O}$, pour une surface irréductible enveloppe d'une sphère restant tangente à trois sphères données, sera donc une conique $\Gamma$. Remarquons, de plus, que les cônes ayant pour sommets respectifs $\mathrm{C}$, $\mathrm{C}'$, $\mathrm{C}''$ et passant par $\Gamma$ sont de révolution. On sait, en effet, que, quand on fait tourner une conique autour de son axe, le cône ayant pour sommet un foyer situé sur cet axe et pour directrice une section plane quelconque de la surface de révolution ainsi engendrée est de révolution.

Ces remarques faites, il est nécessaire de rappeler les propriétés de la conique focale d'une autre conique. Étant donnée une conique $\Gamma$, le lieu des sommets des cônes de révolution passant par cette conique est une seconde conique $\Gamma'$ dite focale de la première, et il y a réciprocité entre ces deux coniques. Le cône ayant pour sommet un point $\mathrm{O}$ de $\Gamma$ et passant par $\Gamma'$ a, pour axe de révolution, la tangente en $\mathrm{O}$ à la conique $\Gamma$. Je ne crois pas utile d'insister sur ces théorèmes classiques, dont la démonstration n'offre d'ailleurs aucune difficulté.

\Para{19.} Revenons maintenant à la cyclide de Dupin. La caractéristique de $\Sigma$ est une circonférence passant par les points de contact de $\Sigma$ avec les sphères $\mathrm{S}$, $\mathrm{S}'$, $\mathrm{S}''$, car la caractéristique d'une surface mobile restant constamment tangente à une surface fixe passe évidemment par le point de contact. Le cône ayant $\mathrm{O}$ pour sommet et passant par la caractéristique de $\Sigma$ sera de révolution~; son axe sera la tangente en $\mathrm{O}$ à la conique $\Gamma$ et, de plus, il contiendra les droites $\mathrm{OC}$, $\mathrm{OC}'$ et $\mathrm{OC}''$. Or le cône ayant $\mathrm{O}$ pour sommet et passant par la focale $\Gamma'$ de la conique $\Gamma$ est aussi de révolution~; il a le même axe que le précédent et passe aussi par $\mathrm{OC}$, $\mathrm{OC}'$ et $\mathrm{OC}''$, puisque, d'après ce que nous avons fait remarquer à la fin du \S~18, les trois points $\mathrm{C}$, $\mathrm{C}'$, $\mathrm{C}''$ appartiennent à la conique $\Gamma'$. Ces deux cônes coïncident donc nécessairement. Une conséquence importante
\Folio{404}%
en résulte~: \emph{toutes les normales de la cyclide rencontrent la conique $\Gamma'$ focale de $\Gamma$}. La seconde nappe de la surface focale de la congruence des normales se réduit donc aussi à une courbe, la courbe $\Gamma'$. A cette seconde courbe $\Gamma'$ rencontrée par toutes les normales correspond le second système de lignes de courbures, et, d'après le raisonnement fait plus haut, ce second système sera nécessairement formé de cercles. Nous avons donc démontré que \emph{la cyclide de Dupin a ses deux systèmes de lignes de courbure circulaires}\footnote{M.~Mannheim a démontré élégamment que la cyclide de Dupin a ses deux systèmes de lignes de courbure circulaires, en montrant que cette surface est la transformée d'un tore par rayons vecteurs réciproques (\emph{Nouvelles Annales de Mathématiques}, 1860).}.

\Para{20.} On peut, \emph{a priori}, considérer une congruence formée de droites rencontrant deux coniques $\Gamma$ et $\Gamma'$ focales l'une de l'autre. Soient $\mathrm{O}$ un point quelconque de $\Gamma$, et $\mathrm{O}'$ un point quelconque de $\Gamma'$~; nous allons voir sans peine que les droites $\mathrm{OO}'$ restent normales à une même surface. Cherchons en effet les plans \emph{focaux} correspondant à la droite $\mathrm{OO}'$ de la congruence. Les deux développables appartenant à la congruence et passant par $\mathrm{OO}'$ sont évidemment le cône de sommet $\mathrm{O}$ et de directrice $\Gamma'$, puis le cône de sommet $\mathrm{O}'$ et de directrice $\Gamma$. Les droites considérées appartiendront à la congruence si ces deux cônes se coupent orthogonalement (Chap.~XI, \S~14). Or on voit de suite qu'il en est ainsi~: si, en effet, $\mathrm{OT}$ désigne la tangente en $\mathrm{O}$ à la conique $\Gamma$, le second cône aura, pour plan tangent, le plan $\mathrm{O}'\mathrm{OT}$, et ce plan est évidemment normal au premier cône puisqu'il passe par son axe $\mathrm{OT}$. Ainsi, les droites $\mathrm{OO}'$ resteront tangentes\Sic{p404a} à une série de surfaces parallèles. Ces surfaces ont manifestement leurs deux systèmes de lignes de courbure circulaires.

\Unit{14.V}
\begin{headc}\textbf{V. --- Généralités sur les lignes asymptotiques.}\par\textbf{Quelques exemples.}\end{headc}

\Para{21.} On appelle \emph{ligne asymptotique} d'une surface une courbe de cette surface, dont le plan osculateur est en chaque point tangent à la surface. Écrivons la relation différentielle qui exprimera
\Folio{405}%
cette propriété. Soit
\[
\mathrm{Z}-z=p(\mathrm{X}-x)+q(\mathrm{Y}-y)
\]
l'équation du plan tangent à la surface au point $(x,y,z)$. Les conditions exprimant que ce plan est osculateur à une certaine courbe de la surface, lieu du point $(x,y,z)$, sont
\[
\begin{gathered}
p\,dx+q\,dy-dz=0,\\
p\,d^2x+q\,d^2y-d^2z=0.
\end{gathered}
\]

La première équation est toujours vérifiée. La seconde est la condition cherchée, mais elle se transforme de suite, car, en différentiant la première et retranchant, il reste
\[
dp\,dx+dq\,dy=0.
\]

On peut encore écrire, en remplaçant $dp$ et $dq$ par $r\,dx+s\,dy$ et $s\,dx+t\,dy$,
\[
r\,dx^2+2s\,dx\,dy+t\,dy^2=0.
\]

Cette équation homogène et du second degré en $dx$ et $dy$ donne, pour $\dfrac{dy}{dx}$, deux valeurs $f_1(x,y)$ et $f_2(x,y)$. On a donc deux équations du premier ordre
\[
\frac{dy}{dx}=f_1(x,y),\qquad \frac{dy}{dx}=f_2(x,y).
\]

Elles montrent qu'en général par chaque point $\mathrm{M}$ d'une surface passent deux lignes asymptotiques. Nous avons déjà appelé l'attention sur les deux directions qui sont les tangentes des lignes asymptotiques passant par $\mathrm{M}$~: \emph{ce sont les tangentes principales}. Pour s'en assurer, il suffit de se reporter à la formule (\S~3)
\[
\frac{\sqrt{1+p^2+q^2}}{\mathrm{R}}=r\alpha^2+2s\alpha\beta+t\beta^2.
\]

Pour les tangentes des lignes asymptotiques, le second membre sera nul et, par suite, on aura $\dfrac{1}{\mathrm{R}}=0$, c'est-à-dire que les sections normales correspondant à ces tangentes ont un rayon de courbure infini. On peut encore dire que les tangentes aux lignes
\Folio{406}%
asymptotiques sont les tangentes, au point de contact, de la section plane déterminée dans la surface par le plan tangent.

Il n'en est pas des lignes asymptotiques comme des lignes de courbure. Par un point réel arbitraire de la surface passent deux lignes de courbure \emph{réelles}~; les lignes asymptotiques en un point sont seulement réelles quand la surface est en ce point à courbures opposées. Ainsi, sur une ellipsoïde, les lignes asymptotiques sont imaginaires~; sur un hyperboloïde à une nappe, les lignes asymptotiques sont réelles, et ce sont évidemment les deux systèmes de génératrices rectilignes.

\Para{22.} La propriété des lignes asymptotiques est essentiellement projective, c'est-à-dire que, si l'on effectue sur une surface une transformation homographique quelconque, les transformées des lignes asymptotiques de la surface seront les lignes asymptotiques de la transformée de la surface. C'est là une remarque évidente, car, par une transformation homographique, un plan tangent se transforme en un plan tangent, et le plan osculateur d'une courbe qui est la limite d'un plan passant par trois points infiniment voisins devient le plan osculateur de la courbe transformée.

En particulier, étant donnée l'équation d'une surface en coordonnées rectilignes
\[
f(x,y,z)=0,
\]
l'équation
\[
dp\,dx+dq\,dy=0
\]
sera l'équation différentielle des lignes asymptotiques de la surface, quels que soient les axes $\mathrm{O}x$, $\mathrm{O}y$, $\mathrm{O}z$, rectangulaires ou obliques, auxquels on rapporte la surface. Deux surfaces ayant la même équation et rapportées à des axes différents sont, en effet, la transformée l'une de l'autre par une transformation homographique.

\Para{23.} Cherchons, sous sa forme la plus générale, l'équation différentielle des lignes asymptotiques. Nous supposerons la surface définie par les trois équations
\[
x=f(u,v),\qquad y=\varphi(u,v),\qquad z=\psi(u,v).
\]
Soit
\[
\mathrm{A}(\mathrm{X}-x)+\mathrm{B}(\mathrm{Y}-y)+\mathrm{C}(\mathrm{Z}-z)=0
\]
\Folio{407}%
l'équation du plan tangent au point $(x,y,z)$. On a
\[
\tag{6} \mathrm{A}\frac{\partial f}{\partial u}+\mathrm{B}\frac{\partial\varphi}{\partial u}+\mathrm{C}\frac{\partial\psi}{\partial u}=0,\qquad \mathrm{A}\frac{\partial f}{\partial v}+\mathrm{B}\frac{\partial\varphi}{\partial v}+\mathrm{C}\frac{\partial\psi}{\partial v}=0.
\]

Pour que le plan soit osculateur à la courbe correspondant à une certaine relation entre $u$ et $v$, il faut que
\[
\begin{gathered}
\mathrm{A}\,dx+\mathrm{B}\,dy+\mathrm{C}\,dz=0,\\
\mathrm{A}\,d^2x+\mathrm{B}\,d^2y+\mathrm{C}\,d^2z=0.
\end{gathered}
\]

La première de ces équations est vérifiée en vertu des deux précédentes. La seconde se réduit à
\[
\tag{7} \left\{\begin{aligned}
&\mathrm{A}\left[\frac{\partial^2 f}{\partial u^2}\,du^2+2\frac{\partial^2 f}{\partial u\,\partial v}\,du\,dv+\frac{\partial^2 f}{\partial v^2}\,dv^2\right]\\
{}+{}&\mathrm{B}\left[\frac{\partial^2\varphi}{\partial u^2}\,du^2+2\frac{\partial^2\varphi}{\partial u\,\partial v}\,du\,dv+\frac{\partial^2\varphi}{\partial v^2}\,dv^2\right]\\
{}+{}&\mathrm{C}\left[\frac{\partial^2\psi}{\partial u^2}\,du^2+2\frac{\partial^2\psi}{\partial u\,\partial v}\,du\,dv+\frac{\partial^2\psi}{\partial v^2}\,dv^2\right]=0.
\end{aligned}\right.
\]

Pour avoir l'équation différentielle cherchée, il n'y a qu'à éliminer $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$ entre les équations (6) et (7). On a ainsi
\[
\begin{vmatrix}
\dfrac{\partial^2 f}{\partial u^2}\,du^2+2\dfrac{\partial^2 f}{\partial u\,\partial v}\,du\,dv+\dfrac{\partial^2 f}{\partial v^2}\,dv^2&\ldots&\ldots\\\noalign{\vskip 5pt}
\dfrac{\partial f}{\partial u}&\ldots&\ldots\\\noalign{\vskip 5pt}
\dfrac{\partial f}{\partial v}&\ldots&\ldots
\end{vmatrix}=0,
\]
la deuxième et la troisième colonne se déduisant de la première en remplaçant $f$ successivement par $\varphi$ et $\psi$.

\Para{24.} Dans les surfaces réglées, un premier système de lignes asymptotiques s'aperçoit immédiatement~: ce sont les génératrices rectilignes. La section normale correspondant à une génératrice, étant cette génératrice, a, en effet, un rayon de courbure infini. Nous reviendrons tout à l'heure sur la détermination du second système de lignes asymptotiques d'une surface réglée. Pour le moment, bornons-nous aux surfaces réglées dont toutes les génératrices rencontrent deux droites fixes $\mathrm{D}$ et $\mathrm{D}_1$. On peut d'abord faire une
\Folio{408}%
transformation homographique, telle que la droite $\mathrm{D}_1$ soit rejetée à l'infini parallèlement à un plan fixe $\mathrm{P}$. La transformée de la surface est alors un \emph{conoïde} admettant le plan $\mathrm{P}$ pour plan directeur~; nous sommes donc ramené à la recherche des lignes asymptotiques d'un conoïde.

Si l'on prend le plan directeur pour plan des $xy$ et la droite $\mathrm{D}$ pour axe des $z$, l'équation du conoïde est de la forme
\[
z=f\left(\frac{y}{x}\right).
\]
On peut poser
\[
x=u,\qquad y=uv,\qquad z=f(v).
\]

En substituant dans l'équation du paragraphe précédent, on trouve, en supprimant le facteur $dv$ qui correspond aux génératrices du conoïde,
\[
2\,\frac{du}{u}=\frac{f''(v)}{f'(v)}\,dv,
\]
d'où, en intégrant,
\[
u^2=\mathrm{C}f'(v),
\]
$\mathrm{C}$ étant une constante arbitraire. Donc les projections des lignes asymptotiques du conoïde sur le plan des $xy$ ont pour équation
\[
x^2=\mathrm{C}f'\left(\frac{y}{x}\right).
\]

\Para{25.} Voici une seconde classe assez étendue de surfaces dont on peut trouver, par des quadratures, les lignes asymptotiques. Elle a été signalée par M.~Jamet\footnote{V.~\textsc{Jamet}, \emph{Sur les courbes et les surfaces tétraédrales} (\emph{Annales de l'École Normale supérieure}, 1887).}. Il s'agit des surfaces représentées en coordonnées homogènes par l'équation
\[
f(x,y)=\mathrm{F}(z,t),
\]
où $f$ est une fonction homogène de $x$ et $y$, et $\mathrm{F}$ une fonction homogène de $z$ et de $t$, les degrés d'homogénéité étant, bien entendu, les mêmes. Les surfaces considérées par M.~Jamet se ramènent immédiatement aux \emph{surfaces représentées par l'équation}
\[
\tag{S} x\,f\left(\frac{y}{x}\right)=\mathrm{F}(z).
\]

\Folio{409}%
Les lignes asymptotiques de cette surface s'obtiennent sans peine.

Si l'on pose $\dfrac{y}{x}=u$, on a
\[
\begin{aligned}
p&=\frac{f(u)-u\,f'(u)}{\mathrm{F}'(z)},&\qquad x&=\frac{\mathrm{F}(z)}{f(u)},\\[0.5em]
q&=\frac{f'(u)}{\mathrm{F}'(z)},& y&=\frac{u\,\mathrm{F}(z)}{f(u)};
\end{aligned}
\]
en substituant dans l'équation
\[
dp\,dx+dq\,dy=0,
\]
on trouve de suite
\[
\sqrt{\frac{\mathrm{F}''(z)}{\mathrm{F}(z)}}\,dz=\sqrt{\frac{f''(u)}{f(u)}}\,du.
\]

La recherche des lignes asymptotiques est donc ramenée à des quadratures.

Une application intéressante du résultat précédent consiste à rechercher les lignes asymptotiques de la surface tétraédrale
\[
\left(\frac{x}{a}\right)^m+\left(\frac{y}{b}\right)^m+\left(\frac{z}{c}\right)^m=1.
\]

Nous ne diminuerons pas la généralité en prenant la surface sous la forme
\[
x^m+y^m=1+z^m,
\]
qui n'est qu'une transformée homographique de la précédente~: elle rentre évidemment dans le type (S). En appliquant la formule trouvée, nous aurons, pour les lignes asymptotiques,
\[
\frac{u^{\frac{m}{2}-1}\,du}{1+u^m}=\frac{z^{\frac{m}{2}-1}\,dz}{1+z^m},
\]
et, si l'on pose $u^{\frac{m}{2}}=u'$, $z^{\frac{m}{2}}=v'$, l'équation devient
\[
\frac{du'}{1+u'^2}=\frac{dv'}{1+v'^2}
\]
ou
\[
\frac{u'-v'}{1+u'v'}=\mathrm{const.},
\]
relation algébrique entre $z$ et $u$ (on suppose $m$ entier). \emph{Les lignes
\Folio{410}%
asymptotiques de la surface tétraédrale sont donc algébriques}, comme l'avait déjà signalé par une autre voie M.~Sophus Lie.

On trouverait aussi aisément les lignes asymptotiques de la surface
\[
x^m y^n z^p=1,
\]
dont l'équation rentre dans le type (S).

\Unit{14.VI}
\begin{headc}\textbf{VI. --- Lignes asymptotiques de certaines surfaces réglées.}\end{headc}

\Para{26.} Nous avons dit qu'un système de lignes asymptotiques d'une surface réglée était formé par les génératrices rectilignes. La recherche du second système se ramène à l'intégration d'une équation célèbre, dont nous aurons plus tard à faire une étude approfondie.

Traçons sur la surface réglée considérée une courbe arbitraire et désignons par $(x_1,y_1,z_1)$ les coordonnées d'un point variable de cette courbe qui seront des fonctions d'un paramètre $t$, et soient $\alpha$, $\beta$, $\gamma$ les cosinus directeurs de la génératrice passant en $(x_1,y_1,z_1)$ qui seront des fonctions de $t$. Nous aurons, pour un point quelconque de la surface,
\[
x=x_1+l\alpha,\qquad y=y_1+l\beta,\qquad z=z_1+l\gamma,
\]
$l$ désignant la distance du point $(x,y,z)$ au point $(x_1,y_1,z_1)$. Les coordonnées $x$, $y$, $z$ d'un point arbitraire de la surface sont donc des fonctions des deux paramètres $l$ et $t$.

L'équation différentielle des lignes asymptotiques sera donc (\S~23)
\[
\begin{vmatrix}
\left(\dfrac{d^2x_1}{dt^2}+l\dfrac{d^2\alpha}{dt^2}\right)dt^2+2\dfrac{d\alpha}{dt}\,dl\,dt&\ldots&\ldots\\\noalign{\vskip 5pt}
\dfrac{dx_1}{dt}+l\dfrac{d\alpha}{dt}&\ldots&\ldots\\\noalign{\vskip 5pt}
\alpha&\ldots&\ldots
\end{vmatrix}=0,
\]
la seconde et la troisième colonne se déduisant de la première en remplaçant $\alpha$ et $x_1$ par $\beta$ et $y_1$, puis par $\gamma$ et $z_1$.

En supprimant le facteur $dt$, qui correspond aux génératrices rectilignes, nous obtenons l'équation
\[
\frac{dl}{dt}+\mathrm{P}l^2+\mathrm{Q}l+\mathrm{R}=0,
\]
\Folio{411}%
$\mathrm{P}$, $\mathrm{Q}$, $\mathrm{R}$ étant des fonctions déterminées de $t$. Une telle équation différentielle est connue sous le nom d'\emph{équation de Riccati}.

De la forme de l'équation précédente, nous allons déduire une propriété des lignes asymptotiques de la surface.

Considérons quatre solutions quelconques $l_1$, $l_2$, $l_3$, $l_4$ de cette équation~; on aura
\[
\begin{aligned}
\frac{dl_1}{dt}+\mathrm{P}l_1^2+\mathrm{Q}l_1+\mathrm{R}&=0,\\[0.4em]
\frac{dl_2}{dt}+\mathrm{P}l_2^2+\mathrm{Q}l_2+\mathrm{R}&=0,\\[0.4em]
\frac{dl_3}{dt}+\mathrm{P}l_3^2+\mathrm{Q}l_3+\mathrm{R}&=0,\\[0.4em]
\frac{dl_4}{dt}+\mathrm{P}l_4^2+\mathrm{Q}l_4+\mathrm{R}&=0.
\end{aligned}
\]

En éliminant $\mathrm{P}$, $\mathrm{Q}$, $\mathrm{R}$ entre ces quatre équations, il vient
\[
\begin{vmatrix}
\dfrac{dl_1}{dt}&l_1^2&l_1&1\\\noalign{\vskip 5pt}
\dfrac{dl_2}{dt}&l_2^2&l_2&1\\\noalign{\vskip 5pt}
\dfrac{dl_3}{dt}&l_3^2&l_3&1\\\noalign{\vskip 5pt}
\dfrac{dl_4}{dt}&l_4^2&l_4&1
\end{vmatrix}=0.
\]

Or le premier membre est la dérivée de
\[
\frac{l_1-l_2}{l_1-l_4}:\frac{l_3-l_2}{l_3-l_4}.
\]
On aura donc
\[
\frac{l_1-l_2}{l_1-l_4}:\frac{l_3-l_2}{l_3-l_4}=\mathrm{const.}
\]

Or cette expression représente le \emph{rapport anharmonique} des quatre points de rencontre d'une génératrice de la surface avec les quatre lignes asymptotiques considérées. Par conséquent, ce rapport anharmonique est constant, quelle que soit cette génératrice.

\Para{27.} Nous allons nous borner maintenant au cas où l'on connaîtrait sur la surface \emph{deux} lignes asymptotiques. Il est facile de voir
\Folio{412}%
que, dans ce cas, une seule quadrature est nécessaire pour trouver toutes les lignes asymptotiques de la surface. On peut procéder de la manière suivante~:

Désignons par $\mu$ le paramètre dont dépend la position d'une génératrice. Soient alors, en employant les coordonnées homogènes,
\[
x=\mathrm{M}_1,\qquad y=\mathrm{M}_2,\qquad z=\mathrm{M}_3,\qquad t=\mathrm{M}_4
\]
les équations de la première ligne asymptotique, les $\mathrm{M}$ étant des fonctions de $\mu$. Soient de même
\[
x=\mathrm{N}_1,\qquad y=\mathrm{N}_2,\qquad z=\mathrm{N}_3,\qquad t=\mathrm{N}_4
\]
les équations de la seconde ligne asymptotique, les $\mathrm{N}$ étant aussi des fonctions de $\mu$. La position d'un point quelconque sur la génératrice peut être fixée par les équations
\[
x=\mathrm{M}_1+\nu \mathrm{N}_1,\qquad y=\mathrm{M}_2+\nu \mathrm{N}_2,\qquad z=\mathrm{M}_3+\nu \mathrm{N}_3,\qquad t=\mathrm{M}_4+\nu \mathrm{N}_4.
\]

La relation différentielle entre $\mu$ et $\nu$ donnant les lignes asymptotiques de la surface pourra s'écrire
\[
\begingroup
\setlength{\arraycolsep}{4pt}
\renewcommand{\arraystretch}{2.4}
\left|\begin{array}{cccc}
\mathrm{M}_1&\mathrm{N}_1&\dfrac{d\mathrm{M}_1}{d\mu}+\nu\dfrac{d\mathrm{N}_1}{d\mu}&\dfrac{d^2\mathrm{M}_1}{d\mu^2}+2\,\dfrac{d\nu}{d\mu}\,\dfrac{d\mathrm{N}_1}{d\mu}+\nu\dfrac{d^2\mathrm{N}_1}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_2&\mathrm{N}_2&\dfrac{d\mathrm{M}_2}{d\mu}+\nu\dfrac{d\mathrm{N}_2}{d\mu}&\dfrac{d^2\mathrm{M}_2}{d\mu^2}+2\,\dfrac{d\nu}{d\mu}\,\dfrac{d\mathrm{N}_2}{d\mu}+\nu\dfrac{d^2\mathrm{N}_2}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_3&\mathrm{N}_3&\dfrac{d\mathrm{M}_3}{d\mu}+\nu\dfrac{d\mathrm{N}_3}{d\mu}&\dfrac{d^2\mathrm{M}_3}{d\mu^2}+2\,\dfrac{d\nu}{d\mu}\,\dfrac{d\mathrm{N}_3}{d\mu}+\nu\dfrac{d^2\mathrm{N}_3}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_4&\mathrm{N}_4&\dfrac{d\mathrm{M}_4}{d\mu}+\nu\dfrac{d\mathrm{N}_4}{d\mu}&\dfrac{d^2\mathrm{M}_4}{d\mu^2}+2\,\dfrac{d\nu}{d\mu}\,\dfrac{d\mathrm{N}_4}{d\mu}+\nu\dfrac{d^2\mathrm{N}_4}{d\mu^2}
\end{array}\right|=0.
\endgroup
\]

Les hypothèses faites sur les lignes $\mathrm{M}$ et $\mathrm{N}$ permettent de la simplifier. On a, en effet,
\[
\begingroup
\setlength{\arraycolsep}{3.8pt}
\renewcommand{\arraystretch}{2.4}
\left|\begin{array}{cccc}
\mathrm{M}_1&\mathrm{N}_1&\dfrac{d\mathrm{M}_1}{d\mu}&\dfrac{d^2\mathrm{M}_1}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_2&\mathrm{N}_2&\dfrac{d\mathrm{M}_2}{d\mu}&\dfrac{d^2\mathrm{M}_2}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_3&\mathrm{N}_3&\dfrac{d\mathrm{M}_3}{d\mu}&\dfrac{d^2\mathrm{M}_3}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_4&\mathrm{N}_4&\dfrac{d\mathrm{M}_4}{d\mu}&\dfrac{d^2\mathrm{M}_4}{d\mu^2}
\end{array}\right|=0\qquad\text{et}\qquad
\left|\begin{array}{cccc}
\mathrm{M}_1&\mathrm{N}_1&\dfrac{d\mathrm{N}_1}{d\mu}&\dfrac{d^2\mathrm{N}_1}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_2&\mathrm{N}_2&\dfrac{d\mathrm{N}_2}{d\mu}&\dfrac{d^2\mathrm{N}_2}{d\mu_2}\Sic{p412a}\\\noalign{\vskip 5pt}
\mathrm{M}_3&\mathrm{N}_3&\dfrac{d\mathrm{N}_3}{d\mu}&\dfrac{d^2\mathrm{N}_3}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_4&\mathrm{N}_4&\dfrac{d\mathrm{N}_4}{d\mu}&\dfrac{d^2\mathrm{N}_4}{d\mu^2}
\end{array}\right|=0.
\endgroup
\]

\Folio{413}%
L'équation différentielle se réduit alors, comme on le voit très aisément, à
\[
\begingroup
\setlength{\arraycolsep}{3pt}
\renewcommand{\arraystretch}{2.4}
d\mu\,
\left|\begin{array}{cccc}
\mathrm{M}_1&\mathrm{N}_1&\dfrac{d(\mathrm{M}_1+\mathrm{N}_1)}{d\mu}&\dfrac{d^2(\mathrm{M}_1+\mathrm{N}_1)}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_2&\mathrm{N}_2&\dfrac{d(\mathrm{M}_2+\mathrm{N}_2)}{d\mu}&\dfrac{d^2(\mathrm{M}_2+\mathrm{N}_2)}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_3&\mathrm{N}_3&\dfrac{d(\mathrm{M}_3+\mathrm{N}_3)}{d\mu}&\dfrac{d^2(\mathrm{M}_3+\mathrm{N}_3)}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_4&\mathrm{N}_4&\dfrac{d(\mathrm{M}_4+\mathrm{N}_4)}{d\mu}&\dfrac{d^2(\mathrm{M}_4+\mathrm{N}_4)}{d\mu^2}
\end{array}\right|
+2\,\frac{d\nu}{\nu}\,
\left|\begin{array}{cccc}
\mathrm{M}_1&\mathrm{N}_1&\dfrac{d\mathrm{M}_1}{d\mu}&\dfrac{d\mathrm{N}_1}{d\mu}\\\noalign{\vskip 5pt}
\mathrm{M}_2&\mathrm{N}_2&\dfrac{d\mathrm{M}_2}{d\mu}&\dfrac{d\mathrm{N}_2}{d\mu}\\\noalign{\vskip 5pt}
\mathrm{M}_3&\mathrm{N}_3&\dfrac{d\mathrm{M}_3}{d\mu}&\dfrac{d\mathrm{N}_3}{d\mu}\\\noalign{\vskip 5pt}
\mathrm{M}_4&\mathrm{N}_4&\dfrac{d\mathrm{M}_4}{d\mu}&\dfrac{d\mathrm{N}_4}{d\mu}
\end{array}\right|=0.
\endgroup
\]

La recherche des lignes asymptotiques est donc ramenée à une seule quadrature.

\Para{28.} Une classe particulière de surfaces réglées va nous donner l'occasion d'appliquer les remarques précédentes. Considérons les \emph{surfaces réglées dont les génératrices appartiennent à un complexe linéaire}.

Reprenant les notations du \S~18 (Chap.~XI), nous aurons, pour définir une droite, les six coordonnées homogènes
\[
\mathrm{L},\quad \mathrm{M},\quad \mathrm{N},\quad \mathrm{X},\quad \mathrm{Y},\quad \mathrm{Z}\qquad(\mathrm{LX}+\mathrm{MY}+\mathrm{NZ}=0).
\]

Si ces six coordonnées sont fonctions d'un paramètre arbitraire, la droite engendrera une surface réglée.

Supposons que les génératrices de cette surface appartiennent à un complexe linéaire, c'est-à-dire qu'on puisse déterminer six constantes $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$, $\mathrm{D}$, $\mathrm{E}$, $\mathrm{F}$ telle que l'on ait, pour toute valeur du paramètre (Chap.~XI, \S~18),
\[
\mathrm{AL}+\mathrm{BM}+\mathrm{CN}+\mathrm{DX}+\mathrm{EY}+\mathrm{FZ}=0.
\]

Considérant donc une telle surface, je prends sur elle une génératrice arbitraire $\mathrm{G}$. Le plan tangent à la surface en un point de $\mathrm{G}$ ne sera pas, en général, le plan correspondant à ce point dans le complexe ou le plan polaire du point. Sur chaque génératrice, il y a seulement \emph{deux} points jouissant de cette propriété. Considérons, en effet, un plan variable passant par $\mathrm{G}$. Le pôle de ce \emph{plan} et son point de contact forment sur cette droite une division homographique~: les points doubles de cette homographie sont les
\Folio{414}%
points pour lesquels \emph{le plan polaire est en même temps le plan tangent à la surface}. Il est clair que, sur chaque génératrice, ces points seront donnés par une équation du second degré.

Le lieu des points ainsi obtenus forme sur la surface une courbe $\mathrm{C}$. Les tangentes de $\mathrm{C}$ font partie du complexe linéaire, car la tangente en un point quelconque de cette courbe est une droite du plan tangent passant par le foyer de ce plan.

\emph{La courbe $\mathrm{C}$ est une ligne asymptotique de la surface}. En effet, les tangentes de cette courbe faisant partie d'un complexe linéaire, le plan polaire de chaque point est le plan osculateur de la courbe d'après le théorème de M.~Appell (Chap.~XII, \S~26)~; le plan osculateur à la courbe en chaque point coïncide donc avec le plan tangent à la surface, ce qui est la définition d'une ligne asymptotique.

Soit un plan quelconque $\mathrm{P}$. Si $\mathrm{A}$ est un point où $\mathrm{P}$ rencontre la courbe $\mathrm{C}$, le plan polaire de $\mathrm{A}$ ou, ce qui est la même chose, le plan tangent en $\mathrm{A}$ à la surface devra passer par le foyer $\mathrm{F}$ du plan $\mathrm{P}$~: donc la droite $\mathrm{FA}$ est tangente en $\mathrm{A}$ à la section faite par $\mathrm{P}$ dans la surface.

Réciproquement, soit $\mathrm{A}$ le point de contact d'une tangente menée à cette courbe par le foyer $\mathrm{F}$. Le plan mené par $\mathrm{AF}$ et la génératrice de la surface passant en $\mathrm{A}$ est tangent en ce point à la surface. D'autre part, le pôle de ce plan est le point $\mathrm{A}$, puisque $\mathrm{AF}$ et la génératrice passant en $\mathrm{A}$ sont deux droites du complexe~; $\mathrm{A}$ est donc un point de la courbe $\mathrm{C}$ que nous étudions. Ainsi les points où celle-ci rencontre le plan $\mathrm{P}$ sont les points de contact des tangentes menées par le foyer $\mathrm{F}$ du plan à la section qu'il fait dans la surface.

Ce résultat est particulièrement intéressant quand la surface est algébrique. La ligne $\mathrm{C}$ est alors algébrique et l'on peut énoncer le théorème suivant~:

\emph{La courbe $\mathrm{C}$ est d'un degré égal à la classe d'une section plane quelconque de la surface.}

\Para{29.} Ainsi sur toute surface réglée dont les génératrices appartiennent à un complexe linéaire, nous pouvons obtenir immédiatement, par un calcul purement algébrique, une ligne
\Folio{415}%
asymptotique~; de plus, et c'est là un point important, cette ligne rencontrant chaque génératrice en deux points, nous devons la compter pour deux. Par conséquent, la recherche des lignes asymptotiques de toute surface réglée, dont les génératrices appartiennent à un complexe linéaire, \emph{dépend d'une seule quadrature}\footnote{Voir mon \emph{Mémoire sur une application de la théorie des complexes linéaires à l'étude des surfaces et des courbes gauches} (\emph{Annales de l'École Normale}, 1877).} (\S~27).

Il peut arriver que les génératrices d'une surface réglée appartiennent à une infinité de complexes linéaires. Une ligne asymptotique correspond alors sur la surface à chacun de ces complexes~: on a, dans ce cas, toutes les lignes asymptotiques.

Reprenons les surfaces réglées dont les génératrices rencontrent deux droites fixes $\mathrm{D}_1$ et $\mathrm{D}_2$. Nous avons déjà trouvé leurs lignes asymptotiques en les transformant homographiquement en un conoïde.

La remarque précédente permet de les obtenir sans calcul. En effet, les droites rencontrant deux droites fixes $\mathrm{D}_1$ et $\mathrm{D}_2$ font partie d'une infinité de complexes linéaires~; on le voit de suite en remarquant que la condition de rencontre de deux droites représentées par les coordonnées
\[
\begin{array}{cccccc}
\mathrm{L},&\mathrm{M},&\mathrm{N},&\mathrm{X},&\mathrm{Y},&\mathrm{Z},\\
\mathrm{L}_1,&\mathrm{M}_1,&\mathrm{N}_1,&\mathrm{X}_1,&\mathrm{Y}_1,&\mathrm{Z}_1
\end{array}
\]
se réduit à
\[
\mathrm{LX}_1+\mathrm{L}_1\mathrm{X}+\mathrm{MY}_1+\mathrm{M}_1\mathrm{Y}+\mathrm{NZ}_1+\mathrm{N}_1\mathrm{Z}=0,
\]
comme on s'en assure en écrivant simplement que les deux droites se rencontrent. En désignant donc par $(\mathrm{L}_1,\mathrm{M}_1,\ldots)$, $(\mathrm{L}_2,\mathrm{M}_2,\ldots)$ les coordonnées de $\mathrm{D}_1$ et $\mathrm{D}_2$, une droite quelconque $(\mathrm{L},\mathrm{M},\ldots)$ rencontrant ces deux droites vérifie la relation
\[
\begin{aligned}
&\mathrm{L}(\mathrm{X}_1+\lambda \mathrm{X}_2)+(\mathrm{L}_1+\lambda \mathrm{L}_2)\mathrm{X}+\mathrm{M}(\mathrm{Y}_1+\lambda \mathrm{Y}_2)+(\mathrm{M}_1+\lambda \mathrm{M}_2)\mathrm{Y}\\
&{}\kern9em\relax {}+\mathrm{N}(\mathrm{Z}_1+\lambda \mathrm{Z}_2)+(\mathrm{N}_1+\lambda \mathrm{N}_2)\mathrm{Z}=0,
\end{aligned}
\]
où $\lambda$ est une constante arbitraire. Or cette relation représente l'équation d'un complexe dépendant de l'arbitraire $\lambda$. Il y a donc
\Folio{416}%
bien une infinité de complexes linéaires auxquels appartiennent toutes les droites rencontrant les deux droites fixes $\mathrm{D}_1$ et $\mathrm{D}_2$.

En particulier, toute surface réglée dont les génératrices rencontrent $\mathrm{D}_1$ et $\mathrm{D}_2$ aura ses génératrices appartenant à une infinité de complexes linéaires dépendant d'un paramètre arbitraire. A chacun de ces complexes correspond une ligne asymptotique, et l'ensemble des lignes asymptotiques se trouve ainsi obtenu~; nous voyons de plus, que les lignes asymptotiques de notre surface possèdent la remarquable propriété d'avoir pour tangentes des droites appartenant à un complexe linéaire.

Appliquons ces résultats aux surfaces réglées du troisième ordre. Nous avons déjà étudié (Chap.~XI, \S~11) quelques-unes de leurs propriétés. Toutes les génératrices rencontrent deux directrices $\mathrm{D}_1$ et $\mathrm{D}_2$~; on peut donc trouver leurs lignes asymptotiques. Celles-ci seront évidemment algébriques, et nous allons avoir leur degré en appliquant le théorème du paragraphe précédent. Il est égal à la classe d'une section plane quelconque de la surface. Or une telle section est une cubique ayant un point double, puisque la surface a une courbe double rectiligne~; sa classe sera donc égale à \emph{quatre}. Nous voyons donc que \emph{les lignes asymptotiques d'une surface réglée du troisième ordre sont des courbes du quatrième degré}, et les tangentes de ces courbes appartiennent à un complexe linéaire, variable d'ailleurs d'une courbe à l'autre. Ces courbes jouissent donc (Chap.~XII, \S~25) de la propriété remarquable que, par un point $\mathrm{A}$ quelconque de l'espace, on peut leur mener quatre plans osculateurs, et les quatre points de contact sont dans un plan passant par $\mathrm{A}$.

\Para{30.} La recherche analytique des lignes asymptotiques d'une surface réglée du troisième ordre n'offre aucune difficulté. Nous avons fait ce calcul d'une manière générale pour les conoïdes~; or nous avons vu que l'équation d'une surface du troisième degré peut, par une transformation homographique, être ramenée à la forme
\[
z=\frac{ax^2+2bxy+cy^2}{a'x^2+2b'xy+c'y^2}.
\]

En restant dans le cas général, une nouvelle transformation permet de supposer que le dénominateur se réduit à $xy$~; nous
\Folio{417}%
avons donc
\[
z=c\frac{y}{x}+2b+a\frac{x}{y};
\]
le second membre est une fonction de $\dfrac{y}{x}$. Appliquant la formule trouvée pour les conoïdes, nous aurons, comme projections des lignes asymptotiques sur le plan des $xy$,
\[
x^2y^2=\mathrm{C}(cy^2-ax^2),
\]
$\mathrm{C}$ étant une constante arbitraire. Il est aisé de vérifier que la courbe dans l'espace est du quatrième degré, comme nous l'avons trouvé plus haut.

Nous pouvons de plus indiquer une propriété de ces lignes asymptotiques que nous n'avons pas encore signalée~: \emph{elles sont unicursales}. Soit, en effet $y=tx$~; nous aurons
\[
\begin{gathered}
z=ct+2b+\frac{a}{t},\\
x^2=\mathrm{C}(ct^2-a)\Sic{p417a}.
\end{gathered}
\]

Or on peut exprimer $t$ en fonction rationnelle d'un paramètre de manière que $\sqrt{ct^2-a}$ soit aussi une fonction rationnelle de ce nouveau paramètre~; la courbe est donc unicursale.

\Para{31.} Pour donner un exemple d'une surface réglée dont les génératrices appartiennent à un seul complexe linéaire, considérons la surface définie par les équations
\[
\tag{8} x=\frac{\mathrm{A}_1\lambda+\mathrm{B}_1}{\mathrm{A}\lambda+\mathrm{B}},\qquad z\Sic{p417b}=\frac{\mathrm{A}_2\lambda+\mathrm{B}_2}{\mathrm{A}\lambda+\mathrm{B}},\qquad z=\frac{\mathrm{A}_3\lambda+\mathrm{B}_3}{\mathrm{A}\lambda+\mathrm{B}},
\]
les $\mathrm{A}$ et les $\mathrm{B}$ désignant des polynômes arbitraires du \emph{second} degré par rapport à un paramètre $\mu$. Ces expressions de $x$, $y$, $z$ en fonction de deux paramètres $\lambda$ et $\mu$ définissent une surface réglée~: les génératrices correspondent à $\mu=\mathrm{const.}$ Cette surface est du quatrième degré~; pour le voir, il suffit de chercher l'intersection de cette surface avec une droite quelconque
\[
\begin{gathered}
m\,x+n\,y+p\,z+q=0,\\
m_1x+n_1y+p_1z+q_1=0;
\end{gathered}
\]
\Folio{418}%
on a alors les deux équations en $\lambda$ et $\mu$
\[
\begin{gathered}
\lambda(m \mathrm{A}_1+n \mathrm{A}_2+p \mathrm{A}_3+q \mathrm{A})+m \mathrm{B}_1+n \mathrm{B}_2+p \mathrm{B}_3+q \mathrm{B}=0,\\
\lambda(m_1\mathrm{A}_1+n_1\mathrm{A}_2+p_1\mathrm{A}_3+q_1\mathrm{A})+m_1\mathrm{B}_1+n_1\mathrm{B}_2+p_1\mathrm{B}_3+q_1\mathrm{B}=0.
\end{gathered}
\]

L'élimination de $\lambda$ donne une équation du quatrième degré en $\mu$~; nous avons donc quatre points de rencontre de la surface avec une droite quelconque.

Les équations (8) définissent donc une surface \emph{unicursale} du quatrième degré. Toute section plane de la surface est une courbe unicursale du quatrième degré et a par conséquent trois points doubles~; la surface considérée a pour courbe double une cubique gauche.

Il est d'ailleurs bien facile de voir que, réciproquement, toute surface du quatrième ordre ayant pour courbe double une cubique gauche est nécessairement une surface réglée unicursale. Prenons, en effet, un point quelconque sur la surface~; on peut par ce point faire passer une sécante double de la cubique gauche~: cette droite rencontrant la surface en cinq points est tout entière sur elle. D'autre part, chaque génératrice est déterminée individuellement, une section plane quelconque de la surface étant une courbe unicursale. On peut montrer de plus qu'une telle surface peut être représentée par les équations (8) (\textsc{Clebsch}, \emph{Math. Annalen}, 1870), mais c'est un point sur lequel je ne m'arrête pas.

Considérant donc la surface réglée représentée par les équations (8), nous allons voir que ses génératrices appartiennent à un complexe linéaire. Il nous faut, pour cela, chercher les six coordonnées $(\mathrm{L},\mathrm{M},\mathrm{N},\mathrm{X},\mathrm{Y},\mathrm{Z})$ d'une génératrice. Celle-ci passe par les deux poiuts\Sic{p418a}
\[
\left(\frac{\mathrm{A}_1}{\mathrm{A}},\frac{\mathrm{A}_2}{\mathrm{A}},\frac{\mathrm{A}_3}{\mathrm{A}}\right),\qquad \left(\frac{\mathrm{B}_1}{\mathrm{B}},\frac{\mathrm{B}_2}{\mathrm{B}},\frac{\mathrm{B}_3}{\mathrm{B}}\right)~:
\]
donc on peut prendre
\[
\mathrm{X}=\mathrm{AB}_1-\mathrm{A}_1\mathrm{B},\qquad \mathrm{Y}=\mathrm{AB}_2-\mathrm{A}_2\mathrm{B},\qquad \mathrm{Z}=\mathrm{AB}_3-\mathrm{A}_3\mathrm{B},
\]
et, en partant de
\[
\mathrm{L}=y\mathrm{Z}-z\mathrm{Y},\qquad \mathrm{M}=z\mathrm{X}-x\mathrm{Z},\qquad \mathrm{N}=x\mathrm{Y}-y\mathrm{X},
\]
on pourra prendre
\[
\mathrm{L}=\mathrm{A}_2\mathrm{B}_3-\mathrm{A}_3\mathrm{B}_2,\qquad \mathrm{M}=\mathrm{A}_3\mathrm{B}_1-\mathrm{A}_1\mathrm{B}_3,\qquad \mathrm{N}=\mathrm{A}_1\mathrm{B}_2-\mathrm{A}_2\mathrm{B}_1.
\]

\Folio{419}%
On voit donc que $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$, $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ sont des polynômes du \emph{quatrième} degré en $\mu$~; de là nous concluons de suite qu'on pourra déterminer six constantes $\alpha$, $\beta$, $\gamma$, $\delta$, $\varepsilon$, $\eta$ telles que l'identité
\[
\alpha \mathrm{L}+\beta \mathrm{M}+\gamma \mathrm{N}+\delta \mathrm{X}+\varepsilon \mathrm{Y}+\eta \mathrm{Z}=0,
\]
soit vérifiée. En écrivant cette identité, on obtient en effet cinq relations homogènes et linéaires entre $(\alpha,\beta,\ldots,\eta)$. Il y aura donc toujours un complexe, et, en général, un seul auquel appartiendront les génératrices de notre surface.

D'après ce qui a été expliqué plus haut, nous pourrons trouver sur cette surface une ligne asymptotique rencontrant chaque génératrice en deux points. Cette courbe est algébrique, et son degré est égal à la classe d'une section plane quelconque de la surface~; or cette section plane étant une courbe du quatrième degré unicursale est de sixième classe. Notre ligne asymptotique est donc une courbe gauche du sixième degré. Les autres lignes asymptotiques de la surface s'obtiendront par une seule quadrature~; en général, elles ne sont pas algébriques, et la discussion complète montre que leur recherche se ramène à une intégrale elliptique.

\ornament

\clearpage
\Unit{c15}
\Folio{420}%
\ChapHead{CHAPITRE XV.}{SURFACES APPLICABLES. --- REPRÉSENTATION CONFORME.\\CARTES GÉOGRAPHIQUES.}

\Unit{15.I}
\begin{headc}
\textbf{I. --- Expression du carré de l'élément d'arc sur une surface.}
\end{headc}

\Para{1.} Soit une surface définie par les trois équations
\[
x=f(u,v),\qquad y=\varphi(u,v),\qquad z=\psi(u,v).
\]

Le carré de la distance de deux points infiniment voisins correspondant aux valeurs $(u,v)$ et $(u+du,v+dv)$ des paramètres sera
\[
\begin{aligned}
ds^2&=dx^2+dy^2+dz^2\\
&=\left(\frac{\partial x}{\partial u}\,du+\frac{\partial x}{\partial v}\,dv\right)^2
+\left(\frac{\partial y}{\partial u}\,du+\frac{\partial y}{\partial v}\,dv\right)^2
+\left(\frac{\partial z}{\partial u}\,du+\frac{\partial z}{\partial v}\,dv\right)^2;
\end{aligned}
\]
on pourra l'écrire
\[
ds^2=\mathrm{E}\,du^2+2\mathrm{F}\,du\,dv+\mathrm{G}\,dv^2,
\]
en posant
\[
\begin{aligned}
\mathrm{E}&=\left(\frac{\partial x}{\partial u}\right)^2+\left(\frac{\partial y}{\partial u}\right)^2+\left(\frac{\partial z}{\partial u}\right)^2,\\
\mathrm{F}&=\frac{\partial x}{\partial u}\,\frac{\partial x}{\partial v}+\frac{\partial y}{\partial u}\,\frac{\partial y}{\partial v}+\frac{\partial z}{\partial u}\,\frac{\partial z}{\partial v},\\
\mathrm{G}&=\left(\frac{\partial x}{\partial v}\right)^2+\left(\frac{\partial y}{\partial v}\right)^2+\left(\frac{\partial z}{\partial v}\right)^2.
\end{aligned}
\]

La forme quadratique binaire en $du$ et $dv$
\[
\mathrm{E}\,du^2+2\mathrm{F}\,du\,dv+\mathrm{G}\,dv^2
\]
\Folio{421}%
joue, depuis Gauss, un rôle fondamental dans la théorie des surfaces; on a évidemment $\mathrm{F}^2-\mathrm{E}\mathrm{G}<0$.

On peut considérer sur la surface les deux familles de courbes
\[
u=\mathrm{const.}\qquad\text{et}\qquad v=\mathrm{const.}
\]

Par tout point $(u,v)$ passe, en général, une courbe de la première famille et une courbe de la seconde; l'angle $\theta$ de ces deux courbes est donné par la formule
\[
\cos\theta=
\frac{\dfrac{\partial x}{\partial u}\,\dfrac{\partial x}{\partial v}+\dfrac{\partial y}{\partial u}\,\dfrac{\partial y}{\partial v}+\dfrac{\partial z}{\partial u}\,\dfrac{\partial z}{\partial v}}
{\sqrt{\left(\dfrac{\partial x}{\partial u}\right)^2+\left(\dfrac{\partial y}{\partial u}\right)^2+\left(\dfrac{\partial z}{\partial u}\right)^2}
\sqrt{\left(\dfrac{\partial x}{\partial v}\right)^2+\left(\dfrac{\partial y}{\partial v}\right)^2+\left(\dfrac{\partial z}{\partial v}\right)^2}}
\]
et, par conséquent,
\[
\cos\theta=\frac{\mathrm{F}}{\sqrt{\mathrm{E}\mathrm{G}}}.
\]

En particulier, les lignes $u=\mathrm{const.}$ et $v=\mathrm{const.}$ seront orthogonales si $\mathrm{F}=0$.

\Para{2.} Considérons maintenant deux surfaces $s$ et $\mathrm{S}$; on suppose que les coordonnées d'un quelconque de leurs points sont exprimées à l'aide des deux mêmes paramètres $u$ et $v$. Une correspondance se trouve ainsi établie entre les points des deux surfaces. Cherchons à quelles conditions l'angle de deux lignes quelconques de la première surface sera égal à l'angle des deux lignes correspondantes de la seconde. Soient
\[
\tag{\textit{s}}
ds^2=e\,du^2+2f\,du\,dv+g\,dv^2,
\]
\[
\tag{S}
ds^2=\mathrm{E}\,du^2+2\mathrm{F}\,du\,dv+\mathrm{G}\,dv^2
\]
les carrés des éléments d'arcs sur l'une et l'autre surface.

Nous prenons sur $s$ un triangle $abc$ et son correspondant $\mathrm{ABC}$ sur $\mathrm{S}$ (\emph{fig.}~20). Ces deux triangles ont des angles égaux par hypothèse~: supposons-les infiniment petits. Les deux triangles \emph{rectilignes} $abc$ et $\mathrm{ABC}$ auront leurs angles égaux à des infiniment petits près. Pour fixer les idées, supposons que le côté $bc$ et, par suite, son correspondant $\mathrm{BC}$ soient seuls mobiles, se rapprochant indéfiniment de $a$ et de $\mathrm{A}$; on aura
\[
\lim\frac{ac}{\mathrm{AC}}=\lim\frac{ab}{\mathrm{AB}};
\]
\Folio{422}%
en d'autres termes, le quotient
\[
\frac{e\,du^2+2f\,du\,dv+g\,dv^2}{\mathrm{E}\,du^2+2\mathrm{F}\,du\,dv+\mathrm{G}\,dv^2}
\]
ne dépendra pas de $du$ et $dv$, ce qui entraîne les relations
\[
\frac{e}{\mathrm{E}}=\frac{f}{\mathrm{F}}=\frac{g}{\mathrm{G}}.
\]

Réciproquement, quand cette condition est remplie, les angles
\begin{center}
{\small Fig. 20.}\par\nobreak\vspace{0.15em}
\begin{tikzpicture}[x=0.11mm,y=-0.11mm,line width=0.45pt,line cap=round,line join=round]
\draw (28,333) .. controls (50,332) and (70,332) .. (94,334)
    .. controls (179,346) and (248,382) .. (306,429)
    .. controls (327,447) and (343,463) .. (360,481);
\draw (45,388) .. controls (59,369) and (77,351) .. (94,334)
    .. controls (153,278) and (223,227) .. (300,192)
    .. controls (323,182) and (347,173) .. (370,166);
\draw (270,126) .. controls (281,147) and (291,170) .. (300,192)
    .. controls (330,275) and (328,363) .. (306,429)
    .. controls (296,456) and (286,478) .. (275,495);
\node[inner sep=0pt] at (83,319) {$a$};
\node[inner sep=0pt] at (321,421) {$b$};
\node[inner sep=0pt] at (316,197) {$c$};
\draw (492,350) .. controls (515,348) and (535,348) .. (555,350)
    .. controls (650,354) and (755,396) .. (833,462)
    .. controls (852,478) and (866,492) .. (883,512);
\draw (517,399) .. controls (529,381) and (542,364) .. (555,350)
    .. controls (637,264) and (734,203) .. (823,162)
    .. controls (845,152) and (865,144) .. (886,137);
\draw (798,98) .. controls (807,119) and (816,141) .. (823,162)
    .. controls (859,263) and (861,375) .. (833,462)
    .. controls (825,485) and (816,507) .. (805,527);
\node[inner sep=0pt] at (546,333) {$\mathrm{A}$};
\node[inner sep=0pt] at (850,456) {$\mathrm{B}$};
\node[inner sep=0pt] at (841,169) {$\mathrm{C}$};
\end{tikzpicture}
\end{center}
sont bien conservés. Reprenons, en effet, les deux triangles rectilignes $abc$ et $\mathrm{ABC}$; on aura
\[
\begin{aligned}
\overline{bc}^{\,2}&=\overline{ab}^{\,2}+\overline{ac}^{\,2}-2\overline{ab}\,\cdot\,\overline{ac}\cos\bigl(\widehat{bac}\bigr).\\
\overline{\mathrm{BC}}^{\,2}&=\overline{\mathrm{AB}}^{\,2}+\overline{\mathrm{AC}}^{\,2}-2\overline{\mathrm{AB}}\,\cdot\,\overline{\mathrm{AC}}\cos\bigl(\widehat{\mathrm{BAC}}\bigr).
\end{aligned}
\]

Or, puisque, d'après les hypothèses,
\[
\lim\frac{ac}{\mathrm{AC}}=\lim\frac{ab}{\mathrm{AB}}=\lim\frac{bc}{\mathrm{BC}},
\]
il en résulte que
\[
\lim\widehat{bac}=\lim\widehat{\mathrm{BAC}},
\]
c'est-à-dire que les courbes correspondantes se coupent en $a$ et $\mathrm{A}$ sous le même angle.

\Para{3.} Un cas très remarquable est celui où
\[
\mathrm{E}=e,\qquad \mathrm{F}=f,\qquad \mathrm{G}=g.
\]

Alors les distances sont aussi conservées sur les deux surfaces.
\Folio{423}%
On dit qu'\emph{elles sont applicables l'une sur l'autre}. Par suite, deux surfaces applicables l'une sur l'autre sont deux surfaces entre les points desquelles on peut établir une correspondance telle que deux arcs correspondants quelconques aient même longueur.

Prenons quelques cas particuliers. Supposons que $ds^2$ ait la forme
\[
\tag{1}
ds^2=\mathrm{E}\,du^2+\mathrm{G}\,dv^2,
\]
$\mathrm{E}$ et $\mathrm{G}$ ne dépendant que de $u$. Nous allons montrer que, dans ce cas, la surface est applicable sur une surface de révolution convenablement choisie. En prenant pour axe des $z$ l'axe d'une surface de révolution, ses points ont pour coordonnées
\[
\begin{aligned}
x&=\rho\cos\theta,\\
y&=\rho\sin\theta,\\
z&=\varphi(\rho).
\end{aligned}
\]

Pour une telle surface, on a
\[
\tag{2}
ds^2=dx^2+dy^2+dz^2=[1+\varphi'^2(\rho)]\,d\rho^2+\rho^2\,d\theta^2.
\]

Il est toujours possible de choisir $\varphi(\rho)$ de telle sorte que les surfaces correspondant aux éléments (1) et (2) soient applicables l'une sur l'autre.

Posons
\[
v=\theta\qquad\text{et}\qquad \mathrm{G}(u)=\rho^2.
\]

Cette dernière relation définit $u$ en fonction de $\rho$ et, par suite, $\mathrm{E}(u)\,du^2$ prend la forme $\psi(\rho)\,d\rho^2$. Pour identifier (1) et (2), il n'y a qu'à déterminer $\varphi(\rho)$ par la relation
\[
1+\varphi'^2(\rho)=\psi(\rho)\qquad\text{ou}\qquad
\varphi(\rho)=\int\sqrt{\psi(\rho)-1}\,d\rho.
\]

La surface correspondant à (1) est donc applicable sur une surface de révolution.

Comme cas particulier, supposons que la surface donnée soit un hélicoïde gauche à plan directeur, c'est-à-dire la surface réglée lieu des normales menées à un cylindre de révolution en tous les points d'une hélice tracée sur ce cylindre. On aura, pour cette
\Folio{424}%
surface,
\[
x=u\cos v,\qquad y=u\sin v,\qquad z=av,
\]
$a$ étant une constante. Donc
\[
ds^2=du^2+(a^2+u^2)\,dv^2.
\]

Nous sommes donc bien dans le cas étudié plus haut. Posons, conformément à ce qui précède,
\[
v=\theta,\qquad a^2+u^2=\rho^2,
\]
il vient
\[
ds^2=\frac{\rho^2}{\rho^2-a^2}\,d\rho^2+\rho^2\,d\theta^2.
\]

La fonction $\varphi(\rho)$ sera déterminée par l'équation
\[
1+\varphi'^2(\rho)=\frac{\rho^2}{\rho^2-a^2};
\]
donc
\[
\varphi(\rho)=a\log\left[\frac{\rho}{a}+\sqrt{\left(\frac{\rho}{a}\right)^2-1}\right],
\]
ou
\[
\frac{\rho}{a}+\sqrt{\left(\frac{\rho}{a}\right)^2-1}=e^{\frac{\varphi(\rho)}{a}},
\]
équation d'où l'on conclut
\[
\rho=\frac{a}{2}\left(e^{\frac{\varphi(\rho)}{a}}+e^{-\frac{\varphi(\rho)}{a}}\right)
=\frac{a}{2}\left(e^{\frac{z}{a}}+e^{-\frac{z}{a}}\right)
\qquad\bigl[\text{puisque }z=\varphi(\rho)\bigr].
\]

La méridienne de la surface de révolution sera donc une chaînette tournant autour de sa base. Nous avons ainsi cette élégante proposition, qui n'est d'ailleurs qu'un cas particulier d'un théorème plus général dû à Bour\footnote{\emph{Voir} le \emph{Traité de Calcul différentiel} de M.~Bertrand.}~:

L'hélicoïde gauche à plan directeur est applicable sur la surface de révolution engendrée par une chaînette tournant autour de sa base.

\Para{4.} Une classe très intéressante de surfaces est formée de surfaces
\Folio{425}%
applicables sur un plan. Nous allons montrer que ces surfaces sont développables, en suivant la méthode donnée par M.~O.~Bonnet. Prenons, comme paramètres, les deux coordonnées rectangulaires $\alpha$ et $\beta$ dans le plan sur lequel est applicable la surface. Les coordonnées $x$, $y$, $z$ d'un point quelconque de la surface sont des fonctions de $\alpha$ et $\beta$, et l'on a
\[
dx^2+dy^2+dz^2=d\alpha^2+d\beta^2,
\]
ce qui entraîne les trois identités
\[
\begin{aligned}
\left(\frac{\partial x}{\partial\alpha}\right)^2+\left(\frac{\partial y}{\partial\alpha}\right)^2+\left(\frac{\partial z}{\partial\alpha}\right)^2&=1,\\
\left(\frac{\partial x}{\partial\beta}\right)^2+\left(\frac{\partial y}{\partial\beta}\right)^2+\left(\frac{\partial z}{\partial\beta}\right)^2&=1,\\
\frac{\partial x}{\partial\alpha}\,\frac{\partial x}{\partial\beta}+\frac{\partial y}{\partial\alpha}\,\frac{\partial y}{\partial\beta}+\frac{\partial z}{\partial\alpha}\,\frac{\partial z}{\partial\beta}&=0.
\end{aligned}
\]

Or, en différentiant ces trois identités successivement par rapport à $\alpha$ et à $\beta$, la comparaison des équations obtenues donne de suite
\[
\begin{aligned}
\frac{\dfrac{\partial^2 x}{\partial\alpha^2}}{\dfrac{\partial^2 x}{\partial\alpha\,\partial\beta}}
&=\frac{\dfrac{\partial^2 y}{\partial\alpha^2}}{\dfrac{\partial^2 y}{\partial\alpha\,\partial\beta}}
=\frac{\dfrac{\partial^2 z}{\partial\alpha^2}}{\dfrac{\partial^2 z}{\partial\alpha\,\partial\beta}},\\[0.8em]
\frac{\dfrac{\partial^2 x}{\partial\beta^2}}{\dfrac{\partial^2 x}{\partial\alpha\,\partial\beta}}
&=\frac{\dfrac{\partial^2 y}{\partial\beta^2}}{\dfrac{\partial^2 y}{\partial\alpha\,\partial\beta}}
=\frac{\dfrac{\partial^2 z}{\partial\beta^2}}{\dfrac{\partial^2 z}{\partial\alpha\,\partial\beta}}.
\end{aligned}
\]

Des deux premières égalités, on conclut que les trois fonctions de $\alpha$ et $\beta$
\[
\frac{\partial x}{\partial\alpha},\qquad\frac{\partial y}{\partial\alpha},\qquad\frac{\partial z}{\partial\alpha}
\]
sont fonctions de l'une d'entre elles; de même, en vertu des secondes égalités,
\[
\frac{\partial x}{\partial\beta},\qquad\frac{\partial y}{\partial\beta},\qquad\frac{\partial z}{\partial\beta}
\]
sont aussi fonctions de l'une d'elles. Par suite, en vertu de la relation
\[
\frac{\partial x}{\partial\alpha}\,\frac{\partial x}{\partial\beta}+\frac{\partial y}{\partial\alpha}\,\frac{\partial y}{\partial\beta}+\frac{\partial z}{\partial\alpha}\,\frac{\partial z}{\partial\beta}=0,
\]
\Folio{426}%
ces \emph{six} dérivées partielles sont fonctions d'un même paramètre. Or on a
\[
\begin{aligned}
\frac{\partial z}{\partial\alpha}&=p\,\frac{\partial x}{\partial\alpha}+q\,\frac{\partial y}{\partial\alpha},\\
\frac{\partial z}{\partial\beta}&=p\,\frac{\partial x}{\partial\beta}+q\,\frac{\partial y}{\partial\beta},
\end{aligned}
\]
$p$ et $q$ étant, comme d'habitude, les dérivées partielles de $z$ par rapport à $x$ et à $y$. Il en résulte que $p$ et $q$ sont fonctions d'un même paramètre, c'est-à-dire que $p$ est fonction de $q$. \emph{La surface est donc développable.}

\Para{5.} Démontrons que, réciproquement, toute surface développable est applicable sur un plan. Nous considérons la surface développable comme le lieu des tangentes à une courbe gauche; $x$, $y$, $z$ désignant un point arbitraire $\mathrm{P}$ de cette courbe gauche, et $x_1$, $y_1$, $z_1$ les coordonnées d'un point quelconque $\mathrm{P}_1$ de la génératrice tangente au point $\mathrm{P}$ à la courbe, on a
\[
\begin{aligned}
x_1&=x+l\alpha,\\
y_1&=y+l\beta,\\
z_1&=z+l\gamma.
\end{aligned}
\]

$l$ représente évidemment la distance $\mathrm{PP}_1$, et nous regardons $x$, $y$, $z$, ainsi que les trois cosinus $\alpha$, $\beta$, $\gamma$, comme fonctions de l'arc $s$ de l'arête de rebroussement. On a, pour le carré $ds_1^2$ d'un arc de la surface,
\[
ds_1^2=dx_1^2+dy_1^2+dz_1^2,
\]
et, en se rappelant que
\[
\frac{1}{\mathrm{R}^2}=\frac{d\alpha^2+d\beta^2+d\gamma^2}{ds^2},
\]
nous avons
\[
ds_1^2=(ds+dl)^2+l^2\,\frac{ds^2}{\mathrm{R}^2}.
\]

Le rayon de courbure $\mathrm{R}$ est une fonction de $s$. Il faut montrer que $ds_1^2$ peut se mettre sous la forme du carré de l'élément d'arc
\Folio{427}%
dans un plan. Écrivons, à cet effet,
\[
ds_1^2=\left(ds+dl+i\,\frac{l\,ds}{\mathrm{R}}\right)\left(ds+dl-i\,\frac{l\,ds}{\mathrm{R}}\right),
\]
où $i$ est le symbole ordinaire des imaginaires.

Aucun de ces deux facteurs n'est une différentielle totale exacte par rapport à $s$ et $l$. Mais
\[
e^{i\int\frac{ds}{\mathrm{R}}}\left(ds+dl+i\,\frac{l\,ds}{\mathrm{R}}\right)
\]
est la différentielle totale de
\[
le^{i\int\frac{ds}{\mathrm{R}}}+\int e^{i\int\frac{ds}{\mathrm{R}}}\,ds.
\]

Désignons cette fonction de $l$ et de $s$ par $\mathrm{A}+i\mathrm{B}$, $\mathrm{A}$ et $\mathrm{B}$ étant des fonctions réelles de $l$ et $s$. On aura
\[
\begin{aligned}
d\mathrm{A}+i\,d\mathrm{B}&=e^{i\int\frac{ds}{\mathrm{R}}}\left(ds+dl+i\,\frac{l\,ds}{\mathrm{R}}\right),\\
d\mathrm{A}-i\,d\mathrm{B}&=e^{-i\int\frac{ds}{\mathrm{R}}}\left(ds+dl-i\,\frac{l\,ds}{\mathrm{R}}\right)
\end{aligned}
\]
et, par conséquent,
\[
ds_1^2=d\mathrm{A}^2+d\mathrm{B}^2,
\]
ce qui démontre bien que \emph{la surface est applicable sur un plan}.

Le développement du calcul va nous conduire à un résultat intéressant. Posons
\[
\int_0^s\frac{ds}{\mathrm{R}}=\sigma,
\]
on aura alors pour $\mathrm{A}$ et $\mathrm{B}$
\[
\begin{aligned}
\mathrm{A}&=l\cos\sigma+\int_0^s\cos\sigma\,ds,\\
\mathrm{B}&=l\sin\sigma+\int_0^s\sin\sigma\,ds.
\end{aligned}
\]

$\mathrm{A}$ et $\mathrm{B}$ représentent les coordonnées rectangulaires dans le plan sur lequel on applique la surface, et les formules précédentes résolvent complètement le problème de l'application de la surface
\Folio{428}%
sur le plan. Or considérons la courbe $\mathrm{C}_1$ obtenue en faisant $l=0$; elle correspond à l'arête de rebroussement $\mathrm{C}$ de la surface développable. Cette courbe $\mathrm{C}_1$ est donnée par les équations
\[
\begin{aligned}
\mathrm{A}_1&=\int_0^s\cos\sigma\,ds,\\
\mathrm{B}_1&=\int_0^s\sin\sigma\,ds.
\end{aligned}
\]

L'arc élémentaire $ds_1$ de $\mathrm{C}_1$ est égal à l'arc $ds$ de $\mathrm{C}$, puisque
\[
ds_1^2=d\mathrm{A}_1^2+d\mathrm{B}_1^2=ds^2.
\]

Nous avons déjà rencontré ces expressions de $\mathrm{A}_1$ et $\mathrm{B}_1$, lorsque nous avons calculé les coordonnées des points d'une courbe plane dont le rayon de courbure est donné en fonction de l'arc (Chap.~XII, §~11).

Nous en pouvons conclure que les rayons de courbure de la courbe plane $\mathrm{C}_1$ et de la courbe gauche $\mathrm{C}$ aux points correspondants sont les mêmes. Ainsi, quand on applique une surface développable sur un plan, son arête de rebroussement se transforme en une courbe plane et les rayons de courbure sont conservés.

Enfin, comme on a
\[
\cos\sigma=\frac{d\mathrm{A}_1}{ds_1},\qquad
\sin\sigma=\frac{d\mathrm{B}_1}{ds_1},
\]
les génératrices de la surface deviennent les tangentes à la courbe $\mathrm{C}_1$ dans le plan. Ces divers résultats sont à peu près évidents géométriquement.

\Para{6.} Étant donnée la forme quadratique
\[
ds^2=\mathrm{E}\,du^2+2\mathrm{F}\,du\,dv+\mathrm{G}\,dv^2,
\]
où $\mathrm{E}$, $\mathrm{F}$, $\mathrm{G}$ sont des fonctions de $u$ et $v$, proposons-nous de reconnaître si elle correspond à une surface développable, c'est-à-dire si elle peut être ramenée à la forme
\[
d\mathrm{X}^2+d\mathrm{Y}^2.
\]

En décomposant $ds^2$ en un produit de deux facteurs, qui seront d'ailleurs nécessairement imaginaires conjugués, on peut
\Folio{429}%
écrire
\[
ds^2=(a\,du+b\,dv)(a'\,du+b'\,dv)=(d\mathrm{X}+i\,d\mathrm{Y})(d\mathrm{X}-i\,d\mathrm{Y}).
\]

Il devra donc exister un facteur $\mu$, fonction de $u$ et $v$, tel que
\[
\mu(a\,du+b\,dv)\qquad\text{et}\qquad \frac{1}{\mu}(a'\,du+b'\,dv)
\]
soient des différentielles totales exactes. Posons $\mu=e^f$; les équations
\[
\begin{aligned}
\frac{\partial(\mu a)}{\partial v}&=\frac{\partial(\mu b)}{\partial u},\\
\frac{\partial\left(\dfrac{1}{\mu}a'\right)}{\partial v}&=\frac{\partial\left(\dfrac{1}{\mu}b'\right)}{\partial u},
\end{aligned}
\]
deviennent
\[
\begin{aligned}
a\,\frac{\partial f}{\partial v}-b\,\frac{\partial f}{\partial u}&=\frac{\partial b}{\partial u}-\frac{\partial a}{\partial v},\\
a'\,\frac{\partial f}{\partial v}-b'\,\frac{\partial f}{\partial u}&=\frac{\partial a'}{\partial v}-\frac{\partial b'}{\partial u}.
\end{aligned}
\]

Elles donnent les expressions de
\[
\frac{\partial f}{\partial u}\qquad\text{et}\qquad\frac{\partial f}{\partial v}
\]
en fonctions connues de $u$ et $v$~: soit $\dfrac{\partial f}{\partial u}=\mathrm{P}$, $\dfrac{\partial f}{\partial v}=\mathrm{Q}$. Nous n'aurons plus qu'à vérifier si $\dfrac{\partial\mathrm{P}}{\partial v}=\dfrac{\partial\mathrm{Q}}{\partial u}$.

\Unit{15.II}
\begin{headc}
\textbf{II. --- Représentation conforme d'un plan sur un plan.}
\end{headc}

\Para{7.} Considérons deux plans rapportés aux coordonnées rectangulaires $(x,y)$ et $(\mathrm{X},\mathrm{Y})$; on établit une correspondance entre les points de ces plans, soit
\[
\begin{aligned}
\mathrm{X}&=\mathrm{P}(x,y),\\
\mathrm{Y}&=\mathrm{Q}(x,y).
\end{aligned}
\]

D'après ce qui a été vu au §~2, la condition nécessaire et suffisante pour que cette transformation \emph{conserve les angles} est que
\[
d\mathrm{X}^2+d\mathrm{Y}^2=\lambda(dx^2+dy^2),
\]
\Folio{430}%
$\lambda$ étant indépendant des différentielles, c'est-à-dire ne dépendant que de $x$ et $y$.

Écrivons plus explicitement cette condition; elle revient aux deux relations
\[
\left(\frac{\partial\mathrm{P}}{\partial x}\right)^2+\left(\frac{\partial\mathrm{Q}}{\partial x}\right)^2
=\left(\frac{\partial\mathrm{P}}{\partial y}\right)^2+\left(\frac{\partial\mathrm{Q}}{\partial y}\right)^2,
\]
\[
\frac{\partial\mathrm{P}}{\partial x}\,\frac{\partial\mathrm{P}}{\partial y}+\frac{\partial\mathrm{Q}}{\partial x}\,\frac{\partial\mathrm{Q}}{\partial y}=0.
\]

Telles sont les deux équations que doivent vérifier les fonctions $\mathrm{P}$ et $\mathrm{Q}$. On peut les simplifier, car la seconde donne
\[
\frac{\dfrac{\partial\mathrm{P}}{\partial x}}{\dfrac{\partial\mathrm{Q}}{\partial y}}
=\frac{\dfrac{\partial\mathrm{Q}}{\partial x}}{-\dfrac{\partial\mathrm{P}}{\partial y}};
\]
la valeur commune de ces rapports est
\[
\pm\frac{\sqrt{\left(\dfrac{\partial\mathrm{P}}{\partial x}\right)^2+\left(\dfrac{\partial\mathrm{Q}}{\partial x}\right)^2}}
{\sqrt{\left(\dfrac{\partial\mathrm{P}}{\partial y}\right)^2+\left(\dfrac{\partial\mathrm{Q}}{\partial y}\right)^2}},
\]
et est égale, en vertu de la première équation, à $\pm1$.

On a donc, soit
\[
\frac{\partial\mathrm{P}}{\partial x}=\frac{\partial\mathrm{Q}}{\partial y},\qquad
\frac{\partial\mathrm{P}}{\partial y}=-\frac{\partial\mathrm{Q}}{\partial x},
\]
soit
\[
\frac{\partial\mathrm{P}}{\partial x}=-\frac{\partial\mathrm{Q}}{\partial y},\qquad
\frac{\partial\mathrm{P}}{\partial y}=+\frac{\partial\mathrm{Q}}{\partial x},
\]
et, pour passer du second système au premier, il suffit de changer $\mathrm{Q}$ en $-\mathrm{Q}$. Nous pouvons donc nous borner au premier système
\[
\begin{aligned}
\frac{\partial\mathrm{P}}{\partial x}&=\frac{\partial\mathrm{Q}}{\partial y},\\
\frac{\partial\mathrm{P}}{\partial y}&=-\frac{\partial\mathrm{Q}}{\partial x}.
\end{aligned}
\]

Nous retrouverons bientôt ce système qui joue, en Analyse, un rôle considérable. Si $\mathrm{P}$ et $\mathrm{Q}$ satisfont à ces deux relations, la transformation
\[
\mathrm{X}=\mathrm{P}(x,y),\qquad\mathrm{Y}=\mathrm{Q}(x,y)
\]
\Folio{431}%
conserve les angles; on donne souvent le nom de \emph{représentation conforme} d'un plan sur un plan aux transformations du type précédent.

Nous avons laissé de côté le second système que nous avions rencontré. Géométriquement, on passe du second système au premier, en prenant la symétrique de la figure transformée par rapport à l'axe $\mathrm{OX}$.

\Para{8.} La remarque suivante nous sera, plus tard, très utile. Soit une fonction $\mathrm{V}(x,y)$, satisfaisant à l'équation
\[
\frac{\partial^2\mathrm{V}}{\partial x^2}+\frac{\partial^2\mathrm{V}}{\partial y^2}=0.
\]

On fait la transformation conforme
\[
x=\mathrm{P}(\mathrm{X},\mathrm{Y}),\qquad y=\mathrm{Q}(\mathrm{X},\mathrm{Y}),
\]
$\mathrm{V}$ devient une fonction de $\mathrm{X}$ et $\mathrm{Y}$; \emph{elle satisfait à l'équation}
\[
\frac{\partial^2\mathrm{V}}{\partial\mathrm{X}^2}+\frac{\partial^2\mathrm{V}}{\partial\mathrm{Y}^2}=0.
\]

Pour s'en assurer, il suffit de vérifier la relation
\[
\frac{\partial^2\mathrm{V}}{\partial\mathrm{X}^2}+\frac{\partial^2\mathrm{V}}{\partial\mathrm{Y}^2}
=\left[\left(\frac{\partial\mathrm{P}}{\partial\mathrm{X}}\right)^2+\left(\frac{\partial\mathrm{P}}{\partial\mathrm{Y}}\right)^2\right]
\left(\frac{\partial^2\mathrm{V}}{\partial x^2}+\frac{\partial^2\mathrm{V}}{\partial y^2}\right),
\]
en calculant, d'après les règles élémentaires, les dérivées d'une fonction composée. On vérifiera aussi que
\[
\left(\frac{\partial\mathrm{V}}{\partial\mathrm{X}}\right)^2+\left(\frac{\partial\mathrm{V}}{\partial\mathrm{Y}}\right)^2
=\left[\left(\frac{\partial\mathrm{P}}{\partial\mathrm{X}}\right)^2+\left(\frac{\partial\mathrm{P}}{\partial\mathrm{Y}}\right)^2\right]
\left[\left(\frac{\partial\mathrm{V}}{\partial x}\right)^2+\left(\frac{\partial\mathrm{V}}{\partial y}\right)^2\right].
\]

\Para{9.} Un exemple intéressant de transformation conservant les angles nous sera donné par la considération du système d'ellipses et d'hyperboles homofocales
\[
\frac{x^2}{\lambda^2}+\frac{y^2}{\lambda^2-c^2}=1.
\]

Si $\lambda^2>c^2$, on a une ellipse, et si $\lambda^2<c^2$ une hyperbole. Faisons
\Folio{432}%
$c=1$, et considérons les courbes
\[
\begin{array}{llrl}
\displaystyle\frac{x^2}{\lambda^2}+\frac{y^2}{\lambda^2-1}=1&
\quad\text{avec}&\lambda^2>1\quad&\text{(ellipses)},\\\noalign{\vskip 5pt}
\displaystyle\frac{x^2}{\mu^2}+\frac{y^2}{\mu^2-1}=1&
& (0<\mu^2<1)\quad&\text{(hyperboles)}.
\end{array}
\]

Si l'on suppose que $x$ et $y$ sont positifs, à toute valeur de $\lambda^2$ et $\mu^2$ correspond un point $(x,y)$. On a d'ailleurs, en résolvant,
\[
\begin{aligned}
x^2&=\lambda^2\mu^2,\\
y^2&=(\lambda^2-1)(1-\mu^2),
\end{aligned}
\]
et de là résulte
\[
dx^2+dy^2=4(\lambda^2-\mu^2)\Sic{p432a}\left(\frac{d\lambda^2}{\lambda^2-1}+\frac{d\mu^2}{1-\mu^2}\right).
\]

Or, si l'on pose
\[
\frac{d\lambda}{\sqrt{\lambda^2-1}}=d\alpha,\qquad
\frac{d\mu}{\sqrt{1-\mu^2}}=d\beta,
\]
on aura
\[
dx^2+dy^2=m(d\alpha^2+d\beta^2);
\]
donc la correspondance entre $(x,y)$ et $(\alpha,\beta)$ conserve les angles. On a, d'ailleurs,
\[
\begin{aligned}
\alpha&=\log\left(\lambda+\sqrt{\lambda^2-1}\right),\\
\beta&=\operatorname{arc\,sin}\mu,
\end{aligned}
\]
et, par conséquent, en remplaçant $\lambda$ et $\mu$ par leurs valeurs en $\alpha$ et $\beta$,
\[
\tag{3}
\left\{
\begin{aligned}
x&=\tfrac{1}{2}(e^\alpha+e^{-\alpha})\sin\beta,\\
y&=\tfrac{1}{2}(e^\alpha-e^{-\alpha})\cos\beta.
\end{aligned}
\right.
\]

On vérifiera que cette transformation rentre dans le second type.

Quand le point $(\alpha,\beta)$ décrit dans son plan une parallèle à un des axes, le point $(x,y)$ décrit une ellipse ou une hyperbole; toutes ces ellipses et hyperboles sont homofocales. Nous allons en déduire facilement une propriété remarquable de ce système, mais commençons par définir ce que Lamé entend par courbes isothermes.

\Folio{433}%
\Para{10.} On démontre, dans la Théorie mathématique de la chaleur, que, si les points d'un plan sont en équilibre de température, c'est-à-dire si la température $\mathrm{V}$ en chaque point est simplement fonction des coordonnées $x$ et $y$ de ce point, et non du temps, cette fonction $\mathrm{V}(x,y)$ satisfait à l'équation
\[
\tag{4}
\frac{\partial^2\mathrm{V}}{\partial x^2}+\frac{\partial^2\mathrm{V}}{\partial y^2}=0.
\]

Pour un certain état d'équilibre de température, une famille de courbes
\[
\varphi(x,y)=\mathrm{const.}
\]
est dite \emph{isotherme}, si pour tous les points de chacune de ces courbes la température est la même; celle-ci variera d'ailleurs d'une courbe à l'autre. Pour que les courbes $\varphi=\mathrm{C}$ soient isothermes, il faut et il suffit qu'il existe une fonction de $\varphi$ satisfaisant à l'équation (4), puisque $\mathrm{V}(x,y)$ doit être une fonction de $\varphi$. Cherchons la condition pour qu'il en soit ainsi; soit
\[
\mathrm{V}=\mathrm{V}(\varphi).
\]

En substituant dans l'équation (4), on a
\[
\frac{d^2\mathrm{V}}{d\varphi^2}
\left[\left(\frac{\partial\varphi}{\partial x}\right)^2+\left(\frac{\partial\varphi}{\partial y}\right)^2\right]
+\frac{d\mathrm{V}}{d\varphi}
\left(\frac{\partial^2\varphi}{\partial x^2}+\frac{\partial^2\varphi}{\partial y^2}\right)=0,
\]
ce que nous écrirons
\[
\frac{\dfrac{d^2\mathrm{V}}{\partial\varphi^2}}{\dfrac{d\mathrm{V}}{\partial\varphi}}\Sic{p433a}
=-\frac{\dfrac{\partial^2\varphi}{\partial x^2}+\dfrac{\partial^2\varphi}{\partial y^2}}
{\left(\dfrac{\partial\varphi}{\partial x}\right)^2+\left(\dfrac{\partial\varphi}{\partial y}\right)^2}.
\]

Le premier membre ne dépend que de $\varphi$; il doit en être de même du second. Or $\varphi$ étant donné, on peut former ce second membre; la condition nécessaire pour que la famille $\varphi=\mathrm{C}$ soit isotherme est que ce second membre se réduise à une fonction de $\varphi$. Cette condition est aussi suffisante, car, si elle est remplie, la relation précédente permet de trouver la fonction $\mathrm{V}(\varphi)$ par une quadrature.

Montrons qu'\emph{une transformation conservant les angles transforme
\Folio{434}%
une famille de courbes isothermes en une autre famille de courbes isothermes.}

Ainsi nous effectuons sur $x$ et $y$ une transformation de la nature de celles que nous avons considérées plus haut
\[
\begin{aligned}
x&=\mathrm{P}(\mathrm{X},\mathrm{Y}),\\
y&=\mathrm{Q}(\mathrm{X},\mathrm{Y});
\end{aligned}
\]
on a une famille de courbes isothermes
\[
\varphi(x,y)=\mathrm{C};
\]
elle se transforme en la famille
\[
\Phi(\mathrm{X},\mathrm{Y})=\mathrm{C}:
\]
il faut montrer que la famille $\Phi=\mathrm{C}$ est aussi isotherme.

Nous avons vu en effet (§~8) que
\[
\frac{\partial^2\Phi}{\partial\mathrm{X}^2}+\frac{\partial^2\Phi}{\partial\mathrm{Y}^2}
=\left[\left(\frac{\partial\mathrm{P}}{\partial\mathrm{X}}\right)^2+\left(\frac{\partial\mathrm{P}}{\partial\mathrm{Y}}\right)^2\right]
\left(\frac{\partial^2\varphi}{\partial x^2}+\frac{\partial^2\varphi}{\partial y^2}\right),
\]
et que
\[
\left(\frac{\partial\Phi}{\partial\mathrm{X}}\right)^2+\left(\frac{\partial\Phi}{\partial\mathrm{Y}}\right)^2
=\left[\left(\frac{\partial\mathrm{P}}{\partial\mathrm{X}}\right)^2+\left(\frac{\partial\mathrm{P}}{\partial\mathrm{Y}}\right)^2\right]
\left[\left(\frac{\partial\varphi}{\partial x}\right)^2+\left(\frac{\partial\varphi}{\partial y}\right)^2\right];
\]
par suite, en divisant
\[
\frac{\dfrac{\partial^2\Phi}{\partial\mathrm{X}^2}+\dfrac{\partial^2\Phi}{\partial\mathrm{Y}^2}}
{\left(\dfrac{\partial\Phi}{\partial\mathrm{X}}\right)^2+\left(\dfrac{\partial\Phi}{\partial\mathrm{Y}}\right)^2}
=\frac{\dfrac{\partial^2\varphi}{\partial x^2}+\dfrac{\partial^2\varphi}{\partial y^2}}
{\left(\dfrac{\partial\varphi}{\partial x}\right)^2+\left(\dfrac{\partial\varphi}{\partial y}\right)^2}.
\]

Si donc le second membre est une fonction de $\varphi$, nous sommes assuré que le premier sera une fonction de $\varphi$ et, par conséquent, de $\Phi$. Les courbes $\Phi=\mathrm{C}$ sont donc isothermes.

\Para{11.} Revenons aux ellipses et aux hyperboles homofocales étudiées au §~9. La transformation (3) qui transforme\Sic{p434a} les angles transforme ces ellipses et ces hyperboles en deux systèmes de droites
\[
\alpha=\mathrm{const.},\qquad\beta=\mathrm{const.}
\]

\Folio{435}%
Or ces systèmes de droites forment évidemment des systèmes isothermes. Nous avons donc, par suite, ce théorème de Lamé~:

\emph{Les ellipses et les hyperboles homofocales forment un système de courbes orthogonales et isothermes.}

\Unit{15.III}
\begin{headc}
\textbf{III. --- Quelques exemples de représentation conforme.\\ Sur les substitutions linéaires.}
\end{headc}

\Para{12.} La théorie des fonctions d'une variable complexe nous donnera des systèmes de fonctions $\mathrm{P}(x,y)$ et $\mathrm{Q}(x,y)$ permettant de réaliser une représentation conforme. Sans anticiper sur des généralités qui auront leur place au commencement du Tome II, bornons-nous à prendre une fraction rationnelle de $z$, $\mathrm{F}(z)$, les coefficients dans cette fonction rationnelle étant des quantités réelles ou imaginaires. Posant alors
\[
z=x+iy\qquad (i=\sqrt{-1});
\]
nous pouvons mettre $\mathrm{F}(z)$ sous la forme
\[
\mathrm{P}(x,y)+i\mathrm{Q}(x,y),
\]
$\mathrm{P}$ et $\mathrm{Q}$ étant des fonctions rationnelles réelles de $x$ et $y$. Or, en dérivant successivement les deux membres de l'identité
\[
\mathrm{F}(z)=\mathrm{P}(x,y)+i\mathrm{Q}(x,y)
\]
par rapport à $x$ et à $y$, on a
\[
\begin{aligned}
\mathrm{F}'(z)&=\frac{\partial \mathrm{P}}{\partial x}+i\frac{\partial \mathrm{Q}}{\partial x},\\
i\mathrm{F}'(z)&=\frac{\partial \mathrm{P}}{\partial y}+i\frac{\partial \mathrm{Q}}{\partial y}.
\end{aligned}
\]
On conclut de là
\[
i\left(\frac{\partial \mathrm{P}}{\partial x}+i\frac{\partial \mathrm{Q}}{\partial x}\right)=\frac{\partial \mathrm{P}}{\partial y}+i\frac{\partial \mathrm{Q}}{\partial y}
\]
et, par suite,
\[
\begin{aligned}
\frac{\partial \mathrm{P}}{\partial x}&=\frac{\partial \mathrm{Q}}{\partial y},\\
\frac{\partial \mathrm{P}}{\partial y}&=-\frac{\partial \mathrm{Q}}{\partial x}.
\end{aligned}
\]
La transformation
\[
\mathrm{X}=\mathrm{P}(x,y),\qquad \mathrm{Y}=\mathrm{Q}(x,y)
\]
\Folio{436}%
conservera donc les angles. Cette transformation, en posant $\mathrm{X}+i\mathrm{Y}=\mathrm{Z}$, peut s'exprimer par l'unique égalité $\mathrm{Z}=f(z)$\Sic{p436a}.

\Para{13.} Nous allons étudier le cas particulièrement simple où
\[
\mathrm{F}(z)=\frac{az+b}{cz+d}\qquad (ad-bc\ne 0),
\]
$a$, $b$, $c$, $d$ étant quatre constantes réelles ou imaginaires. Nous avons alors a\Sic{p436b} substitution linéaire exprimée par l'égalité
\[
\tag{5} \mathrm{Z}=\frac{az+b}{cz+d},
\]
faisant correspondre le point $(\mathrm{X},\mathrm{Y})$ au point $(x,y)$. Montrons que cette transformation est susceptible d'une interprétation géométrique.

Soit d'abord considérée la substitution
\[
\mathrm{Z}=az.
\]
En posant
\[
\mathrm{Z}=\mathrm{R}e^{i\Omega},\qquad z=re^{i\omega},\qquad a=ke^{i\alpha},
\]
on aura
\[
\mathrm{R}=kr,\qquad \Omega=\omega+\alpha.
\]

Pour avoir le transformé d'un point ou plus généralement d'une figure, il suffira donc de prendre son homothétique par rapport à l'origine avec $k$ pour rapport d'homothétie et de faire tourner d'un angle $\alpha$ autour de l'origine.

Un second cas particulier encore plus simple est celui où l'on a
\[
\mathrm{Z}=z+b;
\]
la transformation équivaut manifestement à une translation égale et parallèle à la droite joignant l'origine au point représentant la quantité imaginaire $b$.

Arrêtons-nous encore sur le cas particulier où
\[
\mathrm{Z}=\frac{1}{z}.
\]
On a alors
\[
\mathrm{R}=\frac{1}{r},\qquad \Omega=-\omega.
\]
\Folio{437}%
Le point $(\mathrm{X},\mathrm{Y})$ est donc le symétrique par rapport à $\mathrm{O}x$ du point transformé de $(x,y)$ par rayons vecteurs réciproques $(\mathrm{R}r=1)$.

On voit aisément que la transformation générale
\[
\mathrm{Z}=\frac{az+b}{cz+d}
\]
peut être obtenue en combinant les transformations précédentes~; on peut, en effet, écrire
\[
\mathrm{Z}=p+\frac{1}{cz+d}.
\]

Si donc on fait successivement les transformations successives
\[
\begin{aligned}
z'&=cz,\\
z''&=z'+d,\\
z'''&=\frac{1}{z''},\\
\mathrm{Z}&=p+z''',
\end{aligned}
\]
on réalisera la transformation cherchée, en employant seulement les cas particuliers indiqués.

\Para{14.} \emph{La transformation (5) transforme une circonférence en une autre circonférence.} La démonstration est immédiate, puisque chacune des transformations partielles transforme un cercle en un cercle~; le fait est évident pour l'homothétie et la translation, et, pour la transformation par rayons vecteurs réciproques, c'est un théorème bien connu. Il est d'ailleurs facile de démontrer directement cette proposition. Partons, à cet effet, d'une forme souvent utile, de l'équation du cercle. On va désigner dans la suite, d'une manière générale, la quantité imaginaire conjuguée d'une grandeur par la même lettre affectée de l'indice zéro~; ainsi
\[
\mathrm{A}=\alpha+i\beta,\qquad \mathrm{A}_0=\alpha-i\beta.
\]

Ceci posé, l'équation de tout cercle peut s'écrire
\[
\tag{6} zz_0+\mathrm{A}z+\mathrm{A}_0z_0+\mathrm{B}=0\qquad (z=x+iy),
\]
$\mathrm{A}$ étant une quantité complexe et $\mathrm{B}$ étant réel. Cette équation
\Folio{438}%
revient en effet à
\[
x^2+y^2+2\alpha x-2\beta y+\mathrm{B}=0.
\]

Si donc nous voulons chercher le transformé du cercle (6) par la substitution (5), nous n'avons qu'à remplacer $z$ par sa valeur en fonction de $\mathrm{Z}$~; or on a pour $z$ une expression de la même forme
\[
z=\frac{a'\mathrm{Z}+b'}{c'\mathrm{Z}+d'},
\]
et, en substituant dans (2)\Sic{p438a}, la relation devient
\[
\mathrm{ZZ}_0+\mathrm{A}'\mathrm{Z}+\mathrm{A}'_0\mathrm{Z}_0+\mathrm{B}'=0,
\]
$\mathrm{B}'$ étant réel~; ce sera donc encore l'équation d'un cercle.

\Para{15.} Nous allons maintenant particulariser encore davantage, en supposant que $a$, $b$, $c$, $d$ sont réels, et que, de plus,
\[
ad-bc=1.
\]

Des substitutions de cette forme se présentent dans plusieurs théories importantes. Nous représenterons la substitution
\[
z'=\frac{az+b}{cz+d}
\]
par la notation
\[
\left(z,\frac{az+b}{cz+d}\right),
\]
qui exprime que l'on remplace $z$ par $\dfrac{az+b}{cz+d}$.

Cette substitution transforme en lui-même le demi-plan situé au-dessus de l'axe $\mathrm{O}x$ des quantités réelles, c'est-à-dire qu'à tout point de ce demi-plan correspond un point du même demi-plan. En effet, de l'égalité
\[
\mathrm{X}+i\mathrm{Y}=\frac{a(x+iy)+b}{c(x+iy)+d},
\]
on tire de suite
\[
\mathrm{Y}=\frac{y}{(cx+d)^2+c^2y^2}\,:
\]
$\mathrm{Y}$ est donc de même signe que $y$. A un point de l'axe $\mathrm{O}x$ correspond un point de la même droite. La substitution transformera
\Folio{439}%
évidemment aussi en lui-même le demi-plan situé au-dessous de $\mathrm{O}x$~; nous ne considérons dans la suite que le demi-plan supérieur, c'est-à-dire les points correspondant à $y>0$.

Considérons un cercle ayant son centre sur $\mathrm{O}x$ et par conséquent orthogonal à cette droite~; la substitution le transformera en un autre cercle qui devra être orthogonal à la transformée de $\mathrm{O}x$, c'est-à-dire à $\mathrm{O}x$. Par suite, le cercle transformé aura encore son centre sur l'axe des $x$. En particulier, toute droite perpendiculaire à $\mathrm{O}x$ se transformera en un tel cercle.

\Para{16.} Soit une suite indéfinie de substitutions, toutes de la forme
\[
\left(z,\frac{az+b}{cz+d}\right)
\]
($a$, $b$, $c$, $d$ réels et $ad-bc=1$). On dit \emph{qu'elles forment un groupe}, quand, deux substitutions quelconques étant prises dans cette suite et effectuées successivement, on retombe sur une substitution faisant partie de la suite. On a surtout étudié le cas où toutes ces substitutions peuvent être obtenues en composant un nombre fini d'entre elles, c'est-à-dire en faisant le produit d'un nombre quelconque de puissances positives ou négatives de certaines substitutions en nombre fini. Par puissance positive d'une substitution, on entend cette substitution faite un certain nombre de fois successivement~; pour définir les puissances négatives, il faut seulement définir la puissance $-1$ d'une substitution. $\mathrm{S}$ désignant une substitution, on entend par $\mathrm{S}^{-1}$ la substitution inverse donnant $z'$ en fonction de $z$ par la relation
\[
z=\frac{az'+b}{cz'+d},
\]
de sorte qu'en faisant à la suite la substitution $\mathrm{S}$ et la substitution $\mathrm{S}^{-1}$, on retombe sur la substitution identique $(z,z)$.

Le groupe ainsi formé est dit \emph{discontinu} dans le demi-plan, quand, $\mathrm{A}$ étant un point arbitraire de ce demi-plan en dehors de l'axe réel, il n'existe pas, dans le groupe, de substitution transformant $\mathrm{A}$ en un point différent de $\mathrm{A}$ et dont la distance à celui-ci soit moindre qu'une quantité donnée à l'avance si petite qu'elle soit. M.~Poincaré a fait la théorie de ces groupes, qu'il a appelés
\Folio{440}%
\emph{groupes fuchsiens}\footnote{H. \textsc{Poincaré}, \emph{Théorie des groupes fuchsiens} (\emph{Acta mathematica}, t.~I).}, et a donné la loi générale de leur formation.

C'est dans la théorie des fonctions elliptiques que s'est rencontré autrefois le premier groupe fuchsien. Ce groupe, formé de substitutions
\[
\left(z,\frac{az+b}{cz+d}\right),
\]
\emph{où $a$, $b$, $c$, $d$ sont entiers}, a fait l'objet des recherches de M.~Hermite (\emph{Mémoire sur la théorie des équations modulaires}). L'étude complète des groupes linéaires à coefficients entiers a été faite par M.~Klein dans ses mémorables études sur les fonctions modulaires~; elle est du plus grand intérêt pour la théorie de la transformation des fonctions elliptiques\footnote{F. \textsc{Klein}, \emph{Vorlesungen über die Theorie der elliptischen Modulfunctionen}.}.

\Para{17.} Nous allons nous borner à quelques remarques essentielles sur le \emph{groupe} formé par les substitutions
\[
\left(z,\frac{az+b}{cz+d}\right),
\]
où $a$, $b$, $c$, $d$ sont quatre entiers réels quelconques satisfaisant à la relation $ad-bc=1$.

Tout d'abord il faut montrer que ce groupe est bien \emph{discontinu}. La relation
\[
\mathrm{Z}=\frac{az+b}{cz+d}
\]
donnant
\[
\mathrm{Y}=\frac{y}{(cx+d)^2+c^2y^2},
\]
on voit que, si
\[
|\mathrm{Y}-y|<\varepsilon,
\]
le dénominateur
\[
(cx+d)^2+c^2y^2
\]
est inférieur à $\dfrac{y}{y-\varepsilon}$~: les entiers $c$ et $d$ ne peuvent donc avoir
\Folio{441}%
qu'un nombre limité de valeurs. D'autre part, si
\[
\frac{az+b}{cz+d}=z+\eta,
\]
$|\eta|$ étant, comme $\varepsilon$, inférieur à un nombre déterminé très petit,
\[
\operatorname{mod}(az+b)
\]
ne dépassera pas une limite facile à calculer~; $a$ et $b$ ne pourront donc aussi avoir qu'un nombre limité de valeurs. Les substitutions à considérer étant en nombre fini, il ne pourra y avoir de substitution transformant $z$ en une valeur qui en diffère d'aussi peu qu'on veut. \emph{Le groupe est donc discontinu.}

Le raisonnement précédent suppose essentiellement que $y$ est différent de zéro, c'est-à-dire que le point $z$ n'est pas sur l'axe réel.

Pour les points de l'axe réel, au contraire, le groupe n'est pas discontinu. C'est ce dont on peut facilement se rendre compte en considérant la substitution du groupe
\[
\mathrm{Z}=\frac{(1+ac)z-a^2}{c^2z+1-ac},
\]
$a$ et $c$ désignant deux entiers quelconques. Cette substitution peut s'écrire
\[
\frac{1}{c\mathrm{Z}-a}=\frac{1}{cz-a}+c.
\]

Si donc, partant d'un point $z$ arbitraire, on répète cette substitution un nombre infini de fois, on aura un nombre infini de points tendant vers le point
\[
\mathrm{Z}=\frac{a}{c}.
\]

Or, si $z$ est réel, tous les points ainsi obtenus sont réels. On a, par suite, dans le voisinage de $\dfrac{a}{c}$, un nombre infini de points correspondants, ce qui est en opposition avec l'hypothèse que le groupe serait discontinu sur l'axe réel.

\Para{18.} Le groupe discontinu qui précède conduit à partager le demi-plan en un nombre infini de triangles~: c'est cet intéressant
\Folio{442}%
résultat que je voudrais indiquer. Je le rattacherai à la théorie arithmétique de la réduction des formes quadratiques définies~; il nous faut donc d'abord ouvrir une parenthèse pour établir, avec Lagrange, la notion de \emph{forme quadratique réduite}.

Soit une forme quadratique
\[
f(x,y)=ax^2+2bxy+cy^2,
\]
où $a$, $b$, $c$ sont des quantités réelles quelconques satisfaisant aux inégalités
\[
a>0,\qquad c>0,\qquad b^2-ac<0,
\]
ce qu'on exprime en disant que la forme est \emph{définie et positive}.

Concevons qu'on effectue sur $x$ et $y$ toutes les substitutions à \emph{coefficients entiers} positifs ou négatifs
\[
\left.\begin{aligned}
x&=\alpha x'+\beta y'\\
y&=\gamma x'+\delta y'
\end{aligned}\right\}\qquad(\alpha\delta-\beta\gamma=1);
\]
on aura ainsi une infinité de formes quadratiques qu'on dit \emph{équivalentes} à la première, dans lesquelles les coefficients de $x^2$ et $y^2$ sont évidemment positifs et dont le discriminant est le même.

Nous voulons, parmi toutes ces formes équivalentes, en rechercher une ou plusieurs jouissant de propriétés spéciales.

A cet effet, prenons d'abord, dans l'ensemble des formes équivalentes, celles où le coefficient de $x^2$ est le plus petit possible~; dans les formes ainsi mises à part, prenons la forme ou les formes où le coefficient de $y^2$ est lui-même le plus petit possible. Nous allons montrer qu'en appelant
\[
\mathrm{F}=\mathrm{A}x^2+2\mathrm{B}xy+\mathrm{C}y^2
\]
une telle forme, on a nécessairement
\[
\tag{7} \mathrm{A}\le \mathrm{C},\qquad 2|\mathrm{B}|\le \mathrm{A}.
\]

La première inégalité est évidente, puisque, si elle n'était pas vérifiée, on n'aurait qu'à faire la substitution
\[
x=-y',\qquad y=x'
\]
pour avoir une forme dans laquelle le coefficient de $x'^2$ serait plus petit que celui de $x^2$ dans $\mathrm{F}$, ce qui est contre l'hypothèse.

\Folio{443}%
Pour établir la seconde inégalité, faisons la substitution
\[
\left.\begin{aligned}
x&=x'-\mu y'\\
y&=y'
\end{aligned}\right\}\qquad(\mu\ \text{entier quelconque}),
\]
la forme deviendra
\[
\mathrm{A}(x'^2-2\mu y'x'+\mu^2y'^2)+2\mathrm{B}y'(x'-\mu y')+\mathrm{C}y'^2;
\]
donc on a
\[
\mathrm{C}-2\mathrm{B}\mu+\mathrm{A}\mu^2\ge \mathrm{C},
\]
ce qui entraîne
\[
2|\mathrm{B}|\le \mathrm{A}.
\]

Les coefficients des formes $\mathrm{F}$ satisferont donc aux deux inégalités indiquées (7)~; on donne le nom de \emph{formes réduites} aux formes satisfaisant à ces conditions.

Si l'on pose
\[
\mathrm{B}^2-\mathrm{AC}=-\mathrm{D}\qquad(\mathrm{D}>0),
\]
on a, pour une forme réduite,
\[
\mathrm{A}^2\le \mathrm{AC},\qquad 4\mathrm{B}^2\le \mathrm{A}^2\le \mathrm{AC};
\]
donc
\[
3\mathrm{B}^2\le \mathrm{AC}-\mathrm{B}^2=\mathrm{D}.
\]
Ainsi
\[
|\mathrm{B}|\le\sqrt{\frac{\mathrm{D}}{3}}\qquad\text{et}\qquad \mathrm{A}^2\le \mathrm{AC}=\mathrm{AC}-\mathrm{B}^2+\mathrm{B}^2;
\]
donc
\[
\mathrm{A}\le\sqrt{\frac{4}{3}\mathrm{D}}.
\]

Les coefficients $\mathrm{A}$ et $\mathrm{B}$ sont donc limités en fonction du discriminant $\mathrm{D}$ qui est le même pour toutes les formes équivalentes.

Nous allons établir qu'en général il n'existe, dans un système de formes quadratiques équivalentes, qu'\emph{une seule} forme satisfaisant aux conditions (7). Supposons, en effet, qu'il existe deux formes équivalentes satisfaisant à ces conditions
\[
\mathrm{A}x^2+2\mathrm{B}xy+\mathrm{C}y^2\qquad\text{et}\qquad \mathrm{A}'x^2+2\mathrm{B}'xy+\mathrm{C}'y^2,
\]
telles qu'on ait à la fois
\[
\begin{aligned}
\mathrm{A}&\le \mathrm{C}, & 2|\mathrm{B}|&\le \mathrm{A},\\
\mathrm{A}'&\le \mathrm{C}', & 2|\mathrm{B}'|&\le \mathrm{A}'.
\end{aligned}
\]

\Folio{444}%
Soit $\mathrm{A}'$ la plus petite des quantités $\mathrm{A}$ et $\mathrm{A}'$. Écrivons donc
\[
\mathrm{A}'\le \mathrm{A},
\]
d'où nous concluons
\[
\mathrm{AA}'\le\frac{4}{3}\mathrm{D}.
\]

Je suppose que la substitution à coefficients entiers
\[
(x,\,y,\,\alpha x+\beta y,\,\gamma x+\delta y)\qquad(\alpha\delta-\beta\gamma=1)
\]
transforme la première forme en la seconde. On a
\[
\begin{aligned}
\mathrm{A}'&=\mathrm{A}\alpha^2+2\mathrm{B}\alpha\gamma+\mathrm{C}\gamma^2,\\
\mathrm{B}'&=\mathrm{A}\alpha\beta+\mathrm{B}(\alpha\delta+\beta\gamma)+\mathrm{C}\gamma\delta.
\end{aligned}
\]

Or
\[
\mathrm{AA}'=(\mathrm{A}\alpha+\mathrm{B}\gamma)^2+\mathrm{D}\gamma^2,
\]
et, puisque
\[
\mathrm{AA}'\le\frac{4}{3}\mathrm{D},
\]
il en résulte
\[
\text{soit}\quad\gamma=0,\qquad\text{soit}\quad\gamma=\pm1.
\]

$1^\circ$ Prenons d'abord l'hypothèse $\gamma=0$, alors $\alpha=\delta=\pm1$~; donc
\[
\mathrm{A}=\mathrm{A}',\qquad \mathrm{B}'=\pm \mathrm{A}\beta+\mathrm{B}.
\]
Or
\[
|\mathrm{B}'|\le\frac{\mathrm{A}'}{2}=\frac{\mathrm{A}}{2}\qquad\text{et}\qquad |\mathrm{B}|\le\frac{\mathrm{A}}{2}.
\]

Pour qu'on ait $\mathrm{B}'-\mathrm{B}=\pm \mathrm{A}\beta$, la valeur de $\beta$ ne peut être que $0$, $\pm1$.

Si $\beta=0$, on a $\mathrm{B}'=\mathrm{B}$, et les formes coïncident.

Si $\beta=\pm1$, on a $\mathrm{B}'=-\mathrm{B}=\pm\dfrac{\mathrm{A}}{2}$, d'où les deux formes
\[
\mathrm{A}x^2\pm \mathrm{A}xy+\mathrm{C}y^2,\qquad \mathrm{A}x^2\mp \mathrm{A}xy+\mathrm{C}y^2.
\]

$2^\circ$ Supposons maintenant que $\gamma=\pm1$. Dans les calculs qui suivent, les signes supérieurs correspondront à l'hypothèse $\gamma=+1$, les signes inférieurs à $\gamma=-1$. On aura
\[
\mathrm{A}'=\mathrm{A}\alpha^2\pm2\mathrm{B}\alpha+\mathrm{C};
\]
or
\[
\mathrm{A}'\le \mathrm{A}\le \mathrm{C},
\]
\Folio{445}%
donc
\[
\mathrm{A}\alpha^2\pm2\mathrm{B}\alpha\le0,
\]
et comme
\[
2|\mathrm{B}|\le \mathrm{A},
\]
ce qui entraîne
\[
\mathrm{A}\alpha^2\pm2\mathrm{B}\alpha\ge0,
\]
il en résulte
\[
\mathrm{A}\alpha^2\pm2\mathrm{B}\alpha=0,
\]
par suite
\[
\mathrm{A}'=\mathrm{C},\qquad\text{donc}\qquad \mathrm{A}=\mathrm{A}'=\mathrm{C}.
\]

La relation $\mathrm{A}\alpha^2\pm2\mathrm{B}\alpha=0$ entraîne soit $\alpha=0$, soit $\alpha^2=1$, puisque $2|\mathrm{B}|\le \mathrm{A}$.

\emph{Si $\alpha$ égale zéro}, on aura, en se reportant à la valeur de $\mathrm{B}'$,
\[
\mathrm{B}'+\mathrm{B}=\pm \mathrm{A}\delta,
\]
et comme
\[
|\mathrm{B}'|\le\frac{\mathrm{A}}{2},\qquad |\mathrm{B}|\le\frac{\mathrm{A}}{2},
\]
il en résulte que l'on a
\[
\text{soit}\quad\delta^2=0,\qquad\text{soit}\quad\delta^2=1.
\]

Dans le premier cas, la forme $(\mathrm{A}',\mathrm{B}',\mathrm{C}')$ ne diffère de la forme $(\mathrm{A},\mathrm{B},\mathrm{C})$ que par le signe du second coefficient.

Dans le second cas, la relation
\[
\mathrm{B}'^2-\mathrm{A}'\mathrm{C}'=\mathrm{B}^2-\mathrm{AC}
\]
donne
\[
(-\mathrm{B}\pm \mathrm{A}\delta)^2-\mathrm{AC}'=\mathrm{B}^2-\mathrm{AC},
\]
d'où l'on déduit
\[
\mathrm{C}'=2\mathrm{A}\mp2\mathrm{B}\delta=2(\mathrm{A}\mp \mathrm{B}\delta).
\]
Or
\[
\mathrm{B}'=-\mathrm{B}\pm \mathrm{A}\delta
\]
et, par suite,
\[
\mathrm{C}'=\pm2\mathrm{B}'\delta\qquad(\text{puisque}\;\delta^2=1).
\]

Mais, comme la forme $(\mathrm{A}',\mathrm{B}',\mathrm{C}')$ est réduite, on a
\[
\mathrm{C}'\ge \mathrm{A}'
\]
et, par suite,
\[
\pm2\mathrm{B}'\delta\ge \mathrm{A}'.
\]

Cette inégalité est impossible puisque $2|\mathrm{B}'|\le \mathrm{A}'$. On a donc,
\Folio{446}%
dans la forme $(\mathrm{A}',\mathrm{B}',\mathrm{C}')$,
\[
2|\mathrm{B}'|=\mathrm{A}'.
\]

\emph{Si $\alpha^2$ égale l'unité}, on a
\[
2\mathrm{B}=\mp \mathrm{A}\alpha.
\]

En se reportant à la valeur de $\mathrm{B}'$, il vient
\[
\mathrm{B}'+\mathrm{B}=\mathrm{A}\alpha\beta,
\]
et comme
\[
|\mathrm{B}|\le\frac{\mathrm{A}}{2},\qquad |\mathrm{B}'|\le\frac{\mathrm{A}}{2},
\]
on ne peut avoir que $\beta=0$ ou $\beta^2=1$.

Dans le premier cas, la forme $(\mathrm{A}',\mathrm{B}',\mathrm{C}')$ ne diffère de $(\mathrm{A},\mathrm{B},\mathrm{C})$ que par le changement de signe du terme moyen.

Dans le second cas, puisqu'ici $|\mathrm{B}|=\dfrac{\mathrm{A}}{2}$, on aura
\[
2|\mathrm{B}'|=\mathrm{A}'.
\]

C'est la même conclusion que plus haut.

De cette discussion résulte la conclusion suivante~: \emph{Dans un système de formes définies positives équivalentes, il n'existe qu'une réduite}
\[
\mathrm{A}x^2+2\mathrm{B}xy+\mathrm{C}y^2,
\]
\emph{sauf dans le cas où l'on a}
\[
\text{soit}\quad \mathrm{A}=\mathrm{C},\qquad\text{soit}\quad2|\mathrm{B}|=\mathrm{A}.
\]

Le calcul ci-dessus enseigne, dans ces cas, à former les réduites équivalentes.

\Para{19.} Revenons maintenant au groupe de substitutions linéaires
\[
\left(z,\frac{az+b}{cz+d}\right)\qquad(ad-bc=1),
\]
$a$, $b$, $c$, $d$ étant des entiers. Je rattacherai de la manière suivante l'étude de ce groupe à la théorie de la réduction des formes quadratiques exposée dans le paragraphe précédent. En posant
\[
z=x+iy,
\]
\Folio{447}%
la partie réelle de $\dfrac{az+b}{cz+d}$ sera
\[
\frac{ac(x^2+y^2)+(ad+bc)x+bd}{c^2(x^2+y^2)+2cdx+d^2},
\]
et le carré de son module est égal à
\[
\frac{a^2(x^2+y^2)+2abx+b^2}{c^2(x^2+y^2)+2cdx+d^2}.
\]

J'envisage la forme quadratique aux indéterminées $\mathrm{X}$ et $\mathrm{Y}$
\[
\tag{F} \mathrm{X}^2+2x\mathrm{XY}+(x^2+y^2)\mathrm{Y}^2,
\]
$x$, $y$ ayant des valeurs déterminées $(y>0)$. Si l'on effectue sur cette forme la substitution
\[
(\mathrm{X},\,\mathrm{Y},\,d\mathrm{X}+b\mathrm{Y},\,c\mathrm{X}+a\mathrm{Y}),
\]
elle devient
\[
\begin{aligned}
&[c^2(x^2+y^2)+2cdx+d^2]\mathrm{X}^2\\
&\qquad+2[(x^2+y^2)ac+(ad+bc)x+bd]\mathrm{XY}\\
&\qquad+[a^2(x^2+y^2)+2abx+b^2]\mathrm{Y}^2.
\end{aligned}
\]

Or on peut choisir les entiers $a$, $b$, $c$, $d$ $(ad-bc=1)$ de manière que cette forme soit réduite~; on aura alors
\[
\begin{gathered}
c^2(x^2+y^2)+2cdx+d^2<a^2(x^2+y^2)+2abx+b^2,\\
-\frac{1}{2}<\frac{(x^2+y^2)ac+(ad+bc)x+bd}{c^2(x^2+y^2)+2cdx+d^2}<\frac{1}{2}.
\end{gathered}
\]

Donc, en choisissant convenablement les entiers $a$, $b$, $c$, $d$, le module de $\dfrac{az+b}{cz+d}$ sera plus grand que l'unité, et sa partie réelle sera comprise entre $-\dfrac{1}{2}$ et $+\dfrac{1}{2}$.

On peut encore dire qu'\emph{à tout point $z$ du demi-plan correspond, par une substitution convenable du groupe, un point dans le triangle formé dans le demi-plan par les droites $x=\dfrac{1}{2}$, $x=-\dfrac{1}{2}$ et la circonférence $x^2+y^2=1$}. Le troisième sommet de ce triangle curviligne est à l'infini dans la direction de $\mathrm{O}y$. Ce triangle est dit le polygone \emph{fondamental} du groupe.

\emph{Au point $z$ ne correspond d'ailleurs en général qu'un point
\Folio{448}%
dans le triangle précédent.} En effet, si le point $(x,y)$ est à l'intérieur du triangle (et non sur son périmètre), la forme quadratique $\mathrm{F}$ est une forme réduite, et toute autre forme équivalente n'est pas une réduite, d'après le théorème du paragraphe précédent.

Les points du périmètre du triangle se correspondent deux à deux par une substitution du groupe.

La substitution
\[
(z,\,z+1)
\]
transforme le côté $\mathrm{BB}'$ dans le côté $\mathrm{CC}'$~; la substitution
\[
\left(z,-\frac{1}{z}\right)
\]
transforme l'arc en $\widehat{\mathrm{AB}}$ en l'arc $\widehat{\mathrm{AC}}$ (\emph{fig.}~21).

Si l'on fait des représentations conformes du triangle \emph{fondamental} qui précède, en employant toutes les substitutions du groupe, on obtiendra une infinité de triangles curvilignes dont les côtés seront des arcs de cercle normaux à $\mathrm{O}x$.
\begin{center}
{\small Fig.~21.}\par\nobreak\vspace{0.15em}
\begin{tikzpicture}[x=1.5cm,y=1.5cm,line cap=round,line join=round]
\begin{scope}
\clip (-0.5,3.5)--(-0.5,{sqrt(3)/2}) arc[start angle=120,end angle=60,radius=1]--(0.5,3.5)--cycle;
\foreach \s in {0.26,0.37,...,4.11}{\draw[line width=0.28pt] (-0.52,{\s-0.52})--(0.52,{\s+0.52});}
\end{scope}
\draw[line width=0.4pt] (-2.10,0)--(3.08,0);
\draw[line width=0.4pt] (0,-0.65)--(0,3.88);
\draw[line width=0.4pt] (-1,0) arc[start angle=180,end angle=0,radius=1];
\draw[line width=0.4pt] (-0.5,0)--(-0.5,{sqrt(3)/2}) (0.5,0)--(0.5,{sqrt(3)/2});
\draw[line width=1.05pt] (-0.5,3.5)--(-0.5,{sqrt(3)/2}) arc[start angle=120,end angle=60,radius=1]--(0.5,3.5);
\node[below left,inner sep=1pt] at (0,0) {$\mathrm{O}$};
\node[below,inner sep=2pt] at (-0.54,0) {$-\frac{1}{2}$};
\node[below,inner sep=2pt] at (0.45,0) {$+\frac{1}{2}$};
\node[below left,inner sep=1pt] at (3.08,0) {$x$};
\node[right,inner sep=1pt] at (0,3.62) {$y$};
\node[above right,inner sep=1pt] at (0,1.02) {$\mathrm{A}$};
\node[above left,inner sep=1.2pt] at (-0.5,{sqrt(3)/2}) {$\mathrm{B}$};
\node[above right,inner sep=1.2pt] at (0.5,{sqrt(3)/2}) {$\mathrm{C}$};
\node[left,inner sep=1.5pt] at (-0.5,3.37) {$\mathrm{B}'$};
\node[right,inner sep=1.5pt] at (0.5,3.37) {$\mathrm{C}'$};
\end{tikzpicture}
\end{center}
Deux quelconques de ces triangles ne pourront avoir d'autres points communs que des points de leur périmètre~; en effet, s'il en était autrement, un tel point commun, considéré comme appartenant à
\Folio{449}%
l'un ou l'autre de ces triangles, correspondrait à deux points de l'\emph{intérieur} du triangle fondamental, ce qui est impossible, puisque deux points de l'intérieur de ce dernier triangle ne peuvent se correspondre par une substitution du groupe. \emph{Le demi-plan se trouve ainsi partagé en une infinité de triangles curvilignes}, et deux quelconques de ces triangles sont la représentation conforme l'un de l'autre\footnote{Outre l'ouvrage déjà cité de M.~Klein, on pourra consulter sur ce sujet le Mémoire de M.~Dedekind~: \emph{Ueber die elliptischen Modul-Functionen} (\emph{Journal de Crelle}, t.~83).}.

\Para{20.} Le point de vue auquel je me suis placé plus haut pour rattacher la théorie de la substitution
\[
\left(z,\frac{az+b}{cz+d}\right)
\]
à la théorie des formes quadratiques peut être étendu pour obtenir les substitutions d'un \emph{demi-espace}, qui sont les analogues des substitutions précédentes\footnote{E. \textsc{Picard}, \emph{Sur un groupe de transformations des points de l'espace situés du même côté d'un plan} (\emph{Bulletin de la Société mathématique}, 1884).}.

Il nous faut auparavant indiquer la façon dont M.~Hermite a généralisé la notion de forme quadratique, en considérant des formes quadratiques à indéterminées conjuguées. M.~Hermite donne ce nom aux formes telles que
\[
\mathrm{AXX}_0+\mathrm{BXY}_0+\mathrm{B}_0\mathrm{X}_0\mathrm{Y}+\mathrm{CYY}_0,
\]
dans laquelle $\mathrm{X}$ et $\mathrm{X}_0$ ainsi que $\mathrm{Y}$ et $\mathrm{Y}_0$ sont deux variables complexes conjuguées. Les coefficients $\mathrm{A}$ et $\mathrm{C}$ sont réels et $\mathrm{B}_0$ est la conjuguée de $\mathrm{B}$. Si l'on effectue sur $\mathrm{X}$ et $\mathrm{Y}$ une substitution
\[
\begin{aligned}
\mathrm{X}&=d\mathrm{X}'+b\mathrm{Y}',\\
\mathrm{Y}&=c\mathrm{X}'+a\mathrm{Y}',
\end{aligned}
\]
$a$, $b$, $c$, $d$ étant des quantités complexes, et si l'on a soin d'effectuer sur $\mathrm{X}_0$ et $\mathrm{Y}_0$ la substitution conjuguée
\[
\begin{aligned}
\mathrm{X}_0&=d_0\mathrm{X}'_0+b_0\mathrm{Y}'_0,\\
\mathrm{Y}_0&=c_0\mathrm{X}'_0+a_0\mathrm{Y}'_0,
\end{aligned}
\]
\Folio{450}%
la forme donnée se transforme en une autre de même nature. Il y a encore un invariant analogue à celui des formes réelles~: c'est l'expression
\[
\mathrm{BB}_0-\mathrm{AC}.
\]

Quand celle-ci est négative et que $\mathrm{A}>0$, $\mathrm{C}>0$, la forme est encore dite \emph{définie et positive}.

Ces remarques faites, j'envisage la forme suivante, qui va remplacer la forme $\mathrm{F}$ du §~19,
\[
\mathrm{XX}_0+x\mathrm{XY}_0+x_0\mathrm{X}_0\mathrm{Y}+(xx_0+y^2)\mathrm{YY}_0,
\]
où $x$ désigne une quantité complexe arbitraire et $y$ une quantité réelle positive.

La substitution à coefficients complexes quelconques
\[
(\mathrm{X},\,\mathrm{Y},\,d\mathrm{X}+b\mathrm{Y},\,c\mathrm{X}+a\mathrm{Y})\qquad(ad-bc=1)
\]
la transforme en
\[
\mathrm{A}'\mathrm{XX}_0+\mathrm{B}'\mathrm{XY}_0+\mathrm{B}'_0\mathrm{X}_0\mathrm{Y}+\mathrm{C}'\mathrm{YY}_0,
\]
en posant
\[
\begin{aligned}
\mathrm{A}'&=cc_0(xx_0+y^2)+dc_0x+d_0cx_0+dd_0,\\
\mathrm{B}'&=ca_0(xx_0+y^2)+a_0dx+cb_0x_0+db_0,\\
\mathrm{C}'&=aa_0(xx_0+y^2)+ba_0x+b_0ax_0+bb_0.
\end{aligned}
\]

On est ainsi conduit à une transformation relative à la variable complexe $x$ et à la somme $xx_0+y^2$, substitution qui peut s'écrire
\[
\tag{S}
\left\{\begin{aligned}
x'&=\frac{ca_0(xx_0+y^2)+a_0dx+cb_0x_0+db_0}{cc_0(xx_0+y^2)+dc_0x+d_0cx_0+dd_0},\\[0.65em]
x'x'_0+y'^2&=\frac{aa_0(xx_0+y^2)+ba_0x+b_0ax_0+bb_0}{cc_0(xx_0+y^2)+dc_0x+d_0cx_0+dd_0}.
\end{aligned}\right.
\]

A un système de valeurs de la quantité complexe $x$ et de la quantité positive $y$ correspond par ces formules un système parfaitement déterminé de $x'$ et $y'$ ($y'$ étant positif comme $y$). D'après la manière même dont cette substitution a été obtenue, il est manifeste que le produit de deux de ces substitutions, correspondant aux valeurs $a$, $b$, $c$, $d$ et $a'$, $b'$, $c'$, $d'$ $(ad-bc=a'd'-b'c'=1)$, sera encore une substitution de même nature.

On peut donner une forme géométrique au résultat précédent.
\Folio{451}%
Soient $\mathrm{O}\xi$, $\mathrm{O}\eta$, $\mathrm{O}\zeta$ un système d'axes rectangulaires et considérons le \emph{demi-espace} situé au-dessus du plan des $\xi\eta$ $(\zeta>0)$. A chaque point $(\xi,\eta,\zeta)$ correspond un système de valeurs de la quantité complexe $x$ et de la quantité positive $y$, si l'on pose
\[
x=\xi+i\eta,\qquad y=\zeta,
\]
et réciproquement.

La substitution (S) donne donc une transformation du demi-espace en lui-même~; elle est tout à fait l'analogue de la transformation du demi-plan en lui-même fournie par la substitution linéaire à coefficients réels.

C'est M.~Poincaré qui a, le premier, étudié cette transformation de l'espace~; il l'a obtenue par des considérations géométriques. Elle joue un rôle essentiel dans la théorie des groupes kleinéens\footnote{H. \textsc{Poincaré}, \emph{Mémoire sur les groupes kleinéens} (\emph{Acta mathematica}, t.~III).}.

La méthode que nous avons suivie pour obtenir (S) rend facile l'étude du cas où $a$, $b$, $c$, $d$ sont quatre entiers complexes, c'est-à-dire de la forme $m+ni$ ($m$ et $n$ entiers), satisfaisant à la relation
\[
ad-bc=1.
\]

Les substitutions $\mathrm{S}$ forment alors un groupe discontinu. On trouve, pour ce groupe, un \emph{polyèdre fondamental} limité par les quatre plans
\[
\xi=\frac{1}{2},\qquad\xi=-\frac{1}{2},\qquad\eta=\frac{1}{2},\qquad\eta=-\frac{1}{2}
\]
et la sphère
\[
\xi^2+\eta^2+\zeta^2=1\,:
\]
ce polyèdre est tout à fait analogue au triangle fondamental rencontré plus haut. Mais le développement de ce point m'entraînerait trop loin, et je me borne à renvoyer à mon article cité plus haut.

\Unit{15.IV}
\begin{headc}
\textbf{IV. --- Carte d'une surface.}
\end{headc}

\Para{21.} On appelle \emph{carte géographique} d'une surface la représentation d'une surface sur un plan, de telle sorte qu'à chaque point du
\Folio{452}%
plan corresponde un point de la surface. Les cartes les plus intéressantes sont celles dans lesquelles les angles sont conservés, c'est-à-dire dans lesquelles l'angle de deux lignes quelconques dans le plan est égal à l'angle des lignes qui leur correspondent sur la surface~: dans ces conditions, les parties infiniment petites sur la surface et sur la carte sont semblables.

Soit
\[
ds^2=\mathrm{E}\,du^2+2\mathrm{F}\,du\,dv+\mathrm{G}\,dv^2
\]
le carré de l'élément d'arc sur la surface. Si l'on exprime $u$ et $v$ en fonction des coordonnées rectangulaires $\mathrm{X}$ et $\mathrm{Y}$ sur le plan de la carte, on doit avoir (§~2)
\[
\mathrm{E}\,du^2+2\mathrm{F}\,du\,dv+\mathrm{G}\,dv^2=\lambda(d\mathrm{X}^2+d\mathrm{Y}^2)
\]
égalité qui exprime que les carrés des éléments linéaires sur le plan et sur la surface sont proportionnels. Le problème des cartes géographiques revient donc à exprimer $u$ et $v$ en fonction de $\mathrm{X}$ et $\mathrm{Y}$, de telle sorte qu'à un facteur près la forme qui représente $ds^2$ se réduise à $\overline{d\mathrm{X}}^{\,2}+\overline{d\mathrm{Y}}^{\,2}$.

Cette réduction, comme Lagrange l'a montré, peut être faite d'une infinité de manières. Il est évident, \emph{a priori}, que d'une carte on déduira toutes les autres, en effectuant sur cette carte une transformation quelconque conservant les angles, transformation étudiée dans la Section II. Pour démontrer la possibilité de la réduction annoncée, il faut nous appuyer sur le résultat suivant, que nous aurons à reprendre avec plus de détail dans la théorie des équations du premier ordre.

Étant donnée une expression
\[
\mathrm{P}\,dx+\mathrm{Q}\,dy,
\]
où $\mathrm{P}$ et $\mathrm{Q}$ sont des fonctions quelconques de $x$ et $y$, il existe une fonction $\mu$ de $x$ et $y$, telle que
\[
\mu(\mathrm{P}\,dx+\mathrm{Q}\,dy)
\]
soit une différentielle totale. Il faut et il suffit pour cela que
\[
\mathrm{P}\frac{\partial\mu}{\partial y}-\mathrm{Q}\frac{\partial\mu}{\partial x}+\mu\left(\frac{\partial \mathrm{P}}{\partial y}-\frac{\partial \mathrm{Q}}{\partial x}\right)=0.
\]
\Folio{453}%
On n'aura aucune difficulté à admettre pour le moment qu'il existe une fonction $\mu$ de $x$ et $y$ (et même une infinité) satisfaisant à cette unique équation. On appellera $\mu$ un facteur intégrant de l'expression $\mathrm{P}\,dx+\mathrm{Q}\,dy$.

Ceci posé, reprenons
\[
ds^2=\mathrm{E}\,du^2+2\mathrm{F}\,du\,dv+\mathrm{G}\,dv^2\qquad(\mathrm{EG}-\mathrm{F}^2>0).
\]
Nous pouvons décomposer cette forme quadratique en $du$ et $dv$ en un produit de deux facteurs qui seront imaginaires conjugués. Soit
\[
ds^2=(a\,du+b\,dv)(a'\,du+b'\,dv);
\]
$a$ et $a'$, $b$ et $b'$ sont des fonctions imaginaires conjuguées des deux variables réelles $u$ et $v$. L'expression
\[
a\,du+b\,dv
\]
admettra un facteur intégrant que nous écrirons sous la forme $m+ni$, en mettant en évidence la partie réelle et la partie imaginaire. On a donc
\[
(m+ni)(a\,du+b\,dv)=d\mathrm{X}+i\,d\mathrm{Y},
\]
$\mathrm{X}$ et $\mathrm{Y}$ étant deux certaines fonctions de $u$ et $v$.

Pareillement,
\[
(m-ni)(a'\,du+b'\,dv)=dx\Sic{p453a}-i\,d\mathrm{Y};
\]
par suite,
\[
ds^2(m^2+n^2)=d\mathrm{X}^2+d\mathrm{Y}^2.
\]

Les deux fonctions $\mathrm{X}$, $\mathrm{Y}$ de $u$, $v$ établissent donc la correspondance cherchée entre les points de la surface et les points du plan $(\mathrm{X},\mathrm{Y})$.

La recherche du facteur intégrant exigeant, en général, l'intégration d'une équation du premier ordre, le calcul précédent donne seulement la démonstration de la possibilité théorique de la réduction.

\Para{22.} Prenons quelques exemples simples. Proposons-nous de faire la carte d'une sphère~; en la rapportant à son centre et désignant par $\psi$ et $\theta$ la longitude et le complément de la latitude d'un
\Folio{454}%
point $(x,y,z)$, nous avons
\[
\begin{aligned}
x&=\mathrm{R}\sin\theta\cos\psi,\\
y&=\mathrm{R}\sin\theta\sin\psi,\\
z&=\mathrm{R}\cos\theta,
\end{aligned}
\]
$\mathrm{R}$ étant le rayon de la sphère. On a de suite
\[
ds^2=\mathrm{R}^2(d\theta^2+\sin^2\theta\,d\psi^2).
\]

Pour ramener $ds^2$ à la forme $\mu(d\mathrm{X}^2+d\mathrm{Y}^2)$, nous pouvons écrire
\[
ds^2=\mathrm{R}^2\sin^2\theta\left(\frac{d\theta^2}{\sin^2\theta}+d\psi^2\right).
\]

Il suffit alors de poser
\[
d\mathrm{X}=\frac{d\theta}{\sin\theta},\qquad d\mathrm{Y}=d\psi,
\]
ce qui donne
\[
\mathrm{X}=\log\operatorname{tang}\frac{\theta}{2},\qquad \mathrm{Y}=\psi.
\]

On a alors une carte dans laquelle les parallèles et les méridiens sont représentés par des parallèles aux axes de coordonnées. C'est la \emph{carte de Mercator}.

Une autre carte de la sphère peut être obtenue de la manière suivante. Écrivons $ds^2$ sous la forme
\[
ds^2=4\cos^4\frac{\theta}{2}\left(\frac{\mathrm{R}^2\,d\theta^2}{4\cos^4\dfrac{\theta}{2}}+\mathrm{R}^2\operatorname{tang}^2\frac{\theta}{2}\,d\psi^2\right).
\]

Si l'on pose $\rho=\mathrm{R}\operatorname{tang}\dfrac{\theta}{2}$, on aura alors
\[
ds^2=4\cos^4\frac{\theta}{2}(d\rho^2+\rho^2\,d\psi^2).
\]

La quantité entre crochets représente le carré de l'élément linéaire dans un plan, rapporté aux coordonnées polaires ($\rho$ et $\psi$). Par conséquent, si l'on pose
\[
\mathrm{X}=\rho\cos\psi,\qquad \mathrm{Y}=\rho\sin\psi,
\]
\Folio{455}%
on aura
\[
ds^2=4\cos^4\frac{\theta}{2}(d\mathrm{X}^2+d\mathrm{Y}^2),
\]
forme correspondant à une carte géographique. Il est facile d'interpréter géométriquement le résultat qui précède. Prenons la projection stéréographique sur le plan de l'équateur, le point de vue étant au pôle austral sur la sphère. Si $a$ est la projection stéréographique du point $\mathrm{A}(\theta,\psi)$, on aura évidemment
\[
\mathrm{O}a=\mathrm{R}\operatorname{tang}\frac{\theta}{2}.
\]

Les coordonnées polaires du point $a$ dans le plan sont donc $\mathrm{R}\operatorname{tang}\dfrac{\theta}{2}$ et $\psi$. La carte que nous avons obtenue n'est donc autre que \emph{la carte par projection stéréographique}~: le calcul précédent conduit à ce résultat bien connu que cette transformation conserve les angles.

\Para{23.} Terminons en faisant la carte de l'ellipsoïde
\[
\frac{x^2}{a^2}+\frac{y^2}{b^2}+\frac{z^2}{c^2}=1\qquad(a>b>c).
\]

Nous prendrons les coordonnées elliptiques $\lambda$ et $\mu$ sur cette surface. Le paramètre $\lambda$, supposé compris entre $-a^2$ et $-b^2$, correspond à l'hyperboloïde à deux nappes
\[
\frac{x^2}{a^2+\lambda}+\frac{y^2}{b^2+\lambda}+\frac{z^2}{c^2+\lambda}=1.
\]

$\mu$, compris entre $-b^2$ et $-c^2$, correspond à l'hyperboloïde à une nappe
\[
\frac{x^2}{a^2+\mu}+\frac{y^2}{b^2+\mu}+\frac{z^2}{c^2+\mu}=1.
\]

Les trois équations précédentes donnent
\[
\begin{aligned}
x^2&=\frac{a^2(a^2+\lambda)(a^2+\mu)}{(a^2-b^2)(a^2-c^2)},\\[0.35em]
y^2&=\frac{b^2(b^2+\lambda)(b^2+\mu)}{(b^2-c^2)(b^2-a^2)},\\[0.35em]
z^2&=\frac{c^2(c^2+\lambda)(c^2+\mu)}{(c^2-a^2)(c^2-b^2)}.
\end{aligned}
\]

\Folio{456}%
Calculons
\[
ds^2=dx^2+dy^2+dz^2;
\]
on a
\[
\begin{aligned}
2\frac{dx}{x}&=\frac{d\lambda}{a^2+\lambda}+\frac{d\mu}{a^2+\mu},\\[0.35em]
2\frac{dy}{y}&=\frac{d\lambda}{b^2+\lambda}+\frac{d\mu}{b^2+\mu},\\[0.35em]
2\frac{dz}{z}&=\frac{d\lambda}{c^2+\lambda}+\frac{d\mu}{c^2+\mu}
\end{aligned}
\]
et, par conséquent,
\[
4\,ds^2=\mathrm{M}_1\,d\lambda^2+\mathrm{M}_2\,d\mu^2;
\]
en posant
\[
\begin{aligned}
\mathrm{M}_1&=\frac{x^2}{(a^2+\lambda)^2}+\frac{y^2}{(b^2+\lambda)^2}+\frac{z^2}{(c^2+\lambda)^2},\\[0.35em]
\mathrm{M}_2&=\frac{x^2}{(a^2+\mu)^2}+\frac{y^2}{(b^2+\mu)^2}+\frac{z^2}{(c^2+\mu)^2}.
\end{aligned}
\]

Pour calculer rapidement $\mathrm{M}_1$ et $\mathrm{M}_2$, opérons comme le fait Jacobi (\emph{Vorlesungen über Dynamik}). Soit
\[
u(t)=1-\frac{x^2}{a^2+t}-\frac{y^2}{b^2+t}-\frac{z^2}{c^2+t},
\]
on a
\[
\left(\frac{\partial u}{\partial t}\right)_{t=\lambda}=\frac{x^2}{(a^2+\lambda)^2}+\frac{y^2}{(b^2+\lambda)^2}+\frac{z^2}{(c^2+\lambda)^2}=\mathrm{M}_1.
\]

Mais, d'autre part, $u(t)$ s'annulant pour $t=0$, $t=\lambda$, $t=\mu$, on peut écrire
\[
u(t)=\frac{t(t-\lambda)(t-\mu)}{(a^2+t)(b^2+t)(c^2+t)},
\]
donc
\[
\left(\frac{\partial u}{\partial t}\right)_{t=\lambda}=\frac{\lambda(\lambda-\mu)}{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}.
\]
Ainsi
\[
\mathrm{M}_1=\frac{\lambda(\lambda-\mu)}{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)},\qquad
\mathrm{M}_2=\frac{\mu(\mu-\lambda)}{(a^2+\mu)(b^2+\mu)(c^2+\mu)}.
\]

Nous avons donc
\[
\begin{aligned}
4\,ds^2=(\mu-\lambda)\biggl[&\frac{-\lambda}{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}\,d\lambda^2\\
&+\frac{\mu}{(a^2+\mu)(b^2+\mu)(c^2+\mu)}\,d\mu^2\biggr].
\end{aligned}
\]

\Folio{457}%
Cette formule permet d'obtenir immédiatement une carte géographique de l'ellipsoïde. Il suffit de poser
\[
\begin{aligned}
\mathrm{X}&=\int\sqrt{\frac{-\lambda}{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}}\,d\lambda,\\[0.55em]
\mathrm{Y}&=\int\sqrt{\frac{\mu}{(a^2+\mu)(b^2+\mu)(c^2+\mu)}}\,d\mu.
\end{aligned}
\]

Les deux systèmes de lignes de courbure de la surface, correspondant à $\lambda=\mathrm{const.}$ et $\mu=\mathrm{const.}$, seront représentés sur la carte par des parallèles aux axes de coordonnées.

\begin{center}{\small FIN DU TOME I.}\end{center}

\begin{center}{\scriptsize 16941\qquad Paris. --- Imp. \textsc{Gauthier-Villars et Fils}, quai des Grands-Augustins 55.}\end{center}

\clearpage\endgroup
\begingroup\EnterLanguage{e}{o}{english}
\bookmark[dest=PC-e-title,level=0]{English AI translation}
\Unit{title}
\begin{center}

{\Large TREATISE}\par\vspace{0.6em} {\Huge ON ANALYSIS.}\par\vspace{1em} {\Large VOLUME I.} \end{center} \begin{center}

{\scriptsize 16941 \quad Paris. --- GAUTHIER-VILLARS AND SONS, Printers, 55 Quai des Grands-Augustins.} \end{center} \begin{center} {\small LECTURES AT THE PARIS FACULTY OF SCIENCES.}\par\vspace{1em} {\Huge TREATISE}\par\vspace{0.5em} {\Huge ON ANALYSIS}\par\vspace{1.2em} {\small BY}\par\vspace{0.6em} {\Large ÉMILE PICARD,}\par {\small MEMBER OF THE INSTITUTE,}\par {\small PROFESSOR AT THE FACULTY OF SCIENCES.}\par\vspace{.6em} {\Large VOLUME I.}\par\vspace{0.3em} {\small Single and multiple integrals.}\par {\small Laplace's equation and its applications. Expansions in series.}\par {\small Geometric applications of infinitesimal calculus.}\par\vspace{.8em} {\small PARIS,}\par {\small GAUTHIER-VILLARS AND SONS, PRINTERS AND BOOKSELLERS}\par {\scriptsize TO THE BUREAU OF LONGITUDES AND THE ÉCOLE POLYTECHNIQUE,}\par {\small 55 Quai des Grands-Augustins.}\par {\small 1891}\par {\scriptsize (All rights reserved.)} \end{center} \clearpage
\Unit{intro} \begin{center}{\Large INTRODUCTION.}\end{center}

My main purpose in publishing this \emph{Treatise on Analysis} is to expand the part of my course at the Faculty of Sciences that deals with the theory of differential equations. This work will therefore be chiefly a general treatise on the theory of differential equations in one or several variables. I did not, however, think I should adopt that title, and there are two reasons for this.

First, some of my students were kind enough to say that they were sorry that part of my lithographed course of 1886--1887 was not to be reproduced, so I decided to publish a preliminary volume starting with the most elementary parts of integral calculus. In this way I assume that the reader knows nothing beyond the elements of differential calculus now standard in Special Mathematics courses.

Another reason, a purely scientific one, also led me to keep the somewhat vague title \emph{Treatise on Analysis}: the theory of differential equations is closely bound up with more than one other theory that we shall need to go into thoroughly. To give just one example, a preliminary study of algebraic functions is indispensable if we want to deal with certain classes of differential equations.

\Folio{vi}%
So we shall not confine ourselves strictly to the study of differential equations; we shall range outward from this center.

I am under no illusions about the difficulties of the task I am undertaking. Mathematical thought is so active today that it may be rash to try to sketch the present state of the science on so vast a subject. The portrait, assuming it is a likeness, is bound to age rather quickly in places. But that matters little if one's only aim is to be useful, by guiding those who want to get up to date with modern analysis and are afraid of losing their way on their own among the many memoirs that fill the scientific journals.

The present volume is the preliminary volume I spoke of above. In the first part I set out the elements of integral calculus, stressing the notions of the curvilinear integral and the surface integral, which play such an important part in mathematical physics. The second part deals first with a few applications of these general notions; rather than take examples of no interest, I preferred to develop the theory of Laplace's equation and the fundamental properties of the potential. There follows a study of some series expansions, particularly trigonometric series. The third part is devoted to geometric applications of infinitesimal calculus; with a few additions, it reproduces my lithographed course.

A devoted friend, Mr. Georges Simart, has been an invaluable collaborator. He kindly went over my manuscript before it went to press; his sound advice enabled me
\Folio{vii}%
to improve the writing in many places and to make more than one proof more precise or simpler. I am happy to express my affectionate gratitude to him here, and at the same time to thank him for the trouble he took in correcting the printer's proofs.

\begin{flushright}Ém. PICARD.\end{flushright}

Paris, May~4, 1891. \clearpage
\Unit{toc}
\begin{center} {\Large TABLE OF CONTENTS}\par {\small OF VOLUME I.}\par\vspace{1em} {\large PART ONE.}\par {\normalsize Single and multiple integrals.}\par\vspace{0.7em} {\normalsize CHAPTER I.}\par {\small DEFINITE INTEGRALS.} \end{center}

\TocLine{1.I}{I.}{--- Definition of the definite integral, its fundamental properties}{1} \TocLine{1.II}{II.}{--- A function whose derivative is a given function. --- Geometric applications}{7} \TocLine{1.III}{III.}{--- Integration by parts. --- Taylor's formula. --- Change of variable}{13} \TocLine{1.IV}{IV.}{--- Extension of the notion of the definite integral. --- Cases in which the function or the limits become infinite}{20} \TocLine{1.V}{V.}{--- Differentiation under the integral sign}{29} \TocLine{1.VI}{VI.}{--- Integral of a complex function of a real variable}{35} \needspace{6\baselineskip}\begin{center}{\normalsize CHAPTER II.}\par{\small INDEFINITE INTEGRALS.}\end{center} \TocLine{2.I}{I.}{--- Integrals of rational fractions}{38} \TocLine{2.II}{II.}{--- Hyperelliptic integrals}{42} \TocLine{2.III}{III.}{--- Integrals of algebraic differentials}{50} \TocLine{2.IV}{IV.}{--- Integrals of rational functions of $\sin x$ and $\cos x$}{65} \needspace{6\baselineskip}\begin{center}{\normalsize CHAPTER III.}\par{\small CURVILINEAR INTEGRALS.}\end{center} \TocLine{3.I}{I.}{--- Definition of curvilinear integrals}{70} \TocLine{3.II}{II.}{--- Condition for the curvilinear integral $\displaystyle\int \mathrm{P}\,dx+\mathrm{Q}\,dy$ to depend only on its limits}{73} \TocLine{3.III}{III.}{--- The curvilinear integral as a function of its upper limit}{81} \TocLine{3.IV}{IV.}{--- Examples of integrals taken along a closed contour. --- Common roots of two equations}{83} \needspace{6\baselineskip}\begin{center}{\normalsize CHAPTER IV.}\par{\small DOUBLE INTEGRALS.}\end{center} \TocLine{4.I}{I.}{--- Definition of double integrals}{88} \TocLine{4.II}{II.}{--- Change of variables in double integrals}{98} \TocLine{4.III}{III.}{--- Applications. --- Volumes and surfaces}{104} \TocLine{4.IV}{IV.}{--- Definition of surface integrals}{110} \TocLine{4.V}{V.}{--- Condition for the surface integral $\displaystyle\iint \mathrm{A}\,dy\,dz+\mathrm{B}\,dz\,dx+\mathrm{C}\,dx\,dy$ to depend only on the contour}{114} \TocLine{4.VI}{VI.}{--- Stokes' formula}{117} \TocLine{4.VII}{VII.}{--- Common roots of three equations}{123} \needspace{6\baselineskip}\begin{center}{\normalsize CHAPTER V.}\par{\small MULTIPLE INTEGRALS.}\end{center} \TocLine{5.I}{I.}{--- Definition and fundamental properties of multiple integrals}{128} \TocLine{5.II}{II.}{--- Cases in which the function becomes infinite or indeterminate}{133} \TocLine{5.III}{III.}{--- A few formulas for triple integrals}{136} \needspace{6\baselineskip}\begin{center}{\large PART TWO.}\par {\normalsize Laplace's equation and its applications.}\par {\normalsize Expansions in series.}\par\vspace{0.6em} {\normalsize CHAPTER VI.}\par{\small LAPLACE'S EQUATION.} \end{center} \TocLine{6.I}{I.}{--- Fundamental formula. --- Statement of Dirichlet's principle}{141} \TocLine{6.II}{II.}{--- The Dirichlet problem for a sphere}{147} \TocLine{6.III}{III.}{--- On a generalization of Gauss's integral}{153} \TocLine{6.IV}{IV.}{--- Dirichlet's principle for a convex surface}{158} \needspace{6\baselineskip}\begin{center}{\normalsize CHAPTER VII.}\par{\small ATTRACTION AND POTENTIAL.}\end{center} \TocLine{7.I}{I.}{--- Definitions and first properties of the potential}{163} \TocLine{7.II}{II.}{--- Poisson's formula. --- Characteristic properties of the potential. --- Attraction of an ellipsoid}{168} \TocLine{7.III}{III.}{--- Attraction of a surface layer. --- Mr. Bertrand's theorem}{177} \TocLine{7.IV}{IV.}{--- Mr. Robin's method for finding a layer that exerts no force at an interior point}{188} \needspace{6\baselineskip}\begin{center}{\normalsize CHAPTER VIII.}\par{\small INTEGRATION OF SERIES. --- POWER SERIES.}\end{center} \TocLine{8.I}{I.}{--- Uniformly convergent series}{195} \TocLine{8.II}{II.}{--- Series arranged in increasing integral powers of the variable}{199} \needspace{6\baselineskip}\begin{center}{\normalsize CHAPTER IX.}\par{\small TRIGONOMETRIC SERIES.}\end{center} \TocLine{9.I}{I.}{--- General remarks. --- Dirichlet's integral}{215} \TocLine{9.II}{II.}{--- The Fourier series. --- Order of magnitude of the coefficients. --- Its uniform convergence}{227} \TocLine{9.III}{III.}{--- On the most general trigonometric series. --- Mr. Cantor's theorem}{239} \TocLine{9.IV}{IV.}{--- The Poisson integral. --- Approximate representation of functions}{248} \needspace{6\baselineskip}\begin{center}{\normalsize CHAPTER X.}\par{\small MULTIPLE SERIES.}\end{center} \TocLine{10.I}{I.}{--- General remarks on multiple series. --- Cauchy's theorem}{264} \TocLine{10.II}{II.}{--- Some applications}{270} \TocLine{10.III}{III.}{--- Examples of multiple series in which the integers are not arbitrary}{280} \needspace{6\baselineskip}\begin{center}{\large PART THREE.}\par {\normalsize Geometric applications of infinitesimal calculus.}\par\vspace{0.6em} {\normalsize CHAPTER XI.}\par{\small THEORY OF ENVELOPES. --- RULED SURFACES. CONGRUENCES AND COMPLEXES.} \end{center} \TocLine{11.I}{I.}{--- Theory of envelopes. --- Developable surfaces}{289} \TocLine{11.II}{II.}{--- Ruled surfaces. --- Line congruences}{301} \TocLine{11.III}{III.}{--- General remarks on complexes. --- Linear complexes}{311} \needspace{6\baselineskip}\begin{center}{\normalsize CHAPTER XII.}\par{\small THEORY OF CONTACT. --- CURVATURE.}\end{center} \TocLine{12.I}{I.}{--- Contact of plane curves}{318} \TocLine{12.II}{II.}{--- Curvature of plane curves. --- Evolutes and involutes}{326} \TocLine{12.III}{III.}{--- Contact of space curves. --- Contact of curves and surfaces}{335} \TocLine{12.IV}{IV.}{--- Remarks on algebraic space curves; Cayley's formulas. --- Curves whose tangents belong to a linear complex}{348} \needspace{6\baselineskip}\begin{center}{\normalsize CHAPTER XIII.}\par{\small CURVATURE AND TORSION OF SPACE CURVES.}\par{\small FUNDAMENTAL FORMULAS.}\end{center} \TocLine{13.I}{I.}{--- Curvature and torsion of space curves. --- Center of curvature}{360} \TocLine{13.II}{II.}{--- Frenet's formulas. --- Some applications}{365} \TocLine{13.III}{III.}{--- Evolutes of space curves. --- Helices. --- Spherical curves}{371} \needspace{6\baselineskip}\begin{center}{\normalsize CHAPTER XIV.}\par{\small CURVES DRAWN ON A SURFACE.}\end{center} \TocLine{14.I}{I.}{--- Curvature of curves drawn on a surface. --- Euler's and Meusnier's theorems}{380} \TocLine{14.II}{II.}{--- Lines of curvature. --- General properties and equations}{387} \TocLine{14.III}{III.}{--- Joachimsthal's theorem. --- Dupin's theorem}{394} \TocLine{14.IV}{IV.}{--- A surface that is the envelope of spheres. --- Dupin's cyclide}{399} \TocLine{14.V}{V.}{--- General remarks on asymptotic lines. --- A few examples}{404} \TocLine{14.VI}{VI.}{--- Asymptotic lines of certain ruled surfaces}{410} \needspace{6\baselineskip}\begin{center}{\normalsize CHAPTER XV.}\par{\small APPLICABLE SURFACES. --- CONFORMAL REPRESENTATION.}\par{\small GEOGRAPHICAL MAPS.}\end{center} \TocLine{15.I}{I.}{--- Expression for the square of the element of arc on a surface}{420} \TocLine{15.II}{II.}{--- Conformal representation of a plane on a plane}{429} \TocLine{15.III}{III.}{--- A few examples of conformal representation. --- On linear substitutions}{435} \TocLine{15.IV}{IV.}{--- Map of a surface}{451} \needspace{6\baselineskip}\begin{center}{\small END OF THE TABLE OF CONTENTS OF VOLUME I.}\end{center}
\clearpage
\Unit{c1}
\Folio{1}%
\BookHead{TREATISE\\ON ANALYSIS.}{VOLUME I.}
\PartHead{PART ONE.}{SINGLE AND MULTIPLE INTEGRALS.}
\ChapHead{CHAPTER I.}{DEFINITE INTEGRALS.}

\Unit{1.I}
\begin{headc}\textbf{I. --- Definition of the definite integral, its fundamental properties.}\end{headc}

\Para{1.} Integral calculus was born the day the following question was asked: given a function $f(x)$, is there a function with $f(x)$ as its derivative, that is, a function such that
\begin{equation}
\frac{dy}{dx}=f(x).
\tag{1}
\end{equation}
The first answer to this question was a geometric representation that has no value in itself, but nonetheless led to great advances in science. One drew
\Folio{2}%
the curve $y=f(x)$ and considered the area between that curve, the $x$-axis, and two lines parallel to the $y$-axis, one fixed and the other variable; it was shown that the area, regarded as a function of the abscissa $x$ of this last ordinate, is a function of $x$ with $f(x)$ as its derivative. Clearly, unless we accept the notion of area as a primitive notion, this is not a rigorous answer to the problem.

We shall suppose that $f(x)$ is a continuous function of $x$ between the limits within which that variable will remain. The following considerations lead naturally to the analytical expression that plays the essential role in integral calculus.

Let us suppose for a moment that there is a function $y$ satisfying relation (1), with $y$ taking the value $y_0$ for $x=a$ and the value $\mathrm{Y}$ for $x=b$. Divide the interval $(a,b)$ into $n$ intervals, and let $x_1,x_2,\ldots,x_{n-1}$ be the values of $x$ at the points of subdivision; we shall write $y_1,y_2,\ldots,y_{n-1}$ for the corresponding values of $y$. If the interval $x_1-a$ is small enough, the quotient $\frac{y_1-y_0}{x_1-a}$ differs little from $f(a)$, and we write the approximate relations
\begin{align*}
y_1-y_0&=(x_1-a)f(a),\\
y_2-y_1&=(x_2-x_1)f(x_1),\\
&\cdots\cdots\cdots\cdots\cdots\cdots,\\
\mathrm{Y}-y_{n-1}&=(b-x_{n-1})f(x_{n-1}).
\end{align*}
Adding corresponding sides gives
\[
\mathrm{Y}-y_0=(x_1-a)f(a)+(x_2-x_1)f(x_1)+\cdots+(b-x_{n-1})f(x_{n-1}),
\]
an approximate equality, but one that will presumably be closer to exact the greater the number of intervals, as each of them tends to zero. We are thus led, given the continuous function $f(x)$, \emph{to study the sum}
\[
(x_1-a)f(a)+\cdots+(b-x_{n-1})f(x_{n-1}).
\]

\Para{2.} In this study we shall rely on the following lemma, in which by the \emph{oscillation} of a continuous function in an interval we shall mean the difference between the greatest and the least of the values it takes in that interval.

\Folio{3}%
Take an interval $(a,b)$, with $a<b$ for definiteness, and a function $f(x)$ continuous in that interval. Given a positive number $\varepsilon$, however small, \emph{we can always find a positive quantity $\delta$ such that, in every interval contained in $(a,b)$ and shorter than $\delta$, the oscillation of the function is less than $\varepsilon$}.

This follows immediately from continuity. Suppose the interval $(a,b)$ is divided into a certain number of equal parts, each of these into the same number of parts, and so on. I say that we shall reach intervals in each of which the oscillation of $f(x)$ is less than $\frac{\varepsilon}{2}$. Indeed, suppose our lemma were false; what would happen? No matter how far we carried the subdivision, there would be at least one interval in which the oscillation was greater than $\frac{\varepsilon}{2}$, within that interval another in which the oscillation was again greater than $\frac{\varepsilon}{2}$, and so on. Since these intervals are contained in one another and tend to zero, their endpoints must tend to the same limiting point $\alpha$; we thus conclude that the oscillation of the function would be greater than $\frac{\varepsilon}{2}$ in an interval $(\alpha-h,\alpha+h)$, with $h$ as small as we like, which is impossible since the function is continuous. Now $\alpha$ might coincide with $a$ or $b$, but the argument still applies.

With this rule of subdivision, then, we will reach a stage at which the oscillation in each interval is less than $\frac{\varepsilon}{2}$; if we take for $\delta$ the length of such an interval, this number will satisfy the conditions of the lemma, since an interval of length $\delta$ will always consist of at most two parts, in each of which the oscillation is less than $\frac{\varepsilon}{2}$.

With this in hand we can prove the following fundamental theorem:

\noindent\textsc{Theorem}. --- \emph{The sum}
\[
(x_1-a)f(a)+\cdots+(b-x_{n-1})f(x_{n-1})
\]
\Folio{4}%
\emph{tends to a limit as all the intervals $(x_{i+1},x_i)$ tend to zero under any rule whatever, while their number increases without bound.}

Let us begin with a rule of subdivision in which we go from one subdivision to the next by splitting each of the intervals. We shall put
\[
x_{i+1}-x_i=\delta_{i+1},
\]
and denote by $\mathrm{M}_{i+1}$ and $m_{i+1}$ the maximum and minimum of $f(x)$ in that interval. Then the two sums that bracket the sum in question,
\begin{align*}
\mathrm{M}_1\delta_1+\mathrm{M}_2\delta_2+\cdots+\mathrm{M}_n\delta_n,\\
m_1\delta_1+m_2\delta_2+\cdots+m_n\delta_n
\end{align*}
each have a limit, since the first keeps decreasing and the second keeps increasing. Moreover, the two limits are equal, for if we take a subdivision in which all the intervals are shorter than $\delta$, we shall have $\mathrm{M}_i-m_i<\varepsilon$, and the difference between the two sums will be less than
\[
\varepsilon(\delta_1+\delta_2+\cdots+\delta_n)\quad \text{or}\quad \varepsilon(b-a).
\]
Since $\varepsilon$ is arbitrary, the difference between the two limits is less than any given number and is therefore exactly zero. Let $\mu$ be the value of this limit. We now have to show that any other rule of subdivision leads to the same limit.

Take a system of intervals $x,(a,x_1,\ldots,x_{n-1},b)$ from the rule of subdivision that gave us the limit $\mu$; we may and do assume that all these intervals are shorter than $\delta$. Now take another rule of subdivision and, within it, a system of intervals $y,(a,y_1,\ldots,b)$ for which the largest of the $y$ intervals is shorter than the smallest of the $x$ intervals. Between any two consecutive values of $x$ there will be at least one value of $y$. Let us write all the values of $x$ and $y$ on the same line:
\[
a,y_1,y_2,\ldots,y_\mu,x_1,y_{\mu+1},\ldots,y_\nu,x_2,y_{\nu+1},\ldots,b.
\]
Let $\mathrm{S}_x$ and $\mathrm{S}_y$ be the sums for the subdivisions $x$ and $y$.

\Folio{5}%
We can write $\mathrm{S}_y$ as follows:
\[
\begin{aligned}
&(y_1-a)f(a)+(y_2-y_1)f(y_1)+\cdots+(y_\mu-y_{\mu-1})f(y_{\mu-1})+(x_1-y_\mu)f(y_\mu)\\
&+(y_{\mu+1}-x_1)f(y_\mu)+\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots+(x_2-y_\nu)f(y_\nu)\\
&+(y_{\nu+1}-x_2)f(y_\nu)+\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\ &\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots
\end{aligned}
\]
Since $f(y_1),\ldots,f(y_\mu)$ differ from $f(a)$ by less than $\varepsilon$, the first line can be written in the form
\[
f(a)(x_1-a)+\mathrm{R}_1\quad \text{with}\quad |\mathrm{R}_1|<\varepsilon(x_1-a)
\]
(the notation $|a|$ denoting the absolute value of $a$); similarly, the second line can be written
\[
f(x_1)(x_2-x_1)+\mathrm{R}_2\quad \text{with}\quad |\mathrm{R}_2|<\varepsilon(x_2-x_1),
\]
and so on. So if we form the difference $\mathrm{S}_x-\mathrm{S}_y$, we shall obviously have
\[
|\mathrm{S}_x-\mathrm{S}_y|<\varepsilon(b-a).
\]
Now $\mathrm{S}_x$ tends to the limit $\mu$; it follows that beyond a certain point $\mathrm{S}_y$ differs from $\mu$ by as little as we please, that is, it has $\mu$ as its limit, as we wanted to show.

The limit whose existence we have just proved is called a \emph{definite integral} and is represented by the symbol
\[
\int_a^b f(x)\,dx,
\]
which is read: sum from $a$ to $b$ of $f(x)\,dx$.

The sign $\int$ recalls that this limit comes from sums; the letter $x$ under the integral sign can be replaced by any other letter; the expression $\int_a^b f(y)\,dy$ is identical to the preceding one.

For definiteness we assumed $a<b$, but obviously we can prove the existence of the integral in just the same way when $a$ is greater than $b$.

\Para{3.} Instead of considering the preceding sum, we could have considered%
\Folio{6}%
the more general expression
\[
(x_1-a)f(a+\theta_1\delta_1)+(x_2-x_1)f(x_1+\theta_2\delta_2)+\cdots+(b-x_{n-1})f(x_{n-1}+\theta_n\delta_n),
\]
with the quantities $\theta$ chosen arbitrarily between zero and one. Whatever the $\theta$ may be, the limit of this sum will be the same as before. For if the intervals are assumed to be shorter than $\delta$, this sum differs from the preceding one by less than $\varepsilon(b-a)$, and the assertion becomes evident.

The following remarks follow immediately from the definition of the integral. First we have
\[
\int_a^b f(x)\,dx+\int_b^a f(x)\,dx=0,
\]
since the elements of the two sums are equal in pairs and have opposite signs.

More generally, we have
\[
\int_a^b f(x)\,dx+\int_b^c f(x)\,dx+\int_c^a f(x)\,dx=0,
\]
just as in geometry we have $ab+bc+ca=0$ when we take account of the rule of signs.

Suppose now that in the interval $(a,b)$ the continuous function $f(x)$ has a maximum $\mathrm{M}$ and a minimum $m$. The integral
\[
\int_a^b f(x)\,dx
\]
will lie between $\mathrm{M}(b-a)$ and $m(b-a)$, on noting that
\[
\int_a^b dx=b-a.
\]
We may therefore write
\[
\int_a^b f(x)\,dx=\mathrm{A}(b-a),
\]
with $\mathrm{A}$ between $\mathrm{M}$ and $m$. The function $f(x)$ will take the value $\mathrm{A}$ for at least one value $\xi$ between $a$ and $b$\footnote{A function $f(x)$ continuous in an interval actually attains its maximum and minimum in that interval, and takes every intermediate value. We will not dwell on these theorems, which are readily accepted; a proof can be found, for example, in Mr. Darboux's memoir on discontinuous functions (\emph{Annales de l'École Normale}, 1875).}; we
\Folio{7}%
thus have
\[
\int_a^b f(x)\,dx=f(\xi)(b-a),
\]
with $\xi$ between $a$ and $b$.

The preceding formula generalizes at once. Consider, in fact, the integral
\[
\int_a^b f(x)\varphi(x)\,dx
\tag{2}
\]
and \emph{assume that $\varphi(x)$ is positive} between the limits of the integral. Again let $\mathrm{M}$ and $m$ denote the maximum and minimum of $f(x)$; we shall have
\begin{align*}
\mathrm{M}\varphi(a)(x_1-a)&>f(a)\varphi(a)(x_1-a)>m\varphi(a)(x_1-a),\\
\mathrm{M}\varphi(x_1)(x_2-x_1)&>f(x_1)\varphi(x_1)(x_2-x_1)>m\varphi(x_1)(x_2-x_1),\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
\mathrm{M}\varphi(x_{n-1})(b-x_{n-1})&>f(x_{n-1})\varphi(x_{n-1})(b-x_{n-1})>m\varphi(x_{n-1})(b-x_{n-1}),
\end{align*}
if we assume, for definiteness, that $a$ is less than $b$.

Adding corresponding sides and passing to the limit, we see that integral (2) lies between
\[
\mathrm{M}\int_a^b \varphi(x)\,dx \quad \text{and}\quad m\int_a^b \varphi(x)\,dx.
\]
We may therefore write
\[
\int_a^b f(x)\varphi(x)\,dx=f(\xi)\int_a^b \varphi(x)\,dx,
\]
with $\xi$ between $a$ and $b$.

\bigskip
\Unit{1.II} \begin{headc} \textbf{II. --- A function whose derivative is a given function.}\par \textbf{Geometric applications.} \end{headc}

\Para{4.} We can now answer precisely the question we asked at the beginning of this chapter. Let
\Folio{8}%
$f(x)$ be a continuous function in an interval $(a,b)$; with $x$ in this interval, the integral
\[
\int_a^x f(y)\,dy
\]
is a well-defined quantity that depends on the upper limit $x$; this integral is therefore a function of $x$, $\mathrm{F}(x)$, and we shall prove that it has $f(x)$ as its derivative. For we have
\[
\mathrm{F}(x+h)-\mathrm{F}(x)=\int_x^{x+h} f(y)\,dy=h f(\xi),
\]
with $\xi$ between $x$ and $x+h$. It follows first that the function $\mathrm{F}(x)$ is continuous; we have next
\[
\frac{\mathrm{F}(x+h)-\mathrm{F}(x)}{h}=f(\xi),
\]
and, on letting $h$ tend to zero, we see that the left-hand side has a limit, namely $f(x)$. Thus we have
\[
\mathrm{F}'(x)=f(x),
\]
\emph{and the existence of a continuous function $\mathrm{F}(x)$ whose derivative is a given continuous function $f(x)$ is proved.}

\Para{5.} If by any method we have found a continuous function $\mathrm{F}(x)$ with derivative $f(x)$, this function differs only by a constant $\mathrm{C}$ from the definite integral
\[
\int_a^x f(y)\,dy,
\]
since the integral has the same derivative as $\mathrm{F}(x)$. Thus we have
\[
\mathrm{F}(x)=\int_a^x f(y)\,dy+\mathrm{C}.
\]
In particular, taking $x=a$ gives $\mathrm{F}(a)=\mathrm{C}$; hence
\[
\mathrm{F}(x)-\mathrm{F}(a)=\int_a^x f(y)\,dy;
\tag{3}
\]
and if we put $x=b$,
\[
\mathrm{F}(b)-\mathrm{F}(a)=\int_a^b f(y)\,dy,
\]
\Folio{9}%
a formula that is fundamental to the calculation of definite integrals.

From this formula and the one proved in § 3,
\[
\int_a^b f(x)\,dx=f(\xi)(b-a),
\]
we infer the theorem often called the \emph{mean value theorem}. Indeed, let $\mathrm{F}(x)$ be a continuous function with derivative $f(x)$; then
\[
\mathrm{F}(b)-\mathrm{F}(a)=(b-a)\mathrm{F}'(\xi):
\]
this is the mean value theorem. This argument proves it for a continuous function $\mathrm{F}(x)$ whose derivative $\mathrm{F}'(x)$ is itself continuous.

As we know, Mr. Bonnet's proof, now given in all Special Mathematics courses, does not require the derivative to be continuous, but only that it exist and be finite.

\Para{6.} An important remark concerns the case in which the function $\mathrm{F}(x)$ has several branches, as happens for the circular functions $\operatorname{arc\,sin}x$, $\operatorname{arc\,tang}x$. To avoid any difficulty we must start from formula (3). We take one of the values of $\mathrm{F}(a)$; for $x$ close to $a$, in the cases that occur most often there will be only one value of $\mathrm{F}(x)$ close to the one chosen for $\mathrm{F}(a)$. We can thus work out, step by step and without ambiguity, the value to take for $\mathrm{F}(x)$ as $x$ varies from $a$ to $b$. Take, for example,
\[
f(x)=\frac{1}{1+x^2},
\]
we may put
\[
\mathrm{F}(x)=\operatorname{arc\,tang}x.
\]
Of the different branches of $\operatorname{arc\,tang}x$, choose the one that vanishes at $x=0$; we then have
\[
\int_0^b \frac{dx}{1+x^2}=\operatorname{arc\,tang} b,
\]
where $\operatorname{arc\,tang}b$ is the value of $\operatorname{arc\,tang}x$ obtained by following
\Folio{10}%
continuously, from $x=0$ to $x=b$, the branch of $\operatorname{arc\,tang}x$ that vanishes at $x=0$; hence in the preceding formula $\operatorname{arc\,tang}b$ represents the arc between $-\frac{\pi}{2}$ and $+\frac{\pi}{2}$ whose tangent is $b$.

\Para{7.} The definite integral
\[
\int_a^b f(x)\,dx \qquad (a<b)
\]
has a geometric interpretation. Consider the curve $y=f(x)$ and suppose first that $f(x)$ is positive as $x$ varies between $a$ and $b$. Each term of the sum
\[
\Sigma f(x_i)(x_{i+1}-x_i)
\]
represents a rectangle of height $f(x_i)$ and base $(x_{i+1}-x_i)$; if we agree to call the limit of the sum of these rectangles the \emph{area} bounded by the curve, the $x$-axis, and the two lines $x=a$, $x=b$, we can say that the definite integral represents an area. If $f(x)$ is not always positive from $a$ to $b$, we see at once that, still assuming $a<b$, the preceding integral represents the area between the ordinates $x=a$ and $x=b$, provided that we count as negative the parts of the area below the axis $\mathrm{O}x$. If $a>b$, it is instead the parts of the area above $\mathrm{O}x$ that we must count as negative, and the others as positive.

A further, more important remark concerns the case in which the function $f(x)$ jumps from one value to another, as the figure shows. At $x=c$, $f(x)$ jumps
\Folio{11}%
from $c\mathrm{C}$ to $c\mathrm{D}$. The definite integral still has a precise meaning: it represents the sum of the two areas, understood as just described, $\mathrm{AC}ac$ and $\mathrm{DB}cb$. We are thus led to broaden our notion of the definite integral, since we see that $f(x)$, though in general continuous, can have between $a$ and $b$ a finite number of discontinuities of the kind described without the integral ceasing to have a precise meaning.

\figone

If we now consider the integral
\[
\mathrm{F}(x)=\int_a^x f(x)\,dx,
\]
it will be a continuous function of $x$ and will have $f(x)$ as its derivative, as we have said, at the values of $x$ for which $f(x)$ is continuous. At a value like $x=c$, by contrast, this function will have no derivative, since the ratio
\[
\frac{\mathrm{F}(c+h)-\mathrm{F}(c)}{h}
\]
tends to the limit $\mathrm{C}c$ or the limit $\mathrm{D}c$, according as $h$ tends to zero through negative or positive values.

\Para{8.} As a second geometric application of the notion of the definite integral, let us define \emph{the length of an arc of a curve}. Take a space curve given by the three equations
\[
x=f(t),\qquad y=\varphi(t),\qquad z=\psi(t),
\]
and suppose that, as $t$ varies from $a$ to $b$ ($a<b$), the point $(x,y,z)$ traces an arc $\mathrm{AB}$ of this curve, always moving in the same direction. The functions $f$, $\varphi$, and $\psi$ and their derivatives $f'$, $\varphi'$, and $\psi'$ are assumed continuous from $a$ to $b$.

Now take on the arc $\mathrm{AB}$ the points $\mathrm{A}_1,\mathrm{A}_2,\ldots,\mathrm{A}_{n-1}$ corresponding to the values $t_1,t_2,\ldots,t_{n-1}$ of the parameter $t$, and consider the polygonal path $\mathrm{A}\mathrm{A}_1\mathrm{A}_2\ldots \mathrm{A}_{n-1}\mathrm{B}$. We shall see that the length of this polygonal path tends to a limit as all its sides tend to zero and their number increases without bound: this will be the length of the arc. Indeed, the side $\mathrm{A}_i\mathrm{A}_{i+1}$ is given by
\[
c_i=\sqrt{[f(t_{i+1})-f(t_i)]^2+[\varphi(t_{i+1})-\varphi(t_i)]^2+[\psi(t_{i+1})-\psi(t_i)]^2};
\]
\Folio{12}%
and we have
\[
f(t_{i+1})-f(t_i)=(t_{i+1}-t_i)[f'(t_i)+\varepsilon_i],
\]
with analogous equalities for $\varphi$ and $\psi$. Now if all the intervals $t_{i+1}-t_i$ are small enough, \emph{all} the quantities $\varepsilon_i$ will be smaller in absolute value than any quantity given in advance (by the lemma of § 2): we can therefore write
\[
c_i=(t_{i+1}-t_i)\left[\sqrt{f'^2(t_i)+\varphi'^2(t_i)+\psi'^2(t_i)}+\rho_i\right],
\]
and \emph{all} the $\rho_i$ are less in absolute value than a quantity $\varepsilon$ given in advance, if all the intervals are small enough. We then have
\[
\Sigma c_i=\Sigma (t_{i+1}-t_i)\sqrt{f'^2(t_i)+\varphi'^2(t_i)+\psi'^2(t_i)}+\Sigma \rho_i(t_{i+1}-t_i):
\]
the first sum has the limit
\[
\int_a^b \sqrt{f'^2(t)+\varphi'^2(t)+\psi'^2(t)}\,dt;
\]
the second tends to zero, since its absolute value is less than $\varepsilon(b-a)$.

To sum up, we have
\[
s=\int_a^b \sqrt{f'^2(t)+\varphi'^2(t)+\psi'^2(t)}\,dt.
\]
If we put $t$ in place of $b$ as the upper limit, $s$ becomes a function of $t$, and to express the differential $ds$ we have \emph{the fundamental formula}
\[
ds^2=dx^2+dy^2+dz^2.
\]
Take as an example a cycloid, the plane curve obtained as follows: a circle of radius $\mathrm{R}$ rolls along a fixed straight line, and every point on the circle describes a cycloid.

Let the tracing point start at the origin of coordinates on the fixed line, which we take as the $x$-axis. If $\theta$ is the angle through which the radius to the point, fixed on the circle, that traces the curve has turned,
\Folio{13}%
the coordinates of this point will be
\[
x=\mathrm{R}(\theta-\sin\theta),
\qquad
 y=\mathrm{R}(1-\cos\theta).
\]
The formula
\[
ds^2=dx^2+dy^2
\]
gives us
\[
ds^2=4\mathrm{R}^2\sin^2\frac{\theta}{2}\,d\theta^2,
\]
and hence
\[
ds=2\mathrm{R}\sin\frac{\theta}{2}\,d\theta,
\]
if, with $\theta$ between $0$ and $2\pi$, we want $s$ and $\theta$ to increase together. Measuring arcs from the origin, we shall therefore have
\[
s=4\mathrm{R}\left(1-\cos\frac{\theta}{2}\right).
\]

\Unit{1.III} \begin{headc} \textbf{III. --- Integration by parts. --- Taylor's formula.}\par \textbf{Change of variable.} \end{headc}

\Para{9.} We have just seen that, given a continuous function $f(x)$, there is always a continuous function with $f(x)$ as its derivative; we know, moreover, that any two continuous functions with the same derivative differ only by a constant. As for actually finding this function, it cannot in general be done: integration usually leads to a new transcendental function that cannot be expressed in terms of functions already introduced in mathematical analysis. We see, then, from the very beginning of integral calculus, an unlimited number of new functions arise through integration. We shall soon study some particular cases, taking very simple functions for $f(x)$.

The method known as integration \emph{by parts} lets us transform one integral into another, which often makes it easier to find the integral explicitly. Take the integral
\[
\int_a^b u\frac{dv}{dx}\,dx,
\]
where $u$ and $v$ are two continuous functions of $x$. Using
\Folio{14}%
the formula
\[
u\frac{dv}{dx}=\frac{d(uv)}{dx}-v\frac{du}{dx},
\]
we have at once, on multiplying by $dx$ and integrating from $a$ to $b$,
\[
\int_a^b u\frac{dv}{dx}\,dx=(uv)_a^b-\int_a^b v\frac{du}{dx}\,dx,
\]
where $(uv)_a^b$ is the difference between the values of the product $uv$ at $x=a$ and $x=b$. We see that evaluating either of the two integrals
\[
\int_a^b u\frac{dv}{dx}\,dx \quad \text{and}\quad \int_a^b v\frac{du}{dx}\,dx
\]
reduces to evaluating the other.

More generally, we can reduce either of the two integrals
\[
\int_a^b u\frac{d^n v}{dx^n}\,dx \quad \text{and}\quad \int_a^b v\frac{d^n u}{dx^n}\,dx,
\]
to the other, where $\frac{d^n u}{dx^n}$ and $\frac{d^n v}{dx^n}$ denote the derivatives of order $n$ of the functions $u$ and $v$ of $x$. We could see this easily by integrating by parts $n$ times in succession; but to put the final formula in a more elegant form, let us take, with Mr. Kronecker\footnote{\emph{Ueber eine bei Anwendung der partiellen Integration nützliche Formel} (\emph{Mémoires de l'Académie de Berlin}, 1884).}, two functions $f(x)$ and $g(x)$, and start from the identity
\[
\tag{4}
\left\{
\begin{aligned}
f^{(h)}(x)g^{(n-h)}(-x)-f^{(h-1)}(x)g^{(n-h+1)}(-x)\\
&=\frac{d}{dx}\left[f^{(h-1)}(x)g^{(n-h)}(-x)\right].
\end{aligned}
\right.
\]
In general, as usual, $f^{(n)}(x)$ denotes the derivative of order $n$ of $f(x)$, and $g^{(n)}(-x)$ the derivative of order $n$ of $g(x)$ with $x$ replaced by $-x$.

Put $h=1,2,\ldots,n$ in (4) in succession and add. We shall have
\[
f^{(n)}(x)g(-x)-f(x)g^{(n)}(-x)=\sum_{h=1}^{h=n}\frac{d}{dx}\left[f^{(h-1)}(x)g^{(n-h)}(-x)\right],
\]
\Folio{15}%
and, on integrating between $a$ and $b$,
\[
\int_a^b f^{(n)}(x)g(-x)\,dx-\int_a^b f(x)g^{(n)}(-x)\,dx
=\sum_{h=1}^{h=n}\left[f^{(h-1)}(x)g^{(n-h)}(-x)\right]_a^b.
\]
The evaluation of the second integral is thus reduced to that of the first.

\Para{10.} Let us give two applications of the preceding formula. Put
\[
f(x)=\mathrm{F}'(x),\qquad g(x)=\frac{(x+b)^n}{1.2\ldots n};
\]
we shall have
\[
\begin{aligned}
&\int_a^b \mathrm{F}^{(n+1)}(x)\frac{(b-x)^n}{1.2\ldots n}\,dx-\int_a^b \mathrm{F}'(x)\,dx\\
&\quad =\sum_{h=1}^{h=n}\left[\mathrm{F}^{(h)}(x)\frac{(b-x)^h}{1.2\ldots h}\right]_a^b
=-\sum_{h=1}^{h=n}\mathrm{F}^{(h)}(a)\frac{(b-a)^h}{1.2\ldots h},
\end{aligned}
\]
and on expanding,
\[
\mathrm{F}(b)=\mathrm{F}(a)+(b-a)\mathrm{F}'(a)+\cdots+\frac{(b-a)^n}{1.2\ldots n}\mathrm{F}^{(n)}(a)+\int_a^b \mathrm{F}^{(n+1)}(x)\frac{(b-x)^n}{1.2\ldots n}\,dx.
\]
\emph{This is Taylor's formula}. The remainder appears in the form of a definite integral. It is easy to put this remainder in its usual form, using the theorem proved in § 3. Indeed, we can write
\[
\int_a^b \mathrm{F}^{(n+1)}(x)\frac{(b-x)^n}{1.2\ldots n}\,dx
=\mathrm{F}^{(n+1)}(\xi)\int_a^b \frac{(b-x)^n}{1.2\ldots n}\,dx
=\mathrm{F}^{(n+1)}(\xi)\frac{(b-a)^{n+1}}{1.2\ldots n\,(n+1)},
\]
with $\xi$ between $a$ and $b$.

For a second application we shall take
\[
g(x)=(x+a)^n(x+b)^n;
\]
\Folio{16}%
the formula then reduces to
\[
\int_a^b f^{(n)}(x)(x-a)^n(x-b)^n\,dx-
\int_a^b f(x)g^{(n)}(-x)\,dx=0.
\]
The first term in this equation is zero if $f(x)$ is an otherwise arbitrary polynomial of degree $(n-1)$, and hence, on putting
\[
\mathrm{P}_n(x)=\mathrm{A}\frac{d^n(x-a)^n(x-b)^n}{dx^n},
\]
where $\mathrm{A}$ is a constant, we have
\[
\int_a^b f(x)\mathrm{P}_n(x)\,dx=0.
\]
$\mathrm{P}_n(x)$ is a polynomial of degree $n$, and $f(x)$, I repeat, denotes an arbitrary polynomial of degree $n-1$. The preceding equation expresses a remarkable property of the polynomial $\mathrm{P}_n(x)$ of degree $n$; we shall show that it determines the polynomial completely up to a factor. Indeed, suppose there is a second polynomial $\mathrm{Y}_n$ of degree $n$ such that
\[
\int_a^b f(x)\mathrm{Y}_n\,dx=0:
\]
we would then have, with $\mathrm{C}$ an arbitrary constant,
\[
\int_a^b (\mathrm{P}_n-\mathrm{C}\mathrm{Y}_n)f(x)\,dx=0.
\]
Now we can choose $\mathrm{C}$ so that $\mathrm{P}_n-\mathrm{C}\mathrm{Y}_n$ is of degree $n-1$. We may then take, since the polynomial $f(x)$ is arbitrary,
\[
f(x)=\mathrm{P}_n-\mathrm{C}\mathrm{Y}_n,
\]
and we would have
\[
\int_a^b (\mathrm{P}_n-\mathrm{C}\mathrm{Y}_n)^2\,dx=0,
\]
which necessarily implies that $\mathrm{P}_n-\mathrm{C}\mathrm{Y}_n=0$ for every value of $x$; \emph{so $\mathrm{Y}_n$ differs from $\mathrm{P}_n$ only by a constant factor.}

\Folio{17}%
In particular we shall have
\[
\int_a^b \mathrm{P}_m\mathrm{P}_n\,dx=0 \qquad \text{if}\quad m\ne n.
\]
From this equality alone we can deduce a remarkable relation among three consecutive polynomials $\mathrm{P}_n$. To determine these polynomials completely, suppose that the leading coefficient of each polynomial is one. We shall obviously have
\[
x\mathrm{P}_n=\mathrm{P}_{n+1}+\mathrm{C}_0\mathrm{P}_n+\cdots+\mathrm{C}_n\mathrm{P}_0,
\]
with the constants $\mathrm{C}$ determined by the identity itself. I say that
\[
\mathrm{C}_2=\mathrm{C}_3=\cdots=\mathrm{C}_n=0.
\]
Indeed, multiply both sides of the identity by $\mathrm{P}_{n-2}\,dx$ and integrate from $a$ to $b$: we shall have
\[
\mathrm{C}_2\int_a^b \mathrm{P}_{n-2}^{2}\,dx=0.
\]
The multiplier of $\mathrm{C}_2$, being a sum of quantities of the same sign, is not zero; so we must have $\mathrm{C}_2=0$. Similarly, we can see that $\mathrm{C}_3,\ldots,\mathrm{C}_n$ are zero by multiplying the identity written above by $\mathrm{P}_{n-3},\ldots,\mathrm{P}_0$. This leaves
\[
x\mathrm{P}_n=\mathrm{P}_{n+1}+\mathrm{C}_0\mathrm{P}_n+\mathrm{C}_1\mathrm{P}_{n-1}:
\]
the relation among three consecutive polynomials $\mathrm{P}_{n-1}, \mathrm{P}_n, \mathrm{P}_{n+1}$ that we wanted to find, and one that is fundamental to the theory of these polynomials.

\Para{11.} A change of variable can often be useful in a definite integral. Suppose, then, that in the integral
\[
\mathrm{I}=\int_a^b f(x)\,dx
\]
we regard $x$ as a function $\varphi(t)$ of a variable $t$. We shall first suppose that when $t$ varies continuously \emph{and always in one direction} from $t_0$ to $\mathrm{T}$, $x$ also varies
\Folio{18}%
continuously \emph{and always in one direction} from $a$ to $b$. If we substitute the variable $t$ for the variable $x$ in the summation, what new sum will represent the value of the integral?

To see this, divide the interval from $t_0$ to $\mathrm{T}$ into $n$ intervals corresponding to the values $t_1,t_2,\ldots,t_{n-1}$; let $x_1,x_2,\ldots,x_{n-1}$ be the corresponding values of $x$. By the mean value theorem we have
\[
\begin{aligned}
x_1-a&=(t_1-t_0)\varphi'(\theta_1),\\
x_2-x_1&=(t_2-t_1)\varphi'(\theta_2),\\
&\hspace{1.4em}\cdots\cdots\cdots\cdots\cdots\cdots\cdots,\\
b-x_{n-1}&=(\mathrm{T}-t_{n-1})\varphi'(\theta_n),
\end{aligned}
\]
where, in general, $\theta_i$ lies between $t_{i-1}$ and $t_i$. We shall denote by $\xi_i$ the value of $x$ corresponding to $t=\theta_i$: $\xi_i$ will lie between $x_{i-1}$ and $x_i$. I then form the sum
\[
(x_1-a)f(\xi_1)+(x_2-x_1)f(\xi_2)+\cdots+(b-x_{n-1})f(\xi_n),
\]
which becomes the integral $\mathrm{I}$ in the limit. We can write it as
\[
(t_1-t_0)\varphi'(\theta_1)f[\varphi(\theta_1)]+\cdots+(\mathrm{T}-t_{n-1})\varphi'(\theta_n)f[\varphi(\theta_n)],
\]
and as all the intervals tend to zero, this sum becomes
\[
\int_{t_0}^{\mathrm{T}}f[\varphi(t)]\varphi'(t)\,dt.
\]
Thus, to make a change of variable in a definite integral, we simply replace $x$ by $\varphi(t)$ and $dx$ by $\varphi'(t)dt$, and take as the new limits the values of $t$ corresponding to the original limits.

In what precedes we assumed that, as $t$ varied in one direction from $t_0$ to $\mathrm{T}$, $x$ also varied in one direction from $a$ to $b$. This restriction is unnecessary, provided that the function $f(x)$ is continuous on the whole set of values that $x=\varphi(t)$ takes as $t$ varies from $t_0$ to $\mathrm{T}$. Indeed, suppose that as $t$ varies continuously and always in one direction in this interval, the function $x=\varphi(t)$ first varies in one direction as the parameter goes from $t_0$ to $t_1$, and let $x_1=\varphi(t_1)$; then suppose that as $t$ goes on from $t_1$ to $t_2$, $x$ varies in a direction that again stays the same, but is different from the preceding one,
\Folio{19}%
from $x_1$ to $x_2=\varphi(t_2)$, and that finally, as $t$ varies from $t_2$ to $\mathrm{T}$, $x$ varies from $x_2$ to $b$ under the same conditions. The values $x_1$ and $x_2$ need not, for that matter, lie between $a$ and $b$. By what we have just proved we shall have
\[
\begin{aligned}
\int_a^{x_1} f(x)\,dx &= \int_{t_0}^{t_1} f(\varphi)\varphi'(t)\,dt,\\
\int_{x_1}^{x_2} f(x)\,dx &= \int_{t_1}^{t_2} f(\varphi)\varphi'(t)\,dt,\\
\int_{x_2}^{b} f(x)\,dx &= \int_{t_2}^{\mathrm{T}} f(\varphi)\varphi'(t)\,dt;
\end{aligned}
\]
and hence, on adding,
\[
\int_a^b f(x)\,dx=\int_{t_0}^{\mathrm{T}} f(\varphi)\varphi'(t)\,dt.
\]
This formula is therefore general.

We must not forget that, in what precedes, the function $x=\varphi(t)$ used to make the change of variable is a function of $t$ that has a single, perfectly definite value for each value of $t$ between $t_0$ and $\mathrm{T}$. Applying the preceding formula blindly, without remembering the conditions under which it was proved, can lead to absurd results. Take, for example,
\[
\int_{-1}^{+1}dx
\]
and make the change of variable $x^2=t$ without taking precautions. Since for $x=\pm1$ we have $t=1$, and since $dx=\frac{dt}{2\sqrt t}$, we shall be led to the integral
\[
\int_{+1}^{+1}\frac{dt}{2\sqrt t},
\]
that is, to \emph{zero}, which is absurd. It is plain that the conditions assumed earlier do not hold here.

\Unit{1.IV}
\Folio{20}%
\begin{headc} \textbf{IV. --- Extension of the notion of the definite integral. --- Cases in which the\\ function or the limits become infinite.} \end{headc}

\Para{12.} In our study of definite integrals we assumed that the function under the integral sign remained finite between the limits and at the limits themselves. We shall extend the notion of the definite integral by supposing that the function becomes infinite either at one of the limits or between them.

Consider, then, the integral
\[
\tag{5}
\int_a^b f(x)\,dx,
\]
where $f(x)$ is a real function of the real variable $x$, and suppose that this function, finite for every value of $x$ between $a$ and $b$, becomes infinite at $x=b$. When should we assign a meaning to this symbol? To answer the question, consider the integral
\[
\int_a^x f(x)\,dx,
\]
with its upper limit $x$ between $a$ and $b$: this integral has a perfectly definite meaning. If, as $x$ tends to $b$, this function of $x$ has a limit, that limit will be \emph{by definition} the value of integral (5). A simple example shows that such a limit can exist.

Indeed, take
\[
f(x)=\frac{1}{(b-x)^k},
\]
with $k$ positive; we shall have
\[
\int_a^x\frac{dx}{(b-x)^k}=\frac{(b-a)^{1-k}}{1-k}-\frac{(b-x)^{1-k}}{1-k}.
\]
If $k<1$, the right-hand side tends to a limit, and we can integrate $f(x)$ between the limits $a$ and $b$. If, on the other hand, $k>1$, the integral will have no limit at $x=b$. For definiteness, we shall assume $a<b$ from now on.

\Folio{21}%
\Para{13.} There is no general test for telling in which cases the integral will have a limit. We can find tests that apply more and more widely, but we cannot give a general one, any more than we can give a theorem that applies to every series and decides whether it converges. Here again, as in the theory of series, we shall compare the integral we are studying with one we know has a limit.

We gave a simple example a moment ago; let us now consider a more complicated case by supposing that the function $f(x)$ can be put, from $a$ to $b$, in the form
\[
f(x)=\frac{\varphi(x)}{(b-x)^k},
\]
where $\varphi(x)$ remains bounded near $b$ and at $x=b$ (though it need not, for that matter, have a definite value at $x=b$). I say that \emph{if $k$ is less than one, integral (5) will have a definite meaning}.

Take a value $\alpha$ between $a$ and $b$; if $x$ lies between $\alpha$ and $b$, we shall have
\[
\tag{6}
\int_a^x f(x)\,dx=\int_a^\alpha f(x)\,dx+\int_\alpha^x f(x)\,dx;
\]
the second integral can be written
\[
\begin{aligned}
\int_\alpha^x f(x)\,dx
&=\int_\alpha^x\frac{\varphi(x)\,dx}{(b-x)^k}\\
&=\varphi(\xi)\int_\alpha^x\frac{dx}{(b-x)^k}
=\varphi(\xi)\left[\frac{(b-\alpha)^{1-k}}{1-k}-\frac{(b-x)^{1-k}}{1-k}\right]:
\end{aligned}
\]
$\xi$ lies between $\alpha$ and $x$ (§ 3). By hypothesis $\varphi(\xi)$ is less in absolute value than a fixed quantity $\mathrm{M}$. The second term on the right-hand side of (6) is therefore less in absolute value than $\frac{\mathrm{M}(b-\alpha)^{1-k}}{1-k}$. Now, given a positive number $\varepsilon$ as small as we like, we can take $\alpha$ close enough to $b$ to satisfy the inequality
\[
\frac{\mathrm{M}(b-\alpha)^{1-k}}{1-k}<\varepsilon;
\]
\Folio{22}%
with $\alpha$ chosen in this way, the integral
\[
\mathrm{I}=\int_a^x f(x)\,dx,
\]
as $x$ varies between $\alpha$ and $b$, will lie between $\mathrm{A}+\varepsilon$ and $\mathrm{A}-\varepsilon$, if we put
\[
\mathrm{A}=\int_a^\alpha f(x)\,dx.
\]
Now, given a number $\varepsilon'$ less than $\varepsilon$, we choose $\alpha'$ between $\alpha$ and $b$ so that
\[
\frac{\mathrm{M}(b-\alpha')^{1-k}}{1-k}<\varepsilon'.
\]
As $x$ varies between $\alpha'$ and $b$, the integral $\mathrm{I}$ will necessarily remain both in the interval $(\mathrm{A}+\varepsilon,\mathrm{A}-\varepsilon)$ considered above and in the interval $(\mathrm{A}'+\varepsilon',\mathrm{A}'-\varepsilon')$, on putting
\[
\mathrm{A}'=\int_a^{\alpha'} f(x)\,dx.
\]
These two intervals necessarily have a common part smaller than the first of them, since $\mathrm{A}'$ lies in the interval $(\mathrm{A}-\varepsilon,\mathrm{A}+\varepsilon)$ and $\varepsilon'<\varepsilon$. If we now choose a sequence of numbers $\varepsilon$ decreasing and tending to zero, and consider these common parts in succession, we shall have a sequence of intervals contained in one another and tending to zero. Their endpoints therefore tend to a limiting point, and hence the integrals $\mathrm{A},\mathrm{A}',\ldots$ have a limiting value: this will be the value of the integral $\mathrm{I}$ at $x=b$. \emph{The theorem is therefore proved}.

To this theorem let us add a proposition that is in a way its converse, and that gives a case in which the integral has no limit. If $f(x)$ can be put in the form
\[
f(x)=\frac{\varphi(x)}{(b-x)^k},
\]
with $k$ greater than one and $\varphi(x)$ remaining, near $b$, greater than a positive quantity $\mathrm{M}$ or less than a
\Folio{23}%
negative quantity $-\mathrm{M}$, with $\mathrm{M}$ different from zero, \emph{the integral taken from $a$ to $b$ will have no meaning}.

The proof is immediate, for if we denote by $\alpha$ a value close enough to $b$, we shall have
\[
\int_\alpha^x f(x)\,dx
=\int_\alpha^x\frac{\varphi(x)\,dx}{(b-x)^k}
=\varphi(\xi)\left[\frac{(b-\alpha)^{1-k}}{1-k}-\frac{(b-x)^{1-k}}{1-k}\right]:
\]
the quantity in brackets increases without bound as $x$ tends to $b$, since $k$ is greater than 1; on the other hand, $\varphi(\xi)$ is greater than $\mathrm{M}$ in absolute value. So the integral will grow without bound.

\Para{14.} We have supposed that the function becomes infinite at a limit of the integral; if it becomes infinite at a value $c$ between $a$ and $b$, we split the definite integral into two others. Each of the integrals
\[
\int_a^c f(x)\,dx \qquad \text{and}\qquad \int_c^b f(x)\,dx
\]
\emph{must have a meaning}, and the integral from $a$ to $b$ is, \emph{by definition}, the sum of the two preceding integrals.

Let us add an important remark. If $f(x)$, discontinuous at $x=c$, is the derivative of a function $\mathrm{F}(x)$ that is continuous at that value and is single-valued, we shall have
\[
\int_a^c f(x)\,dx=\mathrm{F}(c)-\mathrm{F}(a),
\]
since this integral is the limit of $\mathrm{F}(c-\varepsilon)-\mathrm{F}(a)$ as the positive quantity $\varepsilon$ tends to zero. Likewise we shall have
\[
\int_c^b f(x)\,dx=\mathrm{F}(b)-\mathrm{F}(c),
\]
and finally
\[
\int_a^b f(x)\,dx=\mathrm{F}(b)-\mathrm{F}(a).
\]

\Para{15.} Let us now consider the case in which one of the limits of the integral, the upper limit for example, becomes infinite. Take
\Folio{24}%
the integral as before,
\[
\mathrm{I}=\int_a^x f(x)\,dx,
\]
with $f(x)$ a continuous function for every finite value of $x$ greater than $a$. If, as $x$ increases without bound, the successive values of this integral tend to a limit, we shall represent it by the symbol
\[
\int_a^\infty f(x)\,dx.
\]
A simple example is provided by $f(x)=\frac{1}{x^n}$. We have (we suppose $a>0$)
\[
\int_a^x\frac{dx}{x^n}=\frac{x^{-n+1}}{-n+1}-\frac{a^{-n+1}}{-n+1}.
\]
If $n>1$, the first term vanishes at $x=\infty$, and the integral has a limit. If, on the other hand, $n<1$, the integral will have no limit; the same holds for $n=1$, for integration then gives a logarithm.

Here, as before, comparing $f(x)$ with a function for which we know how the integral behaves as $x$ increases without bound leads to a test that will sometimes let us decide whether there is a limit or not. We can be brief after the explanations in § 13; by similar arguments we can prove the following two theorems:

\emph{If, for $x$ large enough, $f(x)$ can be put in the form $\frac{\varphi(x)}{x^n}$, with $\varphi(x)$ remaining less in absolute value than a fixed quantity and $n$ greater than one, the integral $\mathrm{I}$ will have a limit at $x=\infty$. Conversely, if $f(x)$ can be put in the preceding form, with $\varphi(x)$ from some value of $x$ onward always greater than a quantity $+\mathrm{M}$ or always less than a quantity $-\mathrm{M}$ ($\mathrm{M}$ not being zero), and with $n$ less than or equal to one, the integral will have no limit.}

\Para{16.} We shall often have to apply the theorems of §§ 13 and 15: when the function under the integral sign is algebraic,
\Folio{25}%
they always let us decide whether or not the integral in question has a limit. Thus, given an irreducible rational fraction $\frac{f(x)}{\mathrm{F}(x)}$, the integral
\[
\int^x \frac{f(x)}{\mathrm{F}(x)}\,dx
\]
will increase without bound as $x$ tends to a root of $\mathrm{F}(x)$. Indeed, let $b$ be a root of $\mathrm{F}(x)$; near $b$ the rational fraction can be put in the form
\[
\frac{\varphi(x)}{(b-x)^n},
\]
with $\varphi(x)$ finite and different from zero at $x=b$, and $n$ a positive integer at least equal to one.

Take instead
\[
\int^x \frac{\mathrm{P}(x)\,dx}{\sqrt{\mathrm{R}(x)}},
\]
where $\mathrm{P}$ and $\mathrm{R}$ denote two polynomials. As $x$ tends to a simple root $b$ of the polynomial $\mathrm{R}(x)$, we can write, near $x=b$,
\[
\frac{\mathrm{P}(x)}{\sqrt{\mathrm{R}(x)}}=\frac{\varphi(x)}{(b-x)^{\frac12}},
\]
with $\varphi(x)$ remaining finite at $x=b$. The exponent $k$ (§ 13) is $\frac12$ here, so the integral will have a meaning.

Here is another important remark about the case in which the upper limit increases without bound. When the integral $\mathrm{I}$ has a limit, $f(x)$ necessarily has zero as its limit as $x$ increases without bound, \emph{if indeed it has a limit at all}. For if $f(x)$ tended to a limit $\mathrm{M}\ne0$, this function would, from a certain value $a$ onward, be greater than a fixed number $\mathrm{M}_1$; hence
\[
\left|\int_a^x f(x)\,dx\right|>\mathrm{M}_1\int_a^x dx=\mathrm{M}_1(x-a),
\]
and the integral would increase without bound with $x$.

It is not necessary, however, for $f(x)$ to tend to a limit as $x$ increases without bound for the integral to have a meaning.

\Folio{26}%
This is shown by the following integral, famous in the theory of the diffraction of light:
\[
\int_0^\infty \sin x^2\,dx.
\]
This integral has a meaning even though $\sin x^2$ has no limit at $x=\infty$. We shall prove this by drawing the curve given by the equation
\[
y=\sin x^2,
\]
which consists of arcs lying alternately above and below the axis $\mathrm{O}x$. We shall show that the proposed integral has a limit by proving that the algebraic sum of the areas of the segments bounded by these arcs and the axis $\mathrm{O}x$ tends to a limit. These areas are alternately positive and negative, since they lie alternately above and below the $x$-axis. We therefore have an alternating series: we need only show that the areas decrease in absolute value and tend to zero. Now the integrals representing the $n^{\text{th}}$ and $(n+1)^{\text{th}}$ segments, in that order, are
\[
\int_{\sqrt{n\pi}}^{\sqrt{(n+1)\pi}}\sin x^2\,dx
\qquad \text{and}\qquad
\int_{\sqrt{(n+1)\pi}}^{\sqrt{(n+2)\pi}}\sin x^2\,dx.
\]
The second integral is smaller in absolute value than the first: for if we put $x^2=\pi+x'^2$, it becomes
\[
-\int_{\sqrt{n\pi}}^{\sqrt{(n+1)\pi}}\sin x^2\frac{x}{\sqrt{x^2+
\pi}}\,dx.
\]
Moreover, the segment of index $n$ tends to zero, since it is smaller than the expression
\[
\sqrt{(n+1)\pi}-\sqrt{n\pi}
\]
which tends to zero as $n$ increases without bound.

As another example of an integral for which a series of areas helps us prove that the limit exists, let us also mention
\[
\int_0^\infty \frac{\sin x}{x}\,dx.
\]

\Folio{27}%
Arguments like those we have just used make it easy to show that this integral has a meaning.

\Para{17.} Cauchy gave an elegant test for the convergence of certain series, connected with integrals whose upper limit becomes infinite.

Let $f(x)$ be a function that is positive from a certain value of $x$ onward, steadily decreasing and tending to zero as $x$ increases without bound. The curve $y=f(x)$ has the $x$-axis as an asymptote, and the integral
\[
\int_a^\infty f(x)\,dx
\]
may or may not have a meaning. If we now consider the series
\[
f(1)+f(2)+\cdots+f(n)+\cdots,
\]
\emph{this series will converge or diverge according as the preceding integral has a meaning or not.}

Indeed, if the integral $\int_a^x f(x)\,dx$ has a limit at $x=\infty$, then, since the sum of the inner rectangles built on a base of \emph{one} with heights $f(2), f(3),\ldots,f(n)$ is less than the area between the curve, the $x$-axis, and the line $x=1$, we know that the sum
\[
f(2)+f(3)+\cdots+f(n)
\]
stays below a fixed number, and the series therefore converges. We reason in the same way in the second case, but take the outer rectangles: the sum
\[
f(1)+f(2)+\cdots+f(n)
\]
is then greater than an area that increases without bound, so the series diverges.

For example, with
\[
f(x)=\frac{1}{x^p},\qquad p>0,
\]
\Folio{28}%
we must consider the integral
\[
\int_1^x\frac{dx}{x^p}:
\]
it tends to a limit at $x=\infty$ when $p>1$; the series with general term $\frac{1}{n^p}$ is then convergent. On the other hand it diverges if $p\le1$.

Take also the series studied by Abel (\emph{\OE uvres complètes}, vol. I, p. 399):
\[
\frac{1}{2\log2}+\cdots+\frac{1}{n\log n}+\cdots;
\]
it is divergent, for the integral
\[
\int_2^x\frac{dx}{x\log x}=\log\log x-\log\log2
\]
increases without bound with $x$. Abel cites this series as an example of a divergent series with positive terms,
\[
u_0+u_1+\cdots+u_n+\cdots,
\]
for which the product $nu_n$ has zero as its limit.

In the same vein, we can often determine the limit of expressions of the form
\[
\mathrm{S}_n^p=f(n)+f(n+1)+\cdots+f(n+p),
\]
as the integers $n$ and $p$ increase without bound, with the function $f(x)$ still satisfying the same conditions as above. If we look at the rectangles inside and outside the curve, we have at once the inequalities
\[
f(n)+\cdots+f(n+p-1)>\int_n^{n+p}f(x)\,dx,
\]
\[
f(n+1)+\cdots+f(n+p)<\int_n^{n+p}f(x)\,dx;
\]
so
\[
\int_n^{n+p}f(x)\,dx+f(n)>\mathrm{S}_n^p>\int_n^{n+p}f(x)\,dx+f(n+p),
\]
\Folio{29}%
and hence finding the limit of $\mathrm{S}_n^p$ comes down to finding
\[
\lim\int_n^{n+p}f(x)\,dx.
\]
For example, if $f(x)=\frac1x$, we have
\[
\mathrm{S}_n^p=\frac1n+\frac{1}{n+1}+\cdots+\frac{1}{n+p},
\]
and since
\[
\int_n^{p+n}\frac{dx}{x}=\log\left(1+\frac pn\right),
\]
as $p$ and $n$ increase without bound in such a way that
\[
\lim\frac pn=\alpha,
\]
we shall have
\[
\lim \mathrm{S}_n^p=\log(1+\alpha);
\]
in particular, if $p=n$, we see that the limit of
\[
\frac1n+\frac{1}{n+1}+\cdots+\frac{1}{2n}
\]
at $n=\infty$ is $\log2$.

\Unit{1.V} \begin{headc} \textbf{V. --- Differentiation under the integral sign.} \end{headc}

\Para{18.} In applications we shall often meet functions $\mathrm{F}(\alpha)$ of a variable $\alpha$ represented by definite integrals
\[
\int_a^b f(x,\alpha)\,dx,
\]
where $a$ and $b$ are either constants or functions of $\alpha$.

Let us find how to form the derivative of this expression with respect to $\alpha$.

We shall first suppose that $a$ and $b$ do not depend on $\alpha$. We then have
\[
\mathrm{F}(\alpha+\Delta\alpha)-\mathrm{F}(\alpha)=\int_a^b [f(x,\alpha+\Delta\alpha)-f(x,\alpha)]\,dx;
\]
\Folio{30}%
and hence
\[
\frac{\mathrm{F}(\alpha+\Delta\alpha)-\mathrm{F}(\alpha)}{\Delta\alpha}
=\int_a^b\frac{f(x,\alpha+\Delta\alpha)-f(x,\alpha)}{\Delta\alpha}\,dx.
\]
With this in hand, we shall first suppose that the function $f(x,\alpha)$ has a partial derivative $f'_\alpha(x,\alpha)$ with respect to $\alpha$, from which we conclude that
\[
\frac{\mathrm{F}(\alpha+\Delta\alpha)-\mathrm{F}(\alpha)}{\Delta\alpha}
=\int_a^b f'_\alpha(x,\alpha+\theta\Delta\alpha)\,dx,
\qquad 0<\theta<1.
\]
We shall next suppose that the function $f'_\alpha(x,\alpha)$ is such that, with $x$ \emph{arbitrary between $a$ and $b$}, we can choose a positive quantity $\eta$ such that for
\[
|\Delta\alpha|<\eta,
\]
we have
\[
|f'_\alpha(x,\alpha+\Delta\alpha)-f'_\alpha(x,\alpha)|<\varepsilon,
\]
where $\varepsilon$ is a positive quantity given in advance, as small as we like. Under these conditions we obviously have
\[
\mathrm{F}'(\alpha)=\int_a^b f'_\alpha(x,\alpha)\,dx.
\]
Thus, to form $\mathrm{F}'(\alpha)$, \emph{we need only differentiate $f(x,\alpha)$ with respect to $\alpha$ under the integral sign}.

The required condition will be met if the function $f(x,\alpha)$ has not only a first derivative but also a second derivative with respect to $\alpha$. For Taylor's formula gives
\[
f'_\alpha(x,\alpha+\Delta\alpha)-f'_\alpha(x,\alpha)=\Delta\alpha f''_{\alpha^2}(x,\alpha+\theta\Delta\alpha);
\]
so, assuming that $f''_{\alpha^2}$ is finite, we can satisfy the required inequality.

A second case to mention is the one in which the function $f'_\alpha(x,\alpha)$ of the two variables $x$ and $\alpha$ is continuous as a function of the two variables $x$ and $\alpha$ together, as $x$ varies between $a$ and $b$ and $\alpha$ in a certain interval $(a',b')$; this is what we shall prove later. We shall in fact need this point when we establish the notion of the double integral: for now we shall only state this property of a continuous function of two variables, which will be proved in Chapter IV (§ 2).

\Folio{31}%
So far we have assumed that $a$ and $b$ are constants; suppose now that they are functions of $\alpha$. We can reduce this case to the preceding one by a change of variable that makes the limits of integration constant. To this end put
\[
x=(b-a)t+a;
\]
the integral becomes
\[
\mathrm{F}(\alpha)=\int_0^1 f(x,\alpha)(b-a)\,dt.
\]
Applying the preceding rule gives
\[
\begin{aligned}
\mathrm{F}'(\alpha)&=\int_0^1\frac{\partial f}{\partial\alpha}(b-a)\,dt
+\int_0^1 f(x,\alpha)\left(\frac{db}{d\alpha}-\frac{da}{d\alpha}\right)dt\\
&\quad +\int_0^1\frac{\partial f}{\partial x}\left[\left(\frac{db}{d\alpha}-\frac{da}{d\alpha}\right)t+\frac{da}{d\alpha}\right](b-a)\,dt;
\end{aligned}
\]
returning to the variable $x$, we have
\[
\begin{aligned}
\mathrm{F}'(\alpha)&=\int_a^b\frac{\partial f}{\partial\alpha}\,dx
+\int_a^b f(x,\alpha)\left(\frac{db}{d\alpha}-\frac{da}{d\alpha}\right)\frac{dx}{b-a}\\
&\quad +\int_a^b\frac{\partial f}{\partial x}\left[\frac{\frac{db}{d\alpha}-\frac{da}{d\alpha}}{b-a}(x-a)+\frac{da}{d\alpha}\right]dx,
\end{aligned}
\]
or, equivalently,
\[
\begin{aligned}
\mathrm{F}'(\alpha)&=\int_a^b\frac{\partial f}{\partial\alpha}\,dx
+\frac{\frac{db}{d\alpha}-\frac{da}{d\alpha}}{b-a}
\int_a^b\left[f(x,\alpha)+(x-a)\frac{\partial f}{\partial x}\right]dx\\
&\quad+\frac{da}{d\alpha}\int_a^b\frac{\partial f}{\partial x}\,dx;
\end{aligned}
\]
the last two integrations can be performed at once, and we finally arrive at the formula
\[
\mathrm{F}'(\alpha)=\int_a^b\frac{\partial f}{\partial\alpha}\,dx+f(b,\alpha)\frac{db}{d\alpha}-f(a,\alpha)\frac{da}{d\alpha},
\]
which gives the rule of differentiation in the general case.

\Para{19.} The preceding rules essentially require that the
\Folio{32}%
function under the integral sign stay finite between the limits. Consider, for instance, the definite integral
\[
\int_0^\alpha\frac{dx}{\sqrt{x(\alpha-x)}},
\]
which has a definite value, but whose element becomes infinite at $x=0$ and at $x=\alpha$.

We cannot apply the rule for differentiating with respect to $\alpha$ to this expression: if we apply it, we get a difference of two infinite terms, which has no meaning.

If one of the limits of integration becomes infinite, applying the preceding rules can again lead to illusory results. Consider, for example, the integral
\[
\tag{7}
\int_0^\infty\frac{\sin\alpha x}{x}\,dx,
\]
where we shall assume $\alpha>0$; the change of variable $\alpha x=y$ reduces this integral to the following one
\[
\int_0^\infty\frac{\sin y}{y}\,dy,
\]
which, as we have said, has a perfectly definite meaning. Integral (7) therefore does not depend on $\alpha$; but if we differentiate it with respect to $\alpha$ by applying the rule, we find
\[
\int_0^\infty\cos\alpha x\,dx,
\]
an integral that has no meaning.

There is nothing surprising about this result. The hypotheses we made in proving the rule for differentiation under the integral sign amount to assuming that we can take $\Delta\alpha$ small enough for the quotient
\[
\frac{f(x,\alpha+\Delta\alpha)-f(x,\alpha)}{\Delta\alpha}
\]
to differ from $f'_\alpha(x,\alpha)$ by less than $\varepsilon$, and that this holds for every value of $x$ in the region of integration. Here, then, we would have to be able
\Folio{33}%
to choose $\Delta\alpha$ so that
\[
\frac{\sin(\alpha+\Delta\alpha)x-\sin\alpha x}{x.\Delta\alpha}=\cos\alpha x+\eta,
\qquad |\eta|<\varepsilon
\]
for every positive value of $x$; now when $x$ is very large, the left-hand side is very small, while the right-hand side is indeterminate.

Thus, when the function or the limits become infinite, we must not apply the rule of differentiation without taking precautions. Here, moreover, is a general remark about the case in which one of the limits becomes infinite.

Consider the integral
\[
\mathrm{V}(\alpha)=\int_a^\infty f(x,\alpha)\,dx,
\]
where $a$ is, for simplicity, a constant. Suppose that the following two conditions hold: $1^\circ$ from a certain value of $x$ onward, $f(x,\alpha)$ and its derivative $f'_\alpha(x,\alpha)$ are less in absolute value than $\frac{\mathrm{M}}{x^n}$, M being a positive constant and $n$ an exponent greater than one; $2^\circ$ given a number $\varepsilon$ as small as we like, for every value of $x$ in the finite but arbitrary interval $(a,l)$ we can find a quantity $h$ such that, for every value $h_1$ less than $h$ in absolute value, we have
\[
|f'_\alpha(x,\alpha+h_1)-f'_\alpha(x,\alpha)|<\varepsilon.
\]
We shall prove that under these conditions we can apply to the function $\mathrm{V}(\alpha)$ the rule of differentiation proved above. I first observe that both integrals $\int_a^\infty f(x,\alpha)\,dx$ and $\int_a^\infty f'_\alpha(x,\alpha)\,dx$ have a well-defined meaning. Now we have
\[
\frac{\Delta \mathrm{V}}{\Delta\alpha}=\int_a^\infty f'_\alpha(x,\alpha+\theta\Delta\alpha)\,dx
\]
or, splitting the integral into two parts,
\[
\frac{\Delta \mathrm{V}}{\Delta\alpha}=\int_a^l f'_\alpha(x,\alpha+\theta\Delta\alpha)\,dx+
\int_l^\infty f'_\alpha(x,\alpha+\theta\Delta\alpha)\,dx.
\]
Under our hypotheses we can choose $l$ so
\Folio{34}%
that the integral
\[
\int_l^\infty\frac{\mathrm{M}\,dx}{x^n}
\]
is less than $\varepsilon$. We therefore have
\[
\frac{\Delta \mathrm{V}}{\Delta\alpha}=\int_a^l f'_\alpha(x,\alpha+\theta\Delta\alpha)\,dx+\eta,
\qquad |\eta|<\varepsilon.
\]
We can also write, by the second condition,
\[
\int_a^l f'_\alpha(x,\alpha+\theta\Delta\alpha)\,dx=
\int_a^l f'_\alpha(x,\alpha)\,dx+\eta',
\qquad |\eta'|<\varepsilon,
\]
if $\Delta\alpha$ is small enough. Thus
\[
\frac{\Delta \mathrm{V}}{\Delta\alpha}=\int_a^l f'_\alpha(x,\alpha)\,dx+\eta+\eta';
\]
now $\int_a^l f'_\alpha(x,\alpha)\,dx$ differs from $\int_a^\infty f'_\alpha(x,\alpha)\,dx$ by less than $\varepsilon$. Therefore the difference between $\frac{\Delta \mathrm{V}}{\Delta\alpha}$ and this last integral is less than $3\varepsilon$, if $\Delta\alpha$ is small enough; this at last gives us
\[
\frac{d\mathrm{V}}{d\alpha}=\int_a^\infty f'_\alpha(x,\alpha)\,dx,
\]
which is the rule of differentiation proved before.

\Para{20.} It is easy to check that the preceding conditions are satisfied for the integral
\[
\mathrm{V}(\alpha)=\int_0^\infty\frac{e^{-\alpha x}\sin x}{x}\,dx,
\qquad (\alpha>0).
\]
Moreover, this integral is a continuous function of $\alpha$, even as $\alpha$ tends to zero through positive values. To see this clearly, we shall proceed as in § 16: draw the curve represented by the equation
\[
y=\frac{e^{-\alpha x}\sin x}{x}
\]
and regard the integral as an alternating series. If we take
\Folio{35}%
only a finite number $n$ of terms of this series, the remainder is less in absolute value than the first term omitted. Now, for $n$ large enough and $\alpha\ge0$, this term is as small as we please; on the other hand, the finite sum is obviously a continuous function of $\alpha$, even for $\alpha=0$. Consequently, the integral $\mathrm{V}(\alpha)$ is a continuous function of $\alpha\ (\alpha>0)$ even for $\alpha=0$.

With that established, to calculate $\mathrm{V}(\alpha)$ we shall first calculate the integral
\[
\frac{d\mathrm{V}}{d\alpha}=-\int_0^\infty e^{-\alpha x}\sin x\,dx,
\]
which is found at once: two successive integrations by parts give
\[
\int_0^\infty e^{-\alpha x}\sin x\,dx=\frac1\alpha\int_0^\infty e^{-\alpha x}\cos x\,dx,
\]
and then
\[
\int_0^\infty e^{-\alpha x}\cos x\,dx=\frac1\alpha-\frac1\alpha\int_0^\infty e^{-\alpha x}\sin x\,dx.
\]
The two preceding relations give
\[
\frac{d\mathrm{V}}{d\alpha}=-\frac{1}{1+\alpha^2},
\]
and hence
\[
\mathrm{V}=\operatorname{arctang}\frac1\alpha:
\]
we take the arc tang between $-\frac\pi2$ and $+\frac\pi2$; the constant of integration is zero, since V tends to zero as $\alpha$ increases indefinitely.

This formula, established for $\alpha>0$, still holds for $\alpha=0$, from what we have said about the continuity of the function V. We thus find the important integral
\[
\int_0^\infty\frac{\sin x}{x}\,dx=\frac\pi2.
\]
\Unit{1.VI} \begin{headc} \textbf{VI. --- Integrals of a complex function of a real variable.} \end{headc}

\Para{21.} So far we have considered only real functions of real variables. It is not until the second volume that we
\Folio{36}%
shall take up the case where the variable is complex; but the notion of a definite integral extends at once to a complex function of a real variable.

By a complex function $\mathrm{F}(x)$ of the real variable $x$ we mean an expression of the form
\[
\mathrm{F}(x)=f(x)+i\varphi(x).
\]
We shall have, \emph{by definition},
\[
\int_a^b \mathrm{F}(x)\,dx=\int_a^b f(x)\,dx+i\int_a^b\varphi(x)\,dx.
\]
No separate theory is therefore needed for these integrals, which reduce to the integrals we have already studied. Mr. Darboux (\emph{Journal de Mathématiques}, 1876) gave an interesting formula analogous to the one we met when $\mathrm{F}(x)$ is a real function: in the latter case, if $\psi(x)$ denotes a positive function from $a$ to $b$, we have
\[
\int_a^b \mathrm{F}(x)\psi(x)\,dx=\mathrm{F}(\xi)\int_a^b\psi(x)\,dx,\qquad a<\xi<b.
\]
Mr. Darboux showed how this formula must be modified in the case of a complex function. The result he reached may be established as follows. Let
\[
\mathrm{I}=\int_a^b \mathrm{F}(x)\psi(x)\,dx=\int_a^b f(x)\psi(x)\,dx+i\int_a^b\varphi(x)\psi(x)\,dx,
\]
where $\psi(x)$ is positive between $a$ and $b$.

We shall have
\[
\operatorname{mod} \mathrm{I}<\int_a^b\sqrt{f^2(x)+\varphi^2(x)}\,\psi(x)\,dx
=\sqrt{f^2(\xi)+\varphi^2(\xi)}\int_a^b\psi(x)\,dx,
\qquad a<\xi<b:
\]
we first write that the absolute value of a sum is less than the sum of the absolute values, and then apply the formula for real functions.

We therefore have
\[
\operatorname{mod} \mathrm{I}=\theta\sqrt{f^2(\xi)+\varphi^2(\xi)}\int_a^b\psi(x)\,dx,
\qquad 0<\theta<1,
\]
\Folio{37}%
or
\[
\operatorname{mod} \mathrm{I}=\theta\,\operatorname{mod}\mathrm{F}(\xi)\int_a^b\psi(x)\,dx,
\]
and hence, if $\alpha$ denotes the argument of $\mathrm{I}$,
\[
\mathrm{I}=\theta e^{i\alpha}\operatorname{mod}\mathrm{F}(\xi)\int_a^b\psi(x)\,dx
=\theta e^{i(\alpha-\beta)}\mathrm{F}(\xi)\int_a^b\psi(x)\,dx,
\]
where we call $\beta$ the argument of $\mathrm{F}(\xi)$, since $\operatorname{mod}\mathrm{F}(\xi)=\dfrac{\mathrm{F}(\xi)}{e^{i\beta}}$. If, then, we put
\[
\lambda=\theta e^{i(\alpha-\beta)},
\]
we have, finally,
\[
\mathrm{I}=\lambda \mathrm{F}(\xi)\int_a^b\psi(x)\,dx,
\]
where $\lambda$ is a quantity whose absolute value is at most one. What distinguishes the case where the function $\mathrm{F}(x)$ is complex from the case where it is real is the presence of this factor $\lambda$.

\Para{22.} The proof of Taylor's formula by generalized integration by parts applies without any change to a complex function $\mathrm{F}(x)$, and we still have
\[
\begin{aligned}
\mathrm{F}(x_1)=\mathrm{F}(x_0)&+(x_1-x_0)\mathrm{F}'(x_0)+\cdots\\
&+\frac{(x_1-x_0)^n}{1.2\ldots n}\mathrm{F}^{(n)}x_0
+\frac{1}{1.2\ldots n}\int_{x_0}^{x_1}\mathrm{F}^{(n+1)}(x)(x_1-x)^n\,dx.
\end{aligned}
\]
By applying Mr. Darboux's formula, we can put the remainder in the form
\[
\lambda \mathrm{F}^{(n+1)}(\xi)\frac{(x_1-x_0)^{n+1}}{1.2\ldots(n+1)},
\]
where $\xi$ lies between $x_0$ and $x_1$, and $\lambda$ denotes a complex quantity of absolute value at most one.

\begin{center}
\tikz[baseline=-0.5ex,scale=0.65]{\draw[line width=0.25pt] (-1.1,0)--(-0.35,0);\draw[line width=0.25pt] (0.35,0)--(1.1,0);\draw (0,0) circle (0.10);\draw (-0.18,0) circle (0.055);\draw (0.18,0) circle (0.055);}
\end{center}

\clearpage
\Unit{c2}
\Folio{38}%
\ChapHead{CHAPTER II.}{INDEFINITE INTEGRALS.}

\Unit{2.I} \begin{headc}\textbf{I. --- Integrals of rational fractions.}\end{headc}

\Para{1.} The name \emph{indefinite integral} is often given to a definite integral whose upper limit is the variable $x$ and whose lower limit is a constant we leave unspecified. We write this indefinite integral simply as
\[
\int f(x)\,dx
\]
without bothering to mark the limits. It is simply a way of denoting a function whose derivative is $f(x)$.

When $f(x)$ is a function of a given kind, it is of great interest, whenever possible, to find this integral explicitly, or to reduce the integrals corresponding to functions of the same kind to as few types as possible. These are the questions we shall take up in this chapter; we shall begin with the case where $f(x)$ denotes an irreducible rational fraction.

\Para{2.} Let us consider, then, the indefinite integral
\[
\int\frac{\mathrm{F}(x)}{f(x)}\,dx.
\]
We know from the theory of the decomposition of rational fractions that any rational fraction can be put in the
\Folio{39}%
form of a polynomial in $x$ plus a succession of terms of the form
\[
\sum\frac{\mathrm{A}_\alpha}{(x-a)^\alpha},
\]
where the quantities $a$ are the roots of $f(x)$ and the $\mathrm{A}_\alpha$ denote constants. Now the integral of a polynomial is a polynomial, since
\[
\int x^m\,dx=\frac{x^{m+1}}{m+1}.
\]
On the other hand, we have
\[
\int\frac{dx}{(x-a)^\alpha}=\frac{(x-a)^{-\alpha+1}}{-\alpha+1}\qquad \text{if }\alpha\ne1,
\]
and
\[
\int\frac{dx}{x-a}=\log(x-a).
\]
The whole theory is contained in these obvious remarks. But let us look into the question more deeply.

Our aim will be to carry the reduction of the integral as far as possible using only the elementary operations of algebra, that is, addition, multiplication, and division of polynomials. First recall that if $f(x)$ has been decomposed into a product $\varphi_1(x)\times\varphi_2(x)\times\cdots\times\varphi_n(x)$ of relatively prime polynomials $\varphi$, we shall have
\[
\frac{\mathrm{F}(x)}{f(x)}=\sum\frac{\mathrm{F}_i(x)}{\varphi_i(x)}.
\]
Suppose, in particular, that after applying the theory of equal roots we have found
\[
f(x)=\mathrm{X}_1\mathrm{X}_2^2\cdots \mathrm{X}_n^n,
\]
where the $\mathrm{X}$ denote polynomials all of whose roots are simple: the equation $\mathrm{X}_1=0$ gives all the simple roots of $f$, the equation $\mathrm{X}_2=0$ gives the double roots, and so on. We know that the polynomials $\mathrm{X}$ can be found by division alone. We shall therefore have
\[
\frac{\mathrm{F}(x)}{f(x)}=\frac{\mathrm{F}_1(x)}{\mathrm{X}_1}+\frac{\mathrm{F}_2(x)}{\mathrm{X}_2^2}+\cdots+\frac{\mathrm{F}_n(x)}{\mathrm{X}_n^n}.
\]
Thus, in general, we are reduced to finding
\Folio{40}%
the integral
\[
\tag{1}
\int\frac{\varphi(x)\,dx}{\mathrm{X}^\alpha},
\]
where $\varphi$ is any polynomial and $\mathrm{X}$ is a polynomial with only simple roots.

Suppose the positive integer $\alpha$ is greater than one; I say that we can reduce the problem of finding this integral to another of the same form, but in which $\alpha$ \emph{is replaced by} $\alpha-1$.

Let us show, in fact, that a polynomial $\mathrm{P}(x)$ can be chosen so that the difference
\[
\frac{\varphi(x)}{\mathrm{X}^\alpha}-\frac{d}{dx}\left[\frac{\mathrm{P}(x)}{\mathrm{X}^{\alpha-1}}\right]
\qquad\text{is of the form}\qquad
\frac{\varphi_1(x)}{\mathrm{X}^{\alpha-1}}.
\]
For this it is necessary and sufficient that
\[
\varphi(x)+(\alpha-1)\mathrm{P}(x)\mathrm{X}',
\]
where $\mathrm{X}'$ denotes the derivative of $\mathrm{X}$, be divisible by $\mathrm{X}$. Suppose that $\mathrm{X}$ is of degree $m$. We can take $\mathrm{P}(x)$ to be of degree $m-1$, so that the preceding expression vanishes at the $m$ roots of $\mathrm{X}$; this is possible since $\mathrm{X}'$ is nonzero at these roots. We therefore have to find a polynomial of degree $m-1$ that takes prescribed values at $m$ values of the variable. But putting the problem of finding $\mathrm{P}(x)$ in this form makes it seem that we have to solve the equation $\mathrm{X}=0$; in fact, since we already know that $\mathrm{P}(x)$ exists, we need only carry out the division, which will give first-degree equations for the coefficients of $\mathrm{P}(x)$.

Thus, by subtracting $\dfrac{\mathrm{P}(x)}{\mathrm{X}^{\alpha-1}}$ from the integral (1), we pass to the integral
\[
\int\frac{\varphi_1(x)}{\mathrm{X}^{\alpha-1}}\,dx,
\]
and so on, step by step, until we reach
\[
\int\frac{\varphi_{\alpha-1}(x)}{\mathrm{X}}\,dx,
\]
for which we obviously cannot carry the reduction any further.%
\Folio{41}%
Once we have reached this point, we need to know the roots of the equation $\mathrm{X}=0$ to complete the integration.

\Para{3.} Suppose that the coefficients of the rational fraction are real and that the denominator $\mathrm{X}$ has been solved for its roots. Let us look in particular at a pair of conjugate imaginary roots. We know that for this pair of roots, $a+bi$, $a-bi$, we shall have the sum of partial-fraction terms
\[
\frac{\mathrm{A}x+\mathrm{B}}{\left[(x-a)^2+b^2\right]^n}
+\frac{\mathrm{A}_1x+\mathrm{B}_1}{\left[(x-a)^2+b^2\right]^{n-1}}+\cdots+
\frac{\mathrm{A}_{n-1}x+\mathrm{B}_{n-1}}{[(x-a)^2+b^2]},
\]
where the $\mathrm{A}$ and $\mathrm{B}$ are constants. From what we have just said, all these integrals reduce to an integral of the same form as the last, and this is found at once by writing it in the form
\[
\frac{2\mathrm{M}(x-a)-2\mathrm{N}b}{(x-a)^2+b^2},
\]
where $\mathrm{M}$ and $\mathrm{N}$ are two new constants. Now we shall have
\[
\int\frac{2\mathrm{M}(x-a)}{(x-a)^2+b^2}\,dx=\mathrm{M}\log\left[(x-a)^2+b^2\right],
\]
as we can check by differentiation; on the other hand,
\[
\int\frac{2\mathrm{N}b}{(x-a)^2+b^2}\,dx=2\mathrm{N}\operatorname{arctang}\frac{x-a}{b}:
\]
so that, finally,
\[
\begin{aligned}
\int_{x_0}^{x_1}\frac{2\mathrm{M}(x-a)-2\mathrm{N}b}{(x-a)^2+b^2}\,dx
&=\mathrm{M}\log\frac{(x_1-a)^2+b^2}{(x_0-a)^2+b^2}\\
&\quad -2\mathrm{N}\operatorname{arctang}\frac{x_1-a}{b}+2\mathrm{N}\operatorname{arctang}\frac{x_0-a}{b},
\end{aligned}
\]
a formula that leaves no ambiguity if we add that the arcs corresponding to the indicated tangents lie between $-\dfrac{\pi}{2}$ and $+\dfrac{\pi}{2}$.

We wrote above
\[
\int\frac{dx}{x-a}=\log(x-a);
\]
so far, this result has meaning for us only if $a$ is real.

\Folio{42}%
Now let $a=\alpha+\beta i$: we shall have
\[
\begin{aligned}
\int\frac{dx}{x-a}
&=\int\frac{(x-\alpha)\,dx}{(x-\alpha)^2+\beta^2}+\int\frac{\beta i\,dx}{(x-\alpha)^2+\beta^2}\\
&=\frac12\log\left[(x-\alpha)^2+\beta^2\right]+i\operatorname{arctang}\frac{x-\alpha}{\beta}.
\end{aligned}
\]

\Unit{2.II} \begin{headc}\textbf{II. --- Hyperelliptic integrals.}\end{headc}

\Para{4.} The most important integrals for which a complete theory has been developed are the integrals of the form
\[
\tag{2}
\int \mathrm{F}(x,y)\,dx,
\]
where $\mathrm{F}$ is a rational function of $x$ and $y$, and $y$ is any algebraic function of $x$, that is, a function linked to $x$ by the relation
\[
f(x,y)=0,
\]
where $f$ is a polynomial. The simplest of these integrals, after those in which $y$ is a rational function of $x$, are those in which $y$ is linked to $x$ by the relation
\[
y^2=\mathrm{R}(x),
\]
where $\mathrm{R}(x)$ is a polynomial we may suppose to have only simple roots. Such integrals are called \emph{hyperelliptic}.

This polynomial may be of even or odd degree; either case can be reduced to the other. Suppose that the polynomial is of even degree $2p$. Denoting a root of $\mathrm{R}(x)$ by $\alpha$, let us put
\[
x=\alpha+\frac1z;
\]
the integral will reduce to one of the same form, but with only a polynomial of degree $2p-1$ under the radical; for we shall have
\[
\mathrm{R}(x)=\frac{\mathrm{R}_1(z)}{z^{2p}},
\]
where $\mathrm{R}_1(z)$ is a polynomial of degree $2p-1$.

Conversely, if we have a polynomial $\mathrm{R}(x)$ of odd degree $2p-1$,
\Folio{43}%
we need only put
\[
x=\frac1z,
\]
to reduce it to the case of a polynomial of degree $2p$.

With this understood, let us consider the integral (2): the rational fraction $\mathrm{F}(x,y)$ can be put in the form
\[
\mathrm{F}(x,y)=\frac{\mathrm{M}+\mathrm{N}y}{\mathrm{M}_1+\mathrm{N}_1y},
\]
where the $\mathrm{M}$ and $\mathrm{N}$ are polynomials in $x$. To do this, we eliminate all powers of $y$ other than the first by replacing $y^{2n}$ by $\mathrm{R}^n$ and $y^{2n+1}$ by $y\mathrm{R}^n$.

If we multiply the numerator and denominator of $\mathrm{F}$ by $\mathrm{M}_1-\mathrm{N}_1y$, we shall have
\[
\mathrm{F}(x,y)=\mathrm{P}+\mathrm{Q}y,
\]
where $\mathrm{P}$ and $\mathrm{Q}$ are rational fractions in $x$; or, again, by replacing $y$ by $\dfrac{\mathrm{R}(x)}{y}$, we shall have, in general,
\[
\mathrm{F}=\mathrm{A}+\frac{\mathrm{B}}{\sqrt{\mathrm{R}(x)}},
\]
where $\mathrm{A}$ and $\mathrm{B}$ are arbitrary rational fractions in $x$. In forming the integral (2), we have first
\[
\int \mathrm{A}\,dx,
\]
the integral of a rational fraction, which we have already studied, and then the integral we must now take up,
\[
\int\frac{\mathrm{B}}{\sqrt{\mathrm{R}(x)}}\,dx.
\]
The rational fraction $\mathrm{B}$ can be decomposed into a polynomial and a succession of partial fractions whose denominators are powers of a binomial $(x-a)$. We are left, then, with the following two types:
\[
\int\frac{f(x)\,dx}{\sqrt{\mathrm{R}(x)}}\quad\text{and}\quad
\int\frac{\varphi(x)\,dx}{(x-a)^\alpha\sqrt{\mathrm{R}(x)}},
\]
where $f(x)$ and $\varphi(x)$ denote polynomials and $\alpha$ is a positive integer.

\Folio{44}%
\Para{5.} Let us begin with the integrals of the first type:
\[
\int\frac{f(x)\,dx}{\sqrt{\mathrm{R}(x)}}.
\]
The discussion will be the same whether $\mathrm{R}$ is of even or odd degree; nevertheless, we must make a particular assumption. In what follows we shall suppose that $\mathrm{R}(x)$ is of degree $2p+1$. Though it makes no difference in principle, an odd-degree polynomial is preferable for developing the theory; this will not be quite clear to us yet, but we shall see it later in a fuller study of these integrals.

Let $m$ be the degree of $f(x)$. We are going to show that \emph{this degree can be lowered to degree} $2p-1$. Suppose, then, that $m$ is greater than this number, and put
\[
m=2p+\lambda\qquad (\lambda\ge0).
\]
I say that from the expression $\dfrac{f(x)}{\sqrt{\mathrm{R}(x)}}$ we can subtract the derivative of $\mathrm{C}x^\lambda\sqrt{\mathrm{R}(x)}$, with $\mathrm{C}$ chosen so that the numerator of the difference is of degree $m-1$. Indeed, we have
\[
\mathrm{C}\frac{d}{dx}\left[x^\lambda\sqrt{\mathrm{R}(x)}\right]
=\mathrm{C}\frac{\lambda x^{\lambda-1}\mathrm{R}(x)+\frac12x^\lambda \mathrm{R}'(x)}{\sqrt{\mathrm{R}(x)}};
\]
the numerator is of degree $2p+\lambda$, so we can choose $\mathrm{C}$ in such a way that, in the difference
\[
f(x)-\mathrm{C}\left[\lambda x^{\lambda-1}\mathrm{R}(x)+\frac12x^\lambda \mathrm{R}'(x)\right],
\]
the coefficient of $x^m$ is zero. By a succession of subtractions we thus reduce our integral to a part already integrated and an integral
\[
\int\frac{f_1(x)\,dx}{\sqrt{\mathrm{R}(x)}},
\]
but this time $f_1(x)$ will be a polynomial of degree at most $2p-1$, since the last time the reduction can be made is when $\lambda=0$.

\Folio{45}%
\emph{We therefore get $2p$ integrals of the form}
\[
\int\frac{x^\mu\,dx}{\sqrt{\mathrm{R}(x)}}\qquad (\mu=0,1,2,\ldots,2p-1).
\]
In general, these integrals are new transcendental functions, distinct from one another, that cannot be expressed in terms of the functions introduced in elementary courses. We must study their extremely interesting properties by looking at these functions themselves; but we cannot take up that study until later. Let us show only that they can be divided into two kinds: the integrals of \emph{the first kind} are those that remain finite as $x$ increases indefinitely; the others will be called \emph{of the second kind}. Here we can apply the theorem of § 15 (Chap. I): for very large $x$, the function $\dfrac{x^\mu}{\sqrt{\mathrm{R}(x)}}$ is comparable to $\dfrac{1}{x^{p+\frac12-\mu}}$.

If, then,
\[
p+\frac12-\mu>1,
\]
the integral will be of the first kind, which amounts to $\mu<p-\frac12$.

There will therefore be $p$ integrals of the first kind, that is, remaining finite for $x=\infty$, for $\mu=0,1,2,\ldots,p-1$; the other integrals will be of the second kind.

Recall, too, that all these integrals remain finite as $x$ tends to a root of $\mathrm{R}(x)=0$.

\Para{6.} Let us now pass to the integrals of the second type:
\[
\tag{3}
\int\frac{\varphi(x)\,dx}{(x-a)^\alpha\sqrt{\mathrm{R}(x)}}.
\]
We must distinguish two cases, according as $a$ is or is not a root of the polynomial $\mathrm{R}(x)$. I shall begin with the second case. Assuming $\alpha>1$, I shall subtract from the integral an expression of the form
\[
\frac{\mathrm{C}\sqrt{\mathrm{R}(x)}}{(x-a)^{\alpha-1}},
\]
\Folio{46}%
so that the difference is an integral of the original form, but in which $\alpha$ \emph{is replaced by} $\alpha-1$. With $\mathrm{C}$ denoting a constant, we have
\[
\mathrm{C}\frac{d}{dx}\left(\frac{\sqrt{\mathrm{R}(x)}}{(x-a)^{\alpha-1}}\right)
=\mathrm{C}\frac{-(\alpha-1)\mathrm{R}(x)+\frac12(x-a)\mathrm{R}'(x)}{(x-a)^\alpha\sqrt{\mathrm{R}(x)}}.
\]
In the difference
\[
\frac{\varphi(x)}{(x-a)^\alpha\sqrt{\mathrm{R}(x)}}
-\mathrm{C}\frac{d}{dx}\left(\frac{\sqrt{\mathrm{R}(x)}}{(x-a)^{\alpha-1}}\right),
\]
the numerator will be divisible by $x-a$ if
\[
\varphi(a)+\mathrm{C}(\alpha-1)\mathrm{R}(a)=0,
\]
an equality that determines $\mathrm{C}$, since $\mathrm{R}(a)$ is nonzero and $\alpha$ is assumed greater than one. The preceding subtraction thus leads to an integral of the form
\[
\int\frac{\varphi_1(x)\,dx}{(x-a)^{\alpha-1}\sqrt{\mathrm{R}(x)}},
\]
where $\varphi_1$ is still a polynomial. We can continue this reduction until we reach an integral of the form (3) with $\alpha=1$. Moreover, by dividing $\varphi(x)$ by $x-a$, we reduce this last integral to the integrals of the preceding section and the single integral
\[
\int\frac{dx}{(x-a)\sqrt{\mathrm{R}(x)}}.
\]
In the case where $\mathrm{R}(a)=0$, the preceding considerations no longer apply; but with a slight change in the argument we shall be able to reduce the integral to integrals of the first type alone. Let us return, then, to the integral (3), supposing that $a$ is a root of $\mathrm{R}(x)$. We form the difference
\[
\tag{4}
\frac{\varphi(x)}{(x-a)^\alpha\sqrt{\mathrm{R}(x)}}-\mathrm{C}\frac{d}{dx}\left(\frac{\sqrt{\mathrm{R}(x)}}{(x-a)^\alpha}\right);
\]
\Folio{47}%
the second term can be written
\[
\mathrm{C}\frac{\frac12 \mathrm{R}'(x)-\alpha \mathrm{R}_1(x)}{(x-a)^\alpha\sqrt{\mathrm{R}(x)}},
\]
if we put
\[
\mathrm{R}_1(x)=\frac{\mathrm{R}(x)}{x-a}.
\]
Now $a$ is a simple root of $\mathrm{R}(x)$, so $\mathrm{R}_1(a)=\mathrm{R}'(a)\ne0$, and hence we can choose $\mathrm{C}$ so that the difference (4) has the form
\[
\frac{\varphi_1(x)}{(x-a)^{\alpha-1}\sqrt{\mathrm{R}(x)}}.
\]
For this it is enough that
\[
\varphi(a)-\mathrm{C}\left(\frac12-\alpha\right)\mathrm{R}'(a)=0.
\]
The coefficient of $\mathrm{C}$ is nonzero, even for $\alpha=1$: we can therefore carry the reduction through step by step until every power of $x-a$ has disappeared from the denominator, and ultimately, in this case, only integrals of the first type will remain.

\emph{To sum up, the second type reduces to the first and to integrals of the form}
\[
\int\frac{dx}{(x-a)\sqrt{\mathrm{R}(x)}},
\]
where the constant $a$ is not a root of $\mathrm{R}(x)=0$.

\Para{7.} We made the preceding reductions on the assumption that the polynomial $\mathrm{R}(x)$ is of odd degree $2p+1$; this assumption was of no consequence for the last reduction, which is obviously independent of it. The same is not true of the reduction for integrals of the form
\[
\int\frac{\varphi(x)\,dx}{\sqrt{\mathrm{R}(x)}}.
\]
Nevertheless, the arguments can be made with few changes. It will be enough to state the result:

\Folio{48}%
If the polynomial $\mathrm{R}(x)$ is of degree $2p$, all these integrals reduce to the integrals
\[
\int\frac{x^\mu\,dx}{\sqrt{\mathrm{R}(x)}},
\]
where $\mu$ must take the values $0,1,2,\ldots,2p-2$; in this case, then, there are $2p-1$ integrals of the first type.

\Para{8.} Let us give a few simple examples. I shall first suppose that the polynomial $\mathrm{R}(x)$ is of the second degree. From what precedes (§ 7), all integrals of the form
\[
\int \mathrm{F}\left(x,\sqrt{\mathrm{A}x^2+\mathrm{B}x+\mathrm{C}}\right)\,dx,
\]
where $\mathrm{F}$ denotes a rational function of $x$ and $\sqrt{\mathrm{A}x^2+\mathrm{B}x+\mathrm{C}}$, reduce to the two integrals
\[
\int\frac{dx}{\sqrt{\mathrm{A}x^2+\mathrm{B}x+\mathrm{C}}}\qquad\text{and}\qquad
\int\frac{dx}{(x-a)\sqrt{\mathrm{A}x^2+\mathrm{B}x+\mathrm{C}}},
\]
where $a$ denotes a constant. Both these integrals can be found at once; first, they reduce to one another, for we need only put $x-a=\dfrac1y$ in the second to bring it to the form of the first. As for the first, we must distinguish two cases according to the sign of $\mathrm{A}$. According as $\mathrm{A}$ is positive or negative, a linear change of variable gives us one or the other of the forms
\[
\int\frac{dx}{\sqrt{x^2+\alpha}}\qquad\text{or}\qquad
\int\frac{dx}{\sqrt{a^2-x^2}},
\]
which, as differentiation shows, are, in that order,
\[
\log\left(x+\sqrt{x^2+\alpha}\right)\qquad\text{and}\qquad \operatorname{arc\,sin}\frac{x}{a}.
\]
Let us pass to the case where $\mathrm{R}(x)$ is a polynomial of the third degree; there are then \emph{two} integrals of the first type:
\[
\int\frac{dx}{\sqrt{\mathrm{R}(x)}},\qquad \int\frac{x\,dx}{\sqrt{\mathrm{R}(x)}};
\]
the integral is then called an \emph{elliptic integral}.

\Folio{49}%
The case where $\mathrm{R}(x)$ is a polynomial of the fourth degree can be reduced, from what we said in general, to the case where the polynomial is of the third degree. For a long time the fourth-degree polynomial was taken as the normal polynomial; the tendency now is to develop the theory of elliptic integrals and the functions derived from them by taking the third-degree polynomial as the normal polynomial. For fourth-degree polynomials, however, let us point out a transformation that has played a very important part: it lets us suppose that the polynomial has only terms of even degree. Indeed, use the transformation
\[
y=\frac{1}{p-x},
\]
where $p$ denotes a constant, which amounts to making the substitution $x=p-\dfrac1y$. We then have
\[
\mathrm{R}(x)=\frac{\mathrm{R}_1(y)}{y^4}.
\]
We shall choose $p$ so that the sum of two roots of the transformed polynomial in $y$ is equal to the sum of the other two. If we denote the four roots of $\mathrm{R}(x)$ by $a,b,c,d$, the roots of $\mathrm{R}_1(y)$ will be
\[
\frac1{p-a},\quad \frac1{p-b},\quad \frac1{p-c},\quad \frac1{p-d}.
\]
Let us write, for example,
\[
\frac1{p-a}+\frac1{p-b}-\frac1{p-c}-\frac1{p-d}=0,
\]
an equation of the second degree in $p$. If we take one of its roots for $p$, the polynomial $\mathrm{R}_1(y)$ will have the form
\[
\mathrm{R}_1(y)=\mathrm{A}'(y^2+\lambda y+\mu)(y^2+\lambda y+\mu'),
\]
with the same coefficient of $y$ in both factors. We then need only put $y+\dfrac{\lambda}{2}=z$ to get the biquadratic polynomial
\[
\mathrm{A}'(z^2+\alpha)(z^2+\beta).
\]

\Folio{50}%
We may therefore suppose that the polynomial $\mathrm{R}(x)$ is biquadratic, say
\[
\mathrm{R}(x)=a_0x^4+a_1x^2+a_2.
\]
The integrals of the first category are then
\[
\int\frac{dx}{\sqrt{a_0x^4+a_1x^2+a_2}},\qquad
\int\frac{x\,dx}{\sqrt{a_0x^4+a_1x^2+a_2}},\qquad
\int\frac{x^2\,dx}{\sqrt{a_0x^4+a_1x^2+a_2}}.
\]
The second of these integrals reduces to elementary functions: we need only put $x^2=y$ to reduce it to the integral
\[
\int\frac{dy}{\sqrt{a_0y^2+a_1y+a_2}}.
\]

\Unit{2.III} \begin{headc}\textbf{III. --- Integrals of algebraic differentials.}\end{headc}

\Para{9.} The general case of an integral of an algebraic differential is an integral of the form
\[
\int \mathrm{F}(x,y)\,dx,
\]
where $\mathrm{F}$ is a rational function of $x$ and $y$; $y$ is linked to $x$ by the relation
\[
f(x,y)=0,
\]
where $f$ is an irreducible polynomial in $x$ and $y$, that is, the algebraic curve represented by this equation is indecomposable. We shall make a few purely algebraic reductions of the preceding integral; only after we have studied the principles of the theory of functions later on will we be able to go further into the theory of these integrals, called \emph{Abelian integrals} after the Norwegian mathematician Abel, who made known a theorem of extreme importance about them.

I shall suppose that the curve $f=0$ is of degree $m$; further, the homogeneous part of degree $m$ in $f(x,y)$ consists of $m$ distinct linear factors, none of which reduces to $x$ or to $y$. In geometric language, this amounts to saying that the $m$ asymptotic directions of the curve $f$ are distinct and are not parallel to the axes. We may always make this assumption, since we can
\Folio{51}%
begin by applying to the curve a homographic transformation or a perspective transformation that makes it hold.

With this understood, I shall write the integral in the form
\[
\tag{5}
\mathrm{I}=\int\psi(x,y)\frac{dx}{f'_y},
\]
which amounts to putting
\[
\psi(x,y)=f'_y\mathrm{F}(x,y):
\]
$\psi(x,y)$ will be a rational fraction in $x$ and $y$, say
\[
\psi(x,y)=\frac{\mathrm{M}(x,y)}{\mathrm{N}(x,y)},
\]
where $\mathrm{M}$ and $\mathrm{N}$ are polynomials in $x$ and $y$. Let us first show that the rational fraction $\dfrac{\mathrm{M}}{\mathrm{N}}$ can be replaced by another whose denominator contains only the variable $x$. For this we shall use the following theorem of algebra:

\emph{Given two relatively prime polynomials, $f(x,y)$ and $\mathrm{N}(x,y)$, we can find two polynomials $\mathrm{A}$ and $\mathrm{B}$ in $x$ and $y$ such that}
\[
\mathrm{A}f+\mathrm{BN}=\mathrm{X},
\]
\emph{where $\mathrm{X}$ is a polynomial in $x$.}

This theorem is proved in the same way as the analogous proposition for two polynomials containing only one variable. Let
\[
\begin{aligned}
f&=a_0y^m+a_1y^{m-1}+\cdots+a_m,\\
\mathrm{N}&=b_0y^n+b_1y^{n-1}+\cdots
\end{aligned}
\]
be the two polynomials arranged in powers of $y$: the $a$ and $b$ are polynomials in $x$. Take the resultant $\mathrm{X}$ of these two polynomials with respect to $y$. It can be written as a well-known determinant of order $m+n$:
\[
\mathrm{X}=\left|\begin{array}{cccccccc}
a_0&a_1&\cdots&a_m&0&0&\cdots&0\\
0&a_0&\cdots&\cdots&a_m&0&\cdots&0\\
\cdot&\cdot&\cdots&\cdots&\cdot&\cdot&\cdots&\cdot\\
0&0&\cdots&\cdots&\cdot&\cdot&\cdots&a_m\\
b_0&b_1&\cdots&\cdots&\cdot&b_n&\cdots&0\\
\cdot&\cdot&\cdots&\cdots&\cdot&\cdot&\cdots&\cdot\\
0&0&\cdots&\cdots&\cdot&\cdot&\cdots&b_n
\end{array}\right|.
\]

\Folio{52}%
If we multiply the entries of the first column by $y^{m+n-1}$, those of the second by $y^{m+n-2}$, and so on, and add the columns so multiplied to the last column, the last column is replaced by
\[
y^{n-1}f,\quad y^{n-2}f,\quad \ldots,\quad f,\quad y^{m-1}\mathrm{N},\quad \ldots,\quad \mathrm{N}.
\]
Expanding the determinant gives the identity
\[
\mathrm{X}=\mathrm{A}f+\mathrm{BN},
\]
where $\mathrm{A}$ and $\mathrm{B}$ are polynomials in $x$ and $y$; $\mathrm{X}$ depends only on $x$.

We shall therefore have
\[
\psi=\frac{\mathrm{M}}{\mathrm{N}}=\frac{\mathrm{BM}}{\mathrm{BN}}=\frac{\mathrm{BM}}{\mathrm{X}},
\]
since $y$ is defined by the relation $f(x,y)=0$. The fraction $\psi$ now has denominator $\mathrm{X}$, which depends only on $x$, and we can write the integral (5) in the form
\[
\int\frac{\mathrm{P}(x,y)\,dx}{\mathrm{X}(x)f'_y}.
\]
Thus, by decomposing the fraction $\dfrac1{\mathrm{X}}$ into partial fractions, we get integrals of the two types
\[
\int\frac{\mathrm{P}(x,y)\,dx}{f'_y},\qquad
\int\frac{\mathrm{Q}(x,y)\,dx}{(x-a)^\alpha f'_y},
\]
where $\mathrm{P}$ and $\mathrm{Q}$ are polynomials in $x$ and $y$. These two forms recall those we found for hyperelliptic integrals.

\Para{10.} We are going to show that in integrals of the first type
\[
\tag{6}
\int\frac{\mathrm{P}(x,y)\,dx}{f'_y},
\]
\emph{the polynomial $\mathrm{P}$, whose degree is arbitrary, can be reduced to degree at most $2m-4$.}

Let $p$ be the degree of the polynomial $\mathrm{P}$, and suppose that
\[
p\ge2m-3.
\]

\Folio{53}%
Let us subtract from the integral (6) a homogeneous polynomial in $x$ and $y$ of degree $p-m+2$, say $\lambda(x,y)$. Taking the relation $f(x,y)=0$ into account, we can obviously write this polynomial $\lambda$ as
\[
\lambda(x,y)=\int\frac{\lambda'_x f'_y-\lambda'_y f'_x}{f'_y}\,dx.
\]
Can we choose $\lambda$ so that the difference
\[
\tag{7}
\mathrm{P}(x,y)-\left(\lambda'_x f'_y-\lambda'_y f'_x\right)
\]
is a polynomial of degree $p-1$?

Denote by $\mathrm{P}_1(x,y)$ the homogeneous part of degree $p$ in $\mathrm{P}(x,y)$, and by $\varphi(x,y)$ the homogeneous part of degree $m$ in $f(x,y)$. The expression (7) will reduce to a polynomial of degree $p-1$ if
\[
\tag{8}
\mathrm{P}_1(x,y)-\left(\lambda'_x\varphi'_y-\lambda'_y\varphi'_x\right)
\]
is divisible by $\varphi(x,y)$: for then, if $\mu(x,y)$ is the quotient, we need only subtract the product $\mu(x,y)f(x,y)$ from (7) to get a polynomial of degree $p-1$. This subtraction, moreover, makes no difference to the expression (7), since $f(x,y)=0$. Replace $\lambda_x'$ by its value
\[
\frac{(p-m+2)\lambda-y\lambda'_y}{x},
\]
taken from Euler's theorem on homogeneous functions: the expression (8) becomes
\[
\frac{x\mathrm{P}_1(x,y)-(p-m+2)\lambda(x,y)\varphi'_y+m\lambda'_y\varphi}{x}.
\]
It will be divisible by $\varphi(x,y)$ if the numerator is divisible by $\varphi$, which by hypothesis does not have $x$ as a factor. We must therefore choose $\lambda$ so that
\[
x\mathrm{P}_1(x,y)-(p-m+2)\lambda(x,y)\varphi'_y
\]
is divisible by $\varphi(x,y)$, which is possible if the degree of $\lambda(x,y)$ is greater than or equal to $m-1$, that is, if
\[
p-m+2\ge m-1\qquad \text{or}\qquad p\ge2m-3.
\]
The degree of $\mathrm{P}(x,y)$ is thus lowered by one,
\Folio{54}%
and we can continue until it reaches $2m-4$. So, to sum up, \emph{in integrals of the first type}
\[
\int\frac{\mathrm{P}(x,y)\,dx}{f'_y},
\]
\emph{the polynomial $\mathrm{P}(x,y)$ can be brought down to degree $2m-4$.}

\Para{11.} Before passing to integrals of the second type, we must make a few preliminary remarks.

Let $x=a$ be a line meeting the curve $f(x,y)$ at $m$ \emph{distinct} points whose ordinates we denote by $y_1$, $y_2$, $\ldots$, $y_m$, and suppose further that a polynomial $\Phi(x,y)$ in $x$ and $y$ vanishes at these $m$ points. I say that the quotient
\[
\frac{\Phi(x,y)}{x-a},
\]
with $x$ and $y$ supposed linked by the relation $f(x,y)=0$, can be written as a polynomial in $x$ and $y$.

Indeed, $\Phi(x,y)$ can be arranged in powers of $x-a$, and the terms independent of $x$, taken together, will be a polynomial in $y$, $\varphi(y)$; we must show that
\[
\tag{9}
\frac{\varphi(y)}{x-a}
\]
can be written as a polynomial in $x$ and $y$. Now $\varphi(y)$ vanishes for $y_1,y_2,\ldots,y_m$. On the other hand, by arranging the polynomial $f(x,y)$ in powers of $x-a$, we put the equation $f=0$ in the form
\[
(y-y_1)\cdots(y-y_m)+(x-a)p_1(y)+(x-a)^2p_2(y)+\cdots=0,
\]
where the $p$ denote polynomials in $y$; therefore
\[
\frac{(y-y_1)(y-y_2)\cdots(y-y_m)}{x-a}\qquad \text{and, consequently,}\qquad \frac{\varphi(y)}{x-a}
\]
can be written as polynomials in $x$ and $y$.

Next, suppose that the line $x=a$ is tangent to the curve $f$ at a simple point, with only two points of intersection coinciding at the point of contact and the $(m-2)$ other
\Folio{55}%
points of intersection distinct. I suppose that the polynomial $\Phi(x,y)$ is such that the curve
\[
\Phi(x,y)=0
\]
meets the line $x=a$ in two points that coincide at the point where $f$ touches it, and passes through the other $(m-2)$ points of intersection.

I say again that
\[
\frac{\Phi(x,y)}{x-a},
\]
with $x$ and $y$ supposed linked by the relation $f(x,y)=0$, can be written as a polynomial in $x$ and $y$. The proof will be similar; the expression reduces to the form (9). Now if we denote the ordinate corresponding to the double root by $y_1$, and the ordinates of the $(m-2)$ other points of intersection by $y_2,\ldots,y_{m-1}$, then $\varphi(y)$ will have the factor
\[
(y-y_1)^2(y-y_2)\cdots(y-y_{m-1});
\]
on the other hand, the equation $f=0$ can be put in the form
\[
(y-y_1)^2(y-y_2)\cdots(y-y_{m-1})+q_1(y)(x-a)+q_2(y)(x-a)^2+\cdots=0,
\]
where the $q$ are polynomials, and the proof is completed as above.

\Para{12.} Let us now return to integrals of the second type:
\[
\tag{10}
\int\frac{\mathrm{Q}(x,y)\,dx}{(x-a)^\alpha f'_y}.
\]
We shall prove the following:

\emph{This integral can be reduced, step by step, to one of the same form in which the degree of $x-a$ is equal to one.}

In other words, we can always lower the degree $\alpha>1$ of $x-a$ by one.

I suppose first that the line $x=a$ meets the curve $f(x,y)=0$ at $m$ distinct points.

Let us proceed along the same lines: taking the equation $f(x,y)=0$ into account, we shall subtract%
\Folio{56}%
from the integral (10) an expression of the form
\[
\begin{aligned}
\frac{\lambda(x,y)}{(x-a)^{\alpha-1}}
&=\int\frac{d}{dx}\left(\frac{\lambda(x,y)}{(x-a)^{\alpha-1}}\right)\,dx\\
&=\int\frac{\left(\lambda'_x f'_y-\lambda'_y f'_x\right)(x-a)-(\alpha-1)\lambda(x,y)f'_y}{(x-a)^\alpha f'_y}\,dx,
\end{aligned}
\]
where $\lambda(x,y)$ is a polynomial we shall choose so that the difference is an integral of the same form as (10), but with $\alpha$ replaced by $\alpha-1$. For this it is enough that
\[
\frac{\mathrm{Q}(x,y)+(\alpha-1)\lambda(x,y)f'_y}{(x-a)^\alpha}
\]
can be written in the form $\dfrac{\mathrm{Q}_1(x,y)}{(x-a)^{\alpha-1}}$, that is, that
\[
\frac{\mathrm{Q}(x,y)+(\alpha-1)\lambda(x,y)f'_y}{(x-a)}
\]
reduces to a polynomial. Now this will be so if the numerator vanishes at the $m$ points where $x=a$ meets the curve (§ 11). We satisfy this condition by taking $\lambda$ to be a polynomial in $y$ alone, of degree $m-1$, which is thus completely determined, since $f'_y$ is nonzero.

The theorem is therefore proved, and by continuing step by step we are left with only the integral corresponding to $\alpha=1$.

\Para{13.} The reduction is less immediate if the line $x=a$ is tangent to the curve $f$ under the conditions of § 11. Let us work under this assumption. We shall subtract from the integral (10) an expression of the form
\[
\frac{\lambda(x,y)}{(x-a)^\alpha}.
\]
To make the same reduction as before, $\lambda(x,y)$ must be such that the expression
\[
\frac{\mathrm{Q}(x,y)(x-a)+\alpha\lambda(x,y)f'_y-(x-a)(\lambda'_x f'_y-\lambda'_y f'_x)}{(x-a)^{\alpha+1}}
\]
\Folio{57}%
has the form
\[
\frac{\mathrm{Q}_1(x,y)}{(x-a)^{\alpha-1}}.
\]
First, it must be possible to write $\dfrac{\lambda(x,y)f'_y}{x-a}$ as a polynomial. For this it is enough that $\lambda(x,y)$ vanish at
\[
(a,y_1),(a,y_2),\ldots,(a,y_{m-1}),
\]
since $f'_y$ already vanishes at $(a,y_1)$. For $x=a$, the polynomial $\lambda(x,y)f'_y$ then becomes a polynomial in $y$ with the double root $y_1$ and the simple roots $y_2,\ldots,y_{m-1}$, and consequently, by the lemma (§ 11),
\[
\frac{\lambda(x,y)f'_y}{x-a}
\]
can be written as a polynomial. For $\lambda$ we can take the polynomial in $y$
\[
\lambda=(y-y_1)(y-y_2)\cdots(y-y_{m-1})\mu(y),
\]
where $\mu(y)$ is a polynomial in $y$.

Next,
\[
\frac{\mathrm{Q}(x,y)+\alpha\dfrac{\lambda f'_y}{x-a}+\lambda'_y f'_x}{x-a}
\]
must again be expressible as a polynomial. We shall apply the lemma (§ 11) once more. The numerator can be written
\[
\tag{11}
\left\{\begin{aligned}
&\mathrm{Q}(x,y)+\alpha\frac{(y-y_1)(y-y_2)\cdots(y-y_{m-1})f'_y}{x-a}\mu(y)\\
&\quad +(y-y_1)\cdots(y-y_{m-1})\mu'(y)f'_x\\
&\quad +\mu(y)f'_x\frac{d(y-y_1)\cdots(y-y_{m-1})}{dy},
\end{aligned}\right.
\]
This expression must first vanish at $(a,y_1),(a,y_2),\ldots,(a,y_{m-1})$: this condition gives us the values of
\[
\mu(y_1),\quad \mu(y_2),\quad \ldots,\quad \mu(y_{m-1}).
\]
These quantities will be completely determined. Indeed, let us find%
\Folio{58}%
the coefficient of $\mu(y_1)$ corresponding to the point of contact: it will be
\[
\tag{12}
\alpha\left[\frac{(y-y_1)(y-y_2)\cdots(y-y_{m-1})f'_y}{x-a}\right]_{\substack{x=a\\y=y_1}}
+
\left[f'_x\frac{d(y-y_1)\cdots(y-y_{m-1})}{dy}\right]_{\substack{x=a\\y=y_1}}.
\]
Now in the present case we have (§ 11)
\[
f(x,y)=(y-y_1)^2(y-y_2)\cdots(y-y_{m-1})+(x-a)q_1(y)+\cdots=0.
\]
This relation lets us calculate the expression (12) at once: it reduces to
\[
\tag{13}
(-2\alpha+1)q_1(y_1)(y_1-y_2)\cdots(y_1-y_{m-1});
\]
now $q_1(y_1)$ is nonzero \emph{if the point $(a,y_1)$ is, as we are assuming, a simple point of the curve $f$}. The coefficient of $\mu(y_1)$ is therefore nonzero.

The other coefficients are calculated in much the same way: the coefficient of $\mu(y_2)$, for example, is
\[
(-\alpha+1)q_1(y_2)(y_2-y_1)(y_2-y_3)\cdots(y_2-y_{m-1}),
\]
and in this expression $q_1(y_2)$ is nonzero if \emph{at the point $(a,y_2)$ the tangent to the curve $f$ is not parallel to the $x$-axis}, as we may suppose; moreover, we have $\alpha>1$.

We must still express the fact that when (11) is put in polynomial form and arranged in ascending powers of $x-a$ and $y-y_1$, it has no first-degree term in $y-y_1$. This condition determines the value of $\mu'(y_1)$ without any difficulty. Indeed, the part of the coefficient of $y-y_1$ that depends on $\mu'(y_1)$ is found to reduce to
\[
2(1-\alpha)\mu'(y_1)q_1(y_1)(y_1-y_2)\cdots(y_1-y_{m-1});
\]
so $\mu'(y_1)$ will be determined by the stated condition.

Thus $\mu(y)$ must be a polynomial such that
\[
\mu(y_1),\quad \mu(y_2),\quad \ldots,\quad \mu(y_{m-1}),\qquad \text{and, in addition,}\qquad \mu'(y_1)
\]
have prescribed values. There are infinitely many such polynomials. Let $\varphi(y)$, for example, be a polynomial of degree at least $m-2$ that takes the prescribed values for $y=(y_1,\ldots,y_{m-1})$. The same will
\Folio{59}%
be true of the polynomial
\[
\mu(y)=\varphi(y)+\mathrm{C}(y-y_1)\cdots(y-y_{m-1}),
\]
in which we shall determine the constant $\mathrm{C}$ by requiring that
\[
\mu'(y_1)=\varphi'(y_1)+\mathrm{C}(y_1-y_2)\cdots(y_1-y_{m-1})
\]
have a prescribed value.

The theorem stated in § 12 is therefore also proved for the case where the line $x=a$ is tangent to the curve $f$ at a simple point.

\Para{14.} Other circumstances may arise. The curve may have singular points. Suppose that it has only double points with distinct tangents, and that the line drawn through a double point parallel to the $y$-axis is not tangent at that point to either of the two branches of the curve that pass through it. In this case the reductions made above can no longer be used.

Let us show exactly where the arguments cease to apply. First, the conclusion of § 11 still holds: that is, the quotient
\[
\frac{\Phi(x,y)}{x-a}
\]
can still be written as a polynomial in $x$ and $y$, even when the line $x=a$ passes through a double point of the curve $f(x,y)=0$, provided that the curve
\[
\Phi(x,y)=0
\]
meets the line $x=a$ at two points coinciding at the double point and passes through the $(m-2)$ other points of intersection of this line with the curve $f$.

It is otherwise with the conclusions of § 13; to see this we need only go back to the expression (13). We said that the quantity denoted by $q_1(y_1)$ was nonzero; it will, on the contrary, be zero if the point $(a,y_1)$ is the double point. In this case we shall put
\[
q_1(y)=(y-y_1)r(y).
\]

\Folio{60}%
Let us now prove a new lemma that we shall need:

If the line $x=a$ passes through a double point $(a,y_1)$ with distinct tangents of the curve $f(x,y)=0$, under the conditions stated above, I say that the quotient
\[
\frac{\Phi(x,y)}{(x-a)^2}
\]
still supposing $x$ and $y$ linked by the relation $f(x,y)=0$, can be written as a polynomial in $x$ and $y$ if, at each point where the line $x=a$ meets the curve, \emph{this quotient remains finite,} and if, in addition, \emph{the two values corresponding to the two branches of the curve through the double point $(a,y_1)$ are equal.}

In the present case $f(x,y)$ can be put in the form
\[
\begin{aligned}
f(x,y)&=(y-y_1)^2(y-y_2)\cdots(y-y_{m-1})\\
&\quad +(x-a)(y-y_1)r(y)+(x-a)^2q_2(y)+\cdots.
\end{aligned}
\]
Expand $\Phi(x,y)$ in powers of $x-a$:
\[
\Phi(x,y)=\varphi(y)+(x-a)\varphi_1(y)+(x-a)^2\varphi_2(y)+\cdots.
\]
We shall have
\[
\left[\frac{\Phi(x,y)}{(x-a)^2}\right]_{\substack{x=a\\y=y_k}}
=
\left[\frac{\varphi(y)+(x-a)\varphi_1(y)}{(x-a)^2}\right]_{\substack{x=a\\y=y_k}}
+\varphi_2(y_k).
\]
For this expression to remain finite at each point of intersection, it is necessary that
\[
\varphi(y_k)=0\qquad (k=1,2,\ldots,m-1)
\]
and that
\[
\varphi'(y_k)\left(\frac{dy}{dx}\right)_{\substack{x=a\\y=y_k}}+\varphi_1(y_k)=0\qquad (k=1.2\ldots m-1);
\]
but for $k=1$, $\left(\dfrac{dy}{dx}\right)_{\substack{x=a\\y=y_1}}$ has two distinct values, so
\[
\varphi'(y_1)=0\qquad\text{and}\qquad\varphi_1(y_1)=0.
\]

\Folio{61}%
Consequently, $\varphi(y)$ and $\varphi_1(y)$ will be expressions of the form
\[
\begin{aligned}
\varphi(y)&=\mathrm{P}(y)(y-y_1)^2(y-y_2)\cdots(y-y_{m-1}),\\
\varphi_1(y)&=(y-y_1)\mathrm{R}(y).
\end{aligned}
\]
In other words, the curve $\Phi(x,y)=0$ will have a double point at $(a,y_1)$ and will be tangent to the curve $f(x,y)=0$ at the points $(a,y_2)\cdots(a,y_{m-1})$. This last condition gives the relations
\[
\tag{14}
\left\{
\begin{aligned}
\mathrm{R}(y_2)&=\mathrm{P}(y_2)r(y_2),\\
\mathrm{R}(y_3)&=\mathrm{P}(y_3)r(y_3),\\
&\ldots\ldots\ldots\ldots,\\
\mathrm{R}(y_{m-1})&=\mathrm{P}(y_{m-1})r(y_{m-1}).
\end{aligned}
\right.
\]
Let us also write down the condition that the quotient $\dfrac{\Phi(x,y)}{(x-a)^2}$ has only one value at the double point $(a,y_1)$. Denote by $\mu$ and $\mu'$ the two values, assumed distinct, of the ratio $\left(\dfrac{dy}{dx}\right)_{\substack{x=a\\y=y_1}}$, or of $\dfrac{y-y_1}{x-a}$, on the curve $f=0$ at the point $(a,y_1)$; we must have
\[
\begin{aligned}
&\mathrm{P}(y_1)\mu^2(y_1-y_2)\cdots(y_1-y_{m-1})+\mu \mathrm{R}(y_1)\\
&\qquad=\mathrm{P}(y_1)\mu'^2(y_1-y_2)\cdots(y_1-y_{m-1})+\mu'\mathrm{R}(y_1),
\end{aligned}
\]
from which we conclude that
\[
\mathrm{P}(y_1)(y_1-y_2)\cdots(y_1-y_{m-1})(\mu+\mu')+\mathrm{R}(y_1)=0;
\]
moreover, we shall have
\[
\mu+\mu'=-\frac{r(y_1)}{(y_1-y_2)\cdots(y_1-y_{m-1})},
\]
and the condition we found reduces to
\[
\tag{15}
\mathrm{P}(y_1)r(y_1)-\mathrm{R}(y_1)=0.
\]
With this established, let us return to the quotient $\dfrac{\Phi(x,y)}{(x-a)^2}$, which, up to a polynomial, is equal to
\[
\frac{\mathrm{P}(y)(y-y_1)^2(y-y_2)\cdots(y-y_{m-1})+(x-a)(y-y_1)\mathrm{R}(y)}{(x-a)^2},
\]
\Folio{62}%
or, taking the equation of the curve into account, to
\[
\frac{-\mathrm{P}(y)(y-y_1)r(y)+(y-y_1)\mathrm{R}(y)}{x-a}.
\]
By equations (14) and (15), this quotient reduces to a polynomial, since the numerator has the double root $y_1$ and the simple roots $y_2,\ldots,y_{m-1}$. This proves our lemma.

\Para{15.} Let us return to the integral
\[
\int\frac{\mathrm{Q}(x,y)\,dx}{(x-a)^\alpha f'_y},
\]
supposing, as in the preceding section, that the line $x=a$ passes through a double point of the curve. Here we shall make the reduction by subtracting from the integral an expression of the form
\[
\frac{\lambda(x,y)}{(x-a)^{\alpha+1}}.
\]
We shall show that the polynomial $\lambda(x,y)$ can be chosen so that the difference is an integral of the same form as the original one, but with $\alpha$ replaced by $\alpha-1$. For this, the quotient
\[
\frac{(x-a)^2\mathrm{Q}(x,y)+(\alpha+1)\lambda(x,y)f'_y-(\lambda'_x f'_y-\lambda'_y f'_x)(x-a)}{(x-a)^3}
\]
must be expressible as a polynomial in $x$ and $y$.

First of all, the quotient $\dfrac{\lambda(x,y)f'_y}{x-a}$ must reduce to a polynomial. This condition will be satisfied if we take
\[
\lambda(x,y)=(y-y_1)\varphi(y)\mu(y)+(x-a)\nu(y)+(x-a)^2\pi(y),
\]
where we denote the product $(y-y_2)\cdots(y-y_{m-1})$ by $\varphi(y)$, leaving the polynomials $\mu(y)$, $\nu(y)$, and $\pi(y)$ arbitrary for the time being. Let us calculate the quotient $\dfrac{\lambda(x,y)f'_y}{x-a}$; it will be
\[
\frac{(y-y_1)\varphi(y)\mu(y)f'_y}{x-a}+\nu(y)f'_y+(x-a)\pi(y)f'_y.
\]

\Folio{63}%
Let us write out the value of $f(x,y)$ again:
\[
\begin{aligned}
f(x,y)&=(y-y_1)^2\varphi(y)+(x-a)(y-y_1)r(y)\\
&\quad +(x-a)^2q(y)+(x-a)^3s(y)+\cdots.
\end{aligned}
\]
Arranging the terms in powers of $x-a$ and keeping only those of at most the second degree in $(y-y_1)$ and $(x-a)$, we find
\[
\begin{aligned}
\frac{\lambda(x,y)f'_y}{x-a}
={}&(y-y_1)\varphi(y)[2\nu(y)-\mu(y)r(y)]\\
&+(y-y_1)^2[\varphi'(y)\nu(y)-r(y)\varphi'(y)\mu(y)+r'(y)\varphi(y)\mu(y)]\\
&+(x-a)\{-2\varphi(y)\mu(y)q(y)+\nu(y)r(y)\\
&\qquad +(y-y_1)[2\varphi(y)\pi(y)-\varphi'(y)\mu(y)q(y)\\
&\qquad\qquad +\nu(y)r'(y)+q'(y)\varphi(y)\mu(y)]\\
&\qquad +(y-y_1)^2\varphi'(y)\pi(y)\}\\
&+(x-a)^2[-2s(y)\varphi(y)\mu(y)+\pi(y)r(y)+\nu(y)q'(y)].
\end{aligned}
\]
On the other hand, under the same conditions, we shall have
\[
\begin{aligned}
\lambda'_x f'_y-\lambda'_y f'_x
={}&\{2(y-y_1)\varphi(y)+(y-y_1)^2\varphi'(y)\\
&\quad +(x-a)[r(y)+(y-y_1)r'(y)]+(x-a)^2q'(y)\}\\
&\times[\nu(y)+2(x-a)\pi(y)]\\
&-\big[(y-y_1)r(y)+2(x-a)q(y)+3(x-a)^2s(y)\big]\\
&\times[(y-y_1)\varphi'(y)\mu(y)+\varphi(y)\mu(y)\\
&\quad +(y-y_1)\varphi(y)\mu'(y)+(x-a)\nu'(y)].
\end{aligned}
\]
With these calculations in hand, we must try to choose the three polynomials $\mu(y)$, $\nu(y)$, and $\pi(y)$ so that
\[
\tag{16}
\frac{(x-a)\mathrm{Q}(x,y)+(\alpha+1)\dfrac{\lambda(x,y)f'_y}{x-a}-(\lambda'_x f'_y-\lambda'_y f'_x)}{(x-a)^2}
\]
is a polynomial in $x$ and $y$. Let us apply the lemma of the preceding section. First of all, when we expand the numerator in powers of $x-a$ and $y-y_1$, there must be no first-degree term, which
\Folio{64}%
gives at once
\[
\varphi(y_1)r(y_1)\mu(y_1)-2\varphi(y_1)\nu(y_1)=0,
\]
\[
-2\alpha q(y_1)\varphi(y_1)\mu(y_1)+\alpha r(y_1)\nu(y_1)+\mathrm{Q}(a,y_1)=0,
\]
equations that determine the values of $\mu(y_1)$ and $\nu(y_1)$; for the equations to be incompatible, we would have to have
\[
4\varphi(y_1)q(y_1)-r^2(y_1)=0,
\]
a condition that is not satisfied, since it says that the tangents at the double point coincide.

Next, we must form the homogeneous polynomial of the second degree in $x-a$ and $y-y_1$, which gives all the terms of lowest degree in the numerator. Setting it equal to zero gives an equation in $\dfrac{y-y_1}{x-a}$ in which the sum of the roots is to have a prescribed value. Now, in this equation, the only term depending on $\pi(y)$ reduces to
\[
2(\alpha-1)\varphi(y_1)\pi(y_1),
\]
and occurs in the coefficient of the product $(x-a)(y-y_1)$. The value of $\pi(y_1)$ will therefore also be determined if we prescribe, quite arbitrarily, $\mu'(y_1)$ and $\nu'(y_1)$.

We must now write the equations for the other points where $x=a$ meets $f=0$; it is enough to consider one of them, say $(a,y_2)$. We must express the fact that the curve found by setting the numerator of (16) equal to zero passes through $(a,y_2)$ and is tangent there to the curve $f$. So we must first have
\[
\nu(y_2)-r(y_2)\mu(y_2)=0;
\]
and then, on writing the condition for contact, we see that the only term containing the polynomial $\pi(y)$ occurs in the coefficient of $(x-a)$ and reduces to
\[
(\alpha-1)\pi(y_2)(y_2-y_1)^2\varphi'(y_2).
\]
We therefore assign $\nu(y_2)$ and $\mu(y_2)$ two values satisfying the condition just written, and assign quite arbitrary values to $\nu'(y_2)$ and $\mu'(y_2)$, which will enter into the expression for the slope. The value of $\pi(y_2)$ is then completely determined.

\Folio{65}%
To sum up, we see that the polynomials $\mu(y)$ and $\nu(y)$ are determined by their values and those of their derivatives for $y=y_1$, $y_2,\ldots,y_{m-1}$, and the polynomial $\pi(y)$ is determined by its values for these same quantities. The required reduction can obviously be carried out in infinitely many ways.

\Para{16.} The reduction has thus been carried out in all cases for integrals of the second type
\[
\int\frac{\mathrm{Q}(x,y)\,dx}{(x-a)^\alpha f'_y}\qquad(\alpha>1),
\]
provided, however, that the curve has only double points with distinct tangents. By subtracting a suitable rational fraction in $x$ and $y$, such an integral can always be reduced to the integral
\[
\int\frac{\mathrm{R}(x,y)\,dx}{(x-a)f'_y},
\]
where $\mathrm{R}$ again denotes a polynomial.

We may, moreover, suppose that the polynomial $\mathrm{R}(x,y)$ contains $y$ only to degree $m-1$ at most, if we use the equation $f(x,y)=0$ to eliminate the powers of $y$ higher than $m-1$. Arranging $\mathrm{R}(x,y)$, thus reduced, in powers of $x-a$, we see that the integral reduces in the end to an integral of the first type and to the following one:
\[
\int\frac{\mathrm{R}(y)\,dx}{(x-a)f'_y},
\]
where $\mathrm{R}(y)$ is a polynomial in $y$ alone, of degree at most $m-1$.

\Unit{2.IV} \begin{headc} \textbf{IV. --- Integrals of rational functions of $\sin x$ and $\cos x$.} \end{headc}

\Para{17.} So far we have considered only integrals of algebraic differentials; in applications we shall often meet integrals of the form
\[
\int f(\sin x,\cos x)\,dx,
\]
where $f$ is a rational function of $\sin x$ and $\cos x$. These integrals can be

\Folio{66}%
reduced at once to integrals of rational functions: for if we put
\[
\tang\frac{x}{2}=y,
\]
we have, as we know,
\[
\sin x=\frac{2y}{1+y^2},\qquad \cos x=\frac{1-y^2}{1+y^2};
\]
on the other hand, from the relation between $x$ and $y$, which can be written
\[
x=2\arctang y,
\]
we get
\[
dx=\frac{2\,dy}{1+y^2}.
\]
After these substitutions our integral therefore takes the form
\[
\int \mathrm{F}(y)\,dy,
\]
where $\mathrm{F}$ is a rational fraction in $y$.

The integration can be reduced to that of a rational fraction in another way: putting
\[
e^{xi}=z,
\]
we have, by Euler's formulas,
\[
\sin x=\frac{z^2-1}{2iz},\qquad \cos x=\frac{z^2+1}{2z};
\]
we shall also have
\[
dx=\frac{dz}{zi};
\]
so that after the substitutions we shall again have a rational fraction to integrate.

As an example of the first method of integration, let us calculate the arc of the parabola. Let $y^2=2px$ be the equation of the curve referred to its axis and the tangent at its vertex. Let us express the coordinates $x$ and $y$ of an arbitrary point on the curve in terms of the angle $\alpha$ that the tangent to the curve at this point makes with the $x$-axis. We have
\[
x=\frac{p}{2\tang^2\alpha},\qquad y=\frac{p}{\tang\alpha},
\]
\Folio{67}%
and we find at once
\[
ds^2=dx^2+dy^2=\frac{p^2\,d\alpha^2}{\sin^6\alpha}.
\]
We shall measure the arc from the vertex: $ds$ and $d\alpha$ will have opposite signs. We shall therefore have
\[
s=-p\int_{\frac{\pi}{2}}^\alpha\frac{d\alpha}{\sin^3\alpha}.
\]
To calculate this integral, put
\[
\tang\frac{\alpha}{2}=y;
\]
we then have
\[
s=-p\int_1^y\frac{(1+y^2)^2\,dy}{4y^3},
\]
which is integrated at once:
\[
s=-p\int_1^y\left(\frac{1}{4y^3}+\frac{1}{2y}+\frac{y}{4}\right)dy
=p\left(\frac{1}{8}\frac{1}{y^2}-\frac{1}{2}\log y-\frac{1}{8}y^2\right),
\]
and, on replacing $y$ by $\tang\dfrac{\alpha}{2}$,
\[
s=\frac{p}{2}\left(\frac{\cos\alpha}{\sin^2\alpha}-\log\tang\frac{\alpha}{2}\right).
\]

\Para{18.} The second method of integration can be modified so as to present the theory in its most elegant form. This is what Mr. Hermite does in his \emph{Cours d'Analyse}, and we shall give a brief account of it, following him.

Let us return to the integral
\[
\int f(\sin x,\cos x)\,dx.
\]
Replacing $\sin x$ and $\cos x$ by their values in terms of $z=e^{xi}$, we have
\[
f(\sin x,\cos x)=\mathrm{P}(z),
\]
where $\mathrm{P}$ is a rational function of $z$. We shall try to put $\mathrm{P}(z)$, regarded as a function of $x$, in the form
\Folio{68}%
best suited for integration. Decomposing $\mathrm{P}(z)$ into partial fractions, we have
\[
\mathrm{P}(z)=\pi(z)+\sum \frac{\mathrm{B}_n}{z^n}+\sum \frac{\mathrm{A}_n}{(z-a)^n},
\]
where $\pi(z)$ is a polynomial; we see that the second term comes from the root $z=0$ that might occur in the denominator of $\mathrm{P}(z)$, and that we are thus displaying separately. The other roots $a$ are nonzero. Putting
\[
a=e^{i\alpha},
\]
we have first
\[
\frac{1}{z-a}=\frac{1}{e^{xi}-e^{\alpha i}}
=\frac{e^{-\alpha i}}{2}\left(-1-i\cot\frac{x-\alpha}{2}\right),
\]
an immediate consequence of the relation that gives $\cot x$ in terms of $e^{xi}$. The terms
\[
\sum\frac{\mathrm{A}_n}{(z-a)^n}
\]
now appear in the form of a polynomial in $\cot\dfrac{x-\alpha}{2}$.

This form is not well suited for integration; but we can express the various powers of $\cot\dfrac{x-\alpha}{2}$ as \emph{linear} functions of $\cot\dfrac{x-\alpha}{2}$ and its derivatives. Indeed, for the second power we have
\[
\cot^2 x=-1-\frac{d\cot x}{dx}.
\]
Suppose that in general, up to order $n$, we have
\[
\cot^n x=\mathrm{C}+\sum_{k=0}^{k=n-1}\mathrm{C}_k\frac{d^k\cot x}{dx^k},
\]
where the $\mathrm{C}$ are constants; the same will hold for $\cot^{n+1}x$. Indeed, differentiate both sides of the preceding identity: we shall have
\[
n\cot^{n-1}x(-1-\cot^2x)=\sum_{k=0}^{k=n-1}\mathrm{C}_k\frac{d^{k+1}\cot x}{dx^{k+1}};
\]
\Folio{69}%
now, since $\cot^{n-1}x$ can be expressed as stated, this relation shows that the same property will still hold for $\cot^{n+1}x$.

After these reductions we therefore have
\[
\frac{\mathrm{A}_1}{z-a}+\frac{\mathrm{A}_2}{(z-a)^2}+\cdots+\frac{\mathrm{A}_n}{(z-a)^n}
=\mathrm{C}+\sum_{k=0}^{k=n-1}\mathrm{B}_k\frac{d^k\cot\left(\dfrac{x-\alpha}{2}\right)}{dx^k}.
\]
If we multiply this expression by $dx$ and wish to integrate, the integration is immediate, since the only quadrature to perform is
\[
\int \cot\frac{x-\alpha}{2}\,dx,
\]
which is equal to $2\log\sin\dfrac{x-\alpha}{2}$.

A similar calculation can be made for all the nonzero roots $a$. It therefore remains only to consider the terms
\[
\pi(z)+\sum\frac{\mathrm{B}_n}{z^n};
\]
but on replacing $z$ by $\cos x+i\sin x$, this expression takes the form
\[
\sum(\alpha_n\cos nx+\beta_n\sin nx),
\]
which is integrated at once.

These general remarks will suffice; for applications I shall refer the reader to Mr. Hermite's \emph{Cours d'Analyse}, where they will find the most interesting developments of this method of reduction.

\ornament

\clearpage
\Unit{c3}
\Folio{70}%
\ChapHead{CHAPTER III.}{CURVILINEAR INTEGRALS.}

\Unit{3.I} \begin{headc} \textbf{I. --- Definition of curvilinear integrals.} \end{headc}

\Para{1.} It is the notion of a single sum of elements of the form $f(x_i)\,dx_i$ that has played the essential part so far; we shall try to generalize it. Let us begin with an extension that, though it involves no new idea, will be very useful to us later.

Consider a function $\mathrm{P}(x,y)$ of the two variables $x$ and $y$, and take two points $\alpha$ and $\beta$ in the plane $(\mathrm{O}x,\mathrm{O}y)$ with coordinates $(a,\mathrm{A})$ and $(b,\mathrm{B})$: we join them by a curve C (\emph{fig.} 2).

\figtwo

Divide the arc $\widehat{\alpha\beta}$ into a certain number of intervals by the points of subdivision $\alpha_1$, $\alpha_2,\ldots,\alpha_{n-1}$, whose coordinates will be $(x_1,y_1)(x_2,y_2)\cdots(x_{n-1},y_{n-1})$; we form the sum
\[
\mathrm{P}(a,\mathrm{A})(x_1-a)+\mathrm{P}(x_1,y_1)(x_2-x_1)+\cdots+\mathrm{P}(x_{n-1},y_{n-1})(b-x_{n-1}),
\]
just like the one, as we see, that led us
\Folio{71}%
to the definite integral, with the sole difference that the function $\mathrm{P}$ depends not only on $x$ but also on $y$.

As all the intervals $(\alpha_i,\alpha_{i+1})$ tend to zero and their number increases indefinitely, this \emph{sum} tends to a limit. To see why, we could repeat the arguments we made at the outset; it is quicker to reduce this \emph{sum} to the \emph{sums} considered so far. Take the simplest case, in which the curve $\widehat{\alpha\beta}$ is such that to each value of $x$ there corresponds only one value of $y$. Let $y=\varphi(x)$ be the equation of this curve $\widehat{\alpha,\beta}$; we suppose that the function $\varphi(x)$ is continuous from $a$ to $b$. Putting $\mathrm{P}[x,\varphi(x)]=\mathrm{F}(x)$, we see that the preceding sum is nothing other than
\[
\mathrm{F}(a)(x_1-a)+\mathrm{F}(x_1)(x_2-x_1)+\cdots+\mathrm{F}(x_{n-1})(b-x_{n-1});
\]
so its limit is the definite integral
\[
\int_a^b \mathrm{P}[x,\varphi(x)]\,dx.
\]
This integral is represented by the symbol
\[
\int_{\mathrm{C}} \mathrm{P}(x,y)\,dx;
\]
it is called \emph{a curvilinear integral} taken along the curve C from $\alpha$ to $\beta$. For this integral to have a meaning, it is not enough to give the endpoints $\alpha$ and $\beta$; we must also indicate the path taken from $\alpha$ to $\beta$.

It may happen that the curve joining $\alpha$ to $\beta$ is met at

\figthree
more than one point by a line parallel to the $y$-axis. We shall then divide the arc into a certain number of parts
\Folio{72}%
on each of which only one value of $y$ corresponds to each value of $x$. The endpoints of these arcs will be the points where the tangent to the curve is parallel to $\mathrm{O}y$. Take, for example, \emph{fig.} 3. On the arc $(\alpha\beta)$ there will be a point $\gamma$ where the tangent is parallel to $\mathrm{O}y$. The integral from $\alpha$ to $\gamma$ is calculated as above, and so is the integral from $\gamma$ to $\beta$; but in the second case the function $y=\varphi(x)$ to substitute in $\mathrm{P}$ will not be the same as in the first.

\Para{2.} In the same way we define the curvilinear integral
\[
\int_{\mathrm{C}} \mathrm{Q}(x,y)\,dy,
\]
taken along an arc C and in which the variable of summation is $y$. It is the limit of the sum of the elements
\[
\mathrm{Q}(a,\mathrm{A})(y_1-\mathrm{A})+\mathrm{Q}(x_1,y_1)(y_2-y_1)+\cdots+\mathrm{Q}(x_{n-1},y_{n-1})(\mathrm{B}-y_{n-1}),
\]
and the same considerations will serve to reduce it to a definite integral.

We can give a more general method for calculating a curvilinear integral, which we shall use frequently. Let
\[
x=f(t),\qquad y=\varphi(t),
\]
be the coordinates of an arbitrary point of the curve expressed in terms of a parameter $t$. These two functions will be supposed continuous in $t$; as $t$ varies from $t_0$ to $t_1$, the point $(x,y)$ will describe the arc C. Suppose further that the functions $f(t)$ and $\varphi(t)$ have derivatives $f'(t)$ and $\varphi'(t)$ and that these derivatives are continuous functions of $t$, except perhaps at a finite number of values of $t$, at which $f'(t)$ and $\varphi'(t)$ may jump from one finite value to another. Under these conditions, if we recall what we saw about a change of variable in definite integrals (§ 11, Chap. I) and about possible discontinuities (§ 7, Chap. I) in the functions we integrate, it is clear that the curvilinear integral
\[
\int_{\mathrm{C}} \mathrm{P}\,dx,
\]
\Folio{73}%
taken along the curve C can be expressed, with $t$ as the variable of summation, by the ordinary definite integral
\[
\int_{t_0}^{t_1}\mathrm{P}(f,\varphi)f'(t)\,dt.
\]
By allowing the stated discontinuities in $f'(t)$ and $\varphi'(t)$, we can have curves with corners, where the tangent changes direction abruptly; we made this assumption to allow more general curves.

The most important curvilinear integrals, and the ones we shall most often have to deal with, take the form of the sum of the two preceding integrals:
\[
\int_{\mathrm{C}} \mathrm{P}(x,y)\,dx+\mathrm{Q}(x,y)\,dy.
\]
Using the parameter $t$ as before, we can write this integral as
\[
\int_{t_0}^{t_1}\big[\mathrm{P}(f,\varphi)f'+\mathrm{Q}(f,\varphi)\varphi'\big]\,dt.
\]

\Unit{3.II} \begin{headc} \textbf{II. --- Condition for the curvilinear integral $\displaystyle\int \mathrm{P}\,dx+\mathrm{Q}\,dy$\\ to depend only on its limits.} \end{headc}

\Para{3.} We shall ask a question of great importance in analysis and mathematical physics. I suppose we have a region in the plane \emph{bounded by a single contour}, and that in this region the functions $\mathrm{P}(x,y)$ and $\mathrm{Q}(x,y)$ are continuous, as are their first-order partial derivatives. It is understood that the point $(x,y)$ and the curves we shall have to draw do not leave the region under consideration. Let us pose the following problem:

\emph{What condition must the functions $\mathrm{P}$ and $\mathrm{Q}$ satisfy for the integral $\displaystyle\int_{\mathrm{A}}^{\mathrm{A}'}\mathrm{P}\,dx+\mathrm{Q}\,dy$, taken along an arbitrary curve drawn between two arbitrary points $\mathrm{A}$ and $\mathrm{A}'$, to depend%
\Folio{74}%
not on the path taken but only on the coordinates of these two points?}

To find this condition, we shall turn to a method \emph{of the utmost generality} in mathematics, which has been called \emph{the method of variations}. This is not the place to set it out in detail. Let us confine ourselves to the following remarks, which we shall have occasion to use.

Let $y=f(x)$ be the equation of an arc joining the point A with coordinates $(a,b)$ to the point A$'$ with coordinates $(a',b')$. We can regard this curve as belonging to a family of curves that depend on an arbitrary parameter $\alpha$ and all pass through A and A$'$, the given curve corresponding to the value $\alpha_0$ of this parameter. Such is, for example, the family of curves
\[
\tag{1}
y=f(x)+(\alpha-\alpha_0)(x-a)(x-a')\varphi(x,\alpha),
\]
where $\varphi(x,\alpha)$ is an arbitrary continuous function of $x$ and $\alpha$. With this understood, form the curvilinear integral from A to A$'$ along any of these curves; in general this integral will be a function of $\alpha$, since it varies with the curve. If we suppose, as in the proposed problem, that the integral does not depend on the path, this function of $\alpha$ must reduce to a constant.

In what follows we shall have to take differentials with respect to $x$ and with respect to $\alpha$: the former will be represented by the letter $d$, the latter by $\delta$. The differential of a function $\mathrm{S}(x,\alpha)$ with respect to $\alpha$ is often called the \emph{variation} of that function. It is clear that we shall have $d\,\delta \mathrm{S}=\delta\,d\mathrm{S}$, since we can reverse the order of differentiation, the two variables $x$ and $\alpha$ being independent; the preceding equality simply expresses the identity
\[
\frac{\partial^2\mathrm{S}}{\partial x\,\partial\alpha}=\frac{\partial^2\mathrm{S}}{\partial\alpha\,\partial x}.
\]
Let us return to the integral
\[
\mathrm{I}=\int_a^{a'}\mathrm{P}\,dx+\mathrm{Q}\,dy,
\]
taken by varying $x$ from $a$ to $a'$, with $y$ defined by equation (1), and calculate its differential with respect to $\alpha$, that is, its variation $\delta \mathrm{I}$. Under the integral sign, $\mathrm{P}$, $\mathrm{Q}$, and $dy$ are functions%
\Folio{75}%
of $\alpha$, since $y$ is a function of $x$ and $\alpha$. Let us apply the rule for differentiation under the integral sign: this gives us
\[
\delta \mathrm{I}=\int_a^{a'}\delta \mathrm{P}\,dx+\delta \mathrm{Q}\,dy+\mathrm{Q}\,\delta dy.
\]
Now
\[
\delta \mathrm{P}=\frac{\partial \mathrm{P}}{\partial y}\delta y,\qquad
\delta \mathrm{Q}=\frac{\partial \mathrm{Q}}{\partial y}\delta y
\]
and, as we said,
\[
\delta\,dy=d\,\delta y;
\]
so we can write
\[
\delta \mathrm{I}=\int_a^{a'}\left(\frac{\partial \mathrm{P}}{\partial y}\,dx+\frac{\partial \mathrm{Q}}{\partial y}\,dy\right)\delta y+\int_a^{a'}\mathrm{Q}\,d\,\delta y.
\]
Integrate this last integral by parts; we shall have
\[
\int_a^{a'}\mathrm{Q}\,d\,\delta y=(\mathrm{Q}\delta y)_a^{a'}-\int_a^{a'}\left(\frac{\partial \mathrm{Q}}{\partial x}\,dx+\frac{\partial \mathrm{Q}}{\partial y}\,dy\right)\delta y.
\]
Now $\delta y$ is zero for $x=a$ and $x=a'$, since all the curves of the family (1) pass through A and A$'$. Noticing that the terms in $\dfrac{\partial \mathrm{Q}}{\partial y}$ cancel of their own accord, we are therefore left, for $\delta \mathrm{I}$, with
\[
\delta \mathrm{I}=\int_a^{a'}\left(\frac{\partial \mathrm{P}}{\partial y}-\frac{\partial \mathrm{Q}}{\partial x}\right)\delta y\,dx,
\]
and this quantity must be zero, since $\mathrm{I}$ is not to depend on $\alpha$.

Suppose that, in equation (1), $\varphi$ depends only on $x$. We shall have
\[
\delta y=(x-a)(x-a')\varphi(x)\delta\alpha.
\]
So in this case the variation $\delta \mathrm{I}$ is given by the formula
\[
\delta \mathrm{I}=\delta\alpha\int_a^{a'}\left(\frac{\partial \mathrm{P}}{\partial y}-\frac{\partial \mathrm{Q}}{\partial x}\right)(x-a)(x-a')\varphi(x)\,dx.
\]
We integrate along a curve C of the family (1); on that curve $\dfrac{\partial \mathrm{P}}{\partial y}-\dfrac{\partial \mathrm{Q}}{\partial x}$ must be identically zero: for otherwise,%
\Folio{76}%
this difference would have one sign at some places on the curve and another at others. Now $\varphi(x)$ is an arbitrary continuous function that could be chosen so that the product
\[
\left(\frac{\partial \mathrm{P}}{\partial y}-\frac{\partial \mathrm{Q}}{\partial x}\right)(x-a)(x-a')\varphi(x)
\]
had an unvarying sign, and consequently $\delta \mathrm{I}$ would not be zero. \emph{We shall therefore have identically}
\[
\frac{\partial \mathrm{P}}{\partial y}=\frac{\partial \mathrm{Q}}{\partial x},
\]
along every curve joining A to A$'$, and hence for every value of $(x,y)$.

\Para{4.} In the preceding calculation we supposed that the curve was given by an equation of the form $y=\varphi(x)$. It is useful to calculate the variation of the integral when $x$ and $y$ are functions of $t$, $f(t)$ and $\varphi(t)$, defining a curve through A and A$'$, so that for $t=t_0$ we have $x=a$, $y=b$, and for $t=t_1$ we have $x=a'$, $y=b'$.

Following the same idea as above, take a family of curves
\[
\begin{aligned}
x&=f(t)+(\alpha-\alpha_0)(t-t_1)(t-t_0)\psi(t,\alpha),\\
y&=\varphi(t)+(\alpha-\alpha_0)(t-t_1)(t-t_0)\chi(t,\alpha).
\end{aligned}
\]
The integral
\[
\mathrm{I}=\int_{t_0}^{t_1}\mathrm{P}\,dx+\mathrm{Q}\,dy
\]
will have the variation
\[
\delta \mathrm{I}=\int_{t_0}^{t_1}\delta \mathrm{P}\,dx+\delta \mathrm{Q}\,dy+\mathrm{P}\,\delta dx+\mathrm{Q}\,\delta dy;
\]
now here
\[
\delta \mathrm{P}=\frac{\partial \mathrm{P}}{\partial x}\delta x+\frac{\partial \mathrm{P}}{\partial y}\delta y,\qquad
\delta \mathrm{Q}=\frac{\partial \mathrm{Q}}{\partial x}\delta x+\frac{\partial \mathrm{Q}}{\partial y}\delta y.
\]
We integrate the last two terms by parts, as before, which gives
\[
\int_{t_0}^{t_1}\mathrm{P}\,\delta dx=\int_{t_0}^{t_1}\mathrm{P}\,d\,\delta x=-\int_{t_0}^{t_1}d\mathrm{P}\,\delta x,
\]
\Folio{77}%
and an integral of the same form for the last term. Finally, on replacing $d\mathrm{P}$ by
\[
\frac{\partial \mathrm{P}}{\partial x}\,dx+\frac{\partial \mathrm{P}}{\partial y}\,dy,
\]
we have
\[
\delta \mathrm{I}=\int_{t_0}^{t_1}\left(\frac{\partial \mathrm{P}}{\partial y}-\frac{\partial \mathrm{Q}}{\partial x}\right)(\delta y\,dx-\delta x\,dy).
\]
This brings us back to the necessary condition, $\dfrac{\partial \mathrm{P}}{\partial y}=\dfrac{\partial \mathrm{Q}}{\partial x}$, for this integral not to depend on $\alpha$.

\Para{5.} We shall now establish that this condition is sufficient. Suppose we have two curves passing through A and A$'$, and let the first be given by
\[
x=f(t),\qquad y=\varphi(t),
\]
and the second by
\[
x=f_1(t),\qquad y=\varphi_1(t),
\]
with the endpoints corresponding, in both cases, to $t=t_0$, $t=t_1$.

I consider the family of curves, with a parameter $\alpha$, defined by the equations
\[
\tag{2}
\left\{
\begin{aligned}
x&=f(t)\frac{\alpha-\alpha_2}{\alpha_1-\alpha_2}+f_1(t)\frac{\alpha-\alpha_1}{\alpha_2-\alpha_1},\\
y&=\varphi(t)\frac{\alpha-\alpha_2}{\alpha_1-\alpha_2}+\varphi_1(t)\frac{\alpha-\alpha_1}{\alpha_2-\alpha_1};
\end{aligned}
\right.
\]
$\alpha_1$ and $\alpha_2$ are two constants: for $\alpha=\alpha_1$ we shall have the first curve, and $\alpha=\alpha_2$ will give the second. Now, looking back at the expression for $\delta \mathrm{I}$, we see that this variation is zero since $\dfrac{\partial \mathrm{P}}{\partial y}=\dfrac{\partial \mathrm{Q}}{\partial x}$. Thus $\mathrm{I}$, \emph{being independent of $\alpha$, will have the same value for the first and second curves}: this is what we wanted to establish.

One remark is needed. As $\alpha$ varies from $\alpha_1$ to $\alpha_2$, the curves represented by equation (2) deform continuously, passing from the curve $(f,\varphi)$ to the curve $(f_1,\varphi_1)$; they will therefore sweep out all the space between these two curves. The two functions $\mathrm{P}(x,y)$ and $\mathrm{Q}(x,y)$, as well as their first-order derivatives, must therefore be continuous throughout this space;
\Folio{78}%
and this will indeed be so under our assumptions, for, since the area under consideration is bounded by a single contour, two curves lying in it and having the same endpoints can be brought into one another without leaving it.

\Para{6.} We can give the preceding results another form; but first let us give a new definition. By an \emph{integral along a closed contour} we mean a curvilinear integral whose point of arrival coincides with its starting point. If the function to be integrated can have only one value at every point of the contour of integration, the integral will obviously have the same value whatever the starting point may be. Moreover, this integration may be carried out in either sense; we shall specify the sense as follows, taking the more general case of an area A bounded by one or more closed curves C, C$'$, C$''$. In \emph{fig.} 4, this will be the area inside C and outside the curves C$'$ and C$''$. Let us draw

\figfour
around a point P of this area an element of surface bounded by the contour $\gamma$. \emph{The positive sense} on this contour is such that a moving point tracing it moves in the direction from $\mathrm{O}x$ to $\mathrm{O}y$ with respect to P. Now suppose that P is near an arbitrary portion of the contour C, C$'$, C$''$ and that part of the perimeter $\gamma$ belongs to that contour. A definite sense is then fixed on it, and we shall again call it the \emph{positive sense}.

\Folio{79}%
With this understood, we can state the following theorem:

\emph{The integral $\displaystyle\int \mathrm{P}\,dx+\mathrm{Q}\,dy$, taken along any closed contour bounding an area at every point of which the functions P and Q are continuous and satisfy the relation $\dfrac{\partial \mathrm{P}}{\partial y}=\dfrac{\partial \mathrm{Q}}{\partial x}$, is zero.}

The proof of this theorem is immediate: we need only take two points A and B on the contour (\emph{fig.} 5); the integral along the arc $\widehat{\mathrm{ACB}}$ will equal the integral along the arc $\widehat{\mathrm{A}\mathrm{C}'\mathrm{B}}$:
\[
\int_{\mathrm{ACB}}\mathrm{P}\,dx+\mathrm{Q}\,dy=\int_{\mathrm{A}\mathrm{C}'\mathrm{B}}\mathrm{P}\,dx+\mathrm{Q}\,dy.
\]
We shall therefore have
\[
\int \mathrm{P}\,dx+\mathrm{Q}\,dy=0,
\]
when we take the integral along ACBC'A, since a curvilinear integral changes sign when we traverse the arc of integration in the opposite sense.

\figfive

\Para{7.} In what precedes we supposed that the area in which the point $(x,y)$ remained, and in which the functions P and Q and their first-order derivatives were continuous, was bounded by a single contour. The theorem we have established has further consequences of interest when the area is bounded by any number of contours. First, it is clear that the integral along a closed contour will certainly be zero if that contour can be reduced to a point by a continuous deformation without crossing the boundary of the area. Now if we consider an arbitrary closed curve drawn inside the boundary (\emph{fig.} 6),
\Folio{80}%
for example the curve $\Gamma$ in the area A bounded by the curves C, C$'$, and C$''$, the integral along $\Gamma$ will not in general be zero; but consider a second curve $\Gamma'$ that can be deformed continuously into $\Gamma$ without crossing any of the curves C;

\figsix
\emph{the integrals taken along $\Gamma$ and $\Gamma'$ in the same sense, the positive sense for example, will be equal}, if, as we suppose, the relation
\[
\tag{3}
\frac{\partial \mathrm{P}}{\partial y}=\frac{\partial \mathrm{Q}}{\partial x}
\]
holds in the area A and the functions P and Q, as well as their first-order derivatives, are continuous. This follows because the variation of the integral is zero as we pass from $\Gamma'$ to $\Gamma$ by a continuous deformation.

In some cases the deformation can be made so that the new contour consists of two or more distinct parts. Thus (\emph{fig.} 7), the integral along a contour $\Gamma$

\figseven
enclosing the two boundary curves C$'$ and C$''$ will equal the sum of the curvilinear integrals along the contours $\Gamma'$ and $\Gamma''$, which enclose C$'$ and C$''$, respectively.

\Folio{81}%
Indeed, we can deform $\Gamma$ so as to reduce it to the contour $\Gamma'mn\Gamma''nm$; here we must regard $mn$ as a line with two edges. The integrals along $mn$ and $nm$ obviously cancel.

\Unit{3.III} \begin{headc} \textbf{III. --- The curvilinear integral considered as a function\\ of its upper limit.} \end{headc}

\Para{8.} To be definite, let us take a simple contour inside which the functions P and Q and their partial derivatives are continuous and satisfy condition (3).

Since the integral
\[
\int_{(a,b)}^{(x,y)} \mathrm{P}\,dx+\mathrm{Q}\,dy,
\]
taken from a point $(a,b)$ to a variable point $(x,y)$ does not depend on the path taken, we can regard it as a function $u$ of $x$ and $y$. Let us find its derivatives with respect to $x$ and $y$. First keeping $y$ constant, we vary $x$ by $\Delta x$, and so we shall have
\[
u(x+\Delta x,y)-u(x,y)=\int_{(x,y)}^{(x+\Delta x,y)} \mathrm{P}\,dx+\mathrm{Q}\,dy;
\]
for we may suppose that to go from $(a,b)$ to $(x+\Delta x,y)$ we first follow the same path as to $(x,y)$. Then, to go from $(x,y)$ to $(x+\Delta x,y)$, we can follow the straight line: the integral then reduces to
\[
\int_x^{x+\Delta x} \mathrm{P}(x,y)\,dx=\Delta x.\mathrm{P}(x+\theta\Delta x,y),\qquad (0<\theta<1).
\]
We shall therefore have
\[
\frac{u(x+\Delta x,y)-u(x,y)}{\Delta x}=\mathrm{P}(x+\theta\Delta x,y),
\]
from which we conclude that
\[
\frac{\partial u}{\partial x}=\mathrm{P}(x,y),
\]
and by a similar argument
\[
\frac{\partial u}{\partial y}=\mathrm{Q}(x,y).
\]
Thus the function $u(x,y)$ has P and Q as its partial derivatives.

\Folio{82}%
It is obvious, moreover, that if we have a function $u(x,y)$ with partial derivatives P and Q, then
\[
\frac{\partial \mathrm{P}}{\partial y}=\frac{\partial \mathrm{Q}}{\partial x},
\]
which follows from the identities
\[
\frac{\partial^2u}{\partial x\,\partial y}=\frac{\partial \mathrm{Q}}{\partial x},\qquad
\frac{\partial^2u}{\partial y\,\partial x}=\frac{\partial \mathrm{P}}{\partial y}.
\]

\Para{9.} Given two functions $\mathrm{P}(x,y)$ and $\mathrm{Q}(x,y)$ satisfying the preceding relation, we can use a more elementary method to find a function $u(x,y)$ having these two functions as its first-order partial derivatives. From the relation
\[
\frac{\partial u}{\partial x}=\mathrm{P}(x,y),
\]
we get, by integrating with respect to $x$ and treating $y$ as an arbitrary parameter,
\[
u=\int_{x_0}^{x}\mathrm{P}(x,y)\,dx+\varphi(y),
\]
where $\varphi(y)$ is an arbitrary function of $y$.

Can we choose $\varphi(y)$ so that $\frac{\partial u}{\partial y}=\mathrm{Q}$? We must have
\[
\mathrm{Q}(x,y)=\int_{x_0}^{x}\frac{\partial \mathrm{P}}{\partial y}\,dx+\varphi'(y),
\]
or, on replacing $\frac{\partial \mathrm{P}}{\partial y}$ by $\frac{\partial \mathrm{Q}}{\partial x}$ and integrating,
\[
\mathrm{Q}(x,y)=\mathrm{Q}(x,y)-\mathrm{Q}(x_0,y)+\varphi'(y);
\]
hence
\[
\varphi(y)=\int_{y_0}^{y} \mathrm{Q}(x_0,y)\,dy,
\]
and so, finally,
\[
u=\int_{x_0}^{x}\mathrm{P}(x,y)\,dx+\int_{y_0}^{y}\mathrm{Q}(x_0,y)\,dy.
\]

\Folio{83}%
Notice that the curvilinear integral
\[
\int_{(x_0,y_0)}^{(x,y)} \mathrm{P}\,dx+\mathrm{Q}\,dy
\]
could have led us to the same form for $u$. Indeed, take as the contour of integration the two line segments obtained by drawing lines through $(x_0,y_0)$ and $(x,y)$ parallel to $\mathrm{O}y$ and $\mathrm{O}x$, respectively: the integral along the line parallel to $\mathrm{O}y$ reduces to
\[
\int_{y_0}^{y} \mathrm{Q}(x_0,y)\,dy,
\]
and that along the line parallel to $\mathrm{O}x$ to
\[
\int_{x_0}^{x} \mathrm{P}(x,y)\,dx.
\]
The sum of these two integrals gives exactly the value of $u$ found above.

\Unit{3.IV} \begin{headc} \textbf{IV. --- Examples of integrals taken along a closed contour.\\ Common roots of two equations.} \end{headc}

\Para{10.} We said that an integral taken along a closed contour is not necessarily zero; take, for example, the integral
\[
\frac{1}{2\pi}\int \frac{x\,dy-y\,dx}{x^2+y^2}.
\]
The integrability condition is satisfied. Let us find the value of the integral along a circle centered at the origin, taking the positive sense, for example.

With R denoting the radius of the circle and $\theta$ the polar angle, we shall have
\[
x=\mathrm{R}\cos\theta,\qquad y=\mathrm{R}\sin\theta;
\]
and hence
\[
x\,dy-y\,dx=\mathrm{R}^2\,d\theta.
\]
The integral therefore reduces to
\[
\frac{1}{2\pi}\int_0^{2\pi}d\theta=1.
\]

\Folio{84}%
The integral taken along this circle, and more generally along any closed curve going once around the origin, will be equal to \emph{one}.

\Para{11.} The preceding integral could be written
\[
\frac{1}{2\pi}\int d\arctang\frac{y}{x};
\]
let us now take the integral
\[
\mathrm{I}=\frac{1}{2\pi}\int d\left(\arctang\frac{\mathrm{F}_2}{\mathrm{F}_1}\right),
\]
where $\mathrm{F}_2$ and $\mathrm{F}_1$ are polynomials in $x$ and $y$, or, more generally still, functions of $x$ and $y$ that can be expanded in the neighborhood of any value $(x_0,y_0)$ of $x$ and $y$ in a series arranged in ascending powers of $x-x_0$ and $y-y_0$. This integral can be written
\[
\mathrm{I}=\frac{1}{2\pi}\int\frac{\mathrm{F}_1\,d\mathrm{F}_2-\mathrm{F}_2\,d\mathrm{F}_1}{\mathrm{F}_1^2+\mathrm{F}_2^2},
\]
or again
\[
\tag{4}
\mathrm{I}=\frac{1}{2\pi}\int \mathrm{P}\,dx+\mathrm{Q}\,dy,
\]
where P and Q denote the expressions
\[
\mathrm{P}=\frac{\mathrm{F}_1\dfrac{\partial \mathrm{F}_2}{\partial x}-\mathrm{F}_2\dfrac{\partial \mathrm{F}_1}{\partial x}}{\mathrm{F}_1^2+\mathrm{F}_2^2},\qquad
\mathrm{Q}=\frac{\mathrm{F}_1\dfrac{\partial \mathrm{F}_2}{\partial y}-\mathrm{F}_2\dfrac{\partial \mathrm{F}_1}{\partial y}}{\mathrm{F}_1^2+\mathrm{F}_2^2},
\]
which obviously satisfy $\dfrac{\partial \mathrm{P}}{\partial y}=\dfrac{\partial \mathrm{Q}}{\partial x}$.

Now consider any closed contour C at no point of which the two functions $\mathrm{F}_1$ and $\mathrm{F}_2$ vanish simultaneously. The integral (4), taken along this contour in the positive sense, has a remarkable meaning that we propose to find. First, if inside the contour there is no common root of the two equations
\[
\mathrm{F}_1(x,y)=0,
\]
\[
\mathrm{F}_2(x,y)=0,
\]
\Folio{85}%
the integral is zero by the fundamental theorem (§ 6). But suppose there are one or more common roots of these two equations: we can draw a contour around each of them, and the integral along the original contour will equal the sum of the integrals along these individual contours.

Let us find the value of any one of these integrals; a shift of axes lets us put the corresponding root at the origin.

In the neighborhood of $x=0$, $y=0$, we shall have
\[
\begin{aligned}
\mathrm{F}_1(x,y)&=a_1x+b_1y+\cdots,\\
\mathrm{F}_2(x,y)&=a_2x+b_2y+\cdots,
\end{aligned}
\]
where the unwritten terms are of degree greater than one: we restrict ourselves essentially to the case where $a_1b_2-a_2b_1$ is nonzero, that is, where the point $(x=0,y=0)$ is a simple point of intersection of the curves $\mathrm{F}_1=0$, $\mathrm{F}_2=0$.

I say that the integral will not change in value if we retain only the first-degree terms of $\mathrm{F}_1$ and $\mathrm{F}_2$. Indeed, suppose we integrate along a circle of radius $\rho$ centered at the origin: in the integral I we shall have a term independent of $\rho$ and a part that becomes infinitely small with $\rho$. The term independent of $\rho$ is nothing other than the integral I in which $\mathrm{F}_1$ and $\mathrm{F}_2$ are replaced by
\[
a_1x+b_1y \qquad \text{and}\qquad a_2x+b_2y;
\]
the second part must vanish, since the integral does not depend on $\rho$, and we have
\[
\mathrm{I}=\frac{\mathrm{D}}{2\pi}\int\frac{x\,dy-y\,dx}{[(a_1x+b_1y)^2+(a_2x+b_2y)^2]},
\]
putting
\[
\mathrm{D}=a_1b_2-a_2b_1.
\]
To calculate this integral quickly, take as a new contour of integration the ellipse represented by the equation
\[
(a_1x+b_1y)^2+(a_2x+b_2y)^2=1,
\]
supposed traversed in the positive sense.

\Folio{86}%
The integral then reduces to
\[
\mathrm{I}=\frac{\mathrm{D}}{2\pi}\int x\,dy-y\,dx.
\]
But if we use polar coordinates $\rho$ and $\theta$, so that
\[
x=\rho\cos\theta,\qquad y=\rho\sin\theta,
\]
we shall have
\[
x\,dy-y\,dx=\rho^2\,d\theta;
\]
hence
\[
\mathrm{I}=\frac{\mathrm{D}}{2\pi}\int_0^{2\pi}\rho^2\,d\theta.
\]

The geometric meaning of the essentially positive integral on the right-hand side is easy to find: it is twice the area of our ellipse. Now the area of the ellipse, as is easily found, is
\[
\frac{\pi}{|\mathrm{D}|},
\]
where $|\mathrm{D}|$ denotes the absolute value of D. We therefore have
\[
\mathrm{I}=\frac{\mathrm{D}}{|\mathrm{D}|},
\]
and hence $\mathrm{I}=\pm1$, according as D is positive or negative.

As for D, it is simply the value of the functional determinant
\[
\begin{vmatrix}
\dfrac{\partial \mathrm{F}_1}{\partial x} & \dfrac{\partial \mathrm{F}_1}{\partial y}\\\noalign{\vskip 5pt}
\dfrac{\partial \mathrm{F}_2}{\partial x} & \dfrac{\partial \mathrm{F}_2}{\partial y}
\end{vmatrix},
\]
when we substitute for $x$ and $y$ the coordinates of the root in question. Each root for which this determinant is positive therefore contributes $+1$ to the integral, and $-1$ if the determinant is negative. We can therefore state the following theorem:

\emph{The integral}
\[
\mathrm{I}=\frac{1}{2\pi}\int\frac{\mathrm{F}_1\,d\mathrm{F}_2-\mathrm{F}_2\,d\mathrm{F}_1}{\mathrm{F}_1^2+\mathrm{F}_2^2},
\]
\emph{taken along a closed contour in the positive sense, is equal
\Folio{87}%
to the excess of the number of roots of the system of equations}
\[
\mathrm{F}_1(x,y)=0,\qquad \mathrm{F}_2(x,y)=0,
\]
\emph{for which the functional determinant $\dfrac{\partial \mathrm{F}_1}{\partial x}\dfrac{\partial \mathrm{F}_2}{\partial y}-\dfrac{\partial \mathrm{F}_1}{\partial y}\dfrac{\partial \mathrm{F}_2}{\partial x}$ is positive over the number of roots for which this determinant is negative.}

We see the importance of the sign of the functional determinant: no formula is known, at least in general, that gives the number of roots of the preceding two equations inside a contour; but if the functional determinant has the same sign whatever $x$ and $y$ may be, the preceding statement will let us find the number of roots. Take, in particular, a polynomial $f(z)$ with arbitrary coefficients; if we put $z=x+iy$, we shall have
\[
f(z)=\mathrm{F}_1(x,y)+i\mathrm{F}_2(x,y),
\]
where $\mathrm{F}_1$ and $\mathrm{F}_2$ are two polynomials in $x$ and $y$. Now, by differentiating the preceding identity with respect to $x$ and $y$, we find
\[
f'(x+iy)=\frac{\partial \mathrm{F}_1}{\partial x}+i\frac{\partial \mathrm{F}_2}{\partial x},
\]
\[
if'(x+iy)=\frac{\partial \mathrm{F}_1}{\partial y}+i\frac{\partial \mathrm{F}_2}{\partial y},
\]
and hence
\[
\frac{\partial \mathrm{F}_1}{\partial x}=\frac{\partial \mathrm{F}_2}{\partial y},\qquad
\frac{\partial \mathrm{F}_1}{\partial y}=-\frac{\partial \mathrm{F}_2}{\partial x}.
\]
The functional determinant of $\mathrm{F}_1$ and $\mathrm{F}_2$ reduces to
\[
\left(\frac{\partial \mathrm{F}_1}{\partial x}\right)^2+
\left(\frac{\partial \mathrm{F}_1}{\partial y}\right)^2,
\]
and is positive; consequently, the integral I will give the number of roots inside a closed contour. We thus come back to an important theorem due to Cauchy, which we shall study more fully in the theory of functions.

\ornament

\clearpage
\Unit{c4}
\Folio{88}%
\ChapHead{CHAPTER IV.}{DOUBLE INTEGRALS.}

\Unit{4.I}
\begin{headc}
\textbf{I. --- Definition of double integrals.}
\end{headc}

\Para{1.} We are going to extend the notion of an integral once more. Starting as always from the same fundamental idea, we shall be led to the notion of \emph{the double integral}. Let $f(x,y)$ be a function of two variables $x$ and $y$. Let $x$ vary between $x_0$ and $\mathrm{X}$, and $y$ between $y_0$ and $\mathrm{Y}$. We shall suppose that $f(x,y)$ remains continuous for all these values of $x$ and $y$. To pass from a single summation to a double summation, it is natural to divide the intervals $(x_0,\mathrm{X})$ and $(y_0,\mathrm{Y})$ as we have done before. This gives us the sequences
\[
\begin{aligned}
x_0,\quad x_1,\quad x_2,\quad \ldots,\quad x_{n-1},\quad \mathrm{X},\\
y_0,\quad y_1,\quad y_2,\quad \ldots,\quad y_{p-1},\quad \mathrm{Y},
\end{aligned}
\]
and we shall consider the double sum
\[
\tag{1}
\mathrm{S}=\sum_{i=0}^{i=n-1}\sum_{k=0}^{k=p-1}f(x_i,y_k)(x_{i+1}-x_i)(y_{k+1}-y_k),
\]
extending it to all values of $i$ and $k$ from $0$ to $n-1$ and from $0$ to $p-1$ respectively. We are going to prove that, with $x_0$ and $\mathrm{X}$ as well as $y_0$ and $\mathrm{Y}$ held fixed, \emph{if all the intervals $x_{i+1}-x_i$ and $y_{k+1}-y_k$ tend to zero according to any rule whatever as their number increases indefinitely, the preceding expression has a definite limit}.

A geometric representation will make it easier to say what we mean (\emph{fig.}~8). Taking two rectangular coordinate axes, we draw the
\Folio{89}%
lines $x=x_0$, $x=\mathrm{X}$ and $y=y_0$, $y=\mathrm{Y}$ which form a rectangle $\mathrm{MNPQ}$ (we suppose $x_0<\mathrm{X}$ and $y_0<\mathrm{Y}$). The lines corresponding to the subdivisions $x_1$, $x_2$, $\ldots$, $x_{n-1}$, and $y_1$, $y_2$, $\ldots$, $y_{p-1}$ will divide this rectangle into a grid of smaller rectangles.
\begin{center}
{\small Fig. 8.}\par\nobreak\vspace{0.15em}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.46pt] (-0.55,0)--(5.58,0);
  \draw[line width=0.46pt] (0,-0.56)--(0,4.14);
  \foreach \x in {1.08,3.98}{\draw[line width=0.43pt] (\x,0)--(\x,4.14);}
  \foreach \x in {2.24,2.63}{\draw[line width=0.43pt] (\x,0)--(\x,3.08);}
  \foreach \y in {0.96,1.90,2.24,3.08}{\draw[line width=0.43pt] (0,\y)--(3.98,\y);}
  \node[below left,inner sep=2pt] at (0,0) {$\mathrm{O}$};
  \node[below] at (5.46,0) {$x$};
  \node[left] at (0,4.08) {$y$};
  \node[below] at (1.08,0) {$x_0$};
  \node[below left,inner sep=1.6pt] at (2.31,0) {$x_i$};
  \node[below right,inner sep=1.6pt] at (2.55,0) {$x_{i+1}$};
  \node[below] at (3.98,0) {$\mathrm{X}$};
  \node[left] at (0,0.96) {$y_0$};
  \node[left] at (0,1.90) {$y_k$};
  \node[left] at (0,2.24) {$y_{k+1}$};
  \node[left] at (0,3.08) {$\mathrm{Y}$};
  \node[below left,inner sep=1.6pt] at (1.08,0.96) {$\mathrm{M}$};
  \node[right,inner sep=1.6pt] at (3.98,0.96) {$\mathrm{N}$};
  \node[right,inner sep=1.6pt] at (3.98,3.08) {$\mathrm{P}$};
  \node[above left,inner sep=1.6pt] at (1.08,3.08) {$\mathrm{Q}$};
  \node[below left,inner sep=1.6pt] at (2.24,1.90) {$\alpha$};
  \node[below right,inner sep=1.6pt] at (2.63,1.90) {$\beta$};
  \node[above left,inner sep=1.6pt] at (2.24,2.24) {$\gamma$};
  \node[above right,inner sep=1.6pt] at (2.63,2.24) {$\delta$};
\end{tikzpicture}
\end{center}
Take the point $\alpha$ with coordinates $(x_i,y_k)$. I shall call the rectangle with this vertex and with sides $x_{i+1}-x_i$ and $y_{k+1}-y_k$ the rectangle corresponding to this point. To form the sum $\mathrm{S}$, then, we consider all the points $(x_i,y_k)$, take the value of the function at the point in question, multiply it by the area of the corresponding rectangle, and sum.

\Para{2.} To prove the theorem just stated, we must establish a lemma analogous to the one we used in the theory of the single integral. Let us first recall the definition of continuity for a function $f(x,y)$ of two variables. Such a function is continuous in the neighborhood of a point $(a,b)$ if, given a positive number $\varepsilon$ as small as we please, we can find a positive quantity $\delta$ such that
\[
\lvert f(x',y')-f(x,y)\rvert<\varepsilon
\]
for every point $(x',y')$ whose coordinates satisfy the inequalities
\[
\lvert x'-x\rvert<\delta,\qquad \lvert y'-y\rvert<\delta.
\]

With this understood, if we suppose the function $f(x,y)$ continuous in the rectangle in question, we can state the following lemma. \emph{Given a number $\varepsilon$ as small as we please, we can
\Folio{90}%
find a quantity $\delta$ such that the oscillation of the function $f(x,y)$ is less than $\varepsilon$ inside any rectangle contained in the rectangle $\mathrm{MNPQ}$ and having its sides parallel to the axes and shorter than $\delta$.}

By the oscillation of the function over an area we again mean the difference between the maximum and the minimum of the function over that area. This lemma follows immediately from the continuity of the function $f(x,y)$ inside the rectangle. We can prove it by reasoning as in §~2, Chap.~I. Let us divide $\mathrm{MN}$ and $\mathrm{MQ}$ into a certain number of equal parts, then each of these parts in the same way, and so on. In this way we divide the rectangle $\mathrm{MNPQ}$ into a grid of equal rectangles, smaller and smaller. Eventually the oscillation of the function in each of these rectangles will be less than $\dfrac{\varepsilon}{2}$. Indeed, if this were otherwise, there would necessarily be a first rectangle in which the oscillation was greater than $\dfrac{\varepsilon}{2}$, then a second inside the first, and so on. Each of these rectangles lies inside the preceding one, and their dimensions tend to zero. They must therefore have a point as their limit. Inside a rectangle about this limiting point, however small we chose its dimensions, the oscillation of the function would be greater than $\dfrac{\varepsilon}{2}$. This contradicts our assumption that the function is continuous. Reasoning now as in the case of a function of one variable, we see that once the oscillation in all these rectangles has fallen below $\dfrac{\varepsilon}{2}$, it suffices to take for $\delta$ the smaller of the two dimensions of the rectangles.

\Para{3.} We can now take up the proof that the limit exists. Let us first take a particular rule of subdivision under which, in passing from one subdivision to the next, we always keep the previous lines of subdivision. Under these conditions, let $\mathrm{M}_{i,k}$ denote the maximum of the function $f$ in the rectangle corresponding to the point $(x_i,y_k)$, and let us form the sum
\[
\tag{2}
\sum\sum\mathrm{M}_{i,k}(x_{i+1}-x_i)(y_{k+1}-y_k).
\]

\Folio{91}%
This sum will certainly have a limit as the rectangles tend to zero according to the rule just given. Indeed, it can only decrease as we pass from one subdivision to the next, and on the other hand it remains greater than
\[
m(\mathrm{X}-x_0)(\mathrm{Y}-y_0),
\]
where $m$ denotes the minimum of $f(x,y)$ in the rectangle $\mathrm{MNPQ}$. Let $\mu$, then, be the limit of the expression (2). Let us return to the sum $\mathrm{S}$. Under the same conditions it will have the same limit. Indeed, we can go far enough along the sequence of subdivisions to have, in every rectangle $(i,k)$,
\[
\lvert\mathrm{M}_{i,k}-f(x_i,y_k)\rvert<\varepsilon:
\]
by the lemma, it suffices for the sides of all the rectangles to be less than $\delta$. The sums (1) and (2) will then differ by less than
\[
\varepsilon\sum\sum(x_{i+1}-x_i)(y_{k+1}-y_k)
\quad\text{or}\quad \varepsilon(\mathrm{X}-x_0)(\mathrm{Y}-y_0);
\]
and since $\varepsilon$ is as small as we please, it follows that $\mathrm{S}$ has $\mu$ as its limit.

\Para{4.} We must now prove that there will always be a limit equal to $\mu$, whatever rule of subdivision we adopt. To this end we shall compare the sum $\mathrm{S}$ corresponding to a subdivision $(x,y)$ taken from the sequence given by the rule we have just studied, with the sum $\mathrm{S}'$ corresponding to an arbitrary subdivision which we shall denote by $(z,t)$. Given in advance a number $\varepsilon$ as small as we please, let us take a subdivision $(x,y)$ far enough along in the sequence for each of the intervals $x_{i+1}-x_i$ and $y_{k+1}-y_k$ to be less than $\delta$. Let us suppose, on the other hand, that the intervals $(z,t)$ are so small that between two consecutive $x$'s and between two consecutive $y$'s there are at least one $z$ and one $t$. To the rectangle $(i,k)$ there corresponds in the sum $\mathrm{S}$ the term
\[
f(x_i,y_k)(x_{i+1}-x_i)(y_{k+1}-y_k).
\]

Now let us write the sum $\mathrm{S}'$ by breaking up each rectangle $(z,t)$ that overlaps several rectangles $(x,y)$ into a
\Folio{92}%
sum of rectangles each lying entirely inside just one of these rectangles. We can then compare the part of the sum $\mathrm{S}'$ that comes from the rectangle $(i,k)$ with the part of the sum $\mathrm{S}$ that comes from the same rectangle. The value of the function $f$ that we must assign to each of the smaller rectangles making up the rectangle $(i,k)$ is the value of this function at a point in a rectangle $(x,y)$ bordering on the point $(i,k)$. It follows that this value will differ from $f(x_i,y_k)$ by less than $\varepsilon$. Thus the difference between the two parts of $\mathrm{S}$ and $\mathrm{S}'$ in question will be less than $\varepsilon$ times the sum of the areas of the smaller rectangles, that is,
\[
\varepsilon(x_{i+1}-x_i)(y_{k+1}-y_k).
\]

We conclude that
\[
\lvert\mathrm{S}'-\mathrm{S}\rvert<\varepsilon(\mathrm{X}-x_0)(\mathrm{Y}-y_0).
\]

Now $\mathrm{S}$ has $\mu$ as its limit. It follows from the preceding inequality that $\mathrm{S}'$ will have the same limit, as we wished to prove. We denote this limit by the symbol
\[
\iint f(x,y)\,dx\,dy;
\]
it reminds us that the limit is the sum of the elements $f(x,y)\,dx\,dy$, where the two increments $dx$ and $dy$ are positive, and we say that this double integral extends over the area of the rectangle $\mathrm{MNPQ}$.

\Para{5.} We can evaluate this integral by finding two definite integrals in succession. Indeed, let us write the sum
\[
\sum\sum f(x_i,y_k)(x_{i+1}-x_i)(y_{k+1}-y_k)
\]
in the form
\[
\sum_k\left[(y_{k+1}-y_k)\sum_i f(x_i,y_k)(x_{i+1}-x_i)\right],
\]
and let all the intervals $(x_{i+1}-x_i)$ tend to zero, at first keeping the $y$'s constant. The sum in parentheses will become
\[
\int_{x_0}^{\mathrm{X}} f(x,y_k)\,dx,
\]
\Folio{93}%
and, substituting and letting the intervals $(y_{k+1}-y_k)$ tend to zero, we shall finally have
\[
\int_{y_0}^{\mathrm{Y}}dy\int_{x_0}^{\mathrm{X}} f(x,y)\,dx.
\]

In carrying out the first integration $\displaystyle\int_{x_0}^{\mathrm{X}}f(x,y)\,dx$, we treat $y$ simply as a parameter. The result is a function of $y$ which, after multiplication by $dy$, we integrate between $y_0$ and $\mathrm{Y}$. We could have carried out the integrations in the reverse order, and the result would have been
\[
\int_{x_0}^{\mathrm{X}}dx\int_{y_0}^{\mathrm{Y}} f(x,y)\,dy,
\]
which must have the same value, since it makes no difference by what rule the intervals tend to zero. We must remember that the four letters $x_0$, $\mathrm{X}$, $y_0$, $\mathrm{Y}$ here stand for constants.

\Para{6.} Such is the first generalization of the definite integral that suggested itself at once. The geometric form we give this notion when we speak of a double integral extended over the area of a rectangle suggests a still wider generalization. Indeed, in place of the area of a rectangle, let us take any plane area bounded by a curve $\mathrm{C}$ (\emph{fig.}~9), and draw in the plane a series of parallels to $\mathrm{O}x$ and to $\mathrm{O}y$.
\begin{center}
{\small Fig. 9.}\par\nobreak\vspace{0.15em}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.46pt] (0,0)--(5.85,0);
  \draw[line width=0.46pt] (0,0)--(0,4.58);
  \node[below left,inner sep=1.6pt] at (0,0) {$\mathrm{O}$};
  \node[below] at (5.78,0) {$x$};
  \node[left] at (0,4.48) {$y$};
  \draw[line width=0.43pt] (1.77,0)--(1.77,4.29);
  \draw[line width=0.43pt] (2.25,0)--(2.25,4.42);
  \draw[line width=0.43pt] (2.78,0)--(2.78,4.59);
  \draw[line width=0.43pt] (3.49,0)--(3.49,4.65);
  \draw[line width=0.43pt] (0.50,0.70)--(4.46,0.70);
  \draw[line width=0.43pt] (0.53,1.19)--(4.59,1.19);
  \draw[line width=0.43pt] (0.40,1.84)--(4.74,1.84);
  \draw[line width=0.43pt] (0.40,2.25)--(4.88,2.25);
  \draw[line width=0.62pt] (1.02,2.11)
    .. controls (1.02,3.20) and (2.44,4.12)..(3.49,4.16)
    .. controls (4.38,4.16) and (4.82,3.57)..(4.44,2.52)
    .. controls (4.13,1.68) and (2.94,1.00)..(2.25,0.96)
    .. controls (1.46,0.96) and (1.02,1.47)..cycle;
  \node at (1.26,3.16) {$(\mathrm{C})$};
  \node[above left,inner sep=1.5pt] at (2.78,1.19) {$m$};
  \node[above right,inner sep=1.5pt] at (3.49,1.19) {$n$};
  \node[above left,inner sep=1.5pt] at (2.78,1.84) {$p$};
  \node[above right,inner sep=1.5pt] at (3.49,1.84) {$q$};
\end{tikzpicture}
\end{center}
Again we arrange in increasing order of magnitude the successive abscissas of the
\Folio{94}%
parallels to $\mathrm{O}y$, and the ordinates of the parallels to $\mathrm{O}x$. We shall thus have a network of rectangles. As before, the rectangle $(i,k)$ will be the one that corresponds to the point $(x_i,y_k)$ and has sides $x_{i+1}-x_i$ and $y_{k+1}-y_k$. Let us form the sum
\[
\tag{3}
\sum\sum f(x_i,y_k)(x_{i+1}-x_i)(y_{k+1}-y_k),
\]
extending it to all the points $(x_i,y_k)$ that lie inside the area or on its perimeter. Some of these rectangles, such as $mnpq$, may lie partly outside the area bounded by $\mathrm{C}$. These \emph{irregular} rectangles will nevertheless enter into our sum. We are going to show that the preceding sum tends to a limit as all the rectangles tend to zero according to any rule whatever.

Once again let us begin with a particular rule of subdivision under which, in passing from one subdivision to the next, we always keep the previous lines of subdivision. We denote by $\mathrm{M}_{i,k}$ the maximum of the function $f$ in the rectangle $(i,k)$, and consider the sum
\[
\tag{4}
\sum\sum\mathrm{M}_{i,k}(x_{i+1}-x_i)(y_{k+1}-y_k).
\]

We see at once, as before, that this sum has a limit as the rectangles tend to zero according to the rule just given. Indeed, it can only decrease as we pass from one subdivision to the next, and in the case of the irregular rectangles the sum may even decrease because the area to be considered grows smaller. On the other hand, all these sums are greater than
\[
m\sum\sum(x_{i+1}-x_i)(y_{k+1}-y_k),
\]
where $m$ denotes the minimum of $f(x,y)$ inside a fixed curve lying outside $\mathrm{C}$ and as close to it as we please. Now if $m$ is positive, the sum (4) will be positive. On the other hand, if $m$ is negative, this sum will be greater than $m\mathrm{R}$, where $\mathrm{R}$ denotes the area of any rectangle containing in its interior the entire surface bounded by $\mathrm{C}$. In either case the sum (4), always decreasing and greater than a fixed quantity, will indeed have a limit $\mu$. The same will hold for the sum (3), as the argument at the end of §~3 shows.

\Folio{95}%
\Para{7.} We shall finish this study by showing that there will always be a limit equal to $\mu$, whatever rule of subdivision we adopt. A slight difficulty arises only for the irregular rectangles, which we did not have to consider in §~4. Reasoning in the same way and using the same notation, we wish to find an upper bound for $\lvert\mathrm{S}'-\mathrm{S}\rvert$. Now the regular rectangles contribute to this difference at most
\[
\varepsilon\sum\sum(x_{i+1}-x_i)(y_{k+1}-y_k),
\]
where the summation here includes only the regular rectangles. This expression is obviously less than $\varepsilon\mathrm{R}$ (§~6). Let $\mathrm{M}$ denote the maximum of $f$. The contribution of the irregular rectangles to each of the sums $\mathrm{S}$ and $\mathrm{S}'$ is less than the product of $\mathrm{M}$ and the sum of the areas of the irregular rectangles. Denoting this last sum by $s$, we shall have
\[
\lvert\mathrm{S}'-\mathrm{S}\rvert<\varepsilon\mathrm{R}+2\mathrm{M}s.
\]

If, then, we prove that the sum $s$ of the areas of the irregular rectangles tends to zero as all the rectangles tend to zero, our proof will be complete, since the preceding inequality shows us that $\mathrm{S}'-\mathrm{S}$ will have zero as its limit.

To show that $s$ tends to zero, consider two consecutive parallels to the $y$-axis and let $ab$ be one of the arcs they cut off on the curve $\mathrm{C}$ (\emph{fig.}~10).
\begin{center}
{\small Fig. 10.}\par\nobreak\vspace{0.15em}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.46pt] (0,0)--(4.94,0);
  \draw[line width=0.46pt] (0,0)--(0,4.22);
  \node[below,inner sep=1.7pt] at (0,0) {$\mathrm{O}$};
  \node[below] at (4.85,0) {$x$};
  \node[left] at (0,4.14) {$y$};
  \draw[line width=0.48pt] (1.90,0)--(1.90,3.27)--(3.03,3.27)--(3.03,0);
  \draw[line width=0.42pt] (1.90,2.70)--(3.03,2.70);
  \draw[line width=0.42pt] (1.90,2.19)--(3.03,2.19);
  \draw[line width=0.42pt] (1.90,1.65)--(3.65,1.65);
  \draw[line width=0.65pt] (1.34,3.17)
    .. controls (1.61,3.06) and (1.77,2.98)..(1.90,2.90)
    .. controls (2.35,2.65) and (2.73,2.30)..(3.03,1.96)
    .. controls (3.23,1.73) and (3.37,1.49)..(3.55,1.19);
  \draw[line width=0.38pt] (1.90,2.90)--(3.03,1.96);
  \node[above left,inner sep=1.4pt] at (1.90,3.27) {$m$};
  \node[left,inner sep=1.4pt] at (1.90,1.65) {$n$};
  \node[above right,inner sep=1.4pt] at (1.90,2.90) {$a$};
  \node[right] at (3.03,1.99) {$b$};
\end{tikzpicture}
\end{center}
The arc $ab$ may cross several irregular rectangles. It crosses \emph{three} in the case
\Folio{96}%
shown in the figure. The sum of the areas of these rectangles will equal their common height $h$, the distance between the two parallels, multiplied by the sum $mn$ of their bases. We suppose, moreover, that the sides of all the rectangles are less than $\delta$. Hence $mn$ will be less than $2\delta$ plus the projection of the chord $\overline{ab}$ on $\mathrm{O}y$, whatever the number of rectangles. We can then say that the sum of the rectangles in question is less than
\[
h(2\delta+\overline{ab});
\]
and consequently
\[
s<2\delta\sum h+\sum h\overline{ab}
\]
or, since $h<\delta$,
\[
s<2\delta\sum h+\delta\sum\overline{ab}.
\]

Now $\displaystyle\sum h$ is finite. For if $\lambda$ denotes the greatest number of times a parallel to the axis $\mathrm{O}y$ meets the curve $\mathrm{C}$, and $l$ the distance between the extreme parallels to $\mathrm{O}y$ that meet the same curve, we have
\[
\sum h<l\lambda.
\]

On the other hand, the sum of the chords $\overline{ab}$ is finite. Indeed, the sum of their projections on $\mathrm{O}x$ is less than $l\lambda$, and the sum of their projections on $\mathrm{O}y$ is less than $l'\lambda'$, where $\lambda'$ denotes the greatest number of times a parallel to $\mathrm{O}x$ meets the curve $\mathrm{C}$, and $l'$ the distance between the extreme parallels to $\mathrm{O}x$ that meet this curve. It follows that
\[
\sum\overline{ab}<l\lambda+l'\lambda'.
\]

Thus $s$, being the product of $\delta$ and a factor that remains finite, tends to zero as all the rectangles tend to zero.

We can show more quickly that $s$ tends to zero if we suppose we can construct two closed polygonal lines, one inside the curve and the other outside it, such that the area between the two lines is less than a number $\varepsilon$ given in advance, as small as we please. All the rectangles making up $s$ will, if we carry the subdivisions far enough,
\Folio{97}%
lie in this area, and so the sum $s$ will tend to zero. As is easy to see, we can find polygonal lines satisfying the conditions stated above if every straight line meets the contour in a limited number of points. This last condition, however, is unnecessary.

We have thus fully proved the existence of the sum (3).

I add that in place of the sum (3) we can consider more generally the sum
\[
\sum\sum f(x'_i,y'_k)(x_{i+1}-x_i)(y_{k+1}-y_k),
\]
where $x'_i$ and $y'_k$ are the coordinates of any point in the rectangle $(i,k)$. The limit is the same. Indeed, $f(x'_i,y'_k)$ differs from $f(x_i,y_k)$ by less than $\varepsilon$ if the dimensions of the rectangles are less than $\delta$. The two sums, differing by less than
\[
\varepsilon\sum\sum(x_{i+1}-x_i)(y_{k+1}-y_k)
\]
will have the same limit.

We can evaluate this integral as follows.

Let us suppose, as we can always do by dividing an area into several others, that a parallel to $\mathrm{O}y$ meets the curve $\mathrm{C}$ in only two points (\emph{fig.}~11).
\begin{center}
{\small Fig. 11.}\par\nobreak\vspace{0.15em}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \draw[line width=0.46pt] (0,0)--(5.10,0);
  \draw[line width=0.46pt] (0,0)--(0,3.91);
  \node[below,inner sep=1.6pt] at (0,0) {$\mathrm{O}$};
  \node[below] at (5.00,0) {$x$};
  \node[left] at (0,3.85) {$y$};
  \draw[dashed,line width=0.43pt] (1.18,0)--(1.18,1.87);
  \draw[dashed,line width=0.43pt] (2.89,0)--(2.89,3.18);
  \draw[dashed,line width=0.43pt] (3.79,0)--(3.79,2.35);
  \draw[line width=0.62pt] (1.18,1.87)
    .. controls (1.18,2.55) and (2.06,3.18)..(2.89,3.18)
    .. controls (3.41,3.18) and (3.79,2.84)..(3.79,2.35)
    .. controls (3.79,1.91) and (3.41,1.50)..(2.89,1.28)
    .. controls (2.08,0.94) and (1.18,1.13)..cycle;
  \node at (2.22,3.25) {$(\mathrm{C})$};
  \node[below,inner sep=1.7pt] at (1.18,0) {$a$};
  \node[below,inner sep=1.7pt] at (3.79,0) {$\mathrm{A}$};
  \node[below right,inner sep=1.4pt] at (2.89,1.28) {$y_1$};
  \node[above,inner sep=1.3pt] at (2.93,3.18) {$y_2$};
\end{tikzpicture}
\end{center}
Summing first with $x$ held constant, we have, for each increment $dx$,
\[
dx\int_{y_1}^{y_2} f(x,y)\,dy,
\]
\Folio{98}%
where $y_1$ and $y_2$ $(y_1<y_2)$ denote the ordinates of the points where the parallel to $\mathrm{O}y$ with abscissa $x$ meets $\mathrm{C}$. Summing next with respect to $x$, we shall have
\[
\int_a^{\mathrm{A}}dx\int_{y_1}^{y_2} f(x,y)\,dy,
\]
where $a$ and $\mathrm{A}$ are two constants that represent the abscissas of the extreme parallels to $\mathrm{O}y$ that meet the curve. Observe that the limits $y_1$ and $y_2$ of the first integral, on the other hand, are in general functions of $x$. We could have carried out these summations in another order, but the limits would have been quite different, giving as the expression for the integral
\[
\int_b^{\mathrm{B}}dy\int_{x_1}^{x_2} f(x,y)\,dx,
\]
where $x_1$ and $x_2$ denote the abscissas of the points where a parallel to $\mathrm{O}x$ meets $\mathrm{C}$ $(x_1<x_2)$, and $b$ and $\mathrm{B}$ denote the extreme ordinates.

Let us pause over the simple case in which $f(x,y)=1$. We then have the double integral
\[
\iint dx\,dy;
\]
its value will be given by
\[
\int_a^{\mathrm{A}}dx\int_{y_1}^{y_2}dy=\int_a^{\mathrm{A}}(y_2-y_1)\,dx.
\]

We recognize here the expression for the area given by a single integral. The area bounded by a curve $\mathrm{C}$ may therefore be regarded as the limit of the sum of the areas of the elementary rectangles $dx\,dy$.

\Unit{4.II}
\begin{headc}
\textbf{II. --- Change of variables in double integrals.}
\end{headc}

\Para{8.} Suppose we wish to make the following change of variables in $x$ and $y$
\[
\begin{aligned}
x&=f(\alpha,\beta),\\
y&=\varphi(\alpha,\beta)
\end{aligned}
\]

\Folio{99}%
We assume that this transformation sets up a one-to-one correspondence between the points of an area $\mathrm{A}$ in the $(x,y)$-plane and those of an area $\mathrm{A}'$ in the $(\alpha,\beta)$-plane; by this we mean that to each point of $\mathrm{A}$ there corresponds just one point of $\mathrm{A}'$, and conversely. For this it is necessary that the functional determinant
\[
\mathrm{D}=\frac{\partial f}{\partial\alpha}\frac{\partial\varphi}{\partial\beta}
-\frac{\partial f}{\partial\beta}\frac{\partial\varphi}{\partial\alpha}
\]
never vanish in the interior of $\mathrm{A}'$. We shall therefore assume that $\mathrm{D}$ keeps the same sign and never vanishes.

Now consider the integral
\[
\iint \mathrm{F}(x,y)\,dx\,dy,
\]
taken over the area $\mathrm{A}$. An important question arises. \emph{What integral over the area $\mathrm{A}'$ can we substitute for this integral?}

Leaving the limits aside, the double integral amounts, as we said, to two single integrals taken in succession
\[
\int dy\int \mathrm{F}(x,y)\,dx.
\]

Instead of $x$ and $y$, let us take $\alpha$ and $y$ as variables. The first integration
\[
\int \mathrm{F}(x,y)\,dx
\]
assumes that $y$ is constant. If we take $\alpha$ as the new variable in place of $x$, we know that to get the new element of the integral we need only replace $dx$ by the differential of $x$ as a function of the new variable $\alpha$. Now we have
\[
x=f(\alpha,\beta),
\]
and $\beta$ is determined by $\alpha$ through the relation
\[
y=\varphi(\alpha,\beta),
\]
in which $y$ is to be treated as a constant. We shall therefore have
\[
dx=\frac{\partial f}{\partial\alpha}\,d\alpha+\frac{\partial f}{\partial\beta}\,d\beta,
\]
\Folio{100}%
with
\[
0=\frac{\partial\varphi}{\partial\alpha}\,d\alpha+\frac{\partial\varphi}{\partial\beta}\,d\beta,
\]
which gives
\[
dx=\mathrm{D}\,\frac{d\alpha}{\dfrac{\partial\varphi}{\partial\beta}}.
\]

The double integral now becomes
\[
\iint \frac{\mathrm{F}(x,y)\,\mathrm{D}}{\dfrac{\partial\varphi}{\partial\beta}}\,dy\,d\alpha
=\int d\alpha\int \frac{\mathrm{F}(x,y)\,\mathrm{D}}{\dfrac{\partial\varphi}{\partial\beta}}\,dy.
\]

Now hold $\alpha$ constant and take $\beta$ as the independent variable in place of $y$; we shall have
\[
dy=\frac{\partial\varphi}{\partial\beta}\,d\beta,
\]
and so our integral reduces to
\[
\iint \mathrm{F}(f,\varphi)\,\mathrm{D}\,d\alpha\,d\beta.
\]

Let us first point out a difficulty that arises from the denominator $\dfrac{\partial\varphi}{\partial\beta}$ we introduced in the calculation. Now this denominator disappears from the final result; we have reason to think, then, that the difficulty is only apparent. And so it is, for since $\dfrac{\partial\varphi}{\partial\alpha}$ and $\dfrac{\partial\varphi}{\partial\beta}$ cannot vanish simultaneously, we can divide our area into smaller areas in each of which at least one of these derivatives will be different from zero. If $\dfrac{\partial\varphi}{\partial\beta}$ vanishes in one of these areas, we shall arrange the calculation so as to introduce $\beta$ first instead of $\alpha$. This brings in the denominator $\dfrac{\partial\varphi}{\partial\alpha}$, and the difficulty disappears.

So far we have taken no account of the signs of the differentials in our calculations. Now in a double integral such as
\[
\tag{5}
\iint \mathrm{F}(x,y)\,dx\,dy,
\]
taken over a certain area, $dx$ and $dy$ are essentially
\Folio{101}%
positive. To see clearly how we are to take the transformed integral, suppose $\mathrm{F}=1$; on the one hand we have
\[
\iint dx\,dy,
\]
and on the other
\[
\iint \mathrm{D}\,d\alpha\,d\beta.
\]

Thus we have replaced the element $dx\,dy$ by $\mathrm{D}\,d\alpha\,d\beta$. If we wish to take $d\alpha$ and $d\beta$ as positive too, we must put the sign of $\mathrm{D}$ before $\mathrm{D}\,d\alpha\,d\beta$.

Put $\varepsilon=\pm1$ according as $\mathrm{D}$, whose sign is constant, is positive or negative; we shall substitute the element $\varepsilon\mathrm{D}\,d\alpha\,d\beta$ for $dx\,dy$, and under these conditions \emph{the integral} (5) \emph{taken over the area $\mathrm{A}$ will be replaced by the integral}
\[
\iint \mathrm{F}(f,\varphi)\,\varepsilon\mathrm{D}\,d\alpha\,d\beta,
\]
\emph{taken over the area $\mathrm{A}'$ in the $(\alpha,\beta)$-plane.}

\Para{9.} The preceding theorem allows us to broaden our notion of the double integral. So far, to form it, we have divided the plane by two systems of straight lines at right angles to one another, and have considered the rectangles formed by two lines of the first system and two of the second. More generally, let us take two systems of curves $\alpha$ and $\beta$ (\emph{fig.}~12), such that through each
\begin{center}
{\small Fig.~12.}\par\nobreak\vspace{0.15em}
\begin{tikzpicture}[x=1.28cm,y=1.28cm,line width=0.45pt,line cap=round,line join=round]
  \draw (0.75,1.98)
    .. controls (0.75,2.95) and (1.45,3.47) .. (2.31,3.61)
    .. controls (3.40,3.79) and (4.38,3.24) .. (4.29,2.21)
    .. controls (4.21,1.22) and (3.38,0.54) .. (2.32,0.52)
    .. controls (1.51,0.53) and (0.80,1.10) .. (0.75,1.98);
  \draw (1.46,4.12) .. controls (1.15,2.69) and (1.62,1.11) .. (2.80,0.02);
  \draw (1.72,4.16) .. controls (1.63,2.71) and (2.21,1.24) .. (3.49,0.24);
  \draw (2.00,4.23) .. controls (2.01,2.83) and (2.75,1.35) .. (4.16,0.50);
  \draw (0.47,2.67) .. controls (1.55,2.63) and (2.51,3.04) .. (3.40,4.01);
  \draw (0.35,2.35) .. controls (1.70,2.20) and (2.87,2.71) .. (3.92,3.74);
  \draw (0.23,2.01) .. controls (1.74,1.70) and (3.10,2.12) .. (4.27,3.46);
  \node at (1.45,1.79) {$m$};
  \node at (2.23,1.94) {$n$};
  \node at (1.99,2.60) {$p$};
  \node at (1.31,2.51) {$q$};
\end{tikzpicture}
\end{center}
point inside a curve $\mathrm{C}$ there passes one and only one curve of the first system and one and only one of the second. Let $\omega$ denote the area of any one of the curvilinear quadrilaterals,
\Folio{102}%
such as $mnpq$, formed by drawing a certain number of curves of each system. Let $(x,y)$ be a point inside the quadrilateral $mnpq$, and let us form the sum
\[
\mathrm{S}=\sum\sum\mathrm{F}(x,y)\,\omega.
\]

This double sum too will have a limit as all the curvilinear quadrilaterals tend to zero and their number increases indefinitely, and the limit will still be the same double integral. To show this, let us evaluate the area
\[
\tag{6}
\iint dx\,dy,
\]
between two curves $\alpha$ and two curves $\beta$. Let
\[
\begin{aligned}
x&=f(\alpha,\beta),\\
y&=\varphi(\alpha,\beta)
\end{aligned}
\]
be the equations defining the two families of curves. When we keep $\alpha$ constant and vary $\beta$, we get what we called an $\alpha$ curve, and similarly the $\beta$ curves correspond to a fixed value of $\beta$. If we substitute the variables $\alpha$ and $\beta$ for $x$ and $y$, the integral (6) becomes
\[
\iint \varepsilon\mathrm{D}\,d\alpha\,d\beta;
\]
hence the element of surface $\omega$ between the curves $\alpha$, $\alpha+d\alpha$ and the curves $\beta$, $\beta+d\beta$ is equal to $\varepsilon\mathrm{D}\,d\alpha\,d\beta$, and the limit of the sum $\mathrm{S}$ is simply
\[
\iint \mathrm{F}(x,y)\,\varepsilon\mathrm{D}\,d\alpha\,d\beta,
\]
that is,
\[
\iint \mathrm{F}(x,y)\,dx\,dy,
\]
this last integral being taken over the area bounded by $\mathrm{C}$.

\Para{10.} As an example of a change of variables, let us substitute polar coordinates for rectangular coordinates. The
\Folio{103}%
formulas for the substitution are
\[
x=\rho\cos\theta,\qquad y=\rho\sin\theta.
\]
The curves $\rho=\mathrm{const.}$ are circles and the curves $\theta=\mathrm{const.}$ straight lines issuing from the origin. Let us calculate the new element $\varepsilon\mathrm{D}\,d\rho\,d\theta$ that is to replace $dx\,dy$. Here we shall have $\mathrm{D}=\rho$, $\varepsilon=1$, and hence
\[
\iint dx\,dy=\iint \rho\,d\rho\,d\theta.
\]

Suppose we are given a curve $\mathrm{C}$ and wish to calculate the area of a sector bounded by the fixed radius $\overline{\mathrm{OA}_0}$, the variable radius $\overline{\mathrm{OA}}$ and the curve. We take the integral $\iint \rho\,d\rho\,d\theta$ over the area of this sector; the area we seek is therefore
\[
\iint \rho\,d\rho\,d\theta
=\int_{\theta_0}^{\theta}d\theta\int_0^{\rho}\rho\,d\rho
=\int_{\theta_0}^{\theta}\frac{\rho^2}{2}\,d\theta.
\]

Following Poisson, let us apply the same transformation to the double integral
\[
\iint e^{-x^2-y^2}\,dx\,dy=\iint e^{-\rho^2}\rho\,d\rho\,d\theta.
\]

First take this integral over the square with center $\mathrm{O}$ whose sides are parallel to $\mathrm{O}x$ and $\mathrm{O}y$ and of length $2a$. This gives us the integral
\[
\left(\int_{-a}^{+a} e^{-x^2}\,dx\right)^2.
\]

If we take this integral over the circle of radius $\mathrm{R}$ with its center at the origin, we find, using polar coordinates, that it is equal to
\[
\int_0^{\mathrm{R}}d\rho\int_0^{2\pi} e^{-\rho^2}\rho\,d\theta
=\pi(1-e^{-\mathrm{R}^2}).
\]

Now the area of the square in question lies between the area of the circle of radius $a$ and that of the circle of radius $a\sqrt{2}$; hence
\[
\pi(1-e^{-2a^2})>\left(\int_{-a}^{+a}e^{-x^2}\,dx\right)^2>\pi(1-e^{-a^2}).
\]

\Folio{104}%
If, then, we let $a$ increase indefinitely, we get
\[
\int_{-\infty}^{+\infty}e^{-x^2}\,dx=\sqrt{\pi}.
\]

\Unit{4.III}
\begin{headc}
\textbf{III. --- Applications. --- Volumes and surfaces.}
\end{headc}

\Para{11.} As an example of the transformation of a double integral, and to find an important formula at the same time, I consider the integral
\[
\iint\left(\frac{\partial\mathrm{P}}{\partial y}-\frac{\partial\mathrm{Q}}{\partial x}\right)dx\,dy,
\]
taken over the area bounded by a closed curve $\mathrm{C}$. Let us take the first integral to begin with
\[
\iint\frac{\partial\mathrm{P}}{\partial y}\,dx\,dy;
\]
we can carry out one integration and write it
\[
\int_a^{\mathrm{A}}dx\,[\mathrm{P}(y_2,x)-\mathrm{P}(y_1,x)]
\]
if we assume, simply for convenience, that a parallel to the $y$-axis at the abscissa $x$ meets the curve at just two points with ordinates $y_1$ and $y_2$ $(y_1<y_2)$, and if $a$ and $\mathrm{A}$ $(a<\mathrm{A})$ denote the extreme abscissas of the ordinates that meet the curve. Now if we consider the curvilinear integral
\[
\int_{\mathrm{C}}\mathrm{P}\,dx,
\]
taken in the positive sense, we shall have
\[
\int_{\mathrm{C}}\mathrm{P}\,dx=\int_a^{\mathrm{A}}[\mathrm{P}(y_1,x)-\mathrm{P}(y_2,x)]\,dx.
\]

We therefore have
\[
\iint\frac{\partial\mathrm{P}}{\partial y}\,dx\,dy=-\int_{\mathrm{C}}\mathrm{P}\,dx.
\]

A similar calculation shows that
\[
\iint\frac{\partial\mathrm{Q}}{\partial x}\,dx\,dy=\int_{\mathrm{C}}\mathrm{Q}\,dy;
\]
\Folio{105}%
and this gives us the \emph{fundamental formula} we wanted
\[
\iint\left(\frac{\partial\mathrm{P}}{\partial y}-\frac{\partial\mathrm{Q}}{\partial x}\right)dx\,dy
=-\int_{\mathrm{C}}\mathrm{P}\,dx+\mathrm{Q}\,dy,
\]
where we take the curvilinear integral in the positive sense (\S~6, Ch.~III).

From this formula we can deduce the condition for \emph{the curvilinear integral} on the right-hand side \emph{to vanish along every closed contour}. The double integral on the left-hand side must then vanish when taken over any area whatever, which implies
\[
\frac{\partial\mathrm{P}}{\partial y}=\frac{\partial\mathrm{Q}}{\partial x},
\]
a condition we found earlier.

Let us make a very special application of the fundamental formula, putting first $\mathrm{P}=y$, $\mathrm{Q}=0$, then $\mathrm{P}=0$, $\mathrm{Q}=x$. This gives us
\[
\iint dx\,dy=-\int_{\mathrm{C}}y\,dx,\qquad
\iint dx\,dy=\int_{\mathrm{C}}x\,dy;
\]
and hence
\[
\iint dx\,dy=\frac{1}{2}\int_{\mathrm{C}}x\,dy-y\,dx,
\]
which gives us the area bounded by the curve $\mathrm{C}$ by means of a curvilinear integral taken along this curve in the positive sense. Thus, for example, if the curve $\mathrm{C}$ reduces to the perimeter of a triangle whose vertices $a_1$, $a_2$, $a_3$ have coordinates $(x_1,y_1)$, $(x_2,y_2)$, $(x_3,y_3)$, the area $\mathrm{A}$ of the triangle will be given by the formula
\[
\mathrm{A}=\frac{1}{2}
\begin{vmatrix}
x_1 & y_1 & 1\\
x_2 & y_2 & 1\\
x_3 & y_3 & 1
\end{vmatrix};
\]
for this determinant represents the curvilinear integral taken in the positive sense along the perimeter of the triangle if, as we go around it in this sense, we come to the vertices in the order $a_1$, $a_2$, $a_3$.

\Para{12.} Let us now turn to the definition of volumes bounded by surfaces.

\Folio{106}%
Given three rectangular coordinate axes, $\mathrm{O}x$, $\mathrm{O}y$, $\mathrm{O}z$, we consider a surface represented by the equation $z=f(x,y)$ and, in the plane $x\mathrm{O}y$, an area $\mathrm{A}$ bounded by a curve $\mathrm{C}$. Let us construct a cylinder parallel to $\mathrm{O}z$ with $\mathrm{C}$ as its directrix; this cylinder cuts the surface along a certain closed curve. The volume we wish to define is the volume bounded by the cylinder, the surface and the plane $x\mathrm{O}y$. As before, let us divide the area $\mathrm{A}$ into curvilinear quadrilaterals by means of two families of curves $\alpha$ and $\beta$, and let $\omega$ be the area of any one of these quadrilaterals. Take a point $(\xi,\eta)$ in this quadrilateral; to this point there corresponds a point on the surface through which I draw a plane parallel to the $xy$-plane. The cylindrical volume bounded by this plane, the $xy$-plane and the surface of the cylinder parallel to $\mathrm{O}z$ with the perimeter of the curvilinear quadrilateral $\omega$ as its directrix will be $\omega f(\xi,\eta)$. The sum of all these elements
\[
\sum\sum\omega f(\xi,\eta)
\]
has a limit which will be the volume we seek. If we use $x$ and $y$ as the variables of summation, it will be the double integral
\[
\iint f(x,y)\,dx\,dy,
\]
taken over the area $\mathrm{A}$.

From here we can go on to define a closed volume bounded by any surface; we need only regard it as an algebraic sum of volumes like the one we have just considered.

Take, for example, the equation $z=\dfrac{xy}{c}$, which represents a hyperbolic paraboloid tangent to the plane $x\mathrm{O}y$ at the origin. If we take the planes $x=a$, $x=\mathrm{A}$ and $y=b$, $y=\mathrm{B}$, the volume bounded by the surface, the $xy$-plane and these four planes will be
\[
\int_a^{\mathrm{A}}\int_b^{\mathrm{B}}\frac{xy}{c}\,dx\,dy
=\frac{(\mathrm{A}^2-a^2)(\mathrm{B}^2-b^2)}{4c}.
\]

\Para{13.} As another application of the notion of a double integral, we shall define the \emph{area of a curved surface}.

Again let $z=f(x,y)$ be the equation of a surface. On this
\Folio{107}%
surface we consider a closed curve $\mathrm{C}$ bounding a part of it. What are we to understand by the area of this portion of the surface?

Let us project the curve $\mathrm{C}$ onto the plane $x\mathrm{O}y$, where it gives a certain curve $c$, and draw in this plane the two families of curves we have already used so often. Let $\omega$ be the area of one of the elementary curvilinear quadrilaterals. Imagine the cylinder parallel to $\mathrm{O}z$ with the perimeter of $\omega$ as its directrix. It cuts out a small closed curve $\Omega$ on the surface; within the area bounded by $\Omega$, I take an arbitrary point $(\xi,\eta,\zeta)$ on the surface and at this point I draw the tangent plane to the surface.

This plane cuts the cylinder along a curve enclosing an area $\pi$. Let us now form the sum $\sum\pi$ of all these elementary plane areas. It is easy to see that this sum tends to a limit. Indeed, let $\mathrm{F}(x,y)$ denote the cosine of the angle the normal to the surface at the point $(x,y,z)$ makes with $\mathrm{O}z$, the direction being so chosen that the cosine is positive. We shall have
\[
\omega=\pi\,\mathrm{F}(\xi,\eta),
\]
since $\pi$ and $\omega$ are plane areas. We must therefore form the sum
\[
\sum\sum\frac{\omega}{\mathrm{F}(\xi,\eta)},
\]
which will have a limit if, as we assume, the portion of the surface under consideration contains no points at which the tangent plane is parallel to the $z$-axis. We can represent this limit by the integral
\[
\iint\frac{dx\,dy}{\mathrm{F}(x,y)},
\]
taken over the area $c$ in the $xy$-plane.

Introducing the partial derivatives
\[
\frac{\partial z}{\partial x}=p,\qquad \frac{\partial z}{\partial y}=q,
\]
we shall have
\[
\mathrm{F}(x,y)=\frac{1}{\sqrt{1+p^2+q^2}},
\]
\Folio{108}%
and so the area will be represented by the double integral
\[
\iint\sqrt{1+p^2+q^2}\,dx\,dy.
\]

Suppose, for example, that on a sphere with center at the origin and radius $\mathrm{R}$ we are to calculate the area of the zone bounded by a circle of radius $r$ parallel to the $xy$-plane, the zone being smaller than a hemisphere. We shall use polar coordinates $\rho$ and $\theta$ in the plane; we shall then have
\[
\omega=\rho\,d\rho\,d\theta;
\]
and the cosine of the angle the normal, that is, the radius, makes with $\mathrm{O}z$ will be $\dfrac{\sqrt{\mathrm{R}^2-\rho^2}}{\mathrm{R}}$. We must calculate
\[
\iint\frac{\mathrm{R}\rho\,d\rho\,d\theta}{\sqrt{\mathrm{R}^2-\rho^2}},
\]
where $\theta$ is to vary from $0$ to $2\pi$ and $\rho$ from $0$ to $r$. We shall therefore have
\[
2\pi\mathrm{R}\int_0^r\frac{\rho\,d\rho}{\sqrt{\mathrm{R}^2-\rho^2}}
=2\pi\mathrm{R}\left(\mathrm{R}-\sqrt{\mathrm{R}^2-r^2}\right)=2\pi\mathrm{R}h.
\]
Here $h$ denotes the height of the zone.

\Para{14.} In what follows we shall often call the elementary plane area $\pi$ an \emph{element of the surface}. We have
\[
\omega=\pi\cos\gamma,
\]
where $\gamma$ denotes the angle the normal to the surface makes with the $z$-axis. So far the letters $\omega$ and $\pi$ have stood for essentially positive areas; the preceding formula therefore assumes that $\gamma$ denotes an acute angle. If we use the variables $x$ and $y$ in the $xy$-plane, $\omega$ is equal to $dx\,dy$. As for $\pi$, we shall often write $d\sigma$ for it to indicate that it represents an element of surface. We can then write
\[
dx\,dy=\cos\gamma\,d\sigma,
\]
the elements $d\sigma$ and $dx\,dy$ being, I repeat, positive quantities. We shall keep to this rule without exception for $d\sigma$; the same
\Folio{109}%
will not hold for $dx\,dy$, as we shall see in a moment when we broaden our view of double integrals still further.

But first let us find the expression for $d\sigma$ when the surface is represented by the three equations
\[
x=f(u,v),\qquad y=\varphi(u,v),\qquad z=\psi(u,v),
\]
where $u$ and $v$ denote two arbitrary parameters.

To be quite precise, we shall assume that as the point $(u,v)$ describes a certain area $\Sigma$ in its plane, the point $(x,y,z)$ describes the surface $\mathrm{S}$, in such a way that the areas $\mathrm{S}$ and $\Sigma$ are in one-to-one correspondence. The area is represented by
\[
\tag{7}
\iint\frac{dx\,dy}{\cos\gamma},
\]
where we take $dx\,dy$ positive and $\cos\gamma$ positive. Now by the theory of change of variable we have
\[
dx\,dy=\varepsilon\left(\frac{\partial x}{\partial u}\frac{\partial y}{\partial v}
-\frac{\partial x}{\partial v}\frac{\partial y}{\partial u}\right)du\,dv
=\varepsilon\frac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}\,du\,dv,
\]
where we use a notation often adopted for the functional determinant and take for $\varepsilon$ the values $\pm1$ in such a way that the right-hand side is positive. On the other hand, the direction cosines of the normal to the surface are proportional to
\[
\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)},\qquad
\frac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)},\qquad
\frac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}.
\]

The positive value of $\cos\gamma$ will therefore be
\[
\frac{\varepsilon\dfrac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}}
{\sqrt{\left[\dfrac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}\right]^2
+\left[\dfrac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)}\right]^2
+\left[\dfrac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}\right]^2}},
\]
where we take the positive square root. Substituting, we shall thus have
\[
d\sigma=\sqrt{\left[\dfrac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}\right]^2
+\left[\dfrac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)}\right]^2
+\left[\dfrac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}\right]^2}\,du\,dv,
\]
\Folio{110}%
and the surface will then be represented by the double integral
\[
\tag{8}
\iint\sqrt{\left[\dfrac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}\right]^2
+\left[\dfrac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)}\right]^2
+\left[\dfrac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}\right]^2}\,du\,dv
\]
taken over the area $\Sigma$ in the $(u,v)$-plane.

This formula is more general than formula (7). It applies even when the tangent plane at certain points of the surface in question is parallel to $\mathrm{O}z$. It therefore defines, in every possible case, the area bounded on a surface by a closed curve. Indeed, we can always divide this area into portions small enough to set up a one-to-one correspondence between each of them and an area $\Sigma$ in the $(u,v)$-plane.

One more remark. It is important to verify that the expression we have found for the area of a surface is independent of the system of coordinate axes we use. We can see this at once from formula (8). Let
\[
\begin{aligned}
x&=a\mathrm{X}+a'\mathrm{Y}+a''\mathrm{Z},\\
y&=b\mathrm{X}+b'\mathrm{Y}+b''\mathrm{Z},\\
z&=c\mathrm{X}+c'\mathrm{Y}+c''\mathrm{Z}
\end{aligned}
\]
be the formulas for the transformation of coordinates; we can regard $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ as functions of $u$ and $v$. The functional determinants
\[
\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)},\qquad
\frac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)},\qquad
\frac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}
\]
are expressed in terms of
\[
\frac{\mathrm{D}(\mathrm{Y},\mathrm{Z})}{\mathrm{D}(u,v)},\qquad
\frac{\mathrm{D}(\mathrm{Z},\mathrm{X})}{\mathrm{D}(u,v)},\qquad
\frac{\mathrm{D}(\mathrm{X},\mathrm{Y})}{\mathrm{D}(u,v)},
\]
just as $x$, $y$, $z$ are expressed in terms of $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$. We see, then, that the sum of the squares of these three functional determinants remains unchanged.

\Unit{4.IV}
\begin{headc}
\textbf{IV. --- Definition of surface integrals.}
\end{headc}

\Para{15.} Earlier, in studying curvilinear integrals, we generalized the notion of single definite integrals.
\Folio{111}%
We shall now define double integrals over a surface in the same way.

We must first make a few remarks about surfaces. Let $\mathrm{S}$ be a portion of a surface bounded by one or more curves. We suppose that we can distinguish two different sides of it. One side, for example, can be painted red and the other blue, and we cannot pass continuously from a point on one to a point on the other without crossing the bounding curves\footnote{There are, however, surfaces on which we cannot distinguish two sides. We can easily make one as follows. Take a rectangle of paper $abcd$, in which I suppose that $ab$ and $cd$ denote two parallel sides, so that $a$ and $d$, as well as $b$ and $c$, denote opposite vertices. Bend the sheet of paper around so that $ab$ coincides with $dc$, thus bringing the opposite vertices together. In this way we make a surface bounded by a single contour and \emph{having only one side}. We shall exclude such surfaces from what follows.}. At a point $\mathrm{P}$ on one side we choose a definite direction along the normal, and at the corresponding point $\mathrm{P}'$ (which coincides geometrically with $\mathrm{P}$) on the other side we choose the opposite direction. The direction of the normal at every point on either side is then determined without ambiguity if we let the point $\mathrm{P}$ or the point $\mathrm{P}'$ move along its own side, carrying with it the chosen direction of the normal, which varies continuously.

Consider, for example, the simple case of a portion of a surface that every line parallel to the axis $\mathrm{O}z$ meets in just one point. We can distinguish two sides of this surface. If we assign to a point $\mathrm{P}$ on one side the direction of the normal that makes an acute angle with $\mathrm{O}z$, and to the corresponding point $\mathrm{P}'$ on the other side the opposite direction, which makes an obtuse angle, the two angles will vary continuously, one remaining acute and the other obtuse, as the points $\mathrm{P}$ and $\mathrm{P}'$ move on their respective sides. The angles will therefore suffice to distinguish the two sides.

Now let $\mathrm{C}(x,y,z)$ be a function of $x$, $y$, $z$, and let $\mathrm{S}$ be a surface $z=\varphi(x,y)$ bounded by a curve $\mathrm{L}$. I shall suppose at first that a line parallel to $\mathrm{O}z$ meets the surface in just one point. The projection of $\mathrm{L}$ on $x\mathrm{O}y$ is a curve $l$. Let us form
\Folio{112}%
the double integral
\[
\tag{9}
\iint \mathrm{C}(x,y,z)\,dx\,dy,
\]
taken over the area $l$, supposing $z$ replaced by its value in terms of $x$ and $y$. This integral has a definite meaning when we are given the contour $\mathrm{L}$ and the surface $z=\varphi(x,y)$ passing through this contour. Let us introduce the elements $d\sigma$ of the surface. To do so, we replace $dx\,dy$ by $\cos\gamma\,d\sigma$. The integral (9) then becomes
\[
\tag{10}
\iint \mathrm{C}(x,y,z)\cos\gamma\,d\sigma.
\]

This last form is more general than the first. To arrive at it, we assumed that to a given pair of values of $x$ and $y$ there corresponded just one point of the surface. On this assumption $\cos\gamma$ kept the same sign throughout the area in question, and it was by taking $\cos\gamma$ positive that we could replace $dx\,dy$ by $\cos\gamma\,d\sigma$. If we keep to the point of view we have taken so far, we shall say that the integral (9), so understood, is \emph{taken over the surface} $\mathrm{S}$, on the side where the normal, considered as a ray, makes an acute angle with the $z$-axis. But, as we have said, we can also consider the other side of our surface $\mathrm{S}$, where in this case the normal, considered as a ray, makes an obtuse angle with $\mathrm{O}z$. The integral (10) still has a definite meaning. We shall then say that it represents the integral (9) taken over the second side of $\mathrm{S}$.

The definition extends quite naturally. Whatever surface we take and whichever side of it we consider, the integral (10) will have a perfectly definite meaning for that side if for $\cos\gamma$ we put the cosine of the angle that $\mathrm{O}z$ makes with the direction of the normal corresponding to that side. We shall say that the integral (10) so taken represents the integral (9) taken over the side of the surface in question. As we see, this extends the notion of a double integral, for in the integral (9) thus generalized the element $dx\,dy$ is no longer necessarily positive.

In the integral (9) the element of integration was $dx\,dy$. In the same way we can consider integrals such as
\[
\iint \mathrm{A}(x,y,z)\,dy\,dz
\qquad\text{and}\qquad
\iint \mathrm{B}(x,y,z)\,dz\,dx
\]
\Folio{113}%
taken over a given side of a surface, with $dy\,dz$ or $dz\,dx$ as the element of integration. They will be represented respectively by
\[
\iint \mathrm{A}(x,y,z)\cos\alpha\,d\sigma
\qquad\text{and}\qquad
\iint \mathrm{B}(x,y,z)\cos\beta\,d\sigma,
\]
where $\alpha$ and $\beta$ denote the angles that the direction of the normal corresponding to the chosen side makes with the $x$- and $y$-axes.

Adding the three preceding integrals gives us another \emph{surface integral}
\[
\tag{11}
\iint \mathrm{A}\,dy\,dz+\mathrm{B}\,dz\,dx+\mathrm{C}\,dx\,dy
\]
which is often used. We can write it in the form
\[
\iint(\mathrm{A}\cos\alpha+\mathrm{B}\cos\beta+\mathrm{C}\cos\gamma)\,d\sigma.
\]

\Para{16.} It is important to have an expression for the integral (11) when we express $x$, $y$, $z$ in terms of two parameters $u$ and $v$, as we did in paragraph (13). If we go back to the expression we found for $d\sigma$ and recall that $\cos\alpha$, $\cos\beta$, $\cos\gamma$ are proportional to the functional determinants
\[
\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)},\qquad
\frac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)},\qquad
\frac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)},
\]
we can determine these cosines up to sign. We take one sign or the other according to which side of the surface we consider. The expression (11) is therefore equal to
\[
\tag{12}
\iint\left[
\mathrm{A}\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}
+\mathrm{B}\frac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)}
+\mathrm{C}\frac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}
\right]du\,dv,
\]
or to this integral with its sign changed, according to which side of the surface we take. This double integral is an \emph{ordinary} definite integral taken over the area $\Sigma$ in the $(u,v)$-plane (\emph{see} \S~13) that is in one-to-one correspondence with $\mathrm{S}$.

\Unit{4.V}
\Folio{114}%
\begin{headc}
\textbf{V. --- Condition for the surface integral}
\[
\iint \mathrm{A}\,dy\,dz+\mathrm{B}\,dz\,dx+\mathrm{C}\,dx\,dy
\]
\textbf{to depend only on the contour.}
\end{headc}

\Para{17.} For surface integrals we can ask a question like the one we answered (Chap.~III, \S~3) for curvilinear integrals. Under what condition will the surface integral
\[
\mathrm{I}=\iint \mathrm{A}\,dy\,dz+\mathrm{B}\,dz\,dx+\mathrm{C}\,dx\,dy
\]
depend only on the contour bounding the surface over which it is taken?

We suppose that for a surface $\mathrm{S}$ the coordinates $x$, $y$, $z$ are expressed, as we said, in terms of two parameters $u$ and $v$. We then have expression (12) for the integral.

Now consider a family of surfaces with the same boundary, depending on an arbitrary parameter $\alpha$. For these surfaces we imagine $x$, $y$, $z$ expressed as functions of $u$, $v$ and the parameter $\alpha$. Each value of $\alpha$ determines a portion of a surface corresponding to the area $\Sigma$ in the $(u,v)$-plane, and we can evidently choose these functions so that the curve corresponding to the perimeter of $\Sigma$ is independent of $\alpha$ and is therefore the same for all the surfaces. We further assume that the limits between which we vary $\alpha$ are such that throughout the space swept out by the corresponding surfaces the functions $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$ and their first partial derivatives remain continuous.

Let us calculate the variation of $\mathrm{I}$, reserving the letter $\delta$, as before, for the variations, that is, the differentials taken with respect to $\alpha$.

The variation of
\[
\iint \mathrm{A}\,dy\,dz
\qquad\text{or}\qquad
\iint \mathrm{A}\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}\,du\,dv
\]
will be equal to
\[
\iint\left[
\delta\mathrm{A}\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}
+\mathrm{A}\,\delta\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}
\right]du\,dv,
\]
\Folio{115}%
or, on expanding, to
\[
\tag{13}
\left\{
\begin{aligned}
&\iint\left[
\frac{\partial\mathrm{A}}{\partial x}\delta x
+\frac{\partial\mathrm{A}}{\partial y}\delta y
+\frac{\partial\mathrm{A}}{\partial z}\delta z
\right]\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}\,du\,dv\\
&{}+\iint\mathrm{A}\left[
\frac{\partial\delta y}{\partial u}\frac{\partial z}{\partial v}
+\frac{\partial y}{\partial u}\frac{\partial\delta z}{\partial v}
-\frac{\partial\delta y}{\partial v}\frac{\partial z}{\partial u}
-\frac{\partial y}{\partial v}\frac{\partial\delta z}{\partial u}
\right]du\,dv.
\end{aligned}
\right.
\]

We can transform the second integral by integrating by parts. Thus we have
\[
\iint\mathrm{A}\frac{\partial z}{\partial v}\frac{\partial\delta y}{\partial u}\,du\,dv
=-\iint\frac{\partial}{\partial u}
\left(\mathrm{A}\frac{\partial z}{\partial v}\right)\delta y\,du\,dv,
\]
if we recall that the variation of $\delta y$ vanishes on the boundary. We can transform each of the integrals that make up the second term of (13) in the same way. Next, as we carry out the calculation, let us replace
\[
\frac{\partial\mathrm{A}}{\partial u}
\quad\text{by}\quad
\frac{\partial\mathrm{A}}{\partial x}\frac{\partial x}{\partial u}
+\frac{\partial\mathrm{A}}{\partial y}\frac{\partial y}{\partial u}
+\frac{\partial\mathrm{A}}{\partial z}\frac{\partial z}{\partial u},
\]
and do the same for $\dfrac{\partial\mathrm{A}}{\partial v}$. The cancellations take care of themselves, and expression (13) reduces to
\[
\iint\frac{\partial\mathrm{A}}{\partial x}\left[
\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}\delta x
+\frac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)}\delta y
+\frac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}\delta z
\right]du\,dv.
\]

Finally, after similar calculations for the other two integrals that make up $\mathrm{I}$, we find
\[
\delta\mathrm{I}=\iint
\left[\frac{\partial\mathrm{A}}{\partial x}
+\frac{\partial\mathrm{B}}{\partial y}
+\frac{\partial\mathrm{C}}{\partial z}\right]
\left[\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}\delta x
+\frac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)}\delta y
+\frac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}\delta z\right]du\,dv.
\]

Now $\delta\mathrm{I}$ must vanish, and since the signs of the variations $\delta x$, $\delta y$, $\delta z$ are arbitrary, it follows that we must have identically
\[
\tag{14}
\frac{\partial\mathrm{A}}{\partial x}+\frac{\partial\mathrm{B}}{\partial y}
+\frac{\partial\mathrm{C}}{\partial z}=0.
\]

This necessary condition is also sufficient. Indeed, given two surfaces with the same contour, we would form a family of surfaces with this same contour, depending on a parameter $\alpha$ and including the two given surfaces,
\Folio{116}%
and the argument we used in \S~5 (Chap.~III) still applies.

Without going into further detail, and still keeping curvilinear integrals in mind, we see that we can state the following theorem.

\emph{Relation} (14) \emph{expresses the necessary and sufficient condition for the integral} $\mathrm{I}$, \emph{taken over a closed surface inside which} $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$ \emph{and their first partial derivatives are continuous, to be zero.}

\Para{18.} Here again it will suffice to state the consequences of this theorem. If a closed surface $\mathrm{S}$ contains in its interior points at which the functions $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$ cease to be continuous, the integral taken over this surface will in general be different from zero, but its value will remain constant as we deform the surface without letting it pass through any of these singular points.

I take as an example the integral
\[
\mathrm{I}=\frac{1}{4\pi}\iint
\frac{x\,dy\,dz+y\,dz\,dx+z\,dx\,dy}
{(x^2+y^2+z^2)^{\frac{3}{2}}}.
\]

Condition (14) will be satisfied. The integral taken over a closed surface is zero when the surface does not contain the origin in its interior. Let us find its value when we integrate over a closed surface (with no double curve) containing the origin in its interior. We shall suppose that the \emph{side} of the surface we consider is the one facing away from the origin. It is enough to integrate over a sphere of radius $\mathrm{R}$ centered at that point. We therefore have to calculate
\[
\frac{1}{4\pi}\iint
\frac{x\cos\alpha+y\cos\beta+z\cos\gamma}{\mathrm{R}^3}\,d\sigma,
\]
where $\alpha$, $\beta$, $\gamma$ denote the angles the outward normal to the surface makes with the coordinate axes. In the present case we have
\[
\cos\alpha\frac{x}{\mathrm{R}}+\cos\beta\frac{y}{\mathrm{R}}
+\cos\gamma\frac{z}{\mathrm{R}}=1,
\]
and hence
\[
\mathrm{I}=\frac{1}{4\pi\mathrm{R}^2}\iint d\sigma=1.
\]

\Unit{4.VI}
\Folio{117}%
\begin{headc}
\textbf{VI. --- Stokes' formula.}
\end{headc}

\Para{19.} We have just seen that the surface integral
\[
\iint \mathrm{A}\,dy\,dz+\mathrm{B}\,dz\,dx+\mathrm{C}\,dx\,dy,
\]
taken over a surface bounded by a contour $\mathrm{L}$, depends only on that contour when the condition
\[
\tag{15}
\frac{\partial\mathrm{A}}{\partial x}+\frac{\partial\mathrm{B}}{\partial y}+\frac{\partial\mathrm{C}}{\partial z}=0
\]
is satisfied. In this case we can write the double integral as a curvilinear integral taken along the contour $\mathrm{L}$.

Let us first show that, given three functions satisfying the preceding identity, we can find three functions $\alpha$, $\beta$, $\gamma$ of $x$, $y$, $z$ such that
\[
\tag{16}
\frac{\partial\beta}{\partial z}-\frac{\partial\gamma}{\partial y}=\mathrm{A},\qquad
\frac{\partial\gamma}{\partial x}-\frac{\partial\alpha}{\partial z}=\mathrm{B},\qquad
\frac{\partial\alpha}{\partial y}-\frac{\partial\beta}{\partial x}=\mathrm{C}.
\]
Take, for example, $\gamma=0$. We shall satisfy the first two equations by setting
\[
\alpha=-\int_{z_0}^{z} \mathrm{B}(x,y,z)\,dz,\qquad
\beta=\int_{z_0}^{z} \mathrm{A}(x,y,z)\,dz+\varphi(x,y),
\]
where $z_0$ denotes a numerical constant and $\varphi$ is an arbitrary function of $x$ and $y$. Substituting these values in the third equation and using identity (15), we find
\[
\frac{\partial\varphi}{\partial x}+\mathrm{C}(x,y,z_0)=0,
\]
and by a quadrature we can find a function $\varphi(x,y)$ satisfying this equation. It is clear, moreover, that if $\alpha_1$, $\beta_1$, $\gamma_1$ denote a particular solution of equations (16), the most general solution will be given by
\[
\alpha=\alpha_1+\frac{\partial\mathrm{F}}{\partial x},\qquad
\beta=\beta_1+\frac{\partial\mathrm{F}}{\partial y},\qquad
\gamma=\gamma_1+\frac{\partial\mathrm{F}}{\partial z},
\]
where $\mathrm{F}$ is an arbitrary function of $x$, $y$, $z$.

\Folio{118}%
We must now consider surface integrals of the form
\[
\tag{17}
\iint\left(\frac{\partial\beta}{\partial z}-\frac{\partial\gamma}{\partial y}\right)dy\,dz
+\left(\frac{\partial\gamma}{\partial x}-\frac{\partial\alpha}{\partial z}\right)dz\,dx
+\left(\frac{\partial\alpha}{\partial y}-\frac{\partial\beta}{\partial x}\right)dx\,dy.
\]

Such integrals occur in several important theories of mathematical physics. \emph{We can express this integral in terms of the curvilinear integral}
\[
\tag{18}
\int_{\mathrm{L}} \alpha\,dx+\beta\,dy+\gamma\,dz,
\]
\emph{taken along the contour} $\mathrm{L}$.

We must be careful to specify the sense in which this curvilinear integral is to be taken. Integral (17) is taken over a definite side of the surface $\mathrm{S}$. To each point of $\mathrm{S}$ there corresponds a direction of the normal. Let us draw about $\mathrm{P}$ an element of surface bounded by the contour $\pi$. For an observer standing on the normal, with their feet at $\mathrm{P}$ and their head in the direction of this normal, the direct sense along the contour $\pi$ will be from left to right. Suppose now that the point $\mathrm{P}$ is near the contour $\mathrm{C}$ and that part of the perimeter $\pi$ belongs to this contour. This fixes a definite sense along the contour, and the sense will obviously always be the same, whatever part of the contour the point $\mathrm{P}$ approaches. We are going to show that, with the sense along $\mathrm{L}$ thus fixed, the integrals (17) and (18) are equal in magnitude and opposite in sign if the sense of rotation of the trihedron $(\mathrm{O}xyz)$ is direct\footnote{A trihedron $(\mathrm{O}xyz)$ with a given cyclic order of its edges has a direct sense of rotation when an observer standing on any one of the edges, with their feet at $\mathrm{O}$, sees the next edge coincide with the third on turning through a right angle in the direct sense of kinematics, that is, clockwise, or again, from left to right.}.

\Para{20.} Let us first prove the theorem for a plane contour $\mathrm{C}$. We can then pass at once to an arbitrary contour. We are simply going to change coordinates, taking a new system of axes $(\Omega\mathrm{XYZ})$ with
\Folio{119}%
the same sense of rotation as the first and such that the plane $\mathrm{Z}=0$ is the plane in which the plane curve $\mathrm{C}$ lies. Suppose we integrate over the side of the plane corresponding to the direction of the axis $\Omega\mathrm{Z}$. The direct sense along the curve $\mathrm{C}$ will then be from $\mathrm{OX}$ toward $\mathrm{OY}$, that is, the positive sense as we defined it (Ch.~III, §~6). If $a''$, $b''$, $c''$ denote the direction cosines of $\Omega\mathrm{Z}$, we can write the double integral (17) as
\[
\iint\left[
\left(\frac{\partial\beta}{\partial z}-\frac{\partial\gamma}{\partial y}\right)a''
+\left(\frac{\partial\gamma}{\partial x}-\frac{\partial\alpha}{\partial z}\right)b''
+\left(\frac{\partial\alpha}{\partial y}-\frac{\partial\beta}{\partial x}\right)c''
\right]d\sigma;
\]
on the other hand, the formulas for transforming coordinates give
\[
\begin{aligned}
x&=a\mathrm{X}+a'\mathrm{Y}+a''\mathrm{Z}+p,\\
y&=b\mathrm{X}+b'\mathrm{Y}+b''\mathrm{Z}+q,\\
z&=c\mathrm{X}+c'\mathrm{Y}+c''\mathrm{Z}+r,
\end{aligned}
\]
and we know that
\[
c''=ab'-ba',\qquad a''=bc'-cb',\qquad b''=ca'-ac'.
\]

Since $d\mathrm{Z}=0$, the curvilinear integral reduces to
\[
\int_{\mathrm{C}}(a\alpha+b\beta+c\gamma)\,d\mathrm{X}+(a'\alpha+b'\beta+c'\gamma)\,d\mathrm{Y},
\]
which, by a formula proved above (§~11), is equal to
\[
-\iint\left[
\left(a\frac{\partial\alpha}{\partial\mathrm{Y}}+b\frac{\partial\beta}{\partial\mathrm{Y}}+c\frac{\partial\gamma}{\partial\mathrm{Y}}\right)
-\left(a'\frac{\partial\alpha}{\partial\mathrm{X}}+b'\frac{\partial\beta}{\partial\mathrm{X}}+c'\frac{\partial\gamma}{\partial\mathrm{X}}\right)
\right]d\sigma,
\]
the integral being taken over the area $\mathrm{L}$. We must calculate the partial derivatives with respect to $\mathrm{X}$ and $\mathrm{Y}$ of $\alpha$, $\beta$, $\gamma$, which are functions of $x$, $y$ and $z$. We shall have
\[
\frac{\partial\alpha}{\partial\mathrm{X}}=\frac{\partial\alpha}{\partial x}a+\frac{\partial\alpha}{\partial y}b+\frac{\partial\alpha}{\partial z}c,\qquad
\frac{\partial\alpha}{\partial\mathrm{Y}}=\frac{\partial\alpha}{\partial x}a'+\frac{\partial\alpha}{\partial y}b'+\frac{\partial\alpha}{\partial z}c',
\]
and similar formulas for $\beta$ and $\gamma$. Hence
\[
\begin{aligned}
&\left(a\frac{\partial\alpha}{\partial\mathrm{Y}}+b\frac{\partial\beta}{\partial\mathrm{Y}}+c\frac{\partial\gamma}{\partial\mathrm{Y}}\right)
-\left(a'\frac{\partial\alpha}{\partial\mathrm{X}}+b'\frac{\partial\beta}{\partial\mathrm{X}}+c'\frac{\partial\gamma}{\partial\mathrm{X}}\right)\\
&\quad=\left(\frac{\partial\beta}{\partial z}-\frac{\partial\gamma}{\partial y}\right)a''
+\left(\frac{\partial\gamma}{\partial x}-\frac{\partial\alpha}{\partial z}\right)b''
+\left(\frac{\partial\alpha}{\partial y}-\frac{\partial\beta}{\partial x}\right)c'';
\end{aligned}
\]
\Folio{120}%
and this proves the formula
\[
\begin{aligned}
\iint\left(\frac{\partial\beta}{\partial z}-\frac{\partial\gamma}{\partial y}\right)dy\,dz
&+\left(\frac{\partial\gamma}{\partial x}-\frac{\partial\alpha}{\partial z}\right)dz\,dx\\
&+\left(\frac{\partial\alpha}{\partial y}-\frac{\partial\beta}{\partial x}\right)dx\,dy
=-\int_{\mathrm{L}} \alpha\,dx+\beta\,dy+\gamma\,dz
\end{aligned}
\]
for a plane curve.

\Para{21.} It is easy now to pass to the case of an arbitrary contour. To begin with, we can reduce the contour to a polygonal one, since to get any curve we need only increase the number of sides of the polygon indefinitely. We can then pass a polyhedral surface with triangular faces through this polygonal contour. If we apply the formula proved for plane areas to each of these triangles and add the results, we shall obviously have the formula we were looking for, which we have now proved in full generality and which English mathematicians call Stokes' formula\footnote{Ampère knew the preceding formula, at least in one particular case, and used it in another form in electromagnetism.}.

We can apply this formula at once to find the conditions under which the curvilinear integral
\[
\int \alpha\,dx+\beta\,dy+\gamma\,dz,
\]
taken along any closed curve, vanishes, a problem quite analogous to the one we treated in the plane. The necessary and sufficient conditions are
\[
\frac{\partial\alpha}{\partial y}=\frac{\partial\beta}{\partial x},\qquad
\frac{\partial\beta}{\partial z}=\frac{\partial\gamma}{\partial y},\qquad
\frac{\partial\gamma}{\partial x}=\frac{\partial\alpha}{\partial z}.
\]

If they hold, the curvilinear integral
\[
\int_{(x_0,y_0,z_0)}^{(x,y,z)}\alpha\,dx+\beta\,dy+\gamma\,dz
\]
\Folio{121}%
will be a function $u$ of $x$, $y$ and $z$, and we shall have
\[
\frac{\partial u}{\partial x}=\alpha,\qquad
\frac{\partial u}{\partial y}=\beta,\qquad
\frac{\partial u}{\partial z}=\gamma.
\]

\Para{22.} For a second application of Stokes' formula, let us consider a closed curve $\mathrm{L}$ and any point $\mathrm{M}$ in space with coordinates $a$, $b$, $c$. Take any surface $\mathrm{S}$ bounded by $\mathrm{L}$, and let us consider both sides of it. An element $d\sigma$ of this surface subtends an angle equal to
\[
\frac{\cos(r,n)}{r^2}\,d\sigma,
\]
where $r$ denotes the distance from the point $\mathrm{M}$ to a point $\mathrm{P}(x,y,z)$ of the element, and $(r,n)$ denotes the angle that the direction $\overline{\mathrm{PM}}$ makes with the direction of the normal to the surface at $\mathrm{P}$. With this convention the solid angle is positive or negative depending on whether the angle $(r,n)$ is acute or obtuse. Now, denoting by $\cos\alpha$, $\cos\beta$, $\cos\gamma$ the cosines of the angles the normal makes with the axes, we shall have
\[
\cos(r,n)=\frac{a-x}{r}\cos\alpha+\frac{b-y}{r}\cos\beta+\frac{c-z}{r}\cos\gamma.
\]

The sum of the solid angles for all the elements $d\sigma$ of $\mathrm{S}$ will therefore be
\[
\tag{19}
\mathrm{I}=\iint\left(\frac{a-x}{r^3}\cos\alpha+\frac{b-y}{r^3}\cos\beta+\frac{c-z}{r^3}\cos\gamma\right)d\sigma.
\]

This will thus be a surface integral taken over $\mathrm{S}$, and it will be independent of $\mathrm{S}$, since
\[
\frac{\partial}{\partial x}\left(\frac{a-x}{r^3}\right)
+\frac{\partial}{\partial y}\left(\frac{b-y}{r^3}\right)
+\frac{\partial}{\partial z}\left(\frac{c-z}{r^3}\right)=0,
\]
\[
[r^2=(x-a)^2+(y-b)^2+(z-c)^2].
\]
We may say that it represents the solid angle (counted with a sign) subtended by the contour $\mathrm{C}$ at the point $\mathrm{M}$.

First, before applying Stokes' formula, let us find the value of the integral (19) over a closed surface. If the point $(a,b,c)$ is outside the surface, this integral will vanish by the fundamental theorem (§~17). Suppose
\Folio{122}%
$(a,b,c)$ is inside the surface, and let us integrate over its inner side. The integral is independent of the surface. Let us therefore take a sphere of radius $\mathrm{R}$ with center $(a,b,c)$. The integral becomes
\[
\iint\frac{d\sigma}{\mathrm{R}^2}=4\pi.
\]

We have, then,
\[
\iint\frac{\cos(r,n)\,d\sigma}{r^2}=4\pi,
\]
a very simple result, but one from which Gauss drew important consequences, and for which the geometric proof is immediate.

Let us now return to the integral $\mathrm{I}$ taken over a surface $\mathrm{S}$ bounded by a contour $\mathrm{C}$. By Stokes' formula we can replace it by a curvilinear integral taken along $\mathrm{C}$. This transformation would be complicated and of little interest. What is of great use, on the other hand, in various theories, and in particular in electromagnetism, is to express the partial derivatives of $\mathrm{I}$, considered as a function of $a$, $b$ and $c$, in terms of curvilinear integrals. We are going to do this at once by means of Stokes' formula.

Take, for example, the partial derivative of $\mathrm{I}$ with respect to $a$. We shall have
\[
\frac{\partial\mathrm{I}}{\partial a}=\iint\left[
\frac{\partial}{\partial a}\left(\frac{a-x}{r^3}\right)\cos\alpha+
\frac{\partial}{\partial a}\left(\frac{b-y}{r^3}\right)\cos\beta+
\frac{\partial}{\partial a}\left(\frac{c-z}{r^3}\right)\cos\gamma
\right]d\sigma.
\]
We must look for functions $\alpha$, $\beta$, $\gamma$ of $x$, $y$, $z$ such that
\[
\begin{aligned}
\frac{\partial\beta}{\partial z}-\frac{\partial\gamma}{\partial y}&=\frac{\partial}{\partial a}\left(\frac{a-x}{r^3}\right),\\[0.6em]
\frac{\partial\gamma}{\partial x}-\frac{\partial\alpha}{\partial z}&=\frac{\partial}{\partial a}\left(\frac{b-y}{r^3}\right),\\[0.6em]
\frac{\partial\alpha}{\partial y}-\frac{\partial\beta}{\partial x}&=\frac{\partial}{\partial a}\left(\frac{c-z}{r^3}\right).
\end{aligned}
\]

Now let us take $\alpha=0$. We must choose $\beta$ and $\gamma$, if possible, so as to satisfy the equations
\[
\frac{\partial\gamma}{\partial x}=-\frac{3(b-y)(a-x)}{r^5},\qquad
\frac{\partial\beta}{\partial x}=+\frac{3(c-z)(a-x)}{r^5}
\]
\Folio{123}%
and
\[
\frac{\partial\beta}{\partial z}-\frac{\partial\gamma}{\partial y}=\frac{1}{r^3}-\frac{3(a-x)^2}{r^5}.
\]

These equations will be satisfied if we take
\[
\gamma=+\frac{y-b}{r^3},\qquad \beta=-\frac{z-c}{r^3},
\]
and so the curvilinear integral
\[
-\int_{\mathrm{C}}\alpha\,dx+\beta\,dy+\gamma\,dz
\]
will here reduce to
\[
\int_{\mathrm{C}}\frac{(z-c)\,dy-(y-b)\,dz}{r^3}.
\]

In the same way we would find
\[
\begin{aligned}
\frac{\partial \mathrm{I}}{\partial b}&=\int_{\mathrm{C}}\frac{(x-a)\,dz-(z-c)\,dx}{r^3},\\[0.7em]
\frac{\partial \mathrm{I}}{\partial c}&=\int_{\mathrm{C}}\frac{(y-b)\,dx-(x-a)\,dy}{r^3},
\end{aligned}
\]
formulas of great interest in the theory of magnetism\footnote{Interesting geometric applications of Stokes' formula will be found in a memoir by Mr.~Kœnigs (\emph{Journal de Jordan}, 1889)}.

\Unit{4.VII}
\begin{headc}
\textbf{VII. --- Common roots of three equations.}
\end{headc}

\Para{23.} We shall make one more application of the theory of surface integrals, by looking for an integral to compare with the curvilinear integral we studied in §~11 (Chap.~III). For this purpose take three continuous functions $\mathrm{F}_1(x,y,z)$, $\mathrm{F}_2(x,y,z)$, $\mathrm{F}_3(x,y,z)$ of the variables $x$, $y$, $z$ which, in the neighborhood of any value $x_0$, $y_0$, $z_0$ that we shall have to consider, can be expanded in a series arranged in ascending powers of $x-x_0$, $y-y_0$ and $z-z_0$. I form the surface integral
\[
\mathrm{I}=\frac{1}{4\pi}\iint \mathrm{A}\,dy\,dz+\mathrm{B}\,dz\,dx+\mathrm{C}\,dx\,dy,
\]
\Folio{124}%
where
\[
\mathrm{A}=\frac{
\begin{vmatrix}
\mathrm{F}_1&\dfrac{\partial \mathrm{F}_1}{\partial y}&\dfrac{\partial \mathrm{F}_1}{\partial z}\\\noalign{\vskip 5pt}
\mathrm{F}_2&\dfrac{\partial \mathrm{F}_2}{\partial y}&\dfrac{\partial \mathrm{F}_2}{\partial z}\\\noalign{\vskip 5pt}
\mathrm{F}_3&\dfrac{\partial \mathrm{F}_3}{\partial y}&\dfrac{\partial \mathrm{F}_3}{\partial z}
\end{vmatrix}
}{(\mathrm{F}_1^2+\mathrm{F}_2^2+\mathrm{F}_3^2)^{\frac{3}{2}}},
\]
\[
\mathrm{B}=\frac{
\begin{vmatrix}
\mathrm{F}_1&\dfrac{\partial \mathrm{F}_1}{\partial z}&\dfrac{\partial \mathrm{F}_1}{\partial x}\\\noalign{\vskip 5pt}
\mathrm{F}_2&\dfrac{\partial \mathrm{F}_2}{\partial z}&\dfrac{\partial \mathrm{F}_2}{\partial x}\\\noalign{\vskip 5pt}
\mathrm{F}_3&\dfrac{\partial \mathrm{F}_3}{\partial z}&\dfrac{\partial \mathrm{F}_3}{\partial x}
\end{vmatrix}
}{(\mathrm{F}_1^2+\mathrm{F}_2^2+\mathrm{F}_3^2)^{\frac{3}{2}}},
\]
\[
\mathrm{C}=\frac{
\begin{vmatrix}
\mathrm{F}_1&\dfrac{\partial \mathrm{F}_1}{\partial x}&\dfrac{\partial \mathrm{F}_1}{\partial y}\\\noalign{\vskip 5pt}
\mathrm{F}_2&\dfrac{\partial \mathrm{F}_2}{\partial x}&\dfrac{\partial \mathrm{F}_2}{\partial y}\\\noalign{\vskip 5pt}
\mathrm{F}_3&\dfrac{\partial \mathrm{F}_3}{\partial x}&\dfrac{\partial \mathrm{F}_3}{\partial y}
\end{vmatrix}
}{(\mathrm{F}_1^2+\mathrm{F}_2^2+\mathrm{F}_3^2)^{\frac{3}{2}}}.
\]
Whatever the functions $\mathrm{F}_1$, $\mathrm{F}_2$, $\mathrm{F}_3$ may be, we shall have the identity
\[
\frac{\partial \mathrm{A}}{\partial x}+\frac{\partial \mathrm{B}}{\partial y}+\frac{\partial \mathrm{C}}{\partial z}=0,
\]
as we see by a calculation that is a little long but presents no difficulty.

The integral $\mathrm{I}$ taken over a closed surface thus keeps the same value when we deform the surface $\mathrm{S}$ of integration without meeting any points at which $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$ cease to be continuous. It follows that the integral $\mathrm{I}$ will vanish if the three equations
\[
\begin{aligned}
\mathrm{F}_1(x,y,z)&=0,\\
\mathrm{F}_2(x,y,z)&=0,\\
\mathrm{F}_3(x,y,z)&=0
\end{aligned}
\]
have no common roots inside $\mathrm{S}$.

\Folio{125}%
Suppose now that inside $\mathrm{S}$ there is a point $\mathrm{P}$ corresponding to a common root of the three equations. Instead of calculating $\mathrm{I}$ by integrating over $\mathrm{S}$, we can integrate over any surface surrounding the point $\mathrm{P}$. Now take this point as origin and expand $\mathrm{F}_1$, $\mathrm{F}_2$, $\mathrm{F}_3$ by Taylor's formula,
\[
\begin{aligned}
\mathrm{F}_1(x,y,z)&=a_1x+b_1y+c_1z+\cdots,\\
\mathrm{F}_2(x,y,z)&=a_2x+b_2y+c_2z+\cdots,\\
\mathrm{F}_3(x,y,z)&=a_3x+b_3y+c_3z+\cdots.
\end{aligned}
\]

As in the case of two equations, we can show that the value of the integral does not change when we reduce $\mathrm{F}_1$, $\mathrm{F}_2$, $\mathrm{F}_3$ to their terms of the first degree. The integral $\mathrm{I}$ then becomes
\[
\mathrm{I}=\frac{\mathrm{D}}{4\pi}\iint
\frac{x\,dy\,dz+y\,dz\,dx+z\,dx\,dy}
{\left[(a_1x+b_1y+c_1z)^2+(a_2x+b_2y+c_2z)^2+(a_3x+b_3y+c_3z)^2\right]^{\frac{3}{2}}},
\]
if we set
\[
\mathrm{D}=\begin{vmatrix}
a_1&b_1&c_1\\
a_2&b_2&c_2\\
a_3&b_3&c_3
\end{vmatrix},
\]
which we assume to be nonzero and which gives the value of the functional determinant
\[
\begin{vmatrix}
\dfrac{\partial \mathrm{F}_1}{\partial x}&\dfrac{\partial \mathrm{F}_1}{\partial y}&\dfrac{\partial \mathrm{F}_1}{\partial z}\\\noalign{\vskip 5pt}
\dfrac{\partial \mathrm{F}_2}{\partial x}&\dfrac{\partial \mathrm{F}_2}{\partial y}&\dfrac{\partial \mathrm{F}_2}{\partial z}\\\noalign{\vskip 5pt}
\dfrac{\partial \mathrm{F}_3}{\partial x}&\dfrac{\partial \mathrm{F}_3}{\partial y}&\dfrac{\partial \mathrm{F}_3}{\partial z}
\end{vmatrix}
\]
at the point $\mathrm{P}$.

To calculate $\mathrm{I}$, let us take for our surface of integration the ellipsoid
\[
(a_1x+b_1y+c_1z)^2+(a_2x+b_2y+c_2z)^2+(a_3x+b_3y+c_3z)^2=1.
\]

Denoting by $\alpha$, $\beta$, $\gamma$ the angles the outward normal to this surface makes with the axes, we have
\[
\mathrm{I}=\frac{\mathrm{D}}{4\pi}\iint(x\cos\alpha+y\cos\beta+z\cos\gamma)\,d\sigma,
\]
\Folio{126}%
or, calling $r$ the radius vector from the center of the ellipsoid to the element $d\sigma$, and $\varphi$ the acute angle the radius vector makes with the normal,
\[
\mathrm{I}=\frac{\mathrm{D}}{4\pi}\iint r\cos\varphi\,d\sigma.
\]

But the double integral on the right is equal to three times the sum of the elementary pyramids with vertex $\mathrm{P}$ and base $d\sigma$, and consequently to three times the volume of the ellipsoid. Now this volume, as we readily see, is equal to
\[
\frac{\dfrac{4}{3}\pi}{|\mathrm{D}|},
\]
where $|\mathrm{D}|$ denotes the absolute value of $\mathrm{D}$. We shall therefore have
\[
\mathrm{I}=\frac{\mathrm{D}}{|\mathrm{D}|}.
\]

Hence the following result, entirely analogous to the one we found in the case of two equations:

\emph{The integral} $\mathrm{I}$ \emph{is equal to the difference between the number of roots contained in} $\mathrm{S}$ \emph{for which the functional determinant}
\[
\begin{vmatrix}
\dfrac{\partial \mathrm{F}_1}{\partial x}&\dfrac{\partial \mathrm{F}_1}{\partial y}&\dfrac{\partial \mathrm{F}_1}{\partial z}\\\noalign{\vskip 5pt}
\dfrac{\partial \mathrm{F}_2}{\partial x}&\dfrac{\partial \mathrm{F}_2}{\partial y}&\dfrac{\partial \mathrm{F}_2}{\partial z}\\\noalign{\vskip 5pt}
\dfrac{\partial \mathrm{F}_3}{\partial x}&\dfrac{\partial \mathrm{F}_3}{\partial y}&\dfrac{\partial \mathrm{F}_3}{\partial z}
\end{vmatrix}
\]
\emph{is positive and the number of roots for which this determinant is negative.}

Mr.~Kronecker gave the preceding theorem in a different form in his studies on systems of functions of several variables (\emph{Monatsberichte der Academie der Wissenschaften zu Berlin}, 1869). It can be extended to any number of equations.

We see the essential part played in this question by the sign
\Folio{127}%
of the functional determinant. Notice also that the integral $\mathrm{I}$ takes an entirely different form if we replace the three original equations by a linear combination of them. Thus the integral, which ought to stay the same apart from its sign, does not appear in an invariant form. It seems, then, that the preceding result, interesting as it is, still calls for further investigation\Slp{p127a}.

\ornament

\clearpage
\Unit{c5}
\Folio{128}%
\ChapHead{CHAPTER V.}{MULTIPLE INTEGRALS.}

\Unit{5.I}
\begin{headc}
\textbf{I. --- Definition and fundamental properties of multiple integrals.}
\end{headc}

\Para{1.} From a double summation we pass quite naturally to an $n$-fold summation over $n$ variables. Let us begin with the case of three variables $x$, $y$, $z$ and take $x$, $y$, $z$ as the rectangular coordinates of a point in space. We draw three families of planes, parallel respectively to the three coordinate planes. This network of planes cuts space into rectangular parallelepipeds. To each point $(x_i,y_k,z_l)$ we assign the parallelepiped whose edges are given by the positive expressions $(x_{i+1}-x_i)$, $(y_{k+1}-y_k)$, $(z_{l+1}-z_l)$. Now let $\mathrm{V}$ be a volume and $f(x,y,z)$ a continuous function of $x,y,z$. I form the triple sum
\[
\sum\sum\sum f(x_i,y_k,z_l)(x_{i+1}-x_i)(y_{k+1}-y_k)(z_{l+1}-z_l),
\]
over all the points $(x_i,y_k,z_l)$ inside the volume. We shall prove, as in two dimensions (Chap.~IV), that this sum always has the same limit, whatever law the parallelepipeds follow as they tend to zero. We need make no change in the argument. We shall have certain \emph{irregular} parallelepipeds, that is, ones that extend partly outside the volume $\mathrm{V}$, just as we had irregular rectangles before. The sum of the volumes of these irregular parallelepipeds tends to zero. To see this, we could extend the first proof we gave (Chap.~IV, \S~6) to the present case,
\Folio{129}%
but we would have to go into considerable detail. The second, on the other hand, carries over without further work. We shall suppose that the surface $\mathrm{S}$ lies in the volume bounded by two variable polyhedral surfaces, one outside $\mathrm{S}$ and the other inside it, such that we can always make the volume between them less than a quantity $\varepsilon$ given in advance. Under these conditions, from a certain stage on, all the irregular parallelepipeds lie between these two polyhedral surfaces, and so the sum of their volumes tends to zero. We shall denote the resulting limit by
\[
\tag{1}
\iiint f(x,y,z)\,dx\,dy\,dz,
\]
and say that this triple integral is taken over the volume $\mathrm{V}$.

When we pass to $n$ dimensions, we lose the geometric picture, but we can still make the extension. In a \emph{manifold} of $n$ dimensions we consider the continuous set of values of the $n$ quantities $x_1$, $x_2$, $\ldots$, $x_n$ that satisfy one or more inequalities of the form
\[
\tag{2}
\varphi(x_1,x_2,\ldots,x_n)>0,
\]
and we suppose that the values of the $x$'s satisfying these inequalities remain less in absolute value than some fixed number. An example would be the manifold defined by the single inequality
\[
x_1^2+x_2^2+\ldots+x_n^2<\mathrm{R}^2.
\]

Now take a sequence of increasing values of $x_1$, then of $x_2$, $\ldots$ and of $x_n$. We form the multiple sum
\[
\sum\sum\cdots\sum f(x_1,x_2,\ldots,x_n)\,\Delta x_1\,\Delta x_2\ldots\Delta x_n,
\]
where $\Delta x_1$ denotes the positive increment of $x_1$ as we pass from the value denoted in general by $x_1$ to the next, and likewise for $\Delta x_2$, $\ldots$, $\Delta x_n$. We take this sum over the values of $x_1,x_2,\ldots,x_n$ under consideration that satisfy the inequalities (2). It has a limit which we denote by
\[
\int\!\int\cdots\int f(x_1,x_2,\ldots,x_n)\,dx_1\,dx_2\ldots dx_n:
\]
\Folio{130}%
this is a multiple integral of order $n$, taken over the \emph{continuum} defined by the inequalities (2).

\Para{2.} For simplicity, let us go back to triple integrals. We can reduce the evaluation of the integral (1) to that of single integrals. Summing first with $x$ and $y$ held fixed and letting only the $dz$ tend to zero, we shall write the integral in the form
\[
\iint dx\,dy\int f(x,y,z)\,dz.
\]

A line parallel to the $z$-axis corresponding to a pair of values $(x,y)$ will meet the surface in an even number of points. This number may vary. Suppose there are four points, and let $z_1$, $z_2$, $z_3$, $z_4$ be the corresponding values of $z$ $(z_1<z_2<z_3<z_4)$, which are in general functions of $x$ and $y$.

We shall have to take the integral
\[
\int f(x,y,z)\,dz,
\]
between $z_1$ and $z_2$, then between $z_3$ and $z_4$, since these are precisely the values of $z$ for which we shall be inside the volume. Put
\[
\int_{z_1}^{z_2} f(x,y,z)\,dz+\int_{z_3}^{z_4} f(x,y,z)\,dz=\Phi(x,y).
\]

We still have to carry out the double summation
\[
\iint\Phi(x,y)\,dx\,dy,
\]
over the area in the $(x,y)$-plane bounded by the apparent contour of the surface on that plane.

\Para{3.} To change the variables of summation in a triple integral, we follow the same principles as for double integrals. We assume that the three equations
\[
\begin{aligned}
x&=f(u,v,w),\\
y&=\varphi(u,v,w),\\
z&=\psi(u,v,w)
\end{aligned}
\]
\Folio{131}%
set up a one-to-one correspondence between a volume $\mathrm{V}$ referred to the axes $(x,y,z)$ and a volume $\mathrm{U}$ referred to a set of axes $(u,v,w)$. Under these conditions the functional determinant
\[
\mathrm{D}=
\begin{vmatrix}
\dfrac{\partial f}{\partial u}&\dfrac{\partial f}{\partial v}&\dfrac{\partial f}{\partial w}\\\noalign{\vskip 5pt}
\dfrac{\partial\varphi}{\partial u}&\dfrac{\partial\varphi}{\partial v}&\dfrac{\partial\varphi}{\partial w}\\\noalign{\vskip 5pt}
\dfrac{\partial\psi}{\partial u}&\dfrac{\partial\psi}{\partial v}&\dfrac{\partial\psi}{\partial w}
\end{vmatrix}
\]
differs from zero at every point of the volume $\mathrm{U}$.

To make the change of variable, we shall write the integral in the form
\[
\int dz\iint\mathrm{F}(x,y,z)\,dx\,dy,
\]
and, keeping $z$ constant, replace the variables $x$ and $y$ by $u$ and $v$.

To do this, we shall calculate the functional determinant of $x$ and $y$ with respect to $u$ and $v$, treating $w$ as a function of these variables satisfying the relation
\[
z=\psi(u,v,w),
\]
where for the moment $z$ is constant. Replacing the element $dx\,dy$ by the element $\dfrac{\mathrm{D}}{\dfrac{\partial\psi}{\partial w}}\,du\,dv$, we then have the integral
\[
\iiint\mathrm{F}(x,y,z)\,\frac{\mathrm{D}}{\dfrac{\partial\psi}{\partial w}}\,dz\,du\,dv.
\]

Next, keeping $u$ and $v$ constant, we replace $dz$ by $\dfrac{\partial\psi}{\partial w}\,dw$ and get the integral
\[
\iiint\mathrm{F}(x,y,z)\,\mathrm{D}\,du\,dv\,dw.
\]

We have taken no account of signs. Since the product $dx\,dy\,dz$ in the given integral is positive, if we also take $du\,dv\,dw$ to be positive, we must replace
\[
dx\,dy\,dz\qquad\text{by}\qquad\varepsilon\,\mathrm{D}\,du\,dv\,dw,
\]
\Folio{132}%
where $\varepsilon$ is $\pm1$ according as $\mathrm{D}$ is positive or negative. Finally we have
\[
\iiint\mathrm{F}(x,y,z)\,dx\,dy\,dz=\iiint\mathrm{F}(f,\varphi,\psi)\,\varepsilon\,\mathrm{D}\,du\,dv\,dw,
\]
where the second integral is taken over the volume $\mathrm{U}$.

\Para{4.} Let us pause over the case in which $\mathrm{F}=1$. The integral
\[
\tag*{(3}
\iiint dx\,dy\,dz
\]
taken over $\mathrm{V}$ will be, by definition, the volume enclosed by the surface bounding $\mathrm{V}$. We can reduce it to the double integral
\[
\iint(z_2-z_1)\,dx\,dy,
\]
if we confine ourselves to the case in which a line parallel to the $z$-axis meets the bounding surface in two points whose $z$ coordinates are $z_1$ and $z_2$ $(z_1<z_2)$.

The integral (3) is independent of the system of rectangular coordinate axes to which the surface is referred. Indeed, if we change the axes, the new coordinates $x'$, $y'$, $z'$ are linear functions of the old ones, and the functional determinant is equal to $\pm1$. Thus, by the rule for changing variables, we have
\[
\iiint dx\,dy\,dz=\iiint dx'\,dy'\,dz'.
\]

We shall often have to replace the rectangular coordinates by the polar coordinates $\rho$, $\theta$, $\psi$. The formulas are
\[
x=\rho\sin\theta\cos\psi,\qquad y=\rho\sin\theta\sin\psi,\qquad z=\rho\cos\theta,
\]
and hence
\[
dx\,dy\,dz=\rho^2\sin\theta\,d\rho\,d\theta\,d\psi.
\]

Suppose, for example, we wish to find the volume $\mathrm{V}$ of a sphere of radius $\mathrm{R}$. We shall have
\[
\mathrm{V}=\int_0^{\mathrm{R}}\int_0^\pi\int_0^{2\pi}\rho^2\sin\theta\,d\rho\,d\theta\,d\psi=\frac{4}{3}\pi\mathrm{R}^3.
\]

\Unit{5.II}
\Folio{133}%
\begin{headc}
\textbf{II. --- Case in which the function becomes infinite or indeterminate.}
\end{headc}

\Para{5.} So far, in dealing with double as well as multiple integrals, we have always made the essential assumption that the function under the integral sign remains finite and determinate throughout the region of integration. Let us take a double integral first and suppose that the function $f(x,y)$ becomes infinite or indeterminate at a point $(a,b)$ inside the region of integration $\mathrm{D}$. In what cases should we assign a meaning to the integral
\[
\iint f(x,y)\,dx\,dy?
\]

Around the point $(a,b)$ let us draw a small closed curve $\gamma$ and take the preceding integral over the part of the domain $\mathrm{D}$ outside this curve. If this integral always tends to the same limit as the curve $\gamma$ shrinks to zero, drawing indefinitely close to the point $(a,b)$ \emph{according to any law whatever}, we shall say that the integral has a meaning and represents precisely this limit. The point $(a,b)$ may also lie on the perimeter of $\mathrm{D}$. In that case we shall take an arc $\gamma$ around this point and inside the domain.

Suppose, for example, we wish to evaluate the double integral
\[
\int_0^a\int_0^{a'}\frac{\partial^2\mathrm{V}}{\partial x\,\partial y}\,dx\,dy
\qquad(a>0,\quad a'>0),
\]
where $\mathrm{V}(x,y)$ is a function which I shall suppose at first to be continuous in the rectangle of integration and on its perimeter. We can evaluate the integral at once and get
\[
\mathrm{V}(a,a')+\mathrm{V}(0,0)-\mathrm{V}(0,a')-\mathrm{V}(a,0).
\]

Now suppose that $\mathrm{V}(x,y)$ is infinite or indeterminate for $x=0$, $y=0$. From the rectangle $(a,a')$ we shall cut off a small rectangle whose sides along the axes are $\varepsilon$ and $\varepsilon'$, respectively.

The integral
\[
\iint\frac{\partial^2\mathrm{V}}{\partial x\,\partial y}\,dx\,dy,
\]
\Folio{134}%
taken over the original rectangle with this small rectangle removed will be, as an immediate calculation shows,
\[
\mathrm{V}(a,a')-\mathrm{V}(a,0)-\mathrm{V}(0,a')+\mathrm{V}(\varepsilon,0)+\mathrm{V}(0,\varepsilon')-\mathrm{V}(\varepsilon,\varepsilon').
\]

Now as $\varepsilon$ and $\varepsilon'$ tend to zero, the expression
\[
\mathrm{V}(\varepsilon,0)+\mathrm{V}(0,\varepsilon')-\mathrm{V}(\varepsilon,\varepsilon')
\]
may either be infinite or have a limit that varies with the limit of the ratio $\dfrac{\varepsilon'}{\varepsilon}$.

A very simple example will show us this. Put
\[
\mathrm{V}=\arctang\frac{y}{x};
\]
we shall have the double integral
\[
\tag{4}
\iint\frac{(y^2-x^2)}{(x^2+y^2)^2}\,dx\,dy;
\]
and its value over the rectangle $(a,a')$ with the rectangle $(\varepsilon,\varepsilon')$ removed will be, if we take the values of $\arctang$ between $0$ and $\dfrac{\pi}{2}$,
\[
\arctang\frac{a'}{a}-\arctang\frac{\varepsilon'}{\varepsilon},
\]
which depends on the limit of $\dfrac{\varepsilon'}{\varepsilon}$. We must therefore conclude that the integral (4) taken over the rectangle $(a,a')$ has no meaning whatever.

\Para{6.} We should compare what we have just said with the observation we made in evaluating double integrals, that we can carry out the integrations in any order we please. This result depends essentially on the function under the integral sign remaining finite and well defined. Take, for instance, \emph{without any precautions}, the integral
\[
\int_0^a\int_0^{a'}\frac{(y^2-x^2)\,dx\,dy}{(x^2+y^2)^2}.
\]

We can evaluate it by summing first with respect to $y$ and then with respect to $x$. In our previous calculation this amounts to setting
\Folio{135}%
$\varepsilon'=a'$ and then letting $\varepsilon$ tend to zero. The integral calculated in this way will therefore be equal to
\[
\arctang\frac{a'}{a}-\frac{\pi}{2}.
\]

Let us instead sum first with respect to $x$ and then with respect to $y$. This amounts to setting $\varepsilon=a$ and letting $\varepsilon'$ tend to zero, which gives us
\[
\arctang\frac{a'}{a}.
\]

The two values we have found are unequal.

\Para{7.} Clearly, we can reason in much the same way for triple integrals.

If, for instance, the function becomes infinite at a point, we shall have to isolate that point by enclosing it in a small volume and then study the limit of the integral as this volume tends to zero. Take, for example, the integral
\[
\iiint\frac{dx\,dy\,dz}{\sqrt{x^2+y^2+z^2}},
\]
over a volume $\mathrm{V}$ containing the origin in its interior. Should we assign a meaning to this integral? Polar coordinates let us answer at once. The integral becomes
\[
\iiint\rho\sin\theta\,d\rho\,d\theta\,d\psi
\]
and all difficulty has vanished. The integral will have a meaning.

The circumstances may also be a little different. The function under the integral sign might become infinite or indeterminate not only at isolated points but along certain lines or surfaces. We shall always isolate the singularities, either by a sort of tube surrounding the singular line or by two surfaces infinitely close to the singular surface.

\Unit{5.III}
\Folio{136}%
\begin{headc}
\textbf{III. --- Some formulas relating to triple integrals.}
\end{headc}

\Para{8.} Let $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$ be three functions of $x,y,z$, continuous together with their partial derivatives. I consider the triple integral, taken over a volume $\mathrm{V}$ bounded by the surface $\mathrm{S}$,
\[
\iiint\left(\frac{\partial\mathrm{A}}{\partial x}+\frac{\partial\mathrm{B}}{\partial y}+\frac{\partial\mathrm{C}}{\partial z}\right)dx\,dy\,dz;
\]
we want to show that we can replace it by a surface integral.

To see this, take the first term
\[
\iiint\frac{\partial\mathrm{A}}{\partial x}\,dx\,dy\,dz
=\iint dy\,dz\int\frac{\partial\mathrm{A}}{\partial x}\,dx.
\]

For simplicity, suppose that a line parallel to the $x$-axis meets the surface in just two points. Let $x_1$ and $x_2$ $(x_1<x_2)$ be the abscissas of these points for given values of $y$ and $z$. We shall call them point \emph{one} and point \emph{two}. The triple integral will be equal to the double integral
\[
\tag{5}
\iint[\mathrm{A}(x_2,y,z)-\mathrm{A}(x_1,y,z)]\,dy\,dz,
\]
taken over the apparent contour of the surface on the $yz$-plane. On the other hand, consider the surface integral
\[
\iint\mathrm{A}(x,y,z)\,dy\,dz,
\]
taken on the outer side of the surface $\mathrm{S}$. This surface integral is simply the integral (5), for at point \emph{one} the outward normal to the surface makes an obtuse angle with the $x$-axis, while at point \emph{two} it makes an acute angle. In the same way we shall have
\[
\begin{aligned}
\iiint\frac{\partial\mathrm{B}}{\partial y}\,dx\,dy\,dz&=\iint\mathrm{B}\,dx\,dz,\\
\iiint\frac{\partial\mathrm{C}}{\partial z}\,dx\,dy\,dz&=\iint\mathrm{C}\,dy\,dx,
\end{aligned}
\]
where the integrals on the right are again surface integrals
\Folio{137}%
taken over the outer side of the surface $\mathrm{S}$. \emph{This gives us the important and entirely general formula we wanted}
\[
\tag{6}
\left\{
\begin{aligned}
&\iiint\left(\frac{\partial\mathrm{A}}{\partial x}+\frac{\partial\mathrm{B}}{\partial y}+\frac{\partial\mathrm{C}}{\partial z}\right)dx\,dy\,dz\\
&\qquad=\iint(\mathrm{A}\,dy\,dz+\mathrm{B}\,dz\,dx+\mathrm{C}\,dx\,dy).
\end{aligned}
\right.
\]

\Para{9.} The preceding formula gives us a very simple solution to the following problem, which we have already treated. \emph{Under what condition does a surface integral depend only on the contour bounding the surface over which we integrate?} We have seen that this amounts to finding the condition for the integral
\[
\iint\mathrm{A}\,dy\,dz+\mathrm{B}\,dz\,dx+\mathrm{C}\,dx\,dy,
\]
to vanish when taken over any closed surface. Thus, by formula (6), we have
\[
\iiint\left(\frac{\partial\mathrm{A}}{\partial x}+\frac{\partial\mathrm{B}}{\partial y}+\frac{\partial\mathrm{C}}{\partial z}\right)dx\,dy\,dz=0,
\]
for an arbitrary volume. This requires that
\[
\frac{\partial\mathrm{A}}{\partial x}+\frac{\partial\mathrm{B}}{\partial y}+\frac{\partial\mathrm{C}}{\partial z}=0.
\]

We get another application of formula (6) by putting
\[
\mathrm{A}=x,\qquad\mathrm{B}=y,\qquad\mathrm{C}=z,
\]
which gives
\[
\iiint dx\,dy\,dz=\frac{1}{3}\iint x\,dy\,dz+y\,dz\,dx+z\,dx\,dy.
\]

We can therefore express the volume bounded by a closed surface as a double integral over that surface, and we should compare this result with the expression for a plane area in terms of a curvilinear integral.

\Para{10.} Formula (6) will lead us to a famous relation,
\Folio{138}%
known as Green's theorem. Consider the integral
\[
\mathrm{I}=\iiint\left(
\frac{\partial\mathrm{U}}{\partial x}\frac{\partial\mathrm{V}}{\partial x}
+\frac{\partial\mathrm{U}}{\partial y}\frac{\partial\mathrm{V}}{\partial y}
+\frac{\partial\mathrm{U}}{\partial z}\frac{\partial\mathrm{V}}{\partial z}
\right)dx\,dy\,dz,
\]
where $\mathrm{U}$ and $\mathrm{V}$ are two functions continuous in a volume bounded by a closed surface $\mathrm{S}$. From the identity
\[
\frac{\partial\mathrm{U}}{\partial x}\frac{\partial\mathrm{V}}{\partial x}
=\frac{\partial}{\partial x}\left(\mathrm{U}\frac{\partial\mathrm{V}}{\partial x}\right)
-\mathrm{U}\frac{\partial^2\mathrm{V}}{\partial x^2},
\]
and the analogous identities we get by replacing $x$ in turn by $y$ and $z$, we deduce, if we put $\Delta\mathrm{V}=\dfrac{\partial^2\mathrm{V}}{\partial x^2}+\dfrac{\partial^2\mathrm{V}}{\partial y^2}+\dfrac{\partial^2\mathrm{V}}{\partial z^2}$,
\[
\begin{aligned}
\mathrm{I}={}&\iiint\left[
\frac{\partial}{\partial x}\left(\mathrm{U}\frac{\partial\mathrm{V}}{\partial x}\right)
+\frac{\partial}{\partial y}\left(\mathrm{U}\frac{\partial\mathrm{V}}{\partial y}\right)
+\frac{\partial}{\partial z}\left(\mathrm{U}\frac{\partial\mathrm{V}}{\partial z}\right)
\right]dx\,dy\,dz\\
&-\iiint\mathrm{U}\Delta\mathrm{V}\,dx\,dy\,dz.
\end{aligned}
\]

Formula (6) allows us to replace the first of these integrals by the surface integral
\[
\iint\mathrm{U}\left(
\frac{\partial\mathrm{V}}{\partial x}\cos\alpha+
\frac{\partial\mathrm{V}}{\partial y}\cos\beta+
\frac{\partial\mathrm{V}}{\partial z}\cos\gamma
\right)d\sigma,
\]
if we introduce the angles $\alpha$, $\beta$, $\gamma$ that the direction of the outward normal to the surface makes with the coordinate axes. We shall therefore have
\[
\mathrm{I}=\iint\mathrm{U}\left(
\frac{\partial\mathrm{V}}{\partial x}\cos\alpha+
\frac{\partial\mathrm{V}}{\partial y}\cos\beta+
\frac{\partial\mathrm{V}}{\partial z}\cos\gamma
\right)d\sigma-\iiint\mathrm{U}\Delta\mathrm{V}\,dx\,dy\,dz.
\]

We can write the quantity in brackets in the double integral more compactly by introducing the derivative in the direction of the normal. In general, we shall define the derivative of a function $\mathrm{V}$ at a point $\mathrm{A}(x,y,z)$ in the direction $\mathrm{A}n$ drawn through the point $\mathrm{A}$ as follows. As we pass from the point $\mathrm{A}$ to an infinitely near point $\mathrm{A}'$ in the direction $\mathrm{A}n$, we take the ratio of the increment of the function to the positive distance $\mathrm{AA}'=dn$. The limit of this ratio is the derivative. We denote it by $\dfrac{d\mathrm{V}}{dn}$. Let $\alpha$, $\beta$, $\gamma$ be the direction cosines of the ray $\mathrm{A}n$. Clearly, we have
\[
\frac{d\mathrm{V}}{dn}
=\frac{\partial\mathrm{V}}{\partial x}\frac{dx}{dn}
+\frac{\partial\mathrm{V}}{\partial y}\frac{dy}{dn}
+\frac{\partial\mathrm{V}}{\partial z}\frac{dz}{dn}
=\frac{\partial\mathrm{V}}{\partial x}\cos\alpha
+\frac{\partial\mathrm{V}}{\partial y}\cos\beta
+\frac{\partial\mathrm{V}}{\partial z}\cos\gamma.
\]

\Folio{139}%
At each point of the surface $\mathrm{S}$ let us introduce the derivative of $\mathrm{V}$ along the outward normal to the volume bounded by $\mathrm{S}$. The value of $\mathrm{I}$ becomes
\[
\mathrm{I}=\iint\mathrm{U}\frac{d\mathrm{V}}{dn}\,d\sigma-\iiint\mathrm{U}\Delta\mathrm{V}\,dx\,dy\,dz,
\]
a formula of interest in itself, but above all because, by interchanging $\mathrm{U}$ and $\mathrm{V}$ and subtracting, it gives us at once the relation
\[
\iint\left(\mathrm{U}\frac{d\mathrm{V}}{dn}-\mathrm{V}\frac{d\mathrm{U}}{dn}\right)d\sigma
-\iiint(\mathrm{U}\Delta\mathrm{V}-\mathrm{V}\Delta\mathrm{U})\,dx\,dy\,dz=0.
\]

If we wish to introduce the derivatives in the direction of the \emph{inward} normal to the surface, we need only change the sign of the first term, and we shall have the final formula, known as \emph{Green's formula},
\[
\iint\left(\mathrm{U}\frac{d\mathrm{V}}{dn}-\mathrm{V}\frac{d\mathrm{U}}{dn}\right)d\sigma
+\iiint(\mathrm{U}\Delta\mathrm{V}-\mathrm{V}\Delta\mathrm{U})\,dx\,dy\,dz=0.
\]

This formula is general. It holds no matter how many surfaces bound the volume. In applying it, we need only be careful always to take the derivatives $\dfrac{d\mathrm{U}}{dn}$, $\dfrac{d\mathrm{V}}{dn}$ in the direction of the normal \emph{pointing into the volume we are studying}. If, for instance, we consider the space between two concentric spheres, the double integral in Green's formula will be the sum of two integrals. For the outer sphere we must take the derivatives in the direction of the inward normal to the sphere, which is also the inward normal to the volume we are studying. For the inner sphere, on the other hand, we must take the derivatives in the direction of the outward normal to that sphere, which is the direction of the inward normal to the volume between the two spheres.

\ornament

\clearpage
\Unit{c6}
\Folio{141}%
\PartHead{PART TWO.}{LAPLACE'S EQUATION AND ITS APPLICATIONS.\\EXPANSIONS IN SERIES.}
\ChapHead{CHAPTER VI.}{LAPLACE'S EQUATION.}

\Unit{6.I}
\begin{headc}\textbf{I. --- Fundamental formula. Statement of Dirichlet's principle.}\end{headc}

\Para{1.} The following equation
\[
\frac{\partial^2 \mathrm{U}}{\partial x^2}+\frac{\partial^2 \mathrm{U}}{\partial y^2}+\frac{\partial^2 \mathrm{U}}{\partial z^2}=0,
\]
which we may call \emph{Laplace's equation}, plays a very important part in several theories, and we shall meet it in this very Book when we study the theory of attraction. As an application of the general transformations we have made on multiple integrals, we shall study the main properties of functions that satisfy this equation.

Green's theorem gives us a first relation at once.

Let $\mathrm{U}$ and $\mathrm{V}$ be two functions continuous, together with their partial derivatives of the first two orders, in a volume bounded by one or more surfaces. If
\Folio{142}%
$\mathrm{U}$ and $\mathrm{V}$ satisfy Laplace's equation, Green's formula gives us at once
\[
\tag{1}\iint\left(\mathrm{U}\frac{d\mathrm{V}}{dn}-\mathrm{V}\frac{d\mathrm{U}}{dn}\right)d\sigma=0,
\]
and if several surfaces bound the volume in question, this integral may be a sum of integrals taken as we explained above.

Before drawing a fundamental conclusion from this formula, let us make a few remarks.

First, if we put $\mathrm{U}=1$ in the preceding formula, we shall have
\[
\tag{2}\iint\frac{d\mathrm{V}}{dn}\,d\sigma=0.
\]

Thus, if a continuous function $\mathrm{V}$ satisfies the equation $\Delta \mathrm{V}=0$, the integral (2) vanishes over any closed surface.

Second, a particular solution of Laplace's equation is given by
\[
\mathrm{U}=\frac{1}{r},\qquad r=\sqrt{(x-a)^2+(y-b)^2+(z-c)^2},
\]
where $a,b,c$ are three arbitrary constants. We can verify this at once.

Finally, let $\mathrm{P}$ denote in general the point with coordinates $x,y,z$, $\mathrm{A}$ the point $(a,b,c)$, and $\mathrm{P}n$ a straight line through the point $\mathrm{P}$. Let us find the derivative of $\frac{1}{r}$ in this direction. We shall have
\[
\frac{d\left(\frac{1}{r}\right)}{dn}=-\frac{1}{r^2}\frac{dr}{dn};
\]
now
\[
r^2=(x-a)^2+(y-b)^2+(z-c)^2;
\]
hence
\[
r\frac{dr}{dn}=(x-a)\frac{dx}{dn}+(y-b)\frac{dy}{dn}+(z-c)\frac{dz}{dn},
\]
from which we conclude that
\[
\frac{dr}{dn}=-\cos(r,n),
\]
\Folio{143}%
where $(r,n)$ denotes the angle the direction $\overline{\mathrm{PA}}$ makes with the direction $\overline{\mathrm{P}n}$. We thus have
\[
\frac{d\left(\frac{1}{r}\right)}{dn}=\frac{\cos(r,n)}{r^2}.
\]

\Para{2.} With these remarks, let $\mathrm{V}$ be any solution of the equation $\Delta \mathrm{V}=0$, continuous in a volume bounded by one or more surfaces $\mathrm{S}$. Consider the function
\[
\mathrm{U}=\frac{1}{r},
\]
where the point $\mathrm{A}(a,b,c)$ lies inside the volume.

We cannot apply formula (1) to the two functions $\frac{1}{r}$ and $\mathrm{V}$, since the first is discontinuous in the volume we are studying. But let us draw a sphere about $\mathrm{A}$ and consider the part of the original volume outside this sphere $\Sigma$. We can then apply formula (1), which will read
\[
\iint\limits_{\mathrm{S}}\left(\frac{1}{r}\frac{d\mathrm{V}}{dn}-\mathrm{V}\frac{d\frac{1}{r}}{dn}\right)d\sigma+\iint\limits_\Sigma\left(\frac{1}{r}\frac{d\mathrm{V}}{dn}-\mathrm{V}\frac{d\frac{1}{r}}{dn}\right)d\sigma=0.
\]

The first integral extends over the surfaces $\mathrm{S}$ bounding the volume, the second over the sphere $\Sigma$. The derivatives in the latter are taken in the direction of the outward normal to the sphere. If we take them along the inward normal to the sphere, we must change the sign of the integral and write
\[
\tag{3}\iint\limits_\Sigma\left(\frac{1}{r}\frac{d\mathrm{V}}{dn}-\mathrm{V}\frac{d\frac{1}{r}}{dn}\right)d\sigma=\iint\limits_{\mathrm{S}}\left(\frac{1}{r}\frac{d\mathrm{V}}{dn}-\mathrm{V}\frac{d\frac{1}{r}}{dn}\right)d\sigma.
\]

The first integral must be independent of the radius of the sphere $\Sigma$. It has a very simple value, which we shall calculate. To begin with, since $r$ is constant on $\Sigma$, the first term of this integral is equal to
\[
\frac{1}{r}\iint\limits_\Sigma\frac{d\mathrm{V}}{dn}\,d\sigma,
\]
and so vanishes, by what we said in \S~1.

\Folio{144}%
The left-hand side of (3) thus reduces to
\[
\tag{4}-\iint\limits_\Sigma \mathrm{V}\frac{d\frac{1}{r}}{dn}\,d\sigma=-\frac{1}{r^2}\iint\limits_\Sigma \mathrm{V}\cos(r,n)\,d\sigma=-\frac{1}{r^2}\iint\limits_\Sigma \mathrm{V}\,d\sigma,
\]
since on the sphere $\cos(r,n)=1$.

Now on the sphere $\Sigma$ of radius $r$, let $\mathrm{M}$ and $m$ be the maximum and minimum of the function. The double integral
\[
\iint \mathrm{V}\,d\sigma
\]
will lie between $\mathrm{M}.4\pi r^2$ and $m.4\pi r^2$. The integral (4) will therefore lie between
\[
-4\pi \mathrm{M}\quad\text{and}\quad-4\pi m.
\]

But the radius $r$ is arbitrary and can tend to zero. Thus $\mathrm{M}$ and $m$ differ as little as we please from $\mathrm{V}(a,b,c)$, and the expression (4), which in any case is independent of the radius of the sphere $\Sigma$, has the value
\[
-4\pi \mathrm{V}(a,b,c),
\]
\emph{which leads us to the fundamental formula}
\[
\tag{5}\mathrm{V}(a,b,c)=\frac{1}{4\pi}\iint\limits_{\mathrm{S}}\left(\mathrm{V}\frac{d\frac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{V}}{dn}\right)d\sigma,
\]
giving the value of $\mathrm{V}$ at any point $(a,b,c)$ inside the volume in terms of the values of $\mathrm{V}$ and $\frac{d\mathrm{V}}{dn}$ on the surface.

We can give a similar formula for the case in which the function $\mathrm{V}$ satisfies Laplace's equation outside the surface $\mathrm{S}$. Here, however, we must make an assumption about how $\mathrm{V}$ and its first derivatives behave at infinity. We shall suppose that for $(x,y,z)$ very large we have
\[
|\mathrm{V}|<\frac{\mathrm{M}}{\mathrm{R}},\qquad\left|\frac{\partial \mathrm{V}}{\partial x}\right|,\quad\left|\frac{\partial \mathrm{V}}{\partial y}\right|\quad\text{and}\quad\left|\frac{\partial \mathrm{V}}{\partial z}\right|<\frac{\mathrm{M}}{\mathrm{R}^2}\qquad(x^2+y^2+z^2=\mathrm{R}^2),
\]
where $\mathrm{M}$ denotes a fixed number.

\Folio{145}%
This being so, let us draw a sphere $\Sigma'$ about the origin with a very large radius $\mathrm{R}$. The point $\mathrm{A}$ will lie between the surface $\mathrm{S}$ and this sphere. We still consider the sphere $\Sigma$ of radius $r$ with center $\mathrm{A}$. Let us apply Green's formula to the space bounded by the surfaces $\mathrm{S}$, $\Sigma$ and $\Sigma'$. Letting $r$ tend to zero at once and reasoning as above, we shall have
\[
\mathrm{V}_{\mathrm{A}}=\frac{1}{4\pi}\iint\limits_{\mathrm{S}}\left(\mathrm{V}\frac{d\frac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{V}}{dn}\right)d\sigma+\frac{1}{4\pi}\iint\limits_{\Sigma'}\left(\mathrm{V}\frac{d\frac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{V}}{dn}\right)d\sigma.
\]

The second integral is zero. Indeed, if on the sphere $\Sigma'$ we use polar coordinates $\theta$ and $\psi$, we can write it as
\[
\int_0^\pi\int_0^{2\pi}\left[\mathrm{V}\frac{\cos(r,n)}{r^2}-\frac{1}{r}\frac{d\mathrm{V}}{dn}\right]\mathrm{R}^2\sin\theta\,d\theta\,d\psi.
\]

Now $\frac{\mathrm{R}}{r}$ is very close to unity, $\mathrm{V}$ tends to zero, and $\frac{d\mathrm{V}}{dn}$ is less in absolute value than $\frac{3\mathrm{M}}{\mathrm{R}^2}$. Thus, as the radius $\mathrm{R}$ increases indefinitely, the integral becomes smaller in absolute value than any given quantity. But its value is independent of $\mathrm{R}$. It is exactly zero. We thus have the formula
\[
\mathrm{V}_{\mathrm{A}}=\frac{1}{4\pi}\iint\limits_{\mathrm{S}}\left(\mathrm{V}\frac{d\frac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{V}}{dn}\right)d\sigma,
\]
where the derivatives are now taken along the \emph{outward} normal to the surface.

\Para{3.} Let us apply formula (5) to the very special case in which the surface $\mathrm{S}$ reduces to a sphere $\Sigma$ with center $(a,b,c)$ and radius $\mathrm{R}$. By the calculation we made above, the formula reduces to
\[
\mathrm{V}(a,b,c)=\frac{1}{4\pi \mathrm{R}^2}\iint\limits_\Sigma \mathrm{V}\,d\sigma.
\]

Following Gauss, we shall draw from it a theorem of the utmost importance.

\emph{A function $\mathrm{V}(x,y,z)$ continuous in the neighborhood of a
\Folio{146}%
point $(a,b,c)$ and satisfying the equation}
\[
\Delta \mathrm{V}=0
\]
\emph{can have neither a maximum nor a minimum at the point $(a,b,c)$.}

Suppose, indeed, that the function $\mathrm{V}$ has a maximum at this point. If we take $\mathrm{R}$ small enough, we shall have, for every point of the sphere $\Sigma$,
\[
\mathrm{V}(x,y,z)<\mathrm{V}(a,b,c),
\]
with equality excluded. Multiplying by $\frac{d\sigma}{4\pi \mathrm{R}^2}$ and integrating, we conclude that
\[
\frac{1}{4\pi \mathrm{R}^2}\iint \mathrm{V}\,d\sigma<\mathrm{V}(a,b,c),
\]
an absurd inequality, since the two sides are precisely equal.

In the same way we could prove that the function $\mathrm{V}(x,y,z)$ can have no minimum.

\Para{4.} The following theorem is an immediate consequence of the impossibility of a maximum or a minimum.

\emph{There cannot be two functions $\mathrm{V}$ that satisfy Laplace's equation, are continuous together with their partial derivatives of the first two orders inside a surface, and take the same values on that surface.}

For suppose there were two such functions. Their difference $\mathrm{W}$ would satisfy the equation
\[
\Delta \mathrm{W}=0
\]
and vanish on the surface. It would therefore have either a maximum or a minimum in the interior, which contradicts the theorem we have just proved. Thus $\mathrm{W}$ must vanish identically, that is, the two functions in question are identical.

We can prove in the same way that there cannot be two functions $\mathrm{V}$ continuous \emph{outside} a closed surface $\mathrm{S}$, tending to zero as the point $(x,y,z)$ goes off to infinity in any way whatever, and taking the same succession of values
\Folio{147}%
on the surface $\mathrm{S}$. Indeed, their difference, vanishing on the surface and at infinity, would have to attain a maximum or a minimum somewhere.

We see the problem the preceding theorem suggests.

Given a continuous succession of values on a closed surface $\mathrm{S}$, each associated with a point of the surface, there can be only one function continuous inside $\mathrm{S}$, satisfying Laplace's equation and taking the given values on the surface $\mathrm{S}$. \emph{Does this solution always exist, and how can we find it?}

This is a famous problem, often called \emph{Dirichlet's problem} or \emph{Dirichlet's principle}, and we shall now take it up. The fundamental formula (5) does not give us the solution, since under the integral sign we find $\mathrm{V}$ and also its derivative $\frac{d\mathrm{V}}{dn}$. We know for certain that the values of these two expressions on the surface depend on one another, but all we can do is conceive of this dependence. There is one case, however, in which a device allows us to eliminate the derivative $\frac{d\mathrm{V}}{dn}$. We shall examine it closely.

\Unit{6.II}
\begin{headc}\textbf{II. --- Dirichlet problem in the case of a sphere.}\end{headc}

\Para{5.} It is when the surface $\mathrm{S}$ reduces to a sphere that we shall be able to eliminate the derivative $\frac{d\mathrm{V}}{dn}$ from formula (5). To this end, let us recall an elementary property of the sphere. Let $\mathrm{A}$ be a point inside a sphere $\mathrm{S}$ of radius $\mathrm{R}$ and center $\mathrm{O}$. The conjugate point $\mathrm{A}_1$ will lie on the diameter $\overline{\mathrm{OA}}$, and we shall have
\[
\overline{\mathrm{OA}}.\overline{\mathrm{O}\mathrm{A}_1}=\mathrm{R}^2.
\]

The ratio of the distances from any point $\mathrm{M}$ of the sphere to the two points $\mathrm{A}$ and $\mathrm{A}_1$ is constant, and we have
\[
\frac{\mathrm{MA}}{\mathrm{M}\mathrm{A}_1}=\frac{\mathrm{OA}}{\mathrm{R}}.
\]

If $(a,b,c)$ and $(a_1,b_1,c_1)$ denote the coordinates of $\mathrm{A}$ and $\mathrm{A}_1$,
\Folio{148}%
I shall put
\[
\begin{aligned}r^2&=(x-a)^2+(y-b)^2+(z-c)^2,\\r_1^2&=(x-a_1)^2+(y-b_1)^2+(z-c_1)^2.\end{aligned}
\]

Formula (5) first gives us
\[
\mathrm{V}(a,b,c)=\frac{1}{4\pi}\iint\limits_{\mathrm{S}}\left(\mathrm{V}\frac{d\frac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{V}}{dn}\right)d\sigma.
\]

On the other hand, applying Green's formula to the functions $\mathrm{V}$ and $\frac{1}{r_1}$, both continuous inside $\mathrm{S}$ since the point $\mathrm{A}_1$ lies outside the sphere, we have
\[
0=\frac{1}{4\pi}\iint\limits_{\mathrm{S}}\left(\mathrm{V}\frac{d\frac{1}{r_1}}{dn}-\frac{1}{r_1}\frac{d\mathrm{V}}{dn}\right)d\sigma.
\]

Put $\overline{\mathrm{OA}}=l$ and $\overline{\mathrm{O}\mathrm{A}_1}=l_1$. We multiply the last equation by $\frac{\mathrm{R}}{l}$ and subtract it from the preceding one. Since $\frac{1}{r}=\frac{\mathrm{R}}{l}\frac{1}{r_1}$ on the sphere, this gives
\[
\mathrm{V}(a,b,c)=\frac{1}{4\pi}\iint \mathrm{V}\left(\frac{d\frac{1}{r}}{dn}-\frac{\mathrm{R}}{l}\frac{d\frac{1}{r_1}}{dn}\right)d\sigma.
\]

This device has thus allowed us to eliminate $\frac{d\mathrm{V}}{dn}$ and express $\mathrm{V}$ at any point inside the sphere in terms of its values on the surface.

Let us work out the preceding expression explicitly. The quantity in brackets under the integral sign can be written
\[
\frac{1}{r^2}\cos(r,n)-\frac{\mathrm{R}}{l}\frac{1}{r_1^2}\cos(r_1,n).
\]

Let
\[
\varphi=(r,n)=\widehat{\mathrm{OMA}},\qquad\varphi_1=(r_1,n)=\widehat{\mathrm{OM}\mathrm{A}_1}.
\]

Now in the two triangles $\mathrm{OMA}$ and $\mathrm{OM}\mathrm{A}_1$,
\[
\begin{aligned}l^2&=\mathrm{R}^2+r^2-2\mathrm{R}r\cos\varphi,\\l_1^2&=\mathrm{R}^2+r_1^2-2\mathrm{R}r_1\cos\varphi_1.\end{aligned}
\]

\Folio{149}%
We can at once form the combination
\[
\frac{\cos\varphi}{r^2}-\frac{\mathrm{R}}{l}\frac{\cos\varphi_1}{r_1^2}=\frac{\mathrm{R}^2-l^2}{\mathrm{R}r^3},
\]
if we remember that $ll_1=\mathrm{R}^2$ and $\frac{r}{r_1}=\frac{l}{\mathrm{R}}$.

The formula we found thus becomes
\[
\tag{6}\mathrm{V}(a,b,c)=\frac{1}{4\pi \mathrm{R}}\iint\frac{(\mathrm{R}^2-l^2)\mathrm{V}\,d\sigma}{r^3},
\]
or, if we bring out the angle $\gamma$ between $\overline{\mathrm{OA}}$ and $\overline{\mathrm{OM}}$,
\[
\tag{7}\mathrm{V}(a,b,c)=\frac{1}{4\pi \mathrm{R}}\iint\frac{(\mathrm{R}^2-l^2)\mathrm{V}\,d\sigma}{(\mathrm{R}^2-2l\mathrm{R}\cos\gamma+l^2)^{\frac{3}{2}}}.
\]

If we introduce the polar coordinates $(l,\theta_0,\psi_0)$ of the point $\mathrm{A}$ and $(\mathrm{R},\theta,\psi)$ of the point $(x,y,z)$, we shall have
\[
\cos\gamma=\cos\theta\cos\theta_0+\sin\theta\sin\theta_0\cos(\psi-\psi_0)
\]
and if we wish to take $\theta$ and $\psi$ as the variables of summation on the sphere, we shall put
\[
d\sigma=\mathrm{R}^2\sin\theta\,d\theta\,d\psi,
\]
with $\theta$ varying from $0$ to $\pi$ and $\psi$ from $0$ to $2\pi$.

\Para{6.} We must now take up the converse question.

Suppose the function $\mathrm{V}$ under the integral sign is a continuous function $\mathrm{V}(\theta,\psi)$ of the angles $\theta$ and $\psi$ that fix the position of a point on the sphere. Formulas (6) or (7) then represent a function of the coordinates $a,b,c$ of the point $\mathrm{A}$. Do they represent a function of $a,b,c$ that satisfies the equation
\[
\frac{\partial^2 \mathrm{V}}{\partial a^2}+\frac{\partial^2 \mathrm{V}}{\partial b^2}+\frac{\partial^2 \mathrm{V}}{\partial c^2}=0,
\]
and takes the value $\mathrm{V}(\theta,\psi)$ as the point $\mathrm{A}$ approaches the point of the sphere with polar coordinates $\theta$ and $\psi$?

They do, as we shall prove.

First, the function $\mathrm{V}(a,b,c)$ defined by formula (6)
\Folio{150}%
satisfies Laplace's equation. This follows at once from the fact that
\[
\frac{\mathrm{R}^2-l^2}{r^3},
\]
considered as a function of $a,b,c$, satisfies this equation. The calculation presents no difficulty if we keep in mind the three relations
\[
\begin{gathered}l^2=a^2+b^2+c^2,\qquad r^2=(a-x)^2+(b-y)^2+(c-z)^2,\\\mathrm{R}^2=x^2+y^2+z^2.\end{gathered}
\]

The second derivative of the preceding expression with respect to $a$ is equal to
\[
-\frac{3(\mathrm{R}^2-l^2)}{r^5}+\frac{15(\mathrm{R}^2-l^2)(a-x)^2}{r^7}-\frac{2}{r^3}+\frac{12a(a-x)}{r^5},
\]
and we have similar expressions for the other two partial derivatives. The sum of these three derivatives vanishes identically, for
\[
l^2+r^2-\mathrm{R}^2=2[a(a-x)+b(b-y)+c(c-z)].
\]

The proof of the second point is more delicate. We shall follow a line of argument similar to the one Mr.~Schwarz follows for Laplace's equation in two variables\footnote{\textsc{Schwarz}, \emph{Journal de Crelle}, vol.~74.}.

\Para{7.} Let us begin with a preliminary remark. If the given function $\mathrm{V}(\theta,\psi)$ reduces to a constant, unity, for example, there will certainly be a function $\mathrm{V}$ satisfying Laplace's equation and taking the value \emph{one} at every point of the sphere. It will be the function $\mathrm{V}(a,b,c)=1$. On the other hand, formula (7) must give this function. We conclude that
\[
\frac{1}{4\pi \mathrm{R}}\iint\frac{(\mathrm{R}^2-l^2)\,d\sigma}{(\mathrm{R}^2-2l\mathrm{R}\cos\gamma+l^2)^{\frac{3}{2}}}=1,
\]
whatever the point $(a,b,c)$ inside the sphere may be.

This being so, let $\mathrm{A}'$ be the point where the radius $\overline{\mathrm{OA}}$ meets the sphere.
\Folio{151}%
With $\mathrm{A}'$ as pole, I draw a small circle corresponding to the trigonometric arc $\delta$. This small circle divides the sphere into two caps $c$ and $\mathrm{C}$, one of which, $c$, contains the point $\mathrm{A}'$. Let us divide the integral (7) into two parts, one for the cap $c$ and the other for the cap $\mathrm{C}$. Since the function $\mathrm{V}(\theta,\psi)$ is continuous, given in advance a number $\varepsilon$ as small as we please, we can choose $\delta$ so small that the values of $\mathrm{V}(\theta,\psi)$ corresponding to any two points on the cap $c$ differ in absolute value by less than $\varepsilon$.

Now take a fixed point $\mathrm{P}$ on the sphere such that the arc $\mathrm{P}\mathrm{A}'$ is less than $\delta$. Denoting by $\mathrm{V}_{\mathrm{P}}$ the value of $\mathrm{V}(\theta,\psi)$ at the point $\mathrm{P}$, I write the integral (7) in the form
\[
\frac{\mathrm{V}_{\mathrm{P}}}{4\pi \mathrm{R}}\iint\frac{(\mathrm{R}^2-l^2)\,d\sigma}{(\mathrm{R}^2-2l\mathrm{R}\cos\gamma+l^2)^{\frac{3}{2}}}+\frac{1}{4\pi \mathrm{R}}\iint\frac{(\mathrm{R}^2-l^2)(\mathrm{V}-\mathrm{V}_{\mathrm{P}})\,d\sigma}{(\mathrm{R}^2-2l\mathrm{R}\cos\gamma+l^2)^{\frac{3}{2}}};
\]
by our earlier remark the first term reduces to $\mathrm{V}_{\mathrm{P}}$. We shall find an upper bound for the absolute value of the second.

Let us divide this second term into two parts, taking as the field of integration the cap $c$ for one and the cap $\mathrm{C}$ for the other. Since on the cap $c$ we have $|\mathrm{V}-\mathrm{V}_{\mathrm{P}}|<\varepsilon$, the first part is less in absolute value than the integral
\[
\frac{\varepsilon}{4\pi \mathrm{R}}\iint\frac{(\mathrm{R}^2-l^2)\,d\sigma}{(\mathrm{R}^2-2l\mathrm{R}\cos\gamma+l^2)^{\frac{3}{2}}}
\]
extended over $c$, and all the more so than this integral extended over the whole sphere. It is therefore less than $\varepsilon$ in absolute value.

Let us turn to the second part. When $\mathrm{M}$ is on the cap $\mathrm{C}$ we shall have
\[
\mathrm{R}^2-2l\mathrm{R}\cos\gamma+l^2>2l\mathrm{R}(1-\cos\delta),
\]
since $\cos\gamma<\cos\delta$. If we denote by $g$ the maximum of the absolute value of $\mathrm{V}(\theta,\psi)$, the absolute value of our second part will therefore be less than
\[
\frac{2g}{4\pi \mathrm{R}}\frac{\mathrm{R}^2-l^2}{[2l\mathrm{R}(1-\cos\delta)]^{\frac{3}{2}}}\iint d\sigma,
\]
\Folio{152}%
and consequently less than
\[
\frac{2g\mathrm{R}(\mathrm{R}^2-l^2)}{[2l\mathrm{R}(1-\cos\delta)]^{\frac{3}{2}}}.
\]

Now we can take $l$ close enough to $\mathrm{R}$ to make this term as close to zero as we please. It follows that as the point $\mathrm{A}$ inside the sphere approaches the point $\mathrm{P}$ in any way whatever, the function $\mathrm{V}(a,b,c)$ tends to $\mathrm{V}_{\mathrm{P}}$. Indeed, by what precedes we have
\[
|\mathrm{V}(a,b,c)-\mathrm{V}_{\mathrm{P}}|<\varepsilon+\frac{2g\mathrm{R}(\mathrm{R}^2-l^2)}{[2l\mathrm{R}(1-\cos\delta)]^{\frac{3}{2}}};
\]
where $\varepsilon$ is given in advance as small as we please and $l$ is very close to $\mathrm{R}$.

\emph{Dirichlet's problem is thus completely solved for the sphere. We may prescribe the function $\mathrm{V}$ arbitrarily on the surface, assuming only that it is a continuous function of the parameters $\theta$ and $\psi$.} Formula (7) gives the integral of Laplace's equation, continuous in the interior and taking the prescribed values on the surface.

\Para{8.} Before passing to a more general case, let us prove a theorem that we often have occasion to apply and that follows at once from formula (6).

\emph{If a function $\mathrm{V}(x,y,z)$ satisfying Laplace's equation is continuous for all finite values of $x$, $y$ and $z$, and if its absolute value, whatever the values of these variables, is less than a fixed number $\mathrm{M}$, the function must reduce to a constant.}

Let us draw a sphere with center at the origin and radius $\mathrm{R}$, and apply formula (6) to the origin $\mathrm{O}$ and the interior point $\mathrm{A}$. We have, with $\mathrm{V}_0$ and $\mathrm{V}_{\mathrm{A}}$ denoting the values of $\mathrm{V}$ at $\mathrm{O}$ and $\mathrm{A}$,
\[
\begin{aligned}\mathrm{V}_0&=\frac{1}{4\pi \mathrm{R}}\iint\frac{\mathrm{V}\,d\sigma}{\mathrm{R}},\\\mathrm{V}_{\mathrm{A}}&=\frac{1}{4\pi \mathrm{R}}\iint\frac{\mathrm{R}^2-l^2}{r^3}\mathrm{V}\,d\sigma,\end{aligned}
\]
\Folio{153}%
and hence
\[
\begin{aligned}\mathrm{V}_0-\mathrm{V}_{\mathrm{A}}&=\frac{1}{4\pi \mathrm{R}}\iint\left(\frac{1}{\mathrm{R}}-\frac{\mathrm{R}^2-l^2}{r^3}\right)\mathrm{V}\,d\sigma\\&=\frac{1}{4\pi}\int_0^\pi\int_0^{2\pi}\left[1-\frac{\mathrm{R}(\mathrm{R}^2-l^2)}{r^3}\right]\mathrm{V}\sin\theta\,d\theta\,d\psi.\end{aligned}
\]

Now suppose the radius $\mathrm{R}$ is very large. By hypothesis we always have $|\mathrm{V}|<\mathrm{M}$, but $\frac{\mathrm{R}}{r}$ will obviously be very close to unity for every point of the sphere, since the point $\mathrm{A}$ remains fixed. Thus the fraction
\[
\frac{\mathrm{R}(\mathrm{R}^2-l^2)}{r^3}
\]
will also be very close to unity. It follows that the absolute value of the difference $\mathrm{V}_0-\mathrm{V}_{\mathrm{A}}$ is smaller than any given quantity. But this difference is fixed, so it is exactly zero. We thus have
\[
\mathrm{V}_{\mathrm{A}}=\mathrm{V}_0.
\]

The function $\mathrm{V}$ has the same value at an arbitrary point $\mathrm{A}$ as at the origin. It is constant, as we set out to prove.

\Unit{6.III}
\begin{headc}\textbf{III. --- On a generalization of Gauss's integral.}\end{headc}

\Para{9.} In an earlier Chapter (Chap.~IV, \S~22) we considered Gauss's integral
\[
\tag{8}\iint\frac{\cos(r,n)}{r^2}\,d\sigma
\]
over a closed surface, where $r$ denotes the distance from a fixed point $\mathrm{A}$ to a point $\mathrm{M}$ of the variable element $d\sigma$ of the surface, and the angle $(r,n)$, which we shall now denote by $\varphi$, is the angle the direction $\overline{\mathrm{MA}}$ makes with the inward normal to the surface at the point $\mathrm{M}$. We proved that this integral is equal to $4\pi$ when the point $\mathrm{A}$ is inside the surface, and equal to zero when it is outside. In all that follows we shall suppose that the given surface $\mathrm{S}$ is convex, with a definite tangent plane at each point. This is the case in which we shall treat the general Dirichlet problem in the next Section.
\Folio{154}%
Then $\cos\varphi$ is always positive when the point is inside or on the surface.

Under these conditions we see at once what value the integral (8) will have at any point of the surface. It is equal to $2\pi$, since it represents the sum of the measures, on the sphere of radius \emph{one}, of the solid angles under which, from the point $\mathrm{A}$, we see the elements $d\sigma$ of the surface. Thus when the point is on the surface, this sum corresponds to a hemisphere, that is, to $2\pi$. Gauss's integral, considered as a function of the coordinates $(a,b,c)$ of the point $\mathrm{A}$, is therefore a discontinuous function of $(a,b,c)$ as $\mathrm{A}$ crosses the surface. It is equal to $4\pi$ when the point is inside, to $2\pi$ when it is on the surface, and to zero when it is outside.

Let us now consider, more generally, the integral
\[
\mathrm{V}(a,b,c)=\iint\frac{\mu\cos\varphi}{r^2}\,d\sigma,
\]
where $\mu$ denotes a continuous function of the parameters that fix the position of a point on the surface $\mathrm{S}$. This integral $\mathrm{V}$, considered as a function of $(a,b,c)$, is continuous, as are its partial derivatives, when the point $\mathrm{A}$ is inside or outside the surface. It will be discontinuous as the point crosses the surface. To study this discontinuity, I take a fixed point $s$ on the surface $\mathrm{S}$ and, denoting by $\mu_s$ the value of $\mu$ at this point, I form the difference
\[
\mathrm{W}(a,b,c)=\iint\frac{\mu\cos\varphi}{r^2}\,d\sigma-\mu_s\iint\frac{\cos\varphi}{r^2}\,d\sigma,
\]
which can also be written
\[
\iint\frac{(\mu-\mu_s)\cos\varphi}{r^2}\,d\sigma.
\]

Let us show that \emph{the function $\mathrm{W}$ is a continuous function of $(a,b,c)$ in the space near the point $s$.}

For this purpose, let us draw a sphere with center $s$ and radius $\rho$, cutting out a curve $\gamma$ on the surface. We can take $\rho$ so small that the difference $\mu-\mu_s$ is less in absolute value than $\varepsilon$ when the point of the surface at which we take the value
\Folio{155}%
of $\mu$ lies inside $\gamma$. Let us then divide the integral into two parts, one for the area inside $\gamma$ and the other for the area outside. The first integral will be less in absolute value than $4\pi\varepsilon$, whatever the position of $\mathrm{A}$ in space. As for the second integral, it is a continuous function of $(a,b,c)$, provided that when this point is near the surface its distance from $s$ remains less than $\rho$. We can therefore find a radius $\rho'<\rho$ such that, inside a sphere with center $s$ and radius $\rho'$, the values $\mathrm{W}$ takes at any two points differ by less than $\varepsilon$. This proves the continuity of the function in the neighborhood of $\mathrm{S}$.

Now that we have established this point, we must distinguish $1^\circ$ the value of $\mathrm{V}$ at the point $s$, which we shall denote by $\mathrm{V}_s$, then $2^\circ$ the limit of $\mathrm{V}(a,b,c)$ as $\mathrm{A}$ approaches $s$ from inside the surface, which we shall call $\mathrm{V}_{is}$, and $3^\circ$ the limit of $\mathrm{V}(a,b,c)$ as $\mathrm{A}$ approaches $s$ from outside the surface, which we shall denote by $\mathrm{V}_{es}$. The preceding theorem gives us at once two relations between $\mathrm{V}_s,\mathrm{V}_{is},\mathrm{V}_{es}$. Since the function $\mathrm{W}$ is continuous, we have the equation
\[
\mathrm{V}_{is}-4\pi\mu_s=\mathrm{V}_s-2\pi\mu_s,
\]
which says that the limit of the values of $\mathrm{W}(a,b,c)$ as $\mathrm{A}$ approaches $s$ from inside the surface equals its value at the point $s$. Similarly, we shall have
\[
\mathrm{V}_{es}=\mathrm{V}_s-2\pi\mu_s.
\]

Thus \emph{we have the two very important formulas}
\[
\mathrm{V}_{is}=\mathrm{V}_s+2\pi\mu_s,\qquad \mathrm{V}_{es}=\mathrm{V}_s-2\pi\mu_s.
\]

\Para{10.} Here is a remark we shall find very useful in a moment.

Let us divide the surface $\mathrm{S}$ into two parts $\alpha$ and $\beta$, and let $s$ and $s'$ be any two points of the surface. We shall denote in general by $\mathrm{I}_s^\gamma$ the integral
\[
\mathrm{I}_s^\gamma=\iint\limits_\gamma\frac{\cos\varphi}{r^2}\,d\sigma,
\]
taken for the point $s$ and extended over a portion $\gamma$ of the surface $\mathrm{S}$.

\Folio{156}%
Let us show that
\[
\tag{9}\frac{1}{4\pi}\left(\mathrm{I}_s^\alpha+\mathrm{I}_{s'}^\beta\right)
\]
lies between unity and $\lambda$, where $\lambda$ denotes a fixed positive number less than \emph{one}. Suppose first that $s$ and $s'$ have definite positions on the surface.

In the first place, the sum (9) is less than or at most equal to unity, for
\[
\mathrm{I}_s^\alpha\leqq 2\pi,\qquad \mathrm{I}_{s'}^\beta\leqq 2\pi.
\]

In the second place, to show that this sum exceeds a certain positive bound \emph{different} from zero, let us draw spheres with centers $s$ and $s'$ and a small radius $\rho$, cutting out on the surface two areas $\Sigma$ and $\Sigma'$ about $s$ and $s'$. Throughout the part of the area $\alpha$ outside $\Sigma$, the always positive quantity $\cos\varphi$ in the integral $\mathrm{I}_s^\alpha$ will remain greater than a number $m$, and the distance $r$ will be less than the length $\mathrm{D}$.

We shall therefore have
\[
\mathrm{I}_s^\alpha>\frac{m(\alpha-\Sigma)}{\mathrm{D}^2},
\]
where $\alpha$ denotes the area of the part $\alpha$, and $\Sigma$ the area of the portion $\Sigma$. In the same way
\[
\mathrm{I}_{s'}^\beta>\frac{m(\beta-\Sigma')}{\mathrm{D}^2},
\]
where $m$ and $\mathrm{D}$ denote the minima and maxima corresponding to $s'$ and $\beta$. We may of course take the same values for $m$ and $\mathrm{D}$ in both inequalities. Hence
\[
\mathrm{I}_s^\alpha+\mathrm{I}_{s'}^\beta>\frac{m(\mathrm{S}-\Sigma-\Sigma')}{\mathrm{D}^2}\qquad(\alpha+\beta=\mathrm{S}),
\]
where $\mathrm{S}$ denotes the total area of the surface. Thus the sum (9), which is less than or at most equal to unity, never falls below a certain bound.

As $s$ and $s'$ move over the surface, this lower bound certainly has a minimum. We denote it by $\lambda$, and it plainly lies between \emph{zero} and \emph{one}. There is therefore a number
\Folio{157}%
$\lambda$ $(\lambda<1)$ such that
\[
0<\lambda<\frac{1}{4\pi}\left(\mathrm{I}_s^\alpha+\mathrm{I}_{s'}^\beta\right)\leqq 1,
\]
\emph{whatever the positions of $s$ and $s'$ on the surface.}

\Para{11.} The preceding remark will allow us to study more closely the integral
\[
\mathrm{V}_s=\frac{1}{2\pi}\iint\frac{\mu\cos\varphi}{r^2}\,d\sigma,
\]
taken for a point $s$ of the surface $\mathrm{S}$.

Let $\mathrm{M}$ and $m$ denote the maximum and minimum of $\mu$, and let us divide the surface into two regions $\alpha$ and $\beta$ such that the value of the function $\mu$ lies between $\mathrm{M}$ and $\frac{\mathrm{M}+m}{2}$ in the first, and between $m$ and $\frac{\mathrm{M}+m}{2}$ in the second. These regions may consist of separate parts. We shall obviously have
\[
\begin{aligned}2\pi \mathrm{V}_s&\leqq \mathrm{M}\mathrm{I}_s^\alpha+\frac{\mathrm{M}+m}{2}\mathrm{I}_s^\beta,\\2\pi \mathrm{V}_s&\geqq\frac{\mathrm{M}+m}{2}\mathrm{I}_s^\alpha+m\mathrm{I}_s^\beta,\end{aligned}
\]
inequalities which, since $\mathrm{I}_s^\alpha+\mathrm{I}_s^\beta=2\pi$, we can also write
\[
\tag{10}\left\{\begin{aligned}\mathrm{V}_s&\leqq \mathrm{M}-\frac{\mathrm{M}-m}{4\pi}\mathrm{I}_s^\beta;\\\mathrm{V}_s&\geqq m+\frac{\mathrm{M}-m}{4\pi}\mathrm{I}_s^\alpha.\end{aligned}\right.
\]

Now take another point $s_1$ on the surface $\mathrm{S}$. Similarly we shall have
\[
\tag{11}\left\{\begin{aligned}\mathrm{V}_{s_1}&\leqq \mathrm{M}-\frac{\mathrm{M}-m}{4\pi}\mathrm{I}_{s_1}^\beta,\\\mathrm{V}_{s_1}&\geqq m+\frac{\mathrm{M}-m}{4\pi}\mathrm{I}_{s_1}^\alpha.\end{aligned}\right.
\]

Thus, subtracting the two sides of the second inequality (11) from the corresponding sides of the first inequality (10), we get
\[
\mathrm{V}_s-\mathrm{V}_{s_1}\leqq(\mathrm{M}-m)\left(1-\frac{\mathrm{I}_s^\beta+\mathrm{I}_{s_1}^\alpha}{4\pi}\right),
\]
\Folio{158}%
and hence, introducing the quantity $\lambda$ of the preceding paragraph,
\[
\mathrm{V}_s-\mathrm{V}_{s_1}\leqq(\mathrm{M}-m)(1-\lambda),
\]
or finally, putting $1-\lambda=\rho$, \emph{we have, whatever the positions of the points $s$ and $s_1$ on the surface,}
\[
\tag{12}\mathrm{V}_s-\mathrm{V}_{s_1}\leqq(\mathrm{M}-m)\rho,
\]
\emph{where $\rho$ denotes a fixed positive number less than unity.}

This important theorem is due to Mr.~Neumann\footnote{\textsc{K.~Neumann}, \emph{Untersuchungen über das logarithmische und Newton'sche Potential}. Leipzig, 1877.}, who made it the basis of his method of the arithmetic mean for the solution of Dirichlet's principle. We have confined ourselves to the case in which the convex surface has a tangent plane at every point. The eminent mathematician considers somewhat more general circumstances, which would take too long to examine here\footnote{On this subject the reader may also consult Mr.~Riquier's excellent thesis on the extension of Mr.~Neumann's method to hyperspace (Paris, Hermann, 1886).}.

Here is an immediate consequence of inequality (12). If $\mathrm{M}_1$ and $m_1$ denote the maximum and minimum of $\mathrm{V}_s$ on $\mathrm{S}$, we shall have
\[
\mathrm{M}_1-m_1\leqq(\mathrm{M}-m)\rho.
\]

\Unit{6.IV}
\begin{headc}\textbf{IV. --- Dirichlet principle for a convex surface.}\end{headc}

\Para{12.} We owe to Mr.~Neumann a remarkable method for solving Dirichlet's problem in the very broad case in which a straight line meets the surface in only two points and in which, to use his own expression, the surface is not \emph{doubly starred}, that is, its tangent planes do not all pass through one or the other of two fixed points (as those of a cube do).

Here we shall confine ourselves to the convex surfaces considered in the preceding Section, for which there is a definite tangent plane at every point. We shall follow a method indicated by Kirchhoff and published by Mrs.~Kowalewsky in the \emph{Acta mathematica} (vol.~XIV, p.~179). In substance,
\Folio{159}%
Kirchhoff's analysis is the same as Mr.~Neumann's. We shall present it by relating it to the fundamental inequality of this learned author.

Let a continuous function $\mathrm{U}$ be defined on the convex surface $\mathrm{S}$. Continuing to denote by $\mathrm{U}_s$ the value of a function $\mathrm{U}$ at the point $s$, I form the integral
\[
\mathrm{U}^1(a,b,c)=-\frac{1}{4\pi}\iint\frac{\cos\varphi}{r^2}(\mathrm{U}-\mathrm{U}_s)\,d\sigma.
\]

As we have seen (\S~9), this integral represents a continuous function of $a,b,c$ both outside and inside $\mathrm{S}$, in the neighborhood of the point $s$. When the point $(a,b,c)$ is at the point $s$, the integral has a definite value $\mathrm{U}_s^1$. All these values, as the point $s$ moves over the surface $\mathrm{S}$, define a function $\mathrm{U}^1$ on this surface.

Let us likewise form the integral
\[
\mathrm{U}^2(a,b,c)=-\frac{1}{4\pi}\iint\frac{\cos\varphi}{r^2}(\mathrm{U}^1-\mathrm{U}_s^1)\,d\sigma,
\]
which will allow us to define a new function $\mathrm{U}^2$ on $\mathrm{S}$ by means of values such as $\mathrm{U}_s^2$, and so on. In general we have
\[
\mathrm{U}^n(a,b,c)=-\frac{1}{4\pi}\iint\frac{\cos\varphi}{r^2}(\mathrm{U}^{n-1}-\mathrm{U}_s^{n-1})\,d\sigma,
\]
an integral from which we shall form $\mathrm{U}_s^n$ and define $\mathrm{U}^n$ on the surface $\mathrm{S}$.

Let $\mathrm{M}$ and $m$ be the maximum and minimum of $\mathrm{U}$, and $\mathrm{M}_n$ and $m_n$ the maxima and minima of the $\mathrm{U}^n$. We shall have (\S~11), since $\mathrm{U}-\mathrm{U}_s$ lies between $2\mathrm{M}$ and $2m$\Slp{p159b},
\[
\mathrm{M}_1-m_1<(\mathrm{M}-m)\rho,
\]
and hence, step by step,
\[
\mathrm{M}_n-m_n<(\mathrm{M}-m)\rho^n.
\]

\Para{13.} Now that we have established this point, let us find a bound for the functions $\mathrm{U}$ themselves. We saw earlier (\S~9) that $\mathrm{U}_s^n$ is the limit of the integral
\[
-\frac{1}{4\pi}\iint\frac{\cos\varphi}{r^2}\mathrm{U}^{n-1}\,d\sigma.
\]
\Folio{160}%
as the point $(a,b,c)$, supposed to lie outside the surface $\mathrm{S}$, comes indefinitely close to the point $s$.

Now if we consider this integral for a point $\mathrm{E}$ outside the surface, it is easy to find an upper bound for its absolute value. Indeed, consider the cone with vertex $\mathrm{E}$ circumscribed about the surface. The curve of contact divides the surface into two parts. On one, $\cos\varphi$ is positive, and on the other it is negative. Moreover, the integrals
\[
\iint\frac{\cos\varphi}{r^2}\,d\sigma,
\]
over the two parts are equal apart from sign. Their absolute value represents the solid angle $\Omega$ the surface subtends at the point $\mathrm{E}$. Thus if we continue to denote by $\mathrm{M}_{n-1}$ and $m_{n-1}$ the maximum and minimum of $\mathrm{U}^{n-1}$, the integral
\[
-\frac{1}{4\pi}\iint\frac{\cos\varphi}{r^2}\mathrm{U}^{n-1}\,d\sigma,
\]
taken for the exterior point $\mathrm{E}$ will be less in absolute value than
\[
\frac{\Omega(\mathrm{M}_{n-1}-m_{n-1})}{4\pi};
\]
for to find these extreme values we take the maximum of $\mathrm{U}^{n-1}$ in the region where $\cos\varphi$ is negative, and its minimum in the region where it is positive. As $\mathrm{E}$ tends to $s$, $\Omega$ tends to $2\pi$. We thus have
\[
|\mathrm{U}_s^n|<\frac{\mathrm{M}_{n-1}-m_{n-1}}{2},
\]
and consequently, by the inequality of \S~12,
\[
|\mathrm{U}_s^n|<\frac{\mathrm{M}-m}{2}\rho^{n-1}\qquad(\rho<1).
\]

From this we draw the following conclusion. \emph{The series}
\[
\mathrm{U}+\mathrm{U}^1+\mathrm{U}^2+\ldots+\mathrm{U}^n+\ldots
\]
\emph{converges on the surface $\mathrm{S}$.}

For its terms are smaller in absolute value than those of a decreasing geometric progression.

\Folio{161}%
\Para{14.} We are now in a position to solve Dirichlet's problem for a convex surface $\mathrm{S}$. Let $\mathrm{U}$ be the function giving the successive values on $\mathrm{S}$ of the integral $\mathrm{V}$ of Laplace's equation. As above, we form the series
\[
\mathrm{U}+\mathrm{U}^1+\mathrm{U}^2+\ldots+\mathrm{U}^n+\ldots.
\]

\emph{We shall prove that the integral}
\[
\mathrm{V}(a,b,c)=+\frac{1}{4\pi}\iint\frac{\cos\varphi}{r^2}(\mathrm{U}+\mathrm{U}^1+\ldots+\mathrm{U}^n+\ldots)\,d\sigma
\]
\emph{solves Dirichlet's problem, that is, it satisfies Laplace's equation and $\mathrm{V}(a,b,c)$ tends to $\mathrm{U}_s$ as the point $(a,b,c)$ inside $\mathrm{S}$ approaches the point $s$ of this surface.}

The first point is obvious. To prove the second, let us form the difference
\[
\mathrm{V}_{is}-\mathrm{V}_{es},
\]
using the notation of \S~9. We shall have
\[
\mathrm{V}_{is}-\mathrm{V}_{es}=+\mathrm{U}_s+\mathrm{U}_s^1+\mathrm{U}_s^2+\ldots+\mathrm{U}_s^n+\ldots.
\]

Now we wish to prove that $\mathrm{V}_{is}=\mathrm{U}_s$. We must therefore show that
\[
-\mathrm{V}_{es}=\mathrm{U}_s^1+\mathrm{U}_s^2+\ldots+\mathrm{U}_s^n+\ldots.
\]

We have seen that we can write
\[
\mathrm{U}_s^n=-\frac{1}{4\pi}\iint\frac{\cos\varphi}{r^2}\mathrm{U}^{n-1}\,d\sigma,
\]
the integral being taken for a point infinitely close to $s$ outside the surface. It follows that
\[
\mathrm{U}_s^1+\mathrm{U}_s^2+\ldots+\mathrm{U}_s^n+\ldots=-\frac{1}{4\pi}\iint\frac{\cos\varphi}{r^2}(\mathrm{U}+\mathrm{U}^1+\ldots+\mathrm{U}^{n-1}+\ldots)\,d\sigma,
\]
the integral being taken under the same conditions. This equation amounts to
\[
\mathrm{U}_s^1+\mathrm{U}_s^2+\mathrm{U}_s^3+\ldots+\mathrm{U}_s^n+\ldots=-\mathrm{V}_{es},
\]
\Folio{162}%
as we were to prove. \emph{We thus have}
\[
\mathrm{V}_{is}=\mathrm{U}_s:
\]
\emph{the function $\mathrm{V}(a,b,c)$ tends to $\mathrm{U}_s$ as the point $(a,b,c)$ approaches $s$ while remaining inside the surface.}

\Para{15.} Dirichlet's problem is thus completely solved for a convex surface. Various methods allow us, in a wide range of cases, to pass from a convex boundary to a more complicated one. We shall have occasion to study them in the theory of partial differential equations.

Mr.~Poincaré has recently given a remarkable method for treating Dirichlet's problem. This very general method assumes only that the tangent plane to the surface is determined at each point, except at a finite number of ordinary conical points (\emph{American Journal of Mathematics}, vol.~XII).

\clearpage
\Unit{c7}
\Folio{163}%
\ChapHead{CHAPTER VII.}{ATTRACTION AND POTENTIAL.}

\Unit{7.I}
\begin{headc}
\textbf{I. --- Definitions and first properties of the potential.}
\end{headc}

\Para{1.} We shall make one last application of what we know about multiple integrals by studying the simplest propositions in the theory of attraction. We need not explain here how, in an attracting body, we suppose the matter to be distributed continuously, so that the density $\rho$ is a continuous function of the coordinates $(a,b,c)$ of a variable point of the attracting mass. The three components $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ of the attraction exerted on a point with coordinates $(x,y,z)$ are then
\[
\begin{aligned}
\mathrm{X}&=\iiint\frac{(a-x)\rho\,dv}{r^3},\\
\mathrm{Y}&=\iiint\frac{(b-y)\rho\,dv}{r^3},\\
\mathrm{Z}&=\iiint\frac{(c-z)\rho\,dv}{r^3},
\end{aligned}
\]
where $r^2=(x-a)^2+(y-b)^2+(z-c)^2$ and $dv=da\,db\,dc$, the triple integrals being taken over the attracting mass. We are to regard $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ as functions of $x$, $y$, $z$. We shall prove that they are the partial derivatives with respect to $x$, $y$, $z$ of one and the same function, represented by the integral
\[
\tag{1}
\mathrm{V}(x,y,z)=\iiint\frac{\rho\,dv}{r}
\]
taken over the attracting mass and called the \emph{potential}.

\Folio{164}%
\Para{2.} First suppose that the point is outside the attracting masses. Then $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ are continuous functions of $x$, $y$, $z$, and the relations
\[
\tag{2}
\mathrm{X}=\frac{\partial\mathrm{V}}{\partial x},\qquad
\mathrm{Y}=\frac{\partial\mathrm{V}}{\partial y},\qquad
\mathrm{Z}=\frac{\partial\mathrm{V}}{\partial z}
\]
follow at once from the identity
\[
\frac{\partial\left(\dfrac{1}{r}\right)}{\partial x}=\frac{a-x}{r^3}
\]
and the analogous identities for $y$ and $z$.

Let us note at once that $\mathrm{V}(x,y,z)$ and its partial derivatives $\dfrac{\partial\mathrm{V}}{\partial x}$, $\dfrac{\partial\mathrm{V}}{\partial y}$, $\dfrac{\partial\mathrm{V}}{\partial z}$ tend to zero as the point $(x,y,z)$ goes to infinity in any way whatever. Let us write $\mathrm{V}$ in the form
\[
\mathrm{V}=\frac{1}{\mathrm{R}}\iiint\frac{\mathrm{R}}{r}\,\rho\,da\,db\,dc
\qquad (\mathrm{R}^2=x^2+y^2+z^2).
\]

As $(x,y,z)$ goes to infinity, $\dfrac{\mathrm{R}}{r}$ tends to unity. We have, then,
\[
\lim \mathrm{V}\mathrm{R}=\iiint\rho\,da\,db\,dc=\mathrm{M},
\]
where $\mathrm{M}$ denotes the attracting mass. Thus the function $\mathrm{V}$ vanishes like $\dfrac{\mathrm{M}}{\mathrm{R}}$. In the same way we can write
\[
\frac{\partial\mathrm{V}}{\partial x}
=\iiint\frac{(a-x)\rho\,da\,db\,dc}{r^3}
=\frac{1}{\mathrm{R}^2}\iiint\frac{a-x}{r}
\left(\frac{\mathrm{R}}{r}\right)^2\rho\,da\,db\,dc.
\]

Now $\dfrac{\mathrm{R}}{r}$ tends to unity, and $\dfrac{a-x}{r}$ remains less than unity in absolute value. Hence, if we suppose the point $(x,y,z)$ to go to infinity in a direction making angles $(\alpha,\beta,\gamma)$ with the axes, we shall have
\[
\lim\left(\mathrm{R}^2\frac{\partial\mathrm{V}}{\partial x}\right)=-\mathrm{M}\cos\alpha,
\]
and two analogous formulas for $\dfrac{\partial\mathrm{V}}{\partial y}$ and $\dfrac{\partial\mathrm{V}}{\partial z}$.

\Folio{165}%
A function $\mathrm{V}$ and its first derivatives are sometimes said to vanish at infinity like a potential if, for very large $\mathrm{R}$, they are respectively of the order of $\dfrac{1}{\mathrm{R}}$ and $\dfrac{1}{\mathrm{R}^2}$.

Let us turn to the second derivatives. We have
\[
\frac{\partial^2\mathrm{V}}{\partial x^2}
+\frac{\partial^2\mathrm{V}}{\partial y^2}
+\frac{\partial^2\mathrm{V}}{\partial z^2}=0;
\]
indeed,
\[
\frac{\partial^2\mathrm{V}}{\partial x^2}=\frac{\partial\mathrm{X}}{\partial x}
=\iiint\left[-\frac{1}{r^3}+\frac{3(a-x)^2}{r^5}\right]\rho\,dv,
\]
and on forming the sum $\Delta\mathrm{V}$ we get zero identically.

Remember that in these calculations the point $(x,y,z)$ is supposed to lie outside the attracting masses. If the point were inside, some of the elements would become infinite and the operations we have carried out would no longer be legitimate.

\Para{3.} It is this case that we shall now examine. The point $\mathrm{A}(x,y,z)$ is therefore inside the attracting mass. The first thing we see, and see at once, is that $\mathrm{V}$, $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ still have a perfectly definite meaning. Indeed, we need only use polar coordinates $(r,\theta,\psi)$ and put
\[
a=x+r\sin\theta\cos\psi,\qquad
b=y+r\sin\theta\sin\psi,\qquad
c=z+r\cos\theta;
\]
then
\[
dv=r^2\sin\theta\,dr\,d\theta\,d\psi,
\]
and the elements in $\mathrm{V}$, $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ remain finite for $r=0$. Moreover, these functions are continuous throughout space.

We shall show that the relations (2) still hold. Imagine a small volume about $\mathrm{A}$. The attracting masses are then divided into two parts, part \emph{one} inside this small volume and part \emph{two} outside it. We shall denote their potentials by $\mathrm{V}_1$ and $\mathrm{V}_2$ respectively. We shall have
\[
\mathrm{V}=\mathrm{V}_1+\mathrm{V}_2\qquad\text{and also}\qquad
\mathrm{X}=\mathrm{X}_1+\mathrm{X}_2,
\]
on resolving the component $\mathrm{X}$ into two parts, $\mathrm{X}_1$ due to mass \emph{one} and $\mathrm{X}_2$ due to mass \emph{two}.

In volume \emph{one} take a second point $\mathrm{A}'$ with coordinates
\Folio{166}%
$(x+\Delta x,y,z)$. Let $\mathrm{V}'$, $\mathrm{V}'_1$, $\mathrm{V}'_2$ be the values of the potential at $\mathrm{A}'$ for the whole volume and for volumes \emph{one} and \emph{two}. We have
\[
\frac{\mathrm{V}'-\mathrm{V}}{\Delta x}
=\frac{\mathrm{V}'_1-\mathrm{V}_1}{\Delta x}
+\frac{\mathrm{V}'_2-\mathrm{V}_2}{\Delta x}.
\]

Now $\lim\dfrac{\mathrm{V}'_2-\mathrm{V}_2}{\Delta x}=\mathrm{X}_2$ as $\Delta x$ tends to zero. Let us study the quotient
\[
\frac{\mathrm{V}'_1-\mathrm{V}_1}{\Delta x}.
\]

If $r$ and $r'$ denote the distances of a variable point of volume \emph{one} from $\mathrm{A}$ and $\mathrm{A}'$, we have
\[
\frac{\mathrm{V}'_1-\mathrm{V}_1}{\Delta x}
=\iiint\frac{\rho\,dv}{\Delta x}\left(\frac{1}{r'}-\frac{1}{r}\right);
\]
and since
\[
\begin{gathered}
\left|\frac{1}{\Delta x}\left(\frac{1}{r'}-\frac{1}{r}\right)\right|
<\frac{1}{rr'}<\frac{1}{2}\left(\frac{1}{r^2}+\frac{1}{{r'}^2}\right),\\
\text{since}\qquad |r'-r|<|\Delta x|,
\end{gathered}
\]
it follows that
\[
\left|\frac{\mathrm{V}'_1-\mathrm{V}_1}{\Delta x}\right|
<\frac{1}{2}\iiint\frac{\rho\,dv}{r^2}
+\frac{1}{2}\iiint\frac{\rho\,dv}{r'^2}.
\]

Now
\[
\iiint\frac{\rho\,dv}{r^2}=\iiint\rho\sin\theta\,dr\,d\theta\,d\psi<4\pi\rho_1 d,
\]
where $\rho_1$ denotes an upper bound for the density about $\mathrm{A}$, and $d$ the greatest distance from $\mathrm{A}$ to the surface bounding volume \emph{one}. If, then, $\mathrm{D}$ denotes the longest chord of this surface, we shall have
\[
\left|\frac{\mathrm{V}'_1-\mathrm{V}_1}{\Delta x}\right|<4\pi\rho_1\mathrm{D},
\]
and we can take volume \emph{one} so small that $\mathrm{D}$ is less than any given quantity. On the other hand, if this volume is small enough, $\mathrm{X}_2$ differs from $\mathrm{X}$ by as little as we please. Thus
\[
\frac{\mathrm{V}'-\mathrm{V}}{\Delta x}
\]
\Folio{167}%
has a limit, and this limit is $\mathrm{X}$. \emph{The relations}
\[
\frac{\partial\mathrm{V}}{\partial x}=\mathrm{X},\qquad
\frac{\partial\mathrm{V}}{\partial y}=\mathrm{Y},\qquad
\frac{\partial\mathrm{V}}{\partial z}=\mathrm{Z}
\]
\emph{therefore still hold for the interior point}\footnote{This proof is due to Mr.~Bouquet.}.

\Para{4.} We have seen that the function $\mathrm{V}$ and its first partial derivatives are continuous for all values of $x$, $y$ and $z$. The same cannot be said of the second derivatives. To look more closely into the nature of these partial derivatives, we shall apply to the first derivatives the transformation Riemann used (\emph{Schwere, Electricität und Magnetismus}, Hannover, 1880).

The second derivatives are clearly continuous in the space outside the attracting masses. Let us show that the same is true inside. Only at the separating surface will the first and second derivatives differ as to continuity.

By what we proved in the preceding paragraph,
\[
\frac{\partial\mathrm{V}}{\partial x}
=\iiint\frac{(a-x)}{r^3}\rho\,da\,db\,dc
=\iiint\rho\,\frac{\partial\left(-\dfrac{1}{r}\right)}{\partial a}\,da\,db\,dc.
\]

Let us divide the volume of the attracting masses into two parts, one containing the point $(x,y,z)$ in its interior and having no point in common with the separating surface, the other consisting of the rest of the volume.

Let $\mathrm{V}_1$ be the potential due to the first part and $\mathrm{V}_2$ that due to the second.

$\mathrm{V}_2$ and all its partial derivatives will be continuous functions of $x$, $y$, $z$, so we need concern ourselves only with $\mathrm{V}_1$. We shall suppose that $\rho$ has first partial derivatives with respect to $a$, $b$, $c$ inside the volume of the attracting masses. We make no such assumption for the surface itself. That is why we made the division into volumes \emph{one} and \emph{two}. Integrating by parts, we can
\Folio{168}%
write
\[
\frac{\partial\mathrm{V}_1}{\partial x}
=\iint\frac{\rho}{r}\cos\alpha\,d\sigma
+\iiint\frac{1}{r}\frac{\partial\rho}{\partial a}\,da\,db\,dc,
\]
where $\alpha$ denotes the angle the inward normal makes with the $x$-axis.

The double integral is taken over the surface $\Sigma$ bounding volume \emph{one}, and the triple integral over the volume itself. In this form we see that $\dfrac{\partial\mathrm{V}_1}{\partial x}$ will have first partial derivatives, since the triple integral in the expression for it is a potential, the only difference being that the matter is distributed with density $\dfrac{\partial\rho}{\partial a}$ instead of density $\rho$. It follows that \emph{the second derivatives of the function $\mathrm{V}(x,y,z)$ are continuous inside the attracting masses}. We shall see in a moment that they are discontinuous as we cross the separating surface.

\Unit{7.II}
\begin{headc}
\textbf{II. --- Poisson's formula. --- Characteristic properties\\
of the potential. --- Attraction of an ellipsoid.}
\end{headc}

\Para{5.} We have seen that, for a point outside the attracting masses, we have
\[
\Delta\mathrm{V}=0.
\]

If the point is inside, we have, with $\rho$ denoting the density at the point $(x,y,z)$ at which we take the potential,
\[
\Delta\mathrm{V}=-4\pi\rho,
\]
\emph{the celebrated formula due to Poisson}, which we now propose to prove.

Let us return to the potential $\mathrm{V}_1$ of \S~4. We have
\[
\Delta\mathrm{V}=\Delta\mathrm{V}_1,
\]
since $\Delta\mathrm{V}_2=0$, the point $(x,y,z)$ being outside the volume to which the potential $\mathrm{V}_2$ refers. Now
\[
\frac{\partial\mathrm{V}_1}{\partial x}
=\iint\frac{\rho}{r}\cos\alpha\,d\sigma
+\iiint\frac{1}{r}\frac{\partial\rho}{\partial a}\,da\,db\,dc;
\]
\Folio{169}%
hence
\[
\frac{\partial^2\mathrm{V}_1}{\partial x^2}
=\iint\rho\,\frac{\partial\dfrac{1}{r}}{\partial x}\cos\alpha\,d\sigma
+\iiint\frac{\partial\dfrac{1}{r}}{\partial x}\frac{\partial\rho}{\partial a}\,da\,db\,dc,
\]
where the second integral has a perfectly definite meaning.

We can also write, observing that $\dfrac{\partial\frac{1}{r}}{\partial x}=-\dfrac{\partial\frac{1}{r}}{\partial a}$,
\[
\frac{\partial^2\mathrm{V}_1}{\partial x^2}
=-\iint\rho\,\frac{\partial\dfrac{1}{r}}{\partial a}\cos\alpha\,d\sigma
-\iiint\frac{\partial\dfrac{1}{r}}{\partial a}\frac{\partial\rho}{\partial a}\,da\,db\,dc,
\]
and consequently
\[
\begin{aligned}
\Delta\mathrm{V}_1={}&-\iint\rho\,\frac{d\dfrac{1}{r}}{dn}\,d\sigma\\
&-\iiint\left(
\frac{\partial\rho}{\partial a}\frac{\partial\dfrac{1}{r}}{\partial a}
+\frac{\partial\rho}{\partial b}\frac{\partial\dfrac{1}{r}}{\partial b}
+\frac{\partial\rho}{\partial c}\frac{\partial\dfrac{1}{r}}{\partial c}
\right)da\,db\,dc.
\end{aligned}
\]

Now let us apply Green's preliminary formula (\S~10, Chap.~V) to the volume bounded by the surface $\Sigma$ of volume \emph{one}, which contains no point of the separating surface, and by a small sphere $\sigma$ with center at the point $(x,y,z)$. We get
\[
\begin{aligned}
&\iiint\left(
\frac{\partial\rho}{\partial a}\frac{\partial\dfrac{1}{r}}{\partial a}
+\frac{\partial\rho}{\partial b}\frac{\partial\dfrac{1}{r}}{\partial b}
+\frac{\partial\rho}{\partial c}\frac{\partial\dfrac{1}{r}}{\partial c}
\right)da\,db\,dc\\
&\qquad=-\iint\limits_{\Sigma}\rho\,\frac{d\dfrac{1}{r}}{dn}\,d\sigma
-\iint\limits_{\sigma}\rho\,\frac{d\dfrac{1}{r}}{dn}\,d\sigma,
\end{aligned}
\]
since $\dfrac{1}{r}$ satisfies Laplace's equation.

The first double integral is taken over the surface $\Sigma$ and the second over the sphere $\sigma$. In this second integral the normal points out of the sphere. But we have already calculated this last integral. We have
\[
\lim\iint\limits_{\sigma}\rho\,\frac{d\dfrac{1}{r}}{dn}\,d\sigma=-4\pi\rho(x,y,z)
\]
as the radius of the sphere $\sigma$ tends to zero.

\Folio{170}%
Returning, then, to the expression for $\Delta\mathrm{V}_1$, we see that
\[
\Delta\mathrm{V}_1=-4\pi\rho
\]
and consequently
\[
\Delta\mathrm{V}=-4\pi\rho,
\]
where $\rho$ is the density at the point $(x,y,z)$ at which we take the potential.

\Para{6.} From the preceding theorem \emph{we can deduce the value Gauss found for the integral}
\[
\iint\frac{d\mathrm{V}}{dn}\,d\sigma,
\]
taken over any closed surface $\Sigma$, the derivative $\dfrac{d\mathrm{V}}{dn}$ being taken in the outward direction.

Suppose first that the volume bounded by this closed surface lies entirely inside the attracting masses. Since the second derivatives are continuous, we can apply Green's formula, which gives
\[
\iint\frac{d\mathrm{V}}{dn}\,d\sigma=\iiint\Delta\mathrm{V}\,dx\,dy\,dz
\]
and consequently
\[
\iint\frac{d\mathrm{V}}{dn}\,d\sigma=-4\pi\mathrm{M},
\]
where $\mathrm{M}$ is the portion of the masses contained inside $\Sigma$.

This formula holds in general because the first derivatives are continuous and because the integral
\[
\iint\frac{d\mathrm{V}}{dn}\,d\sigma
\]
does not change in value when the surface of integration $\Sigma$ is deformed without meeting any attracting masses.

To make this quite clear, suppose first that the surface $\Sigma$, still bounding a volume inside the attracting masses, has one or more portions in common with the separating surface. The formula still holds, for by continuity we can replace these common portions by an infinitely close surface on the inside.

In the general case, whether the surface lies outside the attracting masses
\Folio{171}%
or cuts through them, we can, without changing the value of the integral, replace the outer portions of $\Sigma$ by the portions of surfaces they cut out on the separating surface, and we are then back to the preceding case.

\Para{7.} Poisson's formula shows that in general the second derivatives will be discontinuous as we cross the separating surface, since $\Delta\mathrm{V}$ jumps from the value \emph{zero} to the value $-4\pi\rho$. We shall verify this result in the particular case of a homogeneous sphere. Take a homogeneous sphere with center $\mathrm{O}$ and radius $\mathrm{R}$. Let us calculate the potential due to the attraction it exerts on a point $\mathrm{A}$ at a distance $a$ from the center. Denote by $\mathrm{M}$ any point of the sphere at a distance $r$ from the center. Let $\widehat{\mathrm{MOA}}=\theta$, $u=\overline{\mathrm{AM}}$, and let $\psi$ be the angle the azimuth $\mathrm{MOA}$ makes with any fixed plane through $\mathrm{OA}$. An element of area $r\,dr\,d\theta$ in the plane $\mathrm{MOA}$, on revolving about $\mathrm{OA}$, generates a ring whose potential at $\mathrm{A}$ is
\[
\frac{\rho\cdot 2\pi r^2\,dr\sin\theta\,d\theta}{u}.
\]

We must therefore calculate the double integral
\[
2\pi\rho\int_0^{\mathrm{R}}r^2\,dr\int_0^\pi\frac{\sin\theta\,d\theta}{u}.
\]

Now
\[
u^2=a^2+r^2-2ar\cos\theta;
\]
hence, when $r$ is held constant,
\[
\frac{\sin\theta\,d\theta}{u}=\frac{du}{ar}.
\]

Thus we shall have the integral
\[
\mathrm{V}=\frac{2\pi\rho}{a}\int_0^{\mathrm{R}}r\,dr\int du.
\]

I have left out the limits for $u$. To set them we do in fact need to distinguish the case in which the point is inside from the one in which it is outside.

First let the point be outside. For a given value of $r$, $u$ will range
\Folio{172}%
from $a-r$ to $a+r$. Thus
\[
\int du=2r,
\]
and the potential will then be equal to $\dfrac{4\pi\rho\mathrm{R}^3}{3a}$.

It is therefore the same as if the attracting mass were concentrated at the center of the sphere.

If the point is inside, we shall divide the attracting mass into two parts, one inside and the other outside the sphere of radius $\mathrm{OA}$. For the inner part the calculation is the same as above, and the corresponding value of the potential is $\frac{4}{3}\pi\rho a^2$. For the outer part, $u$ ranges from $r-a$ to $r+a$, giving the potential $2\pi\rho(\mathrm{R}^2-a^2)$. Thus, adding,
\[
\mathrm{V}=2\pi\rho\left(\mathrm{R}^2-\frac{a^2}{3}\right).
\]

We thus have two different analytic expressions for the potential. If $x$, $y$, $z$ denote the coordinates of $\mathrm{A}$, with the center of the sphere as origin, we have
\[
\mathrm{V}(x,y,z)=2\pi\rho\left(\mathrm{R}^2-\frac{x^2+y^2+z^2}{3}\right),
\]
when the point $(x,y,z)$ is inside, and
\[
\mathrm{V}(x,y,z)=\frac{\dfrac{4}{3}\pi\rho\mathrm{R}^3}{\sqrt{x^2+y^2+z^2}}
\]
when it is outside. On the sphere of radius $\mathrm{R}$ the two expressions agree in value, as do their first partial derivatives. The same is not true of the second partial derivatives.

\Para{8.} Let us sum up the general properties of the potential $\mathrm{V}(x,y,z)$ we have proved so far. The function is continuous throughout space, as are its first partial derivatives. The second derivatives are continuous inside and outside the attracting masses. The surface separating the surrounding medium from the
\Folio{173}%
attracting masses will be a surface of discontinuities for these derivatives. We also have
\[
\Delta\mathrm{V}=0
\]
outside, and
\[
\Delta\mathrm{V}=-4\pi\rho
\]
inside the attracting masses. Further, $\mathrm{V}(x,y,z)$ tends to zero as the point $(x,y,z)$ goes to infinity in any way whatever.

We shall now prove that these properties characterize the potential. Suppose, then, that we are given one or more volumes $v$ and a function $\mathrm{V}(x,y,z)$ satisfying all the preceding conditions. We are also given a function $\rho$ of $(x,y,z)$ inside each volume. Let us show that

\emph{$\mathrm{V}$ must represent the potential at $(x,y,z)$ due to the attraction of matter distributed in each of the volumes, the law of density at each point being given by the function $\rho$.}

The masses we have just defined will have a potential $\mathrm{V}_1$, and we shall have
\[
\Delta\mathrm{V}_1=0,\qquad\text{or}\qquad \Delta\mathrm{V}_1=-4\pi\rho,
\]
depending on whether $(x,y,z)$ is outside or inside. Hence
\[
\Delta(\mathrm{V}-\mathrm{V}_1)=0,
\]
whether the point is inside or outside the volumes $v$. We have, then, a function
\[
\mathrm{U}=\mathrm{V}-\mathrm{V}_1,
\]
continuous throughout space, as are its first partial derivatives. We know that it has continuous second derivatives and satisfies Laplace's equation at every point of space, with the sole exception of the surfaces $\mathrm{E}$ bounding the volumes $v$. Further, $\mathrm{U}$ vanishes at infinity.

It is easy to prove that \emph{the closed surfaces $\mathrm{E}$ cannot be surfaces of discontinuity for the second derivatives} and that the equation $\Delta\mathrm{U}=0$ will still hold at the points of these surfaces. For this purpose, consider any surface $\mathrm{S}$ enclosing one of these surfaces $\mathrm{E}$, and two other surfaces
\Folio{174}%
$\mathrm{E}'$ and $\mathrm{E}''$ very close to $\mathrm{E}$, one outside and the other inside $\mathrm{E}$. Let $\mathrm{M}$ be a point of the region between $\mathrm{S}$ and $\mathrm{E}'$. We have
\[
\begin{aligned}
\mathrm{U}_{\mathrm{M}}={}&\frac{1}{4\pi}\iint\limits_{\mathrm{S}}
\left(\mathrm{U}\frac{d\dfrac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{U}}{dn}\right)d\sigma\\
&-\frac{1}{4\pi}\iint\limits_{\mathrm{E}'}
\left(\mathrm{U}\frac{d\dfrac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{U}}{dn}\right)d\sigma,
\end{aligned}
\]
where in both cases the derivatives are taken in the direction of the inward normals to the geometric surfaces $\mathrm{S}$ and $\mathrm{E}'$. We also have (Ch.~VI, \S~1)
\[
0=\iint\limits_{\mathrm{E}''}
\left(\mathrm{U}\frac{d\dfrac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{U}}{dn}\right)d\sigma;
\]
so we can write
\[
\begin{aligned}
\mathrm{U}_{\mathrm{M}}={}&\frac{1}{4\pi}\iint\limits_{\mathrm{S}}
\left(\mathrm{U}\frac{d\dfrac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{U}}{dn}\right)d\sigma\\
&+\frac{1}{4\pi}\iint\limits_{\mathrm{E}''}
\left(\mathrm{U}\frac{d\dfrac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{U}}{dn}\right)d\sigma\\
&-\frac{1}{4\pi}\iint\limits_{\mathrm{E}'}
\left(\mathrm{U}\frac{d\dfrac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{U}}{dn}\right)d\sigma;
\end{aligned}
\]
but, since $\mathrm{E}'$ and $\mathrm{E}''$ are very close together, the last two integrals, which involve only $\mathrm{U}$ and its first derivatives, assumed continuous even at the points of the surface $\mathrm{E}$, will differ very little. And since their difference is constant, it must be exactly zero. Thus
\[
\mathrm{U}_{\mathrm{M}}=\frac{1}{4\pi}\iint\limits_{\mathrm{S}}
\left(\mathrm{U}\frac{d\dfrac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{U}}{dn}\right)d\sigma.
\]

If the point $\mathrm{M}$ is inside $\mathrm{E}$, similar calculations show that $\mathrm{U}_{\mathrm{M}}$ is given by the same formula. But $\mathrm{U}$, given by this formula as a function of the point $\mathrm{M}$, is continuous, as are its first and second derivatives, at all points inside $\mathrm{S}$. Thus the surface $\mathrm{E}$ is not a surface of singularities, and even at the points of $\mathrm{E}$ we have $\Delta\mathrm{U}=0$. This is what we wished to prove.

\Folio{175}%
Returning now to the function $\mathrm{U}$, we see that $\mathrm{U}$ and its first and second derivatives are continuous throughout space and that, moreover, we always have
\[
\Delta\mathrm{U}=0.
\]

Thus by the theorem of \S~8 (Ch.~VI), $\mathrm{U}$ reduces to a constant, which can only be zero since the function vanishes at infinity. We then have
\[
\mathrm{V}=\mathrm{V}_1,
\]
and the function $\mathrm{V}$ coincides with the potential $\mathrm{V}_1$.

\Para{9.} By the preceding theorem, if we can find a function $\mathrm{V}$ satisfying all the preceding conditions, we shall know the potential due to the attraction of a body. This is what Dirichlet did in one of his memoirs for the case of the ellipsoid\footnote{\emph{Journal de Crelle}, vol.~32.}. Take the ellipsoid represented by the equation
\[
\tag{E}
\frac{x^2}{a^2}+\frac{y^2}{b^2}+\frac{z^2}{c^2}=1.
\]

Suppose it filled with homogeneous matter of density $\rho$. We shall construct \emph{a priori} a function $\mathrm{V}(x,y,z)$ which will have the properties we have specified and must therefore represent the potential due to the attraction of this ellipsoid.

We know that if we consider the equation in $u$,
\[
\tag{3}
\frac{x^2}{a^2+u}+\frac{y^2}{b^2+u}+\frac{z^2}{c^2+u}=1\qquad (a>b>c),
\]
it has three real roots, one between $-a^2$ and $-b^2$, one between $-b^2$ and $-c^2$, and one between $-c^2$ and $+\infty$.

If the point $(x,y,z)$ is outside the ellipsoid, the root greater than $-c^2$ is positive. We shall denote by $u$ a function of $x$, $y$, $z$ which will be zero when this point is inside the ellipsoid and equal to the positive root of equation (3) when it is outside.

\Folio{176}%
Under these conditions let us form the integral
\[
\mathrm{V}=\pi abc\rho\int_u^\infty
\frac{1-\dfrac{x^2}{a^2+\lambda}-\dfrac{y^2}{b^2+\lambda}-\dfrac{z^2}{c^2+\lambda}}
{\sqrt{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}}\,d\lambda.
\]

$\mathrm{V}$ is a function of $x$, $y$ and $z$. It represents, as we shall prove, the potential due to the attraction of the ellipsoid.

To begin with, this function is clearly continuous throughout space and vanishes at infinity. If the point is outside, the rule for differentiating under the integral sign gives at once
\[
\begin{aligned}
\frac{\partial\mathrm{V}}{\partial x}
&=\pi abc\rho\int_u^\infty
\frac{\dfrac{-2x}{a^2+\lambda}\,d\lambda}{\sqrt{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}}\\
&\quad-\pi abc\rho
\frac{\left(1-\dfrac{x^2}{a^2+u}-\dfrac{y^2}{b^2+u}-\dfrac{z^2}{c^2+u}\right)\dfrac{\partial u}{\partial x}}
{\sqrt{(a^2+u)(b^2+u)(c^2+u)}}
\end{aligned}
\]
or
\[
\frac{\partial\mathrm{V}}{\partial x}
=-2\pi abc\rho x\int_u^\infty
\frac{d\lambda}{(a^2+\lambda)\sqrt{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}}.
\]

The same formula applies when the point is inside, provided we then take $u=0$, as we have said. This derivative is continuous throughout space.

Let us turn to the second derivatives. If we suppose the point to be outside, we have
\[
\begin{aligned}
\frac{\partial^2\mathrm{V}}{\partial x^2}
=2\pi abc\rho\Biggl(&-\int_u^\infty
\frac{d\lambda}{(a^2+\lambda)\sqrt{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}}\\
&+\frac{\dfrac{x}{a^2+u}\dfrac{\partial u}{\partial x}}
{\sqrt{(a^2+u)(b^2+u)(c^2+u)}}\Biggr),
\end{aligned}
\]
and analogous expressions for $\dfrac{\partial^2\mathrm{V}}{\partial y^2}$ and $\dfrac{\partial^2\mathrm{V}}{\partial z^2}$.

In forming the sum $\Delta\mathrm{V}$ we encounter the integral
\[
\int_u^\infty\left(\frac{1}{a^2+\lambda}+\frac{1}{b^2+\lambda}+\frac{1}{c^2+\lambda}\right)
\frac{d\lambda}{\sqrt{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}},
\]
\Folio{177}%
whose value we find at once to be $\dfrac{2}{\sqrt{(a^2+u)(b^2+u)(c^2+u)}}$ if we note the indefinite integral
\[
\begin{aligned}
&\int\left(\frac{1}{a^2+\lambda}+\frac{1}{b^2+\lambda}+\frac{1}{c^2+\lambda}\right)
\frac{d\lambda}{\sqrt{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}}\\
&\qquad=-\frac{2}{\sqrt{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}}.
\end{aligned}
\]

Further,
\[
\frac{x}{a^2+u}\frac{\partial u}{\partial x}
+\frac{y}{b^2+u}\frac{\partial u}{\partial y}
+\frac{z}{c^2+u}\frac{\partial u}{\partial z}=+2,
\]
as we can verify by differentiating equation (3) in turn with respect to $x$, $y$, $z$, multiplying the resulting equations by $\dfrac{x}{a^2+u}$, $\dfrac{y}{b^2+u}$, $\dfrac{z}{c^2+u}$ respectively, and adding. We shall therefore have
\[
\begin{aligned}
\Delta\mathrm{V}=2\pi abc\rho\Biggl(&-\frac{2}{\sqrt{(a^2+u)(b^2+u)(c^2+u)}}\\
&+\frac{2}{\sqrt{(a^2+u)(b^2+u)(c^2+u)}}\Biggr)=0.
\end{aligned}
\]

We have taken the point to be outside. If the point is inside, we must suppose $\dfrac{\partial u}{\partial x}=\dfrac{\partial u}{\partial y}=\dfrac{\partial u}{\partial z}=0$ and put $u=0$. We then have at once
\[
\Delta\mathrm{V}=-4\pi\rho.
\]

\emph{The function $\mathrm{V}$ therefore represents the potential of the attraction due to the ellipsoid $\mathrm{E}$.}

\Unit{7.III}
\begin{headc}
\textbf{III. --- Attraction of a surface layer.\\
Mr.~Bertrand's theorem.}
\end{headc}

\Para{10.} We close this study of attraction by examining a case that often arises in applications. Consider a closed surface $\mathrm{S}$ and a surface $\mathrm{S}'$ infinitely close to the first. Let $d\sigma$ be an element of $\mathrm{S}$. Draw the normal to this surface at a point of the element $d\sigma$, and let $\varepsilon$ denote the length of the portion of this normal between $\mathrm{S}$ and $\mathrm{S}'$. The cylinder with base $d\sigma$ and height $\varepsilon$ has volume $\varepsilon\,d\sigma$. If $\delta$
\Folio{178}%
denotes the density of the matter making up this element of volume, its mass will be
\[
\varepsilon\delta\,d\sigma.
\]

We shall put $\varepsilon\delta=\rho$ and, as we let $\mathrm{S}'$ approach $\mathrm{S}$, suppose that the product $\varepsilon\delta$ tends to a definite limit at each point of the surface. We thus concentrate the mass of the volume element on the surface element $d\sigma$. This is a fiction like the one by which we concentrate a given mass at a material point. We shall therefore suppose the attracting mass concentrated on the surface $\mathrm{S}$, with \emph{surface density} $\rho$. In certain cases it may be useful to go back to the very origin of this notion.

The potential due to the attraction of a surface layer will be the integral
\[
\mathrm{V}=\iint\frac{\rho\,d\sigma}{r},
\]
taken over the surface $\mathrm{S}$, where $r$ still denotes the distance from the attracted point $\mathrm{A}$, with coordinates $x,y,z$, to the element $d\sigma$. When the point $\mathrm{A}$ does not lie on the surface $\mathrm{S}$, $\mathrm{V}$ is obviously continuous, as are its partial derivatives, and we have
\[
\frac{\partial\mathrm{V}}{\partial x}=\mathrm{X},\qquad
\frac{\partial\mathrm{V}}{\partial y}=\mathrm{Y},\qquad
\frac{\partial\mathrm{V}}{\partial z}=\mathrm{Z},
\]
where $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ denote the components of the attraction of the layer on $\mathrm{A}$. The potential $\mathrm{V}$ is still perfectly well defined when the point is on the surface and remains a continuous function as $\mathrm{A}$ crosses the surface. To show this, draw a small closed curve $\gamma$ on the surface and suppose that the foot $\mathrm{M}$ of the normal drawn from the point $\mathrm{A}$ to the surface falls inside this curve. Take as the $z$-axis the line $\mathrm{MA}$, with the point $\mathrm{M}$ as origin, and any two perpendicular axes in the tangent plane to the surface at $\mathrm{M}$. The potential will be given by
\[
\iint\frac{\rho\,dx\,dy\,\sqrt{1+p^2+q^2}}{\sqrt{x^2+y^2+(z-h)^2}},
\]
if we put
\[
\mathrm{MA}=h,\qquad \frac{\partial z}{\partial x}=p,\qquad
\frac{\partial z}{\partial y}=q.
\]

\Folio{179}%
We need concern ourselves only with the potential due to the attraction of the area bounded by $\gamma$. The preceding integral must therefore be taken over the projection of this area on the $xy$-plane. But this integral is less than
\[
\iint\frac{\rho\,dx\,dy\,\sqrt{1+p^2+q^2}}{\sqrt{x^2+y^2}},
\]
and hence, if we take polar coordinates $\mathrm{R}$ and $\theta$ in the plane $(xy)$, less than
\[
\iint\rho\,d\mathrm{R}\,d\theta\,\sqrt{1+p^2+q^2},
\]
an integral that will be very small if the area bounded by $\gamma$ is very small. Thus, as the point $\mathrm{A}$ crosses the surface, the potential $\mathrm{V}$ remains a continuous function.

It is a different matter with the partial derivatives, which cease to have any meaning when the point is on the surface. Without dwelling on this question, I want only to give an essential formula bearing on it that will be very useful in proving the two theorems with which we shall end this chapter.

\Para{11.} Consider a closed surface $\mathrm{S}$ with a layer spread over it. We suppose that the attraction of this layer on every interior point is zero. Under these conditions the potential due to the attraction of the layer will be constant in the interior and hence on the surface $\mathrm{S}$, which we then call a \emph{level} surface, that is, a surface on which the potential is constant. Let $\mathrm{C}$ be the constant value of the potential on $\mathrm{S}$. Outside, the potential varies with the position of the point $(x,y,z)$, going from the value $\mathrm{C}$ to zero as the point recedes indefinitely. Consider a level surface $\mathrm{S}'$ infinitely close to $\mathrm{S}$ and an element $d\sigma$ on the latter. Through the points of the contour of this element draw curves orthogonal to the level surfaces. These curves will form a sort of cylindrical surface, and I consider the volume bounded by this little cylinder and the two surfaces $\mathrm{S}$ and $\mathrm{S}'$. Let us apply Gauss's general relation (§~6) to this volume
\[
\iint\frac{d\mathrm{V}}{dn}\,d\sigma=-4\pi\mathrm{M}.
\]

\Folio{180}%
The terms of the integral corresponding to the lateral surface and to the element $d\sigma$ vanish, since the generators of the cylinder are normal to the level surfaces and, on the other hand, $\mathrm{V}$ remains constant as we pass into the interior of the surface. The integral therefore reduces to the term $\dfrac{d\mathrm{V}}{dn}\,d\sigma'$ corresponding to the element $d\sigma'$ cut out on the surface $\mathrm{S}'$ by the cylinder. Besides, we have (§~10)
\[
\mathrm{M}=\varepsilon\delta\,d\sigma=\rho\,d\sigma,
\]
and so here the preceding equality reduces to
\[
\frac{d\mathrm{V}}{dn}\,d\sigma'=-4\pi\rho\,d\sigma.
\]

Now let $\mathrm{S}'$ approach $\mathrm{S}$. The ratio $\dfrac{d\sigma'}{d\sigma}$ tends to unity, and we are left with
\[
\rho=-\frac{1}{4\pi}\frac{d\mathrm{V}}{dn},
\]
a \emph{fundamental formula} in which it must be clearly understood that $\dfrac{d\mathrm{V}}{dn}$ represents the limit of the derivative along the outward normal to the level surface $\mathrm{S}'$ as this surface approaches $\mathrm{S}$ indefinitely.

Here is an interesting consequence of this formula. Suppose we have two different layers on the surface $\mathrm{S}$, neither of which exerts any action in the interior. At each point let $\rho$ and $\rho_1$ be the surface densities of the two layers, and $\mathrm{V}$ and $\mathrm{V}_1$ the corresponding potentials. Each of the potentials $\mathrm{V}$ and $\mathrm{V}_1$ will have a constant value on the surface. Let $m$ be the ratio of these two constants. The two potentials
\[
\mathrm{V},\quad m\mathrm{V}_1
\]
will have the same value on $\mathrm{S}$, so they must agree outside (§~7). Thus for each element we have
\[
\frac{d\mathrm{V}}{dn}=m\frac{d\mathrm{V}_1}{dn},
\]
and hence
\[
\rho=m\rho_1.
\]

\emph{The ratio of the two densities is the same at every point of the surface.}

\Folio{181}%
\Para{12.} I now consider a family of surfaces
\[
\mathrm{V}(x,y,z)=\mathrm{const.},
\]
where the function $\mathrm{V}$ satisfies the equation $\Delta\mathrm{V}=0$ outside a certain volume $\mathrm{P}$ and, like a potential, vanishes at infinity along with its partial derivatives. We further suppose that, as $\mathrm{C}$ varies from a certain value $\gamma$ to zero, the surfaces
\[
\tag{4}
\mathrm{V}(x,y,z)=\mathrm{C}
\]
are closed surfaces entirely enclosing the volume $\mathrm{P}$. Take one of these surfaces and spread over it a layer whose density at each point is inversely proportional to the distance to the infinitely close surface. We shall prove that

\emph{the action of this layer on every point inside it is zero, and that for points outside it the level surfaces are the surfaces of the family in question.}

First of all, we can take for the density the expression
\[
\rho=-\frac{1}{4\pi}\frac{d\mathrm{V}}{dn},
\]
which is inversely proportional to $dn$, since $d\mathrm{V}$ is constant as we pass from one surface to its neighbor. Let $\mathrm{A}$ be a point inside the surface $\mathrm{S}$ defined by equation (4). Green's formula, applied to the unbounded region outside this surface, gives us
\[
\iint\left(\frac{1}{r}\frac{d\mathrm{V}}{dn}-\mathrm{V}\frac{d\dfrac{1}{r}}{dn}\right)d\sigma=0.
\]

Now on the surface $\mathrm{V}$ has the constant value $\mathrm{C}$, so
\[
\mathrm{C}=-\frac{1}{4\pi}\iint\frac{1}{r}\frac{d\mathrm{V}}{dn}\,d\sigma
=\iint\frac{\rho\,d\sigma}{r}.
\]

Thus, whatever point $\mathrm{A}$ we take inside $\mathrm{S}$, the potential due to the attraction of the layer spread over $\mathrm{S}$ is equal to the constant $\mathrm{C}$. The attraction of this layer on every interior point is therefore zero.

\Folio{182}%
Let us apply Green's formula again, but this time suppose the point $\mathrm{A}$ outside $\mathrm{S}$. We shall have
\[
\begin{aligned}
\mathrm{V}_{\mathrm{A}}&=-\frac{1}{4\pi}\iint\left(\frac{1}{r}\frac{d\mathrm{V}}{dn}-\mathrm{V}\frac{d\dfrac{1}{r}}{dn}\right)d\sigma\\
&=-\frac{1}{4\pi}\iint\frac{1}{r}\frac{d\mathrm{V}}{dn}\,d\sigma
=\iint\frac{\rho\,d\sigma}{r},
\end{aligned}
\]
which shows that at the point $\mathrm{A}$ the potential due to the attraction of the layer is equal to the value $\mathrm{V}_{\mathrm{A}}$ of the function $\mathrm{V}(x,y,z)$ at that point. The family of surfaces we started with thus gives us the level surfaces.

The preceding theorem is a special case of a more general proposition given by Green in the memoir we have already cited. Chasles rediscovered it later.

\Para{13.} We owe to Mr.~Bertrand a theorem that in a sense turns the preceding question around. Geometric considerations had led the eminent mathematician to put it forward as very likely. We can prove it as follows\footnote{\emph{Comptes rendus}, vol.~CVII, p.~984.}.

We have, I suppose, a family of closed surfaces such that, if we cover any one of them with a layer whose density at each point is inversely proportional to the distance to the infinitely close surface, the attraction of this layer on every interior point is zero. We shall prove that under these conditions \emph{the surfaces outside the layer will be level surfaces for them}.

Let
\[
f(x,y,z)=\lambda
\]
denote any one of the surfaces. If $\mathrm{A}$ denotes a point inside $\mathrm{S}$ and $r$ its distance from the variable element $d\sigma$ of this surface, the integral
\[
\iint\frac{1}{r}\left(\frac{\partial f}{\partial x}\cos\alpha+\frac{\partial f}{\partial y}\cos\beta+\frac{\partial f}{\partial z}\cos\gamma\right)d\sigma
\]
or again
\[
\tag{5}
\iint\frac{1}{r}\left(\frac{\partial f}{\partial x}\,dy\,dz+\frac{\partial f}{\partial y}\,dz\,dx+\frac{\partial f}{\partial z}\,dx\,dy\right),
\]
\Folio{183}%
taken over $\mathrm{S}$, is independent of the position of $\mathrm{A}$. Indeed, in the first integral the multiplier of $\dfrac{d\sigma}{r}$ is $\dfrac{df}{dn}$ and so is indeed inversely proportional to $dn$. Now take two surfaces $\mathrm{S}$ and $\mathrm{S}'$ ($\mathrm{S}'$ lying outside $\mathrm{S}$ and corresponding to the value $\lambda'$ of the parameter). We can say that the integral (5), taken over the inner face of $\mathrm{S}$ and the outer face of $\mathrm{S}'$, is independent of the position of $\mathrm{A}$. Now, as we know, we can replace this integral by the triple integral
\[
\iiint\left[
\frac{\partial}{\partial x}\left(\frac{1}{r}\frac{\partial f}{\partial x}\right)
+\frac{\partial}{\partial y}\left(\frac{1}{r}\frac{\partial f}{\partial y}\right)
+\frac{\partial}{\partial z}\left(\frac{1}{r}\frac{\partial f}{\partial z}\right)
\right]dx\,dy\,dz,
\]
taken over the volume between $\mathrm{S}$ and $\mathrm{S}'$, which is the sum of the integral
\[
\tag{6}
\iiint\frac{1}{r}\left(\frac{\partial^2f}{\partial x^2}+\frac{\partial^2f}{\partial y^2}+\frac{\partial^2f}{\partial z^2}\right)dx\,dy\,dz
\]
and the integral
\[
\iiint\left[
\frac{\partial\left(\frac{1}{r}\right)}{\partial x}\frac{\partial f}{\partial x}
+\frac{\partial\left(\frac{1}{r}\right)}{\partial y}\frac{\partial f}{\partial y}
+\frac{\partial\left(\frac{1}{r}\right)}{\partial z}\frac{\partial f}{\partial z}
\right]dx\,dy\,dz,
\]
which, by Green's preliminary formula, reduces to
\[
-\iint f\frac{d\dfrac{1}{r}}{dn}\,d\sigma
\]
and so is equal to $4\pi(\lambda'-\lambda)$. For since $f$ is constant on the two surfaces of integration, we are brought back to Gauss's integral.

It follows that the integral (6) is independent of the position of $\mathrm{A}$. Suppose now that $\lambda'=\lambda+d\lambda$. The volume element $dx\,dy\,dz$ reduces to
\[
d\sigma\,dn=\frac{d\sigma\,d\lambda}{\sqrt{\left(\frac{\partial f}{\partial x}\right)^2+\left(\frac{\partial f}{\partial y}\right)^2+\left(\frac{\partial f}{\partial z}\right)^2}},
\]
since
\[
\frac{df}{dn}=\sqrt{\left(\frac{\partial f}{\partial x}\right)^2+\left(\frac{\partial f}{\partial y}\right)^2+\left(\frac{\partial f}{\partial z}\right)^2}.
\]

\Folio{184}%
On dropping the factor $d\lambda$, the integral (6) then reduces to
\[
\tag{7}
\iint\frac{\dfrac{\partial^2f}{\partial x^2}+\dfrac{\partial^2f}{\partial y^2}+\dfrac{\partial^2f}{\partial z^2}}{\sqrt{\left(\dfrac{\partial f}{\partial x}\right)^2+\left(\dfrac{\partial f}{\partial y}\right)^2+\left(\dfrac{\partial f}{\partial z}\right)^2}}\,\frac{d\sigma}{r}.
\]

On the other hand, we can also write the integral (5) as
\[
\tag{8}
\iint\sqrt{\left(\frac{\partial f}{\partial x}\right)^2+\left(\frac{\partial f}{\partial y}\right)^2+\left(\frac{\partial f}{\partial z}\right)^2}\,\frac{d\sigma}{r}.
\]

Thus the integrals (7) and (8) are independent of the position of $\mathrm{A}$ inside $\mathrm{S}$. It follows (§~11) that the quotient
\[
\frac{\dfrac{\partial^2f}{\partial x^2}+\dfrac{\partial^2f}{\partial y^2}+\dfrac{\partial^2f}{\partial z^2}}{\left(\dfrac{\partial f}{\partial x}\right)^2+\left(\dfrac{\partial f}{\partial y}\right)^2+\left(\dfrac{\partial f}{\partial z}\right)^2}
\]
is constant on each surface and is therefore a function of $f(x,y,z)$.

It is now easy to finish the proof. From the relation
\[
\tag{9}
\frac{\Delta f}{\left(\dfrac{\partial f}{\partial x}\right)^2+\left(\dfrac{\partial f}{\partial y}\right)^2+\left(\dfrac{\partial f}{\partial z}\right)^2}=\mathrm{F}(f),
\]
we see at once that there is a function $\mathrm{V}$ of $f$ satisfying Laplace's equation. Indeed, put
\[
\mathrm{V}=\psi(f);
\]
on calculating $\Delta\mathrm{V}$ we find at once
\[
\Delta\mathrm{V}=\frac{d^2\psi}{df^2}\left[
\left(\frac{\partial f}{\partial x}\right)^2+\left(\frac{\partial f}{\partial y}\right)^2+\left(\frac{\partial f}{\partial z}\right)^2\right]
+\frac{d\psi}{df}\Delta f.
\]

The equation $\Delta\mathrm{V}=0$ is therefore equivalent to
\[
\frac{\Delta f}{\left(\dfrac{\partial f}{\partial x}\right)^2+\left(\dfrac{\partial f}{\partial y}\right)^2+\left(\dfrac{\partial f}{\partial z}\right)^2}
=-\frac{\dfrac{d^2\psi}{df^2}}{\dfrac{d\psi}{df}},
\]
and the necessary and sufficient condition for us to be able to find
\Folio{185}%
a function $\psi(f)$ satisfying this relation is that the identity (9) hold.

We can therefore put the equation of the family of surfaces
\[
f(x,y,z)=\lambda
\]
in the form
\[
\mathrm{V}(x,y,z)=\mathrm{C},
\]
and so we are back at the preceding theorem. One objection does arise, however. In the present case we know nothing about how the function $\mathrm{V}(x,y,z)$ behaves at infinity. But this matters little if we take care to modify the argument of the preceding paragraph as follows. Consider two closed surfaces $\mathrm{S}$ and $\mathrm{S}'$
\[
\mathrm{V}(x,y,z)=\mathrm{C},\qquad \mathrm{V}(x,y,z)=\mathrm{C}';
\]
where we suppose $\mathrm{S}$ to lie inside $\mathrm{S}'$.

Let $\mathrm{A}$ be a point between these two surfaces. By the classical formula we shall have
\[
\begin{aligned}
\mathrm{V}_{\mathrm{A}}={}&\frac{1}{4\pi}\iint\limits_{\mathrm{S}}\left(\mathrm{V}\frac{d\dfrac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{V}}{dn}\right)d\sigma\\
&+\frac{1}{4\pi}\iint\limits_{\mathrm{S}'}\left(\mathrm{V}\frac{d\dfrac{1}{r}}{dn}-\frac{1}{r}\frac{d\mathrm{V}}{dn}\right)d\sigma;
\end{aligned}
\]
in the first integral we take the derivative toward the outside of the surface, and in the second toward the inside. But since $\mathrm{V}$ is constant on the surfaces of integration, the preceding formula reduces to
\[
\mathrm{V}_{\mathrm{A}}=-\frac{1}{4\pi}\iint\limits_{\mathrm{S}}\frac{1}{r}\frac{d\mathrm{V}}{dn}\,d\sigma+\mathrm{C}'
-\frac{1}{4\pi}\iint\limits_{\mathrm{S}'}\frac{1}{r}\frac{d\mathrm{V}}{dn}\,d\sigma,
\]

Now the second integral, the one over the surface $\mathrm{S}'$, is by hypothesis independent of the position of $\mathrm{A}$. Hence $\mathrm{V}_{\mathrm{A}}$, which, apart from an additive constant, reduces to
\[
-\frac{1}{4\pi}\iint\frac{1}{r}\frac{d\mathrm{V}}{dn}\,d\sigma,
\]
represents the potential at the point $\mathrm{A}$ of the action exerted by the
\Folio{186}%
layer of density $-\dfrac{1}{4\pi}\dfrac{d\mathrm{V}}{dn}$ spread over $\mathrm{S}$. The surfaces
\[
\mathrm{V}(x,y,z)=\mathrm{const.}
\]
outside the surface $\mathrm{S}$ are therefore the level surfaces for this layer. This is what we wished to prove.

\Para{14.} Let us apply this to the case where the family of surfaces in question is a family of confocal ellipsoids,
\[
\frac{x^2}{a^2+\lambda}+\frac{y^2}{b^2+\lambda}+\frac{z^2}{c^2+\lambda}=1.
\]

If for given values of $x$, $y$, $z$ we denote the largest root of this equation by $\lambda$, we have to calculate
\[
\sqrt{\left(\frac{\partial\lambda}{\partial x}\right)^2+\left(\frac{\partial\lambda}{\partial y}\right)^2+\left(\frac{\partial\lambda}{\partial z}\right)^2}.
\]

Now, differentiating successively with respect to $x$, $y$, $z$, we find at once $\dfrac{\partial\lambda}{\partial x}$, $\dfrac{\partial\lambda}{\partial y}$, $\dfrac{\partial\lambda}{\partial z}$ and finally, for the preceding expression,
\[
\frac{2}{\sqrt{\dfrac{x^2}{(a^2+\lambda)^2}+\dfrac{y^2}{(b^2+\lambda)^2}+\dfrac{z^2}{(c^2+\lambda)^2}}}.
\]

In particular, for the ellipsoid corresponding to $\lambda=0$, the law of density, if we suppose the density inversely proportional to the distance to the infinitely close surface, can be represented by
\[
\frac{1}{\sqrt{\dfrac{x^2}{a^4}+\dfrac{y^2}{b^4}+\dfrac{z^2}{c^4}}}.
\]

I say that such a layer exerts no action on an interior point. To prove this we shall use the following device. Imagine a second ellipsoid homothetic to the first, concentric with it and outside it, and suppose the space between these two surfaces filled with matter of constant density $\delta$. This mass will exert no action on an interior point $\mathrm{A}$. To see this, we need only consider a cone of infinitely small
\Folio{187}%
aperture $d\Sigma$ with vertex at the point $\mathrm{A}$. We know that two homothetic ellipsoids cut off equal segments on the same secant. That is, if $r_1$ and $r'_1$, $r_2$ and $r'_2$ denote the respective distances from the point $\mathrm{A}$ to the points where a secant through it meets the two ellipsoids, we shall have $r_1-r_2=r'_1-r'_2$. It follows at once from this property that the two masses cut out of the attracting volume by the elementary cone will exert equal attractions on the point $\mathrm{A}$, given by
\[
\delta\,d\Sigma\int dr=\delta\,d\Sigma(r_1-r_2)=\delta\,d\Sigma(r'_1-r'_2).
\]

Now let $1+\alpha$ be the ratio of similitude of the two ellipsoids, $\alpha$ being very small. Call $p$ the perpendicular dropped from the center to the tangent plane at the element $d\sigma$ of the first ellipsoid. The cone with vertex $\mathrm{A}$ and base $d\sigma$ will cut out of the attracting volume an elementary volume equal to
\[
p\alpha\,d\sigma,
\]
since $p\alpha$ will be the distance between two corresponding tangent planes of the two homothetic ellipsoids. The mass of this element will therefore be
\[
p\alpha\delta\,d\sigma,
\]
and the surface density on the ellipsoid, as we explained (§~10), will be proportional to $p$. Now we have
\[
p=\frac{1}{\sqrt{\dfrac{x^2}{a^4}+\dfrac{y^2}{b^4}+\dfrac{z^2}{c^4}}}.
\]

We thus come back to the layer we found above. For such a layer, whose action on an interior point is zero, the level surfaces outside will, by Mr.~Bertrand's theorem, be ellipsoids confocal with the ellipsoid over which the layer in question is spread. This remarkable proposition is due to Poisson.

\Unit{7.IV}
\Folio{188}%
\begin{headc}
\textbf{IV. --- Mr.~Robin's method for finding a layer\\
that has no action on an interior point.}
\end{headc}

\Para{15.} We shall end this chapter by looking for the layer that is spread over a convex surface and has no action on an interior point. From what we said above (§~11), this layer is unique apart from a constant factor by which we may multiply the density at every point of the surface. The problem is of the greatest interest, for it comes down to the problem of the distribution of electricity. Of the various methods proposed for solving it, one of the most elegant is Mr.~Robin's (\emph{Comptes rendus des séances de l'Académie des Sciences}, vol.~CIV, p.~1834). We shall give his method, first proving a preliminary formula he found in his remarkable thesis on the problem of the distribution of electricity\footnote{G.~\textsc{Robin}, \emph{Annales de l'École Normale}, 1886 (supplement).}.

\Para{16.} Consider, then, a layer spread over a closed convex surface and exerting no action on an interior point. At a fixed point $m$ on the surface I draw the normal $n$ and on this line, \emph{inside} the surface, I take a point $m_1$ infinitely close to $m$. The action of the layer on the point $m_1$ is zero. Let us evaluate the component along $mm_1$ of the action of the layer on the point $m$. It will be given by the integral
\[
\tag{10}
\iint\frac{\rho\cos\varphi}{r^2}\,d\sigma,
\]
where $\varphi$ denotes the angle between the normal $mm_1$ and the line joining the point $m$ to the element $d\sigma$. (We must take care not to confuse this angle with the one we denoted by the same letter in an earlier chapter.) The preceding integral has a perfectly definite meaning. To see this, take the point $m$ as origin and introduce polar coordinates, in which the element no longer becomes infinite. Similarly, if $\varphi_1$ denotes the angle between $m_1m$ and the line joining the point $m_1$ to the element $d\sigma$, the integral
\Folio{189}%
\[
\tag{11}
\iint\frac{\rho\cos\varphi_1}{r_1^2}\,d\sigma
\]
will give the projection on $m_1m$ of the action of the layer at $m_1$. By hypothesis this integral will therefore vanish. Let us form the sum of the integrals (10) and (11). It is easy to evaluate. Indeed, divide the surface into two parts, one of which is the infinitely small area $\Sigma$ cut out around $m$ by a sphere of infinitely small radius $r'$, though this radius is infinitely large compared with the distance $mm_1$. The sum of the integrals (10) and (11) over the portion of the surface outside the area $\Sigma$ is infinitely small. For, once the radius $r'$ is fixed, the action of this portion of the surface on $m_1$ varies continuously as $m_1$ comes indefinitely close to $m$. It remains to evaluate the sum for the area $\Sigma$. The integral (10) obviously has an infinitely small value. The integral (11) gives, to within an infinitesimal, the product of $\rho_m$ and the solid angle subtended at the point $m_1$ by the area $\Sigma$. We see this clearly if we introduce the angle $\psi$ between the normal to the element $d\sigma$ and the line joining this element to the point $m_1$. We can write the integral as
\[
\iint\rho\,\frac{\cos\varphi_1}{\cos\psi}\,\frac{\cos\psi\,d\sigma}{r_1^2}
\]
and if we denote by $\rho_m$ the value of $\rho$ at the point $m$, this expression will differ very little from
\[
\rho_m\iint\frac{\cos\varphi_1}{\cos\psi}\,\frac{\cos\psi\,d\sigma}{r_1^2}.
\]

Now $\dfrac{\cos\varphi_1}{\cos\psi}$ is very close to unity, so we are brought back to
\[
\rho_m\iint\frac{\cos\psi\,d\sigma}{r_1^2}.
\]

This time we have Gauss's integral. The multiplier of $\rho_m$ is the solid angle subtended at the point $m_1$ by the area $\Sigma$. It is therefore very close to $2\pi$, and we arrive at last at the formula
\[
\tag{12}
\rho_m=\frac{1}{2\pi}\iint\frac{\rho\cos\varphi}{r^2}\,d\sigma,
\]
since, as we said, the integral (11) is zero. This is a
\Folio{190}%
functional equation satisfied by the density $\rho$, considered as a function of position on the surface, when this density corresponds to a layer that has no action on an interior point.

\emph{Apart from a constant factor, this functional equation completely determines the density} $\rho$. To see this, let us go over the preceding argument again, without relying, of course, on the fact that the integral (11) is zero. If we assume that equation (12) holds, we reach precisely the conclusion that the integral (11) is zero or, to speak more rigorously, that it is infinitely small if the point $m_1$ is infinitely close to the surface. This is enough to prove that $\rho$ represents the density of a layer that has no action on an interior point. Indeed, consider the surface $\mathrm{S}'$ parallel to the given convex surface $\mathrm{S}$, obtained by laying off a constant infinitely small length along the inward normal. At each point of $\mathrm{S}'$ the derivative $\dfrac{d\mathrm{V}}{dn}$ of the potential due to the layer spread over $\mathrm{S}$ is infinitely small. Now by Green's preliminary formula, in which we put $\mathrm{U}=\mathrm{V}$, we have
\[
\iiint\left[
\left(\frac{\partial\mathrm{V}}{\partial x}\right)^2+
\left(\frac{\partial\mathrm{V}}{\partial y}\right)^2+
\left(\frac{\partial\mathrm{V}}{\partial z}\right)^2\right]dx\,dy\,dz
=-\iint\mathrm{V}\frac{d\mathrm{V}}{dn}\,d\sigma,
\]
where the triple integral is taken over the volume bounded by $\mathrm{S}'$ and the double integral over this surface. Now $\dfrac{d\mathrm{V}}{dn}$ is infinitely small, so the same will be true of the partial derivatives $\dfrac{\partial\mathrm{V}}{\partial x}$, $\dfrac{\partial\mathrm{V}}{\partial y}$, $\dfrac{\partial\mathrm{V}}{\partial z}$ at every point of the interior. Since these expressions are independent of the surface $\mathrm{S}'$ and as small as we please, they are exactly zero, and so $\mathrm{V}$ is constant in the interior. The layer of density $\rho$ spread over $\mathrm{S}$ therefore has no action on an interior point. This is what we wished to prove.

Let us make the further important observation that the density $\rho$ of a layer that has no action on an interior point cannot vanish at any point of the convex surface $\mathrm{S}$. This is what Mr.~Robin's functional equation shows. Indeed, since $\cos\varphi$ is always positive, the elements of the integral (12) are all positive, so we cannot have $\rho_m=0$. There will certainly be some positive number below which the density $\rho$ will never fall.

\Folio{191}%
\Para{17.} We are now in a position to solve the problem we set ourselves. Take \emph{any} function $f$ that is well defined, finite, and continuous at every point of $\mathrm{S}$. To be definite, we shall suppose this function positive at every point of the surface. I form the sequence of integrals
\[
\begin{array}{r@{}l}
f_1&\displaystyle{}=\frac{1}{2\pi}\iint\frac{f\cos\varphi}{r^2}\,d\sigma,\\\noalign{\vskip 5pt}
f_2&\displaystyle{}=\frac{1}{2\pi}\iint\frac{f_1\cos\varphi}{r^2}\,d\sigma,\\\noalign{\vskip 5pt}
\multicolumn{2}{c}{\makebox[8.0em]{\dotfill,}}\\\noalign{\vskip 5pt}
f_n&\displaystyle{}=\frac{1}{2\pi}\iint\frac{f_{n-1}\cos\varphi}{r^2}\,d\sigma.
\end{array}
\]

The first equation gives a function $f_1$ of the arbitrary point $m$ on the surface. With this function we form the second integral, and so on. The angle $\varphi$ has the same meaning as in the preceding paragraph. It is the angle that the line $r$ from $m$ to the element $d\sigma$ makes with the inward normal at $m$. We shall prove that \emph{$f_n$ tends to the density $\rho$ of a layer that has no action on an interior point}.

We can write
\[
f_1=\frac{1}{2\pi}\iint\frac{f}{\rho}\,\frac{\rho\cos\varphi}{r^2}\,d\sigma.
\]

Let $\mathrm{A}$ be the maximum and $\mathrm{B}$ the minimum of the ratio $\dfrac{f}{\rho}$. Following the same idea we used above with Mr.~C.~Neumann, let us divide the surface $\mathrm{S}$ into two parts. In one, $\alpha$, the value of $\dfrac{f}{\rho}$ is greater than $\dfrac{\mathrm{A}+\mathrm{B}}{2}$, and in the other, $\beta$, this value will be less than or equal to $\dfrac{\mathrm{A}+\mathrm{B}}{2}$. We shall have
\[
\begin{aligned}
2\pi f_1&\leqq\mathrm{A}\iint\limits_\alpha\frac{\rho\cos\varphi}{r^2}\,d\sigma
+\frac{\mathrm{A}+\mathrm{B}}{2}\iint\limits_\beta\frac{\rho\cos\varphi}{r^2}\,d\sigma,\\
2\pi f_1&\geqq\frac{\mathrm{A}+\mathrm{B}}{2}\iint\limits_\alpha\frac{\rho\cos\varphi}{r^2}\,d\sigma
+\mathrm{B}\iint\limits_\beta\frac{\rho\cos\varphi}{r^2}\,d\sigma,
\end{aligned}
\]
\Folio{192}%
which we can also write as
\[
\begin{aligned}
2\pi f_1&\leqq\mathrm{A}\iint\limits_{\mathrm{S}}\frac{\rho\cos\varphi}{r^2}\,d\sigma
-\frac{\mathrm{A}-\mathrm{B}}{2}\iint\limits_\beta\frac{\rho\cos\varphi}{r^2}\,d\sigma,\\
2\pi f_1&\geqq\mathrm{B}\iint\limits_{\mathrm{S}}\frac{\rho\cos\varphi}{r^2}\,d\sigma
+\frac{\mathrm{A}-\mathrm{B}}{2}\iint\limits_\alpha\frac{\rho\cos\varphi}{r^2}\,d\sigma.
\end{aligned}
\]

Now we have seen that $\displaystyle\iint\limits_{\mathrm{S}}\frac{\rho\cos\varphi}{r^2}\,d\sigma=2\pi\rho$.

Put
\[
\iint\limits_\alpha\frac{\rho\cos\varphi}{r^2}\,d\sigma=\theta_\alpha,
\qquad \iint\limits_\beta\frac{\rho\cos\varphi}{r^2}\,d\sigma=\theta_\beta.
\]

We shall therefore have
\[
\begin{aligned}
\frac{f_1}{\rho}&\leqq\mathrm{A}-\frac{\mathrm{A}-\mathrm{B}}{2}\,\frac{\theta_\beta}{2\pi\rho},\\
\frac{f_1}{\rho}&\geqq\mathrm{B}+\frac{\mathrm{A}-\mathrm{B}}{2}\,\frac{\theta_\alpha}{2\pi\rho}.
\end{aligned}
\]

We have two bounds between which $\dfrac{f_1}{\rho}$ lies for a point $m$ on the surface. For another point $m'$ we would have similar inequalities
\[
\begin{aligned}
\frac{f'_1}{\rho'}&\leqq\mathrm{A}-\frac{\mathrm{A}-\mathrm{B}}{2}\,\frac{\theta'_\beta}{2\pi\rho'},\\
\frac{f'_1}{\rho'}&\geqq\mathrm{B}+\frac{\mathrm{A}-\mathrm{B}}{2}\,\frac{\theta'_\alpha}{2\pi\rho'},
\end{aligned}
\]
where the primes indicate that we take the functions and the integrals $\theta$ at the point $m'$.

From the preceding inequalities we find
\[
\begin{aligned}
\frac{f_1}{\rho}-\frac{f'_1}{\rho'}&\leqq\mathrm{A}-\mathrm{B}-\frac{\mathrm{A}-\mathrm{B}}{2}\left(\frac{\theta_\beta}{2\pi\rho}+\frac{\theta'_\alpha}{2\pi\rho'}\right),\\
\frac{f_1}{\rho}-\frac{f'_1}{\rho'}&\geqq\mathrm{B}-\mathrm{A}+\frac{\mathrm{A}-\mathrm{B}}{2}\left(\frac{\theta_\alpha}{2\pi\rho}+\frac{\theta'_\beta}{2\pi\rho'}\right).
\end{aligned}
\]

Now it is obvious that
\[
\frac{\theta_\beta}{4\pi\rho}+\frac{\theta'_\alpha}{4\pi\rho'}<1
\qquad(\alpha+\beta=\mathrm{S}),
\]
\Folio{193}%
since each term is less than $\dfrac{1}{2}$. Moreover, this sum will stay above a positive number less than unity. The same is true of
\[
\frac{\theta_\alpha}{4\pi\rho}+\frac{\theta'_\beta}{4\pi\rho'}.
\]

Finally, we conclude that
\[
\left|\frac{f_1}{\rho}-\frac{f'_1}{\rho'}\right|<\mu(\mathrm{A}-\mathrm{B})
\qquad(0<\mu<1).
\]

If, then, $\mathrm{A}_1$ and $\mathrm{B}_1$ denote the maximum and minimum of $\dfrac{f_1}{\rho}$, we shall have
\[
\mathrm{A}_1-\mathrm{B}_1<\mu(\mathrm{A}-\mathrm{B}),
\]
and in general, if $\mathrm{A}_n$, $\mathrm{B}_n$ denote the maximum and minimum of $\dfrac{f_n}{\rho}$, we have
\[
\mathrm{A}_n-\mathrm{B}_n<\mu^n(\mathrm{A}-\mathrm{B}).
\]

If, then, $f_n$ tends to a limit for each point $m$ of the surface, it is clear that the quotient
\[
\frac{f_n}{\rho}
\]
tends to a constant, since the difference between its maximum and minimum tends to zero as $n$ increases indefinitely.

But the preceding inequality itself \emph{shows that $f_n$ tends to a limit}. Indeed, we can write
\[
f_n=\frac{1}{2\pi}\iint\frac{f'_{n-1}}{\rho'}\,\frac{\rho'\cos\varphi}{r^2}\,d\sigma,
\]
using primes under the integral sign to show explicitly that the functions refer to the element $d\sigma$. Hence
\[
f_n-f_{n-1}=\frac{1}{2\pi}\iint\left[\frac{f'_{n-1}}{\rho'}-\frac{f_{n-1}}{\rho}\right]\frac{\rho'\cos\varphi}{r^2}\,d\sigma,
\]
since
\[
\rho=\frac{1}{2\pi}\iint\frac{\rho'\cos\varphi}{r^2}\,d\sigma;
\]
but
\[
\left|\frac{f'_{n-1}}{\rho'}-\frac{f_{n-1}}{\rho}\right|<\mu^{n-1}(\mathrm{A}-\mathrm{B});
\]
\Folio{194}%
we thus have
\[
|f_n-f_{n-1}|<\mu^{n-1}\rho(\mathrm{A}-\mathrm{B})<\mu^{n-1}\rho_0(\mathrm{A}-\mathrm{B}),
\]
where $\rho_0$ denotes the maximum of $\rho$.

If we now write
\[
f_n=f_0+(f_1-f_0)+\ldots+(f_n-f_{n-1}),
\]
we see that the limit of $f_n$ does indeed exist and may be regarded as the sum of a series whose terms decrease like those of a decreasing geometric progression.

We have therefore proved that
\[
\lim f_n=\mathrm{C}\rho\qquad(\text{for }n=\infty),
\]
where $\mathrm{C}$ is a constant. Moreover, this constant $\mathrm{C}$ cannot be zero, whatever the initial function $f$ may be, since in particular, if we took $f=\rho$, we would have $\mathrm{C}=1$. Thus the preceding method gives us the density of the layer that has no action on an interior point.

\ornament

\clearpage
\Unit{c8}
\Folio{195}%
\ChapHead{CHAPTER VIII.}{INTEGRATION OF SERIES. --- POWER SERIES.}

\Unit{8.I}
\begin{headc}\textbf{I. --- Uniformly convergent series.}\end{headc}

\Para{1.} Functions so often occur in analysis in the form of series that it would be extremely useful to have rules for integrating or differentiating a function given in this way. Unfortunately, we know little about the subject in general. Still, the study of these questions has led to a precise account of the particular kind of convergence that certain series depending on an arbitrary parameter have. Let
\[
u_0(x)+u_1(x)+\ldots+u_n(x)+\ldots
\]
be a series whose terms are continuous functions of a variable $x$. We suppose the series converges when
\[
a\leqq x\leqq b.
\]

We shall say that it is \emph{uniformly convergent in this interval} if, given a number $\varepsilon$ in advance, we can take $n$ so large that the remainder of the series
\[
\mathrm{R}_n(x)=u_{n+1}(x)+\ldots
\]
corresponding to this number $n$ is less than $\varepsilon$ in absolute value, \emph{whatever the value of $x$ in the interval $(a,b)$ may be}. In other words, the approximation must be independent of the particular value of $x$ we are considering.

It is easy to give examples of series that converge in an interval but do not converge uniformly. Take, for example, the
\Folio{196}%
series
\[
x^2+\frac{x^2}{1+x^2}+\frac{x^2}{(1+x^2)^2}+\ldots+\frac{x^2}{(1+x^2)^n}+\ldots;
\]
it converges for every value of $x$, but it does not converge uniformly in an interval containing the value $x=0$. Indeed,
\[
\mathrm{R}_n(x)=\frac{1}{(1+x^2)^{n-1}},
\]
and we cannot fix $n$ so that $\mathrm{R}_n(x)$ will be less than $\varepsilon$ when $x$ may be as close to zero as we please.

\Para{2.} Now that we have established what we mean by uniform convergence, we can make a few remarks about the function represented by the series. They are as simple as they are important.

First of all, \emph{the function $f(x)$ represented by the series, uniformly convergent in the interval $(a,b)$,}
\[
f(x)=u_0(x)+u_1(x)+\ldots+u_n(x)+\ldots,
\]
\emph{whose terms are continuous functions of $x$, will itself be a continuous function in this interval.}

Let us write
\[
f(x)=u_0+u_1+\ldots+u_n+\mathrm{R}_n.
\]

By hypothesis we can take $n$ large enough to have $\lvert\mathrm{R}_n\rvert<\varepsilon$, where $x$ is arbitrary in the interval $(a,b)$ and $\varepsilon$ denotes a quantity given in advance, as small as we please. Thus
\[
f(x')-f(x)=u'_0+u'_1+\ldots+u'_n-(u_0+u_1+\ldots+u_n)+\mathrm{R}'_n-\mathrm{R}_n,
\]
whatever $x$ and $x'$ may be, with
\[
\lvert\mathrm{R}'_n-\mathrm{R}_n\rvert<2\varepsilon.
\]

On the other hand, the function $u_0+u_1+\ldots+u_n$ is continuous, since it is made up of only finitely many terms. We can therefore take $x'$ so close to $x$ that the difference
\[
(u'_0+u'_1+\ldots+u'_n)-(u_0+u_1+\ldots+u_n)
\]
\Folio{197}%
is less than $\varepsilon$ in absolute value, and consequently
\[
\lvert f(x')-f(x)\rvert<3\varepsilon,
\]
if $x'$ is sufficiently close to $x$. The function is therefore continuous.

\Para{3.} Next let us show that \emph{we can integrate the function by adding up the integrals of the individual terms of the series}.

First we have
\[
\int_\alpha^\beta f(x)\,dx=\int_\alpha^\beta u_0\,dx+\ldots+\int_\alpha^\beta u_n\,dx+\int_\alpha^\beta\mathrm{R}_n(x)\,dx,
\]
where $\alpha$ and $\beta$ lie in the interval $(a,b)$. But with $n$ still fixed in the same way,
\[
\left|\int_\alpha^\beta\mathrm{R}_n(x)\,dx\right|<\varepsilon\lvert\beta-\alpha\rvert,
\]
where $\varepsilon$ is as small as we please. It follows that the series
\[
\int_\alpha^\beta u_0\,dx+\ldots+\int_\alpha^\beta u_n\,dx+\ldots
\]
converges and has the limit $\displaystyle\int_\alpha^\beta f(x)\,dx$. Thus we can integrate by integrating each term of the series and adding up these integrals.

When it comes to \emph{differentiating $f(x)$}, the rule is no longer so simple. Suppose the functions $u$ have derivatives that are themselves continuous. The series
\[
\frac{du_0}{dx}+\frac{du_1}{dx}+\ldots+\frac{du_n}{dx}+\ldots
\]
need not converge. Take, for example, the series corresponding to $u_n=\dfrac{\sin(n^2x)}{n^2}$. But \emph{if it converges uniformly in the interval $(a,b)$, we can assert that in this interval it represents the derivative of the function $f(x)$.}

\Folio{198}%
Indeed, let
\[
\varphi(x)=\frac{du_0}{dx}+\frac{du_1}{dx}+\ldots+\frac{du_n}{dx}+\ldots;
\]
by the theorem we have just proved, we shall have
\[
\int_\alpha^x\varphi(x)\,dx=(u_0-u_0^\alpha)+(u_1-u_1^\alpha)+\ldots+(u_n-u_n^\alpha)+\ldots,
\]
where $u_n^\alpha$ denotes the value of $u_n(x)$ for $x=\alpha$. Now the series on the right represents the difference of the series
\[
u_0+u_1+\ldots+u_n+\ldots
\]
and
\[
u_0^\alpha+u_1^\alpha+\ldots+u_n^\alpha+\ldots.
\]

Consequently
\[
f(x)-\int_\alpha^x\varphi(x)\,dx=u_0^\alpha+u_1^\alpha+\ldots+u_n^\alpha+\ldots,
\]
which shows that $f(x)$ does indeed have the derivative $\varphi(x)$.

The notion of uniform convergence applies to functions of any number of variables. Take, for instance, a series
\[
u(x,y)=u_0(x,y)+u_1(x,y)+\ldots+u_n(x,y)+\ldots
\]
whose terms are continuous functions of the two variables $x$ and $y$ when the point $(x,y)$ lies inside a contour $\mathrm{A}$. The series will converge uniformly inside this contour if we can take $n$ large enough for the remainder of the series corresponding to the number $n$ to be less than a quantity $\varepsilon$ given in advance, wherever the point $(x,y)$ may lie inside the contour $\mathrm{A}$. The theorem on integration extends at once. If $\Sigma$ denotes an area contained in $\mathrm{A}$, we shall have
\[
\iint u(x,y)\,dx\,dy=\iint u_0(x,y)\,dx\,dy+\ldots+\iint u_n(x,y)\,dx\,dy+\ldots,
\]
the double integrals being taken over the area $\Sigma$.

We shall go no further into these general questions. We are now going to apply what we have said to a class of series that play
\Folio{199}%
a leading part in the theory of functions. I mean series arranged in positive integral powers of the variable.

\Unit{8.II}
\begin{headc}\textbf{II. --- Series ordered according to the integral and increasing powers of the variable.}\end{headc}

\Para{5.}\Slp{p199a} Maclaurin's formula leads us to consider series arranged in positive integral powers of the variable. Let us take such a series \emph{a priori}
\[
\tag{1}
a_0+a_1x+a_2x^2+\ldots+a_nx^n+\ldots,
\]
where the $a$'s denote constants. Abel gave two important propositions on these series. In general we shall denote by $\mathrm{A}$ the absolute value of $a$ and by $\mathrm{X}$ the absolute value of $x$. Abel's first theorem is as follows.

\emph{If, for some value $x_0$ of $x$, we have, whatever $n$ may be,}
\[
\mathrm{A}_n\mathrm{X}_0^n<\mathrm{M},
\]
\emph{where $\mathrm{M}$ is a fixed number, the series will converge for every value of $x$ less than $\mathrm{X}_0$ in absolute value.}

Indeed, I say that the series of positive terms
\[
\mathrm{A}_0+\mathrm{A}_1\mathrm{X}+\ldots+\mathrm{A}_n\mathrm{X}^n+\ldots
\]
will converge if $\mathrm{X}<\mathrm{X}_0$. We see this at once on observing that the terms of this series are smaller than those of the plainly convergent series
\[
\mathrm{M}+\mathrm{M}\left(\frac{\mathrm{X}}{\mathrm{X}_0}\right)+\ldots+\mathrm{M}\left(\frac{\mathrm{X}}{\mathrm{X}_0}\right)^n+\ldots,
\]
Thus the series (1) converges when we replace each term by its absolute value, provided
\[
\lvert x\rvert<\mathrm{X}_0;
\]
hence the series itself converges. If we call a series \emph{absolutely convergent} when the series of the absolute values of its terms converges, we can say that the series converges absolutely for every value of $x$ whose absolute value is less than $\mathrm{X}_0$.

\Folio{200}%
An interesting special case arises when the series converges for $x=x_0$. In this case $\mathrm{A}_n\mathrm{X}_0^n$ clearly tends to zero as $n$ increases indefinitely, and we can apply the preceding theorem. Thus if the series converges for $x=x_0$, it converges for every value of $x$ such that $\lvert x\rvert<\lvert x_0\rvert$.

To be definite, let $x_0$ be positive. If the series (1) converges for $x=x_0$, it follows from what we have just seen that it will converge for every positive value of $x$ less than $x_0$. We shall now show, following Abel\footnote{\textsc{Abel}, \emph{Œuvres complètes}, vol.~I (Mémoire sur la formule du binôme).}, that \emph{this series converges uniformly in the interval $(-l,x_0)$}, where the positive quantity $l$ is less than $x_0$.

\Para{6.} To prove this important theorem, let us first prove a preliminary lemma.

\emph{Take any number of decreasing positive quantities}
\[
\varepsilon_0,\quad\varepsilon_1,\quad\ldots,\quad\varepsilon_p,
\]
\emph{and as many arbitrary real quantities}
\[
u_0,\quad u_1,\quad\ldots,\quad u_p.
\]

\emph{Suppose that the sums}
\[
\begin{array}{@{}l@{}}
s_0=u_0,\\
s_1=u_0+u_1,\\
s_2=u_0+u_1+u_2,\\
\dotfill,\\
s_p=u_0+u_1+\ldots+u_p
\end{array}
\]
\emph{all lie between two numbers $\mathrm{A}$ and $\mathrm{B}$. I say that the sum}
\[
\tag{2}
\varepsilon_0u_0+\varepsilon_1u_1+\ldots+\varepsilon_pu_p
\]
\emph{will lie between $\mathrm{A}\varepsilon_0$ and $\mathrm{B}\varepsilon_0$.}

Indeed, we can write
\[
u_0=s_0,\qquad u_1=s_1-s_0,\qquad\ldots,\qquad u_p=s_p-s_{p-1};
\]
\Folio{201}%
so the sum (2) will be equal to
\[
s_0(\varepsilon_0-\varepsilon_1)+s_1(\varepsilon_1-\varepsilon_2)+\ldots+s_{p-1}(\varepsilon_{p-1}-\varepsilon_p)+s_p\varepsilon_p.
\]

All the differences in parentheses are positive. If we replace the $s$'s by $\mathrm{A}$ or by $\mathrm{B}$, we get lower and upper bounds for the sum (2). This gives us
\[
\mathrm{A}\varepsilon_0<\varepsilon_0u_0+\ldots+\varepsilon_pu_p<\mathrm{B}\varepsilon_0,
\]
which proves the lemma as stated\footnote{From this lemma of Abel's, Mr.~Bonnet deduced an important form of the integral
\[
\int_a^b f(x)\varphi(x)\,dx\qquad(a<b),
\]
assuming that $\varphi(x)$ varies in the same direction all the way from $a$ to $b$. Suppose $\varphi(x)$ is positive and decreasing as $x$ varies from $a$ to $b$.\par
This integral is the limit of the sum
\[
f(a)\varphi(a)(x_1-a)+\ldots.
\]
Now by Abel's lemma this sum lies between
\[
\mathrm{A}\varphi(a)\quad\text{and}\quad\mathrm{B}\varphi(a),
\]
where $\mathrm{A}$ and $\mathrm{B}$ denote the least and greatest of the sums
\[
\begin{array}{@{}l@{}}
f(a)(x_1-a),\\
f(a)(x_1-a)+f(x_1)(x_2-x_1),\\
\dotfill,\\
f(a)(x_1-a)+\ldots+f(x_{n-1})(b-x_{n-1}).
\end{array}
\]
Let us pass to the limit. We see that the integral in question will lie between
\[
\mathrm{A}_1\varphi(a)\quad\text{and}\quad\mathrm{B}_1\varphi(a),
\]
where $\mathrm{A}_1$ and $\mathrm{B}_1$ denote the minimum and maximum of
\[
\int_a^x f(x)\,dx,
\]
as $x$ varies between $a$ and $b$. We can therefore write, and this is Mr.~Bonnet's theorem,
\[
\int_a^b f(x)\varphi(x)\,dx=\varphi(a)\int_a^\xi f(x)\,dx\qquad(a<\xi<b).
\]
If $\varphi(x)$ were positive and increasing, we could prove in the same way the formula
\[
\int_a^b f(x)\varphi(x)\,dx=\varphi(b)\int_\xi^b f(x)\,dx\qquad(a<\xi<b).
\]}.

\Folio{202}%
Let us now come to the proof of the theorem. Clearly it will suffice to prove it for the interval $(0,x_0)$. By hypothesis the series
\[
a_0+a_1x_0+\ldots+a_nx_0^n+\ldots
\]
converges. We can therefore take $n$ large enough for
\[
a_nx_0^n+\ldots+a_{n+p}x_0^{n+p}
\]
to lie between $-\alpha$ and $+\alpha$, whatever $p$ may be, where $\alpha$ is a quantity given in advance, as small as we please. Now in the series
\[
a_0+a_1x+\ldots+a_nx^n+\ldots,
\]
we can write the sum of the $p+1$ terms following the $n^{\text{th}}$ term in the form
\[
\tag{3}
a_nx_0^n\left(\frac{x}{x_0}\right)^n+a_{n+1}x_0^{n+1}\left(\frac{x}{x_0}\right)^{n+1}+\ldots+a_{n+p}x_0^{n+p}\left(\frac{x}{x_0}\right)^{n+p}.
\]

Let us apply the preceding lemma, taking for the $\varepsilon$'s the successive powers $\left(\dfrac{x}{x_0}\right)^n$, $\left(\dfrac{x}{x_0}\right)^{n+1}$, $\ldots$ and putting $u_0=a_nx_0^n$, $u_1=a_{n+1}x_0^{n+1}$, $\ldots$. The corresponding sums $s_0$, $s_1$, $\ldots$ will all lie between $-\alpha$ and $+\alpha$. The sum (3) therefore lies between
\[
-\alpha\left(\frac{x}{x_0}\right)^n\quad\text{and}\quad+\alpha\left(\frac{x}{x_0}\right)^n,
\]
and consequently between $-\alpha$ and $+\alpha$. Thus, \emph{whatever the value of $x$ in the interval $(0,x_0)$}, the remainder
\[
\mathrm{R}_n(x)=a_nx^n+a_{n+1}x^{n+1}+\ldots
\]
of the series
\[
a_0+a_1x+\ldots+a_nx^n+\ldots
\]
will lie between $-\alpha$ and $+\alpha$. The series is therefore \emph{uniformly convergent in this interval}. This is Abel's theorem. That illustrious mathematician states it differently, laying particular stress on the following point. As $x$ tends to $x_0$, the limit of the values taken by the power series is precisely the value of the series for $x=x_0$. In our terminology this amounts to saying that uniform convergence extends right up to the limiting value $x_0$ itself. That is what we have just proved.

Abel's theorem is of great interest. The next
\Folio{203}%
remark will show us its full value. Take a series whose terms are continuous functions of $x$,
\[
u_0+u_1+\ldots+u_n+\ldots,
\]
and which converges for values close to $x_0$ and for $x_0$ itself. It may happen that the limit of the values of the series as $x$ tends to $x_0$ is different from the value of the series for $x=x_0$. Take, for instance, the series
\[
\sin x-\frac{\sin 2x}{2}+\frac{\sin 3x}{3}-\ldots;
\]
we shall prove in the next chapter that it represents $\dfrac{x}{2}$ when $x$ lies between $-\pi$ and $+\pi$. When $x$ tends to $\pi$, the limit of the values of the series is clearly $\dfrac{\pi}{2}$. Yet the value of the series itself is different. It is \emph{zero} for $x=\pi$.

\Para{7.} Let us give a few applications of the preceding theorem. When $x$ lies between $-1$ and $+1$, Taylor's formula gives the expansion
\[
\begin{aligned}
(1+x)^m={}&1+mx+\frac{m(m-1)}{1\mathbin{.}2}x^2+\ldots\\
&+\frac{m(m-1)\ldots(m-n+1)}{1\mathbin{.}2\ldots n}x^n+\ldots.
\end{aligned}
\]

As $x$ tends to \emph{one}, the left-hand side tends to $2^m$. For $x=1$, then, the series on the right will represent $2^m$ whenever it converges. This follows from Abel's theorem. We must therefore find out in what cases the series
\[
\tag{4}
1+m+\frac{m(m-1)}{1\mathbin{.}2}+\ldots+\frac{m(m-1)\ldots(m-n+1)}{1\mathbin{.}2\ldots n}+\ldots
\]
converges.

The ratio of a term to the preceding one is
\[
\frac{m-n+1}{n}=\frac{m+1}{n}-1.
\]

\Folio{204}%
Thus if $m+1\leq 0$, the terms cannot go on decreasing indefinitely and the series diverges.

Suppose, then, that $m>-1$. From some sufficiently large value of $n$ on, the ratio of a term to the preceding one will have the absolute value
\[
1-\frac{m+1}{n};
\]
hence the terms will decrease in absolute value. Moreover, they will be alternately positive and negative. We shall therefore have proved that the series converges once we show that the general term tends to \emph{zero}. Take the series of the absolute values of the terms, say
\[
\mathrm{U}_0,\quad\mathrm{U}_1,\quad\ldots,\quad\mathrm{U}_n,\quad\ldots:
\]
we have
\[
\frac{\mathrm{U}_{n+1}}{\mathrm{U}_n}=1-\frac{m+1}{n}.
\]

On the other hand, consider the series
\[
\mathrm{V}_0,\quad\mathrm{V}_1,\quad\ldots,\quad\mathrm{V}_n,\quad\ldots,
\]
where $\mathrm{V}_n=\dfrac{1}{n^{m+1}}$. In this series the ratio of a term to the preceding one is
\[
\begin{aligned}
\frac{\mathrm{V}_{n+1}}{\mathrm{V}_n}&=\left(1+\frac{1}{n}\right)^{-(m+1)}\\
&=1-\frac{m+1}{n}+\frac{(m+1)(m+2)}{1\mathbin{.}2}\,\frac{1}{n^2}\left(1+\frac{\theta}{n}\right)^{-m-3},
\end{aligned}
\]
if we expand by Taylor's formula and stop at the second term. The remainder is positive, so
\[
\frac{\mathrm{V}_{n+1}}{\mathrm{V}_n}>\frac{\mathrm{U}_{n+1}}{\mathrm{U}_n},
\]
an inequality from which we infer at once that
\[
\mathrm{U}_{n+p}<\mathrm{V}_{n+p}\frac{\mathrm{U}_n}{\mathrm{V}_n}.
\]

Keep $n$ fixed and let $p$ increase indefinitely. Then $\mathrm{V}_{n+p}$ tends to zero and so does $\mathrm{U}_{n+p}$.

Thus the general term
\[
\frac{m(m-1)\ldots(m-n+1)}{1\mathbin{.}2\ldots n}\qquad(m+1>0)
\]
\Folio{205}%
tends to zero as $n$ increases indefinitely. To sum up, the series (4) converges and represents $2^m$ when $m$ is greater than $-1$.

Similar considerations will show that the binomial series converges for $x=-1$ when $m$ is positive. The sum of the series is then \emph{zero}.

\Para{8.} Abel gave an interesting rule for multiplying series. It follows very elegantly from his theorem on power series.

Let us first recall the following theorem, due to Cauchy.

If we have two \emph{absolutely} convergent series
\[
\begin{aligned}
\mathrm{S}&=u_0+u_1+u_2+\ldots+u_n+\ldots,\\
\mathrm{S}'&=v_0+v_1+v_2+\ldots+v_n+\ldots,
\end{aligned}
\]
the series
\[
\mathrm{S}''=u_0v_0+(u_0v_1+u_1v_0)+\ldots+(u_0v_n+u_1v_{n-1}+\ldots+u_nv_0)+\ldots
\]
will converge and will equal the product of the first two. The theorem holds even if we assume only that one of the two series converges absolutely, as Mr.~Mertens has shown (\emph{Journal de Crelle}, vol.~79).

In his statement Abel does not assume that the two series $(\mathrm{S})$ and $(\mathrm{S}')$ converge absolutely. The series $\mathrm{S}''$ might then diverge. But---and this is the theorem---\emph{if it converges, it will represent the product of the first two}.

Indeed, let us form the two series
\[
\begin{aligned}
\Sigma&=u_0+u_1x+\ldots+u_nx^n+\ldots,\\
\Sigma'&=v_0+v_1x+\ldots+v_nx^n+\ldots,
\end{aligned}
\]
which by hypothesis converge for $x=1$ and which converge absolutely when $\lvert x\rvert<1$. Applying Cauchy's rule of multiplication, we have
\[
\Sigma\Sigma'=u_0v_0+(u_0v_1+u_1v_0)x+\ldots+(u_0v_n+\ldots+u_nv_0)x^n+\ldots.
\]

We suppose that this last series converges for $x=1$. Its value $\mathrm{S}''$ for $x=1$ is therefore the limit of the values it takes
\Folio{206}%
as $x$ tends to \emph{one}. But $\Sigma\Sigma'$ tends to $\mathrm{S}\mathrm{S}'$, so we shall have
\[
\mathrm{S}\mathrm{S}'=\mathrm{S}''.
\]

The third series is indeed the product of the first two.

\Para{9.} Let us return to the general theory of power series. Such a series
\[
f(x)=a_0+a_1x+\ldots+a_nx^n+\ldots
\]
necessarily converges in a certain interval $(-\mathrm{L},+\mathrm{L})$, with the two endpoints excluded. Moreover, the convergence is uniform in every interval $(\alpha,\beta)$ contained in this one ($\alpha$ and $\beta$ being distinct from $-\mathrm{L}$ and $+\mathrm{L}$). Take in particular the interval $(0,x)$, where $\lvert x\rvert<\mathrm{L}$. The theorem of paragraph (3) allows us to write
\[
\int_0^x f(x)\,dx=a_0x+\frac{a_1x^2}{2}+\ldots+\frac{a_nx^{n+1}}{n+1}+\ldots.
\]

Let us now consider the series formed from the derivatives
\[
\tag{5}
a_1+2a_2x+\ldots+na_nx^{n-1}+\ldots.
\]

I say that this series converges between $-\mathrm{L}$ and $+\mathrm{L}$. Indeed, let $x_0$ be different from the endpoint $+\mathrm{L}$ but as close to it as we please. We shall have
\[
\mathrm{A}_nx_0^n<\mathrm{M},
\]
where $\mathrm{M}$ is independent of $n$. The series
\[
\mathrm{A}_1+2\mathrm{A}_2\mathrm{X}+\ldots+n\mathrm{A}_n\mathrm{X}^{n-1}+\ldots
\]
will converge if $\mathrm{X}<x_0$. For its terms are smaller than those of the plainly convergent series
\[
\frac{\mathrm{M}}{x_0}\left[1+2\,\frac{\mathrm{X}}{x_0}+\ldots+n\left(\frac{\mathrm{X}}{x_0}\right)^n+\ldots\right].
\]

The series (5) therefore converges absolutely for every value of $x$ less than $\mathrm{L}$ in absolute value, and by the properties of power series it will converge uniformly in the interval $(\alpha,\beta)$. Applying the second theorem proved in \S~3, we are therefore assured that \emph{the series (5) represents the derivative of the function $f(x)$}.

\Folio{207}%
Thus we have proved the following very important theorem.

\emph{The series}
\[
a_0+a_1x+\ldots+a_nx^n+\ldots,
\]
\emph{convergent in the interval $(-\mathrm{L},+\mathrm{L})$, defines in this interval a continuous function that has a derivative. This derivative can be represented by the series}
\[
a_1+2a_2x+\ldots+na_nx^{n-1}+\ldots.
\]

As an application, consider the series
\[
f(x)=x-\frac{x^3}{3}+\frac{x^5}{5}-\frac{x^7}{7}+\ldots;
\]
it converges between $-1$ and $+1$. We shall have
\[
f'(x)=1-x^2+x^4-x^6+\ldots;
\]
this last series is a decreasing geometric progression with common ratio $-x^2$. Hence
\[
f'(x)=\frac{1}{1+x^2},
\]
and from this we deduce the expansion
\[
\arctang x=x-\frac{x^3}{3}+\frac{x^5}{5}-\frac{x^7}{7}+\ldots,
\]
where for $\arctang x$ we take the arc between $-\dfrac{\pi}{2}$ and $+\dfrac{\pi}{2}$. This expansion holds for $x$ between $-1$ and $+1$. For $x=1$, the series on the right, since it converges, will represent $\arctang 1$, that is, $\dfrac{\pi}{4}$.

\Para{10.} Let us examine a few special cases in which the series diverges at an endpoint of the interval of convergence. Take the series
\[
\mathrm{F}(x)=1+\frac{x}{1^p}+\frac{x^2}{2^p}+\ldots+\frac{x^n}{n^p}+\ldots,
\]
where $p$ is a positive number. This series will converge for every value of $x$ between $-1$ and $+1$, since the ratio of a term to the preceding one has the limit $x$. For $x=1$, the series will
\Folio{208}%
converge if $p$ is greater than unity. If, on the contrary, $p$ is less than unity, the series will diverge. In the latter case, as $x$ tends to unity, the series just written increases indefinitely.

On the assumption that $p<1$, consider the product
\[
(1-x)^{1-p}\mathrm{F}(x).
\]

We shall show that \emph{this product tends to a limit as $x$ tends to} one \emph{from below}. We have
\[
(1-x)^{1-p}\mathrm{F}(x)=(1-x)^{1-p}+\frac{x(1-x)^{1-p}}{1^p}+\ldots+\frac{x^n(1-x)^{1-p}}{n^p}+\ldots.
\]

Now for a fixed value of $x$ consider the curve referred to the axes $\mathrm{X}$ and $\mathrm{Y}$ and represented by the equation
\[
\mathrm{Y}=\frac{x^{\mathrm{X}}(1-x)^{1-p}}{\mathrm{X}^p}.
\]

By what we explained in Ch.~I, \S~17, the series
\[
\frac{x^2(1-x)^{1-p}}{2^p}+\ldots+\frac{x^n(1-x)^{1-p}}{n^p}+\ldots
\]
will lie between
\[
\int_1^\infty\frac{x^{\mathrm{X}}(1-x)^{1-p}}{\mathrm{X}^p}\,d\mathrm{X},\qquad\text{and}\qquad\int_1^\infty\frac{x^{\mathrm{X}}(1-x)^{1-p}}{\mathrm{X}^p}\,d\mathrm{X}-x(1-x)^{1-p}.
\]

If, then, the integral
\[
\tag{6}
\int_1^\infty\frac{x^{\mathrm{X}}(1-x)^{1-p}}{\mathrm{X}^p}\,d\mathrm{X}
\]
tends to a limit as $x$ tends to unity, this will be the limit of the product
\[
(1-x)^{1-p}\mathrm{F}(x).
\]

Now the expression (6) has a limit which we shall easily find. In place of the preceding integral we can take the integral
\[
\tag{7}
\int_0^\infty\frac{x^{\mathrm{X}}(1-x)^{1-p}}{\mathrm{X}^p}\,d\mathrm{X},
\]
\Folio{209}%
which differs from it only by the quantity
\[
(1-x)^{1-p}\int_0^1\frac{x^{\mathrm{X}}}{\mathrm{X}^p}\,d\mathrm{X},
\]
which is perfectly well defined, since $p<1$, and tends to zero for $x=1$. In the integral (7) put $x=e^{-\alpha}$. Then $\alpha$ will be positive and will tend to zero.

We shall then have to study the integral
\[
(1-e^{-\alpha})^{1-p}\int_0^\infty e^{-\alpha\mathrm{X}}\mathrm{X}^{-p}\,d\mathrm{X};
\]
finally, put $\alpha\mathrm{X}=\mathrm{Y}$ and we get
\[
\frac{(1-e^{-\alpha})^{1-p}}{\alpha^{1-p}}\int_0^\infty e^{-\mathrm{Y}}\mathrm{Y}^{-p}\,d\mathrm{Y}.
\]

The integral that occurs as a factor is now independent of $\alpha$. It has a perfectly definite value, for at $\mathrm{Y}=0$ the function under the integral sign is of the order of $\dfrac{1}{\mathrm{Y}^p}$, where $p$ is less than unity, and for very large $\mathrm{Y}$ the function $e^{-\mathrm{Y}}$ is smaller than any power $\dfrac{1}{\mathrm{Y}^m}$, where $m$ is any positive quantity.

As we let $\alpha$ tend to zero, the first factor tends to unity. Thus
\[
\lim_{x=1}(1-x)^{1-p}\mathrm{F}(x)=\int_0^\infty e^{-\mathrm{Y}}\mathrm{Y}^{-p}\,d\mathrm{Y}.
\]

If we introduce the integral
\[
\Gamma(p)=\int_0^\infty e^{-x}x^{p-1}\,dx,
\]
which is well defined when $p>0$ and goes by the name of \emph{Eulerian integral of the second kind}, we can write
\[
\lim_{x=1}(1-x)^{1-p}\mathrm{F}(x)=\Gamma(1-p).
\]

\Para{11.} From the preceding result we shall deduce a theorem proved by Mr.~Appell (\emph{Sur certaines séries ordonnées par
\Folio{210}%
rapport aux puissances croissantes d'une variable} (\emph{Comptes rendus}, vol.~LXXXVII).

Consider a series
\[
f(x)=a_0+a_1x+\ldots+a_nx^n+\ldots,
\]
in which the coefficients $a$ are positive. We suppose that
\[
\lim_{n=\infty}a_n n^p=k,
\]
where $k$ is a constant different from zero and $p$ a positive number. The series clearly converges when $x$ lies between $+1$ and $-1$. It diverges for $x=1$ if $p$ is less than unity, just as the series with general term $\dfrac{1}{n^p}$ does.

But \emph{the product}
\[
(1-x)^{1-p}f(x),
\]
\emph{tends to a limit}, as we shall show.

The solution is immediate if we turn back to the preceding paragraph.

Indeed, from some value of $n$ on we have
\[
\frac{k_1}{n^p}<a_n<\frac{k_2}{n^p},
\]
where $k_1$ and $k_2$ denote two numbers such that the sequence
\[
0,\quad k_1,\quad k,\quad k_2
\]
is arranged in increasing order of magnitude.

In $f(x)$ keep only the terms from the $n^{\text{th}}$ term on, and put
\[
\varphi(x)=a_nx^n+\ldots.
\]

If we consider the two series
\[
\begin{aligned}
\varphi_1(x)&=\frac{k_1x^n}{n^p}+\frac{k_1x^{n+1}}{(n+1)^p}+\ldots,\\
\varphi_2(x)&=\frac{k_2x^n}{n^p}+\frac{k_2x^{n+1}}{(n+1)^p}+\ldots,
\end{aligned}
\]
we shall have
\[
\varphi_1(x)(1-x)^{1-p}<\varphi(x)(1-x)^{1-p}<\varphi_2(x)(1-x)^{1-p};
\]
\Folio{211}%
but as $x$ tends to \emph{one}, the first and last terms have the respective limits
\[
k_1\Gamma(1-p)\qquad\text{and}\qquad k_2\Gamma(1-p).
\]

Consequently the product $f(x)(1-x)^{1-p}$, when $x$ is infinitely close to unity, will lie between two bounds infinitely close to the two preceding limits. On the other hand, we may take $k_1$ and $k_2$ as close to $k$ as we please. We can therefore conclude that
\[
\lim_{x=1}(1-x)^{1-p}f(x)=k\Gamma(1-p).
\]

\Para{12.} We shall see the importance of series in ascending integral powers of the variable above all in the theory of functions of a complex variable. We shall end this chapter by stating a general proposition due to Mr.~Hadamard\footnote{\emph{Sur le rayon de convergence des séries ordonnées suivant les puissances d'une variable}, by Mr.~Hadamard (\emph{Comptes rendus}, vol.~CVI).}, which may help us find the interval of convergence of the series
\[
a_0+a_1x+\ldots+a_nx^n+\ldots.
\]

Let us begin with a few preliminary remarks. Take an infinite sequence of positive numbers
\[
\tag{\ensuremath{\Sigma}
}u_0,\quad u_1,\quad\ldots,\quad u_m,\quad\ldots.
\]
It may happen that this sequence contains terms greater than any given number, however large. Suppose this is not so, that is, that all these numbers remain less than some assignable quantity $\mathrm{L}$. We can then distinguish two classes of numbers. In the first we shall put every number $\mathrm{A}$ such that, however far out in the sequence $\Sigma$ we start, we can always find terms greater than $\mathrm{A}$. In the second we shall put every number $\mathrm{B}$ such that, from some point on, all the terms of the sequence $\Sigma$ are less than $\mathrm{B}$. Now consider two such numbers $\mathrm{A}$ and $\mathrm{B}$ ($\mathrm{A}<\mathrm{B}$). We may take, for example, $\mathrm{A}=0$ and $\mathrm{B}=\mathrm{L}$. Divide the interval $(\mathrm{A},\mathrm{B})$ into two equal parts. If the point of division belongs to the second class, we shall put it
\Folio{212}%
in place of $\mathrm{B}$, otherwise in place of $\mathrm{A}$. In either case we shall have an interval half as long, with a number of the second class for its upper endpoint and a number of the first for its lower endpoint. We proceed in the same way with this second interval, and so on. Since these intervals lie one inside another and shrink to zero, their lower and upper endpoints will tend to a common limit $\alpha$. However small we take the positive quantity $\varepsilon$, $\alpha-\varepsilon$ will belong to the first class and $\alpha+\varepsilon$ to the second.

With this understood, suppose that the sequence of the $u$'s consists of the quantities
\[
\tag{S}
\lvert a_1\rvert,\quad\sqrt[2]{\lvert a_2\rvert},\quad\ldots,\quad\sqrt[m]{\lvert a_m\rvert},\quad\ldots,
\]
and assume that $\sqrt[m]{a_m}$ is less than a fixed quantity, whatever $m$ may be. As before, let $\alpha$ be the number corresponding to this sequence. \emph{We shall prove that the series}
\[
a_0+a_1x+\ldots+a_nx^n+\ldots
\]
\emph{converges if $\lvert x\rvert<\dfrac{1}{\alpha}$ and diverges if $\lvert x\rvert>\dfrac{1}{\alpha}$.}

Indeed, from a certain value of $n$ on, the positive number $\varepsilon$ being given in advance, we have
\[
\sqrt[n]{\lvert a_n\rvert}<\alpha+\varepsilon,
\]
hence
\[
\sqrt[n]{\lvert a_n\rvert}\cdot\lvert x\rvert<(\alpha+\varepsilon)\cdot\lvert x\rvert;
\]
consequently the series will converge if $(\alpha+\varepsilon)\cdot\lvert x\rvert$ is less than some number less than unity. Thus if
\[
\lvert x\rvert<\frac{1-\eta}{\alpha+\varepsilon}\qquad(\eta>0),
\]
the series will converge. But $\varepsilon$ and $\eta$ are arbitrary quantities as small as we please. The series will therefore converge so long as
\[
\lvert x\rvert<\frac{1}{\alpha}.
\]

In the same way, however far out in the sequence $(\mathrm{S})$
\Folio{213}%
we start, we can find a term $\sqrt[n]{a_n}$ such that
\[
\sqrt[n]{\lvert a_n\rvert}>\alpha-\varepsilon;
\]
hence
\[
\lvert a_nx^n\rvert>(\alpha-\varepsilon)^n\lvert x\rvert^n.
\]

Consequently, if
\[
\lvert x\rvert=\frac{1}{\alpha-\varepsilon}>\frac{1}{\alpha},
\]
we shall have
\[
\lvert a_nx^n\rvert>1.
\]

The series will therefore contain terms greater than unity as far out as we please. It will diverge. This completes the proof of the theorem.

\Para{13.} When we pass from one variable to two, the analogues of the series in ascending integral powers that we have just studied are series of the form
\[
u_0+u_1(x,y)+\ldots+u_n(x,y)+\ldots,
\]
where $u_n(x,y)$ denotes a homogeneous polynomial of degree $n$ in $x$ and $y$. There is no theorem analogous to the one on which the theory of power series rests. If a series of the preceding form converges for $x=x_0$, $y=y_0$, it need not converge for
\[
\lvert x\rvert<\lvert x_0\rvert,\qquad\lvert y\rvert<\lvert y_0\rvert.
\]

We can, however, make the following observation by imitating what we did for one variable. Let us write
\[
u_n(x,y)=a_0x^n+a_1x^{n-1}y+\ldots+a_ny^n.
\]

Suppose the terms
\[
a_ix_0^{n-i}y_0^i\qquad(i=0,1,2,\ldots,n)
\]
of the polynomials $u_n$ are less in absolute value than a fixed number $\mathrm{K}$. The absolute value of $u_n(x,y)$ will be less than
\[
\mathrm{K}\left(\left|\frac{x}{x_0}\right|^n+\left|\frac{x}{x_0}\right|^{n-1}\left|\frac{y}{y_0}\right|+\ldots+\left|\frac{y}{y_0}\right|^n\right).
\]

\Folio{214}%
Let $\alpha$ be the greater of the two values $\left|\dfrac{x}{x_0}\right|$ and $\left|\dfrac{y}{y_0}\right|$. This term will be less than
\[
\mathrm{K}(n+1)\alpha^n.
\]

If, then, $\alpha$ is less than unity, the series in question will converge. Thus, on our hypothesis, the series will converge for
\[
\lvert x\rvert<\lvert x_0\rvert,\qquad\lvert y\rvert<\lvert y_0\rvert.
\]

Let $a<\lvert x_0\rvert$ and $b<\lvert y_0\rvert$. The series will converge \emph{uniformly} inside the rectangle whose center is the origin and whose sides, parallel to the axes, have lengths $2a$ and $2b$ respectively.

\ornament

\clearpage
\Unit{c9}
\Folio{215}%
\ChapHead{CHAPTER IX.}{TRIGONOMETRIC SERIES.}

\Unit{9.I}
\begin{headc}\textbf{I. --- Generalities. --- Dirichlet integrals.}\end{headc}

\Para{1.} Daniel Bernoulli seems to have been the first to consider trigonometric series, in connection with the problem of vibrating strings. Euler was the first to show how to determine the coefficients of a trigonometric series.

In a memoir of 1777, published in the \emph{Acta nova Acad. Scient. Petrop.}, vol.~XI, 1798, Euler remarks in passing that if we have an expansion valid between $0$ and $2\pi$,
\[
\tag{1}f(x)=a_0+\sum_{m=1}^{m=\infty}(a_m\cos mx+b_m\sin mx)\qquad(m\ \text{a positive integer}),
\]
where the $a$'s and $b$'s are constants, we can determine the coefficients of this expansion, known as a \emph{trigonometric series}, as follows. Let us first observe that
\[
\begin{aligned}\int_0^{2\pi}\cos mx\cos nx\,dx&=0,\qquad&&\text{if }m\ne n;\\
\int_0^{2\pi}\cos mx\sin nx\,dx&=0,&&\text{even if }m=n;\\
\int_0^{2\pi}\sin mx\sin nx\,dx&=0,&&\text{if }m\ne n;\end{aligned}
\]
\[
\int_0^{2\pi}\cos^2mx\,dx=\int_0^{2\pi}\sin^2mx\,dx=\pi\qquad\text{and}\qquad\int_0^{2\pi}dx=2\pi.
\]

Let us now multiply both sides of the expansion~(1),
\Folio{216}%
in which we replace $x$ by $\alpha$, by $\cos m\alpha\,d\alpha$ and integrate between $0$ and $2\pi$. We find
\[
a_m=\frac{1}{\pi}\int_0^{2\pi}f(\alpha)\cos m\alpha\,d\alpha.
\]

In the same way, multiplying by $\sin m\alpha\,d\alpha$, we find
\[
b_m=\frac{1}{\pi}\int_0^{2\pi}f(\alpha)\sin m\alpha\,d\alpha;
\]
finally, for $m=0$, we have
\[
a_0=\frac{1}{2\pi}\int_0^{2\pi}f(\alpha)\,d\alpha.
\]

Series of the form (1), with the coefficients given by the preceding rule, are generally known as \emph{Fourier series}. Indeed, in his \emph{Théorie de la chaleur} this great mathematician showed how immensely important they are in analysis. He was the first to venture to assert that any function could be represented by an expansion of this kind, valid between $0$ and $2\pi$, and that within these limits one and the same expansion could represent functions then regarded as distinct, that is, functions whose graphs were arcs of different curves. There is more. Though he did not treat the question with absolute rigor, Fourier laid the true foundations of the theory\footnote{\emph{See} in particular Chapter IX of Fourier's \emph{Théorie analytique de la chaleur} and Mr.~Darboux's note on p.~511 of his edition of Fourier.} which Dirichlet developed in a memoir we shall study in a moment.

\Para{2.} If we turn back to the preceding chapter on uniformly convergent series, an objection to the way we determined the coefficients presents itself at once. The argument is rigorous only if we assume that the series (1) converges \emph{uniformly} between $0$ and $2\pi$. Let us set this objection aside for the moment and, taking the coefficients just as we found them, see whether the resulting series converges and represents $f(x)$.

\Folio{217}%
We can write the sum $\mathrm{S}_m$ of the first $m+1$ terms of the series in the form
\[
\mathrm{S}_m=\frac{1}{\pi}\int_0^{2\pi}\left[\frac12+\cos(\alpha-x)+\ldots+\cos m(\alpha-x)\right]f(\alpha)\,d\alpha;
\]
for the general term is
\[
\frac{1}{\pi}\int_0^{2\pi}f(\alpha)(\cos p\alpha\cos px+\sin p\alpha\sin px)\,d\alpha=\frac{1}{\pi}\int_0^{2\pi}\cos p(\alpha-x)f(\alpha)\,d\alpha.
\]

The sequence
\[
\frac12+\cos(\alpha-x)+\ldots+\cos m(\alpha-x)
\]
is easy to sum. Its sum is
\[
\frac{\sin\left[(2m+1)\dfrac{\alpha-x}{2}\right]}{2\sin\dfrac{\alpha-x}{2}},
\]
as we see at once by expressing the cosines in terms of exponentials. We have, then,
\[
\mathrm{S}_m=\frac{1}{\pi}\int_0^{2\pi}\frac{\sin\left[(2m+1)\dfrac{\alpha-x}{2}\right]}{2\sin\dfrac{\alpha-x}{2}}f(\alpha)\,d\alpha
\]
or, putting $\dfrac{\alpha-x}{2}=\gamma$,
\[
\mathrm{S}_m=\frac{1}{\pi}\int_{-\frac{x}{2}}^{\pi-\frac{x}{2}}\frac{\sin(2m+1)\gamma}{\sin\gamma}f(x+2\gamma)\,d\gamma.
\]

We must see whether $\mathrm{S}_m$ has a limit as $m$ increases indefinitely.

\Para{3.} As we shall soon see, the preceding integral reduces to integrals of the form
\[
\mathrm{J}=\int_0^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx,\qquad\frac{\pi}{2}\geqq h>0,
\]
where $h$ is a constant and $k$ is an odd integer $2n+1$ which will
\Folio{218}%
increase indefinitely. We shall first take up this integral and see whether it tends to a limit as $k$ increases indefinitely. Dirichlet was the first to carry out this investigation with complete rigor (\emph{Journal de Crelle}, vol.~4, 1829). We shall follow this illustrious author's analysis.

Let us begin by evaluating the integral
\[
\int_0^{\frac{\pi}{2}}\frac{\sin(2n+1)x}{\sin x}\,dx:
\]
we have
\[
\frac{\sin(2n+1)x}{\sin x}=2\left(\frac12+\cos 2x+\ldots+\cos 2nx\right):
\]
from which it follows at once that
\[
\int_0^{\frac{\pi}{2}}\frac{\sin(2n+1)x}{\sin x}\,dx=\frac{\pi}{2}.
\]

Let us return to the integral we set out to study, assuming first that the function $\varphi(x)$ remains continuous and positive between $0$ and $h$ \emph{and never increases}. We divide the range of integration into intervals
\[
0,\quad\frac{\pi}{k},\quad\frac{2\pi}{k},\quad\ldots,\quad\frac{m\pi}{k},\quad\ldots,\quad\frac{r\pi}{k}\quad h,
\]
where $r$ denotes the greatest multiple of $\dfrac{\pi}{k}$ contained in $h$. We thus have the sum of integrals
\[
\begin{aligned}{}&\int_0^{\frac{\pi}{k}}\frac{\sin kx}{\sin x}\,\varphi(x)\,dx+\ldots+\int_{\frac{m\pi}{k}}^{\frac{(m+1)\pi}{k}}\frac{\sin kx}{\sin x}\,\varphi(x)\,dx\\
&{}\kern12em\relax +\ldots+\int_{\frac{r\pi}{k}}^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx.\end{aligned}
\]

The terms of this sum are alternately positive and negative and decrease in absolute value. Indeed, take two consecutive integrals
\[
\int_{\frac{m\pi}{k}}^{\frac{(m+1)\pi}{k}}\frac{\sin kx}{\sin x}\,\varphi(x)\,dx\qquad\text{and}\qquad\int_{\frac{(m+1)\pi}{k}}^{\frac{(m+2)\pi}{k}}\frac{\sin kx}{\sin x}\,\varphi(x)\,dx;
\]
\Folio{219}%
Putting $x=\dfrac{\pi}{k}+x'$ gives the second the same limits as the first. It becomes
\[
-\int_{\frac{m\pi}{k}}^{\frac{(m+1)\pi}{k}}\frac{\sin kx}{\sin\left(\dfrac{\pi}{k}+x\right)}\varphi\left(\frac{\pi}{k}+x\right)\,dx.
\]

Now by our assumptions the factor $\dfrac{\varphi\left(x+\dfrac{\pi}{k}\right)}{\sin\left(\dfrac{\pi}{k}+x\right)}$ is smaller than the factor $\dfrac{\varphi(x)}{\sin x}$ in the first integral. The two integrals thus have opposite signs, and the second is smaller in absolute value than the first. We may therefore write
\[
\tag{2}\mathrm{J}=u_0-u_1+u_2-\ldots,
\]
where each term $u$ is smaller than the preceding one and the general term is
\[
u_m=(-1)^m\int_{\frac{m\pi}{k}}^{\frac{(m+1)\pi}{k}}\frac{\sin kx}{\sin x}\,\varphi(x)\,dx.
\]

Let us make the same division for the auxiliary integral
\[
\int_0^{\frac{\pi}{2}}\frac{\sin kx}{\sin x}\,dx\qquad(k=2n+1).
\]
We shall have
\[
\tag{3}\frac{\pi}{2}=\rho_0-\rho_1+\rho_2-\ldots,
\]
if we put
\[
\rho_m=(-1)^m\int_{\frac{m\pi}{k}}^{\frac{(m+1)\pi}{k}}\frac{\sin kx}{\sin x}\,dx.
\]

From (2) and (3) we conclude
\[
\tag{4}u_0-u_1+\ldots-u_{2m-1}<\mathrm{J}<u_0-u_1+\ldots+u_{2m},
\]
\[
\tag{5}\rho_0-\rho_1+\ldots-\rho_{2m-1}<\frac{\pi}{2}<\rho_0-\rho_1+\ldots+\rho_{2m}.
\]

If now, in the general term $u_m$, we replace $\varphi(x)$
\Folio{220}%
first by its upper bound $\varphi\left(\dfrac{m\pi}{k}\right)$ and then by its lower bound $\varphi\left[\dfrac{(m+1)\pi}{k}\right]$, we shall have
\[
\varphi\left(\frac{m\pi}{k}\right)\rho_m>u_m>\varphi\left[\frac{(m+1)\pi}{k}\right]\rho_m.
\]

We shall use these inequalities to find two bounds for $\mathrm{J}$. On the left of (4), let us replace the terms with odd indices by larger terms and those with even indices by smaller ones. On the right, let us replace the terms with even indices by larger terms and those with odd indices by smaller ones. The inequalities will still hold. This gives us
\[
\begin{aligned}\mathrm{J} &> \varphi\left(\frac{\pi}{k}\right)\rho_0-\varphi\left(\frac{\pi}{k}\right)\rho_1+\ldots\\
&\quad+\varphi\left[\frac{(2m-1)\pi}{k}\right]\rho_{2m-2}-\varphi\left[\frac{(2m-1)\pi}{k}\right]\rho_{2m-1},\\
\mathrm{J} &< \varphi(0)\rho_0-\varphi\left(\frac{2\pi}{k}\right)\rho_1+\ldots\\
&\quad-\varphi\left(\frac{2m\pi}{k}\right)\rho_{2m-1}+\varphi\left(\frac{2m\pi}{k}\right)\rho_{2m}.\end{aligned}
\]

We can write the second of these inequalities in the form
\[
\mathrm{J}<\varphi(0)\rho_0-\varphi\left(\frac{2\pi}{k}\right)(\rho_1-\rho_2)-\ldots-\varphi\left(\frac{2m\pi}{k}\right)(\rho_{2m-1}-\rho_{2m}),
\]
and \emph{a fortiori}
\[
\mathrm{J}<\varphi(0)\rho_0-\varphi\left(\frac{2m\pi}{k}\right)(\rho_1-\rho_2+\ldots+\rho_{2m-1}-\rho_{2m}),
\]
and finally
\[
\mathrm{J}<\left[\varphi(0)-\varphi\left(\frac{2m\pi}{k}\right)\right]\rho_0+\varphi\left(\frac{2m\pi}{k}\right)(\rho_0-\rho_1+\rho_2-\ldots+\rho_{2m}).
\]

As for the first inequality, we can put it at once in the form
\[
\mathrm{J}>\varphi\left(\frac{2m\pi}{k}\right)(\rho_0-\rho_1+\ldots-\rho_{2m-1}).
\]

By (5) we can write the two preceding inequalities as follows
\[
\begin{aligned}{}&\varphi\left(\frac{2m\pi}{k}\right)\frac{\pi}{2}-\varphi\left(\frac{2m\pi}{k}\right)\rho_{2m}\\
&\quad<\mathrm{J}<\left[\varphi(0)-\varphi\left(\frac{2m\pi}{k}\right)\right]\rho_0+\varphi\left(\frac{2m\pi}{k}\right)\frac{\pi}{2}+\varphi\left(\frac{2m\pi}{k}\right)\rho_{2m}.\end{aligned}
\]

\Folio{221}%
It is also easy to find a bound for $\rho_m$. We have
\[
\rho_m<\frac{(-1)^m}{\sin\dfrac{m\pi}{k}}\int_{\frac{m\pi}{k}}^{\frac{(m+1)\pi}{k}}\sin kx\,dx,
\]
or
\[
\rho_m<\frac{1}{\sin\dfrac{m\pi}{k}}\frac{2}{k}=\frac{\dfrac{m\pi}{k}}{\sin\dfrac{m\pi}{k}}\frac{2}{m\pi}.
\]

We must now let $k$ increase indefinitely. At the same time let $m$ increase indefinitely in such a way that $\lim\dfrac{m}{k}=0$ (we need only take $m$, for example, to be the greatest integer contained in $\sqrt{k}$). By the preceding inequality $\rho_m$ will tend to zero. Moreover, $\rho_0$ remains finite, since
\[
\rho_0<\frac{\pi}{2}+\rho_1<\frac{\pi}{2}+\frac{\dfrac{\pi}{k}}{\sin\dfrac{\pi}{k}}\frac{2}{\pi}.
\]

We see then that the integral $\mathrm{J}$ always lies between two quantities that tend to $\dfrac{\pi}{2}\varphi(0)$.

We thus reach the following conclusion
\[
\lim_{k=\infty}\mathrm{J}=\frac{\pi}{2}\varphi(0).
\]

\Para{4.} In arriving at the preceding result we made a few assumptions we can dispense with. We assumed that the continuous function $\varphi(x)$ was positive and never increased in the interval from $0$ to $h$.

To begin with, if we keep the second assumption, the function $\varphi(x)$ may be negative. For if $\mathrm{C}$ is a constant such that $\mathrm{C}+\varphi(x)$ is positive, then, since we have proved the theorem when the function $\varphi$ reduces to a constant, from the theorem for $\mathrm{C}+\varphi(x)$ we can deduce the theorem for $\varphi(x)$.

Suppose now that $\varphi(x)$, whatever its sign, never decreases from $0$ to $h$. We can apply the theorem to $-\varphi(x)$ and consequently, by changing the signs, to $\varphi(x)$.

\Folio{222}%
Thus $\varphi(x)$ may have either sign, provided it always varies in the same direction.

We can go further. First, with $g$ between $0$ and $h$, consider the integral
\[
\tag{6}\int_g^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx,\qquad 0<g<h\leqq\frac{\pi}{2}.
\]

I say that its limit as $k$ increases indefinitely will be zero if $\varphi(x)$ varies in the same direction from $g$ to $h$. Indeed, consider a function $\varphi_1(x)$ that agrees with $\varphi(g)$ when $x$ varies from $0$ to $g$, and with $\varphi(x)$ when $x$ varies from $g$ to $h$. By what precedes, the limits of the two integrals
\[
\int_0^g\frac{\sin kx}{\sin x}\,\varphi_1(x)\,dx\qquad\text{and}\qquad\int_0^h\frac{\sin kx}{\sin x}\,\varphi_1(x)\,dx
\]
will both be equal to $\dfrac{\pi}{2}\varphi_1(0)$. Their difference (6) will therefore tend to zero.

With this understood, suppose that in the integral
\[
\int_0^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx,
\]
the function $\varphi(x)$ no longer varies throughout in the same direction, but \emph{has only a finite number of maxima and minima between $0$ and $h$}. Clearly we can split the integral into a sum of integrals so that the function varies in the same direction between the limits of each. The one that has zero as a limit of integration tends to $\dfrac{\pi}{2}\varphi(0)$, and the others will tend to zero.

To sum up, then, we have
\[
\lim_{k=\infty}\int_0^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx=\frac{\pi}{2}\varphi(0),
\]
provided the continuous function $\varphi(x)$ has only a finite number of maxima and minima.

There are continuous functions that can have infinitely many maxima and minima in a bounded interval. Such,
\Folio{223}%
for example, is the function $x\sin\dfrac{1}{x}$ in the neighborhood of $x=0$. Our analysis excludes such functions.

In studying the integral $\mathrm{J}$ we have followed Dirichlet's method. Another rigorous treatment of this integral will be found in the fine memoir by Mr.~O.~Bonnet to which the Royal Academy of Belgium awarded a prize (\emph{Mémoires des Savants étrangers publiés par l'Académie de Belgique}, vol.~XXIII).

\Para{5.} So far we have assumed that $h$ lies between $0$ and $\dfrac{\pi}{2}$. When $h$ lies between $\dfrac{\pi}{2}$ and $\pi$, the preceding results still hold. To show this we need only write
\[
\mathrm{J}=\int_0^{\frac{\pi}{2}}\frac{\sin kx}{\sin x}\,\varphi(x)\,dx+\int_{\frac{\pi}{2}}^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx.
\]

Put $x=\pi-x'$ in the last integral. It becomes
\[
\int_{\pi-h}^{\frac{\pi}{2}}\frac{\sin kx'}{\sin x'}\,\varphi(\pi-x')\,dx',
\]
whose limit (§~4) is \emph{zero}. So once again we have
\[
\lim\mathrm{J}=\frac{\pi}{2}\varphi(0).
\]

This extension assumes that $h$ does not coincide with $\pi$. If $h=\pi$, the second integral will give $\dfrac{\pi}{2}\varphi(\pi)$ and we shall then have
\[
\lim_{k=\infty}\int_0^\pi\frac{\sin kx}{\sin x}\,\varphi(x)\,dx=\frac{\pi}{2}[\varphi(0)+\varphi(\pi)].
\]

I shall add one last remark. It may happen that the value of the function $\varphi(x)$, assumed continuous between $0$ and $h$, is not, for $x=0$, equal to the limit of the values $\varphi(x)$ takes as $x$ tends to zero. The function $\varphi(x)$, continuous in general, might be discontinuous as we pass through \emph{zero}, in such a way that $\varphi(+\alpha)$ tends to a certain limit as $\alpha$ tends to zero, and $\varphi(-\alpha)$ likewise has a limit, but a different one.
\Folio{224}%
We must not exclude discontinuities of this kind from our analysis. We need only replace $\varphi(0)$ wherever we have written it by $\varphi(+\varepsilon)$, using this notation, as Dirichlet does, for the limit of $\varphi(+\alpha)$ as the positive quantity $\alpha$ tends to zero. We shall then have
\[
\lim_{k=\infty}\int_0^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx=\frac{\pi}{2}\varphi(+\varepsilon).
\]

More generally, we shall also have
\[
\lim_{k=\infty}\int_0^\pi\frac{\sin kx}{\sin x}\,\varphi(x)\,dx=\frac{\pi}{2}[\varphi(+\varepsilon)+\varphi(\pi-\varepsilon)],
\]
where $\varphi(\pi-\varepsilon)$ denotes the limit of $\varphi(\pi-\alpha)$ as the positive quantity $\alpha$ tends to zero.

It is quite clear, too, that the function $\varphi(x)$ may have a finite number of discontinuities between $0$ and $h$ due to sudden jumps in value. We have already spoken of these discontinuities (Chap.~I, §~7).

To sum up, then, our assumptions about the function $\varphi(x)$ are as follows. \emph{It remains finite, is in general continuous, may have a finite number of points of discontinuity of the kind indicated, and finally has only a finite number of maxima and minima in the interval in question.}

The preceding conditions are sufficient for us to have
\[
\lim\mathrm{J}=\frac{\pi}{2}\varphi(+\varepsilon);
\]
they are by no means necessary. The search for ever broader sufficient conditions under which the preceding result still holds has given rise to a great many investigations of considerable interest. We cannot even think of listing them here\footnote{An Essai historique sur la représentation des fonctions par une série trigonométrique was published by Mr.~Arnold Sachse (\emph{Bulletin des Sciences mathématiques}, 1880).}. Let us cite just one very general result due to Lipschitz, concerning functions with infinitely many maxima and minima, the other conditions being satisfied (\emph{Journal de Crelle}, vol.~63). Mr.~Lipschitz's sufficient condition is as follows. He assumes
\Folio{225}%
that for every value $\beta$ in whose neighborhood the function $\varphi(x)$ has infinitely many maxima and minima we have, for $\delta$ sufficiently small,
\[
\lvert\varphi(\beta+\delta)-\varphi(\beta)\rvert<\mathrm{A}\delta^\alpha,
\]
where $\mathrm{A}$ is a constant and $\alpha$ a positive exponent\footnote{Observe that in all cases we have
\[
\lim_{k=\infty}\int_0^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx=\frac{\pi}{2}\varphi(0),
\]
even when the continuous function $\varphi(x)$ has infinitely many maxima and minima, provided the points corresponding to these maxima and minima have only finitely many limit points and \emph{none of these coincides with the point $x=0$}. \par
To prove this it will suffice to consider the case where there is only one such limit point between $0$ and $h$, say $x=\alpha$. We divide the integral into three parts
\[
\int_0^{\alpha-\varepsilon}\frac{\sin kx}{\sin x}\,\varphi(x)\,dx+\int_{\alpha-\varepsilon}^{\alpha+\varepsilon}\frac{\sin kx}{\sin x}\,\varphi(x)\,dx+\int_{\alpha+\varepsilon}^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx,
\]
where $\varepsilon$ is a quantity given in advance, as small as we please. Only in the interval $(\alpha-\varepsilon,\alpha+\varepsilon)$ will the function have infinitely many maxima and minima. This being so, the first and third integrals will tend to $\dfrac{\pi}{2}\varphi(0)$ and $0$ respectively as $k$ increases indefinitely. As for the second, we can write it in the form
\[
\frac{\sin k\xi}{\sin\xi}\,\varphi(\xi).2\varepsilon,
\]
where $\xi$ lies between $\alpha-\varepsilon$ and $\alpha+\varepsilon$. Thus, whatever $k$ may be, this integral is less than $\mathrm{A}\varepsilon$, where $\mathrm{A}$ is a fixed number, and since $\varepsilon$ is as small as we please, the stated equality follows.}.

Let us also mention Mr.~Jordan's investigations (\emph{Comptes rendus}, 1881), in which this eminent mathematician introduces the notion of a function of bounded variation.

In what follows we shall consider only functions satisfying the conditions given above, though we shall make an exception for the first of them. Indeed, as we shall show, in a wide class of cases we can dispense with the condition that the function $\varphi(x)$ remain finite.

\Para{6.} Consider, then, a function $\varphi(x)$ that becomes infinite for $x=x_0$. We assume that from $x_0-\varepsilon$ to $x_0$ and from $x_0$ to $x_0+\varepsilon$ the
\Folio{226}%
function keeps a constant sign. Moreover, the integral
\[
\int^x\varphi(x)\,dx
\]
tends to a limit as $x$ approaches $x_0$ from below or from above. We shall prove that under these conditions the fundamental formula still holds. Let us return to the integral
\[
\int_0^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx,
\]
where we suppose $x_0$ lies between $0$ and $h$. Let us divide the integral into four parts
\[
\int_0^{x_0-\varepsilon}+\int_{x_0-\varepsilon}^{x_0}+\int_{x_0}^{x_0+\varepsilon}+\int_{x_0+\varepsilon}^h,
\]
the element of integration, which we have left unwritten, being throughout
\[
\frac{\sin kx}{\sin x}\,\varphi(x)\,dx.
\]

By the mean value theorem we can write the second integral in the form
\[
\frac{\sin k\xi}{\sin\xi}\int_{x_0-\varepsilon}^{x_0}\varphi(x)\,dx,
\]
where $\xi$ lies between $x_0-\varepsilon$ and $x_0$. We can choose $\varepsilon$ so small that
\[
\int_{x_0-\varepsilon}^{x_0}\varphi(x)\,dx
\]
is less than a quantity $\eta$ given in advance, as small as we please. This follows from our assumption about $\varphi(x)$. The same remark applies to the third integral. Consequently, \emph{whatever $k$ may be}, the sum of these two integrals is smaller in absolute value than any quantity given in advance, provided we have taken $\varepsilon$ small enough. Let $k$ increase indefinitely. The fourth integral tends to \emph{zero}, the first to $\dfrac{\pi}{2}\varphi(+\varepsilon)$.

So once again we have
\[
\lim_{k=\infty}\int_0^h\frac{\sin kx}{\sin x}\,\varphi(x)\,dx=\frac{\pi}{2}\varphi(+\varepsilon),
\]
\Folio{227}%
if $\varphi(x)$ becomes infinite in the way indicated for $x_0$ between $0$ and $h$.

In what follows, we shall say that a function satisfies \emph{Dirichlet's conditions} when it satisfies the conditions listed in §~5, except that it may become infinite, but only in the way just indicated.

\Unit{9.II}
\begin{headc}\textbf{II. --- Fourier series. --- Order of its coefficients.\\
Its uniform convergence.}\end{headc}

\Para{7.} Let us now return to the Fourier series, that is, the trigonometric series whose coefficients are expressed by the definite integrals given in §~2 of this chapter. On summing the first $m+1$ terms, we found
\[
\mathrm{S}_m=\frac{1}{\pi}\int_{-\frac{x}{2}}^{\pi-\frac{x}{2}}\frac{\sin(2m+1)\gamma}{\sin\gamma}f(x+2\gamma)\,d\gamma.
\]

We propose to find the limit of $\mathrm{S}_m$ for $m=\infty$, assuming that the function $f(x)$ satisfies Dirichlet's conditions between $0$ and $2\pi$.

Suppose first that $x$, which is to stay between $0$ and $2\pi$, differs from both these limits and from any value of $x$ at which $f(x)$ becomes infinite. Let us write
\[
\begin{aligned}\mathrm{S}_m={}&\frac{1}{\pi}\int_{-\frac{x}{2}}^0\frac{\sin(2m+1)\gamma}{\sin\gamma}f(x+2\gamma)\,d\gamma\\
&+\frac{1}{\pi}\int_0^{\pi-\frac{x}{2}}\frac{\sin(2m+1)\gamma}{\sin\gamma}f(x+2\gamma)\,d\gamma.\end{aligned}
\]

The second integral is of the form we studied in §~5. Its limit will therefore be
\[
\frac12f(x+\varepsilon);
\]
this will be $\dfrac12f(x)$ if the value $x$ does not correspond to a discontinuity of the function. As for the first integral, we need only replace
\Folio{228}%
$\gamma$ by $-\gamma$ to return to the type we studied. The limit for $m=\infty$ will be
\[
\frac12f(x-\varepsilon).
\]

Thus for the value of $x$ in question the Fourier series converges and has the limit
\[
\tag{7}\frac12[f(x+\varepsilon)+f(x-\varepsilon)].
\]

This limit will be $f(x)$ if $x$ is not one of the values, finite in number by hypothesis, at which the function is discontinuous. Take, for instance, a function $f(x)$ represented by \emph{Fig.}~13. We suppose that the curve
\[
y=f(x)
\]
follows the continuous arc $\overline{\mathrm{AB}}$ for $x$ between $0$ and $\alpha$, then the arc $\overline{\mathrm{CD}}$ as $x$ varies between $\alpha$ and $\beta$, and finally the arc $\overline{\mathrm{EF}}$ between $\beta$ and $2\pi$.

\begin{center} {\small Fig. 13.}\par\nobreak\vspace{0.15em} \begin{tikzpicture}[x=1cm,y=1cm,scale=0.93,line cap=round,line join=round] \coordinate (A) at (0,1.52); \coordinate (B) at (1.90,1.96); \coordinate (C) at (1.90,3.38); \coordinate (D) at (3.40,2.28); \coordinate (E) at (3.40,3.03); \coordinate (F) at (4.58,3.82); \draw[line width=0.45pt] (0,4.76) -- (0,0) -- (6.48,0); \draw[line width=0.40pt] (1.90,0) -- (C) (3.40,0) -- (E) (4.58,0) -- (F); \draw[line width=0.54pt] (A) .. controls (0.50,1.78) and (1.39,1.95) .. (B); \draw[line width=0.54pt] (C) .. controls (2.37,3.26) and (2.98,2.77) .. (D); \draw[line width=0.54pt] (E) .. controls (3.70,3.36) and (4.09,3.68) .. (F); \node[below] at (0,0) {$0$}; \node[below] at (1.90,0) {$\alpha$}; \node[below] at (3.40,0) {$\beta$}; \node[below] at (4.58,0) {$2\pi$}; \node[below] at (6.31,0) {$x$}; \node[left] at (0,4.69) {$y$}; \node[left] at (A) {$\mathrm{A}$}; \node[right] at (B) {$\mathrm{B}$}; \node[above] at (C) {$\mathrm{C}$}; \node[right] at (D) {$\mathrm{D}$}; \node[above left,inner sep=1.3pt] at (E) {$\mathrm{E}$}; \node[above right,inner sep=1.3pt] at (F) {$\mathrm{F}$}; \end{tikzpicture} \end{center}

For every value of $x$ distinct from $0$, $\alpha$, $\beta$, $2\pi$, the trigonometric series will represent the corresponding ordinate of the curve. What will the trigonometric series represent for $x=\alpha$? Neither $\overline{\alpha\mathrm{B}}$ nor $\overline{\alpha\mathrm{C}}$ but, by formula (7), half their sum, for we clearly have
\[
f(\alpha-\varepsilon)=\overline{\alpha\mathrm{B}},\qquad f(\alpha+\varepsilon)=\overline{\alpha\mathrm{C}}.
\]

Suppose now that $x=0$ or $2\pi$, which must necessarily give
\Folio{229}%
the same result. We shall have
\[
\mathrm{S}_m=\frac{1}{\pi}\int_0^\pi\frac{\sin(2m+1)\gamma}{\sin\gamma}f(2\gamma)\,d\gamma;
\]
hence, by §~5, the limit will be
\[
\frac12[f(0)+f(2\pi)].
\]

We must think of this, in a sense, as a case of discontinuity. Indeed, if we wrap the figure around a cylinder so that the length $(0,2\pi)$ becomes a circumference, there will no longer be anything to distinguish the sudden jump from $\mathrm{A}$ to $\mathrm{F}$ from the other discontinuities of the function.

\Para{8.} Let us take a few examples. Suppose that $f(x)$ reduces to $\dfrac{x}{2}$. We shall have
\[
a_0=\frac{\pi}{2},
\]
\[
a_m=\frac{1}{\pi}\int_0^{2\pi}\cos mx\,\frac{x}{2}\,dx=\frac{1}{\pi}\left(\frac{x}{2}\frac{\sin mx}{m}\right)_0^{2\pi}-\frac{1}{\pi}\int_0^{2\pi}\frac{\sin mx}{2m}\,dx,
\]
and consequently $a_m=0$, $m\ne0$.

For $b_m$ we shall have
\[
\begin{aligned}b_m&=\frac{1}{\pi}\int_0^{2\pi}\sin mx\,\frac{x}{2}\,dx\\
&=\frac{1}{2\pi}\left(-x\frac{\cos mx}{m}\right)_0^{2\pi}+\frac{1}{2\pi}\int_0^{2\pi}\frac{\cos mx}{m}\,dx=-\frac{1}{m}.\end{aligned}
\]

Thus for $x$ between $0$ and $2\pi$ we shall have
\[
\frac{x}{2}=\frac{\pi}{2}-\frac{\sin x}{1}-\frac{\sin 2x}{2}-\ldots-\frac{\sin mx}{m}-\ldots;
\]

For $x=0$, the right-hand side is equal to $\dfrac{\pi}{2}$, which is indeed the mean of the values of $\dfrac{x}{2}$ for $0$ and $2\pi$.

Let us take an example of a function with a discontinuity. Imagine a function equal to $\dfrac{\pi}{4}$ from $0$ to $\pi$ and to $-\dfrac{\pi}{4}$ from $\pi$ to
\Folio{230}%
$2\pi$. Here we shall have
\[
a_m=\frac14\int_0^\pi\cos mx\,dx-\frac14\int_\pi^{2\pi}\cos mx\,dx=0,
\]
and this result holds also for $m=0$. On the other hand,
\[
b_m=\frac14\int_0^\pi\sin mx\,dx-\frac14\int_\pi^{2\pi}\sin mx\,dx=\frac{1}{2m}(1-\cos m\pi);
\]
so for $m$ even, $b_m=0$, and for $m$ odd, $b_m=\dfrac{1}{m}$. Thus the expansion we are looking for is
\[
\frac{\sin x}{1}+\frac{\sin 3x}{3}+\frac{\sin 5x}{5}+\ldots.
\]

For $x=\pi$, a point of discontinuity, the sum of the series is zero. This is indeed half the sum of the two corresponding values of the function.

As an example of a function that becomes infinite between $0$ and $2\pi$, take the function
\[
f(x)=\log\cos^2\frac{x}{2}.
\]

It becomes infinite for $x=\pi$, but the integral
\[
\int^x\log\cos^2\frac{x}{2}\,dx
\]
has a limit as $x$ tends to $\pi$. To see this we need only put $\cos\dfrac{x}{2}=y$, and we get the integral
\[
\int^y\frac{\log y^2\,dy}{\sqrt{1-y^2}},
\]
in which $y$ tends to zero through values we may suppose positive. The integral
\[
\int^y\frac{\log y\,dy}{\sqrt{1-y^2}},
\]
is comparable to the integral
\[
\int^y\log y\,dy=y\log y-y,
\]
and must therefore have a limit for $y=0$.

\Folio{231}%
The expansion
\[
\log\cos^2\frac{x}{2}=a_0+\sum_{m=1}^{m=\infty}(a_m\cos mx+b_m\sin mx)
\]
will have the coefficients
\[
\begin{aligned}a_0&=\frac{1}{2\pi}\int_0^{2\pi}\log\cos^2\frac{x}{2}\,dx,\\
a_m&=\frac{1}{\pi}\int_0^{2\pi}\log\cos^2\frac{x}{2}\cos mx\,dx,\\
b_m&=\frac{1}{\pi}\int_0^{2\pi}\log\cos^2\frac{x}{2}\sin mx\,dx.\end{aligned}
\]

The value of $b_m$ is zero, for the contributions from $x$ and $2\pi-x$ cancel in pairs.

As for $a_m$, we can easily calculate it by integrating by parts to get rid of the logarithm under the integral sign. We thus find
\[
a_m=2\frac{(-1)^{m+1}}{m}\qquad(m\ne0)
\]
and
\[
a_0=-2\log 2.
\]

\Para{9.} The trigonometric series we arrived at in the preceding examples by applying Fourier's rule are of the form
\[
\mathrm{A}=a_0+a_1\cos\theta+a_2\cos 2\theta+\ldots+a_n\cos n\theta+\ldots,
\]
the coefficients in this expansion either all having the same sign or being alternately positive and negative. It is easy to prove that such a series converges when the coefficients decrease in absolute value and the limit of $a_n$ is zero.

First let us assume that all the coefficients are positive and put
\[
\mathrm{A}_n=a_0+a_1\cos\theta+a_2\cos 2\theta+\ldots+a_n\cos n\theta.
\]

Multiplying both sides of this equality by $2\sin\dfrac{\theta}{2}$,
\Folio{232}%
which is different from zero if $\theta$ is not a multiple of $2\pi$, we get
\[
\begin{aligned}2\mathrm{A}_n\sin\frac{\theta}{2}&=\sum_{m=0}^{m=n}2a_m\cos m\theta\sin\frac{\theta}{2}\\
&=\sum_{m=0}^{m=n}a_m\left(\sin\frac{2m+1}{2}\theta-\sin\frac{2m-1}{2}\theta\right),\end{aligned}
\]
and hence, collecting the terms in each sine,
\[
\begin{aligned}2\mathrm{A}_n\sin\frac{\theta}{2}&=a_0\sin\frac{\theta}{2}+(a_0-a_1)\sin\frac{\theta}{2}+\ldots\\
&\quad+(a_{n-1}-a_n)\sin\frac{2n-1}{2}\theta+a_n\sin\frac{2n+1}{2}\theta.\end{aligned}
\]

Leaving aside the first term of this formula and the last, which tends to zero, we observe that the series of positive terms
\[
\mathrm{S}=(a_0-a_1)+(a_1-a_2)+\ldots+(a_{n-1}-a_n)+\ldots
\]
converges and has the sum $a_0$, since
\[
\mathrm{S}_n=a_0-a_n
\]
and the limit of $a_n$ is zero. This series will still converge if we multiply its successive terms by $\sin\dfrac{\theta}{2}$, $\sin\dfrac{3\theta}{2}$, $\ldots$, $\sin\dfrac{2n-1}{2}\theta$, $\ldots$, whose absolute values are less than \emph{one}. Thus the series $\mathrm{A}\sin\dfrac{\theta}{2}$ converges, and hence so does the series $\mathrm{A}$, except perhaps for $\theta=2k\pi$.

If the terms of the series $\mathrm{A}$ were alternately positive and negative, we should only have to replace $\theta$ by $\pi-\theta$ to return to the preceding case.

We could prove in the same way that the series
\[
\mathrm{B}=b_0+b_1\sin\theta+b_2\sin 2\theta+\ldots+b_n\sin n\theta+\ldots,
\]
converges, under the same conditions as for the series $\mathrm{A}$.

\Para{10.} Let us return to the Fourier series. A question of the first importance arises. Can we in general find an upper bound for the absolute values of the coefficients $a_m$ and $b_m$?

We still assume that the function $f(x)$ satisfies Dirichlet's conditions.
\Folio{233}%
Suppose first that it remains finite. We consider
\[
a_m=\frac{1}{\pi}\int_0^{2\pi}f(x)\cos mx\,dx.
\]

Let us divide the interval $(0,2\pi)$ into intervals in each of which the function is continuous and always varies in the same direction. Let
\[
\frac{1}{\pi}\int_\alpha^\beta f(x)\cos mx\,dx
\]
be the integral corresponding to one of these intervals, and suppose, for example, that $f(x)$ is nonincreasing from $\alpha$ to $\beta$. By Mr.~Bonnet's theorem (Chap.~VIII, §~6, footnote), we shall have
\[
\int_\alpha^\beta f(x)\cos mx\,dx=f(\alpha)\int_\alpha^\xi\cos mx\,dx=f(\alpha)\frac{\sin m\xi-\sin m\alpha}{m},
\]
where $\xi$ lies between $\alpha$ and $\beta$. We can derive a similar formula if $f(x)$ does not decrease from $\alpha$ to $\beta$. In both cases the essential point is that $m$ appears in the denominator, while the factor multiplying $\dfrac{1}{m}$ remains finite. Combining the preceding integrals, of which by hypothesis there are only finitely many, we shall have
\[
\lvert a_m\rvert<\frac{\mathrm{A}}{m},
\]
where $\mathrm{A}$ is a suitable fixed constant independent of $m$, and we have a similar formula for $b_m$. Thus $a_m$ and $b_m$ tend to zero, and we see clearly, in the general case, their order of smallness for very large $m$. This result is well worth noticing. Since the series with general term $\dfrac{1}{m}$ diverges, \emph{Fourier series owe their convergence in general to the changes of sign of their terms}.

\Para{11.} Things are a little less simple when the function $f(x)$, though it satisfies Dirichlet's conditions, becomes infinite. We shall make a special assumption about the way in which $f(x)$ becomes infinite. Let $x_0$ be a value between $0$ and $2\pi$ for
\Folio{234}%
which $f(x)$ is infinite. We shall assume that in the interval from $\alpha$ to $x_0$ ($\alpha<x_0$) we can put $f(x)$ in the form
\[
\tag{8}f(x)=\frac{\varphi(x)}{(x_0-x)^\nu},\qquad\nu<1,
\]
where $\varphi(x)$ varies in the same direction from $\alpha$ to $x_0$ and $\varphi(x_0)$ has a definite value different from zero. We shall have a similar expression for the interval from $x_0$ to $\beta$ ($\beta>x_0$). For any interval that does not contain the point $x_0$, the contribution to the integral is of the order of $\dfrac{1}{m}$. Let us now consider the integral
\[
\tag{9}\int_\alpha^{x_0-\varepsilon}\frac{\varphi(x)}{(x_0-x)^\nu}\cos mx\,dx.
\]

If, to be definite, we assume that $\varphi(x)$ never increases from $\alpha$ to $x_0$, the value of this integral will be of the form
\[
\varphi(\alpha)\int_\alpha^\xi\frac{\cos mx}{(x_0-x)^\nu}\,dx,\qquad\alpha<\xi<x_0-\varepsilon.
\]

Put $m(x_0-x)=y$. We shall have
\[
\int_\alpha^\xi\frac{\cos mx}{(x_0-x)^\nu}\,dx=\frac{1}{m^{1-\nu}}\int_{m(x_0-\alpha)}^{m(x_0-\xi)}\frac{\cos(y-mx_0)}{y^\nu}\,dy.
\]

Now the two integrals
\[
\int_{m(x_0-\alpha)}^{m(x_0-\xi)}\frac{\cos y}{y^\nu}\,dy\qquad\text{and}\qquad\int_{m(x_0-\alpha)}^{m(x_0-\xi)}\frac{\sin y}{y^\nu}\,dy
\]
have absolute values less than a fixed number, whatever $m$ and $\xi$ may be. Indeed, the two integrals
\[
\int_0^\infty\frac{\cos y}{y^\nu}\,dy\qquad\text{and}\qquad\int_0^\infty\frac{\sin y}{y^\nu}\,dy\qquad(0<\nu<1)
\]
have a perfectly definite meaning, as we see by a method like the one we followed in §~17 of Chap.~I.

Thus, letting $\varepsilon$ tend to zero in (9), we see that the integral
\[
\int_\alpha^{x_0}\frac{\varphi(x)}{(x_0-x)^\nu}\cos mx\,dx,
\]
\Folio{235}%
will be less than the product of $\dfrac{1}{m^{1-\nu}}$ by a constant independent of $m$.

It follows that
\[
\lvert a_m\rvert\qquad\text{and}\qquad\lvert b_m\rvert<\frac{\mathrm{B}}{m^{1-\nu}},
\]
where $\mathrm{B}$ is a suitable positive number independent of $m$.

The preceding condition, concerning the case where the function becomes infinite, is by no means necessary. A function may become infinite in quite another way and still admit of expansion in a Fourier series. Take, for example, the divergent series of positive terms
\[
a_0+a_1+\ldots+a_m+\ldots,
\]
in which the coefficients satisfy the conditions of §~9. The series
\[
f(\theta)=a_0+a_1\cos\theta+\ldots+a_m\cos m\theta+\ldots
\]
will converge for every value of $\theta$ except $\theta=2k\pi$, values for which it will become infinite in what is clearly an arbitrary way. We may observe, further, that we can assign no order to the coefficients $a_m$ of this convergent trigonometric series.

\Para{12.} In many special cases we can get a different approximation for the coefficients. Suppose, for example, that the function $f(x)$ has no discontinuities, has $2\pi$ as a period and has a derivative that remains finite and also satisfies Dirichlet's conditions. For this function we shall have
\[
a_m=\frac{1}{\pi}\int_0^{2\pi}f(x)\cos mx\,dx
\]
and
\[
b_m=\frac{1}{\pi}\int_0^{2\pi}f(x)\sin mx\,dx,
\]
and, integrating by parts,
\[
a_m=-\frac{1}{m\pi}\int_0^{2\pi}f'(x)\sin mx\,dx
\]
\Folio{236}%
and
\[
b_m=\frac{1}{m\pi}\int_0^{2\pi}f'(x)\cos mx\,dx,
\]
since $f(0)=f(2\pi)$. Applying the result of §~10 to the preceding integral, we see that
\[
\lvert a_m\rvert\qquad\text{and}\qquad\lvert b_m\rvert<\frac{\mathrm{A}}{m^2},
\]
where $\mathrm{A}$ is independent of $m$. Consequently, in this case the Fourier series corresponding to the function $f(x)$ will converge \emph{absolutely} and \emph{uniformly}.

We can obviously generalize the preceding remark. If the function $f(x)$ and its derivatives up to order $p-1$ are continuous and periodic (the period being $2\pi$), and if the derivative of order $p$ remains finite, then, integrating by parts $p$ times in succession and applying the theorem of §~10, we shall find
\[
\lvert a_m\rvert\qquad\text{and}\qquad\lvert b_m\rvert<\frac{\mathrm{A}}{m^{p+1}},
\]
where $\mathrm{A}$ is again independent of $m$.

\Para{13.} We have another very interesting question to ask about Fourier series. As we have said, we calculated the coefficients on the assumption that the series converged uniformly. Does the Fourier series we have just studied in fact converge uniformly? Clearly it cannot do so in an interval containing a point of discontinuity. We must therefore confine ourselves to an interval $(a,b)$ between $0$ and $2\pi$ that contains no point of discontinuity.

Let us begin by assuming that the function $f(x)$ varies continuously in the same direction from $a$ to $b$, and also a little to the right of $b$ and a little to the left of $a$ ($a<b$), so that neither $a$ nor $b$ corresponds to a maximum or a minimum. We shall further suppose the function $f(x)$ positive, which we can always arrange by adding a constant. It follows from our assumption that we can find a positive number $h$ such that the function of $\gamma$
\[
f(x+2\gamma),
\]
\Folio{237}%
for \emph{any} fixed value $x$ in the interval $(a,b)$, varies in the same direction as $\gamma$ goes from $-h$ to $+h$.

With this understood, we shall prove that the Fourier series corresponding to $f(x)$ converges uniformly in the interval $(a,b)$. For this purpose let us return to the integral
\[
\mathrm{S}_{\frac{k-1}{2}}=\frac{1}{\pi}\int_{-\frac{x}{2}}^{\pi-\frac{x}{2}}\frac{\sin k\gamma}{\sin\gamma}f(x+2\gamma)\,d\gamma.
\]

We must show that we can take the odd integer $k$ so large that $\mathrm{S}_{\frac{k-1}{2}}$ differs from $f(x)$ by less than $\varepsilon$ ($\varepsilon$ being given in advance), \emph{whatever the value of $x$ in the interval $(a,b)$}. As before, we split the integral into two parts. We shall show that each tends uniformly to $\dfrac{f(x)}{2}$. It will suffice to take one of them, say
\[
\frac{1}{\pi}\int_0^{\pi-\frac{x}{2}}\frac{\sin k\gamma}{\sin\gamma}f(x+2\gamma)\,d\gamma,
\]
which we in turn split into two integrals
\[
\tag{10}\frac{1}{\pi}\int_0^h+\frac{1}{\pi}\int_h^{\pi-\frac{x}{2}},
\]
where $h$ is the number fixed above. The function of $\gamma$, $f(x+2\gamma)$, varies in the same direction as $\gamma$ goes from $0$ to $h$. Suppose, to be definite, that it never increases. Referring back to §~3, we have, on putting
\[
\mathrm{J}=\int_0^h\frac{\sin k\gamma}{\sin\gamma}f(x+2\gamma)\,d\gamma
\]
and taking $m$ to be the same integer as in that section, namely the greatest integer contained in $\sqrt{k}$,
\[
\begin{aligned}\mathrm{J}&<\left[f(x)-f\left(x+\frac{4m\pi}{k}\right)\right]\rho_0+f\left(x+\frac{4m\pi}{k}\right)\frac{\pi}{2}+f\left(x+\frac{4m\pi}{k}\right)\rho_{2m},\\
\mathrm{J}&>f\left(x+\frac{4m\pi}{k}\right)\frac{\pi}{2}-f\left(x+\frac{4m\pi}{k}\right)\rho_{2m}.\end{aligned}
\]

These two inequalities do indeed show that $\mathrm{J}$ converges
\Folio{238}%
\emph{uniformly} to its limit $\dfrac{\pi}{2}f(x)$ for $x$ in the interval $(a,b)$. That is, we can take $k$ so large that $\mathrm{J}$ differs from $\dfrac{\pi}{2}f(x)$ by less than $\varepsilon$, whatever the value of $x$ in the indicated interval.

We must now consider the second of the integrals (10). It is of the form
\[
\int_h^g\frac{\sin k\gamma}{\sin\gamma}\varphi(\gamma)\,d\gamma,\qquad 0<h<g<\pi.
\]

It is very easy to see that it is of the order of $\dfrac{1}{k}$. We need only argue as we did (§~11) to determine the order of the coefficients. We conclude that the second of the integrals (10) is less in absolute value than
\[
\frac{\mathrm{A}}{k},
\]
where $\mathrm{A}$ is a suitable fixed constant, and this holds whatever the value of $x$ in the interval $(a,b)$.

We have thus proved that the integral
\[
\frac{1}{\pi}\int_{-\frac{x}{2}}^{\pi-\frac{x}{2}}\frac{\sin k\gamma}{\sin\gamma}f(x+2\gamma)\,d\gamma\qquad(k\ \text{odd}),
\]
which represents the sum of the first $\dfrac{k+1}{2}$ terms of the Fourier series, differs from $f(x)$, for $k$ sufficiently large, by less than $\varepsilon$, \emph{whatever the value of $x$ in the interval $(a,b)$}.

The preceding arguments depend essentially on the function $f(x)$ having neither a maximum nor a minimum in the interval $(a,b)$, the two endpoints included. It is easy to remove these restrictions. The maxima and minima are isolated by hypothesis, since there are only finitely many of them. Let us consider one of them. Suppose, for example, that $x=x_0$ corresponds to a maximum $y_0=f(x_0)$ of the function $f(x)$, which is positive in a neighborhood of $x_0$. Then $f(x)$ increases from $x_0-\alpha$ to $x_0$ and decreases from $x_0$ to $x_0+\alpha$. I consider the continuous function $\mathrm{Q}(x)$ defined as follows in the interval $(x_0-\alpha,x_0+\alpha)$
\[
\begin{array}{llcll}\mathrm{Q}(x)=f(x)&\text{from}&x_0-\alpha&\text{to}&x_0,\\
\mathrm{Q}(x)=y_0+\mu[y_0-f(x)]&\text{from}&x_0&\text{to}&x_0+\alpha\qquad(\mu>1).\end{array}
\]

This function will increase from $x_0-\alpha$ to $x_0+\alpha$.

\Folio{239}%
Consider now the function
\[
\mathrm{P}(x)=\mathrm{Q}(x)+f(x),
\]
for which we have
\[
\begin{array}{llcll}\mathrm{P}(x)=2f(x)&\text{from}&x_0-\alpha&\text{to}&x_0,\\
\mathrm{P}(x)=y_0(1+\mu)-(\mu-1)f(x)&\text{from}&x_0&\text{to}&x_0+\alpha;\end{array}
\]
and $\mathrm{P}(x)$ too will increase from $x_0-\alpha$ to $x_0+\alpha$. Now
\[
f(x)=\mathrm{P}(x)-\mathrm{Q}(x).
\]

Thus the function $f(x)$ is the difference of two functions that vary in the same direction on both sides of $x_0$. If, then, we expand $\mathrm{P}(x)$ and $\mathrm{Q}(x)$ in Fourier series, there will be no difficulty at the value $x_0$. The interval $(a,b)$ may therefore contain values of $x$ corresponding to maxima or minima.

To sum up, we can state the following theorem.

\emph{The Fourier series representing a function $f(x)$ that satisfies Dirichlet's conditions converges uniformly in every interval $(a,b)$ whose interior contains no discontinuities of the function.}

\Unit{9.III}
\begin{headc}
\textbf{III. --- On the most general trigonometric series.\\
Mr.~Cantor's theorem.}
\end{headc}

\Para{14.} When we sought the coefficients in the expansion
\[
f(x)=a_0+\sum_{m=1}^{m=\infty}(a_m\cos mx+b_m\sin mx),
\tag{11}
\]
we performed integrations that assumed the series converged uniformly in the interval from $0$ to $2\pi$.

If we require the series (11) to converge uniformly from $0$ to $2\pi$, it is clear that the expansion can be made in only one way. But if we set aside the hypothesis of uniform convergence, we may ask whether there might be a trigonometric expansion other than Fourier's that represents $f(x)$.

Still confining ourselves to functions that satisfy Dirichlet's conditions, we suppose that the two
\Folio{240}%
sides of (11) are equal for every value of $x$ at which the function $f$ is neither infinite nor discontinuous. Thus we shall have the identity (11) except perhaps at a finite number of points between $0$ and $2\pi$. If two expansions of this form are possible under these conditions, then obviously, on subtracting one from the other, we shall have an identity of the form
\[
\alpha_0+\sum_{m=1}^{m=\infty}(\alpha_m\cos mx+\beta_m\sin mx)=0,
\tag{12}
\]
for every value of $x$ between $0$ and $2\pi$, except perhaps at a finite number of points.

If we can establish that all the $\alpha$'s and $\beta$'s vanish, we shall have proved that the two expansions in question are identical. Mr.~Cantor was the first to prove that the identity (12) can hold only if all the coefficients vanish (\emph{Journal de Crelle}, vol.~\textbf{72}, and \emph{Acta mathematica}, vol.~II). His analysis rests on a theorem of Riemann's, very interesting in itself, which we shall present first.

\Para{15.} Let us consider, with Riemann [\emph{Œuvres complètes} (\emph{Ueber die Darstellbarkeit einer Function durch eine trigonometrische Reihe}, \S~8)], a trigonometric series
\[
\frac{1}{2}a_0+a_1\cos x+b_1\sin x+\ldots+a_n\cos nx+b_n\sin nx+\ldots;
\tag{\(\Sigma\)}
\]
we suppose that
\[
\lim_{n=\infty}a_n=0,\qquad \lim_{n=\infty}b_n=0.
\]

Under these conditions, if we write
\[
\mathrm{A}_0=\frac{1}{2}a_0,\qquad \mathrm{A}_n=a_n\cos nx+b_n\sin nx,
\]
the series
\[
\mathrm{A}_0\frac{x^2}{2}-\mathrm{A}_1-\frac{\mathrm{A}_2}{4}-\ldots-\frac{\mathrm{A}_n}{n^2}-\ldots,
\]
which we get from the original series by integrating each term twice, will converge uniformly from $0$ to $2\pi$, since $\mathrm{A}_n$ remains finite whatever $x$ may be, and will represent a continuous function
\Folio{241}%
$\mathrm{F}(x)$. Riemann considers the ratio
\[
\frac{\mathrm{F}(x+2\alpha)+\mathrm{F}(x-2\alpha)-2\mathrm{F}(x)}{4\alpha^2}
\]

\emph{If the series $\Sigma$ converges for a certain value of $x$ and has $f(x)$ for its sum, the preceding ratio tends to $f(x)$ as $\alpha$ tends to zero.} This is the theorem we are going to prove.

Observing that
\[
\begin{aligned}
&a_n\cos n(x+2\alpha)+a_n\cos n(x-2\alpha)-2a_n\cos nx\\
&\qquad=2a_n\cos nx(\cos 2n\alpha-1)=-4a_n\cos nx\sin^2 n\alpha,\\[.4ex]
&b_n\sin n(x+2\alpha)+b_n\sin n(x-2\alpha)-2b_n\sin nx\\
&\qquad=2b_n\sin nx(\cos 2n\alpha-1)=-4b_n\sin nx\sin^2 n\alpha,
\end{aligned}
\]
we can write
\[
\left\{
\begin{aligned}
&\frac{\mathrm{F}(x+2\alpha)+\mathrm{F}(x-2\alpha)-2\mathrm{F}(x)}{4\alpha^2}
=\mathrm{A}_0+\mathrm{A}_1\left(\frac{\sin\alpha}{\alpha}\right)^2+\ldots\\
&{}\kern18em\relax +\mathrm{A}_n\left(\frac{\sin n\alpha}{n\alpha}\right)^2+\ldots.
\end{aligned}
\right.
\tag{13}
\]

Now, for the particular value of $x$ in question, we have
\[
\mathrm{A}_0+\mathrm{A}_1+\ldots+\mathrm{A}_{n-1}=f(x)+\varepsilon_n,
\]
and, given a quantity $\delta$ as small as we please, we can find $m$ such that
\[
|\varepsilon_n|<\delta,\qquad \text{if}\qquad n\geqq m.
\]

In (13) we shall also take $\alpha$ small enough to make $m\alpha<\pi$.

Replacing $\mathrm{A}_n$ throughout by $\varepsilon_{n+1}-\varepsilon_n$, we can write the series (13) as
\[
f(x)+\sum_{n=1}^{n=\infty}\varepsilon_n
\left\{\left[\frac{\sin(n-1)\alpha}{(n-1)\alpha}\right]^2
-\left(\frac{\sin n\alpha}{n\alpha}\right)^2\right\}.
\]

Let us now divide this series into three parts. In the first we let $n$ run from $1$ to $m$. In the second, $n$ will run from $m+1$ to the greatest integer $s$ less than $\frac{\pi}{\alpha}$. Finally, in the third, $n$ will run from $s+1$ to infinity.

\Folio{242}%
The \emph{first part} consists of a finite number of terms and will obviously tend to zero if we have taken $\alpha$ sufficiently small.

The \emph{second part} is less than
\[
\delta\left[\left(\frac{\sin m\alpha}{m\alpha}\right)^2-\left(\frac{\sin s\alpha}{s\alpha}\right)^2\right],
\]
since the quantities in brackets in the sum are all positive, for $\dfrac{\sin x}{x}$ decreases steadily from $0$ to $\pi$, and we have precisely
\[
s<\frac{\pi}{\alpha}\qquad \text{or}\qquad s\alpha<\pi.
\]

Finally, let us turn to the \emph{third part}. Let us split the general term as follows
\[
\begin{aligned}
&\varepsilon_n\left\{\left[\frac{\sin(n-1)\alpha}{(n-1)\alpha}\right]^2-
\left[\frac{\sin(n-1)\alpha}{n\alpha}\right]^2\right\}\\
&\quad+\varepsilon_n\left\{\left[\frac{\sin(n-1)\alpha}{n\alpha}\right]^2-
\left(\frac{\sin n\alpha}{n\alpha}\right)^2\right\}.
\end{aligned}
\]

We can write the second term as
\[
-\varepsilon_n\frac{\sin(2n-1)\alpha\sin\alpha}{n^2\alpha^2}.
\]

The absolute value of the general term will therefore be less than
\[
\delta\left[\frac{1}{(n-1)^2\alpha^2}-\frac{1}{n^2\alpha^2}\right]+\frac{\delta}{n^2\alpha}.
\]

The third part, in which we sum from $s+1$ to infinity, will therefore have an absolute value less than
\[
\frac{\delta}{s^2\alpha^2}+\frac{\delta}{\alpha}\left[\frac{1}{(s+1)^2}+\ldots\right],
\]
since the sum in parentheses is a convergent series.

But we have\footnote{Indeed, we can write this inequality as
\[
\frac{1}{(s+1)^2}+\ldots<\int_s^\infty\frac{dx}{x^2},
\]
\Folio{243}%
and verify it at once by considering the interior rectangles inscribed under the curve $y=\dfrac{1}{x^2}$, as we have already done on several occasions (Chap.~I, \S~\textbf{17}).}
\[
\frac{1}{(s+1)^2}+\ldots<\frac{1}{s}:
\tag{14}
\]
so we have as an upper bound
\[
\frac{\delta}{s^2\alpha^2}+\frac{\delta}{s\alpha}.
\]

Now $s$ is the greatest integer less than $\dfrac{\pi}{\alpha}$, so that
\[
s\geqq\frac{\pi}{\alpha}-1\qquad \text{or}\qquad s\alpha\geqq\pi-\alpha:
\]
the preceding bound will therefore be less than
\[
\delta\left[\frac{1}{(\pi-\alpha)^2}+\frac{1}{\pi-\alpha}\right].
\]

It is infinitely small with $\delta$. Thus the expression (13) differs from $f(x)$ by as little as we please for $\alpha$ sufficiently small. The theorem is proved.

\Para{16.} Following Riemann, I shall add this observation to the theorem.

\emph{The quotient
\[
\frac{\mathrm{F}(x+2\alpha)+\mathrm{F}(x-2\alpha)-2\mathrm{F}(x)}{2\alpha}
\]
tends to zero, whatever $x$ may be, as $\alpha$ tends to zero.}

Indeed, let us divide the series that represents the preceding expression
\[
2\alpha\sum\mathrm{A}_n\left(\frac{\sin n\alpha}{n\alpha}\right)^2
\]
into three parts. In the first, $n$ will run up to a fixed number $m$ such that for $n>m$ we have $|\mathrm{A}_n|<\varepsilon$. In the second we let $n$ run from $(m+1)$ up to the greatest value satisfying the inequality $n\alpha\leqq c$, where $c$ is a fixed constant. Finally, the third part will comprise the rest of the series.

The first part gives a sum less than $2\mathrm{Q}\alpha$, where $\mathrm{Q}$ is
\Folio{244}%
a fixed quantity. The second is less in absolute value than
\[
2\alpha.n\varepsilon<2c\varepsilon;
\]
Finally, the third part is less than
\[
2\alpha\varepsilon\sum_{n>\frac{c}{\alpha}}
\left[\frac{\sin(n\alpha)}{n\alpha}\right]^2
<2\alpha\varepsilon\sum\frac{1}{n^2\alpha^2}
<\frac{2\varepsilon}{\alpha}\frac{1}{\dfrac{c}{\alpha}}
=\frac{2\varepsilon}{c},
\]
where for the last inequality we refer to the equality (14).

We have, then,
\[
\left|\frac{\mathrm{F}(x+2\alpha)+\mathrm{F}(x-2\alpha)-2\mathrm{F}(x)}{2\alpha}\right|
<2\left[\mathrm{Q}\alpha+\varepsilon\left(c+\frac{1}{c}\right)\right];
\]
and it follows at once that the left-hand side tends to zero with $\alpha$.

\Para{17.} Before we take up the proof of Mr.~Cantor's theorem on trigonometric series, let us make one more essential observation, due to Mr.~Schwarz.

\emph{Let $\mathrm{F}(x)$ be a continuous function in an interval $(a,b)$ such that for every value of $x$ in this interval we have
\[
\lim_{\alpha=0}\frac{\mathrm{F}(x+\alpha)-2\mathrm{F}(x)+\mathrm{F}(x-\alpha)}{\alpha^2}=0.
\]}

\emph{We are going to show that $\mathrm{F}(x)$ is a linear function of $x$.}

Assuming $a<b$, we consider the function
\[
\varphi(x)=i\left\{\mathrm{F}(x)-\mathrm{F}(a)-\frac{x-a}{b-a}[\mathrm{F}(b)-\mathrm{F}(a)]\right\}
-\frac{h^2}{2}(x-a)(b-x),
\]
where $i$ stands for $\pm1$ and $h$ is any constant. The function $\varphi(x)$ is continuous in the interval $(a,b)$, and we have
\[
\lim_{\alpha=0}\frac{\varphi(x+\alpha)-2\varphi(x)+\varphi(x-\alpha)}{\alpha^2}=h^2.
\]

Thus, if $\alpha$ is small enough, the expression
\[
\varphi(x+\alpha)-2\varphi(x)+\varphi(x-\alpha)
\]
\Folio{245}%
is positive. I say it follows that $\varphi(x)$ cannot be positive for any value of $x$ in the interval $(a,b)$. For if $\varphi(x)$ were positive for certain values of $x$, it would have a \emph{maximum} for some value $x_0$ of $x$, since $\varphi(a)=\varphi(b)=0$. Consequently, for $\alpha$ small enough, we should have
\[
\begin{aligned}
\varphi(x_0+\alpha)-\varphi(x_0)&\leqq0,\\
\varphi(x_0-\alpha)-\varphi(x_0)&\leqq0;
\end{aligned}
\]
and so
\[
\varphi(x_0+\alpha)+\varphi(x_0-\alpha)-2\varphi(x_0)
\]
would be negative.

Thus, whatever $h$ may be, and for $i=\pm1$, the function $\varphi(x)$ is \emph{negative or zero} in the interval $(a,b)$. But we can take $h$ very small and choose the sign of $i$ so that for some value of $x$ the expression $\varphi(x)$ is positive, unless we have identically
\[
\mathrm{F}(x)-\mathrm{F}(a)-\frac{x-a}{b-a}[\mathrm{F}(b)-\mathrm{F}(a)]=0.
\]

\emph{This identity is therefore necessary.} It follows, as we claimed, that $\mathrm{F}(x)$ is a linear function of $x$.

Notice that the preceding proposition would be obvious if we assumed that the function $\mathrm{F}(x)$ had continuous first and second derivatives in the interval $(a,b)$.

\Para{18.} We can now prove Mr.~Cantor's theorem. As we have said, we suppose that
\[
\alpha_0+(\alpha_1\cos x+\beta_1\sin x)+\ldots+(\alpha_n\cos nx+\beta_n\sin nx)+\ldots=0,
\]
this equality holding for every value of $x$ except perhaps for a finite number of values in an interval of length $2\pi$. Moreover, we make no assumption about the behavior of the series at these exceptional values.

In the preceding series let us replace $x$ in turn by $x+\delta$ and $x-\delta$, and add. We get
\[
\left\{
\begin{aligned}
&\alpha_0+(\alpha_1\cos x+\beta_1\sin x)\cos\delta+\ldots\\
&\quad+(\alpha_n\cos nx+\beta_n\sin nx)\cos n\delta+\ldots=0,
\end{aligned}
\right.
\tag{15}
\]
where $x$ has a fixed value (different from the singular values). The
\Folio{246}%
preceding relation will hold for every value of $\delta$ except perhaps for a finite number of values in an interval of length $2\pi$. This is a trigonometric series in $\delta$. It contains only cosines, but that matters little to us. What interests us is that the coefficient of $\cos n\delta$ tends to zero along with $\dfrac{1}{n}$. In proving Mr.~Cantor's theorem we shall therefore be able to confine ourselves to the case where the coefficients of the cosines and sines tend to zero along with $\dfrac{1}{n}$. Indeed, if we suppose the theorem proved under this hypothesis, the series (15) shows that we have
\[
\alpha_n\cos nx+\beta_n\sin nx=0,
\]
whatever $x$ may be (except perhaps for a finite number of values in an interval of length $2\pi$). We conclude that $\alpha_n=\beta_n=0$.

Once we understand these preliminaries, we shall now start from the identity
\[
\frac{a_0}{2}+a_1\cos x+b_1\sin x+\ldots+a_n\cos nx+b_n\sin nx+\ldots=0,
\]
which holds under the conditions indicated, and we make the legitimate assumption
\[
\lim_{n=\infty}a_n=0,\qquad \lim_{n=\infty}b_n=0.
\]

We can now apply Riemann's theorem and form the function $\mathrm{F}(x)$ of \S~\textbf{15}, a function continuous for every value of $x$, \emph{without a single exception}. By this theorem we have
\[
\lim_{\alpha=0}\frac{\mathrm{F}(x+\alpha)-2\mathrm{F}(x)+\mathrm{F}(x-\alpha)}{\alpha^2}=0,
\]
for every value of $x$ distinct from the exceptional values. Thus (\S~\textbf{17}) between two consecutive exceptional values the function $\mathrm{F}(x)$ will be a linear function of $x$. The curve
\[
y=\mathrm{F}(x)
\]
therefore forms a continuous polygonal line whose vertices correspond to the singular values, if there are any. But consider such a value $x_0$. The function $\mathrm{F}(x)$ is still
\Folio{247}%
continuous for $x=x_0$, and (\S~\textbf{16})
\[
\lim_{\alpha=0}\frac{\mathrm{F}(x_0+\alpha)+\mathrm{F}(x_0-\alpha)-2\mathrm{F}(x_0)}{\alpha}=0.
\]

Now the two quotients
\[
\frac{\mathrm{F}(x_0+\alpha)-\mathrm{F}(x_0)}{\alpha}
\quad \text{and}\quad
\frac{\mathrm{F}(x_0-\alpha)-\mathrm{F}(x_0)}{-\alpha}
\]
represent the slopes of the two sides of the polygonal line that meet at the vertex in question. The two slopes are therefore equal, and each side is the continuation of the other. We conclude that the curve
\[
y=\mathrm{F}(x)
\]
\emph{represents a straight line extending indefinitely.} Let $y=cx+c'$ be this line. We shall have, for \emph{every value of $x$}, the relation
\[
\mathrm{A}_0\frac{x^2}{2}-\mathrm{A}_1-\ldots-\frac{\mathrm{A}_n}{n^2}-\ldots=cx+c',
\]
which we shall write
\[
\mathrm{A}_0\frac{x^2}{2}-cx-c'=\mathrm{A}_1+\frac{\mathrm{A}_2}{4}+\ldots+\frac{\mathrm{A}_n}{n^2}+\ldots.
\]

The right-hand side has period $2\pi$. For the left-hand side to have the same period, we must have
\[
c=0,\qquad \mathrm{A}_0=0.
\]

There remains
\[
-c'=a_1\cos x+b_1\sin x+\ldots+\frac{a_n\cos nx+b_n\sin nx}{n^2}+\ldots;
\]
but the series on the right is \emph{uniformly} convergent. We can therefore apply the classical method of finding the coefficients with full rigor, and this gives at once
\[
a_n=0,\qquad b_n=0,
\]
and the theorem is proved.

\Unit{9.IV}
\Folio{248}%
\begin{headc}
\textbf{IV. --- The Poisson integral. --- Approximate representation\\
of functions.}
\end{headc}

\Para{19.} We shall close this Chapter by studying a celebrated integral that Poisson considered and that is closely connected with the theory of trigonometric series.

Let $f(\varphi)$ be a function that we can expand between $0$ and $2\pi$ in a Fourier series,
\[
f(\varphi)=\frac{a_0}{2}+a_1\cos\varphi+b_1\sin\varphi+\ldots+a_m\cos m\varphi+b_m\sin m\varphi+\ldots.
\]

Consider the series in ascending powers of $r$,
\[
\frac{a_0}{2}+r(a_1\cos\varphi+b_1\sin\varphi)+\ldots+r^m(a_m\cos m\varphi+b_m\sin m\varphi)+\ldots,
\]
which converges for $r\leqq1$. \emph{We are going to show that we can put it in the form of a definite integral.}

Indeed, let us form the integral
\[
\mathrm{I}=\frac{1}{2\pi}\int_0^{2\pi}f(\psi)\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi.
\]

It is easy to expand it in ascending powers of $r$. We shall recover the series above. Let us start from the formula
\[
\frac{1-r^2}{1-2r\cos\theta+r^2}=-1+\frac{1}{1-re^{i\theta}}+\frac{1}{1-re^{-i\theta}};
\]
we have
\[
\frac{1}{1-re^{i\theta}}=1+re^{i\theta}+\ldots+r^ne^{ni\theta}
+\frac{r^{n+1}e^{(n+1)i\theta}}{1-re^{i\theta}}
\]
and a similar identity on changing $i$ to $-i$. We shall therefore have
\[
\begin{aligned}
\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}
&=1+2\sum_1^n r^n\cos n(\psi-\varphi)\\
&\quad+r^{n+1}\left[\frac{e^{(n+1)i(\psi-\varphi)}}{1-re^{i(\psi-\varphi)}}
+\frac{e^{-(n+1)i(\psi-\varphi)}}{1-re^{-i(\psi-\varphi)}}\right].
\end{aligned}
\]

\Folio{249}%
Substituting in the integral $\mathrm{I}$ and observing that the remainder tends to zero, since $r$ is less than unity, we get the relation
\[
\mathrm{I}=\frac{1}{2\pi}\int_0^{2\pi}f(\psi)\,d\psi+
\frac{1}{\pi}\sum_{n=1}^{n=\infty}r^n\int_0^{2\pi}f(\psi)\cos n(\psi-\varphi)\,d\psi
\]
and finally
\[
\mathrm{I}=\frac{a_0}{2}+\sum_{n=1}^{n=\infty}r^n(a_n\cos n\varphi+b_n\sin n\varphi),
\tag{16}
\]
where we put
\[
a_n=\frac{1}{\pi}\int_0^{2\pi}f(\psi)\cos n\psi\,d\psi,\qquad
b_n=\frac{1}{\pi}\int_0^{2\pi}f(\psi)\sin n\psi\,d\psi.
\]

This is indeed the expansion we wrote down above. It is valid, \emph{a priori}, only for $r<1$, so that we cannot deduce the Fourier series from it, as we shall see in more detail in \S~\textbf{24}.

\Para{20.} The integral $\mathrm{I}$ is a function of $r$ and $\varphi$, which we can regard as a function of the polar coordinates. We have assumed $r<1$, so the point $(r,\varphi)$ will stay inside the circle of radius \emph{one}. \emph{As this point approaches a point on its circumference $\mathrm{C}$, does the integral tend to a limit?}

The answer is not immediate, for a curious circumstance arises. Since $r$ tends to \emph{one}, all the elements of the integral tend to zero except a single one, corresponding to $r=1$, $\psi=\varphi$, which is indeterminate. So we do not see at once what becomes of the integral. Besides, we have already met an example of this kind when we dealt with Dirichlet's problem for a sphere (Chap.~VI, Section~II). The integral we found then is entirely analogous to the Poisson integral that now concerns us.

The series expansion in ascending powers of $r$ gives us, if not an entirely satisfactory answer, at least a hint of the solution. When $r$ tends to unity, $\varphi$ remaining constant, the series (16) tends to $f(\varphi)$. For since we have assumed that $f(\varphi)$ can be expanded in a Fourier series, we know that this series converges for $r=1$ and represents $f(\varphi)$. We then need only
\Folio{250}%
refer to Abel's theorem on power series to conclude that the limit of the series (16) for $r=1$ is equal to $f(\varphi)$. This reasoning has the serious drawback of obliging us to let the point $(r,\varphi)$ approach the point $(1,\varphi)$ of the circumference $\mathrm{C}$ along the radius through that point. With Mr.~Schwarz\footnote{\emph{See} two memoirs by Mr.~Schwarz, \emph{Ueber die Integration der partiellen Differentialgleichung $\Delta u=0$ für die Fläche eines Kreises} (\emph{Gesammelte mathematische Abhandlungen}, second volume).} we shall take a wholly different course and study the integral $\mathrm{I}$ directly. This method will have the further advantage of freeing us from the assumption that $f(\psi)$ can be expanded in a trigonometric series.

\Para{21.} Let us consider first the case where the function $f(\psi)$, being everywhere continuous and having period $2\pi$, can be regarded as a continuous, well-defined function of the position of a point on the circumference $\mathrm{C}$.

For this study we need the value of the integral $\mathrm{I}$ for $f(\psi)=1$. We can calculate it at once. The integrand is a rational function of $\cos(\psi-\varphi)$, and the indefinite integral is the multivalued expression
\[
\frac{1}{\pi}\arctang\left(\frac{1+r}{1-r}\tang\frac{\psi-\varphi}{2}\right);
\]
applying the rule given earlier on this subject (Chap.~I, \S~\textbf{6}), we find that the value of $\mathrm{I}$ for $r<1$ is $+1$.

With this understood, let $\mathrm{A}$ denote a point $(r,\varphi)$ inside the circumference $\mathrm{C}$ with center $\mathrm{O}$, and let $\mathrm{M}_0$ be a fixed point $(1,\varphi_0)$ on this circumference. We want to find the limit to which the integral $\mathrm{I}$ corresponding to the point $(r,\varphi)$ tends as this point approaches the point $(1,\varphi_0)$ from any direction. We can write the integral $\mathrm{I}$ as
\[
\mathrm{I}=\frac{1}{2\pi}\int[f(\varphi_0)+f(\psi)-f(\varphi_0)]
\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi.
\]
the integral extending over the circumference, that is, the integration being
\Folio{251}%
taken between two values of $\psi$ that differ by $2\pi$. Thus we shall have
\[
\mathrm{I}=f(\varphi_0)+\frac{1}{2\pi}\int[f(\psi)-f(\varphi_0)]
\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi.
\]

Now, since the function $f(\psi)$ is continuous, we can find a positive quantity $2\delta$ such that on every arc of the circumference $\mathrm{C}$ shorter than $2\delta$ the oscillation of the function is less than a positive quantity $\varepsilon$, given in advance, as small as we please. We shall therefore have
\[
|f(\psi)-f(\varphi_0)|<\varepsilon,
\]
provided the arc separating the point $(1,\psi)$ from the point $(1,\varphi_0)$ is shorter than $\delta$, and this, moreover, whatever the position of the point $\mathrm{M}_0$ on the circumference $\mathrm{C}$ may be. Once fixed in this way, $\delta$ will remain constant. On the other hand, as the point $\mathrm{A}$ approaches the point $\mathrm{M}_0$, it will, from a certain value of $\varphi$ on, stay inside the angle at the center subtended by the arc $2\delta$ with midpoint $\mathrm{M}_0$. Let $\mathrm{A}_1$ denote the point where the extension of the radius $\mathrm{OA}$ meets the circumference $\mathrm{C}$, and on either side of $\mathrm{A}_1$ let us take an arc equal to $\delta$. Let $s$ be the arc of length $2\delta$ thus formed, which contains the point $\mathrm{M}_0$, and $\mathrm{S}$ the rest of the circumference. We shall divide the integral that occurs in $\mathrm{I}$ into two parts, one over $s$, the other over $\mathrm{S}$. The absolute value of the first, whatever $r$ may be, will be less than
\[
\varepsilon\frac{1}{2\pi}\int_s\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi
<\varepsilon\frac{1}{2\pi}\int_0^{2\pi}\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi=\varepsilon.
\]

Let us turn to the second integral. On the arc $\mathrm{S}$ we have
\[
1-2r\cos(\psi-\varphi)+r^2>2r-2r\cos\delta=2r(1-\cos\delta),
\]
and if $g$ denotes the maximum of $|f(\psi)|$, we see that the absolute value of the second integral will be less than
\[
\frac{g(1-r^2)}{r(1-\cos\delta)}.
\]

This quantity tends to zero as $r$ approaches unity. Notice, moreover, that it is independent of the position of the point $\mathrm{M}_0$ on $\mathrm{C}$.

Thus, given the point $\mathrm{M}_0$ on the circumference $\mathrm{C}$ and
\Folio{252}%
a fixed quantity $\eta$, as small as we please, we can mark off on either side of $\mathrm{M}_0$ an arc of length $\delta$ such that, if the point $\mathrm{A}$ stays inside the angle at the center subtended by this arc $2\delta$ and is sufficiently near the circumference, the value of the corresponding integral differs from $f(\varphi_0)$ by less than $\eta$. In other words, the integral $\mathrm{I}$ corresponding to the point $(r,\varphi)$ tends to $f(\varphi_0)$ as this point approaches the point $(1,\varphi_0)$ on the circumference $\mathrm{C}$ in any way whatever (while staying inside this circumference).

\Para{22.} It will be of some interest now to study the case where the function $f(\psi)$ is not everywhere continuous but has, at certain isolated values of $\psi$, discontinuities of the kind we have studied in the theory of trigonometric series.

We shall therefore suppose that for a certain value $\varphi_0$ the function $f(\varphi)$ has different limiting values on the two sides of the corresponding point. \emph{What value will the integral $\mathrm{I}$ approach as the point $(r,\varphi)$ approaches the point $(1,\varphi_0)$?}

To take up this question, let us first choose a particular example. If we put $f(\psi)=\psi$, we do indeed have the case in question on the circumference $\mathrm{C}$. For we may picture on this circumference a succession of values given by the preceding law as we let $\psi$ vary between $0$ and $2\pi$. For $\psi=0$ and $\psi=2\pi$ we get the same position $\mathrm{M}_0$, and the difference between the limiting values of the function on the two sides of $\mathrm{M}_0$ is plainly equal to $2\pi$. For this particular case let us form the integral $\mathrm{I}$,
\[
\frac{1}{2\pi}\int_0^{2\pi}\psi\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi.
\]

It is easy to calculate its value by a series expansion in ascending powers of $r$. The coefficients in the expansion
\[
\frac{a_0}{2}+\sum_{n=1}^{n=\infty}r^n(a_n\cos n\varphi+b_n\sin n\varphi),\qquad r<1,
\]
in which
\[
a_n=\frac{1}{\pi}\int_0^{2\pi}\psi\cos n\psi\,d\psi,\qquad
b_n=\frac{1}{\pi}\int_0^{2\pi}\psi\sin n\psi\,d\psi,
\]
\Folio{253}%
are here
\[
a_0=2\pi,\qquad a_n=0\quad(n\geqq1),\qquad b_n=-\frac{2}{n}.
\]

We have, then, the expansion
\[
\pi-2\sum_{n=1}^{n=\infty}\frac{r^n\sin n\varphi}{n}.
\]

To calculate
\[
\sum_{n=1}^{n=\infty}\frac{r^n\sin n\varphi}{n},
\]
let us take its derivative with respect to $r$, which is
\[
\sum_{n=1}^{n=\infty}r^{n-1}\sin n\varphi.
\]

Now this series is equal to the coefficient of $i=\sqrt{-1}$ in
\[
\frac{1}{r}\sum_{n=1}^{\infty}r^ne^{n\varphi i}=\frac{1}{r}\frac{re^{\varphi i}}{1-re^{\varphi i}}.
\]

Thus we shall have
\[
\sum_{n=1}^{n=\infty}r^{n-1}\sin n\varphi=
\frac{\sin\varphi}{1-2r\cos\varphi+r^2}
\]
and, on integrating,
\[
\sum_{n=1}^{n=\infty}\frac{r^n\sin n\varphi}{n}=\arctang\frac{r\sin\varphi}{1-r\cos\varphi},
\]
where the arc tangent on the right is the arc between $-\dfrac{\pi}{2}$ and $+\dfrac{\pi}{2}$ that vanishes for $r=0$. We have, then,
\[
\frac{1}{2\pi}\int_0^{2\pi}\psi\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi
=\pi-2\arctang\frac{r\sin\varphi}{1-r\cos\varphi}.
\]

The arc tangent in this formula has a very simple geometric representation. Take a circle $\mathrm{C}$ of radius \emph{one} and let $\mathrm{M}_0$ be the point corresponding to $\psi=0$, lying on $\overline{\mathrm{OX}}$
\Folio{254}%
(\emph{fig.}~14). If $\mathrm{A}$ is the point $(r,\varphi)$, we shall have
\[
\arctang\frac{r\sin\varphi}{1-r\cos\varphi}=\text{angle}\,(\mathrm{OM}_0\mathrm{A}),
\]
where this angle lies between $-\dfrac{\pi}{2}$ and $+\dfrac{\pi}{2}$. Thus, calling this angle $\alpha$, we have
\[
\pi-2\alpha
\]
as the value of the integral. As the point $\mathrm{A}$ approaches $\mathrm{M}_0$, the limiting value of this integral depends on the direction along which $\mathrm{A}$ approaches $\mathrm{M}_0$. This limit can take any value between $0$ and $2\pi$, which correspond to the extreme values $\alpha=\dfrac{\pi}{2}$, $\alpha=-\dfrac{\pi}{2}$.

\begin{center}
{\small Fig.~14.}\par\nobreak\vspace{0.15em}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\coordinate (O) at (0,0);
\coordinate (M) at (2.1,0);
\coordinate (A) at (0.798,0.693);
\draw[line width=0.45pt] (O) circle[radius=2.1cm];
\draw[line width=0.45pt] (O)--(3.96,0);
\draw[line width=0.45pt] (M)--(A);
\draw[line width=0.35pt] (1.36,0) arc[start angle=180,end angle=152,radius=0.74cm];
\fill (O) circle[radius=1.6pt];
\fill (A) circle[radius=1.6pt];
\node[below] at (O) {$\mathrm{O}$};
\node[above] at (A) {$\mathrm{A}$};
\node[above right,inner sep=1.5pt] at (M) {$\mathrm{M}_0$};
\node[below left,inner sep=1.5pt] at (3.96,0) {$x$};
\node at (1.08,0.245) {$\alpha$};
\node[above left,inner sep=1.5pt] at (127:2.1) {$(\mathrm{C})$};
\end{tikzpicture}
\end{center}

\Para{23.} After studying this particular case, we shall have no difficulty in dealing with the general case. It will suffice to confine ourselves to the case where the function $f(\psi)$ has a single point of discontinuity $\mathrm{M}_0$, which we shall suppose corresponds to $\psi=0$ or $2\pi$, so that
\[
f(+\varepsilon)\ne f(2\pi-\varepsilon).
\]

Let $\mu$ denote the difference $f(+\varepsilon)-f(2\pi-\varepsilon)$. We have to study the integral
\[
\mathrm{I}=\frac{1}{2\pi}\int_0^{2\pi}f(\psi)\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi,
\]
as the point $\mathrm{A}(r,\varphi)$ approaches $\mathrm{M}_0$.

For this purpose let us form the expression
\[
f(\psi)+\frac{\psi}{2\pi}\mu,
\]
\Folio{255}%
regarding $\psi$, as we did just now, as a function of a variable point on the circumference $\mathrm{C}$ with $\mathrm{M}_0$ as its point of discontinuity. The preceding expression will then be a continuous function, for the two limits, according as we approach $\mathrm{M}_0$ from one side or the other, are
\[
f(+\varepsilon)\quad\text{and}\quad f(2\pi-\varepsilon)+\mu.
\]

The integral
\[
\frac{1}{2\pi}\int\left[f(\psi)+\frac{\psi}{2\pi}\mu\right]
\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi
\]
therefore tends to $f(+\varepsilon)$ as the point $\mathrm{A}$ approaches $\mathrm{M}_0$ in any way whatever. We shall thus have
\[
\begin{aligned}
&\frac{1}{2\pi}\int f(\psi)\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi\\
&\qquad=-\frac{\mu}{2\pi}\left(\pi-2\arctang\frac{r\sin\varphi}{1-r\cos\varphi}\right)+\lambda,
\end{aligned}
\]
where $\lambda$ tends to $f(+\varepsilon)$ however $\mathrm{A}$ approaches $\mathrm{M}_0$. From this we conclude that
\[
\lim\mathrm{I}=f(+\varepsilon)-\frac{\mu}{2}+\frac{\mu}{\pi}\alpha,
\]
where $\alpha$ denotes the limiting direction from which $\mathrm{A}$ approaches $\mathrm{M}_0$. We see, then, that $\lim\mathrm{I}$ can take all the values between
\[
f(+\varepsilon)\quad\text{and}\quad f(2\pi-\varepsilon).
\]

In particular,
\[
\begin{array}{lll}
\text{for }\alpha=\dfrac{\pi}{2}, & \text{we shall have} & \lim\mathrm{I}=f(+\varepsilon);\\\noalign{\vskip 5pt}
\text{for }\alpha=-\dfrac{\pi}{2}, & \text{»} & \lim\mathrm{I}=f(2\pi-\varepsilon).
\end{array}
\]

When the point $\mathrm{A}$ approaches $\mathrm{M}_0$ along the radius $\mathrm{OM}_0$, the corresponding limit will be half the sum
\[
\frac{f(+\varepsilon)+f(2\pi-\varepsilon)}{2}.
\]

\Para{24.} Attempts have been made to deduce a proof of the Fourier expansion from the study of the Poisson integral. If we were
\Folio{256}%
sure that this expansion converged, the Poisson integral would indeed show, on letting $r$ tend to unity, that the value of the expansion, assumed convergent, is equal to $f(\varphi)$. But we cannot prove \emph{a priori} that the Fourier series converges. More than that, even if we take for $f(\varphi)$ a function that is everywhere continuous, the expansion may fail to converge for certain values of $\varphi$, for we know today that there are continuous functions whose Fourier series do not converge everywhere.

I am going to show, however, that we can deduce from the Poisson integral an interesting theorem on \emph{the approximate representation of a function by a finite Fourier sum}. Let us take up again the identity
\[
\begin{aligned}
\mathrm{I}&=\frac{1}{2\pi}\int_0^{2\pi}f(\psi)\frac{1-r^2}{1-2r\cos(\psi-\varphi)+r^2}\,d\psi\\
&=\frac{a_0}{2}+r(a_1\cos\varphi+b_1\sin\varphi)+\ldots\\
&\qquad+r^m(a_m\cos m\varphi+b_m\sin m\varphi)+\ldots,\qquad r<1,
\end{aligned}
\]
assuming only that the function $f(\psi)$ is continuous and has period $2\pi$. By the reasoning of \S~\textbf{21} and using the same notation, given in advance a fixed number $\varepsilon$, as small as we please, we can find an angle $\delta$ small enough to give
\[
|\mathrm{I}-f(\varphi)|<\varepsilon+\frac{g(1-r^2)}{r(1-\cos\delta)},
\]
whatever $r$ and whatever $\varphi$ may be. Now we can choose $r$ so near \emph{one} that
\[
\frac{g(1-r^2)}{r(1-\cos\delta)}<\varepsilon.
\]

Let $r_1<1$ be a value of $r$ satisfying this inequality. Once chosen in this way, $r_1$ will remain fixed. We have, whatever $\varphi$ may be,
\[
|\mathrm{I}_1-f(\varphi)|<2\varepsilon,
\]
where $\mathrm{I}_1$ denotes the value of $\mathrm{I}$ for $r=r_1$. Now the series
\[
\begin{aligned}
\mathrm{I}_1&=\frac{a_0}{2}+r_1(a_1\cos\varphi+b_1\sin\varphi)+\ldots\\
&\qquad+r_1^m(a_m\cos m\varphi+b_m\sin m\varphi)+\ldots,
\end{aligned}
\]
\Folio{257}%
whose terms are functions of $\varphi$, converges \emph{uniformly}. Indeed, since $|a_m|$ and $|b_m|$ are less than $2g$, the coefficient of $r_1^m$ stays below the fixed number $4g$. If we take $m$ so large that the remainder of the series
\[
4g\sum r_1^m,
\]
from the $m$th term on is less than $\varepsilon$, the remainder of the series representing $\mathrm{I}_1$ will also be less in absolute value than $\varepsilon$, \emph{whatever $\varphi$ may be}. Once we have chosen $m$ in this way, we shall have a certain \emph{finite} Fourier sum
\[
\begin{gathered}
\mathrm{F}(\varphi)=\mathrm{A}_0+\mathrm{A}_1\cos\varphi+\mathrm{B}_1\sin\varphi+\ldots+
\mathrm{A}_m\cos m\varphi+\mathrm{B}_m\sin\varphi m\\
(\mathrm{A}_m=a_mr_1^m,\qquad \mathrm{B}_m=b_mr_1^m),
\end{gathered}
\]
such that
\[
|\mathrm{I}_1-\mathrm{F}(\varphi)|<\varepsilon,
\]
and hence
\[
|f(\varphi)-\mathrm{F}(\varphi)|<3\varepsilon.
\]

\emph{We can therefore find a finite Fourier sum $\mathrm{F}(\varphi)$ such that $f(\varphi)$ can be represented by $\mathrm{F}(\varphi)$ for every value of $\varphi$ to within the prescribed $3\varepsilon$.}

\Para{25.} So far we have assumed that the function $f(\varphi)$ was continuous from $0$ to $2\pi$ and had period $2\pi$. Now let $f(\varphi)$ be a function defined and continuous in an interval $(\alpha,\beta)$ of length less than $2\pi$. On the portion of the circumference of radius \emph{one} where the function $f(\varphi)$ is undefined, we can take any continuous function that joins the first at $\alpha$ and $\beta$. We can apply the preceding considerations to the function thus defined on the whole circumference, and our function $f(\varphi)$, defined between $\alpha$ and $\beta$, is then represented by the \emph{finite} Fourier sum
\[
\mathrm{F}(\varphi)=\mathrm{A}_0+\mathrm{A}_1\cos\varphi+\mathrm{B}_1\sin\varphi+\ldots+
\mathrm{A}_m\cos m\varphi+\mathrm{B}_m\sin m\varphi,
\]
to within any quantity given in advance, for every value of $\varphi$ between $\alpha$ and $\beta$.

From this theorem we can deduce an interesting proposition proved by Mr.~Weierstrass, who arrived at it by
\Folio{258}%
entirely different considerations\footnote{See, in the \emph{Journal de Mathématiques}, 1886, a memoir by Mr.~Weierstrass, translated by Mr.~Laugel (\emph{Sur la possibilité d'une représentation analytique des fonctions dites arbitraires d'une variable réelle}), and my note \emph{Sur la représentation approchée des fonctions} (\emph{Comptes rendus}, vol.~CXII, 1891).}. The function $\mathrm{F}(\varphi)$ can be expanded in a series in ascending powers of $\varphi$
\[
\mathrm{F}(\varphi)=\alpha_0+\alpha_1\varphi+\ldots+\alpha_n\varphi^n+\ldots,
\]
since each term of $\mathrm{F}(\varphi)$ admits such an expansion. The series above converges uniformly in the interval $(\alpha,\beta)$. We can therefore take $n$ so large that, on putting
\[
\mathrm{P}(\varphi)=\alpha_0+\alpha_1\varphi+\ldots+\alpha_n\varphi^n,
\]
we have, \emph{for every value of $\varphi$ between $\alpha$ and $\beta$},
\[
|\mathrm{F}(\varphi)-\mathrm{P}(\varphi)|<\varepsilon,
\]
and consequently, by the analogous inequality of the preceding paragraph,
\[
|f(\varphi)-\mathrm{P}(\varphi)|<4\varepsilon.
\]

\emph{Thus, given $\varepsilon$ in advance, we can represent the function $f(\varphi)$, continuous in the interval $(\alpha,\beta)$, by a polynomial $\mathrm{P}(\varphi)$ to within the prescribed $4\varepsilon$.}

From this theorem Mr.~Weierstrass deduced an exceedingly remarkable proposition that allows us to give an analytic representation, in the form of a series expansion, of any function $f(x)$ of the real variable $x$ continuous in an interval $(\alpha,\beta)$.

Indeed, let
\[
\varepsilon_1,\quad\varepsilon_2,\quad\ldots,\quad\varepsilon_n,\quad\ldots
\]
be a decreasing sequence of positive quantities forming a convergent series. By what precedes we can then find a sequence of polynomials
\[
\mathrm{P}_1(x),\quad\mathrm{P}_2(x),\quad\ldots,\quad\mathrm{P}_n(x),\quad\ldots,
\]
\Folio{259}%
such that for $n=1,2,\ldots$ we have
\[
|f(x)-\mathrm{P}_n(x)|<\varepsilon_n
\]
for every value of $x$ between $\alpha$ and $\beta$. Now put
\[
f_0(x)=\mathrm{P}_1(x),\quad\ldots,\quad f_n(x)=\mathrm{P}_{n+1}(x)-\mathrm{P}_n(x);
\]
we shall have
\[
f_0(x)+f_1(x)+\ldots+f_n(x)=\mathrm{P}_{n+1}(x).
\]

Consequently
\[
f(x)=f_0(x)+f_1(x)+\ldots+f_n(x)+\eta_n,
\]
with
\[
|\eta_n|<\varepsilon_{n+1}.
\]

The series
\[
f_0(x)+f_1(x)+\ldots+f_n(x)+\ldots,
\]
whose terms are polynomials in $x$, will therefore converge and represent $f(x)$. So far we have used only the fact that $\displaystyle\lim_{n=\infty}\varepsilon_n=0$. Let us now prove, under the condition indicated for the $\varepsilon$'s, that the preceding series converges absolutely, that is, that the series
\[
|f_0(x)|+|f_1(x)|+\ldots+|f_n(x)|+\ldots
\]
converges. We have
\[
\begin{aligned}
|f(x)-\mathrm{P}_n(x)|&<\varepsilon_n\\
|f(x)-\mathrm{P}_{n+1}(x)|&<\varepsilon_{n+1},
\end{aligned}
\]
so
\[
|\mathrm{P}_{n+1}(x)-\mathrm{P}_n(x)|=|f_n(x)|<\varepsilon_n+\varepsilon_{n+1}.
\]

Now, since the series with general term $(\varepsilon_n+\varepsilon_{n+1})$ converges, our assertion is proved, and it also follows that the series converges uniformly.

In short, \emph{we can represent $f(x)$ by the series of polynomials
\[
f_0(x)+f_1(x)+\ldots+f_n(x)+\ldots,
\]
which converges absolutely and uniformly in the interval $(\alpha,\beta)$.}

Clearly we can give this representation in infinitely many ways.

\Folio{260}%
\Para{26.} We can extend the considerations we have just developed to functions of any number of variables. We shall confine ourselves to the case of two variables. In studying the three-term equation $\Delta\mathrm{V}=0$ we came upon an integral quite analogous to Poisson's, to which we can extend the preceding considerations. Let us return, then, to the integral (Chap.~VI, \S~\textbf{7})
\[
\mathrm{I}=\frac{1}{4\pi}\int_0^\pi\int_0^{2\pi}
\frac{1-r^2}{(1-2r\cos\gamma+r^2)^{\frac{3}{2}}}f(\theta',\psi')\sin\theta'\,d\theta'\,d\psi',
\]
where we suppose that $f(\theta',\psi')$ represents a continuous function and that $\cos\gamma$ is given by
\[
\cos\gamma=\cos\theta\cos\theta'+\sin\theta\sin\theta'\cos(\psi'-\psi).
\]

$\mathrm{I}$ is a function of $r$, $\theta$ and $\psi$. We are going to expand this function in ascending powers of $r$, as we did for the Poisson integral. But first we must make a few remarks on the expansion of the expression
\[
\frac{1}{\sqrt{1-2r\cos\gamma+r^2}}.
\]

This function can be expanded in ascending powers of $r$. The expansion converges for $r<1$, for we have
\[
1-2r\cos\gamma+r^2=(1-re^{\gamma i})(1-re^{-\gamma i}).
\]

Each of the expressions
\[
\frac{1}{\sqrt{1-re^{\gamma i}}}\qquad \text{and}\qquad \frac{1}{\sqrt{1-re^{-\gamma i}}}
\]
can be expanded in powers of $r$ for $r<1$. Thus, by the binomial formula, we have
\[
\begin{aligned}
(1-re^{\gamma i})^{-\frac{1}{2}}&=1+\frac{1}{2}re^{i\gamma}+\frac{1.3}{2.4}r^2e^{2i\gamma}+\ldots,\\
(1-re^{-\gamma i})^{-\frac{1}{2}}&=1+\frac{1}{2}re^{-i\gamma}+\frac{1.3}{2.4}r^2e^{-2i\gamma}+\ldots,
\end{aligned}
\]
\Folio{261}%
and hence, on putting
\[
\frac{1}{\sqrt{1-2r\cos\gamma+r^2}}=\mathrm{P}_0+\mathrm{P}_1r+\ldots+\mathrm{P}_nr^n+\ldots,
\]
we shall have
\[
\begin{aligned}
\mathrm{P}_n={}&\frac{1.3\ldots(2n-1)}{2.4\ldots 2n}e^{ni\gamma}
+\frac{1}{2}.\frac{1.3\ldots(2n-3)}{2.4\ldots(2n-2)}e^{(n-2)i\gamma}\\
&+\frac{1.3}{2.4}.\frac{1.3\ldots(2n-5)}{2.4\ldots(2n-4)}e^{(n-4)i\gamma}
+\ldots+\frac{1.3\ldots(2n-1)}{2.4\ldots 2n}e^{-ni\gamma}.
\end{aligned}
\]

We see that $\mathrm{P}_n$, which is necessarily real, will be a polynomial of degree $n$ in $\cos\gamma$. We shall therefore denote it by $\mathrm{P}_n(\cos\gamma)$. The preceding form shows that $\mathrm{P}_n(\cos\gamma)$ takes its greatest value for $\gamma=0$. Now for $\cos\gamma=1$ we have $\mathrm{P}_n=1$, as we see by expanding
\[
\frac{1}{\sqrt{1-2r+r^2}}=\frac{1}{1-r}.
\]

We have, then, the following inequality, which we shall need in a moment,
\[
|\mathrm{P}_n(\cos\gamma)|\leqq1.
\]

With this understood, from the expansion valid for $r<1$,
\[
\frac{1}{\sqrt{1-2r\cos\gamma+r^2}}=\mathrm{P}_0+\mathrm{P}_1(\cos\gamma).r+\ldots+\mathrm{P}_n(\cos\gamma).r^n+\ldots,
\]
we deduce, by differentiating with respect to $r$,
\[
\frac{\cos\gamma-r}{(1-2r\cos\gamma+r^2)^{\frac{3}{2}}}
=\mathrm{P}_1(\cos\gamma)+\ldots+n\mathrm{P}_n(\cos\gamma).r^{n-1}+\ldots,
\]
and hence
\[
\frac{1-r^2}{(1-2r\cos\gamma+r^2)^{\frac{3}{2}}}
=\mathrm{P}_0+3\mathrm{P}_1(\cos\gamma).r+\ldots+(2n+1)\mathrm{P}_n(\cos\gamma).r^n+\ldots,
\]
and we can regard this series as a uniformly convergent series in $\theta'$ and $\psi'$. Thus, on substituting in the integral $\mathrm{I}$, we get
\[
\mathrm{I}=\sum_{n=0}^{n=\infty}\frac{2n+1}{4\pi}r^n\int_0^\pi\int_0^{2\pi}
\mathrm{P}_n(\cos\gamma).f(\theta',\psi')\sin\theta'\,d\theta'\,d\psi',
\]
\Folio{262}%
an expansion in which the coefficient of $r^n$ is a polynomial of degree $n$ in $\cos\theta$, $\sin\theta\cos\psi$ and $\sin\theta\sin\psi$. Denoting this coefficient by $(2n+1)\mathrm{Y}_n$, we shall write
\[
\mathrm{I}=\sum_{n=0}^{n=\infty}(2n+1).\mathrm{Y}_n.r^n,
\]
and by what we have just said about $|\mathrm{P}_n(\cos\gamma)|$, we have
\[
|\mathrm{Y}_n|<g,
\]
where $g$ denotes an upper bound for $|f(\theta',\psi')|$.

\Para{27.} After these preliminaries we have very little more to do to prove that a function $f(\theta,\psi)$, continuous on the sphere of radius \emph{one}, can be represented to within $\varepsilon$ by a finite sum
\[
\mathrm{Y}_0+\mathrm{Y}_1+\ldots+\mathrm{Y}_m,
\]
where in general $\mathrm{Y}_m$ denotes a polynomial of degree $m$ in $\cos\theta$, $\sin\theta\cos\psi$ and $\sin\theta\sin\psi$. For we have the expansion
\[
\mathrm{I}(r,\theta,\psi)=\sum_{n=0}^{n=\infty}(2n+1)\mathrm{Y}_nr^n.
\]

If we refer back to our study (\emph{loc. cit.}) of the integral $\mathrm{I}$, we shall see, as in the case of a function of a single variable, that we can choose $r_1<1$ such that the series
\[
\sum_{n=0}^{n=\infty}(2n+1)\mathrm{Y}_n r_1^n
\]
differs from $f(\theta,\psi)$, whatever $\theta$ and $\psi$ may be, by less than $\varepsilon$. On the other hand, the preceding series converges uniformly, since $|\mathrm{Y}_n|<g$ and the series
\[
\sum_{n=0}^{n=\infty}(2n+1)r_1^n
\]
converges. Taking, then, a sufficiently large number $m$
\Folio{263}%
of terms to make the remainder of this last series less than $\varepsilon$, we shall have the finite sum
\[
\sum_{n=0}^{n=m}(2n+1)\mathrm{Y}_n r_1^n,
\]
which will differ from $f(\theta,\psi)$ by less than $2\varepsilon$. The theorem is therefore proved.

The consequences are obviously the same as before. If the function $f(\theta,\psi)$, instead of being defined on the whole sphere of radius \emph{one}, is defined on only part of it, we shall extend it to the rest of the sphere in any way we please, subject only to continuity, and the conclusion about the approximate representation of the function will still hold.

In the same way, by expanding $\cos\theta$, $\sin\theta\cos\psi$ and $\sin\theta\sin\psi$ in powers of $\theta$ and $\psi$, we shall have an approximate representation (to within $\varepsilon$) of the function by a polynomial in $\theta$ and $\psi$. From this we shall finally deduce the following theorem.

\emph{Any function $f(x,y)$ of the two real variables $x$ and $y$, continuous in a region $\mathrm{A}$, can be expanded in a series
\[
f_0(x,y)+f_1(x,y)+\ldots+f_n(x,y)+\ldots,
\]
the terms of this series being polynomials in $x$ and $y$.}

\ornament

\clearpage
\Unit{c10}
\Folio{264}%
\ChapHead{CHAPTER X.}{MULTIPLE SERIES.}

\Unit{10.I}
\begin{headc}
\textbf{I. --- Generalities on multiple series. Cauchy's theorem.}
\end{headc}

\Para{1.} The series expansions we considered in the two preceding Chapters were \emph{single} series, that is, the terms depended on just one integer. In Analysis we often have to consider \emph{multiple} series whose general term depends on several integers. These integers, in turn, may be arbitrary or may satisfy certain relations. Without dwelling long on the subject, we shall make a few general remarks about series with two indices. The remarks will apply equally well to series of any degree of multiplicity.

In a double series, or series with two indices, the general term $u_{m,n}$ will depend on two integers $m$ and $n$, positive or negative. Imagine the points $(m,n)$ marked on a plane with reference to two coordinate axes. To each point $(m,n)$ we shall assign the corresponding term $u_{m,n}$. We shall say that a series with two indices converges if the sum of the terms corresponding to the points enclosed by a curve of any shape tends to a definite limit as the curve extends to infinity in all directions according to an arbitrary law.

A few remarks follow at once. First of all, if a series of positive terms converges for a first sequence of curves extending to infinity in all directions according to a certain law, it also converges for any other sequence of curves, and the limit is the same. Indeed, we can always imagine a
\Folio{265}%
curve of the second sequence lying between two curves of the first, and the point is obvious. Secondly, given a series with two indices and terms of either sign, if the series we get by replacing each term by its absolute value converges, the original series also converges. The proof is the same as for single series. Finally, if the terms of a series with two indices are imaginary, the series will certainly converge whenever the series of the absolute values of its terms converges.

\Para{2.} Clearly we cannot hope to give a general rule for deciding whether a double series converges. The following theorem, an immediate generalization of Cauchy's theorem studied earlier (Chap.~I, \S~17), will often be easy to apply. Let $f(x,y)$ be a function that is always positive. We suppose that, for the values of $x$ and $y$ corresponding to any point outside a closed curve $\mathrm{C}$, the function $f$ decreases as the absolute value of $x$ and the absolute value of $y$ increase, and finally that it tends to zero as the absolute values of $x$ or of $y$ increase indefinitely. Under these conditions, \emph{the series with two indices whose general term is}
\[
f(m,n)
\]
\emph{will converge or diverge} [when we give $m$ and $n$ all possible integral values, subject only to the condition that the point $(m,n)$ lie outside the curve $\mathrm{C}$], \emph{according as the double integral}
\[
\tag{1}
\iint f(x,y)\,dx\,dy,
\]
\emph{taken over the part of the plane outside $\mathrm{C}$, does or does not have a meaning.}

To prove this, we need only look on the preceding integral as a volume $\mathrm{V}$ bounded by the surface $z=f(x,y)$, the plane $xy$, and the cylinder with right section $\mathrm{C}$. Similarly, we may regard the series
\[
\tag{2}
\sum_{m,n}f(m,n)
\]
\Folio{266}%
as representing a sum of volumes of rectangular parallelepipeds, each with a square of side one as its base and $f(m,n)$ as its height. If to each square in the plane we assign the vertex $(m,n)$ at which $x$ and $y$ both have their greatest absolute values, the sum (2) formed in this way will be a sum of parallelepipeds inside the volume $\mathrm{V}$. The series (2) will therefore converge whenever the integral (1) has a meaning. If, on the contrary, we assign to each square the vertex $(m,n)$ at which $x$ and $y$ both have their least absolute values, the sum (2) will be a sum of parallelepipeds outside the volume $\mathrm{V}$, and so the series (2) will diverge if the integral (1) is infinite.

\Para{3.} As an example, take the series with general term
\[
\frac{1}{(m^2+n^2)^\mu}\qquad(\mu>0),
\]
where $m$ and $n$ take all integral values except $m=n=0$.

We can apply Cauchy's theorem. We have to study the double integral
\[
\iint\frac{dx\,dy}{(x^2+y^2)^\mu},
\]
when we extend it over the whole plane except for a region of any shape containing the origin. If we take polar coordinates $\rho$ and $\theta$, this integral becomes
\[
\iint\frac{d\rho\,d\theta}{\rho^{2\mu-1}}.
\]

This integral will remain finite as $\rho$ increases indefinitely if
\[
2\mu-1>1\qquad\text{or}\qquad\mu>1.
\]

Thus the double series with general term $\dfrac{1}{(m^2+n^2)^\mu}$ will converge if $\mu>1$.

More generally, let
\[
ax^2+2bxy+cy^2
\]
be a positive definite quadratic form, that is, one in which $b^2-ac<0$
\Folio{267}%
and $a>0$. Consider the series with general term
\[
\frac{1}{(am^2+2bmn+cn^2)^\mu}\qquad\mu>0,
\]
again giving $m$ and $n$ all possible integral values except $m=n=0$.

This case reduces at once to the preceding one, for the positive quotient
\[
\frac{am^2+2bmn+cn^2}{m^2+n^2},
\]
whatever the integers $m$ and $n$ may be, always lies between two definite bounds different from zero. Thus, for a fixed number $k$, we have
\[
am^2+2bmn+cn^2>k(m^2+n^2),
\]
and so the terms of our series will be smaller than those of the series with general term
\[
\frac{1}{k^\mu(m^2+n^2)^\mu}
\]
and our series will therefore converge if $\mu$ is greater than one.

\Para{4.} We can easily generalize Cauchy's theorem. If the function $f(x,y,z)$ is always positive and if, for every point $x,y,z$ outside a closed surface $\mathrm{S}$, this function decreases as the absolute value of $x$, of $y$, or of $z$ increases, and if, finally, it tends to zero as the absolute values of $x$, $y$, or $z$ increase indefinitely, the triple series
\[
\sum_{m,n,p} f(m,n,p),
\]
taken over all integral values, positive or negative, of $m$, $n$, and $p$ outside the surface $\mathrm{S}$, will converge or diverge according as the triple integral
\[
\iiint f(x,y,z)\,dx\,dy\,dz,
\]
taken over all space except the volume bounded by $\mathrm{S}$, has a meaning or not.

\Folio{268}%
In particular, the triple series with general term
\[
\frac{1}{(m^2+n^2+p^2)^\mu}\qquad(\text{omitting}\ m=n=p=0)
\]
will converge if
\[
2\mu>3,
\]
as we see by transforming the corresponding integral to polar coordinates.

More generally, if $\varphi(x,y,z)$ denotes a ternary quadratic form, always positive (except for $x=y=z=0$, where it vanishes), the series with general term
\[
\frac{1}{[\varphi(m,n,p)]^\mu}
\]
will converge if $\mu$ is greater than $\dfrac{3}{2}$.

Finally, quite generally, we can consider a series of order $p$. The series with general term
\[
\frac{1}{(m_1^2+m_2^2+\ldots+m_p^2)^\mu},
\]
in which we exclude only $m_1=m_2=\ldots=m_p=0$, will converge if
\[
2\mu>p.
\]

Indeed, by Cauchy's theorem we have to study the multiple integral
\[
\int\frac{dx_1\,dx_2\ldots dx_p}{(x_1^2+x_2^2+\ldots+x_p^2)^\mu}
\]
as the region of integration grows indefinitely in all directions. Now if we put
\[
\begin{aligned}
x_1&=\rho\sin\theta_{p-1}\sin\theta_{p-2}\ldots\sin\theta_2\cos\theta_1,\\
x_2&=\rho\sin\theta_{p-1}\sin\theta_{p-2}\ldots\sin\theta_2\sin\theta_1,\\
x_3&=\rho\sin\theta_{p-1}\ldots\sin\theta_3\cos\theta_2,\\
&\hbox to 13em{\dotfill},\\
x_p&=\rho\cos\theta_{p-1},
\end{aligned}
\]
which gives a transformation to polar coordinates in the space of $p$ dimensions $(x_1,x_2,\ldots,x_p)$, we see that $dx_1\,dx_2\ldots dx_p$,
\Folio{269}%
after the transformation, will have $\rho^{p-1}$ as a factor. Now
\[
x_1^2+x_2^2+\ldots+x_p^2=\rho^2;
\]
so the part of the element that depends on $\rho$ will be $\dfrac{d\rho}{\rho^{2\mu-p+1}}$.

Thus the integral will remain finite as $\rho$ tends to infinity if
\[
2\mu-p+1>1\qquad\text{or}\qquad 2\mu>p.
\]

We conclude that, under the same conditions, if the quadratic form $f(x_1,x_2,\ldots,x_p)$ is positive definite, the multiple series with general term
\[
\frac{1}{[f(m_1,m_2,\ldots,m_p)]^\mu}
\]
will converge.

\Para{5.} We can generalize the preceding result as follows. I take this generalization from Mr.~Jordan's \emph{Cours d'Analyse} (vol.~I, p.~163). Let
\[
\mathrm{F}(x_1,x_2,\ldots,x_p)
\]
be a polynomial of degree $2n$ in $x_1,x_2,\ldots,x_p$. We suppose that the sum of the homogeneous terms of degree $2n$ in this polynomial can vanish only for $x_1=x_2=\ldots=x_p=0$.

Observe first that under these conditions the equation
\[
\tag{3}
\mathrm{F}(m_1,m_2,\ldots,m_p)=0,
\]
where the $m$ represent integers, will have only a finite number of solutions, for by our hypothesis on the terms of highest degree the values of $x_1,x_2,\ldots,x_p$ satisfying the equation
\[
\mathrm{F}(x_1,x_2,\ldots,x_p)=0
\]
must remain finite.

With this understood, consider the multiple series
\[
\sum\frac{1}{[\mathrm{F}(m_1,m_2,\ldots,m_p)]^\mu},
\]
taken over all integral values, positive or negative, of $m_1,m_2,\ldots,m_p$, except for the
\Folio{270}%
finitely many sets of values, if any, that satisfy equation (3). The ratio
\[
\frac{\mathrm{F}(m_1,m_2,\ldots,m_p)}{(m_1^2+m_2^2+\ldots+m_p^2)^n}
\]
clearly stays between two definite bounds, whatever integral values we give $m_1,m_2,\ldots,m_p$, except
\[
m_1=m_2=\ldots=m_p=0.
\]

Thus, if $k$ denotes a suitable constant, the absolute values of the terms of the series are less than the terms of the following series
\[
\sum\frac{1}{k^\mu(m_1^2+m_2^2+\ldots+m_p^2)^{n\mu}}.
\]

\emph{It will therefore converge if}
\[
2n\mu>p,
\]
and this rule will be easy to apply.

\Unit{10.II}
\begin{headc}
\textbf{II. --- Some applications}
\end{headc}

\Para{6.} The expansion of a function of two variables in a trigonometric series gives us a very general example of a multiple series. Let $f(x,y)$ be a continuous function of the two variables $x$ and $y$ such that
\[
f(x+2\pi,y)=f(x,y),\qquad f(x,y+2\pi)=f(x,y).
\]

We can expand this function in a double trigonometric series. To avoid any discussion, we shall suppose that the function has partial derivatives of the first four orders, themselves continuous and periodic. Taking $f$ as a function of $x$, we shall have the expansion
\[
f(x,y)=\frac{a_0}{2}+\sum_{m=1}^{m=\infty}(a_m\cos mx+b_m\sin mx);
\]
in which
\[
a_m=\frac{1}{\pi}\int_0^{2\pi} f(x,y)\cos mx\,dx,\qquad b_m=\frac{1}{\pi}\int_0^{2\pi} f(x,y)\sin mx\,dx.
\]

\Folio{271}%
$a_m$ and $b_m$ are continuous functions of $y$ with period $2\pi$. We can expand them in trigonometric series, and we shall have
\[
a_m=\frac{\alpha_{0,m}}{2}+\sum_{n=1}^{n=\infty}(\alpha_{n,m}\cos ny+\beta_{n,m}\sin ny),
\]
where
\[
\begin{aligned}
\alpha_{n,m}&=\frac{1}{\pi}\int_0^{2\pi}a_m\cos ny\,dy=\frac{1}{\pi^2}\int_0^{2\pi}\int_0^{2\pi}f(x,y)\cos mx\cos ny\,dx\,dy,\\
\beta_{n,m}&=\frac{1}{\pi}\int_0^{2\pi}a_m\sin ny\,dy=\frac{1}{\pi^2}\int_0^{2\pi}\int_0^{2\pi}f(x,y)\cos mx\sin ny\,dx\,dy.
\end{aligned}
\]

In just the same way we shall expand $b_m$ in a trigonometric series with coefficients $\alpha'_{n,m}$ and $\beta'_{n,m}$.

We thus get a double trigonometric series, but the terms are grouped in a particular way. Can we arrange them in any way we please? To make sure that the order of the terms is arbitrary under our hypotheses, we need only find the order of $\alpha_{n,m}$ and $\beta_{n,m}$ with respect to $n$ and $m$. Now, integrating repeatedly by parts and taking account of the periodicity of $f$ and its derivatives, we have
\[
\alpha_{n,m}=\frac{1}{m^2n^2\pi^2}\int_0^{2\pi}\int_0^{2\pi}\frac{\partial^4f}{\partial x^2\,\partial y^2}\cos mx\cos ny\,dx\,dy,
\]
and we have a similar expression for $\beta_{n,m}$, $\alpha'_{n,m}$, $\beta'_{n,m}$. The coefficients of
\[
\cos mx\cos ny,\quad\cos mx\sin ny,\quad\sin mx\cos ny,\quad\sin mx\sin ny,
\]
are therefore of the order of $\dfrac{1}{m^2n^2}$ (for $n=0$, replace $\dfrac{1}{m^2n^2}$ by $\dfrac{1}{m^2}$). Now the double series with general term $\dfrac{1}{m^2n^2}$ obviously converges. Thus, under the conditions stated, we shall have the absolutely and uniformly convergent expansion
\[
\begin{aligned}
f(x,y)=\sum_{m=0}^{m=\infty}\sum_{n=0}^{n=\infty}(\,&\alpha_{n,m}\cos mx\cos ny+\beta_{n,m}\cos mx\sin ny\\
&+\alpha'_{n,m}\sin mx\cos ny+\beta'_{n,m}\sin mx\sin ny).
\end{aligned}
\]

\Folio{272}%
\Para{7.} As a particular application, I consider the double series
\[
\sum\sum\frac{1}{(z+m\omega+n\omega')^\mu}\qquad(\mu\ \text{a positive integer});
\]
$z$ is any imaginary quantity, as are $\omega$ and $\omega'$. The ratio $\dfrac{\omega'}{\omega}$ is not real. The points represented by the imaginary quantities
\[
m\omega+n\omega'
\]
form the vertices of a lattice of parallelograms covering the entire plane. We shall suppose that $z$ does not coincide with any of these vertices. We shall show that the preceding series converges if $\mu$ is greater than \emph{two}.

Let
\[
z=x+iy,\qquad\omega=\alpha+i\beta,\qquad\omega'=\gamma+i\delta,\qquad(\alpha\delta-\beta\gamma\ne0).
\]

The series of the absolute values of the terms will be
\[
\sum\frac{1}{[(x+m\alpha+n\gamma)^2+(y+m\beta+n\delta)^2]^{\frac{\mu}{2}}}.
\]

Now by the theorem of \S~5 this series will converge if $\mu>2$. The theorem does indeed apply, for in the polynomial
\[
\mathrm{F}(m,n)=(x+m\alpha+n\gamma)^2+(y+m\beta+n\delta)^2,
\]
the sum of the terms of the second degree
\[
(m\alpha+n\gamma)^2+(m\beta+n\delta)^2
\]
can vanish only for $m=n=0$.

The function $f(z)$ of the complex variable $z$ defined by the preceding series,
\[
f(z)=\sum_{m=-\infty}^{m=+\infty}\sum_{n=-\infty}^{n=+\infty}\frac{1}{(z+m\omega+n\omega')^\mu}\qquad(\mu>2),
\]
plays a very important part in the theory of elliptic functions. Indeed, it is unchanged when we replace $z$ by $z+\omega$ and by $z+\omega'$. We shall come back to this function.

\Folio{273}%
\Para{8.} Single series give us the easiest examples of doubly periodic functions, that is, functions that remain unchanged when we replace the variable $x$ by $x+\omega$ and by $x+\omega'$. Take, for instance, the series
\[
\tag{4}
f(x)=\sum_{m=-\infty}^{m=+\infty}\frac{e^{x+m\omega}}{(1+e^{x+m\omega})^2}\qquad(\omega'=2\pi i).
\]
For every value of $x$ other than those of the form
\[
x=-m\omega+(2n+1)\pi i\qquad(m\ \text{and}\ n\ \text{integers}),
\]
this series will converge. We suppose that the real part of $\omega$ is different from zero.

We can form series in two variables $x$ and $y$ with four pairs of periods, and although they are much less interesting than the preceding series, I shall dwell on them for a moment\footnote{E.~\textsc{Picard}, \emph{Sur certaines expressions quadruplement périodiques} (\emph{Bulletin de la Société mathématique}, 1889.)}.

Let $\alpha,\beta,\alpha',\beta'$ be four \emph{real} quantities $(\alpha\beta'-\alpha'\beta\ne0)$. Let us form the series with two indices
\[
\tag{5}
\sum_{m=-\infty}^{m=+\infty}\sum_{n=-\infty}^{n=+\infty}\frac{e^{x+m\alpha+n\beta}}{(1+e^{x+m\alpha+n\beta})^2}\frac{e^{y+m\alpha'+n\beta'}}{(1+e^{y+m\alpha'+n\beta'})^2},
\]
and see whether it converges. Put
\[
u=e^x,\quad v=e^y,\quad a=e^\alpha,\quad b=e^\beta,\quad a'=e^{\alpha'},\quad b'=e^{\beta'}.
\]
The series becomes
\[
uv\sum\sum\frac{a^mb^n}{(ua^mb^n+1)^2}\,\frac{a'^mb'^n}{(va'^mb'^n+1)^2}.
\]

\emph{I say that it converges for every value of $u$ and $v$ except negative real values.}

Let us first take the series for $u=v=1$. We have
\[
\tag{6}
\sum\frac{a^mb^n}{(1+a^mb^n)^2}\,\frac{a'^mb'^n}{(1+a'^mb'^n)^2};
\]
this is a series of positive terms. Let us show that it converges.

\Folio{274}%
I consider the quotient
\[
\frac{e^x}{(1+e^x)^2};
\]
this expression is unchanged when we change $x$ to $-x$. Thus for $x$ positive we have
\[
\frac{e^x}{(1+e^x)^2}=\frac{e^{-x}}{(1+e^{-x})^2}<e^{-x}.
\]

Thus, whatever the sign of $x$, we can write
\[
\frac{e^x}{(1+e^x)^2}<e^{-|x|},
\]
and hence
\[
\frac{a^mb^n}{(1+a^mb^n)^2}\,\frac{a'^mb'^n}{(1+a'^mb'^n)^2}<e^{-|m\alpha+n\beta|-|m\alpha'+n\beta'|}.
\]

But if $x$ and $y$ denote two positive numbers, we have
\[
e^{-x-y}<e^{-\sqrt{x^2+y^2}}.
\]

Since, on the other hand, for $x$ positive and sufficiently large,
\[
e^{-x}<\frac{1}{x^\mu},
\]
where $\mu$ is any positive integer we please, it follows that
\[
e^{-x-y}<\frac{1}{(x^2+y^2)^\mu};
\]
and finally we see that the general term of our series is less than
\[
\frac{1}{[(m\alpha+n\beta)^2+(m\alpha'+n\beta')^2]^\mu}.
\]

The series (6) will therefore converge.

Now give $u$ and $v$ any values we please, provided they are not negative real numbers. Changing $m$ to $-m$ and $n$ to $-n$, we can write the general term of our series
\Folio{275}%
in the form
\[
\frac{a^mb^n}{(1+a^mb^n)^2}\,\frac{a'^mb'^n}{(1+a'^mb'^n)^2}\left(\frac{1+a^mb^n}{u+a^mb^n}\right)^2\left(\frac{1+a'^mb'^n}{v+a'^mb'^n}\right)^2.
\]

Now the absolute value of the quotient $\dfrac{1+a^mb^n}{u+a^mb^n}$ is the ratio of the distances from the points $1$ and $u$ to the point $-a^mb^n$, that is, to a point on the negative part of the real axis. This ratio will therefore stay between two finite bounds. The same will hold for $\dfrac{1+a'^mb'^n}{v+a'^mb'^n}$. Consequently the series (5) will converge absolutely, except when $e^x$ and $e^y$ are real and negative, that is, if we put $x=x'+ix''$, $y=y'+iy''$, when
\[
x''=(2k+1)\pi,\qquad y''=(2k'+1)\pi\qquad(k\ \text{and}\ k'\ \text{integers}).
\]

The expression (5) is unchanged when we replace
\[
\begin{aligned}
x&\ \text{by}\ x+2\pi i,\\
y&\ \text{by}\ y+2\pi i,
\end{aligned}
\]
and, further, when we simultaneously replace
\[
x\ \text{by}\ x+\alpha\quad\text{and}\quad y\ \text{by}\ y+\alpha';
\]
or again
\[
x\ \text{by}\ x+\beta\quad\text{and}\quad y\ \text{by}\ y+\beta'.
\]

This, then, is a quadruply periodic \emph{expression}. Since there are values of $x$ and $y$ for which the expression has no meaning, we cannot regard it as a \emph{function} of $x$ and $y$ whose value we can always follow continuously from one pair $(x_1,y_1)$ to another $(x_2,y_2)$.

\Para{9.} The preceding expression will give us an example of an expansion in a trigonometric series. Let us just change the notation a little. I consider the series
\[
\begin{aligned}
\mathfrak{F}(x,y)=\sum_{m=-\infty}^{m=+\infty}\sum_{n=-\infty}^{n=+\infty}&\frac{e^{\alpha(x+m\omega)+\beta(y+n\omega')}}{[1+e^{\alpha(x+m\omega)+\beta(y+n\omega')}]^2}\\
&{}\times\frac{e^{\alpha'(x+m\omega)+\beta'(y+n\omega')}}{[1+e^{\alpha'(x+m\omega)+\beta'(y+n\omega')}]^2},
\end{aligned}
\]
where $\omega$, $\omega'$, $\alpha$, $\alpha'$, $\beta$, and $\beta'$ are still real, and $\alpha\beta'-\alpha'\beta$ differs from
\Folio{276}%
zero. Clearly the only change from the expression we considered above is a linear substitution on the variables. The table of periods for the preceding expression is
\[
\begin{array}{|c|c|}
\hline x&y\\
\hline \omega&0\\
0&\omega'\\
\mathrm{G}i&\mathrm{G}'i\\
\mathrm{H}i&\mathrm{H}'i\\
\hline
\end{array}
\]

$\mathrm{G}$, $\mathrm{G}'$, $\mathrm{H}$, and $\mathrm{H}'$ are defined by the two systems of equations
\[
\begin{aligned}
\alpha\mathrm{G}+\beta\mathrm{G}'&=2\pi,&\alpha\mathrm{H}+\beta\mathrm{H}'&=0;\\
\alpha'\mathrm{G}+\beta'\mathrm{G}'&=0,&\alpha'\mathrm{H}+\beta'\mathrm{H}'&=2\pi.
\end{aligned}
\]

The expression has no meaning for the values corresponding on the one hand to
\[
\alpha x''+\beta y''=(2k+1)\pi,
\]
and on the other to
\[
\alpha'x''+\beta'y''=(2h+1)\pi,
\]
where, as before, we put
\[
x=x'+ix'',\qquad y=y'+iy''.
\]

Thus the function $\mathfrak{F}(x,y)$ is defined, in particular, for all real values of $x$ and $y$, and it has the periods $\omega$ and $\omega'$. We can therefore expand it in a trigonometric series. It is the coefficients of this expansion that we are going to find.

\Para{10.} Before taking up the case of two variables, I shall treat the case of a single variable, that is, the expansion of $f(x)$ from \S~8,
\[
f(x)=\sum_{m=-\infty}^{m=+\infty}\frac{e^{x+m\omega}}{(1+e^{x+m\omega})^2},
\]
where $\omega$ is real.

\Folio{277}%
Since the function $f(x)$ is even, we shall have\footnote{In the theory of trigonometric series we assumed that the function $f(x)$ was defined on the interval $(0,2\pi)$. The expansion was then in sines and cosines of multiples of $x$. If the function $f(x)$ is defined on the interval $(0,\omega)$, the expansion will be in sines and cosines of $\dfrac{2\pi x}{\omega}$, as we see at once by making the change of variable
\[
x'=\frac{2\pi x}{\omega},
\]
which takes the interval $(0,\omega)$ into the interval $(0,2\pi)$.}
\[
f(x)=\sum\mathrm{A}_p\cos\frac{2p\pi x}{\omega}.
\]

Let us calculate the coefficients $\mathrm{A}_p$. We shall have
\[
\mathrm{A}_p=\frac{2}{\omega}\int_0^\omega\left[\sum_{m=-\infty}^{m=+\infty}\frac{e^{x+m\omega}}{(1+e^{x+m\omega})^2}\right]\cos\frac{2p\pi x}{\omega}\,dx,
\]
which we can at once transform into
\[
\begin{aligned}
\mathrm{A}_p&=\frac{2}{\omega}\int_{-\infty}^{+\infty}\frac{e^x}{(1+e^x)^2}\cos\frac{2p\pi x}{\omega}\,dx\\
&=\frac{4}{\omega}\int_0^\infty\frac{e^x}{(1+e^x)^2}\cos\frac{2p\pi x}{\omega}\,dx.
\end{aligned}
\]

We have to evaluate the preceding integral. Putting $\dfrac{2p\pi}{\omega}=a$, we have the integral
\[
\int_0^\infty\frac{e^x}{(1+e^x)^2}\cos ax\,dx
\]
which, on integrating by parts, we can write
\[
\frac{1}{2}-a\int_0^\infty\frac{\sin ax}{(1+e^x)}\,dx;
\]
but
\[
\frac{1}{1+e^x}=e^{-x}-e^{-2x}+\ldots+(-1)^{n-1}e^{-nx}+\frac{(-1)^ne^{-(n+1)x}}{1+e^{-x}};
\]
hence
\[
\begin{aligned}
\int_0^\infty\frac{\sin ax\,dx}{1+e^x}={}&\frac{a}{1+a^2}-\frac{a}{2^2+a^2}+\ldots\\
&+(-1)^{n-1}\frac{a}{n^2+a^2}+(-1)^n\int_0^\infty\frac{e^{-(n+1)x}}{1+e^{-x}}\sin ax\,dx,
\end{aligned}
\]
\Folio{278}%
if we observe that
\[
\int_0^\infty\sin ax\,e^{-nx}\,dx=\frac{a}{n^2+a^2}.
\]

Now it is easy to see that the remainder
\[
\int_0^\infty\frac{e^{-(n+1)x}}{1+e^{-x}}\sin ax\,dx
\]
tends to zero as $n$ increases indefinitely. Indeed, the absolute value of this integral is less than
\[
\int_0^\infty e^{-(n+1)x}\,dx=\frac{1}{n+1}.
\]

Consequently we shall have
\[
\int_0^\infty\frac{e^x}{(1+e^x)^2}\cos ax\,dx=\frac{1}{2}+\sum_{n=1}^{n=\infty}(-1)^n\frac{a^2}{n^2+a^2}.
\]

Now we have the identity
\[
\frac{1}{2}+\sum_{n=1}^{n=\infty}\frac{(-1)^n a^2}{n^2+a^2}=\frac{\pi ai}{2\sin\pi ai}\qquad(i=\sqrt{-1})\quad\mbox{\footnotemark};
\]
\footnotetext{This formula follows from the expansion
\[
\frac{1}{\sin z}=\frac{1}{z}+2z\sum_{m=1}^{m=\infty}\frac{(-1)^m}{z^2-m^2\pi^2}.
\]
(\emph{See}, for example, \textsc{Briot} and \textsc{Bouquet}, \emph{Fonctions elliptiques}, p.~284.)}

We conclude that
\[
\mathrm{A}_p=\frac{4\pi a}{\omega(e^{\pi a}-e^{-\pi a})}.
\]

The expansion we wanted is therefore
\[
f(x)=\frac{1}{\omega}+\frac{4\pi}{\omega}\sum_{p=1}^{p=\infty}\frac{a}{e^{\pi a}-e^{-\pi a}}\cos ax
\]
where
\[
a=\frac{2p\pi}{\omega}.
\]

\Folio{279}%
\Para{11.} Let us now return to the function $\mathfrak{F}(x,y)$ of two variables and expand it in a trigonometric series. Since this function satisfies the relation
\[
\mathfrak{F}(x,y)=\mathfrak{F}(-x,-y),
\]
its expansion will obviously have the form
\[
\sum\sum\mathrm{A}_{p,q}\cos\frac{2p\pi x}{\omega}\cos\frac{2q\pi y}{\omega'}+\mathrm{B}_{p,q}\sin\frac{2p\pi x}{\omega}\sin\frac{2q\pi y}{\omega'}.
\]

Let us first calculate $\mathrm{A}_{p,q}$. We have
\[
\mathrm{A}_{p,q}=\frac{4}{\omega\omega'}\int_0^\omega\int_0^{\omega'}\mathfrak{F}(x,y)\cos\frac{2p\pi x}{\omega}\cos\frac{2q\pi y}{\omega'}\,dx\,dy
\]
which at once becomes
\[
\begin{aligned}
\mathrm{A}_{p,q}=\frac{4}{\omega\omega'}\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}&\frac{e^{\alpha x+\beta y}}{(1+e^{\alpha x+\beta y})^2}\frac{e^{\alpha'x+\beta'y}}{(1+e^{\alpha'x+\beta'y})^2}\\
&{}\times\cos\frac{2p\pi x}{\omega}\cos\frac{2q\pi y}{\omega'}\,dx\,dy.
\end{aligned}
\]

Put
\[
\alpha x+\beta y=u,\qquad \alpha'x+\beta'y=v,
\]
which gives
\[
x=\lambda u+\mu v,\qquad y=\lambda'u+\mu'v.
\]
On putting
\[
\begin{aligned}
\lambda&=\frac{\beta'}{\alpha\beta'-\alpha'\beta},& \lambda'&=\frac{-\alpha'}{\alpha\beta'-\alpha'\beta},\\
\mu&=\frac{-\beta}{\alpha\beta'-\alpha'\beta},& \mu'&=\frac{\alpha}{\alpha\beta'-\alpha'\beta},
\end{aligned}
\]
we shall have
\[
\begin{aligned}
\mathrm{A}_{p,q}={}&\frac{4(\lambda\mu'-\lambda'\mu)}{\omega\omega'}\int_{-\infty}^{+\infty}\int_{-\infty}^{+\infty}\frac{e^u}{(1+e^u)^2}\,\frac{e^v}{(1+e^v)^2}\\
&{}\times\cos a(\lambda u+\mu v)\cos b(\lambda'u+\mu'v)\,du\,dv,
\end{aligned}
\]
where
\[
a=\frac{2p\pi}{\omega},\qquad b=\frac{2q\pi}{\omega'}.
\]

Now replace
\[
2\cos a(\lambda u+\mu v)\cos b(\lambda'u+\mu'v)
\]
by
\[
\begin{aligned}
&\cos(a\lambda+b\lambda')u\mathbin{.}\cos(a\mu+b\mu')v-\sin(a\lambda+b\lambda')u\sin(a\mu+b\mu')v\\
{}+{}&\cos(a\lambda-b\lambda')u\mathbin{.}\cos(a\mu-b\mu')v-\sin(a\lambda-b\lambda')u\sin(a\mu-b\mu')v.
\end{aligned}
\]

\Folio{280}%
The part involving the sines disappears on integration. We are left with the sum of two double integrals. Each is the product of two single integrals of the type we met in the case of one variable. After simplifying, we have
\[
\mathrm{A}_{p,q}=\frac{8}{\omega\omega'(\alpha\beta'-\alpha'\beta)}\left[\frac{\mathrm{A}}{e^{\mathrm{A}}-e^{-\mathrm{A}}}\,\frac{\mathrm{B}}{e^{\mathrm{B}}-e^{-\mathrm{B}}}+\frac{\mathrm{A}'}{e^{\mathrm{A}'}-e^{-\mathrm{A}'}}\,\frac{\mathrm{B}'}{e^{\mathrm{B}'}-e^{-\mathrm{B}'}}\right],
\]
where we put
\[
\begin{aligned}
\mathrm{A}&=\frac{2\pi^2}{\alpha\beta'-\alpha'\beta}\left(\frac{p\beta'}{\omega}-\frac{q\alpha'}{\omega'}\right),& \mathrm{B}&=\frac{2\pi^2}{\alpha\beta'-\alpha'\beta}\left(-\frac{p\beta}{\omega}+\frac{q\alpha}{\omega'}\right),\\
\mathrm{A}'&=\frac{2\pi^2}{\alpha\beta'-\alpha'\beta}\left(\frac{p\beta'}{\omega}+\frac{q\alpha'}{\omega'}\right),& \mathrm{B}'&=\frac{2\pi^2}{\alpha\beta'-\alpha'\beta}\left(-\frac{p\beta}{\omega}-\frac{q\alpha}{\omega'}\right).
\end{aligned}
\]

We find the second coefficient $\mathrm{B}_{p,q}$ by a very similar calculation. In the parentheses we simply have a difference in place of a sum. This gives
\[
\mathrm{B}_{p,q}=\frac{8}{\omega\omega'(\alpha\beta'-\alpha'\beta)}\left(-\frac{\mathrm{A}}{e^{\mathrm{A}}-e^{-\mathrm{A}}}\,\frac{\mathrm{B}}{e^{\mathrm{B}}-e^{-\mathrm{B}}}+\frac{\mathrm{A}'}{e^{\mathrm{A}'}-e^{-\mathrm{A}'}}\,\frac{\mathrm{B}'}{e^{\mathrm{B}'}-e^{-\mathrm{B}'}}\right).
\]

This is the trigonometric series expansion. As we see, it bears some resemblance to the trigonometric series expansion of the elliptic function considered above and, from a certain point of view, we may regard it as an extension of that expansion to the case of two variables.

\Unit{10.III}
\begin{headc}
\textbf{III. --- An example of multiple series in which the integers are not arbitrary.}
\end{headc}

\Para{12.} In the multiple series we have dealt with so far, the integers on which the general term of the series depended were arbitrary and took all values between $-\infty$ and $+\infty$. It will often be otherwise. I shall give an example\footnote{\emph{See} my memoir \emph{Sur une classe de groupes discontinus de substitutions linéaires} (\emph{Acta math.}, vol.~I).}. Let us start with the ternary quadratic form
\[
u^2+v^2-w^2.
\]

\Folio{281}%
I consider the substitutions with integer coefficients
\[
\begin{aligned}
u&=\mathrm{M}_1\mathrm{U}+\mathrm{P}_1\mathrm{V}+\mathrm{R}_1\mathrm{W},\\
v&=\mathrm{M}_2\mathrm{U}+\mathrm{P}_2\mathrm{V}+\mathrm{R}_2\mathrm{W},\\
w&=\mathrm{M}_3\mathrm{U}+\mathrm{P}_3\mathrm{V}+\mathrm{R}_3\mathrm{W}
\end{aligned}
\]
that transform the form into itself, that is, those for which we have identically
\[
u^2+v^2-w^2=\mathrm{U}^2+\mathrm{V}^2-\mathrm{W}^2.
\]
We shall have the relations
\[
\tag{7}
\left\{\begin{aligned}
\mathrm{M}_1^2+\mathrm{M}_2^2-\mathrm{M}_3^2&=1,\\
\mathrm{P}_1^2+\mathrm{P}_2^2-\mathrm{P}_3^2&=1,\\
\mathrm{R}_1^2+\mathrm{R}_2^2-\mathrm{R}_3^2&=-1,\\
\mathrm{P}_1\mathrm{M}_1+\mathrm{P}_2\mathrm{M}_2-\mathrm{P}_3\mathrm{M}_3&=0,\\
\mathrm{M}_1\mathrm{R}_1+\mathrm{M}_2\mathrm{R}_2-\mathrm{M}_3\mathrm{R}_3&=0,\\
\mathrm{P}_1\mathrm{R}_1+\mathrm{P}_2\mathrm{R}_2-\mathrm{P}_3\mathrm{R}_3&=0.
\end{aligned}\right.
\]

These are the equations the nine integers $(\mathrm{M},\mathrm{P},\mathrm{R})$ must satisfy. With the help of these relations we can at once solve the formulas of substitution for $\mathrm{U}$, $\mathrm{V}$, and $\mathrm{W}$. We find
\[
\begin{aligned}
\mathrm{U}&=\phantom{-}\mathrm{M}_1u+\mathrm{M}_2v-\mathrm{M}_3w,\\
\mathrm{V}&=\phantom{-}\mathrm{P}_1u+\mathrm{P}_2v-\mathrm{P}_3w,\\
\mathrm{W}&=-\mathrm{R}_1u-\mathrm{R}_2v+\mathrm{R}_3w,
\end{aligned}
\]
from which we conclude that the system (7) is entirely equivalent to the following one
\[
\tag{8}
\left\{\begin{aligned}
\mathrm{M}_1^2+\mathrm{P}_1^2-\mathrm{R}_1^2&=1,\\
\mathrm{M}_2^2+\mathrm{P}_2^2-\mathrm{R}_2^2&=1,\\
\mathrm{M}_3^2+\mathrm{P}_3^2-\mathrm{R}_3^2&=-1,\\
\mathrm{M}_1\mathrm{M}_2+\mathrm{P}_1\mathrm{P}_2-\mathrm{R}_1\mathrm{R}_2&=0,\\
\mathrm{M}_2\mathrm{M}_3+\mathrm{P}_2\mathrm{P}_3-\mathrm{R}_2\mathrm{R}_3&=0,\\
\mathrm{M}_3\mathrm{M}_1+\mathrm{P}_3\mathrm{P}_1-\mathrm{R}_3\mathrm{R}_1&=0.
\end{aligned}\right.
\]

There are \emph{infinitely many} integers $(\mathrm{M},\mathrm{P},\mathrm{R})$ satisfying equations (7) or the equivalent system (8).

With this understood, consider the \emph{set of substitutions acting
\Folio{282}%
on the variables $x$ and $y$}
\[
\tag{S}
\mathrm{X}=\frac{\mathrm{M}_1x+\mathrm{P}_1y+\mathrm{R}_1}{\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3},\qquad \mathrm{Y}=\frac{\mathrm{M}_2x+\mathrm{P}_2y+\mathrm{R}_2}{\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3}.
\]

These substitutions form a \emph{group}. By this we mean that two substitutions of this form, made in succession, give a new substitution of the same type. This is obvious, since the product of two substitutions, each of which transforms a given form into itself, must be a substitution with the same property.

\emph{We are going to show that the group of substitutions $\mathrm{S}$ is discontinuous at the points $(x,y)$ inside the circle}
\[
\tag{\ensuremath{\Gamma}}
x^2+y^2=1,
\]
that is, about each point $\mathrm{A}$ inside this circle we can draw an area so small that the only point in it corresponding to that point under the substitutions of the group is the point $\mathrm{A}$ itself.

\Para{13.} Observe first that from the identity
\[
\mathrm{U}^2+\mathrm{V}^2-\mathrm{W}^2=u^2+v^2-w^2,
\]
we deduce at once
\[
\mathrm{X}^2+\mathrm{Y}^2-1=\frac{1}{(\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3)^2}(x^2+y^2-1).
\]

It follows that if the point $(x,y)$ is inside the circle $\Gamma$, so is the point $(\mathrm{X},\mathrm{Y})$. Observe now that there can be only a \emph{finite} number of substitutions in the group for which $|\mathrm{R}_3|$ is less than a given quantity. This follows from equations (7) and (8). The equation
\[
\mathrm{M}_3^2+\mathrm{P}_3^2=\mathrm{R}_3^2-1,
\]
for example, shows that we can bound the absolute values of $\mathrm{M}_3$ and $\mathrm{P}_3$ in terms of $|\mathrm{R}_3|$, and the first three equations of (7) show us in turn that the same holds for $\mathrm{M}_1$, $\mathrm{P}_1$, $\mathrm{R}_1$ and $\mathrm{M}_2$, $\mathrm{P}_2$, $\mathrm{R}_2$.

Let us show further, and this is the essential point, that as the
\Folio{283}%
absolute value of $\mathrm{R}_3$ increases indefinitely, the point $(x,y)$ remaining inside the circle $\Gamma$, the expression
\[
|\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3|
\]
\emph{itself increases indefinitely}. Indeed, we have
\[
\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3=\mathrm{R}_3\left(1+\frac{\mathrm{M}_3}{\mathrm{R}_3}x+\frac{\mathrm{P}_3}{\mathrm{R}_3}y\right),
\]
and if we put
\[
\left|\frac{\mathrm{M}_3}{\mathrm{R}_3}\right|=\mu,\qquad \left|\frac{\mathrm{P}_3}{\mathrm{R}_3}\right|=\nu,\qquad |x|=x',\qquad |y|=y',
\]
we shall have
\[
\left|1+\frac{\mathrm{M}_3}{\mathrm{R}_3}x+\frac{\mathrm{P}_3}{\mathrm{R}_3}y\right|>1-\mu x'-\nu y',
\]
where the right-hand side is positive, as we are about to show. Indeed, we can write it
\[
\frac{1-(\mu x'+\nu y')^2}{1+\mu x'+\nu y'};
\]
now since
\[
\mu^2+\nu^2\leqq 1,
\]
the identity
\[
(\mu x'+\nu y')^2=(\mu^2+\nu^2)(x'^2+y'^2)-(\mu y'-\nu x')^2
\]
shows that
\[
(\mu x'+\nu y')^2<x'^2+y'^2.
\]

It follows that
\[
\left|1+\frac{\mathrm{M}_3}{\mathrm{R}_3}x+\frac{\mathrm{P}_3}{\mathrm{R}_3}y\right|>\frac{1-x'^2-y'^2}{2};
\]
and the inequality
\[
|\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3|>|\mathrm{R}_3|\frac{1-x^2-y^2}{2},
\]
gives the stated result at once. Moreover, since $|\mathrm{R}_3|$ is at least equal to one, the denominator $\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3$ cannot vanish, and so the substitution
\[
\mathrm{X}=\frac{\mathrm{M}_1x+\mathrm{P}_1y+\mathrm{R}_1}{\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3},\qquad \mathrm{Y}=\frac{\mathrm{M}_2x+\mathrm{P}_2y+\mathrm{R}_2}{\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3}
\]
\Folio{284}%
always gives a definite value for $\mathrm{X}$ and $\mathrm{Y}$ \emph{when the point $(x,y)$ is inside the circle $\Gamma$}.

\Para{14.} With these observations the discontinuity of the group is proved at once. Indeed, the relation
\[
1-\mathrm{X}^2-\mathrm{Y}^2=\frac{1}{(\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3)^2}(1-x^2-y^2)
\]
shows that
\[
1-\mathrm{X}^2-\mathrm{Y}^2<\frac{4}{\mathrm{R}_3^2(1-x^2-y^2)};
\]
thus, as the absolute value of $\mathrm{R}_3$ increases indefinitely in the sequence of substitutions, the point $(\mathrm{X},\mathrm{Y})$ comes closer and closer to the circumference $\Gamma$. It follows that the points corresponding to the point $(x,y)$ must be a finite distance from it. Thus in a sufficiently small area about the point $(x,y)$, the only point that corresponds to it under the substitutions of the group is the point itself. \emph{The group is discontinuous.}

\Para{15.} The determinant of the substitution
\[
\begin{vmatrix}
\mathrm{M}_1&\mathrm{P}_1&\mathrm{R}_1\\
\mathrm{M}_2&\mathrm{P}_2&\mathrm{R}_2\\
\mathrm{M}_3&\mathrm{P}_3&\mathrm{R}_3
\end{vmatrix}
\]
is necessarily equal to $\pm1$. From now on we shall consider only those substitutions for which this determinant is equal to $+1$. They form a subgroup of the general group we have studied so far.

It will be useful to calculate the functional determinant
\[
\frac{\mathrm{D}(\mathrm{X},\mathrm{Y})}{\mathrm{D}(x,y)}=\frac{\partial \mathrm{X}}{\partial x}\frac{\partial \mathrm{Y}}{\partial y}-\frac{\partial \mathrm{X}}{\partial y}\frac{\partial \mathrm{Y}}{\partial x}.
\]
a simple calculation gives
\[
\frac{\mathrm{D}(\mathrm{X},\mathrm{Y})}{\mathrm{D}(x,y)}=\frac{1}{(\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3)^3}.
\]

\Folio{285}%
With this understood, we are going to prove that \emph{the multiple series}
\[
\sum\frac{1}{|\mathrm{M}_3x_0+\mathrm{P}_3y_0+\mathrm{R}_3|^3},
\]
\emph{taken over all the substitutions of the group, converges}, where as always the point $(x_0,y_0)$ lies inside the circle $\Gamma$.

To prove this, suppose \emph{first} that the point $(x_0,y_0)$ is such that only the identity substitution (that is, $\mathrm{X}=x$, $\mathrm{Y}=y$) takes it into itself. This is obviously what happens for a point chosen arbitrarily. About the point $(x_0,y_0)$ draw a small area $\delta_0$. The substitutions of the group will transform this area into an infinite sequence $\delta_1,\delta_2,\ldots$. If the area $\delta_0$ is small enough, the areas $\delta$ will all lie outside one another and have no parts in common. This follows at once from the discontinuity of the group and the fact that only the identity substitution can take the point $(x_0,y_0)$, and consequently each point of $\delta_0$, into itself. The sum of the areas $\delta$ is obviously finite, since it is less than the area of the circle $\Gamma$. Now this sum is
\[
\iint d\mathrm{X}\,d\mathrm{Y},
\]
taken over all the areas $\delta$.

But the integral
\[
\iint d\mathrm{X}\,d\mathrm{Y},
\]
taken over an area $\delta$ that is the transform of $\delta_0$ by the substitution $(\mathrm{S})$, can be written
\[
\iint\frac{dx\,dy}{|\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3|^3}
\]
taken over $\delta_0$. We can therefore write the sum of the areas $\delta$ in the form
\[
\iint\sum\frac{1}{|\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3|^3}\,dx\,dy,
\]
where the sum $\sum$ extends over all the substitutions of the group and the double integral over the area $\delta_0$. Since this area is arbitrary, it is
\Folio{286}%
clear that the preceding integral can have a finite value only if the series
\[
\sum\frac{1}{|\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3|^3}
\]
converges. To be more precise, we may observe that, by what we said above,
\[
\frac{1}{|\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3|}=\frac{\mathrm{A}}{|\mathrm{R}_3|},
\]
where $\mathrm{A}$ is a positive quantity that depends on $x$ and $y$ but remains, when $(x,y)$ lies inside an area with no point in common with the circumference $\Gamma$, between two \emph{fixed} bounds, positive and different from zero. The preceding integral can then be written
\[
\sum\frac{1}{|\mathrm{R}_3|^3}\iint\mathrm{A}^3\,dx\,dy.
\]

Now since the double integral is finite and different from zero, the sum
\[
\sum\frac{1}{|\mathrm{R}_3|^3},
\]
taken over all the substitutions of the group, must be finite (we must remember that in evaluating the preceding sum several terms may correspond to the same value of $\mathrm{R}_3$). The convergence of the preceding series does indeed show that the series
\[
\sum\frac{1}{|\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3|^3}
\]
converges for every point $(x,y)$ inside the circle $\Gamma$, not only for an arbitrary position of the point in $\Gamma$, but even when several substitutions take the point into itself.

\Para{16.} The preceding result enables us to form a great many absolutely convergent multiple series representing remarkable functions of $x$ and $y$. Let $\mathrm{R}(x,y)$ be a rational function of $x$ and $y$ that remains continuous inside the circle $\Gamma$ with at most a finite number of exceptions. Further, we make the essential assumption that on the
\Folio{287}%
circumference of the circle itself it remains finite. An example would be the function
\[
\frac{1}{x^2+y^2}.
\]

Another would be the function
\[
\frac{1}{a-x-y},
\]
where $a$ is a positive quantity greater than $\sqrt{2}$ (so that the straight line $a-x-y=0$ does not cut the circle $\Gamma$).

Let us now form the series
\[
\sum\mathrm{R}\left(\frac{\mathrm{M}_1x+\mathrm{P}_1y+\mathrm{R}_1}{\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3},\frac{\mathrm{M}_2x+\mathrm{P}_2y+\mathrm{R}_2}{\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3}\right)\frac{1}{(\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3)^3},
\]
taking the sum over all substitutions of the group. By hypothesis the function $\mathrm{R}$ becomes discontinuous only at a finite number of points. Consider the set $\mathrm{E}$ of points corresponding to them under the substitutions of the group.

Suppose that $x$ is not a point of this set. The preceding series will converge, for the absolute value of
\[
\mathrm{R}\left(\frac{\mathrm{M}_1x+\mathrm{P}_1y+\mathrm{R}_1}{\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3},\frac{\mathrm{M}_2x+\mathrm{P}_2y+\mathrm{R}_2}{\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3}\right)
\]
will always be less than a fixed number, and since the series
\[
\sum\frac{1}{|\mathrm{M}_3x+\mathrm{P}_3y+\mathrm{R}_3|^3}
\]
converges, we conclude at once that the proposed series converges. If $(x,y)$ coincided with a point of the set $\mathrm{E}$, one term or a finite number of terms in the series would become infinite. The others would form a convergent series.

The preceding series represents a function $\mathrm{F}(x,y)$ with a remarkable property. Suppose we apply to $(x,y)$ a substitution of the group
\[
\left(x,y,\frac{\mu_1x+\pi_1y+\rho_1}{\mu_3x+\pi_3y+\rho_3},\frac{\mu_2x+\pi_2y+\rho_2}{\mu_3x+\pi_3y+\rho_3}\right).
\]
\Folio{288}%
Each term of the new series equals a term of the first series multiplied by the cube of the denominator in the substitution formulas.

Thus we have
\[
\mathrm{F}\left(\frac{\mu_1x+\pi_1y+\rho_1}{\mu_3x+\pi_3y+\rho_3},\frac{\mu_2x+\pi_2y+\rho_2}{\mu_3x+\pi_3y+\rho_3}\right)=(\mu_3x+\pi_3y+\rho_3)^3\mathrm{F}(x,y).
\]

These functions are analogous to the functions of one variable that Mr.~Poincaré calls theta-Fuchsian and that play such an important part in his theory of Fuchsian functions [\textsc{Poincaré}, \emph{Mémoire sur les fonctions fuchsiennes} (\emph{Acta mathematica}, vol.~I)].

\clearpage
\Unit{c11}
\Folio{289}%
\PartHead{PART THREE.}{GEOMETRIC APPLICATIONS OF INFINITESIMAL CALCULUS.}
\ChapHead{CHAPTER XI.}{THEORY OF ENVELOPES. --- RULED SURFACES.\\CONGRUENCES AND COMPLEXES.}

\Unit{11.I}
\begin{headc}\textbf{I. --- Theory of envelopes. --- Developable surfaces.}\end{headc}

\Para{1.} Let us first recall a few formulas for space curves and surfaces. We have seen that the square of the differential of an arc of a curve is given by the formula
\[
ds^2=dx^2+dy^2+dz^2.
\]

On a space curve we can choose, quite arbitrarily, the direction in which the arc increases. The tangent drawn at any point $\mathrm{M}$ of the curve in the direction of increasing arcs is then a perfectly definite ray. Throughout what follows we shall use $\alpha$, $\beta$, $\gamma$ for the cosines of the angles this direction makes with the coordinate axes. With this convention we shall have
\[
\alpha=\frac{dx}{ds},\qquad \beta=\frac{dy}{ds},\qquad \gamma=\frac{dz}{ds}.
\]

For surfaces, if $p$ and $q$ denote the partial derivatives
\Folio{290}%
$\dfrac{\partial z}{\partial x}$ and $\dfrac{\partial z}{\partial y}$, the equation of the tangent plane at a point $(x,y,z)$ is
\[
\mathrm{Z}-z=p(\mathrm{X}-x)+q(\mathrm{Y}-y).
\]

If, instead of defining the surface by giving $z$ as a function of $x$ and $y$, we give the three equations
\[
x=f(u,v),\qquad y=\varphi(u,v),\qquad z=\psi(u,v),
\]
where $u$ and $v$ are arbitrary parameters, the equation of the tangent plane will be
\[
(\mathrm{X}-x)\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}+(\mathrm{Y}-y)\frac{\mathrm{D}(z,x)}{\mathrm{D}(u,v)}+(\mathrm{Z}-z)\frac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}=0,
\]
where, as before, we put
\[
\frac{\mathrm{D}(y,z)}{\mathrm{D}(u,v)}=\frac{\partial y}{\partial u}\frac{\partial z}{\partial v}-\frac{\partial y}{\partial v}\frac{\partial z}{\partial u}.
\]

If the point in question is a simple point of the surface, corresponding to the values $u_0$ and $v_0$ of $u$ and $v$, we can always assume that the parametric representation is such that the three functional determinants in the preceding equation do not vanish simultaneously for $u=u_0$, $v=v_0$. We shall always make this assumption in what follows.

\Para{2.} Given a family of curves represented by the equation
\[
f(x,y,a)=0,
\]
in which an arbitrary parameter $a$ occurs, we know that to find the envelope of this family of curves we eliminate $a$ between the preceding equation and the equation found by differentiation
\[
\frac{\partial f}{\partial a}=0.
\]

Moreover, the envelope is tangent to each of the curves it envelops.

Likewise, given the family of surfaces
\[
f(x,y,z,a)=0,\tag{1}
\]
we find the envelope of this surface, that is, the locus of the limiting intersections of each surface with the infinitely near surface,
\Folio{291}%
by eliminating $a$ between this equation and
\[
\frac{\partial f}{\partial a}=0.\tag{2}
\]

The curve defined by equations (1) and (2), which is the limit of the intersection of the surface (1) with an infinitely near surface, is called the \emph{characteristic} of the surface. The enveloping surface is the locus of the characteristics. Each surface it envelops is tangent to it at every point of the corresponding characteristic. We need only recall these quite elementary propositions.

\Para{3.} In place of a family of surfaces depending on a single arbitrary parameter, let us now consider a family of surfaces
\[
f(x,y,z,a,b)=0,\tag{3}
\]
depending on two parameters $a$ and $b$.

Starting from two definite values $a$ and $b$ and giving these parameters increments $\Delta a$ and $\Delta b$, we shall have a neighboring surface
\[
f(x,y,z,a+\Delta a,b+\Delta b)=0,
\]
which will cut the first along a certain curve $\mathrm{C}$. As $\Delta a$ and $\Delta b$ tend to zero, the limiting position of the curve $\mathrm{C}$ will depend on the limit of the ratio $\dfrac{\Delta b}{\Delta a}$. To be precise, let us take $b$ to be a function of $a$, say $b=\varphi(a)$. The limiting curve will then be represented by equations (3) and
\[
\frac{\partial f}{\partial a}+\frac{\partial f}{\partial b}\varphi'(a)=0.\tag{4}
\]

Whatever the arbitrary function $\varphi(a)$ may be, the curves defined by equations (3) and (4) will have in common the points defined, for each pair of values of $a$ and $b$, by the equations
\[
\left\{\begin{aligned}{}&f(x,y,z,a,b)=0,\\&\frac{\partial f}{\partial a}=0,\\&\frac{\partial f}{\partial b}=0.\end{aligned}\right.\tag{5}
\]

\Folio{292}%
We suppose, as is generally the case, that for arbitrary values of $a$ and $b$ these three equations determine isolated points $(x,y,z)$. On eliminating $a$ and $b$, the three equations (5) define a surface $\mathrm{S}$ called \emph{the envelope} of the \emph{two}-parameter family of surfaces represented by equation (3).

Take an arbitrary point $(x,y,z)$ on the surface $\mathrm{S}$. For these values of $x,y,z$ equations (5) will have a common solution in $a$ and $b$. \emph{The surface} (3) \emph{corresponding to these values of $a$ and $b$ and the surface $\mathrm{S}$ are tangent at $(x,y,z)$.} Indeed, the coefficients $p$ and $q$ in the equation of the tangent plane to the surface (3) are given by the equations
\[
\frac{\partial f}{\partial x}+p\frac{\partial f}{\partial z}=0,\qquad \frac{\partial f}{\partial y}+q\frac{\partial f}{\partial z}=0.
\]

To find the coefficients $p$ and $q$ in the equation of the tangent plane to the surface $\mathrm{S}$, we can imagine that we have solved the last two equations (5) for $a$ and $b$ as functions of $x,y,z$ and substituted these expressions in the first. This gives
\[
\begin{aligned}\frac{\partial f}{\partial x}+p\frac{\partial f}{\partial z}+\frac{\partial f}{\partial a}\left(\frac{\partial a}{\partial x}+p\frac{\partial a}{\partial z}\right)+\frac{\partial f}{\partial b}\left(\frac{\partial b}{\partial x}+p\frac{\partial b}{\partial z}\right)&=0,\\\frac{\partial f}{\partial y}+q\frac{\partial f}{\partial z}+\frac{\partial f}{\partial a}\left(\frac{\partial a}{\partial y}+q\frac{\partial a}{\partial z}\right)+\frac{\partial f}{\partial b}\left(\frac{\partial b}{\partial y}+q\frac{\partial b}{\partial z}\right)&=0,\end{aligned}
\]
which reduce to the preceding equations since $\dfrac{\partial f}{\partial b}=\dfrac{\partial f}{\partial a}=0$. This proves the theorem.

Notice that since the equation of the tangent plane to a surface generally depends on two arbitrary parameters, we may, from the point of view we have just taken, regard any surface as the envelope of its tangent planes.

\Para{4.} Let us now consider a family of space curves represented by two equations
\[
\left\{\begin{aligned}{}&f(x,y,z,a)=0,\\&\varphi(x,y,z,a)=0,\end{aligned}\right.\tag{C}
\]
containing an arbitrary parameter $a$. Let us see whether these space curves have an envelope, that is, whether there is a curve $\Gamma$
\Folio{293}%
to which the curves $\mathrm{C}$ remain tangent. If so, there will be a point of contact on each curve $\mathrm{C}$, and the coordinates of this point will be functions of $a$. Let the letter $d$ denote the differentials corresponding to a displacement along the curve $\mathrm{C}$. We shall have
\[
\begin{aligned}\frac{\partial f}{\partial x}dx+\frac{\partial f}{\partial y}dy+\frac{\partial f}{\partial z}dz&=0,\\\frac{\partial\varphi}{\partial x}dx+\frac{\partial\varphi}{\partial y}dy+\frac{\partial\varphi}{\partial z}dz&=0.\end{aligned}
\]

Let $\delta$ be a differential corresponding to a displacement along the curve $\Gamma$. We shall have
\[
\begin{aligned}\frac{\partial f}{\partial x}\delta x+\frac{\partial f}{\partial y}\delta y+\frac{\partial f}{\partial z}\delta z+\frac{\partial f}{\partial a}\delta a&=0,\\\frac{\partial\varphi}{\partial x}\delta x+\frac{\partial\varphi}{\partial y}\delta y+\frac{\partial\varphi}{\partial z}\delta z+\frac{\partial\varphi}{\partial a}\delta a&=0.\end{aligned}
\]

Now, since the curves $\mathrm{C}$ and $\Gamma$ are tangent, we must have
\[
\frac{dx}{\delta x}=\frac{dy}{\delta y}=\frac{dz}{\delta z};
\]
from this we conclude that
\[
\frac{\partial f}{\partial a}=0,\qquad \frac{\partial\varphi}{\partial a}=0.
\]

Thus the three functions $x,y,z$ of $a$ corresponding to the point of contact must satisfy the \emph{four} equations
\[
f(x,y,z,a)=0,\qquad \varphi(x,y,z,a)=0,\qquad \frac{\partial f}{\partial a}=0,\qquad \frac{\partial\varphi}{\partial a}=0.
\]

These four equations \emph{must therefore have a common solution in $x,y,z$}, whatever $a$ may be. This necessary condition is quite obviously sufficient.

In certain cases the family of curves may be given by the equations
\[
\begin{aligned}x&=f(t,\alpha),\\y&=\varphi(t,\alpha),\\z&=\psi(t,\alpha);\end{aligned}
\]
for a fixed value of $\alpha$, varying the parameter $t$ gives us a curve of the family. The enveloping curve, if it exists, will be determined by the expression for $t$ as a function of $\alpha$. The
\Folio{294}%
two directions
\[
\frac{\partial f}{\partial t}\delta t,\qquad \frac{\partial\varphi}{\partial t}\delta t,\qquad \frac{\partial\psi}{\partial t}\delta t
\]
and
\[
\frac{\partial f}{\partial t}\delta t+\frac{\partial f}{\partial\alpha}\delta\alpha,\qquad \frac{\partial\varphi}{\partial t}\delta t+\frac{\partial\varphi}{\partial\alpha}\delta\alpha,\qquad \frac{\partial\psi}{\partial t}\delta t+\frac{\partial\psi}{\partial\alpha}\delta\alpha
\]
must coincide. We must therefore have
\[
\frac{\dfrac{\partial f}{\partial t}}{\dfrac{\partial f}{\partial\alpha}}=\frac{\dfrac{\partial\varphi}{\partial t}}{\dfrac{\partial\varphi}{\partial\alpha}}=\frac{\dfrac{\partial\psi}{\partial t}}{\dfrac{\partial\psi}{\partial\alpha}}.
\]

These two equations must have a common solution in $t$, whatever $\alpha$ may be.

An important class of space curves having an envelope is that of the characteristics of surfaces depending on one parameter, which we spoke of in \S~\textbf{2}. Indeed, in this case the four equations are
\[
f(x,y,z,a)=0,\qquad \frac{\partial f}{\partial a}=0,\qquad \frac{\partial f}{\partial a}=0,\qquad \frac{\partial^2f}{\partial a^2}=0;
\]
they reduce to three,
\[
f=0,\qquad \frac{\partial f}{\partial a}=0,\qquad \frac{\partial^2f}{\partial^2a}=0.
\]

The values of $x,y,z$ as functions of $a$ that we find from these three equations define the curve to which the characteristics remain tangent.

\Para{5.} A particularly interesting case is that in which the surface $f$ reduces to a plane. Take, then, the moving plane
\[
\mathrm{A}x+\mathrm{B}y+\mathrm{C}z+\mathrm{D}=0,
\]
where $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$ and $\mathrm{D}$ depend on a parameter $a$. To find the characteristic of this plane we adjoin to the preceding equation the equation
\[
\mathrm{A}'x+\mathrm{B}'y+\mathrm{C}'z+\mathrm{D}'=0,
\]
where the primes denote derivatives with respect to $a$. This characteristic is a straight line, and the locus of these lines is a
\Folio{295}%
ruled surface all of whose generators will remain tangent to a space curve. This curve will be defined by the two preceding equations and the following one
\[
\mathrm{A}''x+\mathrm{B}''y+\mathrm{C}''z+\mathrm{D}''=0.
\]

These three equations define $x,y,z$ as functions of $a$, and so we have the curve to which all the lines in question remain tangent.

Any surface that is the envelope of a moving plane depending on a single arbitrary parameter is called a \emph{developable surface}. From what we have just seen, a developable surface is the locus of the tangents to a certain space curve.

Conversely, the locus of the tangents to any space curve is a developable surface. Indeed, we shall prove that through each tangent to a space curve $\Gamma$ we can draw a plane
\[
\mathrm{A}(\mathrm{X}-x)+\mathrm{B}(\mathrm{Y}-y)+\mathrm{C}(\mathrm{Z}-z)=0\tag{6}
\]
depending only on the parameter $t$, in terms of which $x,y,z$ are expressed for the space curve, and such that its characteristic is precisely the tangent to the curve $\Gamma$ at the point $(x,y,z)$.

The characteristic of this plane is given by equation (6) and the following one
\[
\frac{d\mathrm{A}}{dt}(\mathrm{X}-x)+\frac{d\mathrm{B}}{dt}(\mathrm{Y}-y)+\frac{d\mathrm{C}}{dt}(\mathrm{Z}-z)-\mathrm{A}\frac{dx}{dt}-\mathrm{B}\frac{dy}{dt}-\mathrm{C}\frac{dz}{dt}=0.
\]

These equations will represent the tangent if
\[
\begin{aligned}\mathrm{A}\,dx+\mathrm{B}\,dy+\mathrm{C}\,dz&=0,\\d\mathrm{A}\,dx+d\mathrm{B}\,dy+d\mathrm{C}\,dz&=0.\end{aligned}
\]

These are the two equations the unknown functions $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$ of $t$ must satisfy. We can replace them by the following two, entirely equivalent to them,
\[
\begin{aligned}\mathrm{A}\,dx+\mathrm{B}\,dy+\mathrm{C}\,dz&=0,\\\mathrm{A}\,d^2x+\mathrm{B}\,d^2y+\mathrm{C}\,d^2z&=0,\end{aligned}
\]
which determine quantities proportional to $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$, and
\Folio{296}%
hence the equation of the plane (6) is determined. We shall meet this plane again later under the name of \emph{osculating plane}.

\Para{6.} All developable surfaces satisfy a partial differential equation that characterizes them. By definition the coefficients in the equation of the tangent plane to a developable surface depend on only one parameter. Now if we write the equation of the tangent plane in the form
\[
\mathrm{Z}-z=p(\mathrm{X}-x)+q(\mathrm{Y}-y)\qquad \left(p=\frac{\partial z}{\partial x},\quad q=\frac{\partial z}{\partial y}\right),
\]
we see that the partial derivatives $p$ and $q$, functions of the two independent variables $x$ and $y$, are functions of a single parameter and consequently functions of one another, say
\[
p=\varphi(q).
\]

Now introduce the second partial derivatives
\[
\frac{\partial^2z}{\partial x^2}=r,\qquad \frac{\partial^2z}{\partial x\,\partial y}=s,\qquad \frac{\partial^2z}{\partial y^2}=t;
\]
differentiating the preceding identity first with respect to $x$ and then with respect to $y$, we have
\[
r=\varphi'(q)s,\qquad s=\varphi'(q)t
\]
and hence
\[
rt-s^2=0.
\]

Thus for any developable surface, when we take $z$ as a function of $x$ and $y$, the preceding partial differential equation is satisfied.

We shall prove the converse, that is, that to every function $z$ of $x$ and $y$ satisfying the equation
\[
rt-s^2=0,
\]
there corresponds a developable surface.

Let us return to the equation of the tangent plane
\[
\mathrm{Z}-p\mathrm{X}-q\mathrm{Y}-(z-px-qy)=0.
\]

I say first that the three coefficients
\[
p,\quad q,\quad z-px-qy
\]
\Folio{297}%
are functions of one of them. From the equation $rt-s^2=0$, which we can write
\[
\frac{\partial p}{\partial x}\frac{\partial q}{\partial y}-\frac{\partial p}{\partial y}\frac{\partial q}{\partial x}=0,
\]
we conclude first that $p$ is a function of $q$, say $p=\varphi(q)$. Next, the functional determinant of
\[
z-px-qy\quad\text{and}\quad q,
\]
reduces to $x(rt-s^2)$ and so will vanish too. Thus $z-px-qy$ is also a function of $q$, say
\[
z-px-qy=\mathrm{F}(q).\tag{7}
\]

This being so, along each of the lines on the surface represented by the equation
\[
q=\mathrm{const.},
\]
the tangent plane is the same at every point. We shall see that these are straight lines.

To see this, take the total differential of both sides of the identity (7). We shall have
\[
-x\,dp-y\,dq=\mathrm{F}'(q)\,dq
\]
or
\[
-x\varphi'(q)-y=\mathrm{F}'(q).\tag{8}
\]

This second identity (8), together with the identity (7), shows that the locus of the points of the surface at which $q$ has a constant value is a straight line. The line is given by the two equations
\[
\begin{aligned}z-x\varphi(q)-qy&=\mathrm{F}(q),\\-x\varphi'(q)-y&=\mathrm{F}'(q),\end{aligned}
\]
and we see further that the surface is the envelope of a moving plane depending on an arbitrary parameter.

Clearly the preceding calculation assumes that $q$ is a function of $x$ and $y$ that does not reduce to a constant. If it did, we would argue with $p$ in place of $q$. If $p$ and $q$ were both constant, the surface would obviously be a plane.

\Folio{298}%
\Para{7.} The curve to which the generators of a developable surface remain tangent is called the \emph{cuspidal edge} of the surface. The reason for this name is as follows. Any plane meeting the cuspidal edge at a point $\mathrm{M}$ cuts the surface along a curve that has a cusp at $\mathrm{M}$.

To prove this, take the point $\mathrm{M}$ as origin, the tangent to the curve at $\mathrm{M}$ as the $x$-axis, and the cutting plane as the $zy$-plane. The axes need not be rectangular. Expressing $y$ and $z$ as functions of $x$ and expanding by Taylor's formula, we shall have for the curve
\[
\begin{aligned}y&=ax^2+bx^3+\ldots,\\z&=a'x^2+b'x^3+\ldots.\end{aligned}
\]

Any tangent will therefore be represented by the equations
\[
\begin{aligned}\mathrm{Y}-y&=(2ax+3bx^2+\ldots)(\mathrm{X}-x),\\\mathrm{Z}-z&=(2a'x+3b'x^2+\ldots)(\mathrm{X}-x).\end{aligned}
\]

We take a section by the plane $\mathrm{X}=0$, so we shall have
\[
\begin{aligned}\mathrm{Y}&=y-x(2ax+3bx^2+\ldots)=-ax^2+\ldots,\\\mathrm{Z}&=z-x(2a'x+3b'x^2+\ldots)=-a'x^2+\ldots.\end{aligned}
\]

Thus we have a plane curve on which the coordinates of any point are expressed in terms of a parameter $x$. Since the expressions for $\mathrm{Y}$ and $\mathrm{Z}$ begin with a term in $x^2$, the value $x=0$ of the parameter will generally correspond to a cusp of the curve.

\Para{8.} Suppose the generators of a developable surface are represented by the two equations
\[
x=az+p,\qquad y=bz+q,
\]
where $a$, $p$, $b$, $q$ depend on a parameter $\alpha$. These four functions cannot be arbitrary. We find at once the relation they must satisfy by writing down the condition that these lines have an envelope. The two equations
\[
a'z+p'=0,\qquad b'z+q'=0
\]
\Folio{299}%
must give the same value for $z$. We therefore have
\[
a'q'-b'p'=0.
\]

Let us find the order of the shortest distance between two infinitely near tangents to a space curve. The shortest distance between the two lines
\[
\begin{aligned}x&=az+p,& y&=bz+q,\\x&=(a+\Delta a)z+p+\Delta p,& y&=(b+\Delta b)z+q+\Delta q\end{aligned}
\]
is
\[
\delta=\frac{\Delta a\,\Delta q-\Delta b\,\Delta p}{\sqrt{(\Delta a)^2+(\Delta b)^2+(a\Delta b-b\Delta a)^2}};
\]
now, replacing
\[
\Delta a\qquad\text{by}\qquad da+\frac{1}{2}\,d^2a+\frac{1}{6}\,d^3a+\ldots,
\]
and doing the same for $\Delta b$, $\Delta p$, $\Delta q$, we have
\[
\begin{aligned}{}&\Delta a\,\Delta q-\Delta b\,\Delta p\\&\quad=da\,dq-db\,dp+\tfrac{1}{2}(d^2a\,dq+d^2q\,da-d^2b\,dp-d^2p\,db)+\ldots,\end{aligned}
\]
where the terms omitted are of order higher than the third. Now the second term is the differential of the first, which vanishes by the condition found above. Thus the numerator in the shortest distance $\delta$ is at least of the fourth order. Since the denominator is of the first, it follows that $\delta$ is at least of the third order. We owe this interesting observation to Mr.~Bouquet, who went on to show that the distance cannot always be of the fourth order except in the case of plane curves, where it is exactly zero, and in that of a conical surface.

Indeed, the terms of the fourth order in the numerator are
\[
\tfrac{1}{6}(d^3a\,dq+d^3q\,da-d^3b\,dp-d^3p\,db)+\tfrac{1}{4}(d^2a\,d^2q-d^2b\,d^2p).
\]

Suppose this expression vanishes identically. Since by hypothesis we have
\[
d^2a\,dq+d^2q\,da-d^2b\,dp-d^2p\,db=0,
\]
\Folio{300}%
which on differentiation gives
\[
d^3a\,dq+d^3q\,da-d^3b\,dp-d^3p\,db=2(d^2b\,d^2p-d^2a\,d^2q),
\]
we conclude that
\[
d^2a\,d^2q-d^2b\,d^2p=0.
\]

Now we can write
\[
dq=\lambda\,db,\qquad dp=\lambda\,da,
\]
since
\[
da\,dq-db\,dp=0,
\]
and substituting in the preceding identity we find
\[
d\lambda\,(db\,d^2a-da\,d^2b)=0.\tag{9}
\]

Suppose first that $d\lambda=0$. Then $\lambda$ will be constant and we shall have
\[
q=\lambda b+\mu,\qquad p=\lambda a+\mu',
\]
where $\mu$ and $\mu'$ are constants. The equations of the line will therefore be
\[
x-\mu'=a(z+\lambda),\qquad y-\mu=b(z+\lambda);
\]
the surface will be a cone with vertex at the point
\[
(x=\mu',y=\mu,z=-\lambda).
\]

Leaving this case aside and taking the second factor in (9), we shall have
\[
\frac{d^2a}{da}=\frac{d^2b}{db}.
\]

If $\alpha$ is the parameter on which $a$ and $b$ depend, we shall therefore have
\[
\log\frac{da}{d\alpha}=\log\frac{db}{d\alpha}+\log\mathrm{C},
\]
where $\mathrm{C}$ is a constant, and finally
\[
a=\mathrm{C}b+\mathrm{C}',
\]
where $\mathrm{C}'$ is another constant.

Now let $(x,y,z)$ be the coordinates of the point of contact of the line with its envelope. We have
\[
\frac{dx}{a}=\frac{dy}{b}=\frac{dz}{1},
\]
\Folio{301}%
hence
\[
dx=\mathrm{C}\,dy+\mathrm{C}'\,dz,
\]
and so
\[
x=\mathrm{C}y+\mathrm{C}'z+\mathrm{C}'',
\]
that is, the curve whose tangents we have been considering is a plane curve.

In place of a family of lines that remain tangent to a curve, we can consider, as we did in (\textbf{4}), a family of space curves having an envelope. Mr.~Bouquet's theorem extends to this general case. That is, the shortest distance between two infinitely near curves is at least of the third order.

By the shortest distance between two infinitely near curves we mean the shortest distance between two points, one on each curve, very near their respective points of contact.

This extension of Mr.~Bouquet's theorem will be found in Mr.~Darboux's memoir, \emph{Sur les solutions singulières des équations aux dérivées partielles} (\emph{Savants étrangers}, vol.~XXVII, 2nd~series, p.~41). The additional observation, however, has no counterpart in the general case.

\Unit{11.II}
\begin{headc}\textbf{II. --- Ruled surfaces. --- Congruences of straight lines.}\end{headc}

\Para{9.} We have just studied the ruled surfaces whose generators have an envelope. Let us now take quite generally a moving line
\[
x=az+p,\qquad y=bz+q,
\]
whose coefficients $a$, $b$, $p$, $q$ depend on an arbitrary parameter $\alpha$. This line generates a ruled surface. Let $\mathrm{D}$ be a generator corresponding to the value $\alpha$ of the parameter. Let us find the equation of the tangent plane to the surface at a point $\mathrm{M}$ of $\mathrm{D}$, the point being determined by the value of $z$. The equation of the tangent plane is of the form
\[
\mathrm{X}-a\mathrm{Z}-p+\lambda(\mathrm{Y}-b\mathrm{Z}-q)=0.
\]

The tangent to any curve drawn on the surface through $\mathrm{M}$ will determine this plane. Consider the section by the plane $\mathrm{Z}=z$. The direction cosines of its tangent
\Folio{302}%
are proportional to $a'z+p'$, $b'z+q'$ and $0$. We shall therefore have
\[
a'z+p'+\lambda(b'z+q')=0,
\]
and hence the equation of the tangent plane is
\[
(b'z+q')(\mathrm{X}-a\mathrm{Z}-p)-(a'z+p')(\mathrm{Y}-b\mathrm{Z}-q)=0,
\]
where, of course, the letters with primes represent the derivatives with respect to $\alpha$.

In particular, we can recover at once the condition for the tangent plane to be the same at every point of the generator. The quotient $\dfrac{b'z+q'}{a'z+p'}$ must be independent of $z$, and we do indeed come back to the condition
\[
b'p'-a'q'=0.
\]

Returning to the general case, let us see how the tangent plane varies as $\mathrm{M}$ moves along the generator $\mathrm{D}$. For this purpose suppose that $\mathrm{D}$ coincides with the $z$-axis, that is, that $a$, $b$, $p$, $q$ vanish for the value of $\alpha$ corresponding to the generator. The equation of the tangent plane becomes
\[
\mathrm{X}(b'z+q')-\mathrm{Y}(a'z+p')=0.
\]

If $\psi$ denotes the angle this plane makes with the plane $\widehat{z\mathrm{O}x}$ at the point $\mathrm{M}$, we have
\[
\tang\psi=\frac{b'z+q'}{a'z+p'}.
\]

Likewise for the tangent plane at the point $\mathrm{M}_1(0,0,z_1)$ we have
\[
\tang\psi'=\frac{b'z_1+q'}{a'z_1+p'},
\]
and the tangent of the angle between these two tangent planes is
\[
\tang(\psi-\psi')=\frac{(z-z_1)(b'p'-a'q')}{(a'z+p')(a'z_1+p')+(b'z+q')(b'z_1+q')}.
\]

The numerator contains $b'p'-a'q'$, which we suppose different from zero. The denominator will be independent of $z$ if
\[
z_1(a'^2+b'^2)+a'p'+b'q'=0.
\]

\Folio{303}%
On the generator $\mathrm{D}$ let $\mathrm{I}$ be the point corresponding to this value of $z_1$. Calling $\theta$ the angle the tangent plane at $\mathrm{M}$ makes with the tangent plane at $\mathrm{I}$, we have
\[
\tang\theta=\mathrm{K}.\overline{\mathrm{IM}},
\]
where $\mathrm{K}$ is a constant, that is, independent of the position of $\mathrm{M}$ on $\mathrm{D}$. This law of variation of the tangent plane is due to Chasles.

\Para{10.} The point $\mathrm{I}$ is called the \emph{central} point on the generator $\mathrm{D}$. The preceding calculation led us to it quite naturally. We can define it geometrically as follows. Still taking the generator $\mathrm{D}$ as the axis $\mathrm{O}z$, we shall have for the infinitely near generator $\mathrm{D}'$
\[
\begin{aligned}x&=z\,da+dp,\\y&=z\,db+dq.\end{aligned}
\]

The common perpendicular to $\mathrm{D}$ and $\mathrm{D}'$ projects onto the $xy$-plane in a straight line through the origin perpendicular to the projection of $\mathrm{D}'$. The equation of this line will therefore be
\[
\frac{y}{x}=-\frac{da}{db}.
\]

On the other hand, this last equation represents a plane containing $\mathrm{O}z$ and cutting $\mathrm{D}'$ at a point whose $z$ is given by the equality
\[
-\frac{da}{db}=\frac{z\,db+dq}{z\,da+dp},
\]
or
\[
z(da^2+db^2)+da\,dp+db\,dq=0,
\]
that is,
\[
z(a'^2+b'^2)+a'p'+b'q'=0.
\]

This is the relation that defines the coordinate $z_1$ of the central point. Thus this point is the limiting position on $\mathrm{D}$ of the foot of the common perpendicular to $\mathrm{D}$ and the infinitely near generator.

\Para{11.} As an example of ruled surfaces, let us study the most general ruled surface of the third order. Through any point of such a surface there passes only one straight generator,
\Folio{304}%
for otherwise every generator would meet three fixed generators and the surface would then be a quadric. Now we can draw infinitely many conics on the surface, since any plane through a generator cuts the surface along a curve of the second degree. The points of such a conic can be determined individually. Hence the generators of the surface that meet this conic can also be determined individually; that is, the surface is a unicursal ruled surface, or, in other words, the equations of the moving generator can be put in the form
\[
x=az+p,\qquad y=bz+q,
\]
where $a$, $p$, $b$, $q$ are \emph{rational} functions of one parameter.

Every plane section of the surface is a unicursal curve, for if we adjoin the equation of a plane to the two preceding equations, these three equations will determine $x,y,z$ as rational functions of one parameter. Thus the section is a cubic with a double point. There are therefore infinitely many double points on the surface, forming a curve. Along this line, which is a double curve of the surface, two sheets of the surface cross. Obviously this double curve can only be a straight line, for otherwise every plane section would have at least two double points and would therefore break up. Thus we reach the conclusion that the surface has a double curve which is a straight line $\mathrm{D}$.

This being so, any generator meets the line $\mathrm{D}$. Indeed, if this were not so, we could take two arbitrary generators and the line $\mathrm{D}$. There would be infinitely many lines meeting these three lines and forming a surface of the second degree. Now each generator of the second system on this quadric would meet our skew surface of the third order in four points and would consequently lie on it. Our surface would therefore be reducible. Take, then, four arbitrary generators, which, as we have just seen, meet $\mathrm{D}$. We can draw two lines meeting these four generators. One will be $\mathrm{D}$. Call the second $\mathrm{G}$. It will lie on the surface, which it meets in four points. Thus, besides the singular line $\mathrm{D}$, we have a second straight directrix
\Folio{305}%
$\mathrm{G}$. These two lines do not meet (we leave aside the exceptional case in which they coincide). All the generators of the surface meet $\mathrm{D}$ and $\mathrm{G}$. We have proved this for $\mathrm{D}$. We see it at once for $\mathrm{G}$ on observing that the generator through an arbitrary point of the surface must be the line through this point that meets both $\mathrm{D}$ and $\mathrm{G}$. We now have the clearest possible picture of the surface. Every plane through $\mathrm{G}$ cuts the surface along two generators that meet on $\mathrm{D}$. All these pairs of lines together form the surface, two sheets of which visibly intersect along $\mathrm{D}$.

By a homographic transformation we can arrange for the line $\mathrm{G}$ to go off to infinity in the direction of a given plane. The surface so transformed is then a \emph{conoid}. Taking as the $xy$-plane a plane to which all the generators remain parallel, and as the $z$-axis the directrix of the conoid, we reduce the equation of the surface to
\[
z=f\left(\frac{y}{x}\right),
\]
and since the surface must be of the third degree, its equation will be of the form
\[
z(a'x^2+2b'xy+c'y^2)=ax^2+2bxy+cy^2.
\]

This is the form to which we can reduce the equation of a ruled surface of the third order. Here the $z$-axis is the double line of the surface.

\Para{12.} Without dwelling any longer on ruled surfaces, let us pass to systems of straight lines depending on two arbitrary parameters. We consider, then, the set of lines
\[
x=az+p,\qquad y=bz+q,
\]
where $a$, $b$, $p$, $q$ depend on two arbitrary parameters $\alpha$ and $\beta$. This set is called a \emph{congruence of straight lines}.

Taking any generator $\mathrm{D}$ of the congruence, corresponding to the values $\alpha_0$ and $\beta_0$ of the parameters, let us first set ourselves the following problem. \emph{Can we draw through $\mathrm{D}$ a
\Folio{306}%
developable surface whose generators belong to the congruence?} To do this we must see whether we can establish a relation between $\alpha$ and $\beta$, say $\beta=\varphi(\alpha)$, such that the corresponding ruled surface is developable and, in addition, $\beta_0=\varphi(\alpha_0)$. Let us write down the condition for the ruled surface corresponding to a relation between $\alpha$ and $\beta$ to be developable.

We have
\[
da\,dq-db\,dp=0
\]
or, on expanding,
\[
\left\{\begin{aligned}{}&\quad\left(\frac{\partial a}{\partial\alpha}d\alpha+\frac{\partial a}{\partial\beta}d\beta\right)\left(\frac{\partial q}{\partial\alpha}d\alpha+\frac{\partial q}{\partial\beta}d\beta\right)\\&-\left(\frac{\partial b}{\partial\alpha}d\alpha+\frac{\partial b}{\partial\beta}d\beta\right)\left(\frac{\partial p}{\partial\alpha}d\alpha+\frac{\partial p}{\partial\beta}d\beta\right)=0,\end{aligned}\right.\tag{8}
\]
an equation of the form
\[
\mathrm{P}\left(\frac{d\beta}{d\alpha}\right)^2+\mathrm{Q}\frac{d\beta}{d\alpha}+\mathrm{R}=0,
\]
where $\mathrm{P}$, $\mathrm{Q}$, $\mathrm{R}$ are known functions of $\alpha$ and $\beta$. In general this quadratic equation has two roots that are continuous functions of $\alpha$ and $\beta$ in the neighborhood of a pair of values $\alpha_0$ and $\beta_0$, say
\[
\frac{d\beta}{d\alpha}=\varphi_1(\alpha,\beta),\qquad \frac{d\beta}{d\alpha}=\varphi_2(\alpha,\beta).
\]

Consider one of these equations, the first, for example. Under a few assumptions on the function $\varphi_1(\alpha,\beta)$, very general ones at that, we shall prove later that there exists a function $\beta$ of $\alpha$ satisfying the first equation and taking the value $\beta_0$ for $\alpha=\alpha_0$. To this function there will correspond a developable. The same will hold for the second differential equation. We can now state the following theorem.

\emph{There are two developable surfaces formed by lines of the congruence and passing through an arbitrary generator $\mathrm{D}$ of this congruence.}

According as we regard the line $\mathrm{D}$ as belonging to one or the other of these developables, we shall have a point of
\Folio{307}%
contact with the cuspidal edge of each. These two points $\mathrm{F}_1$ and $\mathrm{F}_2$ are called the \emph{foci of the generator} $\mathrm{D}$. To find them we need not first have found the developables, that is, integrated the two differential equations written above. Indeed, for the first developable the $z$ of the point of contact of the generator with its envelope will be given by
\[
z=-\frac{dp}{da}=-\frac{\dfrac{\partial p}{\partial\alpha}d\alpha+\dfrac{\partial p}{\partial\beta}d\beta}{\dfrac{\partial a}{\partial\alpha}d\alpha+\dfrac{\partial a}{\partial\beta}d\beta}=-\frac{\dfrac{\partial p}{\partial\alpha}+\dfrac{\partial p}{\partial\beta}\varphi_1(\alpha,\beta)}{\dfrac{\partial a}{\partial\alpha}+\dfrac{\partial a}{\partial\beta}\varphi_1(\alpha,\beta)}.
\]

This last ratio depends only on $\alpha$ and $\beta$. Putting $\alpha=\alpha_0$, $\beta=\beta_0$ in it gives us the $z$ of the point $\mathrm{F}_1$. We could find the $z$ of the second focus $\mathrm{F}_2$ in the same way.

The points $\mathrm{F}_1$ and $\mathrm{F}_2$ trace out two surfaces $\mathrm{S}_1$ and $\mathrm{S}_2$. Clearly, in general these two surfaces will not be analytically distinct. They will be two sheets of one and the same surface, called the \emph{focal surface of the congruence}.

\begin{center}{\small Fig.~15.}\par\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]\coordinate (FxiA) at (4.72,2.50);\coordinate (FxiB) at (0.84,0.445);\draw[line width=0.48pt] (0,0)--(6.50,3.443) node[above left,inner sep=1pt] {$\mathrm{D}$};\draw[line width=0.44pt] (4.12,1.50) .. controls (4.14,1.99) and (4.34,2.299) .. (FxiA) .. controls (5.24,2.775) and (5.88,2.53) .. (6.11,2.13) node[right,inner sep=1pt] {$\mathrm{A}_1$};\draw[line width=0.44pt] (1.11,2.25) node[left,inner sep=1pt] {$\mathrm{B}_2$} .. controls (0.69,1.56) and (0.72,0.82) .. (FxiB) .. controls (0.92,0.20) and (1.06,-0.23) .. (1.30,-0.48);\draw[fill=white,line width=0.55pt] (FxiA) circle (0.052);\node[below right,inner sep=1pt] at (FxiA) {$\mathrm{F}_1$};\node[above left,inner sep=1.5pt] at (FxiB) {$\mathrm{F}_2$};\end{tikzpicture}\end{center}

Here is an extremely important observation about these two surfaces. \emph{The line $\mathrm{D}$ will be tangent to the surfaces $\mathrm{S}_1$ and $\mathrm{S}_2$.} Indeed, the cuspidal edges $\mathrm{A}_1$ and $\mathrm{A}_2$ of the two developables lie on $\mathrm{S}_1$ and $\mathrm{S}_2$. The line $\mathrm{D}$, being tangent to a curve on each of these surfaces, is therefore tangent to the surfaces. It is easy to see how the tangent planes to the two developables are situated. Move the generator $\mathrm{D}$ so that it remains tangent to the cuspidal edge $\mathrm{A}_1$ of the first developable (\emph{Fig.}~15). The point of contact $\mathrm{F}_2$ of $\mathrm{D}$ with the surface $\mathrm{S}_2$ will trace out on this surface a curve $\mathrm{B}_2$, necessarily distinct from the cuspidal edge $\mathrm{A}_2$. Thus the tangent plane to the
\Folio{308}%
first developable at $\mathrm{F}_2$, and consequently all along $\mathrm{D}$, will be the tangent plane at $\mathrm{F}_2$ to the surface $\mathrm{S}_2$. So the tangent plane to the \emph{first} developable (the one with index \emph{one}) is the tangent plane to the \emph{second} surface $\mathrm{S}_2$, and conversely. At first sight it may seem strange that the tangent plane to the surface $\mathrm{S}_1$ should not be tangent to the first developable. All difficulty disappears if we observe that we need not consider a tangent plane to a developable at the points of its cuspidal edge, which is a singular line.

\Para{13.} We can take a slightly different point of view in defining the focal surface. Returning to the generator $\mathrm{D}$ of the congruence, I consider all the ruled surfaces belonging to the congruence and passing through $\mathrm{D}$. Let us see whether we can find on $\mathrm{D}$ a point at which all these surfaces are tangent to one another. Referring back to the equation of the tangent plane to a ruled surface, we see that the ratio
\[
\frac{z\,da+dp}{z\,db+dq}
\]
must be independent of $\dfrac{d\beta}{d\alpha}$. This gives us
\[
\frac{z\dfrac{\partial a}{\partial\alpha}+\dfrac{\partial p}{\partial\alpha}}{z\dfrac{\partial b}{\partial\alpha}+\dfrac{\partial q}{\partial\alpha}}=\frac{z\dfrac{\partial a}{\partial\beta}+\dfrac{\partial p}{\partial\beta}}{z\dfrac{\partial b}{\partial\beta}+\dfrac{\partial q}{\partial\beta}}.\tag{9}
\]

This is a quadratic equation in $z$ and will therefore give us two points $\mathrm{A}_1$ and $\mathrm{A}_2$ on the generator $\mathrm{D}$. Now the two foci $\mathrm{F}_1$ and $\mathrm{F}_2$ found above do indeed have the property we found for $\mathrm{A}_1$ and $\mathrm{A}_2$. In fact, if we take any ruled surface belonging to the congruence and passing through $\mathrm{D}$, the tangent plane to this surface at $\mathrm{F}_1$ will be the tangent plane to the surface $\mathrm{S}_1$ at the same point, since the line remains tangent to $\mathrm{S}_1$ as it moves. Thus all the ruled surfaces in question have the same tangent plane at $\mathrm{F}_1$, and the same holds for the point $\mathrm{F}_2$. Hence $\mathrm{A}_1$ and $\mathrm{A}_2$ are simply the points $\mathrm{F}_1$ and $\mathrm{F}_2$. We can also verify this analytically at once by observing that equation (9) changes into equation (8) if
\Folio{309}%
we put
\[
z=-\frac{\dfrac{\partial p}{\partial\alpha}d\alpha+\dfrac{\partial p}{\partial\beta}d\beta}{\dfrac{\partial a}{\partial\alpha}d\alpha+\dfrac{\partial a}{\partial\beta}d\beta}.
\]

\Para{14.} Let us now study a special case. We may first ask whether the lines of an arbitrary congruence remain normal to some surface. If so, the $z$ of the foot of the normal on the surface is a definite function of $\alpha$ and $\beta$, and for any variations $d\alpha$ and $d\beta$ of $\alpha$ and $\beta$ we have
\[
a\,dx+b\,dy+dz=0
\]
or, replacing $dx$ and $dy$ by their values found from
\[
\begin{gathered}x=az+p,\qquad y=bz+q,\\(a^2+b^2+1)\,dz+z(a\,da+b\,db)+a\,dp+b\,dq=0.\end{gathered}
\]

To see whether we can find a function $z$ of $\alpha$ and $\beta$ satisfying this equation in total differentials, put
\[
z=\frac{l}{\sqrt{1+a^2+b^2}};
\]
we shall have for $l$ the equation
\[
dl=-\frac{a\,dp+b\,dq}{\sqrt{a^2+b^2+1}}
\]
or
\[
dl=-\frac{a\dfrac{\partial p}{\partial\alpha}+b\dfrac{\partial q}{\partial\alpha}}{\sqrt{a^2+b^2+1}}d\alpha-\frac{a\dfrac{\partial p}{\partial\beta}+b\dfrac{\partial q}{\partial\beta}}{\sqrt{a^2+b^2+1}}d\beta.
\]

The right-hand side must therefore be an exact total differential. This gives us a relation, which we need not write down, between the four functions $a$, $b$, $p$, $q$ of $\alpha$ and $\beta$. Hence, \emph{in general there is no surface normal to the lines of a given congruence.}

We can give the condition we have just found a very remarkable geometrical form. To simplify the calculation, suppose that $p$ and $q$ are the two independent variables we have denoted by $\alpha$ and $\beta$. Incidentally,
\Folio{310}%
this imposes no restriction if we suppose the coordinate axes to have no special position relative to the congruence. The condition for the lines to be normal to a surface can then be written
\[
\frac{\partial}{\partial q}\left(\frac{a}{\sqrt{a^2+b^2+1}}\right)=\frac{\partial}{\partial p}\left(\frac{b}{\sqrt{a^2+b^2+1}}\right).
\]

Now consider the tangent planes to the two sheets of the focal surface corresponding to an arbitrary generator. To find them we first form the differential equation corresponding to the developables through this generator. It will be
\[
da\,dq-db\,dp=0
\]
or
\[
\left(\frac{dp}{dq}\right)^2\frac{\partial b}{\partial p}-\frac{dp}{dq}\left(\frac{\partial a}{\partial p}-\frac{\partial b}{\partial q}\right)-\frac{\partial a}{\partial q}=0.
\]

If $m$ and $m'$ are the two roots of this quadratic equation in $\dfrac{dp}{dq}$, the equations of the tangent planes are
\[
\begin{aligned}\mathrm{X}-a\mathrm{Z}-p-(\mathrm{Y}-b\mathrm{Z}-q)m&=0,\\\mathrm{X}-a\mathrm{Z}-p-(\mathrm{Y}-b\mathrm{Z}-q)m'&=0.\end{aligned}
\]

Let us find the condition for them to be at right angles. We can write this condition
\[
1+a^2-ab(m+m')+mm'(1+b^2)=0
\]
or, substituting for $m$ and $m'$, which are roots of the quadratic equation written above,
\[
\frac{\partial b}{\partial p}(1+a^2)-ab\left(\frac{\partial a}{\partial p}-\frac{\partial b}{\partial q}\right)-\frac{\partial a}{\partial q}(1+b^2)=0.
\]

Now this condition coincides with the one we found to express that the lines of the congruence were normal to a surface. We are thus led to the following remarkable theorem, which appears to be due to Dupin.

\emph{The necessary and sufficient condition for the lines of a congruence to remain normal to a surface is that the
\Folio{311}%
tangent planes to the two sheets of the focal surface corresponding to any generator be at right angles.}

\Para{15.} Important consequences for the theory of surfaces follow from the preceding theorem. Consider a surface $\mathrm{S}$ and the set of its normals. Through each generator of this congruence pass two developable surfaces whose generators are normals to the surface. The feet of these normals form two curves on $\mathrm{S}$. We may therefore say that through each point of a surface pass two curves on the surface, along each of which the normals form a developable surface. We shall have to return in detail to the study of these curves, called the \emph{lines of curvature} of the surface. The two lines of curvature through a point are at right angles by the theorem of the preceding paragraph, for the angle between these two curves obviously measures the dihedral angle between the tangent planes to the two developables through the normal. The points at which this line, regarded as belonging to one or the other of the developables, touches its envelope also play an important part in the theory of surfaces.

\Unit{11.III}
\begin{headc}\textbf{III. --- Generalities on complexes. --- Linear complexes.}\end{headc}

\Para{16.} The name \emph{complexes of straight lines} is given to the set of lines in space
\[
x=az+p,\qquad y=bz+q,
\]
where $a$, $b$, $p$, $q$ depend on three arbitrary parameters $\alpha$, $\beta$, $\gamma$. Clearly, through any point of space there will in general pass infinitely many lines of the complex, forming a cone.

Let us put a question like the one we dealt with for congruences (\S~\textbf{13}). Given a line $\mathrm{D}$ of the complex, can we find a point on it at which all the ruled surfaces passing through this line and having lines of the complex as generators have the same tangent plane? For this,
\[
\frac{z\,da+dp}{z\,db+dq}
\]
\Folio{312}%
would have to be independent of $\dfrac{d\beta}{d\alpha}$ and $\dfrac{d\gamma}{d\alpha}$, which gives
\[
\frac{z\dfrac{\partial a}{\partial\alpha}+\dfrac{\partial p}{\partial\alpha}}{z\dfrac{\partial b}{\partial\alpha}+\dfrac{\partial q}{\partial\alpha}}=\frac{z\dfrac{\partial a}{\partial\beta}+\dfrac{\partial p}{\partial\beta}}{z\dfrac{\partial b}{\partial\beta}+\dfrac{\partial q}{\partial\beta}}=\frac{z\dfrac{\partial a}{\partial\gamma}+\dfrac{\partial p}{\partial\gamma}}{z\dfrac{\partial b}{\partial\gamma}+\dfrac{\partial q}{\partial\gamma}}.
\]

Here, then, we have two quadratic equations to determine $z$. Eliminating $z$ between them will give us a relation
\[
\mathrm{R}(\alpha,\beta,\gamma)=0
\]
between $\alpha$, $\beta$ and $\gamma$. Thus the problem we set ourselves has solutions only for the lines $\mathrm{D}$ satisfying this relation. They are called the \emph{singular lines} of the complex. They form a congruence called the \emph{congruence of singular lines}.

On a singular line $\mathrm{D}$ there is a point $\mathrm{F}$ that answers our question and whose $z$ is the common root of the two equations written above. At this point $\mathrm{F}$ all the ruled surfaces passing through $\mathrm{D}$ and belonging to the complex have the same tangent plane $\mathrm{P}$. The points $\mathrm{F}$ form a surface called the \emph{surface of singularities of the complex}. This surface of singularities is one sheet of the focal surface of the congruence of singular lines. At the point $\mathrm{F}$ the tangent plane to the surface of singularities is the plane $\mathrm{P}$.

\Para{17.} Algebraic complexes are particularly interesting. They have been classified according to their degree. A few preliminary explanations of how to represent a straight line are indispensable. Given a line, we can write the equations of its projections on the coordinate planes in the form
\[
\left\{\begin{aligned}\mathrm{L}&=y\mathrm{Z}-z\mathrm{Y},\\\mathrm{M}&=z\mathrm{X}-x\mathrm{Z},\\\mathrm{N}&=x\mathrm{Y}-y\mathrm{X},\end{aligned}\right.\tag{10}
\]
where $x,y,z$ denote the variable coordinates. The \emph{six} constants $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$, $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ may be called the coordinates of the line. They are, in fact, not independent, since we obviously have
\Folio{313}%
the relation
\[
\mathrm{LX}+\mathrm{MY}+\mathrm{NZ}=0.
\]

Conversely, given six quantities $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$, $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ connected by the preceding relation, we can say that they define a line. It is the line represented by equations (10), which then reduce to two. In this way we have a system of \emph{six} coordinates connected by one relation, and since these coordinates are homogeneous, the degree of indeterminacy is indeed represented, as it should be, by the number \emph{four}.

This being so, an algebraic complex will be represented by an equation of the form
\[
\mathrm{F}(\mathrm{L},\mathrm{M},\mathrm{N},\mathrm{X},\mathrm{Y},\mathrm{Z})=0,
\]
where $\mathrm{F}$ is a homogeneous polynomial in $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$, $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$. If this polynomial is of degree $m$, the complex will be said to be of order $m$.

Two observations are obvious. The lines of the complex through an arbitrary point $(x_0,y_0,z_0)$ form a cone, and since we have
\[
\mathrm{F}(y_0\mathrm{Z}-z_0\mathrm{Y},\,z_0\mathrm{X}-x_0\mathrm{Z},\,x_0\mathrm{Y}-y_0\mathrm{X},\,\mathrm{X},\mathrm{Y},\mathrm{Z})=0
\]
and $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ are the direction coefficients of the line of the complex, the cone will obviously be of order $m$. Secondly, the lines of the complex lying in a plane envelop a curve of class $m$, for from a point of the plane we can draw $m$ tangents to this curve, namely the intersections of the plane with the cone of order $m$ corresponding to the point.

\Para{18.} After these general considerations, let us take the particular case where the complex is \emph{linear}, that is, of the first order. Its equation will then be
\[
\mathrm{AL}+\mathrm{BM}+\mathrm{CN}+\mathrm{DX}+\mathrm{EY}+\mathrm{FZ}=0,\tag{11}
\]
where $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$, $\mathrm{D}$, $\mathrm{E}$, $\mathrm{F}$ denote constants.

All the lines of the complex through a point will then lie in a plane and, conversely, all the lines of the complex lying in a plane will pass through the same point of that plane. These are immediate consequences of the two observations at the
\Folio{314}%
end of the preceding paragraph. Thus a linear complex establishes a relation between the points and planes of space. To each point there corresponds a plane through the point and, conversely, to each plane there corresponds a point in the plane.

Given the point $(x_0,y_0,z_0)$, let us find the equation of the corresponding plane. The relation between $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ will then be
\[
\mathrm{A}(y_0\mathrm{Z}-z_0\mathrm{Y})+\mathrm{B}(z_0\mathrm{X}-x_0\mathrm{Z})+\mathrm{C}(x_0\mathrm{Y}-y_0\mathrm{X})+\mathrm{DX}+\mathrm{EY}+\mathrm{FZ}=0,
\]
and we shall have the equation of the plane on replacing $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ by $x-x_0,y-y_0,z-z_0$. Thus we have
\[
\begin{aligned}(x-x_0)(\mathrm{B}z_0-\mathrm{C}y_0+\mathrm{D})&+(y-y_0)(\mathrm{C}x_0-\mathrm{A}z_0+\mathrm{E})\\&+(z-z_0)(\mathrm{A}y_0-\mathrm{B}x_0+\mathrm{F})=0.\end{aligned}
\]

This is the equation of the plane corresponding to the point $(x_0,y_0,z_0)$. We say that the plane has this point for its \emph{pole} or \emph{focus}, and conversely the plane is called the \emph{polar plane} of the point.

An important notion in the theory of linear complexes is that of conjugate lines. Let $\mathrm{D}$ be a line that does not belong to the complex. Let us find the locus of the foci of the planes through $\mathrm{D}$. Call $\mathrm{F}$ and $\mathrm{F}'$ the foci of two particular but otherwise arbitrary planes through $\mathrm{D}$. I say that the line $\Delta$ joining $\mathrm{F}$ and $\mathrm{F}'$ will be the required locus. Indeed, any plane through $\Delta$ must have for its focus its point of intersection $\varphi$ with $\mathrm{D}$, since the lines $\varphi\mathrm{F}$ and $\varphi\mathrm{F}'$ are lines of the complex. It follows that every line meeting $\mathrm{D}$ and $\Delta$ belongs to the complex, and finally that any plane through $\mathrm{D}$ has for its focus its point of intersection with $\Delta$. Thus the required locus is the line $\Delta$. The lines $\mathrm{D}$ and $\Delta$ are called \emph{conjugate lines}. The relation between them is obviously reciprocal.

\Para{19.} The correspondence between points and planes that we have just seen arise from the notion of a linear complex occurs in several theories of Mechanics. Take, for instance, the kinematics of the motion of a rigid body. The equation
\[
\begin{aligned}(x-x_0)(\mathrm{B}z_0-\mathrm{C}y_0+\mathrm{D})&+(y-y_0)(\mathrm{C}x_0-\mathrm{A}z_0+\mathrm{E})\\&+(z-z_0)(\mathrm{A}y_0-\mathrm{B}x_0+\mathrm{F})=0\end{aligned}
\]
\Folio{315}%
of the plane corresponding to the point $(x_0,y_0,z_0)$ has an immediate interpretation.

If we consider a rigid body in motion at a given instant, the components $v_x$, $v_y$, $v_z$ of the velocity of any point $(x,y,z)$ are given by expressions of the form
\[
\begin{aligned}v_x&=\mathrm{D}+\mathrm{B}z-\mathrm{C}y,\\v_y&=\mathrm{E}+\mathrm{C}x-\mathrm{A}z,\\v_z&=\mathrm{F}+\mathrm{A}y-\mathrm{B}x.\end{aligned}
\]

The plane in question will therefore be the plane through $(x_0,y_0,z_0)$ perpendicular to the velocity of this point. Thus there is complete identity between the theory of linear complexes and the kinematic study of the velocities, at a given instant, of the various points of a rigid body. It is enough to point out this analogy. We could easily pursue it further. Thus we readily see that the lines of the complex are the lines normal to the paths of all their points.

We shall merely observe that by going back to the theory of the motion of a rigid body we can find a very simple reduced form of the equation of the complex. Indeed, change the coordinate axes, taking as the $z$-axis the axis of the screw motion. In this case we shall have for $v_x$, $v_y$, $v_z$ expressions of the form
\[
v_x=-\mathrm{C}y,\qquad v_y=\mathrm{C}x,\qquad v_z=\mathrm{F}
\]
and consequently
\[
\mathrm{A}=\mathrm{B}=\mathrm{D}=\mathrm{E}=0.
\]

The equation of the complex will then reduce to
\[
\mathrm{CN}+\mathrm{FZ}=0.
\]

Returning to the general case, let us add, finally, that the relation
\[
\mathrm{AD}+\mathrm{BE}+\mathrm{CF}=0,
\]
will not hold between the constants $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$, $\mathrm{D}$, $\mathrm{E}$ except in the special case where the velocity of any point
\Folio{316}%
of the body is perpendicular to the direction
\[
\frac{x}{\mathrm{A}}=\frac{y}{\mathrm{B}}=\frac{z}{\mathrm{C}},
\]
that is, where the motion reduces to a rotation.

\Para{20.} An interesting class of space curves consists of the curves whose tangents belong to a given linear complex. We shall meet them several times in what follows. Suppose the coordinates $x,y,z$ of any point of the curve are expressed as functions of a parameter. The tangents to this curve will belong to the linear complex represented by equation (11) if
\[
\left\{\begin{aligned}{}&\mathrm{A}(y\,dz-z\,dy)+\mathrm{B}(z\,dx-x\,dz)\\&\qquad+\mathrm{C}(x\,dy-y\,dx)+\mathrm{D}\,dx+\mathrm{E}\,dy+\mathrm{F}\,dz=0,\end{aligned}\right.\tag{12}
\]
since at each point of the curve $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ are proportional to $dx$, $dy$, $dz$. The twisted cubic gives us an example of a curve whose tangents belong to a linear complex. We know that the twisted cubic is the intersection of two surfaces of the second degree with a common generator. Take two quadrics having the $z$-axis in common,
\[
\begin{aligned}\mathrm{A}x^2+\mathrm{A}'y^2+2\mathrm{B}yz+2\mathrm{B}'zx+2\mathrm{B}''xy+2\mathrm{D}x+2\mathrm{E}y&=0,\\ax^2+a'y^2+2byz+2b'zx+2b''xy+2dx+2ey&=0;\end{aligned}
\]
and cut the cubic by the plane $y=\alpha x$. We see that the coordinates $x,y,z$ will be expressed as rational functions of $\alpha$ in the following form
\[
x=\frac{\mathrm{P}_2(\alpha)}{\mathrm{P}_1(\alpha)},\qquad y=\frac{\mathrm{P}_3(\alpha)}{\mathrm{P}_1(\alpha)},\qquad z=\frac{\mathrm{P}_4(\alpha)}{\mathrm{P}_1(\alpha)},
\]
where the $\mathrm{P}$ denote polynomials of the third degree in $\alpha$. Conversely, a space curve given by the preceding equations will in turn be a twisted cubic.

Let us show that the tangents to this curve belong to a linear complex. To do so we must show that we can
\Folio{317}%
find six constants $\mathrm{A}$, $\mathrm{B}$, $\ldots$, $\mathrm{F}$ such that relation (12) is satisfied. Now we have
\[
dx=\frac{\mathrm{P}'_2\mathrm{P}_1-\mathrm{P}_2\mathrm{P}'_1}{\mathrm{P}_1^2}\,d\alpha;
\]
the numerator will be a polynomial of the fourth degree in $\alpha$. Likewise
\[
x\,dy-y\,dx=\frac{\mathrm{P}_2\mathrm{P}'_3-\mathrm{P}'_2\mathrm{P}_3}{\mathrm{P}_1^2}\,d\alpha,
\]
where the numerator is always of degree at most four in $\alpha$. Substituting these expressions and the analogous ones in the left-hand side of (12), we must set a polynomial of the fourth degree identically equal to \emph{zero}. We shall thus have \emph{five} homogeneous linear relations between $\mathrm{A}$, $\mathrm{B}$, $\ldots$, $\mathrm{F}$, whose ratios we can therefore determine. We can thus say that \emph{the tangents to a twisted cubic belong to a linear complex.} Chasles gave this result in a different form.

\ornament

\clearpage
\Unit{c12}
\Folio{318}%
\ChapHead{CHAPTER XII.}{THEORY OF CONTACT. --- CURVATURE.}

\Unit{12.I}
\begin{headc}
\textbf{I. --- Contact of plane curves}
\end{headc}

\Para{1.} Let $\mathrm{C}$ and $\mathrm{C}'$ be two plane curves with a common point $\mathrm{M}$ which is a simple point of both. We say that at $\mathrm{M}$ these two curves have contact of order $n$ if, given a point $\mathrm{A}$ of $\mathrm{C}$ infinitely near $\mathrm{M}$, we can take on $\mathrm{C}'$ a corresponding point $\mathrm{A}'$ infinitely near $\mathrm{M}$ in such a way that the distance $\mathrm{AA}'$ is an infinitesimal of order $n+1$ with respect to the arc $\mathrm{MA}$ or, what comes to the same thing, to the chord $\mathrm{MA}$.

Let us find the conditions for the two curves $\mathrm{C}$ and $\mathrm{C}'$ to have, at $\mathrm{M}$, contact of order $n$. Let the first curve be represented by the two equations
\[
x=f(t),\qquad y=\mathrm{F}(t),
\]
the point $\mathrm{M}(x_0,y_0)$ corresponding to $t=t_0$. We suppose that the representation is such that $f'(t_0)$ and $\mathrm{F}'(t_0)$ do not both vanish. We may do this since, by hypothesis, $\mathrm{M}$ is a simple point of the curve. Similarly, the curve $\mathrm{C}'$ will be defined by the equations
\[
x=\varphi(u),\qquad y=\Phi(u);
\]
we have $x_0=\varphi(u_0)$, $y_0=\Phi(u_0)$, and we suppose that $\varphi'(u_0)$ and $\Phi'(u_0)$ do not both vanish.

To set up a correspondence between the points of $\mathrm{C}$ and $\mathrm{C}'$ near $\mathrm{M}$, let us take $u-u_0$ as a function of $t-t_0$ and suppose we can expand $u-u_0$ by
\Folio{319}%
Taylor's formula
\[
\tag{1}
u-u_0=\lambda_1(t-t_0)+\lambda_2(t-t_0)^2+\ldots+\lambda_n(t-t_0)^n+\ldots.
\]

First of all, the chord $\mathrm{MA}$ is of the order of $t-t_0$. Indeed, we have
\[
\overline{\mathrm{MA}}^2=[f(t)-f(t_0)]^2+[\mathrm{F}(t)-\mathrm{F}(t_0)]^2;
\]
so if we expand each term by Taylor's formula, the principal part of the right-hand side will be
\[
(t-t_0)^2[{f'}^2(t_0)+{\mathrm{F}'}^2(t_0)]:
\]
since the coefficient of $t-t_0$ does not vanish, $\overline{\mathrm{MA}}$ will be of the order of $t-t_0$. What we have to express, then, is that $\overline{\mathrm{AA}'}$ is of order $n+1$ with respect to $t-t_0$.

Now since
\[
\overline{\mathrm{AA}'}^2=(x'-x)^2+(y'-y)^2,
\]
we must write that $x'-x$ and $y'-y$ are of order $n+1$ with respect to $t-t_0$. These necessary conditions are obviously sufficient. Now we can expand the coordinates $x$ and $y$, as well as $x'$ and $y'$, by Taylor's formula
\[
\begin{aligned}
x&=f(t_0)+(t-t_0)f'(t_0)+\frac{1}{1\mathbin{.}2}(t-t_0)^2f''(t_0)+\ldots,\\
x'&=\varphi(u_0)+(u-u_0)\varphi'(u_0)+\frac{1}{1\mathbin{.}2}(u-u_0)^2\varphi''(u_0)+\ldots.
\end{aligned}
\]
In the second line let us replace $u-u_0$ by its expansion (1) and set the first $n$ coefficients in the difference $x'-x$ equal to zero, observing that the first term drops out automatically since $f(t_0)=\varphi(u_0)$. We thus have $n$ equations involving the $n$ unknowns $\lambda_1,\lambda_2,\ldots,\lambda_n$. They are
\[
\begin{array}{l}
\displaystyle \lambda_1\varphi'(u_0)-f'(t_0)=0,\\\noalign{\vskip 5pt}
\displaystyle \frac{\lambda_1^2}{1\mathbin{.}2}\varphi''(u_0)-\frac{1}{1\mathbin{.}2}f''(t_0)+\lambda_2\varphi'(u_0)=0,\\\noalign{\vskip 5pt}
\hdotsfor{1}
\end{array}
\]
The difference $y'-y$ also gives us $n$ equations which differ from these only in that $f$ and $\varphi$ are replaced by $\mathrm{F}$ and $\Phi$. We have,
\Folio{320}%
then,
\[
\begin{array}{l}
\displaystyle \lambda_1\Phi'(u_0)-\mathrm{F}'(t_0)=0,\\\noalign{\vskip 5pt}
\displaystyle \frac{\lambda_1^2}{1\mathbin{.}2}\Phi''(u_0)-\frac{1}{1\mathbin{.}2}\mathrm{F}''(t_0)+\lambda_2\Phi'(u_0)=0,\\\noalign{\vskip 5pt}
\hdotsfor{1}
\end{array}
\]

In short, we have $2n$ equations to determine the $n$ unknowns $\lambda_1,\lambda_2,\ldots,\lambda_n$.

There are thus $n$ equations of condition which the first $n$ derivatives of the functions $f$, $\mathrm{F}$ and $\varphi$, $\Phi$ must satisfy for $t=t_0$ and $u=u_0$. We can find these conditions by a very systematic calculation. Since $\varphi'(u_0)$ and $\Phi'(u_0)$ do not vanish together, let us suppose, to be definite, that $\varphi'(u_0)\ne0$. We then take the first system of equations. The first equation gives $\lambda_1$, the second will give $\lambda_2$, and so on, and we shall never be held up, for the coefficient of each new $\lambda$ we want to find is always $\varphi'(u_0)$. We then substitute the values found for $\lambda_1,\lambda_2,\ldots,\lambda_n$ in the second system, and we have the $n$ conditions we sought.

Such, in its most general form, is the solution of the problem of contact.

\Para{2.} Let us make a few remarks on this subject. Comparing the first equations of the two groups, we find
\[
\frac{\mathrm{F}'(t_0)}{f'(t_0)}=\frac{\Phi'(u_0)}{\varphi'(u_0)};
\]
thus the two curves have the same tangent at $\mathrm{M}$. This result was obvious \emph{a priori}.

Let us now compare the arcs $\overline{\mathrm{MA}}$ and $\overline{\mathrm{MA}'}$. The principal parts of $\overline{\mathrm{MA}}^2$ and $\overline{\mathrm{MA}'}^2$ are
\[
(t-t_0)^2[{f'}^2(t_0)+{\mathrm{F}'}^2(t_0)],\qquad
(u-u_0)^2[{\varphi'}^2(u_0)+{\Phi'}^2(u_0)].
\]
We may replace the latter expression by
\[
\lambda_1^2(t-t_0)^2[{\varphi'}^2(u_0)+{\Phi'}^2(u_0)];
\]
the ratio of the two expressions is therefore
\[
\frac{\lambda_1^2[{\varphi'}^2(u_0)+{\Phi'}^2(u_0)]}{{f'}^2(t_0)+{\mathrm{F}'}^2(t_0)},
\]
\Folio{321}%
which is equal to unity by the first equation of each of the two systems written above. We conclude that
\[
\lim\frac{\mathrm{MA}}{\mathrm{MA}'}=1.
\]
It follows, as symmetry alone would lead us to expect, that $\overline{\mathrm{AA}'}$ is of the same infinitesimal order with respect to $\mathrm{MA}$ and to $\mathrm{MA}'$.

\Para{3.} In applications the curves $\mathrm{C}$ and $\mathrm{C}'$ will seldom be given in the very general form we have adopted. A first special case is that in which the function $\varphi(u)$ is simply $f(u)$, with $u_0=t_0$. The two curves are then given by the equations
\[
\tag{C}
\begin{cases}
x=f(t),\\
y=\mathrm{F}(t).
\end{cases}
\]
\[
\tag{$\mathrm{C}'$}
\begin{cases}
x=f(u),\\
y=\Phi(u).
\end{cases}
\]
The conditions for contact now simplify. If we suppose $f'(t_0)\ne0$, the first equation of the first system gives $\lambda_1=1$ and the others give
\[
\lambda_2=\lambda_3=\ldots=\lambda_n=0.
\]
The equations of condition are then
\[
\mathrm{F}'(t_0)=\Phi'(t_0),\quad
\mathrm{F}''(t_0)=\Phi''(t_0),\quad\ldots,\quad
\mathrm{F}^{(n)}(t_0)=\Phi^{(n)}(t_0).
\]
Thus at $\mathrm{M}$ the two curves have contact of order $n$ if and only if the two functions $\mathrm{F}$ and $\Phi$ and their first $n$ derivatives are equal for $t=u=t_0$.

An even simpler case is that in which the two curves are defined by the two equations
\[
y=\mathrm{F}(x),\qquad y=\Phi(x).
\]
The conditions for contact of order $n$ reduce to
\[
\mathrm{F}(x_0)=\Phi(x_0),\quad
\mathrm{F}'(x_0)=\Phi'(x_0),\quad\ldots,\quad
\mathrm{F}^{(n)}(x_0)=\Phi^{(n)}(x_0).
\]

It was in this form that Lagrange treated the question of
\Folio{322}%
contact between curves. Consider the two curves $\mathrm{C}$ and $\mathrm{C}'$ passing through the point $\mathrm{M}(x_0,y_0)$. If we give $x$, starting from $x_0$, an increment $x-x_0$, the coordinates of the points of the two curves with abscissa $x$ are given by the expansions
\[
\begin{aligned}
y&=\mathrm{F}(x_0)+(x-x_0)\mathrm{F}'(x_0)+\ldots+\frac{(x-x_0)^n}{1\mathbin{.}2\ldots n}\mathrm{F}^{(n)}(x_0)+\ldots,\\
\mathrm{Y}&=\Phi(x_0)+(x-x_0)\Phi'(x_0)+\ldots+\frac{(x-x_0)^n}{1\mathbin{.}2\ldots n}\Phi^{(n)}(x_0)+\ldots.
\end{aligned}
\]
The first $n$ coefficients in these two series are the same. The difference $\mathrm{Y}-y$ of the ordinates is therefore an infinitesimal of order $n+1$ with respect to $x-x_0$. Thus in the correspondence we are using here, which Lagrange chose \emph{a priori}, we take as corresponding points of the two curves those that have the same abscissa (we suppose, of course, that the tangent at $\mathrm{M}$ is not parallel to the $y$-axis). Observe that if $n$ is even, the difference $\mathrm{Y}-y$ changes sign with $x-x_0$. Hence if two curves have contact of even order at a point, they cross. The opposite happens when the contact is of odd order.

\Para{4.} Here is one last form of the conditions for contact which we shall often use. Suppose the first curve is defined by the equation
\[
\lambda(x,y)=0,
\]
the other by the relations
\[
x=f(t),\qquad y=\mathrm{F}(t),
\]
and that the two curves have a common point $(x_0,y_0)$ corresponding to $t=t_0$.

If we replace $x$ by $f(t)$ in $\lambda(x,y)$, the equation
\[
\lambda[f(t),y]=0
\]
defines a certain function $y=\Phi(t)$ which reduces to $y_0$ for $t=t_0$. We may then think of the first curve as defined by the equations
\[
x=f(t),\qquad y=\Phi(t)
\]
and apply the conditions for contact found above. The two functions $\mathrm{F}(t)$ and $\Phi(t)$ will have the same derivatives through
\Folio{323}%
order $n$ for $t=t_0$, so that the two functions
\[
\lambda[f(t),\mathrm{F}(t)]\qquad\text{and}\qquad\lambda[f(t),\Phi(t)]
\]
will also have the same derivatives through order $n$ for $t=t_0$. Now the latter function vanishes identically, and so do its derivatives. Consequently, \emph{the function $\lambda[f(t),\mathrm{F}(t)]$ and its derivatives through order $n$ vanish for $t=t_0$}, and these necessary conditions for contact of order $n$ are also sufficient. We shall use this observation constantly.

\Para{5.} An important notion is that of osculating curves. Suppose we have a family of curves
\[
\lambda(x,y,a_1,a_2,\ldots,a_r)=0,
\]
depending on $r$ arbitrary parameters $a$. We may ask how to choose these parameters so that the curve just written has contact of the highest possible order with a given curve at a given point of that curve. If $n$ is the order of contact, we shall have to satisfy $n+1$ equations of condition. In the general case, then, we shall take $n+1=r$ to determine all the parameters. The contact is then of order $r-1$. The curve so determined is said to \emph{osculate} the given curve.

First, take the straight lines
\[
y-a_1x-a_2=0.
\]
The curve is given by the expressions for $x$ and $y$ as functions of a parameter $t$. At the point of this curve corresponding to the value $t$ of the parameter, the contact will be of the first order if
\[
\begin{aligned}
y-a_1x-a_2&=0,\\
\frac{dy}{dt}-a_1\frac{dx}{dt}&=0;
\end{aligned}
\]
the line we find is the tangent to the curve. In general the contact will be of the first order. Under what condition would it be of the second order? In addition to the preceding equations we must have
\[
\frac{d^2y}{dt^2}-a_1\frac{d^2x}{dt^2}=0,
\]
\Folio{324}%
and consequently we shall have
\[
\begin{vmatrix}
\dfrac{dx}{dt} & \dfrac{dy}{dt}\\ \noalign{\vskip .5em}
\dfrac{d^2x}{dt^2} & \dfrac{d^2y}{dt^2}
\end{vmatrix}=0
\]
Thus only at the points of the curve which satisfy this last relation will the tangent have contact of the second order. \emph{These are the points of inflection}.

Next, consider the general equation of a circle
\[
(x-a)^2+(y-b)^2-\mathrm{R}^2=0,
\]
with the three parameters $a$, $b$, $\mathrm{R}$. We can choose them so as to have contact of the second order at any given point of the curve. We must have
\[
\begin{aligned}
(x-a)^2+(y-b)^2-\mathrm{R}^2&=0,\\
(x-a)\frac{dx}{dt}+(y-b)\frac{dy}{dt}&=0,\\
(x-a)\frac{d^2x}{dt^2}+(y-b)\frac{d^2y}{dt^2}+
\left(\frac{dx}{dt}\right)^2+\left(\frac{dy}{dt}\right)^2&=0.
\end{aligned}
\]
The last two equations give the coordinates $(a,b)$ of the center of the osculating circle, and the first gives its radius.

\emph{The center of the osculating circle lies on the normal, at the point where this line touches its envelope.} Indeed, take the equation of the normal
\[
(\mathrm{X}-x)\frac{dx}{dt}+(\mathrm{Y}-y)\frac{dy}{dt}=0.
\]

To find the point where it touches its envelope, we take this equation together with the one we get by differentiating it with respect to $t$,
\[
(\mathrm{X}-x)\frac{d^2x}{dt^2}+(\mathrm{Y}-y)\frac{d^2y}{dt^2}
-\left(\frac{dx}{dt}\right)^2-\left(\frac{dy}{dt}\right)^2=0.
\]
If we put $\mathrm{X}=a$, $\mathrm{Y}=b$, these equations are the same as the preceding ones, which proves the theorem.

If, in particular, the curve is given in the form
\[
y=\mathrm{F}(x),
\]
\Folio{325}%
we shall have, for the coordinates $a$ and $b$ of the center of the osculating circle at the point $x_0$,
\[
\begin{aligned}
x_0-a+(y_0-b)\mathrm{F}'(x_0)&=0,\\
(y_0-b)\mathrm{F}''(x_0)+1+[\mathrm{F}'(x_0)]^2&=0.
\end{aligned}
\]
The last equation shows that $y_0-b$ has the opposite sign from $\mathrm{F}''(x_0)$. Now if $\mathrm{F}''(x_0)>0$, the concave side of the curve faces in the direction of positive $y$. Then $y_0-b$ is negative, that is, the point $(a,b)$ lies on the same side of the tangent as the curve does near the point in question. The same conclusion holds if $\mathrm{F}''(x_0)<0$.

Let us prove, finally, that \emph{the osculating circle at a point $(x_0,y_0)$ of a curve is the limiting position of a circle through this point and two other points infinitely near it}. Indeed, let $t_0$, $t_0+h_1$, $t_0+h_2$ be the values of $t$ corresponding to these three points. Let $h_1$ and $h_2$ tend to zero in any way whatever. Putting
\[
\lambda(t)=(x-a)^2+(y-b)^2-\mathrm{R}^2,
\]
we have
\[
\lambda(t_0)=0,\qquad\lambda(t_0+h_1)=0,\qquad\lambda(t_0+h_2)=0,
\]
equations which we may write
\[
\begin{aligned}
\lambda(t_0)&=0,\\
\frac{\lambda(t_0+h_1)-\lambda(t_0)}{h_1}&=0,\\
\frac{1}{h_1-h_2}\left[\frac{\lambda(t_0+h_1)-\lambda(t_0)}{h_1}
-\frac{\lambda(t_0+h_2)-\lambda(t_0)}{h_2}\right]&=0.
\end{aligned}
\]
On expanding, these become
\[
\begin{aligned}
\lambda(t_0)&=0,\\
\lambda'(t_0)+\frac{h_1}{1\mathbin{.}2}\lambda''(t_0)+\ldots&=0,\\
\lambda''(t_0)+\frac{h_1+h_2}{3}\lambda'''(t_0)+\ldots&=0;
\end{aligned}
\]
and for $h_1=h_2=0$ we have
\[
\lambda(t_0)=0,\qquad\lambda'(t_0)=0,\qquad\lambda''(t_0)=0.
\]

We thus come back to the equations that give the osculating circle.

\Para{6.} Let us find an expression for the radius of the osculating circle. If we
\Folio{326}%
solve the two equations for $x-a$ and $y-b$ and substitute in the expression for $\mathrm{R}^2$, we find at once
\[
\mathrm{R}^2=\frac{\left[1+\left(\dfrac{dy}{dx}\right)^2\right]^3}
{\left(\dfrac{d^2y}{dx^2}\right)^2}.
\]

At a point of inflection $\mathrm{R}$ is infinite. The osculating circle reduces to the tangent, which then, as we have said, has contact of the second order with the curve.

\Unit{12.II}
\begin{headc}
\textbf{II. --- Curvature of plane curves. --- Evolutes\\and involutes.}
\end{headc}

\Para{7.} The notion of the curvature of a plane curve follows directly from that of the osculating circle. First let us return to the formulas we found above and introduce explicitly the direction cosines of the tangent and the normal to the curve.

We have, as we said,
\[
\alpha=\frac{dx}{ds},\qquad\beta=\frac{dy}{ds},
\]
where $\alpha$ and $\beta$ are the cosines of the angles which the tangent to the curve, taken in the direction of increasing arc length, makes with the coordinate axes. The equation of the normal then takes the form
\[
(\mathrm{X}-x)\alpha+(\mathrm{Y}-y)\beta=0;
\]
and to find the coordinates of the center of the osculating circle we must add the equation
\[
(\mathrm{X}-x)\,d\alpha+(\mathrm{Y}-y)\,d\beta-ds=0.
\]
Since $\alpha\,d\alpha+\beta\,d\beta=0$, we may modify the first equation, and we then have the system
\[
\tag*{(2}
\left\{
\begin{aligned}
(\mathrm{X}-x)\,d\beta-(\mathrm{Y}-y)\,d\alpha&=0,\\
(\mathrm{X}-x)\,d\alpha+(\mathrm{Y}-y)\,d\beta&=ds;
\end{aligned}
\right.
\]
and hence, on adding the squares,
\[
\mathrm{R}^2[(d\alpha)^2+(d\beta)^2]=ds^2\qquad\text{or}\qquad
\frac{1}{\mathrm{R}^2}=\left(\frac{d\alpha}{ds}\right)^2+\left(\frac{d\beta}{ds}\right)^2.
\]

\Folio{327}%
In the calculations that follow we shall take $\mathrm{R}$ to be positive throughout. Let us now introduce the direction cosines $\alpha'$ and $\beta'$ of the ray $\mathrm{MI}$ running from the point $\mathrm{M}$ of the curve to the center $\mathrm{I}$ of the osculating circle. We shall have, with $\mathrm{X}$, $\mathrm{Y}$ still denoting the coordinates of the center $\mathrm{I}$,
\[
\frac{\mathrm{X}-x}{\mathrm{R}}=\alpha',\qquad\frac{\mathrm{Y}-y}{\mathrm{R}}=\beta';
\]
substituting these values in equations (2), we get
\[
\begin{aligned}
\beta'\,d\alpha-\alpha'\,d\beta&=0,\\
\alpha'\,d\alpha+\beta'\,d\beta&=\frac{ds}{\mathrm{R}};
\end{aligned}
\]
hence
\[
\tag{3}
\frac{d\alpha}{ds}=\frac{\alpha'}{\mathrm{R}},\qquad
\frac{d\beta}{ds}=\frac{\beta'}{\mathrm{R}}.
\]

To these two formulas it is useful to add two others giving the differentials of $\alpha'$ and $\beta'$. Indeed, the two equations
\[
{\alpha'}^2+{\beta'}^2=1,\qquad\alpha\alpha'+\beta\beta'=0
\]
give at once
\[
\alpha'=\lambda\beta,\qquad\beta'=-\lambda\alpha,\qquad(\lambda=\pm1);
\]
hence
\[
\tag{4}
\frac{d\alpha'}{ds}=-\frac{\alpha}{\mathrm{R}},\qquad
\frac{d\beta'}{ds}=-\frac{\beta}{\mathrm{R}}.
\]

Observe that the quantity denoted by $\lambda$ will sometimes be $+1$, sometimes $-1$. It will be $+1$\Slp{p327a} if, when $\mathrm{MT}$ coincides with $\mathrm{O}x$, $\mathrm{MI}$ coincides with $\mathrm{O}y$. It will be $-1$ if, under the same conditions, $\mathrm{MI}$ coincides with the extension of $\mathrm{O}y$ beyond $\mathrm{O}$.

\Para{8.} Now that we have the fundamental formulas (3) and (4), let us turn to the definition of the curvature of a plane curve. Let $\mathrm{M}$ be a point on the curve and $\mathrm{M}'$ a point infinitely near it. We draw the tangents $\mathrm{MT}$ and $\mathrm{M}'\mathrm{T}'$. Let $\varepsilon$ be the infinitely small angle between them. The ratio
\[
\frac{\varepsilon}{\operatorname{arc}\mathrm{MM}'}
\]
\Folio{328}%
is called \emph{the average curvature of the arc $\mathrm{MM}'$}, and its limit is called \emph{the curvature of the curve at $\mathrm{M}$}.

Curvature is the reciprocal of a length. We call this length the radius of curvature $\rho$ of the curve at $\mathrm{M}$. Let us calculate $\frac{\varepsilon}{\Delta s}$ or, what amounts to the same thing in the limit, $\frac{\sin\varepsilon}{\Delta s}$. The direction cosines of the tangent at $\mathrm{M}'$ will be $\alpha+\Delta\alpha$ and $\beta+\Delta\beta$. Hence
\[
\frac{\sin^2\varepsilon}{\Delta s^2}=\frac{(\alpha\,\Delta\beta-\beta\,\Delta\alpha)^2}{\Delta s^2}
\]
and consequently
\[
\frac{1}{\rho^2}=\frac{(\alpha\,d\beta-\beta\,d\alpha)^2}{ds^2}.
\]

We shall transform the right-hand side by means of the identity
\[
(\alpha\,d\beta-\beta\,d\alpha)^2 =(\alpha^2+\beta^2)(d\alpha^2+d\beta^2)-(\alpha\,d\alpha+\beta\,d\beta)^2,
\]
and since $\alpha^2+\beta^2=1$, it follows that
\[
\frac{1}{\rho^2}=\left(\frac{d\alpha}{ds}\right)^2+\left(\frac{d\beta}{ds}\right)^2.
\]

Looking back at the expression for the radius of the osculating circle, we see that \emph{the radius of curvature is equal to the radius of the osculating circle}. We therefore call the center of the osculating circle at a point the center of curvature of the curve at that point.

\Para{9.} The centers of curvature of a plane curve form a remarkable curve which Huygens studied and to which he gave the name \emph{evolute}. As we saw above, the evolute is also the envelope of the normals. One fundamental property of the evolute concerns the length of its arc. Let $(x_1,y_1)$ be the coordinates of the center of curvature at the point $\mathrm{M}(x,y)$ of the curve. We have
\[
x_1=x+\mathrm{R}\alpha',\qquad y_1=y+\mathrm{R}\beta',
\]
and so, on differentiating and taking account of formulas (4),
\[
dx_1=\alpha'\,d\mathrm{R},\qquad dy_1=\beta'\,d\mathrm{R};
\]
\Folio{329}%
hence, calling the arc of the evolute $s_1$,
\[
ds_1^2=d\mathrm{R}^2.
\]

As long as the radius $\mathrm{R}$ continues to vary in one direction, we shall have, on measuring arcs in a suitable direction along the evolute $\Gamma$,
\[
ds_1=d\mathrm{R}.
\]

Thus if, as we go from $\mathrm{M}$ to $\mathrm{M}'$, $\mathrm{R}$ keeps varying in one direction,
\[
s'_1-s_1=\mathrm{R}'-\mathrm{R}.
\]
The arc $\overline{\mathrm{II}'}$ of the evolute is therefore rectifiable (\emph{Fig.}~16). It is equal to the difference $\overline{\mathrm{M}'\mathrm{I}'}-\overline{\mathrm{MI}}$. We must bear in mind that this result depends essentially on the radius of curvature varying in one direction all the way from $\mathrm{M}$ to $\mathrm{M}'$.

\begin{center}
{\small Fig. 16.}\par\nobreak\smallskip
\begin{tikzpicture}[x=0.69cm,y=0.69cm,line cap=round,line join=round]
  \coordinate (M) at (1.96,6.06);
  \coordinate (Mp) at (5.02,8.06);
  \coordinate (I) at (5.70,3.10);
  \coordinate (Ip) at (6.68,1.58);
  \draw[line width=0.56pt]
    (1.12,4.59).. controls (1.34,5.17) and (1.60,5.60)..(M)
    .. controls (2.65,6.93) and (3.85,7.75)..(Mp)
    .. controls (5.66,8.23) and (6.34,8.27)..(6.99,8.22);
  \draw[line width=0.56pt]
    (4.02,3.68).. controls (4.65,3.68) and (5.22,3.48)..(I)
    .. controls (6.17,2.73) and (6.51,2.24)..(Ip)
    .. controls (6.82,1.04) and (6.81,0.48)..(6.66,-0.02);
  \draw[line width=0.40pt] (M)--(I) (Mp)--(Ip);
  \draw[line width=0.40pt] (1.93,6.02)--(1.99,6.10)
    (4.97,8.05)--(5.07,8.07) (5.67,3.06)--(5.73,3.14)
    (6.63,1.57)--(6.73,1.59);
  \node[above left,inner sep=0.5pt] at (M) {$\mathrm{M}$};
  \node[above left,inner sep=0.5pt] at (Mp) {$\mathrm{M}'$};
  \node[below left,inner sep=1pt] at (I) {$\mathrm{I}$};
  \node[left,inner sep=2pt] at (Ip) {$\mathrm{I}'$};
  \node[right,inner sep=1pt] at (1.12,4.59) {$(\mathrm{C})$};
  \node[left,inner sep=2pt] at (4.02,3.68) {$(\Gamma)$};
\end{tikzpicture}
\end{center}

We can also put this property of the evolute in the following geometric form. Imagine a thread wound around the evolute $\Gamma$ from an arbitrary point $\mathrm{A}$, leaving it at $\mathrm{I}'$ to follow the tangent $\mathrm{I}'\mathrm{M}'$. We cut the thread at $\mathrm{M}'$ and wind it onto the curve $\Gamma$, keeping it taut all the while. Its free end will trace out the curve $\mathrm{C}$.

Conversely, we call the curve $\mathrm{C}$ the \emph{involute} of the curve $\Gamma$. Take any curve $\Gamma$ and lay off on each tangent to it a length $\overline{\mathrm{IM}}=l$, where $l$ is defined by the relation
\Folio{330}%
\[
l+s=\mathrm{const.},
\]
where $s$ is the arc $\widehat{\mathrm{AI}}$ of the curve measured from an arbitrary origin $\mathrm{A}$. The locus of the point $\mathrm{M}$ will be a curve normal to the tangents of the curve $\Gamma$.

A curve has infinitely many involutes corresponding to the various values of the constant. These involutes are parallel curves.

\Para{10.} For the radius of curvature we found the expression
\[
\mathrm{R}=\frac{\left[1+\left(\dfrac{dy}{dx}\right)^2\right]^{\frac{3}{2}}}{\dfrac{d^2y}{dx^2}},
\]
taking for $\mathrm{R}$ the absolute value of the right-hand side. We have said that this expression has an interesting feature at a point of inflection. The denominator vanishes, and the radius of curvature is infinite. The case in which the point of the curve under consideration is a cusp of the first kind also deserves attention. For such a point, supposed to be at the origin of coordinates with the $x$-axis as tangent, we have
\[
y=ax^{\frac{3}{2}}+bx^2+\ldots\qquad(a\ne0).
\]
Thus $\frac{dy}{dx}$ will remain finite for $x=0$, but $\frac{d^2y}{dx^2}$ will become infinite. At a cusp of the first kind, then, we have $\mathrm{R}=0$. The evolute of a curve therefore passes through its cusps of the first kind.

Let us find, quite generally, the relation between the radius of curvature of a curve and that of its evolute at the corresponding point. Since the angles through which the tangents to the two curves turn are the same, we have, denoting the radius of curvature of the evolute by $\rho$,
\[
\frac{\rho}{\mathrm{R}}=\frac{ds_1}{ds},
\]
taking the absolute value of the right-hand side. But since
\Folio{331}%
$ds_1=d\mathrm{R}$, we may write
\[
\rho=\mathrm{R}\frac{d\mathrm{R}}{ds},
\]
taking the absolute value of $\frac{d\mathrm{R}}{ds}$ on the right if we want $\rho$ to be positive. An interesting conclusion follows at once from this formula. When the radius of curvature passes through a maximum or a minimum, we have
\[
\frac{d\mathrm{R}}{ds}=0
\]
and hence
\[
\rho=0.
\]
The evolute, having zero radius of curvature, will therefore in general have a cusp of the first kind. We can verify this conclusion on the evolute of the ellipse. At the vertices of the ellipse, its radius of curvature passes through a maximum or a minimum, and each vertex corresponds to a cusp on the evolute. We shall also find that an arc of the evolute containing a cusp is no longer equal to the difference between the radii of curvature at the two endpoints on the original curve, which justifies the restriction we insisted on above.

\Para{11.} Let us return to formulas (3) and (4) of \S~7.
\[
\begin{aligned}
\frac{d\alpha}{ds}&=\frac{\alpha'}{\mathrm{R}},&
\frac{d\beta}{ds}&=\frac{\beta'}{\mathrm{R}};\\
\frac{d\alpha'}{ds}&=-\frac{\alpha}{\mathrm{R}},&
\frac{d\beta'}{ds}&=-\frac{\beta}{\mathrm{R}}.
\end{aligned}
\]
We also have
\[
\alpha'=\pm\beta,\qquad\beta'=\mp\alpha,
\]
with corresponding signs.

These formulas allow us to treat an interesting problem. Suppose we are given the expression for the radius of curvature $\mathrm{R}$ as a function of the arc $s$, and let us try to determine the curve. We shall have
\[
\frac{d(\alpha+i\alpha')}{ds}=\frac{\alpha'-i\alpha}{\mathrm{R}}\qquad(i=\sqrt{-1}),
\]
\Folio{332}%
or, putting $\alpha+i\alpha'=u$,
\[
\frac{du}{ds}=-\frac{iu}{\mathrm{R}};
\]
thus
\[
\frac{du}{u}=-i\frac{ds}{\mathrm{R}},
\]
hence
\[
u=\mathrm{C}e^{-i\int\frac{ds}{\mathrm{R}}}\qquad
\text{($\mathrm{C}$ denoting a constant)}
\]
and, putting $\mathrm{C}=\mathrm{A}+\mathrm{B}i$ and $\int_0^s\frac{ds}{\mathrm{R}}=\sigma$ ($\sigma$ will be a known function of $s$),
\[
\alpha+i\alpha'=(\mathrm{A}+i\mathrm{B})(\cos\sigma-i\sin\sigma).
\]

We thus find
\[
\begin{aligned}
\alpha&=\mathrm{A}\cos\sigma+\mathrm{B}\sin\sigma,\\
\alpha'&=\mathrm{B}\cos\sigma-\mathrm{A}\sin\sigma;
\end{aligned}
\]
and since $\alpha^2+{\alpha'}^2=1$, we must have $\mathrm{A}^2+\mathrm{B}^2=1$.

This is the general solution of the problem. For $\beta$ and $\beta'$ we shall take
\[
\beta=\pm\alpha',\qquad\beta'=\mp\alpha.
\]

Let us take a point of the curve as the origin of coordinates, the tangent as the $x$-axis and the normal as the $y$-axis. We shall have
\[
\alpha=1,\qquad\alpha'=0\qquad\text{for}\qquad s=\sigma=0;
\]
we shall then take
\[
\mathrm{A}=1,\qquad\mathrm{B}=0,
\]
and hence
\[
\alpha=\cos\sigma,\qquad\alpha'=-\sin\sigma.
\]

If, in addition, we want
\[
\beta=0,\qquad\beta'=1\qquad\text{for}\qquad s=0,
\]
we must take
\[
\beta=\sin\sigma,\qquad\beta'=\cos\sigma.
\]

Finally, let us find the values of $x$ and $y$. From the relations
\[
dx=\alpha\,ds,\qquad dy=\beta\,ds
\]
\Folio{333}%
we conclude that
\[
x=\int_0^s\cos\sigma\,ds,\qquad y=\int_0^s\sin\sigma\,ds,
\]
formulas which solve the problem by three quadratures.

As an application, let $\mathrm{R}$ be constant and equal to $\mathrm{R}_0$. We shall then have
\[
\sigma=\frac{s}{\mathrm{R}};\qquad
x=\int_0^s\cos\frac{s}{\mathrm{R}}\,ds,\qquad
y=\int_0^s\sin\frac{s}{\mathrm{R}}\,ds;
\]
hence
\[
x=\mathrm{R}\sin\frac{s}{\mathrm{R}},\qquad
y=-\mathrm{R}\cos\frac{s}{\mathrm{R}}+\mathrm{R}:
\]
the curve will be the circle represented by the equation
\[
x^2+(y-\mathrm{R})^2=\mathrm{R}^2.
\]
The circle is therefore the only plane curve whose radius of curvature is constant, a result which also follows at once from the theorem on the evolute. Indeed, the length of the arc of the evolute will be zero, and the evolute will reduce to a point.

As a second application, let $\frac{1}{\mathrm{R}}=2\mu s$. We shall have $\sigma=\mu s^2$, and
\[
x=\int_0^s\cos(\mu s^2)\,ds,\qquad y=\int_0^s\sin(\mu s^2)\,ds.
\]

These quadratures cannot be carried out, but it is nevertheless easy to draw the curve if we recall that, as $s$ increases indefinitely, these two integrals tend to a limit (Chap.~I, \S~16). The curve consists of two branches symmetric with respect to the origin, each winding around an asymptotic point.

\Para{12.} We shall finish what we have to say about the curvature of plane curves by giving a geometric construction for the center of curvature at a point of an ellipse (\emph{Fig.}~17). Draw the normals at $\mathrm{M}$ and at the infinitely near point $\mathrm{M}'$. Let $\mathrm{O}$ be their point of intersection. Putting
\[
\widehat{\mathrm{FMO}}=\widehat{\mathrm{F}'\mathrm{MO}}=\alpha\qquad\text{and}\qquad
\widehat{\mathrm{F}'\mathrm{M}'\mathrm{O}}=\alpha',
\]
\Folio{334}%
and writing $\widehat{\mathrm{O}}$, $\widehat{\mathrm{F}}$ and $\widehat{\mathrm{F}'}$ for the angles $\widehat{\mathrm{MOM}'}$, $\widehat{\mathrm{MFM}'}$, $\widehat{\mathrm{M}'\mathrm{F}'\mathrm{M}}$, we have
\[
\begin{aligned}
\widehat{\mathrm{F}}+\alpha&=\widehat{\mathrm{O}}+\alpha',\\
\widehat{\mathrm{F}'}+\alpha'&=\widehat{\mathrm{O}}+\alpha,
\end{aligned}
\]
hence
\[
\widehat{\mathrm{F}}+\widehat{\mathrm{F}'}=2\widehat{\mathrm{O}},
\]
and, dividing by $\Delta s=\operatorname{arc}\mathrm{MM}'$,
\[
\frac{\widehat{\mathrm{F}}}{\Delta s}+\frac{\widehat{\mathrm{F}'}}{\Delta s} =\frac{\widehat{2\mathrm{O}}}{\Delta s}.
\]

As $\mathrm{M}'$ approaches $\mathrm{M}$, the right-hand side tends to $\frac{2}{\mathrm{R}}$,
\begin{center}
{\small Fig. 17.}\par\nobreak\smallskip
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \coordinate (F) at (-2.66963,0);
  \coordinate (Fp) at (2.66963,0);
  \coordinate (M) at (1.66115,2.06801);
  \coordinate (Mp) at (2.37541,1.73896);
  \coordinate (N) at (0.93941,0);
  \coordinate (K) at (-1.14568,0.72771);
  \coordinate (O) at (0.20569,-2.10231);
  \draw[line width=0.55pt] (0,0) ellipse (3.55 and 2.34);
  \draw[line width=0.40pt] (-3.55,0)--(3.55,0)
    (F)--(M)--(Fp)--(Mp)--(F)
    (M)--(O) (Mp)--(O)--(0.07170,-2.33952)
    (N)--(K)--(O);
  \draw[densely dotted] (M) ++(-154.47:0.51)
    arc[start angle=-154.47,end angle=-109.24,radius=0.51];
  \draw[densely dotted] (Mp) ++(-141.29:0.43)
    arc[start angle=-141.29,end angle=-80.40,radius=0.43];
  \node at (1.18,1.61) {$\alpha$};
  \node at (2.35,0.96) {$\alpha'$};
  \node[below,inner sep=1.5pt] at (F) {$\mathrm{F}$};
  \node[below,inner sep=1.5pt] at (Fp) {$\mathrm{F}'$};
  \node[above,inner sep=1pt] at (M) {$\mathrm{M}$};
  \node[above right,inner sep=0.8pt] at (Mp) {$\mathrm{M}'$};
  \node[above left,inner sep=1pt] at (N) {$\mathrm{N}$};
  \node[above left,inner sep=1pt] at (K) {$\mathrm{K}$};
  \node[right,inner sep=1.2pt] at (O) {$\mathrm{O}$};
\end{tikzpicture}
\end{center}
where $\mathrm{R}$ is the radius of curvature of the ellipse at $\mathrm{M}$. On the other hand, the triangle $\mathrm{FMM}'$ gives at once
\[
\lim\frac{\widehat{\mathrm{F}}}{\Delta s}=\frac{\cos\alpha}{r}
\qquad(\overline{\mathrm{FM}}=r),
\]
and similarly we have
\[
\lim\frac{\widehat{\mathrm{F}'}}{\Delta s}=\frac{\cos\alpha'}{r'}
\qquad(\overline{\mathrm{F}'\mathrm{M}}=r').
\]

We have, then, the formula
\[
\frac{2}{\mathrm{R}}=\cos\alpha\left(\frac{1}{r}+\frac{1}{r'}\right),
\]
or finally
\[
\frac{1}{\mathrm{R}}=\frac{a\cos\alpha}{rr'},
\]
where $2a$ denotes the major axis of the ellipse.

\Folio{335}%
In place of the product $rr'$, let us introduce the length $\overline{\mathrm{MN}}$, where $\mathrm{N}$ is the point where the normal meets the major axis. We have at once
\[
\frac{\overline{\mathrm{MN}}}{r}=\frac{2r'\cos\alpha}{2a},
\]
and hence we get the formula
\[
\mathrm{R}=\frac{\overline{\mathrm{MN}}}{\cos^2\alpha}.
\]

With this formula we can easily justify the following construction of the center of curvature at $\mathrm{M}$. At $\mathrm{N}$ draw the perpendicular to $\mathrm{MN}$, and at the point $\mathrm{K}$ where this perpendicular meets $\mathrm{MF}$, draw the perpendicular $\mathrm{KO}$ to the radius vector $\mathrm{MF}$. The point $\mathrm{O}$ where this line $\mathrm{KO}$ meets the normal $\mathrm{MN}$ is the center of curvature we sought.

\Unit{12.III}
\begin{headc}\textbf{III. --- Contact of space curves. --- Contact of curves and surfaces.}\end{headc}

\Para{13.} The theory of contact of two space curves is entirely analogous to that of contact of plane curves. Let $\mathrm{C}$ and $\mathrm{C}'$ be two space curves with a common point $\mathrm{M}$. We shall say that at $\mathrm{M}$ they have contact of order $n$ if, given a point $\mathrm{A}$ of $\mathrm{C}$ infinitely near $\mathrm{M}$, we can take on $\mathrm{C}'$ a corresponding point $\mathrm{A}'$ infinitely near $\mathrm{M}$ such that the distance $\mathrm{AA}'$ is of order $n+1$ with respect to the chord or the arc $\mathrm{MA}$.

Let us first take the general case of two curves represented by the equations
\[
\begin{array}{l@{\qquad}lll}(\mathrm{C})&x=f(t),&y=\varphi(t),&z=\psi(t);\\(\mathrm{C}')&x=\mathrm{F}(u),&y=\Phi(u),&z=\Psi(u);\end{array}
\]
the common point $\mathrm{M}$ corresponds to $t=t_0$, $u=u_0$. We assume, as we may, that the three derivatives $f'$, $\varphi'$ and $\psi'$ do not vanish simultaneously for $t=t_0$, and likewise for $\mathrm{F}'(u_0)$, $\Phi'(u_0)$ and $\Psi'(u_0)$.

We now follow the same course as for plane curves. Once again let
\[
u-u_0=\lambda_1(t-t_0)+\lambda_2(t-t_0)^2+\ldots+\lambda_n(t-t_0)^n+\ldots
\]
\Folio{336}%
be the relation between $u$ and $t$ that will define the correspondence between $\mathrm{A}$ and $\mathrm{A}'$. We must determine the coefficients $\lambda$ so that $x'-x$, $y'-y$, $z'-z$ are infinitesimals of order $n+1$ with respect to $t-t_0$. This gives us three sets of $n$ equations. I write down the first set
\[
\begin{array}{@{}l@{}}\lambda_1 \mathrm{F}'(u_0)-f'(t_0)=0,\\\noalign{\vskip 5pt}\displaystyle\lambda_2 \mathrm{F}'(u_0)+\frac{\lambda_1^2}{1.2}\mathrm{F}''(u_0)-\frac{1}{1.2}f''(t_0)=0,\\\noalign{\vskip 5pt}\hbox to 16em{\dotfill},\end{array}
\]
and we get the other two by replacing $\mathrm{F}$ and $f$ first by $\Phi$ and $\varphi$, respectively, then by $\Psi$ and $\psi$.

Since the three derivatives $\mathrm{F}'(u_0)$, $\Phi'(u_0)$, $\Psi'(u_0)$ do not all vanish, we can solve at least one of these sets of equations for $\lambda_1,\lambda_2,\ldots,\lambda_n$. If, for instance, $\mathrm{F}'(u_0)$ differs from zero, we can use the first set. The first equation will give us $\lambda_1$, the second $\lambda_2$, and so on. The coefficient of each new unknown we have to find never vanishes, since it is always equal to $\mathrm{F}'(u_0)$.

Substituting the values of $\lambda_1,\lambda_2,\ldots,\lambda_n$ just found in the other two sets, \emph{we get the $2n$ necessary and sufficient conditions for the two curves to have, at their common point $\mathrm{M}$, contact of order $n$}. The same calculation as before shows that the ratio $\dfrac{\mathrm{MA}}{\mathrm{MA}'}$ tends to unity.

In practice the equations of the two curves may be given in a simpler form. Suppose, for instance, that the function $\mathrm{F}$ coincides with the function $f$ and that $t_0=u_0$. The equations of the two curves are then
\[
\begin{array}{lll}x=f(t),&y=\varphi(t),&z=\psi(t);\\x=\mathrm{F}(u),&y=\Phi(u),&z=\Psi(u).\end{array}
\]

We also have
\[
\varphi(t_0)=\Phi(t_0)\qquad\text{and}\qquad\psi(t_0)=\Psi(t_0).
\]

The first set of equations then gives
\[
\lambda_1=1,\qquad\lambda_2=\lambda_3=\ldots=\lambda_n=0.
\]

\Folio{337}%
Consequently
\[
u-u_0=t-t_0+\lambda_{n+1}(t-t_0)^{n+1}+\ldots.
\]

We see at once, then, that for the differences $y'-y$ and $z'-z$ to be of order $n+1$, it is necessary and sufficient that the functions $\Phi(u)$ and $\varphi(t)$ have the same derivatives up to order $n$ for $u=t=t_0$, and likewise for $\Psi(u)$ and $\psi(t)$.

Suppose, in the second place, that the curve $\mathrm{C}'$ is defined by the two equations
\[
\begin{gathered}\mathrm{F}_1(x,y,z)=0,\\\mathrm{F}_2(x,y,z)=0.\end{gathered}
\]

To find the conditions for contact of order $n$ with the curve $\mathrm{C}$,
\[
x=f(t),\qquad y=\varphi(t),\qquad z=\psi(t),
\]
at the point $(x_0,y_0,z_0)$ corresponding to $t=t_0$, we use the same practical rule we gave for plane curves. In $\mathrm{F}_1$ and $\mathrm{F}_2$ replace $x,y,z$ by $f(t)$, $\varphi(t)$ and $\psi(t)$. \emph{The two functions so found}
\[
\mathrm{F}_1[f(t),\varphi(t),\psi(t)]\qquad\text{and}\qquad \mathrm{F}_2[f(t),\varphi(t),\psi(t)]
\]
\emph{must vanish for $t=t_0$, as must their first $n$ derivatives.}

\Para{14.} Let us now pass to the contact of a curve and a surface. Given a curve $\mathrm{C}$ and a surface $\mathrm{S}$ with a common point $\mathrm{M}$, we shall say that the curve and the surface have contact of order $n$ at this point if, given a point $\mathrm{A}$ of the curve $\mathrm{C}$ infinitely near $\mathrm{M}$, we can take on the surface a corresponding point $\mathrm{A}'$ infinitely near $\mathrm{M}$ such that the distance $\mathrm{AA}'$ is an infinitesimal of order $n+1$ with respect to $\mathrm{MA}$.

Let us keep to the same method. Let the curve $\mathrm{C}$ be defined by the equations
\[
x=f(t),\qquad y=\varphi(t),\qquad z=\psi(t)
\]
and the surface by the equations
\[
x=\mathrm{F}(u,v),\qquad y=\Phi(u,v),\qquad z=\Psi(u,v).
\]

\Folio{338}%
Let $t=t_0$, $u=u_0$, $v=v_0$ be the values of the parameters that give the common point $\mathrm{M}$. We assume that $f'(t_0)$, $\varphi'(t_0)$ and $\psi'(t_0)$ are not all zero and that the three functional determinants (\emph{see} Chap.~XI, \S~\textbf{1})
\[
\frac{\mathrm{D}(\mathrm{F},\Phi)}{\mathrm{D}(u,v)},\qquad\frac{\mathrm{D}(\Phi,\Psi)}{\mathrm{D}(u,v)},\qquad\frac{\mathrm{D}(\Psi,\mathrm{F})}{\mathrm{D}(u,v)}
\]
do not all vanish for $u=u_0$, $v=v_0$.

To set up a correspondence between $\mathrm{A}$ and $\mathrm{A}'$, we must define $u$ and $v$ as functions of $t$. Let us then take the expansions
\[
\begin{aligned}u-u_0&=\lambda_1(t-t_0)+\lambda_2(t-t_0)^2+\ldots+\lambda_n(t-t_0)^n+\ldots,\\v-v_0&=\mu_1(t-t_0)+\mu_2(t-t_0)^2+\ldots+\mu_n(t-t_0)^n+\ldots.\end{aligned}
\]

Once again let us write down the condition that each of the differences $x'-x$, $y'-y$ and $z'-z$ be an infinitesimal of order $n+1$ with respect to $t-t_0$. Now we have
\[
\begin{aligned}x&=f(t_0)+(t-t_0)f'(t_0)+\frac{(t-t_0)^2}{1.2}f''(t_0)+\ldots,\\x'&=\mathrm{F}(u_0,v_0)+\left[(u-u_0)\frac{\partial \mathrm{F}}{\partial u_0}+(v-v_0)\frac{\partial \mathrm{F}}{\partial v_0}\right]+\ldots,\end{aligned}
\]
and on replacing $u-u_0$ and $v-v_0$ by their expansions we have to set to zero in $x'-x$ the coefficients of the first $n$ powers of $t-t_0$. This gives us a first set of $n$ equations in the $2n$ unknowns $\lambda_1,\ldots,\lambda_n,\mu_1,\ldots,\mu_n$,
\[
\begin{array}{@{}l@{}}\displaystyle\lambda_1\frac{\partial \mathrm{F}}{\partial u_0}+\mu_1\frac{\partial \mathrm{F}}{\partial v_0}-f'(t_0)=0,\\\noalign{\vskip 5pt}\displaystyle\lambda_2\frac{\partial \mathrm{F}}{\partial u_0}+\mu_2\frac{\partial \mathrm{F}}{\partial v_0}+\frac{1}{1.2}\left(\lambda_1^2\frac{\partial^2 \mathrm{F}}{\partial u_0^2}+2\lambda_1\mu_1\frac{\partial^2 \mathrm{F}}{\partial u_0\,\partial v_0}+\mu_1^2\frac{\partial^2 \mathrm{F}}{\partial v_0^2}\right)-\frac{1}{1.2}f''(t_0)=0.\\\noalign{\vskip 5pt}\hbox to 16em{\dotfill}\end{array}
\]

In the same way we get two more sets of equations for $y'-y$ and $z'-z$.

We have then $3n$ equations in $2n$ unknowns. Suppose, for example, that the functional determinant $\dfrac{\mathrm{D}(\mathrm{F},\Phi)}{\mathrm{D}(u,v)}$ does not vanish for $u=u_0$, $v=v_0$. The first two sets will allow us to find the $\lambda$'s and the $\mu$'s. Indeed, the first equation of the first set and the first of the second set enable us to
\Folio{339}%
find $\lambda_1$ and $\mu_1$. The second equations will give us $\lambda_2$ and $\mu_2$, and so on. We can always go on, since the determinant of the linear equations we have to solve for $\lambda_i$ and $\mu_i$, whatever $i$ may be, is always $\dfrac{\mathrm{D}(\mathrm{F},\Phi)}{\mathrm{D}(u_0,v_0)}$. Substituting the values we have found in the third set, \emph{we get the $n$ necessary and sufficient conditions for $\mathrm{C}$ and $\mathrm{S}$ to have, at their common point $\mathrm{M}$, contact of order $n$}. This solves the problem completely.

\Para{15.} The results are particularly simple when the curve is defined by the equations
\[
x=f(t),\qquad y=\varphi(t),\qquad z=\psi(t),
\]
and the surface by
\[
x=f(u),\qquad y=\varphi(v),\qquad z=\Psi(u,v),
\]
the common point corresponding to values $t_0=u_0=v_0$ of the parameters. In this case the first two sets give
\[
\begin{aligned}\lambda_1&=1,\qquad\lambda_2=\lambda_3=\ldots=\lambda_n=0,\\\mu_1&=1,\qquad\mu_2=\mu_3=\ldots=\mu_n=0.\end{aligned}
\]

If we prefer, we can verify at once that these values, taken \emph{a priori}, meet the requirements. They are the only ones, since the equations in $\lambda$ and $\mu$ admit only one system of solutions. We have, then,
\[
\begin{aligned}u-u_0&=t-t_0+\lambda_{n+1}(t-t_0)^{n+1}+\ldots,\\v-v_0&=t-t_0+\mu_{n+1}(t-t_0)^{n+1}+\ldots;\end{aligned}
\]
on substituting these values in
\[
\Psi(u,v)-\psi(t),
\]
the terms in $t-t_0$ up to the $n$th power will disappear if
\[
\Psi(t,t)-\psi(t),
\]
which vanishes for $t=t_0$, has its first $n$ derivatives zero as well for this value of $t$.

Finally, suppose the surface is represented by the equation
\[
\mathrm{F}(x,y,z)=0.
\]

\Folio{340}%
To find the conditions of contact we use the same practical rule we gave for plane curves. In $\mathrm{F}$ replace $x,y,z$ by the functions $f(t)$, $\varphi(t)$ and $\psi(t)$.

The resulting function of $t$ and its first $n$ derivatives vanish for $t=t_0$ if at $(x_0,y_0,z_0)$ the curve and the surface have contact of order $n$.

\Para{16.} Let us make a few applications of this theory of the contact of two curves or of a curve and a surface. Take a given space curve and a given point on it. The notion of an osculating curve or surface belonging to a family that depends on a certain number of arbitrary parameters is just the same here as for plane curves. We shall try to choose the arbitrary parameters so as to make the order of contact as high as possible. We shall then call the curve or surface \emph{osculating}.

Take the general equation of a plane
\[
\mathrm{A}x+\mathrm{B}y+\mathrm{C}z+\mathrm{D}=0;
\]
the plane depends on three arbitrary parameters. In general, then, we can determine a plane that has contact of the second order with a given curve at a given point. Applying the rule of the preceding paragraph, we have
\[
\tag{6}\left\{\begin{aligned}{}&\mathrm{A}\frac{dx}{dt}+\mathrm{B}\frac{dy}{dt}+\mathrm{C}\frac{dz}{dt}=0,\\[3pt]&\mathrm{A}\frac{d^2x}{dt^2}+\mathrm{B}\frac{d^2y}{dt^2}+\mathrm{C}\frac{d^2z}{dt^2}=0,\end{aligned}\right.
\]
where the parameter $t$ has the value corresponding to the point $\mathrm{M}$ in question on the curve. These two equations give us quantities proportional to $\mathrm{A},\mathrm{B},\mathrm{C}$, and consequently the direction of the osculating plane. Since the plane passes through $\mathrm{M}$, this determines it completely. We have already met this plane (Chap.~XI, \S~\textbf{5}) when we tried to draw through each point of a space curve a plane whose characteristic would be the tangent. We can therefore say that \emph{the envelope of the osculating planes of a space curve is the developable surface formed by its tangents.}

At any
\Folio{341}%
point of the curve the osculating plane has contact of the second order with it. Can the contact be of higher order? This would require
\[
\mathrm{A}\frac{d^3x}{dt^3}+\mathrm{B}\frac{d^3y}{dt^3}+\mathrm{C}\frac{d^3z}{dt^3}=0.
\]

Taken together with equations (6), this equation gives
\[
\tag{7}\begin{vmatrix}dx&dy&dz\\d^2x&d^2y&d^2z\\d^3x&d^3y&d^3z\end{vmatrix}=0,
\]
a relation that holds only for certain values of the parameter $t$. The values of $t$ that satisfy this equation give us points on the curve where the osculating plane has contact of the third order. These points are analogous to the points of inflection of plane curves. We call them \emph{the points where the osculating plane is stationary}.

In general a curve crosses its osculating plane at the point of contact. Indeed, let $\mathrm{A},\mathrm{B},\mathrm{C}$ denote the coefficients of the osculating plane found from equations (6), that is,
\[
\mathrm{A}=\frac{dy}{dt}\frac{d^2z}{dt^2}-\frac{dz}{dt}\frac{d^2y}{dt^2},
\]
and the analogous expressions for $\mathrm{B}$ and $\mathrm{C}$. The coordinates $x,y,z$ of any point on the curve are functions of the parameter. If we give $t$ a very small increment $h$, values of $h$ of opposite signs will give us points on the curve on either side of the point corresponding to the value $t$ of the parameter. With this understood, let the equation of the osculating plane be
\[
\mathrm{A}(\mathrm{X}-x)+\mathrm{B}(\mathrm{Y}-y)+\mathrm{C}(\mathrm{Z}-z)=0.
\]

On the left-hand side of the equation of this plane let us substitute for $\mathrm{X},\mathrm{Y},\mathrm{Z}$ the coordinates of a point on the curve infinitely near the point $(x,y,z)$, namely
\[
\mathrm{X}=x+h\frac{dx}{dt}+\frac{h^2}{1.2}\frac{d^2x}{dt^2}+\frac{h^3}{1.2.3}\frac{d^3x}{dt^3}+\ldots,
\]
and similarly for $\mathrm{Y}$ and $\mathrm{Z}$. The substitution gives
\[
\frac{h^3}{6}\left(\mathrm{A}\frac{d^3x}{dt^3}+\mathrm{B}\frac{d^3y}{dt^3}+\mathrm{C}\frac{d^3z}{dt^3}\right)+\ldots.
\]

\Folio{342}%
If the point is not one where the osculating plane is stationary, the coefficient of $h^3$ will not vanish. Consequently the result of the substitution will change sign with $h$, \emph{that is, the osculating plane crosses the curve}.

The preceding calculation also shows that the distance from a point on the curve infinitely near the point of contact to the osculating plane is of the third order.

Finally, let us prove one last property of the osculating plane that might serve to define it. We may regard this plane as the limit of a plane through a point $\mathrm{M}$ of a space curve and two infinitely near points $\mathrm{M}'$ and $\mathrm{M}''$ of the curve that approach $\mathrm{M}$ in any way whatever. Indeed, let
\[
\mathrm{A}x+\mathrm{B}y+\mathrm{C}z+\mathrm{D}=0
\]
be the equation of a plane. Let $\lambda(t)$ denote the result of substituting the coordinates of the point $\mathrm{M}$ on the left-hand side. If $t+h$ and $t+h'$ are the values of the parameter at $\mathrm{M}'$ and $\mathrm{M}''$, substituting the coordinates of the points $\mathrm{M}'$ and $\mathrm{M}''$ will give $\lambda(t+h)$ and $\lambda(t+h')$. We have then the three equations
\[
\lambda(t)=0,\qquad\lambda(t+h)=0,\qquad\lambda(t+h')=0.
\]

Combining these equations much as we did to prove a similar property of the osculating circle (Chap.~XII, \S~\textbf{5}), we deduce, on letting $h$ and $h'$ tend to zero,
\[
\lambda(t)=0,\qquad\lambda'(t)=0,\qquad\lambda''(t)=0.
\]

The last two relations are precisely the two equations
\[
\begin{gathered}\mathrm{A}\,dx+\mathrm{B}\,dy+\mathrm{C}\,dz=0,\\\mathrm{A}\,d^2x+\mathrm{B}\,d^2y+\mathrm{C}\,d^2z=0,\end{gathered}
\]
that characterize the osculating plane.

Thus the osculating plane has a property analogous to that of the tangent to a plane curve, which is the limit of a straight line through a point of the curve and an infinitely near point. Just as the tangent to a plane curve generally meets the curve in two points that coincide at the point of contact, so
\Folio{343}%
the osculating plane at an arbitrary point of a space curve meets it in \emph{three} points that coincide at that point. At a point of inflection of a plane curve, three points of intersection with the tangent coincide. Likewise, at a point where the osculating plane is stationary, there will be four points of intersection with the osculating plane.

\Para{17.} Could the osculating plane be stationary at every point of a curve? The determinant (7) would then vanish identically. It is easy to see that in this case the curve is a plane curve. Leaving aside the case where the curve lies in a plane parallel to the $yz$-plane, we may take $x$ as the independent variable, and the identity (7) reduces to
\[
\frac{d^2y}{dx^2}\frac{d^3z}{dx^3}-\frac{d^2z}{dx^2}\frac{d^3y}{dx^3}=0.
\]

Writing it in the form
\[
\frac{\dfrac{d^2y}{dx^2}}{\dfrac{d^3y}{dx^3}}=\frac{\dfrac{d^2z}{dx^2}}{\dfrac{d^3z}{dx^3}}
\]
and integrating, we find
\[
\frac{d^2y}{dx^2}=\mathrm{C}\frac{d^2z}{dx^2};
\]
and on integrating twice more we conclude that
\[
y=\mathrm{C}z+\mathrm{C}'x+\mathrm{C}'',
\]
where the $\mathrm{C}$'s are constants. \emph{The curve is therefore a plane curve.}

\Para{18.} Finding the osculating sphere will give us a second application of the theory of contact. Since the equation of a sphere
\[
(x-a)^2+(y-b)^2+(z-c)^2-\mathrm{R}^2=0
\]
contains four arbitrary parameters, we can choose them so that the sphere has contact of the third order with a given space curve at a given point. Replacing $x,y,z$ by their values as functions of $t$, we shall have, for the point
\Folio{344}%
in question,
\[
(x-a)^2+(y-b)^2+(z-c)^2-\mathrm{R}^2=0
\]
and, on setting
\[
\mu(t)=(x-a)\frac{dx}{dt}+(y-b)\frac{dy}{dt}+(z-c)\frac{dz}{dt},
\]
the equations
\[
\mu(t)=0,\qquad\mu'(t)=0,\qquad\mu''(t)=0.
\]

These three equations determine the center of the osculating sphere, and we can say in a word where it lies. Indeed, the equation $\mu(t)=0$, if we take $a,b,c$ as variable coordinates, represents the normal plane to the curve at the point $(x,y,z)$. As it moves, the normal plane envelops a developable surface, and the three preceding equations determine the point where the characteristic of the normal plane touches its envelope (Chap.~XI). We have, then, the following proposition:

\emph{The center of the osculating sphere lies on the characteristic of the normal plane at the point where this characteristic touches its envelope.}

The characteristic of the normal plane at a point $\mathrm{M}$ of a space curve is often called the \emph{polar line} of the point $\mathrm{M}$. This polar line is perpendicular to the osculating plane, as we see from the two equations
\[
\begin{aligned}(\mathrm{X}-x)\,dx+(\mathrm{Y}-y)\,dy+(\mathrm{Z}-z)\,dz&=0,\\(\mathrm{X}-x)\,d^2x+(\mathrm{Y}-y)\,d^2y+(\mathrm{Z}-z)\,d^2z-ds^2&=0,\end{aligned}
\]
that define it, for the line is plainly parallel to the line
\[
\frac{\mathrm{X}}{\mathrm{A}}=\frac{\mathrm{Y}}{\mathrm{B}}=\frac{\mathrm{Z}}{\mathrm{C}},
\]
and hence normal to the osculating plane.

\Para{19.} As an example of curves osculating a space curve, let us first take the straight line. Since the equations of a straight line
\[
x=az+p,\qquad y=bz+q
\]
depend on four parameters, the contact can only be
\Folio{345}%
of the first order. We have the four equations
\[
x=az+p,\qquad y=bz+q,\qquad dx=a\,dz,\qquad dy=b\,dz,
\]
which determine the four coefficients. The straight line we have found is evidently the tangent. Contact of the second order would also require
\[
d^2x=a\,d^2z,\qquad d^2y=b\,d^2z.
\]

Thus the tangent will have contact of the second order with the curve only at points that satisfy the relations
\[
\frac{d^2x}{dx}=\frac{d^2y}{dy}=\frac{d^2z}{dz}.
\]

If we take for $x,y,z$ three arbitrary functions of a parameter $t$, there are in general no points on the corresponding curve where the contact with the tangent is of the second order. At such a point, if there is one, the equation of the osculating plane is indeterminate, since the three coefficients we have denoted by $\mathrm{A},\mathrm{B},\mathrm{C}$ vanish. Every plane through the tangent at this point meets the curve in three points that coincide at the point of contact.

As a final application, let us look for the osculating circle of a space curve at a point $\mathrm{M}$ of the curve. The plane of a circle depends on three parameters, and in this plane the circle is determined once we give its center and radius. Thus the equations of a circle contain \emph{six} parameters. We can therefore determine a circle that has contact of the \emph{second} order with a given curve at a given point. We may define the circle as the intersection of the plane
\[
\tag{P}\mathrm{A}x+\mathrm{B}y+\mathrm{C}z+\mathrm{D}=0
\]
and a sphere
\[
\tag{S}(x-a)^2+(y-b)^2+(z-c)^2-\rho^2=0.
\]

The sphere, however, cannot be completely determined. The two preceding equations contain one parameter too many, for through a circle we can pass infinitely many spheres depending on one arbitrary parameter.

\Folio{346}%
Let us apply the theory of contact. To the two preceding equations we must add, on the one hand, the two equations
\[
\begin{gathered}\mathrm{A}\,dx+\mathrm{B}\,dy+\mathrm{C}\,dz=0,\\\mathrm{A}\,d^2x+\mathrm{B}\,d^2y+\mathrm{C}\,d^2z=0;\end{gathered}
\]
these show that the plane (P) is the osculating plane of the curve. On the other hand, differentiating equation (S) twice, we get two equations that represent the \emph{polar line} if we take $a,b,c$ as variable coordinates. Thus the center of the sphere lies on the polar line. Since, moreover, this line is perpendicular to the osculating plane, we see that the osculating circle is completely determined as the intersection of the osculating plane with any sphere whose center lies on the polar line and that passes through $\mathrm{M}$. We can also say that \emph{the osculating circle is the circle in the osculating plane that passes through $\mathrm{M}$ and has its center at the point where the polar line corresponding to $\mathrm{M}$ meets the osculating plane}.

\Para{20.} I shall say little about the contact of two surfaces. As before, let us take the most general case to begin with. Write the equations of the two surfaces in the form
\[
\tag{S}x=f(u,v),\qquad y=\varphi(u,v),\qquad z=\psi(u,v)
\]
and
\[
\tag{\ensuremath{\mathrm{S}'}}x=\mathrm{F}(\mathrm{U},\mathrm{V}),\qquad y=\Phi(\mathrm{U},\mathrm{V}),\qquad z=\Psi(\mathrm{U},\mathrm{V}),
\]
and suppose that the surfaces have a common point $\mathrm{A}(x_0,y_0,z_0)$ corresponding to $(u_0,v_0)$ and $(\mathrm{U}_0,\mathrm{V}_0)$ respectively. We shall say that these two surfaces have at the point $\mathrm{A}$ contact of order $n$ if, to every point $\mathrm{M}$ of $\mathrm{S}$ infinitely near $\mathrm{A}$, we can assign a point $\mathrm{M}'$ on $\mathrm{S}'$ such that the distance $\mathrm{MM}'$ is infinitely small of order $n+1$ with respect to $\mathrm{AM}$. Since we have two independent variables here, we must specify the conditions under which we take our infinitesimals. To get the coordinates of the point $\mathrm{M}$ we give $u_0$ and $v_0$ two increments $u-u_0$ and $v-v_0$. We shall regard these two increments as arbitrary infinitesimals, but of the same order. The distance $\mathrm{AM}$ will then be of the order of $u-u_0$ or $v-v_0$, and we
\Folio{347}%
must write down the condition that $\mathrm{MM}'$ and hence $(x'-x)$, $(y'-y)$ and $(z'-z)$ be infinitesimals of order $n+1$. We shall define the correspondence between $\mathrm{M}$ and $\mathrm{M}'$ by two relations of the form
\[
\begin{aligned}\mathrm{U}-\mathrm{U}_0&=\lambda_1(u-u_0)+\mu_1(v-v_0)+\ldots,\\\mathrm{V}-\mathrm{V}_0&=\lambda_2(u-u_0)+\mu_2(v-v_0)+\ldots.\end{aligned}
\]

Substituting in
\[
x'=\mathrm{F}(\mathrm{U},\mathrm{V}),\qquad y'=\Phi(\mathrm{U},\mathrm{V}),\qquad z'=\Psi(\mathrm{U},\mathrm{V})
\]
these values of $\mathrm{U}$ and $\mathrm{V}$, we shall write down the condition that the expansions of $x'-x$, $y'-y$ and $z'-z$ begin with terms of degree $n+1$ in $u-u_0$ and $v-v_0$. Thus we have to write down
\[
3\left[\frac{(n+1)(n+2)}{2}-1\right]
\]
equations. These contain the $\lambda$'s and $\mu$'s, the coefficients of the terms in $u-u_0$ and $v-v_0$ up to degree $n$. Their number is
\[
2\left[\frac{(n+1)(n+2)}{2}-1\right].
\]

This gives us $\dfrac{(n+1)(n+2)}{2}-1$ equations. At a point $\mathrm{A}$ that we suppose lies on two surfaces $\mathrm{S}$ and $\mathrm{S}'$, these equations express the conditions for the surfaces to have contact at $\mathrm{A}$ of order $n$.

Take the very simple case, which we can always arrange, where the surfaces are given by the two equations
\[
\begin{array}{lll}x=f(u,v),&y=\varphi(u,v),&z=\psi(u,v),\\x=f(\mathrm{U},\mathrm{V}),&y=\varphi(\mathrm{U},\mathrm{V}),&z=\Psi(\mathrm{U},\mathrm{V}),\end{array}
\]
the functions $f$, $\mathrm{F}$ and $\varphi$, $\Phi$ coinciding in pairs. Moreover $\mathrm{U}_0=u_0$, $\mathrm{V}_0=v_0$.

It is easy to verify that in this case the correspondence between $\mathrm{U}$ and $\mathrm{V}$ is given by equations of the form
\[
\begin{aligned}\mathrm{U}-\mathrm{U}_0&=u-u_0+\ldots,\\\mathrm{V}-\mathrm{V}_0&=v-v_0+\ldots,\end{aligned}
\]
where the terms omitted are of degree higher than the $n$\textsuperscript{th} in $u-u_0$ and $v-v_0$. To find the conditions of contact we write down that
\Folio{348}%
the partial derivatives of the two functions $\psi$ and $\Psi$ up to and including the $n$\textsuperscript{th} order are equal at $(u_0,v_0)$.

In particular, if the two surfaces are given by the equations
\[
z=\psi(x,y),\qquad z=\Psi(x,y),
\]
they will have, at the point corresponding to $(x_0,y_0)$, contact of order $n$ if the functions $\psi$ and $\Psi$ are equal, as are their partial derivatives up to order $n$, for $x=x_0$, $y=y_0$. These conditions include the one that the second surface pass through $(x_0,y_0,z_0)$, so their number exceeds the one we found above by one. It is therefore equal to
\[
\frac{(n+1)(n+2)}{2}.
\]

This number gives the theory we are studying a character of its own and makes it very different from the theory of contact of a curve and a surface, especially when it comes to surfaces osculating a given surface. On this point we refer the reader to Mr.~Hermite's \emph{Cours d'Analyse} (p.~139), which describes some curious properties of osculating surfaces of the second degree. I shall also refer the reader to an interesting memoir by Halphen, which follows up Mr.~Hermite's investigations [\emph{Sur le contact des surfaces} (\emph{Bulletin de la Société mathématique}, vol.~III)].

\Unit{12.IV}
\begin{headc}\textbf{IV. --- Remarks on algebraic space curves; Cayley's formulas. --- Curves whose tangents belong to a linear complex.}\end{headc}

\Para{21.} We have called attention (\S~\textbf{16}) to the points of a space curve where the osculating plane is stationary. These are the points where the osculating plane has contact of the third order with the curve. If we take any space curve, given \emph{in point coordinates}, that is, if we take for the coordinates $x,y,z$ arbitrary functions of a parameter $t$, the curve will have points of the kind we have described, for a single equation in $t$ expresses the corresponding condition. We shall confine ourselves to algebraic space curves. Then $x,y,z$
\Folio{349}%
will be arbitrary algebraic functions of a parameter $t$.

Other singularities will occur as a rule if, instead of giving the curve in point coordinates, we give it in tangential coordinates, that is, as the cuspidal edge of the developable surface enveloped by a moving plane
\[
\mathrm{A}x+\mathrm{B}y+\mathrm{C}z+\mathrm{D}=0,
\]
where $\mathrm{A},\mathrm{B},\mathrm{C},\mathrm{D}$ are functions of a parameter $\alpha$. We shall meet here with what we found in studying plane curves. Points of inflection occur as a rule on curves given by an arbitrary equation in point coordinates, whereas on curves given by an arbitrary equation in tangential coordinates it is the cusps that occur as a rule.

Let us return to the moving plane whose equation we have written above. The curve will be given by the three equations
\[
\tag{8}\left\{\begin{aligned}\mathrm{A}x+\mathrm{B}y+\mathrm{C}z+\mathrm{D}&=0,\\\mathrm{A}'x+\mathrm{B}'y+\mathrm{C}'z+\mathrm{D}'&=0,\\\mathrm{A}''x+\mathrm{B}''y+\mathrm{C}''z+\mathrm{D}''&=0\end{aligned}\right.
\]
which give $x,y,z$ as functions of the parameter $\alpha$. To these equations let us add the following one
\[
\tag{9}\mathrm{A}'''x+\mathrm{B}'''y+\mathrm{C}'''z+\mathrm{D}'''=0.
\]

For arbitrary $\alpha$ there will be no values of $x,y,z$ that satisfy these four equations. But \emph{a single} relation in $\alpha$ expresses the condition that the four equations have a common solution.

Let $\alpha_0$ be a value of $\alpha$ that satisfies this relation. We call the corresponding point a \emph{stationary} point of the curve. We must not confuse \emph{stationary} points with the points we considered before, where the osculating plane is stationary.

In general, that is, if $\mathrm{A},\mathrm{B},\mathrm{C},\mathrm{D}$ are arbitrary functions of $\alpha$, a stationary point is not a simple point of the curve. We must look upon it as the analogue of a cusp of the first kind on a plane curve. To
\Folio{350}%
prove this let us show that at such a point we have, in general,
\[
dx=dy=dz=0,
\]
while the quotients $\dfrac{dy}{dx}$ and $\dfrac{dz}{dx}$ each have a unique value. It will indeed follow that we may regard the stationary point as a cusp of the space curve.

Whatever $\alpha$ may be, the first two equations (8) give
\[
\begin{aligned}\mathrm{A}\,dx+\mathrm{B}\,dy+\mathrm{C}\,dz&=0,\\\mathrm{A}'\,dx+\mathrm{B}'\,dy+\mathrm{C}'\,dz&=0.\end{aligned}
\]

On the other hand, with $\alpha$ still arbitrary, we have
\[
\mathrm{A}''\,dx+\mathrm{B}''\,dy+\mathrm{C}''\,dz+d\alpha\,(\mathrm{A}'''x+\mathrm{B}'''y+\mathrm{C}'''z+\mathrm{D}''')=0;
\]
now put $\alpha=\alpha_0$. We shall have
\[
\mathrm{A}''\,dx+\mathrm{B}''\,dy+\mathrm{C}''\,dz=0.
\]

We have, then, three homogeneous equations in $dx,dy,dz$ whose determinant will not in general vanish for $\alpha=\alpha_0$. So we do indeed have
\[
dx=dy=dz=0
\]
at the stationary point. As for the ratios of $dx,dy,dz$, the two equations we wrote down above determine them in general.

\Para{22.} It follows from what precedes that if, in studying algebraic space curves, we wish to introduce the singularities that necessarily occur on a curve or on its reciprocal polar, we must consider both the points where the tangent plane is stationary and the stationary points. This is what we do in plane geometry in Plücker's formulas. For algebraic space curves Mr.~Cayley has given some very interesting formulas analogous to Plücker's. Let us prove them\footnote{\emph{Mémoire sur les courbes à double courbure et les surfaces développables}, by A.~Cayley (\emph{Journal de Liouville}, vol.~X; 1845). --- \emph{See} also Salmon's \emph{Géométrie à trois dimensions}.}.

\Folio{351}%
Let us first introduce certain integers that will play an essential part. The tangents to the space curve $\mathrm{C}$ form a developable surface whose degree we shall denote by $r$. Next let $n$ stand for the number of osculating planes we can draw to the curve through an arbitrary point in space. We call $r$ the \emph{rank} and $n$ the \emph{class} of the space curve. We shall denote by $\alpha$ the number of points where the osculating plane is stationary and by $\beta$ the number of stationary points.

We still have four numbers to define. The most important is the number of bisecants of the curve that pass through an arbitrary point in space. Let us denote it by $h$. It gives the number of \emph{apparent} double points of the curve, that is, the number of double points of the perspective image of the curve in a central projection from an arbitrary viewpoint onto any plane.

Next take an arbitrary plane. In this plane there will be a certain number of straight lines through which we can draw \emph{two} osculating planes to the space curve. Their number is $g$.

An arbitrary plane may contain a certain number $x$ of points where two tangents to the space curve meet.

Finally, through an arbitrary point we can draw a certain number of planes tangent to the curve at \emph{two} points. Let $y$ stand for their number.

\Para{23.} Let us begin by recalling Plücker's formulas for plane curves. If we denote by $\mu$ the order of a curve, by $\nu$ its class, by $\delta$ the number of its double points, by $\kappa$ that of its cusps, by $\tau$ that of its double tangents and by $i$ that of its points of inflection, we have the two equations
\[
\begin{aligned}\nu&=\mu(\mu-1)-2\delta-3\kappa,\\i&=3\mu(\mu-2)-6\delta-8\kappa,\end{aligned}
\]
to which we must add the following two
\[
\begin{aligned}\mu&=\nu(\nu-1)-2\tau-3i,\\\kappa&=3\nu(\nu-2)-6\tau-8i.\end{aligned}
\]

In fact these formulas reduce to \emph{three}, for the first two
\Folio{352}%
and the last two lead to the same relation
\[
i-3\nu=\kappa-3\mu.
\]

\Para{24.} With this understood, consider the developable surface formed by the tangents to the curve $\mathrm{C}$, and its intersection with any plane $\mathrm{P}$. This intersection $\Gamma$ is a curve of order $r$. Its class is evidently equal to $n$. A double point of $\Gamma$ corresponds to two tangents of $\mathrm{C}$ that meet in the plane $\mathrm{P}$. Thus $\Gamma$ will have $x$ double points.

On the other hand, the number of double tangents of this curve is equal to $g$, since a double tangent must come from the intersection, lying in $\mathrm{P}$, of two osculating planes of the curve. Finally the curve $\Gamma$ has $m$ cusps, the intersections of $\mathrm{C}$ with the plane $\mathrm{P}$, and it has $\alpha$ points of inflection.

We shall have then
\[
\begin{aligned}n&=r(r-1)-2x-3m,&r&=n(n-1)-2g-3\alpha,\\\alpha&=3r(r-2)-6x-8m,&m&=3n(n-2)-6g-8\alpha,\end{aligned}
\]
and these equations reduce to three distinct relations.

Another system of equations comes from considering the cone that has an arbitrary point for its vertex and passes through the curve. Consider any plane section $\Sigma$ of this cone. Its degree will be equal to $m$. Its class will be equal to the number of tangent planes we can draw to the curve $\mathrm{C}$ through an arbitrary straight line, and consequently to the number of tangents of $\mathrm{C}$ meeting this line, that is, $r$. The double points of $\Sigma$ will correspond to the double lines of the cone and hence to the bisecants of $\mathrm{C}$. Their number is $h$. The number of double tangents will be $y$, by the very definition of $y$. The cusps of $\Sigma$ will come from the stationary points. Their number will be $\beta$. Finally the points of inflection correspond to the $n$ osculating planes drawn through the vertex to the curve $\mathrm{C}$. We have then the formulas
\[
\begin{aligned}r&=m(m-1)-2h-3\beta,&m&=r(r-1)-2y-3n,\\n&=3m(m-2)-6h-8\beta,&\beta&=3r(r-2)-6y-8n,\end{aligned}
\]
and here we have only three distinct relations.

\Folio{353}%
To sum up, we have \emph{six} relations between the nine quantities
\[
r,\quad m,\quad n,\quad g,\quad h,\quad\alpha,\quad\beta,\quad x,\quad y.
\]

We can determine six of them in terms of the other three.

\Para{25.} Let us see what the preceding formulas give us for a twisted cubic.

As we know, this is the name we give to the incomplete intersection of two surfaces $\mathrm{S}$ and $\mathrm{S}'$ of the second degree with a common generator $\mathrm{D}$.

Let $\mathrm{A}$ be any point in space. Consider the surface of the second degree given by the equation
\[
\mathrm{S}+\lambda \mathrm{S}'=0,
\]
that passes through $\mathrm{A}$. Through this point we can draw two straight generators on the surface. The generator belonging to the same system as $\mathrm{D}$ will meet the cubic in two points.

It will therefore be a bisecant of the cubic passing through $\mathrm{A}$, and evidently the only one, for any other bisecant, having three points in common with the surface $\mathrm{S}+\lambda \mathrm{S}'=0$, must coincide with the generator in question. Thus we shall have $h=1$.

On the other hand $\alpha$ must vanish, for an osculating plane cannot meet the twisted cubic in four points.

Since we have
\[
m=3,\qquad h=1,\qquad\alpha=0,
\]
we can find the other six numbers. We get
\[
r=4,\qquad\beta=x=y=0,\qquad n=3,\qquad g=1.
\]

The solution $\beta=0$ was evident \emph{a priori}, since a cubic cannot have a stationary point. The developable surface formed by the tangents to a twisted cubic is of the fourth degree ($r=4$), and finally through any point in space we can draw three osculating planes to a twisted cubic ($n=3$).

Chasles has proved an elegant proposition about the osculating planes drawn through a point $\mathrm{A}$. Its proof too is related to what we have just seen. Taking the point $\mathrm{A}$ as our viewpoint, let us project the twisted cubic onto any
\Folio{354}%
plane. This perspective image will be a curve of the third degree with a double point. The projections of the points of contact and of the osculating planes drawn from $\mathrm{A}$ to the cubic will be the points of inflection of this plane curve. Now since this curve has a double point, it has three points of inflection lying on a straight line. We have, then, the following theorem:

\emph{The three points of contact of the osculating planes drawn from an arbitrary point $\mathrm{A}$ to a twisted cubic lie in a plane through the point $\mathrm{A}$.}

\Para{26.} We have considered (Chap.~XI, \S~\textbf{20}) the curves whose tangents belong to a linear complex. If we write
\[
\mathrm{AL}+\mathrm{BM}+\mathrm{CN}+\mathrm{DX}+\mathrm{EY}+\mathrm{FZ}=0
\]
for the equation of the complex, the curves whose tangents belong to the complex must satisfy the relation
\[
\tag{\ensuremath{\alpha}}\left\{\begin{aligned}{}&\mathrm{A}(y\,dz-z\,dy)+\mathrm{B}(z\,dx-x\,dz)\\&\qquad\qquad{}+\mathrm{C}(x\,dy-y\,dx)+\mathrm{D}\,dx+\mathrm{E}\,dy+\mathrm{F}\,dz=0.\end{aligned}\right.
\]

Their osculating planes have a remarkable property. Mr.~Appell has in fact shown that the osculating plane at each point of such a curve is the plane corresponding to the point in the complex\footnote{P.~\textsc{Appell}, \emph{Sur les cubiques gauches et le mouvement hélicoïdal d'un corps solide} (\emph{Annales de l'École Normale supérieure}, 1876).}. We may prove this theorem as follows.

The plane corresponding to the point $(x,y,z)$ in the complex is
\[
\begin{aligned}{}&(\mathrm{X}-x)(\mathrm{B}z-\mathrm{C}y+\mathrm{D})+(\mathrm{Y}-y)(\mathrm{C}x-\mathrm{A}z+\mathrm{E})\\&{}\kern9em\relax {}+(\mathrm{Z}-z)(\mathrm{A}y-\mathrm{B}x+\mathrm{F})=0.\end{aligned}
\]

This plane will coincide with the osculating plane if we have the relations
\[
\frac{\mathrm{B}z-\mathrm{C}y+\mathrm{D}}{dy\,d^2z-dz\,d^2y}=\frac{\mathrm{C}x-\mathrm{A}z+\mathrm{E}}{dz\,d^2x-dx\,d^2z}=\frac{\mathrm{A}y-\mathrm{B}x+\mathrm{F}}{dx\,d^2y-dy\,d^2x}.
\]

\Folio{355}%
Now, differentiating equation $(\alpha)$, we get
\[
\tag{\ensuremath{\beta}}\left\{\begin{aligned}{}&\mathrm{A}(y\,d^2z-z\,d^2y)+\mathrm{B}(z\,d^2x-x\,d^2z)\\&\qquad{}+\mathrm{C}(x\,d^2y-y\,d^2x)+\mathrm{D}\,d^2x+\mathrm{E}\,d^2y+\mathrm{F}\,d^2z=0,\end{aligned}\right.
\]

But we can write these equations $(\alpha)$ and $(\beta)$ in the form
\[
\tag{10}\left\{\begin{gathered}dx\,(\mathrm{B}z-\mathrm{C}y+\mathrm{D})+dy\,(\mathrm{C}x-\mathrm{A}z+\mathrm{E})+dz\,(\mathrm{A}y-\mathrm{B}x+\mathrm{F})=0,\\d^2x(\mathrm{B}z-\mathrm{C}y+\mathrm{D})+d^2y(\mathrm{C}x-\mathrm{A}z+\mathrm{E})+d^2z(\mathrm{A}y-\mathrm{B}x+\mathrm{F})=0,\end{gathered}\right.
\]
from which the required relations follow at once.

From this theorem we can deduce a property of the osculating planes drawn through a point to curves whose tangents belong to a linear complex. Let $\mathrm{C}$ be such a curve and $\mathrm{A}$ any point in space. I take an osculating plane of the curve that passes through $\mathrm{A}$. If $\mathrm{M}$ is its point of contact, the line $\mathrm{MA}$ will belong to the complex, since $\mathrm{M}$ is the focus of the osculating plane. This line will therefore lie in the plane corresponding to the point $\mathrm{A}$ in the complex. Consequently the points of contact $\mathrm{M}$ of the osculating planes drawn through $\mathrm{A}$ to the curve all lie in one plane through $\mathrm{A}$. Conversely, if $\mathrm{M}$ denotes a point where the polar plane of $\mathrm{A}$ meets the curve $\mathrm{C}$, the polar plane of the point $\mathrm{M}$ passes through $\mathrm{MA}$, which then belongs to the complex. Moreover, this plane is the osculating plane of $\mathrm{C}$ at $\mathrm{M}$. Consequently the osculating plane at this point passes through $\mathrm{A}$. Thus through the point $\mathrm{A}$ we can draw as many osculating planes to the curve as there are points where the polar plane of $\mathrm{A}$ in the complex meets the curve. In particular, if the space curve is algebraic, \emph{its order will be equal to its class, and all the points of contact of the osculating planes through $\mathrm{A}$ will lie in a plane containing this point}. Chasles's theorem on twisted cubics (\S~\textbf{25}) is a special case of this general proposition. For we have seen (Chap.~XI, \S~\textbf{20}) that the tangents to a twisted cubic belong to a linear complex.

\Para{27.} On a space curve whose tangents belong to a linear complex, let us look for the points where the osculating plane
\Folio{356}%
is stationary. We have to calculate the determinant
\[
\delta=\begin{vmatrix}dx&dy&dz\\d^2x&d^2y&d^2z\\d^3x&d^3y&d^3z\end{vmatrix}.
\]

For this purpose let us add to equations (10) the equation we get by differentiating the second of them. This gives
\[
\tag{11}\left\{\begin{aligned}{}&d^3x(\mathrm{B}z-\mathrm{C}y+\mathrm{D})+d^3y(\mathrm{C}x-\mathrm{A}z+\mathrm{E})\\&\qquad\qquad{}+d^3z(\mathrm{A}y-\mathrm{B}x+\mathrm{F})=\mathrm{A}\alpha+\mathrm{B}\beta+\mathrm{C}\gamma,\end{aligned}\right.
\]
where we put
\[
\alpha=d^2y\,dz-d^2z\,dy,\qquad\beta=d^2z\,dx-d^2x\,dz,\qquad\gamma=d^2x\,dy-d^2y\,dx.
\]

Equations (10) and equation (11) give
\[
\begin{aligned}\mathrm{B}z-\mathrm{C}y+\mathrm{D}&=-\frac{(\mathrm{A}\alpha+\mathrm{B}\beta+\mathrm{C}\gamma)\alpha}{\delta},\\[3pt]\mathrm{C}x-\mathrm{A}z+\mathrm{E}&=-\frac{(\mathrm{A}\alpha+\mathrm{B}\beta+\mathrm{C}\gamma)\beta}{\delta},\\[3pt]\mathrm{A}y-\mathrm{B}x+\mathrm{F}&=-\frac{(\mathrm{A}\alpha+\mathrm{B}\beta+\mathrm{C}\gamma)\gamma}{\delta}.\end{aligned}
\]

Multiplying these equations by $\mathrm{A},\mathrm{B},\mathrm{C}$ and adding, we have
\[
(\mathrm{AD}+\mathrm{BE}+\mathrm{CF})\delta=-(\mathrm{A}\alpha+\mathrm{B}\beta+\mathrm{C}\gamma)^2.
\]

Since the constant $\mathrm{AD}+\mathrm{BE}+\mathrm{CF}$ is not zero (Chap.~XI, \S~\textbf{19}), we see that we can then write the equation $\delta=0$ in the form of an equation whose left-hand side is a perfect square
\[
\begin{aligned}{}&[\mathrm{A}(d^2y\,dz-d^2z\,dy)+\mathrm{B}(d^2z\,dx-d^2x\,dz)\\&\qquad\qquad\qquad{}+\mathrm{C}(d^2x\,dy-dx\,d^2y)]^2=0.\end{aligned}
\]

It is easy to go further. Indeed we have (\S~\textbf{26})
\[
\begin{aligned}dy\,d^2z-dz\,d^2y&=\lambda(\mathrm{B}z-\mathrm{C}y+\mathrm{D}),\\dz\,d^2x-dx\,d^2z&=\lambda(\mathrm{C}x-\mathrm{A}z+\mathrm{E}),\\dx\,d^2y-dy\,d^2x&=\lambda(\mathrm{A}y-\mathrm{B}x+\mathrm{F});\end{aligned}
\]
\Folio{357}%
and consequently, on substituting in the preceding equation, $\lambda=0$ at the points where the osculating plane is stationary. At these points we shall have, then,
\[
\frac{d^2x}{dx}=\frac{d^2y}{dy}=\frac{d^2z}{dz}.
\]

Thus, on the curves we have just studied, the points where the osculating plane is stationary are at the same time points where the tangent has contact of the second order with the curve.

\Para{28.} To conclude, we shall consider the most general \emph{unicursal} curves whose tangents belong to a linear complex. We suppose the $z$-axis to be the axis of the complex. Equation $(\alpha)$, which $x,y,z$ satisfy, reduces to
\[
x\,dy-y\,dx=k\,dz.
\]

With the axes so chosen, let
\[
x=\frac{\mathrm{P}}{\mathrm{R}},\qquad y=\frac{\mathrm{Q}}{\mathrm{R}},\qquad z=\frac{\mathrm{S}}{\mathrm{R}}
\]
be the equations of the curve, where $\mathrm{P},\mathrm{Q},\mathrm{R},\mathrm{S}$ denote polynomials of degree $m$ in $\alpha$. We have
\[
x\,dy-y\,dx=\frac{\mathrm{PQ}'-\mathrm{P}'\mathrm{Q}}{\mathrm{R}^2}\,d\alpha.
\]

If $\mathrm{R}=(\alpha-\alpha_1)(\alpha-\alpha_2)\ldots(\alpha-\alpha_m)$, resolving the rational fraction into partial fractions gives us
\[
\frac{\mathrm{PQ}'-\mathrm{P}'\mathrm{Q}}{\mathrm{R}^2}=\frac{\mathrm{K}}{(\alpha-\alpha_1)^2}+\frac{\mathrm{K}_1}{(\alpha-\alpha_1)}+\ldots+\frac{\mathrm{L}}{(\alpha-\alpha_m)^2}+\frac{\mathrm{L}_1}{(\alpha-\alpha_m)}.
\]

The coefficients $\mathrm{K}_1,\ldots,\mathrm{L}_1$ must vanish if $z$ is to be a rational function of $\alpha$. Now we can write this identity as follows
\[
\frac{\mathrm{PQ}'-\mathrm{P}'\mathrm{Q}}{\left(\dfrac{\mathrm{R}}{\alpha-\alpha_1}\right)^2}=\mathrm{K}+\mathrm{K}_1(\alpha-\alpha_1)+\ldots.
\]

If we differentiate and then put $\alpha=\alpha_1$, only $\mathrm{K}_1$ will remain on the right.

\Folio{358}%
Thus, since $\mathrm{K}_1$ must vanish, we find
\[
(\mathrm{PQ}''-\mathrm{P}''\mathrm{Q})\mathrm{R}'+(\mathrm{P}'\mathrm{Q}-\mathrm{PQ}')\mathrm{R}''=0,\qquad\text{for}\qquad\alpha=\alpha_1.
\]

Likewise, this relation must hold for $\alpha=\alpha_2,\ldots,\alpha_m$.

On the other hand, the points of inflection of the unicursal curve represented by the equations
\[
x=\frac{\mathrm{P}}{\mathrm{R}},\qquad y=\frac{\mathrm{Q}}{\mathrm{R}}
\]
are given by the equation of degree $3(m-2)$
\[
\mathrm{R}(\mathrm{P}'\mathrm{Q}''-\mathrm{P}''\mathrm{Q}')+\mathrm{R}'(\mathrm{P}''\mathrm{Q}-\mathrm{PQ}'')+\mathrm{R}''(\mathrm{PQ}'-\mathrm{P}'\mathrm{Q})=0.
\]

As we have just seen, this equation has $\alpha_1,\alpha_2,\ldots,\alpha_m$ for roots. Consequently the projection of the curve on the $xy$-plane has $m$ points of inflection at infinity.

We said above that a curve whose tangents belong to a linear complex has a certain number of points where the tangent has contact of the second order with the curve. Let us look for these points. From the relations
\[
\begin{aligned}x\,dy-y\,dx&=k\,dz,\\x\,d^2y-y\,d^2x&=k\,d^2z,\end{aligned}
\]
we conclude that
\[
\frac{dx\,d^2z-dz\,d^2x}{x}=\frac{dy\,d^2x-dx\,d^2y}{-k}=\frac{d^2z\,dy-dz\,d^2y}{y};
\]
so the equation
\[
dx\,d^2y-dy\,d^2x=0
\]
will imply
\[
dx\,d^2z-dz\,d^2x=0,\qquad dz\,d^2y-d^2z\,dy=0,
\]
provided the point $(x,y,z)$ is at a finite distance. The points of inflection at a finite distance on the plane curve
\[
x=\frac{\mathrm{P}}{\mathrm{R}},\qquad y=\frac{\mathrm{Q}}{\mathrm{R}}
\]
will therefore be the projections of the points we are looking for on the space curve. Now a unicursal curve of order $m$ has $3(m-2)$
\Folio{359}%
points of inflection. From this number we must subtract the $m$ points of inflection at infinity, and we have the following theorem\footnote{\emph{Application de la théorie des complexes linéaires à l'étude des surfaces et des courbes gauches} (\emph{Annales de l'École Normale}, 1877).}:

\emph{The most general unicursal space curve of order $m$ whose tangents belong to a linear complex has $2(m-3)$ points where the tangent has contact of the second order with it.}

\ornament

\clearpage
\Unit{c13}
\Folio{360}%
\ChapHead{CHAPTER XIII.}{CURVATURE AND TORSION OF SPACE CURVES.\\FUNDAMENTAL FORMULAS.}

\Unit{13.I}
\begin{headc}\textbf{I. --- Curvature and torsion of space curves.}\par\textbf{Center of curvature.}\end{headc}

\Para{1.} Consider a space curve on which we have fixed a direction of increasing arc length, and draw the tangents in this direction at two neighboring points $\mathrm{M}$ and $\mathrm{M}'$. The angle $\varepsilon$ between these two directions is called the \emph{curvature of the arc} $\mathrm{M}\mathrm{M}'$. The ratio $\dfrac{\varepsilon}{\Delta s}$ represents the average curvature of this arc, and the limit of this ratio, as $\mathrm{M}'$ approaches $\mathrm{M}$, the \emph{curvature of the curve} at the point $\mathrm{M}$. The reciprocal of this ratio, which is a length, is called the \emph{radius of curvature} of the curve at the point $\mathrm{M}$.

Let us find an expression for the radius of curvature. In place of the limit of $\dfrac{\varepsilon}{\Delta s}$, we can clearly take the limit of $\dfrac{\sin\varepsilon}{\Delta s}$. The direction cosines of the two tangents being $\alpha$, $\beta$, $\gamma$ and $\alpha+\Delta\alpha$, $\beta+\Delta\beta$, $\gamma+\Delta\gamma$, respectively, we have
\[
\sin^2\varepsilon=(\alpha\,\Delta\beta-\beta\,\Delta\alpha)^2+(\beta\,\Delta\gamma-\gamma\,\Delta\beta)^2+(\gamma\,\Delta\alpha-\alpha\,\Delta\gamma)^2.
\]

Divide both sides by $\Delta s^2$ and let the point $\mathrm{M}'$ approach the point $\mathrm{M}$. We find
\[
\begin{aligned}
\frac{1}{\mathrm{R}^2}&=\lim\frac{\sin^2\varepsilon}{\Delta s^2}
=\frac{(\alpha\,d\beta-\beta\,d\alpha)^2+(\beta\,d\gamma-\gamma\,d\beta)^2+(\gamma\,d\alpha-\alpha\,d\gamma)^2}{ds^2}\\
&=\frac{d\alpha^2+d\beta^2+d\gamma^2}{ds^2},
\end{aligned}
\]
\Folio{361}%
where $\mathrm{R}$ denotes the radius of curvature. Throughout this theory of space curves, $\mathrm{R}$ will stand for an essentially positive length.

It is useful to express $\mathrm{R}$ in terms of $x$, $y$, $z$. If we put
\[
\mathrm{A}=dy\,d^2z-dz\,d^2y,\qquad \mathrm{B}=dz\,d^2x-dx\,d^2z,\qquad \mathrm{C}=dx\,d^2y-dy\,d^2x,
\]
we deduce from the equations $\alpha=\dfrac{dx}{ds}$, $\beta=\dfrac{dy}{ds}$, $\gamma=\dfrac{dz}{ds}$ the relations
\[
\begin{aligned}
\beta\,d\gamma-\gamma\,d\beta&=\frac{\mathrm{A}}{ds^2},\\
\gamma\,d\alpha-\alpha\,d\gamma&=\frac{\mathrm{B}}{ds^2},\\
\alpha\,d\beta-\beta\,d\alpha&=\frac{\mathrm{C}}{ds^2}.
\end{aligned}
\]

We shall therefore have
\[
\frac{1}{\mathrm{R}^2}=\frac{\mathrm{A}^2+\mathrm{B}^2+\mathrm{C}^2}{ds^6}.
\]

Notice that if we take the arc $s$ as the independent variable, the radius of curvature is given by the very simple formula
\[
\frac{1}{\mathrm{R}^2}=\left(\frac{d^2x}{ds^2}\right)^2+\left(\frac{d^2y}{ds^2}\right)^2+\left(\frac{d^2z}{ds^2}\right)^2,
\]
which follows at once from the first expression we found for $\dfrac{1}{\mathrm{R}^2}$.

\Para{2.} We have already seen (Chap.~XII, \S~18) that the characteristic of the normal plane is perpendicular to the osculating plane. We called this line the \emph{polar line} corresponding to the point $\mathrm{M}$ under consideration on the curve. The normal to the curve that lies in the osculating plane is called the \emph{principal normal}. The principal normal and the polar line are perpendicular to each other. Let $\mathrm{O}$ denote their point of intersection, which is the center of the osculating circle of the curve, and let us find the distance $\mathrm{MO}$. The equation of the normal plane at the point $\mathrm{M}(x,y,z)$ being
\[
(\mathrm{X}-x)\alpha+(\mathrm{Y}-y)\beta+(\mathrm{Z}-z)\gamma=0,\tag{P}
\]
\Folio{362}%
we must adjoin the following equation to it to find its characteristic,
\[
(\mathrm{X}-x)\,d\alpha+(\mathrm{Y}-y)\,d\beta+(\mathrm{Z}-z)\,d\gamma-ds=0.\tag{Q}
\]

The two planes $(\mathrm{P})$ and $(\mathrm{Q})$ are perpendicular to each other, since $\alpha\,d\alpha+\beta\,d\beta+\gamma\,d\gamma=0$. To find the distance $\mathrm{MO}$, it will therefore suffice to calculate the distance from the point $\mathrm{M}$ to the plane $(\mathrm{Q})$. Thus
\[
\overline{\mathrm{MO}}^{\,2}=\frac{ds^2}{d\alpha^2+d\beta^2+d\gamma^2}.
\]

It follows that the distance $\overline{\mathrm{MO}}$ is equal to the radius of curvature $\mathrm{R}$. We can therefore say that \emph{the radius of curvature is equal to the radius of the osculating circle}. The point $\mathrm{O}$, the center of the osculating circle, is called the \emph{center of curvature} of the curve at $\mathrm{M}$.

Let $\alpha'$, $\beta'$, $\gamma'$ denote the direction cosines of $\mathrm{MO}$, directed from the point $\mathrm{M}$ toward the center of curvature. These will be the direction cosines of a definite direction along the principal normal. Since the plane $\mathrm{Q}$ is perpendicular to the plane $\mathrm{P}$, it is perpendicular to the principal normal, and hence
\[
\frac{d\alpha}{\alpha'}=\frac{d\beta}{\beta'}=\frac{d\gamma}{\gamma'}.
\]

On the other hand, since the coordinates of the point $\mathrm{O}$ are $x+\mathrm{R}\alpha'$, $y+\mathrm{R}\beta'$, $z+\mathrm{R}\gamma'$, and this point lies in the plane $\mathrm{Q}$, we have
\[
\mathrm{R}(\alpha'\,d\alpha+\beta'\,d\beta+\gamma'\,d\gamma)=ds.
\]

The common value of the preceding ratios is therefore $\dfrac{ds}{\mathrm{R}}$, since $\alpha'^2+\beta'^2+\gamma'^2=1$. \emph{We thus arrive at the very important formulas}
\[
\frac{d\alpha}{ds}=\frac{\alpha'}{\mathrm{R}},\qquad \frac{d\beta}{ds}=\frac{\beta'}{\mathrm{R}},\qquad \frac{d\gamma}{ds}=\frac{\gamma'}{\mathrm{R}}.
\]

\Para{3.} Any plane through the tangent at $\mathrm{M}$, except the osculating plane, leaves the curve entirely on one side near this point. It is interesting to observe that the direction $\mathrm{MO}$ will lie on the same side of this plane as the curve. It will suffice to verify this in one particular case. Take, for instance, the plane
\[
(\mathrm{X}-x)\alpha'+(\mathrm{Y}-y)\beta'+(\mathrm{Z}-z)\gamma'=0
\]
\Folio{363}%
perpendicular to the principal normal. Substituting the coordinates of the point $\mathrm{O}$ into the left-hand side of the equation of this plane gives $\mathrm{R}$, a positive result. On the other hand, if we take the arc $s$ as the independent variable, the coordinates $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ of a point on the curve near $\mathrm{M}$ are given by the expansions
\[
\mathrm{X}=x+\frac{dx}{ds}\Delta s+\frac{1}{1.2}\frac{d^2x}{ds^2}\Delta s^2+\ldots,
\]
and the analogous formulas for $\mathrm{Y}$ and $\mathrm{Z}$. Substituting in the left-hand side of the equation of the preceding plane, we find at once, on replacing $\alpha'$ by $\mathrm{R}\dfrac{d^2x}{ds^2}$, and similarly for $\beta'$ and $\gamma'$,
\[
\frac{1}{1.2}\frac{1}{\mathrm{R}}\Delta s^2+\ldots.
\]

Here too, then, the result of the substitution is positive, which bears out our remark.

\Para{4.} After considering the angle between the tangents at two neighboring points, it is natural to study the angle between two osculating planes. This leads us to the notion of \emph{second curvature} or \emph{torsion}.

Draw the osculating planes at two points $\mathrm{M}$ and $\mathrm{M}'$ of a space curve, and the normals to these planes. These normals make an angle $\tau$. The ratio $\dfrac{\tau}{\Delta s}$ is the average torsion of the arc $\mathrm{M}\mathrm{M}'=\Delta s$, and the \emph{torsion} at the point $\mathrm{M}$ is the limit of this ratio as $\mathrm{M}'$ approaches $\mathrm{M}$.

To find this limit, we shall denote by $\alpha''$, $\beta''$, $\gamma''$ the direction cosines of one of the two directions along the normal to the osculating plane. The calculation is just the one that gave us the formula for the radius of curvature
\[
\frac{1}{\mathrm{R}^2}=\frac{d\alpha^2+d\beta^2+d\gamma^2}{ds^2}.
\]

Let $\dfrac{1}{\mathrm{T}}$ denote the limit we seek. We shall call $\mathrm{T}$ the \emph{radius of torsion} at the point $\mathrm{M}$. We find
\[
\frac{1}{\mathrm{T}^2}=\frac{d\alpha^{\prime\prime 2}+d\beta^{\prime\prime 2}+d\gamma^{\prime\prime 2}}{ds^2}.
\]

\Folio{364}%
If we want to express $\mathrm{T}$ in terms of the coordinates of the point $\mathrm{M}$, it is better to start with the two normals to the osculating plane
\[
\frac{x}{\mathrm{A}}=\frac{y}{\mathrm{B}}=\frac{z}{\mathrm{C}}
\]
and
\[
\frac{x}{\mathrm{A}+\Delta \mathrm{A}}=\frac{y}{\mathrm{B}+\Delta \mathrm{B}}=\frac{z}{\mathrm{C}+\Delta \mathrm{C}}.
\]

Let $\varepsilon$ be the infinitesimal angle between these two lines. We have
\[
\sin^2\varepsilon=\frac{(\mathrm{A}\,\Delta \mathrm{B}-\mathrm{B}\,\Delta \mathrm{A})^2+(\mathrm{B}\,\Delta \mathrm{C}-\mathrm{C}\,\Delta \mathrm{B})^2+(\mathrm{C}\,\Delta \mathrm{A}-\mathrm{A}\,\Delta \mathrm{C})^2}{(\mathrm{A}^2+\mathrm{B}^2+\mathrm{C}^2)[(\mathrm{A}+\Delta \mathrm{A})^2+(\mathrm{B}+\Delta \mathrm{B})^2+(\mathrm{C}+\Delta \mathrm{C})^2]}
\]
and hence
\[
\frac{1}{\mathrm{T}^2}=\frac{(\mathrm{A}\,d\mathrm{B}-\mathrm{B}\,d\mathrm{A})^2+(\mathrm{B}\,d\mathrm{C}-\mathrm{C}\,d\mathrm{B})^2+(\mathrm{C}\,d\mathrm{A}-\mathrm{A}\,d\mathrm{C})^2}{ds^2(\mathrm{A}^2+\mathrm{B}^2+\mathrm{C}^2)^2}.
\]

Now $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$ satisfy the two equations
\[
\begin{aligned}
\mathrm{A}\,dx+\mathrm{B}\,dy+\mathrm{C}\,dz&=0,\\
\mathrm{A}\,d^2x+\mathrm{B}\,d^2y+\mathrm{C}\,d^2z&=0.
\end{aligned}
\]

We can replace the second of these two equations by the following one
\[
d\mathrm{A}\,dx+d\mathrm{B}\,dy+d\mathrm{C}\,dz=0;
\]
from which we conclude that
\[
\frac{dx}{\mathrm{B}\,d\mathrm{C}-\mathrm{C}\,d\mathrm{B}}=\frac{dy}{\mathrm{C}\,d\mathrm{A}-\mathrm{A}\,d\mathrm{C}}=\frac{dz}{\mathrm{A}\,d\mathrm{B}-\mathrm{B}\,d\mathrm{A}}.
\]

Let $\dfrac{1}{\delta}$ be the common value of these ratios. We shall have
\[
\frac{1}{\mathrm{T}}=\frac{\delta}{\mathrm{A}^2+\mathrm{B}^2+\mathrm{C}^2}.\tag{1}
\]

To calculate $\delta$, take, for instance, the equality
\[
\delta\,dz=\mathrm{A}\,d\mathrm{B}-\mathrm{B}\,d\mathrm{A}.
\]

Replacing $\mathrm{A}$ and $\mathrm{B}$ by $dy\,d^2z-dz\,d^2y$ and $dz\,d^2x-dx\,d^2z$, we find at once
\[
\delta=\begin{vmatrix}
dx&dy&dz\\
d^2x&d^2y&d^2z\\
d^3x&d^3y&d^3z
\end{vmatrix}.
\]

\Folio{365}%
Formula (1) thus gives us the expression for the torsion $\dfrac{1}{\mathrm{T}}$.

In a plane curve the torsion vanishes at every point, and conversely, if $\dfrac{1}{\mathrm{T}}=0$, we must have $\delta=0$, that is, the curve will be a plane curve.

\Unit{13.II}
\begin{headc}\textbf{II. --- Frenet formulas. --- Some applications.}\end{headc}

\Para{5.} Earlier we found the formulas
\[
\frac{d\alpha}{ds}=\frac{\alpha'}{\mathrm{R}},\qquad \frac{d\beta}{ds}=\frac{\beta'}{\mathrm{R}},\qquad \frac{d\gamma}{ds}=\frac{\gamma'}{\mathrm{R}}.
\]

To this system of formulas we shall add two other systems, fundamental in the theory of space curves.

It follows from the preceding formulas that
\[
\frac{d\alpha}{\alpha'}=\frac{d\beta}{\beta'}=\frac{d\gamma}{\gamma'}.\tag{2}
\]

Now consider the space curve $\Gamma$ to which the polar lines remain tangent, that is, the cuspidal edge of the developable that envelops the normal planes. The osculating plane of the curve $\Gamma$ is the normal plane of the original curve. For the direction cosines of the normal to the osculating plane of $\Gamma$ we can therefore take the cosines $\alpha$, $\beta$, $\gamma$. Moreover, since the polar line is the tangent to $\Gamma$, applying relations (2) to this curve gives us
\[
\frac{d\alpha''}{\alpha'}=\frac{d\beta''}{\beta'}=\frac{d\gamma''}{\gamma'}.
\]

Now, if we turn back to the formula
\[
\frac{1}{\mathrm{T}^2}=\frac{d\alpha^{\prime\prime 2}+d\beta^{\prime\prime 2}+d\gamma^{\prime\prime 2}}{ds^2},
\]
we see that the common value of these ratios is $\pm\dfrac{ds}{\mathrm{T}}$. But $\mathrm{T}$ is a length that we have so far defined only by its square. Let us give it the sign that requires us to take the \emph{plus} sign in
\Folio{366}%
the preceding expression. We can then write
\[
\frac{d\alpha''}{ds}=\frac{\alpha'}{\mathrm{T}},\qquad \frac{d\beta''}{ds}=\frac{\beta'}{\mathrm{T}},\qquad \frac{d\gamma''}{ds}=\frac{\gamma'}{\mathrm{T}}.
\]

Once we have chosen a definite direction on the normal to the osculating plane, often called the \emph{binormal}, the sign of $\mathrm{T}$ will follow. Thus, while the radius of curvature $\mathrm{R}$ in our formulas is an essentially positive quantity, the radius of torsion $\mathrm{T}$ varies in sign. Its sign depends on which direction we choose to consider along the binormal. To be quite definite, we need only agree to take the direction $\mathrm{MB}$ on the binormal such that the trihedron $(\mathrm{MTNB})$, where $\mathrm{MT}$ denotes the tangent and $\mathrm{MN}$ the principal normal (on both of these lines we have perfectly definite directions), has the same sense of rotation as the coordinate trihedron. This amounts to saying that
\[
\begin{vmatrix}
\alpha&\beta&\gamma\\
\alpha'&\beta'&\gamma'\\
\alpha''&\beta''&\gamma''
\end{vmatrix}=+1.
\]

\Para{6.} To the second system of formulas, which we have just found, let us add a third. For this purpose I shall start with the relation
\[
\alpha'\,d\alpha'+\beta'\,d\beta'+\gamma'\,d\gamma'=0,
\]
which we can write
\[
\begin{vmatrix}
\alpha&\alpha''&d\alpha'\\
\beta&\beta''&d\beta'\\
\gamma&\gamma''&d\gamma'
\end{vmatrix}=0;
\]
so that
\[
\begin{aligned}
d\alpha'&=\lambda\alpha+\mu\alpha'',\\
d\beta'&=\lambda\beta+\mu\beta'',\\
d\gamma'&=\lambda\gamma+\mu\gamma''.
\end{aligned}
\]

$\lambda$ and $\mu$ have very simple values, which we can calculate at once. Indeed, differentiate the identity
\[
\alpha\alpha'+\beta\beta'+\gamma\gamma'=0,
\]
and we have
\[
\alpha\,d\alpha'+\beta\,d\beta'+\gamma\,d\gamma'=-\frac{ds}{\mathrm{R}},
\]
\Folio{367}%
and hence
\[
\lambda=-\frac{ds}{\mathrm{R}}.
\]

Starting with the identity
\[
\alpha'\alpha''+\beta'\beta''+\gamma'\gamma''=0,
\]
we likewise find
\[
\mu=-\frac{ds}{\mathrm{T}},
\]
and so we have the formulas
\[
\frac{d\alpha'}{ds}=-\frac{\alpha}{\mathrm{R}}-\frac{\alpha''}{\mathrm{T}},\quad
\frac{d\beta'}{ds}=-\frac{\beta}{\mathrm{R}}-\frac{\beta''}{\mathrm{T}},\quad
\frac{d\gamma'}{ds}=-\frac{\gamma}{\mathrm{R}}-\frac{\gamma''}{\mathrm{T}},
\]
we set out to find.

To sum up, we have a system of nine formulas due to Frenet, of great importance in the theory of space curves. They enable us to express the differentials of the nine cosines in terms of the cosines themselves, the curvature, and the torsion. I write down again the first formula of each group
\[
\frac{d\alpha}{ds}=\frac{\alpha'}{\mathrm{R}},\qquad
\frac{d\alpha'}{ds}=-\frac{\alpha}{\mathrm{R}}-\frac{\alpha''}{\mathrm{T}},\qquad
\frac{d\alpha''}{ds}=\frac{\alpha'}{\mathrm{T}},
\]
from which the others follow on replacing the $\alpha$'s first by the $\beta$'s and then by the $\gamma$'s.

\Para{7.} Let us make a few applications of these formulas. Let us first find an expression for the radius of the osculating sphere at the point $\mathrm{M}$. To find the coordinates $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ of the center of the osculating sphere, we must adjoin to the equation
\[
(\mathrm{X}-x)\alpha+(\mathrm{Y}-y)\beta+(\mathrm{Z}-z)\gamma=0
\]
the results of differentiating it twice. The first differentiation, with the help of the Frenet formulas, gives
\[
(\mathrm{X}-x)\alpha'+(\mathrm{Y}-y)\beta'+(\mathrm{Z}-z)\gamma'=\mathrm{R}
\]
and on differentiating a second time,
\[
(\mathrm{X}-x)\alpha''+(\mathrm{Y}-y)\beta''+(\mathrm{Z}-z)\gamma''=-\mathrm{T}\frac{d\mathrm{R}}{ds}.
\]

\Folio{368}%
We find the radius $\rho$ of the osculating sphere at once by adding the squares of these three equations,
\[
\rho^2=(\mathrm{X}-x)^2+(\mathrm{Y}-y)^2+(\mathrm{Z}-z)^2=\mathrm{R}^2+\mathrm{T}^2\left(\frac{d\mathrm{R}}{ds}\right)^2.
\]

Let us pause a moment over an interesting special case. Suppose the given curve has a constant radius of curvature $\mathrm{R}$. In this case we have
\[
\rho=\mathrm{R}.
\]

The center of the osculating sphere then coincides with the center of curvature $\mathrm{O}$ of the curve. The locus of this point is a curve $\Gamma$ tangent at each point to the polar line. At $\mathrm{O}$, the osculating plane of $\Gamma$ will be the normal plane of the given curve at $\mathrm{M}$. On the other hand, at $\mathrm{O}$ the normal plane of $\Gamma$ will be the osculating plane of $\mathrm{C}$ at $\mathrm{M}$. It follows that the polar line corresponding to the point $\mathrm{O}$ of the curve $\Gamma$ will be the tangent at $\mathrm{M}$ to $\mathrm{C}$. Thus the curves $\mathrm{C}$ and $\Gamma$ stand in a reciprocal relation. They have the same radius of curvature at corresponding points, and the tangent to one is the polar line of the other.

\Para{8.} As a second application, let us ask, with Mr.~Bertrand, \emph{whether the principal normals of a curve $\mathrm{C}$ can be the principal normals of another curve}. Let $\mathrm{M}$ be any point of $\mathrm{C}$ and $\mathrm{MN}$ the principal normal at this point. Let $\mathrm{M}_1$ be a point on $\mathrm{MN}$. The locus of the points $\mathrm{M}_1$ forms a curve $\mathrm{C}_1$. Can we choose $\mathrm{M}\mathrm{M}_1=a$ so that $\mathrm{MN}$ is the principal normal of the curve $\mathrm{C}_1$? The coordinates $(x_1,y_1,z_1)$ of $\mathrm{M}_1$ are
\[
x_1=x+a\alpha',\qquad y_1=y+a\beta',\qquad z_1=z+a\gamma':
\]
$a$ will necessarily be constant, for we must have
\[
\alpha'\,dx_1+\beta'\,dy_1+\gamma'\,dz_1=0,
\]
which leads to
\[
da=0.
\]

We shall have
\[
dx_1=dx+a\,d\alpha'=\left[\alpha\left(1-\frac{a}{\mathrm{R}}\right)-\frac{a}{\mathrm{T}}\alpha''\right]ds.
\]

Thus if $\alpha_1$, $\beta_1$, $\gamma_1$ denote the direction cosines of the
\Folio{369}%
tangent at $\mathrm{M}_1$ to the curve $\mathrm{C}_1$, we must have
\[
\left\{\begin{aligned}
\alpha_1&=\lambda\left[\alpha\left(1-\frac{a}{\mathrm{R}}\right)-\frac{a}{\mathrm{T}}\alpha''\right],\\
\beta_1&=\lambda\left[\beta\left(1-\frac{a}{\mathrm{R}}\right)-\frac{a}{\mathrm{T}}\beta''\right],\\
\gamma_1&=\lambda\left[\gamma\left(1-\frac{a}{\mathrm{R}}\right)-\frac{a}{\mathrm{T}}\gamma''\right],
\end{aligned}\right.\tag{3}
\]
where $\lambda$ is a factor of proportionality.

By our hypothesis, $d\alpha_1$, $d\beta_1$, $d\gamma_1$, which are proportional to the direction cosines of the principal normal of $\mathrm{C}_1$, must be proportional to $\alpha'$, $\beta'$, $\gamma'$, that is,
\[
d\alpha_1=\mu\alpha',\qquad d\beta_1=\mu\beta',\qquad d\gamma_1=\mu\gamma'.
\]

Substituting the values of $\alpha_1$, $\beta_1$, $\gamma_1$ gives
\[
\begin{aligned}
&d\lambda\left[\alpha\left(1-\frac{a}{\mathrm{R}}\right)-\frac{a}{\mathrm{T}}\alpha''\right]\\
&\quad+\lambda\left\{\left[\frac{\alpha'}{\mathrm{R}}\left(1-\frac{a}{\mathrm{R}}\right)-\frac{a}{\mathrm{T}}\frac{\alpha'}{\mathrm{T}}\right]ds
-a\alpha\,d\left(\frac{1}{\mathrm{R}}\right)-a\alpha''\,d\left(\frac{1}{\mathrm{T}}\right)\right\}-\mu\alpha'=0
\end{aligned}
\]
and two other analogous equations in which the $\alpha$'s are replaced by the $\beta$'s and the $\gamma$'s. Thus we have three equations of the form
\[
\begin{aligned}
\mathrm{L}\alpha+\mathrm{M}\alpha'+\mathrm{N}\alpha''&=0,\\
\mathrm{L}\beta+\mathrm{M}\beta'+\mathrm{N}\beta''&=0,\\
\mathrm{L}\gamma+\mathrm{M}\gamma'+\mathrm{N}\gamma''&=0,
\end{aligned}
\]
which necessarily implies $\mathrm{L}=\mathrm{M}=\mathrm{N}=0$. Hence, leaving aside the equation containing $\mu$,
\[
\begin{aligned}
d\lambda\left(1-\frac{a}{\mathrm{R}}\right)-a\lambda\,d\left(\frac{1}{\mathrm{R}}\right)&=0,\\
-\frac{a}{\mathrm{T}}d\lambda-a\lambda\,d\left(\frac{1}{\mathrm{T}}\right)&=0.
\end{aligned}
\]

Thus
\[
\frac{d\lambda}{\lambda}=\frac{a\,d\left(\dfrac{1}{\mathrm{R}}\right)}{1-\dfrac{a}{\mathrm{R}}}=-\frac{d\left(\dfrac{1}{\mathrm{T}}\right)}{\dfrac{1}{\mathrm{T}}}
\]
\Folio{370}%
and, on integrating,
\[
-\log\left(1-\frac{a}{\mathrm{R}}\right)+\log\frac{1}{\mathrm{T}}+\log \mathrm{C}=0,\tag{4}
\]
where $\mathrm{C}$ is a constant. Finally we have
\[
1-\frac{a}{\mathrm{R}}-\frac{\mathrm{C}}{\mathrm{T}}=0.
\]

\emph{There is thus a linear relation between $\dfrac{1}{\mathrm{R}}$ and $\dfrac{1}{\mathrm{T}}$, that is, between the curvature and the torsion.} Conversely, if this relation holds, we can lay off a length $a$ on each principal normal and so get a curve with the same principal normals as the given curve. Indeed, we can then find values of $\lambda$ and $\mu$ satisfying the three equations
\[
\mathrm{L}=0,\qquad \mathrm{M}=0,\qquad \mathrm{N}=0,
\]
and consequently $d\alpha_1$, $d\beta_1$, $d\gamma_1$ are proportional to $\alpha'$, $\beta'$, $\gamma'$, which shows that the two curves have the same principal normals.

The value of $\lambda$ is completely determined by the condition
\[
\alpha_1^2+\beta_1^2+\gamma_1^2=1.
\]

Equations (3) then give
\[
\lambda=\frac{1}{\sqrt{\left(1-\dfrac{a}{\mathrm{R}}\right)^2+\dfrac{a^2}{\mathrm{T}^2}}}=\frac{\mathrm{T}}{\sqrt{\mathrm{C}^2+a^2}}.
\]

Let us find the angle $\mathrm{V}$ between the tangents to the two curves $\mathrm{C}$ and $\mathrm{C}_1$. Its cosine will be given by the formula
\[
\cos \mathrm{V}=\alpha\alpha_1+\beta\beta_1+\gamma\gamma_1=\lambda\left(1-\frac{a}{\mathrm{R}}\right)=\frac{\mathrm{C}}{\sqrt{\mathrm{C}^2+a^2}}.
\]

\emph{The angle $\mathrm{V}$ is therefore constant.} We can also say that the osculating planes of the two curves at corresponding points make a constant angle.

In the general calculation above we assumed that neither $a=\mathrm{R}$ nor $\dfrac{1}{\mathrm{T}}=0$ held throughout. The second case, which gives a
\Folio{371}%
plane curve, is of no interest. The first is quite another matter. Curves whose radius of curvature is constant answer the question we set ourselves. This is clear from the preceding calculation, since the three equations in $\lambda$ and $\mu$ reduce to two. We considered these curves (\S~7). They fall under the general case for $\mathrm{C}=0$. The angle $\mathrm{V}$ is then equal to $\dfrac{\pi}{2}$.

\Unit{13.III}
\begin{headc}\textbf{III. --- Evolutes of space curves. --- Helices.}\par\textbf{Spherical curves.}\end{headc}

\Para{9.} To extend the theory of evolutes to space curves, let us see whether we can group the normals of a space curve in such a way that they are all tangent to the same curve.

Let $\mathrm{M}$ be any point of a curve $\mathrm{C}$. We denote the principal normal by $\mathrm{MN}$, and a normal that generates a developable surface by $\mathrm{M}\mathrm{N}'$. Let $\mathrm{I}$ be the point where this last line touches its envelope. Let $a$ and $b$ denote the coordinates of the point $\mathrm{I}$ in the normal plane, referred to the principal normal and the binormal. The coordinates of $\mathrm{M}$ being $x$, $y$, $z$, and those of $\mathrm{I}$ being $x_1$, $y_1$, $z_1$, we shall have
\[
\begin{aligned}
x_1&=x+a\alpha'+b\alpha'',\\
y_1&=y+a\beta'+b\beta'',\\
z_1&=z+a\gamma'+b\gamma''.
\end{aligned}
\]

Write down the condition that $dx_1$, $dy_1$, $dz_1$ be proportional to the differences $x_1-x$, $y_1-y$, $z_1-z$. This will express the fact that the curve traced out by the point $\mathrm{I}$ is tangent to $\mathrm{MI}$. We find
\[
\alpha\,ds+\alpha'\,da+\alpha''\,db+a\left(-\frac{\alpha}{\mathrm{R}}-\frac{\alpha''}{\mathrm{T}}\right)ds+b\alpha'\frac{ds}{\mathrm{T}}=\lambda(a\alpha'+b\alpha'')
\]
or, on collecting terms,
\[
\alpha\,ds\left(1-\frac{a}{\mathrm{R}}\right)+\alpha'\left(da+\frac{b\,ds}{\mathrm{T}}-a\lambda\right)+\alpha''\left(db-\frac{a\,ds}{\mathrm{T}}-b\lambda\right)=0
\]
and two analogous equations on replacing the $\alpha$'s by the $\beta$'s and the $\gamma$'s. From these three equations it necessarily follows that the
\Folio{372}%
coefficients of $\alpha$, $\alpha'$, $\alpha''$ vanish. Thus
\[
\left\{\begin{aligned}
1-\frac{a}{\mathrm{R}}&=0,\\
da+\frac{b\,ds}{\mathrm{T}}-a\lambda&=0,\\
db-\frac{a\,ds}{\mathrm{T}}-b\lambda&=0.
\end{aligned}\right.\tag{5}
\]

The first equation $a=\mathrm{R}$ shows that \emph{the point $\mathrm{I}$ lies on the polar line.} Eliminating $\lambda$ between the last two equations, we have
\[
b\,da-a\,db+(a^2+b^2)\frac{ds}{\mathrm{T}}=0,
\]
which we can write
\[
\frac{a\,db-b\,da}{a^2+b^2}=\frac{ds}{\mathrm{T}}.
\]

Let
\[
\int\frac{ds}{\mathrm{T}}=\tau,
\]
where $\tau$ is a function of the parameter on which the position of the point $\mathrm{M}$ on the curve depends. On integrating, the preceding equation gives
\[
b=a\tang(\tau+\mathrm{C}),
\]
where $\mathrm{C}$ is an arbitrary constant. Thus, taking
\[
x_1=x+\mathrm{R}\alpha'+\mathrm{R}\alpha''\tang(\tau+\mathrm{C})
\]
and the two analogous equations, we get \emph{an evolute of the space curve}, that is, a curve whose tangents are normals to the space curve. There are infinitely many evolutes, since an arbitrary constant $\mathrm{C}$ enters into the formula. All these evolutes lie on the polar surface.

It is easy to see that an arc of an evolute can be expressed, as in the case of plane curves, as the difference of two straight line segments. Indeed,
\[
ds_1^2=dx_1^2+dy_1^2+dz_1^2=\lambda^2[(a\alpha'+b\alpha'')^2+\ldots]=\lambda^2(a^2+b^2).
\]

To calculate $\lambda$, let us eliminate $\dfrac{ds}{\mathrm{T}}$ between the two equations (5). We
\Folio{373}%
find
\[
a\,da+b\,db=\lambda(a^2+b^2),
\]
and therefore
\[
ds_1^2=\frac{(a\,da+b\,db)^2}{a^2+b^2},
\]
or again
\[
ds_1=\frac{a\,da+b\,db}{\sqrt{a^2+b^2}}=d\left(\sqrt{a^2+b^2}\right).
\]

But $\mathrm{MI}=\sqrt{a^2+b^2}$. Thus if $\mathrm{MI}$ keeps changing in the same direction as we pass from $\mathrm{I}$ to $\mathrm{I}'$, the arc $\mathrm{I}\mathrm{I}'$ of the evolute will be equal to the difference $\mathrm{M}'\mathrm{I}'-\mathrm{MI}$. \emph{This is the same theorem as for plane curves.}

\Para{10.} Can the principal normals of a space curve form a developable surface? This would require
\[
b=0,
\]
that is,
\[
\tau+\mathrm{C}=0,
\]
and hence
\[
\frac{1}{\mathrm{T}}=0,\qquad \text{since}\qquad d\tau=\frac{ds}{\mathrm{T}}.
\]

Since the torsion of the curve would vanish everywhere, the curve would be plane.

We can, in fact, establish this result at once without calculation. Indeed, if $\mathrm{MN}$ were a generator of a developable surface, the tangent plane to this surface at $\mathrm{M}$ would be the plane $\mathrm{MNT}$, where $\mathrm{MT}$ is the tangent. The developable would therefore be the envelope of the osculating plane of the curve at $\mathrm{M}$. The characteristic of the osculating plane would then be the principal normal, an inadmissible result, since we have seen that this characteristic is the tangent $\mathrm{MT}$.

A plane curve, like any curve, has infinitely many evolutes. For a plane curve, since $\tau$ reduces to a constant, the angle between the principal normal $\mathrm{MN}$ and the normal $\mathrm{M}\mathrm{N}'$ generating a developable will be constant. The evolutes of a plane curve will therefore be curves whose tangents make a constant angle with the plane of the curve or, again, curves whose tangents make a constant angle with a
\Folio{374}%
fixed direction. We call curves with this property \emph{helices}. We shall study them in some detail.

\Para{11.} Take, then, a curve $\mathrm{C}$ whose tangent makes a constant angle with a fixed direction, which we shall take as the $z$-axis. Let $\gamma$ represent the cosine of this angle. We have
\[
\frac{dz}{ds}=\gamma,
\]
and therefore
\[
z=\gamma s,
\]
assuming, as we may, that $z=0$ for $s=0$.

Expressing the coordinates $x$, $y$, $z$ in terms of the arc $s$, we shall have
\[
\begin{aligned}
x&=f(s),\\
y&=\varphi(s),\\
z&=\gamma s,
\end{aligned}
\]
and since
\[
dx^2+dy^2+dz^2=ds^2,
\]
we shall have
\[
f'^2(s)+\varphi'^2(s)=1-\gamma^2.
\]

Consider the cylinder parallel to $\mathrm{O}z$ and passing through the curve $\mathrm{C}$. Let $\mathrm{C}_1$ be its right section. The arc $s_1$ of this right section will be given by the formula
\[
ds_1^2=dx^2+dy^2=[f'^2(s)+\varphi'^2(s)]\,ds^2=(1-\gamma^2)\,ds^2;
\]
so that, measuring $s_1$ from the point where the helix meets the $xy$-plane,
\[
s_1=s\sqrt{1-\gamma^2}.
\]

The direction cosines of the principal normal to a curve are proportional to
\[
\frac{d^2x}{ds^2},\qquad \frac{d^2y}{ds^2},\qquad \frac{d^2z}{ds^2}.
\]

But here $\dfrac{d^2z}{ds^2}=0$. The principal normal will be parallel to the $xy$-plane and hence \emph{normal to the cylinder projecting the curve onto this plane}.

Let $\mathrm{M}$ be a point of $\mathrm{C}$ and $\mathrm{M}_1$ its projection on $\mathrm{C}_1$. Let us calculate the
\Folio{375}%
radius of curvature $\mathrm{R}$ of $\mathrm{C}$ at $\mathrm{M}$ and the radius of curvature $\mathrm{R}_1$ of $\mathrm{C}_1$ at $\mathrm{M}_1$,
\[
\frac{1}{\mathrm{R}^2}=\left(\frac{d^2x}{ds^2}\right)^2+\left(\frac{d^2y}{ds^2}\right)^2,
\]
and
\[
\frac{1}{\mathrm{R}_1^2}=\left(\frac{d^2x}{ds_1^2}\right)^2+\left(\frac{d^2y}{ds_1^2}\right)^2.
\]

Since $s_1=s\sqrt{1-\gamma^2}$, we have
\[
\frac{d^2x}{ds_1^2}=\frac{1}{1-\gamma^2}\frac{d^2x}{ds^2},\qquad
\frac{d^2y}{ds_1^2}=\frac{1}{1-\gamma^2}\frac{d^2y}{ds^2},
\]
and therefore
\[
\frac{1}{\mathrm{R}_1^2}=\frac{1}{(1-\gamma^2)^2}\frac{1}{\mathrm{R}^2},
\]
or
\[
\mathrm{R}=\frac{\mathrm{R}_1}{1-\gamma^2}.
\]

The two radii of curvature are in a constant ratio.

In particular, if the helix is circular, that is, if the right section $\mathrm{C}_1$ is a circle, its radius of curvature will be constant.

\Para{12.} Consider the binormal at any point $\mathrm{M}$ of the helix. It lies in the tangent plane to the cylinder at $\mathrm{M}$, and in this plane it is perpendicular to the tangent $\mathrm{MT}$.

It therefore makes a constant angle with the $z$-axis, and the cosine of this angle is $\sqrt{1-\gamma^2}$. Now one of the Frenet formulas reads
\[
\frac{d\gamma'}{ds}=-\frac{\gamma}{\mathrm{R}}-\frac{\gamma''}{\mathrm{T}},
\]
and since $\gamma'=0$, we have
\[
\frac{\mathrm{R}}{\mathrm{T}}=-\frac{\gamma}{\gamma''}=-\frac{\gamma}{\sqrt{1-\gamma^2}}=\text{const.}
\]

\emph{In a helix the ratio of the radius of curvature to the radius of torsion is constant.}

Mr.~Bertrand showed that, conversely, every curve for which $\dfrac{\mathrm{R}}{\mathrm{T}}$ is constant is a helix. The Frenet formulas will
\Folio{376}%
lead us at once to this theorem. From the relations
\[
\frac{d\alpha}{ds}=\frac{\alpha'}{\mathrm{R}},\qquad \frac{d\alpha''}{ds}=\frac{\alpha'}{\mathrm{T}},
\]
we deduce
\[
\frac{d\alpha''}{d\alpha}=\frac{d\beta''}{d\beta}=\frac{d\gamma''}{d\gamma}=\frac{\mathrm{R}}{\mathrm{T}}=k,
\]
where $k$ is, by hypothesis, a constant.

Thus
\[
\begin{aligned}
\alpha''&=k\alpha+\mathrm{C},\\
\beta''&=k\beta+\mathrm{C}',\\
\gamma''&=k\gamma+\mathrm{C}'',
\end{aligned}
\]
where $\mathrm{C}$, $\mathrm{C}'$ and $\mathrm{C}''$ are three constants. They cannot all vanish at once, for the preceding equations give
\[
\mathrm{C}\alpha''+\mathrm{C}'\beta''+\mathrm{C}''\gamma''=1.
\]

Multiply the three equations by $d\alpha$, $d\beta$, $d\gamma$ and add. We find
\[
\mathrm{C}\,d\alpha+\mathrm{C}'\,d\beta+\mathrm{C}''\,d\gamma=0,
\]
and finally
\[
\mathrm{C}\alpha+\mathrm{C}'\beta+\mathrm{C}''\gamma=\text{const.}
\]

This shows that the tangent to the curve makes a constant angle with the direction whose direction cosines are
\[
\frac{\mathrm{C}}{\sqrt{\mathrm{C}^2+\mathrm{C}'^2+\mathrm{C}''^2}},\qquad
\frac{\mathrm{C}'}{\sqrt{\mathrm{C}^2+\mathrm{C}'^2+\mathrm{C}''^2}},\qquad
\frac{\mathrm{C}''}{\sqrt{\mathrm{C}^2+\mathrm{C}'^2+\mathrm{C}''^2}}.
\]

\emph{The curve is therefore a helix}\footnote{The last part of the preceding argument depends essentially on the curve being \emph{real}. Only in this case can we be sure that the sum
\[
\mathrm{C}^2+\mathrm{C}'^2+\mathrm{C}''^2
\]
differs from zero. Consider, for example, curves whose radius of curvature and radius of torsion are constant. If $\mathrm{C}^2+\mathrm{C}'^2+\mathrm{C}''^2\ne0$, the curve will be a circular helix. But let us now suppose that $\mathrm{C}^2+\mathrm{C}'^2+\mathrm{C}''^2=0$. The equality
\[
(\alpha''-k\alpha)^2+(\beta''-k\beta)^2+(\gamma''-k\gamma)^2=0
\]
gives
\[
1+k^2=0.
\]
Thus $k=\pm i$, $(i=\sqrt{-1})$. Take, for instance, $k=i$. We must have $\dfrac{\mathrm{R}}{\mathrm{T}}=i$. In the formula
\[
\frac{d\alpha'}{ds}=-\frac{\alpha}{\mathrm{R}}-\frac{\alpha''}{\mathrm{T}},
\]
replace $\alpha''$ by its value $i\alpha+\mathrm{C}$ and $\alpha'$ by $\mathrm{R}\dfrac{d\alpha}{ds}$. We find
\[
\mathrm{R}\frac{d^2\alpha}{ds^2}=-\frac{\mathrm{C}}{\mathrm{T}};
\]
$\alpha$ will therefore be a polynomial of the second degree in $s$, and consequently $x$ will be a polynomial of the third degree in $s$. The same holds for $y$ and $z$, and we should thus get \emph{an imaginary twisted cubic} for which the radius of curvature and the radius of torsion are constant, their ratio being equal to $i$. Mr.~Lyon pointed out the existence of this imaginary twisted cubic, with constant curvature and torsion, in his thesis \emph{Sur les courbes à torsion constante}, 1890.}.

\Para{13.} We shall close this chapter by considering curves drawn on a sphere. In studying these curves we can introduce an important notion which, moreover, can be extended
\Folio{377}%
to any surface. On the spherical curve $\mathrm{C}$ take two points $\mathrm{M}$ and $\mathrm{M}'$ and draw the arcs of great circles tangent to the curve at these points. Let $\varepsilon$ be the angle between these two arcs of great circles, an angle near zero if $\mathrm{M}'$ is near $\mathrm{M}$. The limit of the ratio
\[
\frac{\varepsilon}{\Delta s}\qquad(\Delta s=\operatorname{arc} \mathrm{M}\mathrm{M}'),
\]
as $\mathrm{M}'$ approaches $\mathrm{M}$ is called the \emph{geodesic curvature}. If we put
\[
\frac{1}{\mathrm{G}}=\lim\frac{\varepsilon}{\Delta s},
\]
$\mathrm{G}$ will be called the \emph{radius of geodesic curvature} of the curve at the point $\mathrm{M}$.

Let us therefore calculate $\lim\dfrac{\varepsilon}{\Delta s}$. Clearly $\varepsilon$ represents the angle between the normals to the planes of the two great circles.

Thus if $\alpha_1$, $\beta_1$, $\gamma_1$ denote the direction cosines of the normal to the plane of the great circle tangent at $\mathrm{M}$ to the curve $\mathrm{C}$, we
\Folio{378}%
shall have, reasoning as we did in calculating the radius of curvature,
\[
\frac{1}{\mathrm{G}^2}=\frac{(d\alpha_1)^2+(d\beta_1)^2+(d\gamma_1)^2}{ds^2}.
\]

Now we clearly have
\[
\alpha_1=\frac{\gamma y-\beta z}{a},\qquad
\beta_1=\frac{\alpha z-\gamma x}{a},\qquad
\gamma_1=\frac{\beta x-\alpha y}{a},
\]
if we recall that $x^2+y^2+z^2=a^2$.

We then find
\[
\begin{aligned}
\frac{1}{\mathrm{G}^2}&=\frac{(y\,d\gamma-z\,d\beta)^2+(z\,d\alpha-x\,d\gamma)^2+(x\,d\beta-y\,d\alpha)^2}{a^2\,ds^2}\\
&=\frac{(x^2+y^2+z^2)(d\alpha^2+d\beta^2+d\gamma^2)-(x\,d\alpha+y\,d\beta+z\,d\gamma)^2}{a^2\,ds^2}
\end{aligned}
\]
or
\[
\frac{1}{\mathrm{G}^2}=\frac{1}{\mathrm{R}^2}-\frac{(\alpha'x+\beta'y+\gamma'z)^2}{a^2\mathrm{R}^2},
\]
where $\mathrm{R}$ is the radius of curvature of $\mathrm{C}$ at $\mathrm{M}$. Now consider the polar line $\mathrm{D}$ (\emph{Fig.}~18) corresponding to the point $\mathrm{M}$. It
\[
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
\node[font=\small] at (0,4.67) {Fig.~18.};
\coordinate (O) at (0,0);
\coordinate (D) at (-2.02,3.88);
\coordinate (M) at (0.94,3.30);
\coordinate (N) at (-2.19,0.26);
\coordinate (I) at (-0.826,1.587);
\draw[line width=0.43pt] (D)--(O)--(M);
\draw[line width=0.43pt] (N)--(M);
\draw[line width=0.55pt] (-0.52,4.24) .. controls (-0.04,4.04) and (0.52,3.71) .. (M)
  .. controls (1.63,2.64) and (2.00,1.75) .. (2.05,0.76);
\draw[line width=0.35pt] (74.1:0.66) arc[start angle=74.1,end angle=117.5,radius=0.66];
\draw[fill=white,line width=0.35pt] (M) circle (0.038);
\draw[fill=white,line width=0.35pt] (I) circle (0.028);
\fill (O) circle (0.035);
\node[above right,inner sep=1pt] at (M) {$\mathrm{M}$};
\node[right,inner sep=2pt] at (I) {$\mathrm{I}$};
\node[right,inner sep=1pt] at (D) {$\mathrm{D}$};
\node[above left,inner sep=1pt] at (N) {$\mathrm{N}$};
\node[below right,inner sep=1pt] at (O) {$\mathrm{O}$};
\node at (-0.055,0.865) {$\mathrm{V}$};
\node at (1.70,1.04) {$(\mathrm{C})$};
\end{tikzpicture}
\]
clearly passes through the center of the sphere. Let $\mathrm{MN}$, on the other hand, be the principal normal meeting the polar line at $\mathrm{I}$, the center of curvature. Finally, let $\mathrm{V}$ be the angle $\mathrm{DOM}$. We shall have
\[
\frac{\alpha'x+\beta'y+\gamma'z}{a}=\sin \mathrm{V}
\]
and hence
\[
\frac{1}{\mathrm{G}^2}=\frac{1}{a^2\tang^2 \mathrm{V}}.
\]

\Folio{379}%
This is the formula we set out to find for the geodesic curvature. We can also deduce from it
\[
\mathrm{G}=a\tang \mathrm{V}=\frac{a\mathrm{R}}{\sqrt{a^2-\mathrm{R}^2}},
\]
a simple formula connecting the radius of geodesic curvature with the radius of curvature of the curve.

\Para{14.} As an application, let us find the curves on the sphere whose radius of geodesic curvature is constant. By the preceding formula, this amounts to finding the curves on the sphere whose curvature is constant. Now we have seen that in general the square of the radius of the osculating sphere is given by the expression
\[
\mathrm{R}^2+\mathrm{T}^2\left(\frac{d\mathrm{R}}{ds}\right)^2.
\]

Since the osculating sphere of a curve drawn on a sphere is manifestly that sphere itself, we shall have, for every curve on our sphere,
\[
a^2=\mathrm{R}^2+\mathrm{T}^2\left(\frac{d\mathrm{R}}{ds}\right)^2.
\]

Suppose the curve is not a plane curve. Then $\mathrm{T}$ will not be infinite everywhere, and since $\dfrac{d\mathrm{R}}{ds}$ vanishes, we shall have
\[
a^2=\mathrm{R}^2.
\]

Now $\mathrm{MI}=\mathrm{R}$. All the principal normals of the curve must therefore pass through the center. Since these normals form a developable surface, the curve must be plane, which contradicts our hypothesis. Thus the curves we seek are plane curves. They are necessarily circles on the sphere.

\clearpage
\Unit{c14}
\Folio{380}%
\ChapHead{CHAPTER XIV.}{CURVES DRAWN ON A SURFACE.}

\Unit{14.I}
\begin{headc}
\textbf{I. --- Curvature of curves drawn on a surface.\\
Theorem of Euler and Meusnier.}
\end{headc}

\Para{1.} We are going to study the curvature of curves drawn on an arbitrary surface. Let
\[
z=f(x,y)
\]
be the equation of this surface. For all the values of $x$ and $y$ that we consider, we shall assume that the function has well-defined, continuous first and second partial derivatives. We have already put
\[
p=\frac{\partial z}{\partial x},\qquad q=\frac{\partial z}{\partial y},\qquad
r=\frac{\partial^2 z}{\partial x^2},\qquad s=\frac{\partial^2 z}{\partial x\,\partial y},\qquad t=\frac{\partial^2 z}{\partial y^2}.
\]

Draw the normal at the point $\mathrm{M}(x,y,z)$ of the surface. We shall fix a definite direction $\mathrm{M}\nu$ on this geometric line by taking the direction that makes an acute angle with the axis $\mathrm{O}z$. The cosines of the angles this direction makes with the axes will be
\[
\frac{-p}{\sqrt{1+p^2+q^2}},\qquad
\frac{-q}{\sqrt{1+p^2+q^2}},\qquad
\frac{+1}{\sqrt{1+p^2+q^2}},
\]
where we take the positive square root.

With this understood, consider a curve $\mathrm{C}$ on the surface. As before, let $\alpha$, $\beta$, $\gamma$ denote the direction cosines of the tangent to this curve. We have
\[
p\alpha+q\beta-\gamma=0,
\]
\Folio{381}%
and hence, on differentiating for a displacement along the curve,
\[
p\,d\alpha+q\,d\beta-d\gamma+\alpha\,dp+\beta\,dq=0,
\]
a relation which, if we use Frenet's first formulas and replace $dp$ and $dq$ by $r\,dx+s\,dy$ and $s\,dx+t\,dy$, becomes
\[
\frac{p\alpha'+q\beta'-\gamma'}{\mathrm{R}}+r\alpha^2+2s\alpha\beta+t\beta^2=0.
\]

Now if $\theta$ denotes the angle that the principal normal $\mathrm{MN}$ to the curve makes with the direction $\mathrm{M}\nu$ of the normal to the surface, we shall have
\[
\cos\theta=\frac{\gamma'-p\alpha'-q\beta'}{\sqrt{1+p^2+q^2}},
\]
and \emph{we then have the fundamental formula}
\[
\frac{\cos\theta}{\mathrm{R}}=\frac{r\alpha^2+2s\alpha\beta+t\beta^2}{\sqrt{1+p^2+q^2}}.
\]

\Para{2.} The preceding relation gives us all we need to know about the curvature of curves drawn on a surface. We can immediately deduce Meusnier's theorem from it, which reduces the problem of finding the curvature of arbitrary curves through a point of a surface to the same problem for the normal sections through this point.

Indeed, let $\mathrm{MC}$ and $\mathrm{MC}'$ be two curves drawn on the surface with the same tangent at $\mathrm{M}$. We shall have
\[
\frac{\cos\theta}{\mathrm{R}}=\frac{\cos\theta'}{\mathrm{R}'},
\]
where $\mathrm{R}'$ and $\theta'$ have the same meanings for the second curve as $\mathrm{R}$ and $\theta$ for the first.

Suppose further that the two curves have the same osculating plane. Their principal normals will coincide, and we shall have
\[
\text{either}\quad\theta=\theta',\qquad\text{or}\quad\theta=\theta'+\pi;
\]
but the second case is impossible, since $\mathrm{R}$ and $\mathrm{R}'$ are positive. We have, then, $\theta=\theta'$ and consequently $\mathrm{R}=\mathrm{R}'$.

Thus any curve has at $\mathrm{M}$ the same radius of curvature as the plane section cut out of the surface by its osculating plane.

\Folio{382}%
It will therefore be enough to consider the plane sections through $\mathrm{M}$. Let us first compare the plane sections with the same tangent $\mathrm{MT}$. In particular, take the plane section through $\mathrm{MT}$ and the normal $\mathrm{M}\nu$, a section we shall call the \emph{normal section}. For this section the only possibilities are
\[
\theta'=0\qquad\text{or}\qquad\theta'=\pi.
\]

We shall have $\theta'=0$ if the center of curvature of the normal section lies on $\mathrm{M}\nu$, and $\theta'=\pi$ if it lies on the extension of $\mathrm{M}\nu$. Now by a suitable choice of the positive direction of the axis $\mathrm{O}z$, we can always suppose that we are in the first case. We then have
\[
\frac{\cos\theta}{\mathrm{R}}=\frac{1}{\mathrm{R}'}.
\]

This formula expresses Meusnier's theorem. It shows that \emph{the center of curvature $\mathrm{O}$ of the oblique section is the projection onto the plane of this section of the center of curvature $\mathrm{O}'$ of the normal section with the same tangent.}

\Para{3.} Thus at last we have only to study how the radius of curvature of a normal section varies as its plane turns about $\mathrm{M}\nu$. Euler studied this question.

Let us return to the fundamental formula of \S~1. Since we are dealing with a normal section, we must put $\theta=0$ or $\theta=\pi$ in it. So that we need consider only one case, we shall adopt a convention for $\mathrm{R}$. Up to now $\mathrm{R}$ has always denoted an essentially positive quantity. From now on $\mathrm{R}$ \emph{will be a signed quantity}. For a normal section, $\mathrm{R}$ will be positive when the angle $\theta$ corresponding to this section is zero and negative when the angle $\theta$ is equal to $\pi$. In other words, $\mathrm{R}$ will be positive if the direction from $\mathrm{M}$ to the center of curvature of the section agrees with $\mathrm{M}\nu$. It will be negative if this direction agrees with the extension of $\mathrm{M}\nu$. With this convention we shall get the value of $\mathrm{R}$ by putting $\theta=0$ in the fundamental formula in every case. For normal sections this gives us, then,
\[
\frac{1}{\mathrm{R}}=\frac{r\alpha^2+2s\alpha\beta+t\beta^2}{\sqrt{1+p^2+q^2}}.
\]

\Folio{383}%
To study how $\dfrac{1}{\mathrm{R}}$ varies, take the point $\mathrm{M}$ as origin and the direction $\mathrm{M}\nu$ as the $z$-axis. The tangent plane at $\mathrm{M}$ will then be the $xy$-plane. We have $p=q=0$, and the formula becomes
\[
\frac{1}{\mathrm{R}}=r\alpha^2+2s\alpha\beta+t\beta^2.
\]

Now let $\omega$ be the angle the tangent $\mathrm{MT}$ makes with the axis $\mathrm{M}x$. We find
\[
\frac{1}{\mathrm{R}}=r\cos^2\omega+2s\cos\omega\sin\omega+t\sin^2\omega.
\]
Thus we have only to examine a quadratic form in $\cos\omega$ and $\sin\omega$.

The maxima and minima of $\dfrac{1}{\mathrm{R}}$ occur for the values of $\omega$ that make its derivative vanish, that is, as a simple calculation shows, for the roots of the equation
\[
\operatorname{tang}2\omega=\frac{2s}{r-t}.
\]

This equation gives two perpendicular directions for $\omega$. If we take these two directions as the $x$- and $y$-axes, the value of $s$ for these new axes must be zero, since the equation will have the roots $\omega=0,\dfrac{\pi}{2}$, and we shall have
\[
\frac{1}{\mathrm{R}}=r_1\cos^2\omega+t_1\sin^2\omega.
\]
If we denote by $\mathrm{R}_1$ the radius of curvature corresponding to the section $\omega=0$ and by $\mathrm{R}_2$ the radius of curvature of the section $\omega=\dfrac{\pi}{2}$, we have $\dfrac{1}{\mathrm{R}_1}=r_1$ and likewise $\dfrac{1}{\mathrm{R}_2}=t_1$. We thus have Euler's relation
\[
\frac{1}{\mathrm{R}}=\frac{\cos^2\omega}{\mathrm{R}_1}+\frac{\sin^2\omega}{\mathrm{R}_2}.
\]

The two normal sections we have just singled out are called the \emph{principal normal sections}. They are the sections corresponding to the maximum and minimum radii of curvature. $\mathrm{R}_1$ and $\mathrm{R}_2$ are the \emph{principal radii of curvature} of the surface at $\mathrm{M}$.

\Folio{384}%
\Para{4.} To study the shape of the surface near $\mathrm{M}$, we must distinguish two cases. Suppose first that $\mathrm{R}_1$ and $\mathrm{R}_2$ have the same sign. The sign of $\mathrm{R}$ never changes. Near $\mathrm{M}$ the surface then lies on one side of its tangent plane. The centers of curvature of the normal sections lie between the two centers of curvature $\mathrm{O}_1$ and $\mathrm{O}_2$ of the principal sections.

It is quite otherwise if $\mathrm{R}_1$ and $\mathrm{R}_2$ have opposite signs. The sign of $\mathrm{R}$ changes. The two values of $\omega$ corresponding to
\[
\operatorname{tang}\omega=\pm\sqrt{-\frac{\mathrm{R}_2}{\mathrm{R}_1}},
\]
give $\dfrac{1}{\mathrm{R}}=0$, and the two normal sections corresponding to these tangents have an inflection at $\mathrm{M}$. Near $\mathrm{M}$ the surface does not lie entirely on one side of its tangent plane. We then say that it \emph{has opposite curvatures at the point $\mathrm{M}$}. A hyperboloid of one sheet gives us an example of such a surface at any one of its points.

There is an intermediate case in which one of the quantities $\dfrac{1}{\mathrm{R}_1}$, $\dfrac{1}{\mathrm{R}_2}$ would be zero. We should have, for example,
\[
\frac{1}{\mathrm{R}}=\frac{\sin^2\omega}{\mathrm{R}_2};
\]
$\mathrm{R}$ would keep the same sign, vanishing\Slp{p384a} only for $\omega=0$.

Let us also mention the special case in which $\mathrm{R}_1=\mathrm{R}_2$. We shall have
\[
\frac{1}{\mathrm{R}}=\frac{1}{\mathrm{R}_1}.
\]
All the normal sections then have the same curvature. The point is called an \emph{umbilic} of the surface. At such a point the principal sections are indeterminate.

If we return, without making any special choice of the $x$- and $y$-axes, to the formula
\[
\frac{1}{\mathrm{R}}=r\alpha^2+2s\alpha\beta+t\beta^2,
\]
the two broad distinctions we have drawn correspond to $s^2-rt<0$ and $s^2-rt>0$. In the latter case the directions of the tangents for which the corresponding normal section
\Folio{385}%
has an inflection are given by the equation
\[
rx^2+2sxy+ty^2=0.
\]

The tangents to the normal sections for which $\dfrac{1}{\mathrm{R}}=0$ are called the \emph{principal tangents} to the surface at $\mathrm{M}$. We must take care, as we see, to distinguish the principal tangents from the tangents to the principal normal sections.

There is another way to define the principal tangents. Consider, in fact, the expansion of $z$ in powers of $x$ and $y$ by Taylor's formula. We shall have
\[
z=\frac{1}{1.2}(rx^2+2sxy+ty^2)+\ldots,
\]
where the terms we have left out are of degree higher than \emph{two}. Cut the surface by the plane $z=0$. The equation of the section will be
\[
0=rx^2+2sxy+ty^2+\ldots,
\]
which shows that it has a double point at $\mathrm{M}$, and the tangents at this double point are the principal tangents. Thus the principal tangents to a surface at a point $\mathrm{M}$ are the tangents at that point to the plane section cut out of the surface by the tangent plane at $\mathrm{M}$.

Take, for example, a point on a hyperboloid of one sheet. The two principal tangents at this point are the two straight generators through it.

\Para{5.} Let us return to the general formula
\[
\frac{\sqrt{1+p^2+q^2}}{\mathrm{R}}=r\alpha^2+2s\alpha\beta+t\beta^2,
\]
with any choice of coordinate axes, provided, of course, that they are rectangular. Let us find the quadratic equation in $\dfrac{\alpha}{\beta}$ that determines the traces of the principal sections on the tangent plane. We know that they correspond to the maximum and minimum of $\dfrac{1}{\mathrm{R}}$ or, equally well, of $\dfrac{\sqrt{1+p^2+q^2}}{\mathrm{R}}$.

\Folio{386}%
We must set the differential of this expression equal to zero. This gives
\[
\tag{1}
r\alpha\,d\alpha+s(\alpha\,d\beta+\beta\,d\alpha)+t\beta\,d\beta=0.
\]
Now $\alpha$ and $\beta$ are connected by the relation
\[
\alpha^2+\beta^2+(p\alpha+q\beta)^2=1\qquad(\text{since }\gamma=p\alpha+q\beta);
\]
on differentiating this last relation, we find
\[
\tag{2}
\alpha\,d\alpha+\beta\,d\beta+(p\alpha+q\beta)(p\,d\alpha+q\,d\beta)=0.
\]

Thus, eliminating $d\alpha$ and $d\beta$ between (1) and (2), we shall have
\[
\alpha^2[s(1+p^2)-pqr]+\alpha\beta[t(1+p^2)-r(1+q^2)]-\beta^2[s(1+q^2)-pqt]=0.
\]
This is the equation that gives the two tangents to the principal normal sections at a point $(x,y,z)$ of the surface.

Let us find, in particular, the equations that characterize an umbilic. At such a point the principal normal sections are indeterminate. The preceding equation must hold identically, which gives
\[
\frac{r}{1+p^2}=\frac{s}{pq}=\frac{t}{1+q^2}.
\]
There are thus two conditions for a point to be an umbilic.

\Para{6.} Let us now find the quadratic equation that gives the two principal radii of curvature. Eliminating $d\alpha$ and $d\beta$ between equations (1) and (2) led us to the equation
\[
\frac{\alpha(1+p^2)+pq\,\beta}{r\alpha+s\beta}=\frac{\beta(1+q^2)+pq\,\alpha}{s\alpha+t\beta},
\]
which I gave above with the denominators cleared. If we multiply both terms of the first ratio by $\alpha$ and both terms of the second by $\beta$, we can also write the common value of these ratios in the form
\[
\frac{\alpha^2(1+p^2)+2pq\,\alpha\beta+\beta^2(1+q^2)}{r\alpha^2+2s\alpha\beta+t\beta^2},
\]
that is, $\dfrac{1}{r\alpha^2+2s\alpha\beta+t\beta^2}$ or $\dfrac{\mathrm{R}}{\sqrt{1+p^2+q^2}}$.

\Folio{387}%
Putting, then,
\[
\rho=\frac{\sqrt{1+p^2+q^2}}{\mathrm{R}},
\]
we shall have
\[
\rho=\frac{r\alpha+s\beta}{\alpha(1+p^2)+pq\,\beta}=\frac{s\alpha+t\beta}{\beta(1+q^2)+pq\,\alpha}.
\]

Eliminating $\dfrac{\alpha}{\beta}$ between these two equations leads to the equation we seek,
\[
\rho^2(1+p^2+q^2)-\rho\,[r(1+q^2)+t(1+p^2)-2pqs]+rt-s^2=0,
\]
which, on replacing $\rho$ by $\dfrac{\sqrt{1+p^2+q^2}}{\mathrm{R}}$, gives the two principal radii of curvature at the point in question.

The roots of this equation in $\rho$ will always be real. If they have the same sign, the surface is convex near the point $(x,y,z)$. Otherwise it has opposite curvatures. The sign of $rt-s^2$ thus tells us the nature of the surface near a point.

We can use the preceding equation to express the condition that a point be an umbilic. We need only write down the condition for the equation to have a double root. At first sight, then, this seems to contradict our earlier result, where we found two equations, whereas here a single equation will express the equality of the two values of $\rho$. The explanation is simple. As you can easily verify, the discriminant of the equation in $\rho$ is a sum of two squares, and since we have assumed the surface real, each of the squares must vanish. This gives the equations we found before.

\Unit{14.II}
\begin{headc}
\textbf{II. --- Lines of curvature. --- General properties and equations.}
\end{headc}

\Para{7.} In studying congruences of straight lines (Chap.~XI, \S~15), we have already defined in passing the lines of curvature of a surface. The normals to a surface form a congruence. Let $\mathrm{M}$ be any point of the surface and $\mathrm{MN}$ the normal at this point. Through $\mathrm{MN}$ pass two developable surfaces whose generators are normals to the surface. These two surfaces intersect at right angles. We concluded that through each point
\Folio{388}%
$\mathrm{M}$ of a surface there pass two curves on the surface such that the normals at the various points of these curves form two developable surfaces. These two curves, called the \emph{lines of curvature of the surface}, are at right angles to each other. To find them we must integrate a differential equation of the first order and second degree.

Let us take up the question directly. The equations of the normal to the surface at the point $(x,y,z)$ are
\[
\begin{aligned}
\mathrm{X}&=-p\mathrm{Z}+x+pz,\\
\mathrm{Y}&=-q\mathrm{Z}+y+qz.
\end{aligned}
\]

This straight line will generate a developable surface if
\[
\frac{d(x+pz)}{dp}=\frac{d(y+qz)}{dq}
\]
or again
\[
\frac{dx+p\,dz}{dp}=\frac{dy+q\,dz}{dq},
\]
and, on replacing $dz$ by $p\,dx+q\,dy$,
\[
\frac{(1+p^2)\,dx+pq\,dy}{r\,dx+s\,dy}=\frac{pq\,dx+(1+q^2)\,dy}{s\,dx+t\,dy}.
\]

This quadratic equation in $\dfrac{dy}{dx}$ is the differential equation of the projections of the lines of curvature onto the $xy$-plane. We deduce a very important theorem from it. In fact, the preceding relation coincides with the equation in $\alpha$ and $\beta$ found above for the tangents to the principal normal sections.

It follows that \emph{at each point the lines of curvature are tangent to the principal normal sections.}

Here is a second fundamental property of lines of curvature. Let $\mathrm{C}$ be a line of curvature of the surface. The normals drawn to the surface through all the points of this line form a developable surface and hence are tangent to a space curve. Let us find the point of contact of one of them with its envelope. The coordinates of this point satisfy the equations of the normal at $\mathrm{M}$, $(x,y,z)$,
\[
\begin{aligned}
\mathrm{X}&=-p\mathrm{Z}+x+pz,\\
\mathrm{Y}&=-q\mathrm{Z}+y+qz
\end{aligned}
\]
\Folio{389}%
and the two equations found by differentiation
\[
\begin{aligned}
-dp\,\mathrm{Z}+dx+p\,dz+z\,dp&=0,\\
-dq\,\mathrm{Z}+dy+q\,dz+z\,dq&=0.
\end{aligned}
\]
By the very definition of $\mathrm{C}$, these four equations are compatible, and we have
\[
\mathrm{Z}-z=\frac{dx+p\,dz}{dp}=\frac{dy+q\,dz}{dq}.
\]

Now $dx$ and $dy$ are proportional to the direction cosines $\alpha$ and $\beta$ of the tangent to one of the principal sections at $\mathrm{M}$. Thus we have
\[
\mathrm{Z}-z=\frac{\alpha(1+p^2)+pq\,\beta}{r\alpha+s\beta}=\frac{pq\,\alpha+(1+q^2)\beta}{s\alpha+t\beta}
\]
and consequently, by combining the ratios as we did above,
\[
\mathrm{Z}-z=\frac{1}{r\alpha^2+2s\alpha\beta+t\beta^2}.
\]
But if $\mathrm{R}$ denotes the principal radius of curvature corresponding to $(\alpha,\beta)$, the right-hand side is equal to $\dfrac{\mathrm{R}}{\sqrt{1+p^2+q^2}}$. We therefore have
\[
\mathrm{Z}=z+\frac{\mathrm{R}}{\sqrt{1+p^2+q^2}},
\]
which shows that the point of contact in question is at the principal center of curvature. To put it another way, \emph{the normal at any point of a surface touches the two sheets of the focal surface of the congruence of normals at the two principal centers of curvature corresponding to that point.}

\Para{8.} The differential equation of the lines of curvature can take various forms. Olinde Rodrigues gave some interesting formulas equivalent to this differential equation. Let $a$, $b$, $c$ denote the direction cosines of the normal at an arbitrary point of a surface, and let $\mathrm{R}$ be the principal radius of curvature corresponding to one of the principal sections. The coordinates of the center of curvature will be
\[
x+\mathrm{R}a,\qquad y+\mathrm{R}b,\qquad z+\mathrm{R}c.
\]

\Folio{390}%
For a displacement along the line of curvature tangent to the principal section, we shall therefore have
\[
\frac{d(x+\mathrm{R}a)}{a}=\frac{d(y+\mathrm{R}b)}{b}=\frac{d(z+\mathrm{R}c)}{c},
\]
which says that the center of curvature traces a curve tangent to the normal to the surface. We can write these equations
\[
\frac{dx+\mathrm{R}\,da}{a}=\frac{dy+\mathrm{R}\,db}{b}=\frac{dz+\mathrm{R}\,dc}{c},
\]
and the common value of these ratios will be \emph{zero}, as we see by multiplying them by $a$, $b$, $c$, respectively. We have, then,
\[
\begin{aligned}
dx+\mathrm{R}\,da&=0,\\
dy+\mathrm{R}\,db&=0,\\
dz+\mathrm{R}\,dc&=0.
\end{aligned}
\]

\emph{These are Rodrigues's formulas.} They reduce to \emph{two}, since if we multiply them by $a$, $b$, $c$, respectively, and add, we get an identity. Since they contain $\mathrm{R}$, they are equivalent to the differential equation of the lines of curvature. What makes them interesting is their symmetry and the fact that at the same time they give us a simple expression for $\mathrm{R}$.

To derive from them the differential equation we found above for the lines of curvature, we need only eliminate $\mathrm{R}$ between the first two. This gives
\[
dx\,db-dy\,da=0.
\]
Now
\[
a=\frac{p}{\sqrt{1+p^2+q^2}},\qquad b=\frac{q}{\sqrt{1+p^2+q^2}};
\]
so, on substituting,
\[
(dp\,dy-dq\,dx)(1+p^2+q^2)+(p\,dy-q\,dx)(p\,dp+q\,dq)=0.
\]

With the equation in this form, we can make an interesting observation at once. The imaginary curve given by the equation
\[
1+p^2+q^2=0
\]
is a line of curvature, since on it we have $p\,dp+q\,dq=0$.

\Folio{391}%
Thus we can always find a line of curvature on a surface without any integration at all. This line of curvature is imaginary, however. We owe this result to Mr.~Darboux\footnote{G.~\textsc{Darboux}, \emph{Recherches sur les surfaces orthogonales} (\emph{Annales de l'École Normale}, 1865).}, who arrived at it in the simplest way by considering the points of the surface at which the tangent plane is parallel to a tangent plane to the asymptotic cone of the sphere. The locus of these points is indeed the curve we found above.

\Para{9.} We can also put the equation of the lines of curvature in the following form, which is very useful in applications. Let $u$, $v$, $w$ now denote merely quantities proportional to the direction cosines of the normal, in place of the direction cosines themselves, and consider a line of curvature.

Let
\[
\begin{aligned}
\mathrm{X}&=x+ul,\\
\mathrm{Y}&=y+vl,\\
\mathrm{Z}&=z+wl
\end{aligned}
\]
be the coordinates of the point where the normal touches its envelope. We shall have
\[
\frac{d(x+ul)}{u}=\frac{d(y+vl)}{v}=\frac{d(z+wl)}{w},
\]
equations which are equivalent to
\[
\frac{dx+l\,du}{u}=\frac{dy+l\,dv}{v}=\frac{dz+l\,dw}{w},
\]
and hence, if we denote the common value of these ratios by $-l'$,
\[
\begin{aligned}
dx+l\,du+ul'&=0,\\
dy+l\,dv+vl'&=0,\\
dz+l\,dw+wl'&=0,
\end{aligned}
\]
and, on eliminating $l$ and $l'$,
\[
\begin{vmatrix}
dx&u&du\\
dy&v&dv\\
dz&w&dw
\end{vmatrix}=0.
\]

\Folio{392}%
This, in its full generality, is \emph{the differential equation of the lines of curvature}. If, for example, the coordinates $x$, $y$, $z$ of any point of the surface are given as functions of two parameters $\alpha$ and $\beta$, we may take for $u$, $v$, $w$ the three functional determinants
\[
\frac{\mathrm{D}(y,z)}{\mathrm{D}(\alpha,\beta)},\qquad
\frac{\mathrm{D}(z,x)}{\mathrm{D}(\alpha,\beta)},\qquad
\frac{\mathrm{D}(x,y)}{\mathrm{D}(\alpha,\beta)};
\]
and on substituting we shall have the differential equation in $\dfrac{d\beta}{d\alpha}$ of the lines of curvature of this surface.

\Para{10.} From what precedes, finding the lines of curvature of a surface comes down to finding the general integral of a differential equation of the first order. For the moment we shall mention only two classes of surfaces whose lines of curvature we can find at once.

On a surface of revolution the lines of curvature are the parallels and the meridians. Indeed, the normals to the surface drawn at the various points of a meridian lie in one plane and so form a developable. On the other hand, the normals at all the points of a parallel form a cone of revolution, which is also a developable surface. We could easily reach the same result by calculation, taking the equation of the surface in the form
\[
z=f(x^2+y^2),
\]
with the $z$-axis as the axis of the surface. We have only to substitute in the equation of the preceding paragraph
\[
u=2x\,f'(x^2+y^2),\qquad v=2y\,f'(x^2+y^2),\qquad w=-1;
\]
the determinant reduces to the equation
\[
(x\,dx+y\,dy)(x\,dy-y\,dx)=0,
\]
which gives the parallels and the meridians.

In the second place, consider a developable surface. The straight generators of this surface form a first system of lines of curvature, for the tangent plane is the same
\Folio{393}%
at all the points of a generator, and so the normals to the surface at all the points of this generator lie in one plane. The second system consists of the orthogonal trajectories of the generators, that is, the involutes of the cuspidal edge.

Let us find the principal radii of curvature at a point $\mathrm{P}$ of a developable surface. One of these radii is clearly infinite, since one of the principal normal sections is a straight line. Draw the generator through the point $\mathrm{P}$ and let $\mathrm{M}$ be the point where it touches the cuspidal edge. Let $(x_1,y_1,z_1)$ denote the coordinates of $\mathrm{P}$ and $a_1$, $b_1$, $c_1$ the direction cosines of the normal at $\mathrm{P}$ to the surface. Finally, let $\mathrm{R}_1$ be the second principal radius of curvature we seek. By Rodrigue's formulas we have
\[
\mathrm{R}_1=-\frac{dx_1}{da_1},
\]
where the differentials refer to a displacement along the second line of curvature. Calling $(x,y,z)$ the coordinates of $\mathrm{M}$ and adopting our usual notation for the cuspidal edge, we have
\[
\begin{aligned}
x_1&=x+l\alpha\qquad(l=\overline{\mathrm{MP}}),\\
a_1&=\alpha''.
\end{aligned}
\]

Now as we move along an orthogonal trajectory of the generators, $dx_1=l\,d\alpha$ since $ds+dl=0$.

Consequently
\[
\mathrm{R}_1=-\frac{l\,d\alpha}{d\alpha''}.
\]

Since Frenet's formulas give $\dfrac{d\alpha}{d\alpha''}=\dfrac{\mathrm{T}}{\mathrm{R}}$, we have finally
\[
\mathrm{R}_1=-l\,\frac{\mathrm{T}}{\mathrm{R}},
\]
where $\mathrm{T}$ and $\mathrm{R}$ denote the radii of torsion and curvature at $\mathrm{M}$ of the cuspidal edge.

\Unit{14.III}
\Folio{394}%
\begin{headc}
\textbf{III. --- Joachimsthal's theorem. --- Dupin's theorem.}
\end{headc}

\Para{11.} We owe Joachimsthal an elegant proposition about two surfaces with a common line of curvature. We are going to show that \emph{if two surfaces have a common line of curvature, they intersect at the same angle at every point of this curve.}

At any point $\mathrm{M}$ of this common curve $\mathrm{L}$, draw the normals $\mathrm{MN}$ and $\mathrm{MN}'$ to the two surfaces $\mathrm{S}$ and $\mathrm{S}'$, and let $\mathrm{M}\nu$ be the principal normal to the curve $\mathrm{L}$. If $\varphi$ and $\varphi'$ denote the angles $\mathrm{M}\nu$ makes with $\mathrm{MN}$ and $\mathrm{MN}'$, we shall have (Chap.~XIII, \S~9)
\[
\begin{aligned}
\varphi&=\tau+\mathrm{C},\\
\varphi'&=\tau+\mathrm{C}'
\end{aligned}
\]
($\mathrm{C}$ and $\mathrm{C}'$ being constants), since the normals $\mathrm{MN}$ and the normals $\mathrm{MN}'$ remain tangent to two evolutes of the curve, an immediate consequence of the fact that $\mathrm{L}$ is a line of curvature of $\mathrm{S}$ and $\mathrm{S}'$.

Thus we have
\[
\varphi'-\varphi=\mathrm{C}'-\mathrm{C}:
\]
the angle $\varphi'-\varphi$ between $\mathrm{MN}$ and $\mathrm{MN}'$ is constant.

To this theorem we can add a converse. \emph{If two surfaces intersect at a constant angle at every point of a curve $\mathrm{L}$ and this curve is a line of curvature of the first surface, it will also be a line of curvature of the second.} Indeed, since the angle $\mathrm{NMN}'$ is constant, we shall have
\[
\varphi'-\varphi=\mathrm{C}''
\]
($\mathrm{C}''$ being a constant). Now since on the surface $\mathrm{S}$ the line $\mathrm{L}$ is a line of curvature, the normal $\mathrm{MN}$ will remain tangent to an evolute of this curve. Hence
\[
\varphi=\tau+\mathrm{C},
\]
and consequently
\[
\varphi'=\tau+\mathrm{C}+\mathrm{C}''=\tau+\mathrm{C}',
\]
where $\mathrm{C}'$ is a constant. That is to say, $\mathrm{MN}'$ remains tangent to a
\Folio{395}%
space curve. The line $\mathrm{L}$ is then a line of curvature of the surface $\mathrm{S}'$.

The application of these theorems to plane and spherical curves is of particular interest.

Every plane curve is a line of curvature of its plane, and every curve drawn on a sphere is a line of curvature of that sphere. Thus, if a plane or a sphere cuts a surface along one of its lines of curvature, the angle of intersection is constant all along this line.

Conversely, if a plane or a sphere cuts a surface at a constant angle all along a line, this line will be a line of curvature of the surface.

\Para{12.} Let us turn now to a celebrated theorem of Dupin's which gave rise to an extensive theory, the theory of orthogonal surfaces. We consider three families of surfaces whose equations each contain an arbitrary parameter,
\[
\begin{aligned}
f(x,y,z)&=\lambda,\\
\varphi(x,y,z)&=\mu,\\
\psi(x,y,z)&=\nu,
\end{aligned}
\]
where $\lambda$, $\mu$, $\nu$ are the three arbitrary constants. Through any point in space passes one surface of each of these families. Suppose that any two surfaces taken from these three families intersect at right angles. We say that these surfaces form a \emph{triply orthogonal system}.

Dupin's theorem reads as follows.

\emph{The surfaces of a triply orthogonal system intersect along their lines of curvature.}

\Para{13.} The proof of this theorem will follow from a few identities which I shall begin by establishing.

Let $\mathrm{P}$ be any point in space, and $\mathrm{PL}$, $\mathrm{PM}$, $\mathrm{PN}$ the three normals to the preceding surfaces through $\mathrm{P}$. Thus $\mathrm{PL}$ is normal to the surface $f=\lambda$, and so on (\emph{fig.}~19). By hypothesis these three straight lines form a trirectangular trihedron. Moreover, each of them will obviously be tangent to the intersection of the two surfaces to which it does not correspond. We shall denote by
\Folio{396}%
$(\lambda)$ the intersection of the surfaces $\varphi=\mu$, $\psi=\nu$. The curve $(\lambda)$ will be tangent to $\mathrm{PL}$, and similarly for the others.

\begin{center}
{\small Fig. 19.}\par\nobreak\vspace{0.15em}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round]
  \coordinate (P) at (0,0);
  \coordinate (L) at (2.09,1.07);
  \coordinate (M) at (-0.76,-2.39);
  \coordinate (N) at (-1.24,2.15);
  \draw[line width=0.48pt] (N)--(P)--(L) (P)--(M);
  \draw[line width=0.40pt] (P) .. controls (0.66,0.34) and (1.38,0.37) .. (2.06,0.13);
  \draw[line width=0.40pt] (P) .. controls (-0.22,-0.69) and (-0.06,-1.47) .. (0.28,-2.10);
  \draw[line width=0.40pt] (P) .. controls (-0.36,0.62) and (-0.49,1.36) .. (-0.47,2.02);
  \node[inner sep=0pt] at (-0.215,-0.05) {$\mathrm{P}$};
  \node[inner sep=1pt,above left] at (L) {$\mathrm{L}$};
  \node[inner sep=1pt,above left] at (M) {$\mathrm{M}$};
  \node[inner sep=1pt,below left] at (N) {$\mathrm{N}$};
  \node[inner sep=1pt,below] at (2.00,0.13) {$(\lambda)$};
  \node[inner sep=1pt,right] at (0.28,-2.10) {$(\mu)$};
  \node[inner sep=1pt,right] at (-0.47,2.02) {$(\nu)$};
\end{tikzpicture}
\end{center}

With this understood, the equations of the triply orthogonal system allow us to express $x$, $y$, $z$ as functions of $\lambda$, $\mu$, $\nu$. If in these expressions we give $\mu$ and $\nu$ the values corresponding to the point $\mathrm{P}$ and let $\lambda$ vary, the point $(x,y,z)$ will trace the curve $(\lambda)$. The identities that express the orthogonality of the system will then be
\[
\tag{3}
\left\{
\begin{aligned}
\sum\frac{\partial x}{\partial\lambda}\frac{\partial x}{\partial\mu}&=0,\\[.4em]
\sum\frac{\partial x}{\partial\mu}\frac{\partial x}{\partial\nu}&=0,\\[.4em]
\sum\frac{\partial x}{\partial\nu}\frac{\partial x}{\partial\lambda}&=0,
\end{aligned}
\right.
\]
where by $\displaystyle\sum\frac{\partial x}{\partial\lambda}\frac{\partial x}{\partial\mu}$ we mean the sum
\[
\frac{\partial x}{\partial\lambda}\frac{\partial x}{\partial\mu}
+\frac{\partial y}{\partial\lambda}\frac{\partial y}{\partial\mu}
+\frac{\partial z}{\partial\lambda}\frac{\partial z}{\partial\mu}.
\]

These three identities say that the tangents to the curves $(\lambda)$, $(\mu)$, $(\nu)$ are mutually perpendicular.

Differentiating identities (3) with respect to $\nu$, $\lambda$ and $\mu$, respectively, we have
\[
\begin{aligned}
\sum\frac{\partial x}{\partial\lambda}\frac{\partial^2 x}{\partial\mu\,\partial\nu}
+\sum\frac{\partial x}{\partial\mu}\frac{\partial^2 x}{\partial\lambda\,\partial\nu}&=0,\\[.4em]
\sum\frac{\partial x}{\partial\mu}\frac{\partial^2 x}{\partial\nu\,\partial\lambda}
+\sum\frac{\partial x}{\partial\nu}\frac{\partial^2 x}{\partial\mu\,\partial\lambda}&=0,\\[.4em]
\sum\frac{\partial x}{\partial\nu}\frac{\partial^2 x}{\partial\lambda\,\partial\mu}
+\sum\frac{\partial x}{\partial\lambda}\frac{\partial^2 x}{\partial\nu\,\partial\mu}&=0.
\end{aligned}
\]

\Folio{397}%
It follows at once that
\[
\sum\frac{\partial x}{\partial\lambda}\frac{\partial^2 x}{\partial\mu\,\partial\nu}
=\sum\frac{\partial x}{\partial\mu}\frac{\partial^2 x}{\partial\lambda\,\partial\nu}
=\sum\frac{\partial x}{\partial\nu}\frac{\partial^2 x}{\partial\lambda\,\partial\mu}=0.
\]

Let us make one more observation, so as to have before us all the results we need for the proof. By identities (3) the expressions
\[
\frac{\mathrm{D}(y,z)}{\mathrm{D}(\lambda,\nu)},\qquad
\frac{\mathrm{D}(z,x)}{\mathrm{D}(\lambda,\nu)},\qquad
\frac{\mathrm{D}(x,y)}{\mathrm{D}(\lambda,\nu)}
\]
are proportional to
\[
\frac{\partial x}{\partial\mu},\qquad\frac{\partial y}{\partial\mu},\qquad\frac{\partial z}{\partial\mu}.
\]

\Para{14.} With these observations the proof is immediate. Let us show, for example, that the curve $(\lambda)$ is a line of curvature of the surface $\psi(x,y,z)=\nu$. If we let $u$, $v$, $w$ denote quantities proportional to the direction cosines of the normal to this surface, we can take
\[
u=\frac{\partial x}{\partial\nu},\qquad v=\frac{\partial y}{\partial\nu},\qquad w=\frac{\partial z}{\partial\nu};
\]
now by \S~9 we must verify that
\[
\begin{vmatrix}
dx&u&du\\
dy&v&dv\\
dz&w&dw
\end{vmatrix}=0,
\]
where $d$ refers to the variation of $\lambda$, since we are dealing with the curve $(\lambda)$. Thus we must have
\[
\begin{vmatrix}
\dfrac{\partial x}{\partial\lambda}&\dfrac{\partial x}{\partial\nu}&\dfrac{\partial^2 x}{\partial\nu\,\partial\lambda}\\\noalign{\vskip 5pt}
\dfrac{\partial y}{\partial\lambda}&\dfrac{\partial y}{\partial\nu}&\dfrac{\partial^2 y}{\partial\nu\,\partial\lambda}\\\noalign{\vskip 5pt}
\dfrac{\partial z}{\partial\lambda}&\dfrac{\partial z}{\partial\nu}&\dfrac{\partial^2 z}{\partial\nu\,\partial\lambda}
\end{vmatrix}=0.
\]
But this equality reduces to
\[
\sum\frac{\partial^2 x}{\partial\nu\,\partial\lambda}\frac{\partial x}{\partial\mu}=0.
\]
\Folio{398}%
This is one of the identities established above. \emph{Dupin's theorem is proved.}

\Para{15.} Confocal quadrics give the simplest application of the preceding theorem.

Consider the confocal quadrics represented by the equation
\[
\tag{4}
\frac{x^2}{a^2+\lambda}+\frac{y^2}{b^2+\lambda}+\frac{z^2}{c^2+\lambda}=1\qquad(a>b>c).
\]

Through any point in space pass three of these surfaces. Indeed, it is easy to verify that this cubic equation in $\lambda$ has three real roots separated by $-a^2$, $-b^2$, $-c^2$ and $+\infty$, corresponding respectively to a hyperboloid of two sheets, a hyperboloid of one sheet and an ellipsoid. In this way, then, we form three families of surfaces. They are of the same analytic type, but they are geometrically distinct, and through each point in space passes one surface of each family. This triple system is orthogonal, for any two confocal surfaces, surfaces (4) and (5) for example,
\[
\tag{5}
\frac{x^2}{a^2+\mu}+\frac{y^2}{b^2+\mu}+\frac{z^2}{c^2+\mu}=1,
\]
intersect at right angles. In fact, subtracting the corresponding sides of equations (4) and (5), we get the relation
\[
\frac{x^2}{(a^2+\lambda)(a^2+\mu)}+\frac{y^2}{(b^2+\lambda)(b^2+\mu)}+\frac{z^2}{(c^2+\lambda)(c^2+\mu)}=0,
\]
which expresses precisely the orthogonality of the surfaces at a common point $(x,y,z)$.

It is easy now to find the lines of curvature of the ellipsoid
\[
\frac{x^2}{a^2}+\frac{y^2}{b^2}+\frac{z^2}{c^2}=1.
\]
They will be the intersections of this surface with the hyperboloid
\Folio{399}%
of two sheets
\[
\frac{x^2}{a^2+\lambda}+\frac{y^2}{b^2+\lambda}+\frac{z^2}{c^2+\lambda}=1\qquad(-a^2<\lambda<-b^2),
\]
and with the hyperboloid of one sheet
\[
\frac{x^2}{a^2+\mu}+\frac{y^2}{b^2+\mu}+\frac{z^2}{c^2+\mu}=1\qquad(-b^2<\mu<-c^2).
\]

I shall mention no other triply orthogonal systems. A great deal of work has gone into this theory. After the quadrics, the simplest orthogonal system consists of surfaces of the fourth degree having the imaginary circle at infinity as a double curve. Mr.~Moutard and Mr.~Darboux discovered it. On this question the reader will find Mr.~Darboux's book \emph{Sur une classe de surfaces algébriques} (Paris, Gauthier-Villars, 1873) of great interest.

\Unit{14.IV}
\begin{headc}\textbf{IV. --- Envelope of a family of spheres. --- Dupin cyclide.}\end{headc}

\Para{16.} Consider a surface that is the envelope of a sphere depending on an arbitrary parameter, say
\[
(x-a)^2+(y-b)^2+(z-c)^2=\mathrm{R}^2,
\]
where $a$, $b$, $c$ and $\mathrm{R}$ are functions of a parameter $\alpha$. The characteristic of this sphere is obviously a circle. We can therefore regard the surface as generated by a moving circle. These circles form a system of lines of curvature of the surface, for the normals to the sphere at all the points of its characteristic are also normals to the surface and consequently form a developable surface. In this way, then, we get a surface on which one system of lines of curvature consists of circles.

Conversely, every surface with a system of circular lines of curvature is the envelope of a sphere depending on an arbitrary parameter. Indeed, if $\mathrm{C}$ denotes one of these circles, its plane will make a constant angle with the surface by Joachimsthal's theorem. The normals to the surface at all the points of $\mathrm{C}$ will therefore all pass through the same point $\mathrm{O}$.
\Folio{400}%
The surface will be the envelope of the sphere with center $\mathrm{O}$ passing through $\mathrm{C}$. Like the circle $\mathrm{C}$ itself, this sphere depends on an arbitrary parameter.

The congruence of normals to a surface, like any congruence of straight lines, generally has a focal surface consisting of two sheets. For the surface we have just studied, one of these sheets reduces to a curve. Indeed, all the normals to the surface meet the curve traced out by the center $\mathrm{O}$ of the sphere. This curve is therefore one of the sheets of the focal surface of the congruence of normals.

An interesting special case occurs when the radius $\mathrm{R}$ of the sphere is constant. The surface is called a \emph{canal surface}. The plane of the characteristic will then always pass through the center of the corresponding sphere and will be normal to the path of this center. The surface will have the remarkable property that at each point one of its principal radii of curvature is constant. This constant value will obviously be equal to $\mathrm{R}$.

Let us show that, conversely, every surface on which one of the principal radii of curvature is constant is a canal surface. Indeed, consider a line of curvature $\mathrm{C}$ corresponding to the constant principal radius of curvature. The evolute of this curve, the envelope of the normals to the surface at all the points of the curve, must reduce to a point, since its arc will have length zero. Let $\mathrm{O}$ be this point. The sphere with center $\mathrm{O}$ passing through $\mathrm{C}$ will be tangent to the surface at all the points of $\mathrm{C}$. The surface is therefore the envelope of a sphere of constant radius depending on an arbitrary parameter.

\Para{17.} Let us see whether a surface can have both its principal radii of curvature constant at every point. We shall first suppose these two radii unequal. By the argument given above, we can regard the surface as a canal surface in two different ways. The focal surface of the congruence of normals will consist of two curves $\Gamma$ and $\Gamma'$. Let $\mathrm{O}$ and $\mathrm{O}'$ be the centers of curvature corresponding to a point $\mathrm{M}$ of the surface. The curves $\Gamma$ and $\Gamma'$ will be normal to $\mathrm{OO}'$ and, moreover, their tangents at $\mathrm{O}$ and $\mathrm{O}'$ must be at right angles, since these tangents are perpendicular to the planes of the two circular lines of
\Folio{401}%
curvature of the surface through $\mathrm{M}$. Now this is impossible, for since $\mathrm{OO}'$ is constant, the two curves $\Gamma$ and $\Gamma'$ are parallel. Thus there can be no surface with both principal radii of curvature constant and unequal\footnote{\emph{See}, for the same theorem, \textsc{Bertrand}, \emph{Traité de Calcul différentiel}, p.~724.}.

We now have to suppose that the two principal radii of curvature are equal.

Let us show more generally that a surface all of whose points are umbilics is necessarily a sphere. I borrow the proof of this theorem from Mr.~Serret's Cours de Calcul différentiel. At every point of the surface we seek, we must have
\[
\tag{6} \frac{r}{1+p^2}=\frac{s}{pq}=\frac{t}{1+q^2}.
\]

Now let $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ denote the direction cosines of the normal
\[
\mathrm{X}=\frac{-p}{\sqrt{1+p^2+q^2}},\qquad \mathrm{Y}=\frac{-q}{\sqrt{1+p^2+q^2}},\qquad \mathrm{Z}=\frac{1}{\sqrt{1+p^2+q^2}}.
\]

Equations (6) give at once
\[
\frac{\partial \mathrm{X}}{\partial y}=0,\qquad \frac{\partial \mathrm{Y}}{\partial x}=0,\qquad \frac{\partial \mathrm{X}}{\partial x}=\frac{\partial \mathrm{Y}}{\partial y}.
\]

It follows that $\mathrm{X}$ depends only on $x$, and $\mathrm{Y}$ only on $y$. Thus $\dfrac{\partial \mathrm{X}}{\partial x}$ and $\dfrac{\partial \mathrm{Y}}{\partial y}$, one a function of $x$ and the other of $y$, can be identical only if their common value is a constant. Let us denote it by $\dfrac{1}{a}$. We shall therefore have
\[
\mathrm{X}=\frac{x-x_0}{a},\qquad \mathrm{Y}=\frac{y-y_0}{a},
\]
where $x_0$ and $y_0$ are constants. The cosine $\mathrm{Z}$ will then be
\[
\mathrm{Z}=\frac{1}{a}\sqrt{a^2-(x-x_0)^2-(y-y_0)^2}.
\]

\Folio{402}%
Now since the values of $p$ and $q$ are $-\dfrac{\mathrm{X}}{\mathrm{Z}}$, $-\dfrac{\mathrm{Y}}{\mathrm{Z}}$, the formula
\[
dz=p\,dx+q\,dy
\]
becomes
\[
dz=-\frac{(x-x_0)\,dx+(y-y_0)\,dy}{\sqrt{a^2-(x-x_0)^2-(y-y_0)^2}},
\]
and finally
\[
z-z_0=\sqrt{a^2-(x-x_0)^2-(y-y_0)^2}\qquad(z_0\ \text{being a constant})
\]
or
\[
(x-x_0)^2+(y-y_0)^2+(z-z_0)^2=a^2,
\]
which is indeed the equation of a sphere.

\Para{18.} We have studied surfaces on which one system of lines of curvature consists of circles. Let us now look for \emph{surfaces on which both systems of lines of curvature consist of circles}. Dupin studied these remarkable surfaces.

Consider, then, a surface all of whose lines of curvature are circles. In the first place (\S~16), it will be the envelope of a first family of spheres corresponding to the first system of circular lines of curvature. But we can also look at it in another way, as the envelope of a second family of spheres corresponding to the second system of lines of curvature. Now any sphere of the first family is tangent to any sphere of the second, for if we consider two lines of curvature of different systems intersecting at a point $\mathrm{M}$, the two corresponding spheres will obviously be tangent at $\mathrm{M}$. If, then, we take any three spheres of the first family, the spheres of the second being tangent to them, we can say that the surface, if it exists, is the \emph{envelope of a sphere that remains tangent to three given spheres}.

We are thus led to study the envelope of a sphere tangent to three given spheres. The position of this sphere depends on only one arbitrary parameter, as we see at once by looking for the locus of its center. Let $\mathrm{C}$, $\mathrm{C}'$, $\mathrm{C}''$ be the centers of three given spheres $\mathrm{S}$, $\mathrm{S}'$, $\mathrm{S}''$, and $\mathrm{O}$ the center of a sphere $\Sigma$ tangent to these three spheres. The point $\mathrm{O}$ will lie on the hyperboloid of revolution obtained by revolving about
\Folio{403}%
$\mathrm{CC}'$ a suitable hyperbola with foci $\mathrm{C}$ and $\mathrm{C}'$. Likewise the point $\mathrm{O}$ will lie on a hyperboloid of revolution obtained by revolving about $\mathrm{CC}''$ a hyperbola with foci $\mathrm{C}$ and $\mathrm{C}''$. These two hyperboloids intersect along two plane curves. This follows at once from the fact that, since $\mathrm{F}$ is a common focus of the meridian hyperbolas, both surfaces are tangent along a line to the sphere of radius zero with center $\mathrm{F}$. Thus for an irreducible surface enveloped by a sphere that remains tangent to three given spheres, the locus of the center $\mathrm{O}$ will be a conic $\Gamma$. Observe further that the cones with vertices $\mathrm{C}$, $\mathrm{C}'$, $\mathrm{C}''$ respectively and passing through $\Gamma$ are cones of revolution. Indeed, we know that when we revolve a conic about its axis, the cone whose vertex is a focus on that axis and whose directrix is any plane section of the surface of revolution so generated is a cone of revolution.

With these remarks in mind, we must recall the properties of the focal conic of another conic. Given a conic $\Gamma$, the locus of the vertices of the cones of revolution passing through it is a second conic $\Gamma'$, called the focal conic of the first, and the relation between these two conics is reciprocal. The cone with vertex at a point $\mathrm{O}$ of $\Gamma$ and passing through $\Gamma'$ has as its axis of revolution the tangent at $\mathrm{O}$ to the conic $\Gamma$. I do not think we need dwell on these classical theorems, which in any case are quite easy to prove.

\Para{19.} Let us now return to the Dupin cyclide. The characteristic of $\Sigma$ is a circle passing through the points of contact of $\Sigma$ with the spheres $\mathrm{S}$, $\mathrm{S}'$, $\mathrm{S}''$, for the characteristic of a moving surface that remains constantly tangent to a fixed surface obviously passes through the point of contact. The cone with vertex $\mathrm{O}$ passing through the characteristic of $\Sigma$ will be a cone of revolution. Its axis will be the tangent at $\mathrm{O}$ to the conic $\Gamma$, and it will also contain the lines $\mathrm{OC}$, $\mathrm{OC}'$ and $\mathrm{OC}''$. Now the cone with vertex $\mathrm{O}$ passing through the focal conic $\Gamma'$ of the conic $\Gamma$ is also a cone of revolution. It has the same axis as the preceding cone and also passes through $\mathrm{OC}$, $\mathrm{OC}'$ and $\mathrm{OC}''$, since, as we pointed out at the end of \S~18, the three points $\mathrm{C}$, $\mathrm{C}'$, $\mathrm{C}''$ lie on the conic $\Gamma'$. Thus the two cones necessarily coincide. An important consequence
\Folio{404}%
follows. \emph{All the normals to the cyclide meet the conic $\Gamma'$, the focal conic of $\Gamma$}. Thus the second sheet of the focal surface of the congruence of normals also reduces to a curve, the curve $\Gamma'$. The second system of lines of curvature corresponds to this second curve $\Gamma'$, which all the normals meet, and by the argument given above this second system must consist of circles. We have therefore proved that \emph{both systems of lines of curvature of the Dupin cyclide consist of circles}\footnote{Mr.~Mannheim gave an elegant proof that both systems of lines of curvature of the Dupin cyclide consist of circles, by showing that this surface is the image of a torus under an inversion (\emph{Nouvelles Annales de Mathématiques}, 1860).}.

\Para{20.} We can consider, \emph{a priori}, a congruence consisting of lines that meet two conics $\Gamma$ and $\Gamma'$, each the focal conic of the other. Let $\mathrm{O}$ be any point of $\Gamma$, and $\mathrm{O}'$ any point of $\Gamma'$. We shall readily see that the lines $\mathrm{OO}'$ remain normal to one and the same surface. Indeed, let us find the \emph{focal} planes corresponding to the line $\mathrm{OO}'$ of the congruence. The two developables belonging to the congruence and passing through $\mathrm{OO}'$ are obviously the cone with vertex $\mathrm{O}$ and directrix $\Gamma'$, and then the cone with vertex $\mathrm{O}'$ and directrix $\Gamma$. The lines in question will belong to the congruence if these two cones intersect orthogonally (Chap.~XI, \S~14). Now we see at once that they do. Indeed, if $\mathrm{OT}$ denotes the tangent at $\mathrm{O}$ to the conic $\Gamma$, the tangent plane to the second cone will be the plane $\mathrm{O}'\mathrm{OT}$, and this plane is obviously normal to the first cone since it passes through its axis $\mathrm{OT}$. Thus the lines $\mathrm{OO}'$ will remain normal to a series of parallel surfaces. Clearly both systems of lines of curvature of these surfaces consist of circles.

\Unit{14.V}
\begin{headc}\textbf{V. --- Generalities on asymptotic lines.}\par\textbf{Some examples.}\end{headc}

\Para{21.} A curve on a surface whose osculating plane at each point is tangent to the surface is called an \emph{asymptotic line} of the surface. Let us write down the differential relation that will express
\Folio{405}%
this property. Let
\[
\mathrm{Z}-z=p(\mathrm{X}-x)+q(\mathrm{Y}-y)
\]
be the equation of the tangent plane to the surface at the point $(x,y,z)$. The conditions expressing that this plane is the osculating plane of a certain curve on the surface, the locus of the point $(x,y,z)$, are
\[
\begin{gathered}
p\,dx+q\,dy-dz=0,\\
p\,d^2x+q\,d^2y-d^2z=0.
\end{gathered}
\]

The first equation is always satisfied. The second is the condition we seek, but we can put it in another form at once, for if we differentiate the first and subtract, we are left with
\[
dp\,dx+dq\,dy=0.
\]

We can also write, on replacing $dp$ and $dq$ by $r\,dx+s\,dy$ and $s\,dx+t\,dy$,
\[
r\,dx^2+2s\,dx\,dy+t\,dy^2=0.
\]

This equation, homogeneous and of the second degree in $dx$ and $dy$, gives for $\dfrac{dy}{dx}$ the two values $f_1(x,y)$ and $f_2(x,y)$. Thus we have two equations of the first order
\[
\frac{dy}{dx}=f_1(x,y),\qquad \frac{dy}{dx}=f_2(x,y).
\]

They show that in general two asymptotic lines pass through each point $\mathrm{M}$ of a surface. We have already called attention to the two directions of the tangents to the asymptotic lines through $\mathrm{M}$. \emph{These are the principal tangents}. To see this, we need only turn back to the formula (\S~3)
\[
\frac{\sqrt{1+p^2+q^2}}{\mathrm{R}}=r\alpha^2+2s\alpha\beta+t\beta^2.
\]

For the tangents to the asymptotic lines, the right-hand side will vanish, and so we shall have $\dfrac{1}{\mathrm{R}}=0$. In other words, the normal sections corresponding to these tangents have an infinite radius of curvature. We can also say that the tangents to the
\Folio{406}%
asymptotic lines are the tangents, at the point of contact, to the plane section cut out on the surface by the tangent plane.

Asymptotic lines behave differently from lines of curvature. Through any real point of the surface pass two \emph{real} lines of curvature. The asymptotic lines at a point are real only when the surface has opposite curvatures at that point. Thus on an ellipsoid the asymptotic lines are imaginary. On a hyperboloid of one sheet the asymptotic lines are real, and they are obviously the two systems of straight generators.

\Para{22.} The property of asymptotic lines is essentially projective. That is, if we apply any homographic transformation to a surface, the transforms of the asymptotic lines of the surface will be the asymptotic lines of the transformed surface. This is obvious, for a homographic transformation takes a tangent plane into a tangent plane, and the osculating plane of a curve, which is the limit of a plane through three infinitely near points, becomes the osculating plane of the transformed curve.

In particular, given the equation of a surface in rectilinear coordinates
\[
f(x,y,z)=0,
\]
the equation
\[
dp\,dx+dq\,dy=0
\]
will be the differential equation of the asymptotic lines of the surface, whatever the axes $\mathrm{O}x$, $\mathrm{O}y$, $\mathrm{O}z$, rectangular or oblique, to which we refer the surface. Indeed, if two surfaces have the same equation and are referred to different axes, each is the transform of the other by a homographic transformation.

\Para{23.} Let us find the differential equation of the asymptotic lines in its most general form. We shall suppose the surface defined by the three equations
\[
x=f(u,v),\qquad y=\varphi(u,v),\qquad z=\psi(u,v).
\]
Let
\[
\mathrm{A}(\mathrm{X}-x)+\mathrm{B}(\mathrm{Y}-y)+\mathrm{C}(\mathrm{Z}-z)=0
\]
\Folio{407}%
be the equation of the tangent plane at the point $(x,y,z)$. We have
\[
\tag{6} \mathrm{A}\frac{\partial f}{\partial u}+\mathrm{B}\frac{\partial\varphi}{\partial u}+\mathrm{C}\frac{\partial\psi}{\partial u}=0,\qquad \mathrm{A}\frac{\partial f}{\partial v}+\mathrm{B}\frac{\partial\varphi}{\partial v}+\mathrm{C}\frac{\partial\psi}{\partial v}=0.
\]

For this plane to be the osculating plane of the curve corresponding to a certain relation between $u$ and $v$, we must have
\[
\begin{gathered}
\mathrm{A}\,dx+\mathrm{B}\,dy+\mathrm{C}\,dz=0,\\
\mathrm{A}\,d^2x+\mathrm{B}\,d^2y+\mathrm{C}\,d^2z=0.
\end{gathered}
\]

The first of these equations holds by virtue of the two preceding ones. The second reduces to
\[
\tag{7} \left\{\begin{aligned}
&\mathrm{A}\left[\frac{\partial^2 f}{\partial u^2}\,du^2+2\frac{\partial^2 f}{\partial u\,\partial v}\,du\,dv+\frac{\partial^2 f}{\partial v^2}\,dv^2\right]\\
{}+{}&\mathrm{B}\left[\frac{\partial^2\varphi}{\partial u^2}\,du^2+2\frac{\partial^2\varphi}{\partial u\,\partial v}\,du\,dv+\frac{\partial^2\varphi}{\partial v^2}\,dv^2\right]\\
{}+{}&\mathrm{C}\left[\frac{\partial^2\psi}{\partial u^2}\,du^2+2\frac{\partial^2\psi}{\partial u\,\partial v}\,du\,dv+\frac{\partial^2\psi}{\partial v^2}\,dv^2\right]=0.
\end{aligned}\right.
\]

To get the differential equation we seek, we need only eliminate $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$ from equations (6) and (7). This gives
\[
\begin{vmatrix}
\dfrac{\partial^2 f}{\partial u^2}\,du^2+2\dfrac{\partial^2 f}{\partial u\,\partial v}\,du\,dv+\dfrac{\partial^2 f}{\partial v^2}\,dv^2&\ldots&\ldots\\\noalign{\vskip 5pt}
\dfrac{\partial f}{\partial u}&\ldots&\ldots\\\noalign{\vskip 5pt}
\dfrac{\partial f}{\partial v}&\ldots&\ldots
\end{vmatrix}=0,
\]
where the second and third columns are found from the first by replacing $f$ in turn by $\varphi$ and $\psi$.

\Para{24.} On ruled surfaces we see one system of asymptotic lines at once. It consists of the straight generators. Indeed, the normal section corresponding to a generator is the generator itself and so has an infinite radius of curvature. We shall return shortly to the question of finding the second system of asymptotic lines of a ruled surface. For the moment, let us confine ourselves to ruled surfaces all of whose generators meet two fixed lines $\mathrm{D}$ and $\mathrm{D}_1$. We can begin with a
\Folio{408}%
homographic transformation that sends the line $\mathrm{D}_1$ to infinity parallel to a fixed plane $\mathrm{P}$. The transformed surface is then a \emph{conoid} with the plane $\mathrm{P}$ as its director plane. We have thus reduced the problem to finding the asymptotic lines of a conoid.

If we take the director plane as the $xy$-plane and the line $\mathrm{D}$ as the $z$-axis, the equation of the conoid is of the form
\[
z=f\left(\frac{y}{x}\right).
\]
We can put
\[
x=u,\qquad y=uv,\qquad z=f(v).
\]

Substituting in the equation of the preceding paragraph and canceling the factor $dv$ corresponding to the generators of the conoid, we find
\[
2\,\frac{du}{u}=\frac{f''(v)}{f'(v)}\,dv,
\]
and on integrating,
\[
u^2=\mathrm{C}f'(v),
\]
where $\mathrm{C}$ is an arbitrary constant. Thus the projections of the asymptotic lines of the conoid on the $xy$-plane have the equation
\[
x^2=\mathrm{C}f'\left(\frac{y}{x}\right).
\]

\Para{25.} Here is a second, quite extensive class of surfaces whose asymptotic lines we can find by quadratures. Mr.~Jamet pointed it out\footnote{V.~\textsc{Jamet}, \emph{Sur les courbes et les surfaces tétraédrales} (\emph{Annales de l'École Normale supérieure}, 1887).}. These are the surfaces represented in homogeneous coordinates by the equation
\[
f(x,y)=\mathrm{F}(z,t),
\]
where $f$ is a homogeneous function of $x$ and $y$, and $\mathrm{F}$ a homogeneous function of $z$ and $t$, the degrees of homogeneity being, of course, the same. The surfaces considered by Mr.~Jamet reduce at once to the \emph{surfaces represented by the equation}
\[
\tag{S} x\,f\left(\frac{y}{x}\right)=\mathrm{F}(z).
\]

\Folio{409}%
We find the asymptotic lines of this surface without difficulty.

If we put $\dfrac{y}{x}=u$, we have
\[
\begin{aligned}
p&=\frac{f(u)-u\,f'(u)}{\mathrm{F}'(z)},&\qquad x&=\frac{\mathrm{F}(z)}{f(u)},\\[0.5em]
q&=\frac{f'(u)}{\mathrm{F}'(z)},& y&=\frac{u\,\mathrm{F}(z)}{f(u)};
\end{aligned}
\]
substituting in the equation
\[
dp\,dx+dq\,dy=0,
\]
we find at once
\[
\sqrt{\frac{\mathrm{F}''(z)}{\mathrm{F}(z)}}\,dz=\sqrt{\frac{f''(u)}{f(u)}}\,du.
\]

Finding the asymptotic lines thus reduces to quadratures.

An interesting application of the preceding result is to find the asymptotic lines of the tetrahedral surface
\[
\left(\frac{x}{a}\right)^m+\left(\frac{y}{b}\right)^m+\left(\frac{z}{c}\right)^m=1.
\]

We lose no generality by taking the surface in the form
\[
x^m+y^m=1+z^m,
\]
which is simply a homographic transform of the preceding one. It clearly falls under type (S). Applying the formula we have found, we shall have for the asymptotic lines
\[
\frac{u^{\frac{m}{2}-1}\,du}{1+u^m}=\frac{z^{\frac{m}{2}-1}\,dz}{1+z^m},
\]
and if we put $u^{\frac{m}{2}}=u'$, $z^{\frac{m}{2}}=v'$, the equation becomes
\[
\frac{du'}{1+u'^2}=\frac{dv'}{1+v'^2}
\]
or
\[
\frac{u'-v'}{1+u'v'}=\mathrm{const.},
\]
an algebraic relation between $z$ and $u$ (we suppose $m$ an integer). \emph{The
\Folio{410}%
asymptotic lines of the tetrahedral surface are therefore algebraic}, as Mr.~Sophus Lie had already pointed out by another method.

We could just as easily find the asymptotic lines of the surface
\[
x^m y^n z^p=1,
\]
whose equation falls under type (S).

\Unit{14.VI}
\begin{headc}\textbf{VI. --- Asymptotic lines of certain ruled surfaces.}\end{headc}

\Para{26.} We have said that the straight generators of a ruled surface form one system of asymptotic lines. To find the second system we need to integrate a celebrated equation, which we shall have occasion to study thoroughly later on.

On the ruled surface in question let us draw an arbitrary curve. Let $(x_1,y_1,z_1)$ be the coordinates of a variable point on the curve, expressed as functions of a parameter $t$. Let $\alpha$, $\beta$, $\gamma$ be the direction cosines of the generator through $(x_1,y_1,z_1)$. These too will be functions of $t$. For any point of the surface we shall have
\[
x=x_1+l\alpha,\qquad y=y_1+l\beta,\qquad z=z_1+l\gamma,
\]
where $l$ denotes the distance from the point $(x,y,z)$ to the point $(x_1,y_1,z_1)$. Thus the coordinates $x$, $y$, $z$ of an arbitrary point of the surface are functions of the two parameters $l$ and $t$.

The differential equation of the asymptotic lines will therefore be (\S~23)
\[
\begin{vmatrix}
\left(\dfrac{d^2x_1}{dt^2}+l\dfrac{d^2\alpha}{dt^2}\right)dt^2+2\dfrac{d\alpha}{dt}\,dl\,dt&\ldots&\ldots\\\noalign{\vskip 5pt}
\dfrac{dx_1}{dt}+l\dfrac{d\alpha}{dt}&\ldots&\ldots\\\noalign{\vskip 5pt}
\alpha&\ldots&\ldots
\end{vmatrix}=0,
\]
where we get the second and third columns from the first by replacing $\alpha$ and $x_1$ by $\beta$ and $y_1$, then by $\gamma$ and $z_1$.

On canceling the factor $dt$, which corresponds to the straight generators, we get the equation
\[
\frac{dl}{dt}+\mathrm{P}l^2+\mathrm{Q}l+\mathrm{R}=0,
\]
\Folio{411}%
where $\mathrm{P}$, $\mathrm{Q}$, $\mathrm{R}$ are certain functions of $t$. Such a differential equation is known as \emph{Riccati's equation}.

From the form of the preceding equation we shall deduce a property of the asymptotic lines of the surface.

Consider any four solutions $l_1$, $l_2$, $l_3$, $l_4$ of this equation. We shall have
\[
\begin{aligned}
\frac{dl_1}{dt}+\mathrm{P}l_1^2+\mathrm{Q}l_1+\mathrm{R}&=0,\\[0.4em]
\frac{dl_2}{dt}+\mathrm{P}l_2^2+\mathrm{Q}l_2+\mathrm{R}&=0,\\[0.4em]
\frac{dl_3}{dt}+\mathrm{P}l_3^2+\mathrm{Q}l_3+\mathrm{R}&=0,\\[0.4em]
\frac{dl_4}{dt}+\mathrm{P}l_4^2+\mathrm{Q}l_4+\mathrm{R}&=0.
\end{aligned}
\]

Eliminating $\mathrm{P}$, $\mathrm{Q}$, $\mathrm{R}$ from these four equations gives
\[
\begin{vmatrix}
\dfrac{dl_1}{dt}&l_1^2&l_1&1\\\noalign{\vskip 5pt}
\dfrac{dl_2}{dt}&l_2^2&l_2&1\\\noalign{\vskip 5pt}
\dfrac{dl_3}{dt}&l_3^2&l_3&1\\\noalign{\vskip 5pt}
\dfrac{dl_4}{dt}&l_4^2&l_4&1
\end{vmatrix}=0.
\]

Now the left-hand side is the derivative of
\[
\frac{l_1-l_2}{l_1-l_4}:\frac{l_3-l_2}{l_3-l_4}.
\]
Thus we shall have
\[
\frac{l_1-l_2}{l_1-l_4}:\frac{l_3-l_2}{l_3-l_4}=\mathrm{const.}
\]

Now this expression represents the \emph{cross ratio} of the four points where a generator of the surface meets the four asymptotic lines in question. Consequently this cross ratio is constant, whatever the generator.

\Para{27.} We shall now confine ourselves to the case in which we know \emph{two} asymptotic lines on the surface. It is easy to see
\Folio{412}%
that in this case we need only one quadrature to find all the asymptotic lines of the surface. We can proceed as follows.

Let $\mu$ denote the parameter on which the position of a generator depends. Then, using homogeneous coordinates, let
\[
x=\mathrm{M}_1,\qquad y=\mathrm{M}_2,\qquad z=\mathrm{M}_3,\qquad t=\mathrm{M}_4
\]
be the equations of the first asymptotic line, the $\mathrm{M}$'s being functions of $\mu$. Likewise let
\[
x=\mathrm{N}_1,\qquad y=\mathrm{N}_2,\qquad z=\mathrm{N}_3,\qquad t=\mathrm{N}_4
\]
be the equations of the second asymptotic line, the $\mathrm{N}$'s also being functions of $\mu$. We can fix the position of any point on the generator by the equations
\[
x=\mathrm{M}_1+\nu \mathrm{N}_1,\qquad y=\mathrm{M}_2+\nu \mathrm{N}_2,\qquad z=\mathrm{M}_3+\nu \mathrm{N}_3,\qquad t=\mathrm{M}_4+\nu \mathrm{N}_4.
\]

We can write the differential relation between $\mu$ and $\nu$ that gives the asymptotic lines of the surface as
\[
\begingroup
\setlength{\arraycolsep}{4pt}
\renewcommand{\arraystretch}{2.4}
\left|\begin{array}{cccc}
\mathrm{M}_1&\mathrm{N}_1&\dfrac{d\mathrm{M}_1}{d\mu}+\nu\dfrac{d\mathrm{N}_1}{d\mu}&\dfrac{d^2\mathrm{M}_1}{d\mu^2}+2\,\dfrac{d\nu}{d\mu}\,\dfrac{d\mathrm{N}_1}{d\mu}+\nu\dfrac{d^2\mathrm{N}_1}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_2&\mathrm{N}_2&\dfrac{d\mathrm{M}_2}{d\mu}+\nu\dfrac{d\mathrm{N}_2}{d\mu}&\dfrac{d^2\mathrm{M}_2}{d\mu^2}+2\,\dfrac{d\nu}{d\mu}\,\dfrac{d\mathrm{N}_2}{d\mu}+\nu\dfrac{d^2\mathrm{N}_2}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_3&\mathrm{N}_3&\dfrac{d\mathrm{M}_3}{d\mu}+\nu\dfrac{d\mathrm{N}_3}{d\mu}&\dfrac{d^2\mathrm{M}_3}{d\mu^2}+2\,\dfrac{d\nu}{d\mu}\,\dfrac{d\mathrm{N}_3}{d\mu}+\nu\dfrac{d^2\mathrm{N}_3}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_4&\mathrm{N}_4&\dfrac{d\mathrm{M}_4}{d\mu}+\nu\dfrac{d\mathrm{N}_4}{d\mu}&\dfrac{d^2\mathrm{M}_4}{d\mu^2}+2\,\dfrac{d\nu}{d\mu}\,\dfrac{d\mathrm{N}_4}{d\mu}+\nu\dfrac{d^2\mathrm{N}_4}{d\mu^2}
\end{array}\right|=0.
\endgroup
\]

The assumptions we made about the lines $\mathrm{M}$ and $\mathrm{N}$ allow us to simplify it. Indeed, we have
\[
\begingroup
\setlength{\arraycolsep}{3.8pt}
\renewcommand{\arraystretch}{2.4}
\left|\begin{array}{cccc}
\mathrm{M}_1&\mathrm{N}_1&\dfrac{d\mathrm{M}_1}{d\mu}&\dfrac{d^2\mathrm{M}_1}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_2&\mathrm{N}_2&\dfrac{d\mathrm{M}_2}{d\mu}&\dfrac{d^2\mathrm{M}_2}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_3&\mathrm{N}_3&\dfrac{d\mathrm{M}_3}{d\mu}&\dfrac{d^2\mathrm{M}_3}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_4&\mathrm{N}_4&\dfrac{d\mathrm{M}_4}{d\mu}&\dfrac{d^2\mathrm{M}_4}{d\mu^2}
\end{array}\right|=0\qquad\text{and}\qquad
\left|\begin{array}{cccc}
\mathrm{M}_1&\mathrm{N}_1&\dfrac{d\mathrm{N}_1}{d\mu}&\dfrac{d^2\mathrm{N}_1}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_2&\mathrm{N}_2&\dfrac{d\mathrm{N}_2}{d\mu}&\dfrac{d^2\mathrm{N}_2}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_3&\mathrm{N}_3&\dfrac{d\mathrm{N}_3}{d\mu}&\dfrac{d^2\mathrm{N}_3}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_4&\mathrm{N}_4&\dfrac{d\mathrm{N}_4}{d\mu}&\dfrac{d^2\mathrm{N}_4}{d\mu^2}
\end{array}\right|=0.
\endgroup
\]

\Folio{413}%
The differential equation then reduces, as we can very easily see, to
\[
\begingroup
\setlength{\arraycolsep}{3pt}
\renewcommand{\arraystretch}{2.4}
d\mu\,
\left|\begin{array}{cccc}
\mathrm{M}_1&\mathrm{N}_1&\dfrac{d(\mathrm{M}_1+\mathrm{N}_1)}{d\mu}&\dfrac{d^2(\mathrm{M}_1+\mathrm{N}_1)}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_2&\mathrm{N}_2&\dfrac{d(\mathrm{M}_2+\mathrm{N}_2)}{d\mu}&\dfrac{d^2(\mathrm{M}_2+\mathrm{N}_2)}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_3&\mathrm{N}_3&\dfrac{d(\mathrm{M}_3+\mathrm{N}_3)}{d\mu}&\dfrac{d^2(\mathrm{M}_3+\mathrm{N}_3)}{d\mu^2}\\\noalign{\vskip 5pt}
\mathrm{M}_4&\mathrm{N}_4&\dfrac{d(\mathrm{M}_4+\mathrm{N}_4)}{d\mu}&\dfrac{d^2(\mathrm{M}_4+\mathrm{N}_4)}{d\mu^2}
\end{array}\right|
+2\,\frac{d\nu}{\nu}\,
\left|\begin{array}{cccc}
\mathrm{M}_1&\mathrm{N}_1&\dfrac{d\mathrm{M}_1}{d\mu}&\dfrac{d\mathrm{N}_1}{d\mu}\\\noalign{\vskip 5pt}
\mathrm{M}_2&\mathrm{N}_2&\dfrac{d\mathrm{M}_2}{d\mu}&\dfrac{d\mathrm{N}_2}{d\mu}\\\noalign{\vskip 5pt}
\mathrm{M}_3&\mathrm{N}_3&\dfrac{d\mathrm{M}_3}{d\mu}&\dfrac{d\mathrm{N}_3}{d\mu}\\\noalign{\vskip 5pt}
\mathrm{M}_4&\mathrm{N}_4&\dfrac{d\mathrm{M}_4}{d\mu}&\dfrac{d\mathrm{N}_4}{d\mu}
\end{array}\right|=0.
\endgroup
\]

Finding the asymptotic lines thus reduces to a single quadrature.

\Para{28.} A particular class of ruled surfaces will give us an opportunity to apply the preceding remarks. Consider \emph{ruled surfaces whose generators belong to a linear complex}.

Returning to the notation of \S~18 (Chap.~XI), we shall have the following six homogeneous coordinates to define a straight line
\[
\mathrm{L},\quad \mathrm{M},\quad \mathrm{N},\quad \mathrm{X},\quad \mathrm{Y},\quad \mathrm{Z}\qquad(\mathrm{LX}+\mathrm{MY}+\mathrm{NZ}=0).
\]

If these six coordinates are functions of an arbitrary parameter, the line will generate a ruled surface.

Suppose the generators of this surface belong to a linear complex, that is, that we can determine six constants $\mathrm{A}$, $\mathrm{B}$, $\mathrm{C}$, $\mathrm{D}$, $\mathrm{E}$, $\mathrm{F}$ such that for every value of the parameter (Chap.~XI, \S~18) we have
\[
\mathrm{AL}+\mathrm{BM}+\mathrm{CN}+\mathrm{DX}+\mathrm{EY}+\mathrm{FZ}=0.
\]

Taking such a surface, then, I choose any generator $\mathrm{G}$ on it. In general the tangent plane to the surface at a point of $\mathrm{G}$ will differ from the plane corresponding to this point in the complex, or the polar plane of the point. On each generator there are only \emph{two} points at which the two planes coincide. Indeed, consider a variable plane through $\mathrm{G}$. The pole of this \emph{plane} and its point of contact give a homographic division of this line. The double points of this homography are the
\Folio{414}%
points for which \emph{the polar plane is at the same time the tangent plane to the surface}. It is clear that on each generator an equation of the second degree will give these points.

The locus of the points thus found forms a curve $\mathrm{C}$ on the surface. The tangents to $\mathrm{C}$ belong to the linear complex, for the tangent at any point of this curve is a line in the tangent plane passing through the focus of that plane.

\emph{The curve $\mathrm{C}$ is an asymptotic line of the surface}. Indeed, since the tangents to this curve belong to a linear complex, the polar plane of each point is the osculating plane of the curve by Mr.~Appell's theorem (Chap.~XII, \S~26). Thus at each point the osculating plane of the curve coincides with the tangent plane to the surface, which is the definition of an asymptotic line.

Let $\mathrm{P}$ be any plane. If $\mathrm{A}$ is a point where $\mathrm{P}$ meets the curve $\mathrm{C}$, the polar plane of $\mathrm{A}$, or, what comes to the same thing, the tangent plane to the surface at $\mathrm{A}$, must pass through the focus $\mathrm{F}$ of the plane $\mathrm{P}$. Thus the line $\mathrm{FA}$ is tangent at $\mathrm{A}$ to the section that $\mathrm{P}$ cuts out on the surface.

Conversely, let $\mathrm{A}$ be the point of contact of a tangent drawn to this curve through the focus $\mathrm{F}$. The plane through $\mathrm{AF}$ and the generator of the surface through $\mathrm{A}$ is tangent to the surface at this point. On the other hand, the pole of this plane is the point $\mathrm{A}$, since $\mathrm{AF}$ and the generator through $\mathrm{A}$ are two lines of the complex. Thus $\mathrm{A}$ is a point of the curve $\mathrm{C}$ we are studying. The points where this curve meets the plane $\mathrm{P}$ are therefore the points of contact of the tangents drawn through the focus $\mathrm{F}$ of the plane to the section it cuts out on the surface.

This result is particularly interesting when the surface is algebraic. The curve $\mathrm{C}$ is then algebraic, and we can state the following theorem.

\emph{The degree of the curve $\mathrm{C}$ is equal to the class of any plane section of the surface.}

\Para{29.} Thus on any ruled surface whose generators belong to a linear complex we can find at once, by a purely algebraic calculation, an
\Folio{415}%
asymptotic line. Moreover, and this is an important point, since this line meets each generator in two points, we must count it as two. Consequently, finding the asymptotic lines of any ruled surface whose generators belong to a linear complex \emph{depends on a single quadrature}\footnote{See my \emph{Mémoire sur une application de la théorie des complexes linéaires à l'étude des surfaces et des courbes gauches} (\emph{Annales de l'École Normale}, 1877).} (\S~27).

The generators of a ruled surface may belong to infinitely many linear complexes. To each of these complexes there then corresponds an asymptotic line on the surface. In this case we have all the asymptotic lines.

Let us return to the ruled surfaces whose generators meet two fixed lines $\mathrm{D}_1$ and $\mathrm{D}_2$. We have already found their asymptotic lines by transforming them homographically into a conoid.

The preceding remark lets us find them without calculation. Indeed, the lines meeting two fixed lines $\mathrm{D}_1$ and $\mathrm{D}_2$ belong to infinitely many linear complexes. We see this at once on observing that the condition for two lines with coordinates
\[
\begin{array}{cccccc}
\mathrm{L},&\mathrm{M},&\mathrm{N},&\mathrm{X},&\mathrm{Y},&\mathrm{Z},\\
\mathrm{L}_1,&\mathrm{M}_1,&\mathrm{N}_1,&\mathrm{X}_1,&\mathrm{Y}_1,&\mathrm{Z}_1
\end{array}
\]
to meet reduces to
\[
\mathrm{LX}_1+\mathrm{L}_1\mathrm{X}+\mathrm{MY}_1+\mathrm{M}_1\mathrm{Y}+\mathrm{NZ}_1+\mathrm{N}_1\mathrm{Z}=0,
\]
as we can verify simply by writing down the condition that the two lines meet. Thus if $(\mathrm{L}_1,\mathrm{M}_1,\ldots)$, $(\mathrm{L}_2,\mathrm{M}_2,\ldots)$ denote the coordinates of $\mathrm{D}_1$ and $\mathrm{D}_2$, any line $(\mathrm{L},\mathrm{M},\ldots)$ meeting these two lines satisfies the relation
\[
\begin{aligned}
&\mathrm{L}(\mathrm{X}_1+\lambda \mathrm{X}_2)+(\mathrm{L}_1+\lambda \mathrm{L}_2)\mathrm{X}+\mathrm{M}(\mathrm{Y}_1+\lambda \mathrm{Y}_2)+(\mathrm{M}_1+\lambda \mathrm{M}_2)\mathrm{Y}\\
&{}\kern9em\relax {}+\mathrm{N}(\mathrm{Z}_1+\lambda \mathrm{Z}_2)+(\mathrm{N}_1+\lambda \mathrm{N}_2)\mathrm{Z}=0,
\end{aligned}
\]
where $\lambda$ is an arbitrary constant. Now this relation is the equation of a complex depending on the arbitrary constant $\lambda$. There are therefore
\Folio{416}%
indeed infinitely many linear complexes to which all the lines meeting the two fixed lines $\mathrm{D}_1$ and $\mathrm{D}_2$ belong.

In particular, on any ruled surface whose generators meet $\mathrm{D}_1$ and $\mathrm{D}_2$, the generators will belong to infinitely many linear complexes depending on one arbitrary parameter. Each of these complexes gives us an asymptotic line, and in this way we get all the asymptotic lines. We see, moreover, that the asymptotic lines of our surface have the remarkable property that their tangents belong to a linear complex.

Let us apply these results to ruled surfaces of the third order. We have already studied some of their properties (Chap.~XI, \S~11). All the generators meet two directrices $\mathrm{D}_1$ and $\mathrm{D}_2$. We can therefore find the asymptotic lines of these surfaces. They will obviously be algebraic, and we shall find their degree by applying the theorem of the preceding paragraph. It is equal to the class of any plane section of the surface. Now such a section is a cubic with a double point, since the double curve of the surface is a straight line. Its class will therefore be \emph{four}. Thus we see that \emph{the asymptotic lines of a ruled surface of the third order are curves of the fourth degree}, and the tangents to these curves belong to a linear complex, which, incidentally, varies from one curve to another. These curves therefore have the remarkable property (Chap.~XII, \S~25) that through any point $\mathrm{A}$ in space we can draw four osculating planes to them, and the four points of contact lie in a plane through $\mathrm{A}$.

\Para{30.} We can find the asymptotic lines of a ruled surface of the third order analytically without any difficulty. We have carried out this calculation for conoids in general. Now we have seen that a homographic transformation can reduce the equation of a surface of the third degree to the form
\[
z=\frac{ax^2+2bxy+cy^2}{a'x^2+2b'xy+c'y^2}.
\]

Still keeping to the general case, we can make a further transformation and suppose that the denominator reduces to $xy$. Thus we
\Folio{417}%
have
\[
z=c\frac{y}{x}+2b+a\frac{x}{y};
\]
the right-hand side is a function of $\dfrac{y}{x}$. Applying the formula found for conoids, we shall have for the projections of the asymptotic lines on the $xy$-plane
\[
x^2y^2=\mathrm{C}(cy^2-ax^2),
\]
where $\mathrm{C}$ is an arbitrary constant. It is easy to verify that the curve in space is of the fourth degree, as we found above.

We can point out another property of these asymptotic lines that we have not yet mentioned. \emph{They are unicursal}. Indeed, put $y=tx$. We shall have
\[
\begin{gathered}
z=ct+2b+\frac{a}{t},\\
x^2t^2=\mathrm{C}(ct^2-a).
\end{gathered}
\]

Now we can express $t$ as a rational function of a parameter in such a way that $\sqrt{ct^2-a}$ too is a rational function of this new parameter. The curve is therefore unicursal.

\Para{31.} To give an example of a ruled surface whose generators belong to a single linear complex, consider the surface defined by the equations
\[
\tag{8} x=\frac{\mathrm{A}_1\lambda+\mathrm{B}_1}{\mathrm{A}\lambda+\mathrm{B}},\qquad y=\frac{\mathrm{A}_2\lambda+\mathrm{B}_2}{\mathrm{A}\lambda+\mathrm{B}},\qquad z=\frac{\mathrm{A}_3\lambda+\mathrm{B}_3}{\mathrm{A}\lambda+\mathrm{B}},
\]
where the $\mathrm{A}$'s and the $\mathrm{B}$'s denote arbitrary polynomials of the \emph{second} degree in a parameter $\mu$. These expressions for $x$, $y$, $z$ as functions of two parameters $\lambda$ and $\mu$ define a ruled surface. The generators correspond to $\mu=\mathrm{const.}$ This surface is of the fourth degree. To see this, we need only find the intersection of this surface with any line
\[
\begin{gathered}
m\,x+n\,y+p\,z+q=0,\\
m_1x+n_1y+p_1z+q_1=0;
\end{gathered}
\]
\Folio{418}%
We then have the two equations in $\lambda$ and $\mu$
\[
\begin{gathered}
\lambda(m \mathrm{A}_1+n \mathrm{A}_2+p \mathrm{A}_3+q \mathrm{A})+m \mathrm{B}_1+n \mathrm{B}_2+p \mathrm{B}_3+q \mathrm{B}=0,\\
\lambda(m_1\mathrm{A}_1+n_1\mathrm{A}_2+p_1\mathrm{A}_3+q_1\mathrm{A})+m_1\mathrm{B}_1+n_1\mathrm{B}_2+p_1\mathrm{B}_3+q_1\mathrm{B}=0.
\end{gathered}
\]

Eliminating $\lambda$ gives an equation of the fourth degree in $\mu$. Thus any line meets the surface in four points.

Thus equations (8) define a \emph{unicursal} surface of the fourth degree. Every plane section of the surface is a unicursal curve of the fourth degree and consequently has three double points. The surface in question has a twisted cubic for its double curve.

It is very easy to see, moreover, that conversely every surface of the fourth order whose double curve is a twisted cubic must be a unicursal ruled surface. Indeed, take any point on the surface. Through this point we can draw a bisecant of the twisted cubic. Since this line meets the surface in five points, it lies entirely on it. On the other hand, each generator is determined individually, since any plane section of the surface is a unicursal curve. One can show further that such a surface can be represented by equations (8) (\textsc{Clebsch}, \emph{Math. Annalen}, 1870), but I shall not dwell on this point.

Consider, then, the ruled surface represented by equations (8). We are going to see that its generators belong to a linear complex. To do so, we must find the six coordinates $(\mathrm{L},\mathrm{M},\mathrm{N},\mathrm{X},\mathrm{Y},\mathrm{Z})$ of a generator. It passes through the two points
\[
\left(\frac{\mathrm{A}_1}{\mathrm{A}},\frac{\mathrm{A}_2}{\mathrm{A}},\frac{\mathrm{A}_3}{\mathrm{A}}\right),\qquad \left(\frac{\mathrm{B}_1}{\mathrm{B}},\frac{\mathrm{B}_2}{\mathrm{B}},\frac{\mathrm{B}_3}{\mathrm{B}}\right)~:
\]
so we can take
\[
\mathrm{X}=\mathrm{AB}_1-\mathrm{A}_1\mathrm{B},\qquad \mathrm{Y}=\mathrm{AB}_2-\mathrm{A}_2\mathrm{B},\qquad \mathrm{Z}=\mathrm{AB}_3-\mathrm{A}_3\mathrm{B},
\]
and starting from
\[
\mathrm{L}=y\mathrm{Z}-z\mathrm{Y},\qquad \mathrm{M}=z\mathrm{X}-x\mathrm{Z},\qquad \mathrm{N}=x\mathrm{Y}-y\mathrm{X},
\]
we can take
\[
\mathrm{L}=\mathrm{A}_2\mathrm{B}_3-\mathrm{A}_3\mathrm{B}_2,\qquad \mathrm{M}=\mathrm{A}_3\mathrm{B}_1-\mathrm{A}_1\mathrm{B}_3,\qquad \mathrm{N}=\mathrm{A}_1\mathrm{B}_2-\mathrm{A}_2\mathrm{B}_1.
\]

\Folio{419}%
We see, then, that $\mathrm{L}$, $\mathrm{M}$, $\mathrm{N}$, $\mathrm{X}$, $\mathrm{Y}$, $\mathrm{Z}$ are polynomials of the \emph{fourth} degree in $\mu$. From this we conclude at once that we can determine six constants $\alpha$, $\beta$, $\gamma$, $\delta$, $\varepsilon$, $\eta$ so that the identity
\[
\alpha \mathrm{L}+\beta \mathrm{M}+\gamma \mathrm{N}+\delta \mathrm{X}+\varepsilon \mathrm{Y}+\eta \mathrm{Z}=0,
\]
holds. Indeed, writing out this identity gives five homogeneous linear relations among $(\alpha,\beta,\ldots,\eta)$. There will therefore always be a complex, and in general only one, to which the generators of our surface belong.

As we explained above, we shall be able to find on this surface an asymptotic line that meets each generator in two points. This curve is algebraic, and its degree is equal to the class of any plane section of the surface. Now this plane section, being a unicursal curve of the fourth degree, is of the sixth class. Our asymptotic line is therefore a space curve of the sixth degree. We shall find the other asymptotic lines of the surface by a single quadrature. In general they are not algebraic, and a full discussion shows that finding them reduces to an elliptic integral.

\ornament

\clearpage
\Unit{c15}
\Folio{420}%
\ChapHead{CHAPTER XV.}{APPLICABLE SURFACES. --- CONFORMAL REPRESENTATION.\\GEOGRAPHICAL MAPS.}

\Unit{15.I}
\begin{headc}
\textbf{I. --- Expression of the square of the element of arc on a surface.}
\end{headc}

\Para{1.} Let a surface be defined by the three equations
\[
x=f(u,v),\qquad y=\varphi(u,v),\qquad z=\psi(u,v).
\]

The square of the distance between two infinitely near points corresponding to the values $(u,v)$ and $(u+du,v+dv)$ of the parameters will be
\[
\begin{aligned}
ds^2&=dx^2+dy^2+dz^2\\
&=\left(\frac{\partial x}{\partial u}\,du+\frac{\partial x}{\partial v}\,dv\right)^2
+\left(\frac{\partial y}{\partial u}\,du+\frac{\partial y}{\partial v}\,dv\right)^2
+\left(\frac{\partial z}{\partial u}\,du+\frac{\partial z}{\partial v}\,dv\right)^2;
\end{aligned}
\]
we can write this
\[
ds^2=\mathrm{E}\,du^2+2\mathrm{F}\,du\,dv+\mathrm{G}\,dv^2,
\]
if we put
\[
\begin{aligned}
\mathrm{E}&=\left(\frac{\partial x}{\partial u}\right)^2+\left(\frac{\partial y}{\partial u}\right)^2+\left(\frac{\partial z}{\partial u}\right)^2,\\
\mathrm{F}&=\frac{\partial x}{\partial u}\,\frac{\partial x}{\partial v}+\frac{\partial y}{\partial u}\,\frac{\partial y}{\partial v}+\frac{\partial z}{\partial u}\,\frac{\partial z}{\partial v},\\
\mathrm{G}&=\left(\frac{\partial x}{\partial v}\right)^2+\left(\frac{\partial y}{\partial v}\right)^2+\left(\frac{\partial z}{\partial v}\right)^2.
\end{aligned}
\]

The binary quadratic form in $du$ and $dv$
\[
\mathrm{E}\,du^2+2\mathrm{F}\,du\,dv+\mathrm{G}\,dv^2
\]
\Folio{421}%
has played a fundamental part in the theory of surfaces since Gauss. Clearly $\mathrm{F}^2-\mathrm{E}\mathrm{G}<0$.

On the surface we can consider the two families of curves
\[
u=\mathrm{const.}\qquad\text{and}\qquad v=\mathrm{const.}
\]

In general one curve of the first family and one of the second pass through each point $(u,v)$. The formula for the angle $\theta$ between these two curves is
\[
\cos\theta=
\frac{\dfrac{\partial x}{\partial u}\,\dfrac{\partial x}{\partial v}+\dfrac{\partial y}{\partial u}\,\dfrac{\partial y}{\partial v}+\dfrac{\partial z}{\partial u}\,\dfrac{\partial z}{\partial v}}
{\sqrt{\left(\dfrac{\partial x}{\partial u}\right)^2+\left(\dfrac{\partial y}{\partial u}\right)^2+\left(\dfrac{\partial z}{\partial u}\right)^2}
\sqrt{\left(\dfrac{\partial x}{\partial v}\right)^2+\left(\dfrac{\partial y}{\partial v}\right)^2+\left(\dfrac{\partial z}{\partial v}\right)^2}}
\]
and consequently
\[
\cos\theta=\frac{\mathrm{F}}{\sqrt{\mathrm{E}\mathrm{G}}}.
\]

In particular, the lines $u=\mathrm{const.}$ and $v=\mathrm{const.}$ will be orthogonal if $\mathrm{F}=0$.

\Para{2.} Let us now consider two surfaces $s$ and $\mathrm{S}$. We suppose that the coordinates of any point on either surface are expressed in terms of the same two parameters $u$ and $v$. This establishes a correspondence between the points of the two surfaces. Let us see under what conditions the angle between any two lines on the first surface will equal the angle between the two corresponding lines on the second. Let
\[
\tag{\textit{s}}
ds^2=e\,du^2+2f\,du\,dv+g\,dv^2,
\]
\[
\tag{S}
ds^2=\mathrm{E}\,du^2+2\mathrm{F}\,du\,dv+\mathrm{G}\,dv^2
\]
be the squares of the elements of arc on the two surfaces.

On $s$ we take a triangle $abc$ and its counterpart $\mathrm{ABC}$ on $\mathrm{S}$ (\emph{fig.}~20). By hypothesis the two triangles have equal angles. Let us suppose them infinitely small. The corresponding angles of the two \emph{rectilinear} triangles $abc$ and $\mathrm{ABC}$ will differ only by infinitesimals. To be definite, suppose that only the side $bc$ and consequently the corresponding side $\mathrm{BC}$ move, coming indefinitely close to $a$ and $\mathrm{A}$. We shall have
\[
\lim\frac{ac}{\mathrm{AC}}=\lim\frac{ab}{\mathrm{AB}};
\]
\Folio{422}%
in other words, the quotient
\[
\frac{e\,du^2+2f\,du\,dv+g\,dv^2}{\mathrm{E}\,du^2+2\mathrm{F}\,du\,dv+\mathrm{G}\,dv^2}
\]
will be independent of $du$ and $dv$, which gives the relations
\[
\frac{e}{\mathrm{E}}=\frac{f}{\mathrm{F}}=\frac{g}{\mathrm{G}}.
\]

Conversely, when this condition is satisfied, the angles
\begin{center}
{\small Fig. 20.}\par\nobreak\vspace{0.15em}
\begin{tikzpicture}[x=0.11mm,y=-0.11mm,line width=0.45pt,line cap=round,line join=round]
\draw (28,333) .. controls (50,332) and (70,332) .. (94,334)
    .. controls (179,346) and (248,382) .. (306,429)
    .. controls (327,447) and (343,463) .. (360,481);
\draw (45,388) .. controls (59,369) and (77,351) .. (94,334)
    .. controls (153,278) and (223,227) .. (300,192)
    .. controls (323,182) and (347,173) .. (370,166);
\draw (270,126) .. controls (281,147) and (291,170) .. (300,192)
    .. controls (330,275) and (328,363) .. (306,429)
    .. controls (296,456) and (286,478) .. (275,495);
\node[inner sep=0pt] at (83,319) {$a$};
\node[inner sep=0pt] at (321,421) {$b$};
\node[inner sep=0pt] at (316,197) {$c$};
\draw (492,350) .. controls (515,348) and (535,348) .. (555,350)
    .. controls (650,354) and (755,396) .. (833,462)
    .. controls (852,478) and (866,492) .. (883,512);
\draw (517,399) .. controls (529,381) and (542,364) .. (555,350)
    .. controls (637,264) and (734,203) .. (823,162)
    .. controls (845,152) and (865,144) .. (886,137);
\draw (798,98) .. controls (807,119) and (816,141) .. (823,162)
    .. controls (859,263) and (861,375) .. (833,462)
    .. controls (825,485) and (816,507) .. (805,527);
\node[inner sep=0pt] at (546,333) {$\mathrm{A}$};
\node[inner sep=0pt] at (850,456) {$\mathrm{B}$};
\node[inner sep=0pt] at (841,169) {$\mathrm{C}$};
\end{tikzpicture}
\end{center}
are indeed preserved. Indeed, let us return to the two rectilinear triangles $abc$ and $\mathrm{ABC}$. We shall have
\[
\begin{aligned}
\overline{bc}^{\,2}&=\overline{ab}^{\,2}+\overline{ac}^{\,2}-2\overline{ab}\,\cdot\,\overline{ac}\cos\bigl(\widehat{bac}\bigr).\\
\overline{\mathrm{BC}}^{\,2}&=\overline{\mathrm{AB}}^{\,2}+\overline{\mathrm{AC}}^{\,2}-2\overline{\mathrm{AB}}\,\cdot\,\overline{\mathrm{AC}}\cos\bigl(\widehat{\mathrm{BAC}}\bigr).
\end{aligned}
\]

Now since, by hypothesis,
\[
\lim\frac{ac}{\mathrm{AC}}=\lim\frac{ab}{\mathrm{AB}}=\lim\frac{bc}{\mathrm{BC}},
\]
it follows that
\[
\lim\widehat{bac}=\lim\widehat{\mathrm{BAC}},
\]
that is, the corresponding curves intersect at $a$ and $\mathrm{A}$ at the same angle.

\Para{3.} A very remarkable case is the one in which
\[
\mathrm{E}=e,\qquad \mathrm{F}=f,\qquad \mathrm{G}=g.
\]

Distances are then preserved on the two surfaces as well.
\Folio{423}%
We say that \emph{they are applicable to one another}. Thus two surfaces applicable to one another are two surfaces between whose points we can establish a correspondence such that any two corresponding arcs have the same length.

Let us take a few special cases. Suppose $ds^2$ has the form
\[
\tag{1}
ds^2=\mathrm{E}\,du^2+\mathrm{G}\,dv^2,
\]
where $\mathrm{E}$ and $\mathrm{G}$ depend only on $u$. We are going to show that in this case the surface is applicable to a suitably chosen surface of revolution. If we take the axis of a surface of revolution as the $z$-axis, the coordinates of its points are
\[
\begin{aligned}
x&=\rho\cos\theta,\\
y&=\rho\sin\theta,\\
z&=\varphi(\rho).
\end{aligned}
\]

For such a surface we have
\[
\tag{2}
ds^2=dx^2+dy^2+dz^2=[1+\varphi'^2(\rho)]\,d\rho^2+\rho^2\,d\theta^2.
\]

We can always choose $\varphi(\rho)$ so that the surfaces corresponding to the elements (1) and (2) are applicable to one another.

Let us put
\[
v=\theta\qquad\text{and}\qquad \mathrm{G}(u)=\rho^2.
\]

This last relation defines $u$ as a function of $\rho$, so that $\mathrm{E}(u)\,du^2$ takes the form $\psi(\rho)\,d\rho^2$. To make (1) and (2) identical, we need only determine $\varphi(\rho)$ from the relation
\[
1+\varphi'^2(\rho)=\psi(\rho)\qquad\text{or}\qquad
\varphi(\rho)=\int\sqrt{\psi(\rho)-1}\,d\rho.
\]

The surface corresponding to (1) is therefore applicable to a surface of revolution.

As a special case, suppose the given surface is a right helicoid, that is, the ruled surface formed by the normals to a cylinder of revolution at all the points of a helix drawn on the cylinder. For this
\Folio{424}%
surface we shall have
\[
x=u\cos v,\qquad y=u\sin v,\qquad z=av,
\]
where $a$ is a constant. Thus
\[
ds^2=du^2+(a^2+u^2)\,dv^2.
\]

So this is indeed the case we studied above. Put, as before,
\[
v=\theta,\qquad a^2+u^2=\rho^2,
\]
and we have
\[
ds^2=\frac{\rho^2}{\rho^2-a^2}\,d\rho^2+\rho^2\,d\theta^2.
\]

The function $\varphi(\rho)$ will be determined by the equation
\[
1+\varphi'^2(\rho)=\frac{\rho^2}{\rho^2-a^2};
\]
thus
\[
\varphi(\rho)=a\log\left[\frac{\rho}{a}+\sqrt{\left(\frac{\rho}{a}\right)^2-1}\right],
\]
or
\[
\frac{\rho}{a}+\sqrt{\left(\frac{\rho}{a}\right)^2-1}=e^{\frac{\varphi(\rho)}{a}},
\]
an equation from which we conclude that
\[
\rho=\frac{a}{2}\left(e^{\frac{\varphi(\rho)}{a}}+e^{-\frac{\varphi(\rho)}{a}}\right)
=\frac{a}{2}\left(e^{\frac{z}{a}}+e^{-\frac{z}{a}}\right)
\qquad\bigl[\text{since }z=\varphi(\rho)\bigr].
\]

The meridian of the surface of revolution will therefore be a catenary revolving about its base. This gives us the following elegant proposition, which, incidentally, is only a special case of a more general theorem due to Bour\footnote{\emph{See} Mr.~Bertrand's \emph{Traité de Calcul différentiel}.}.

The right helicoid is applicable to the surface of revolution generated by a catenary revolving about its base.

\Para{4.} A very interesting class of surfaces consists of those
\Folio{425}%
applicable to a plane. We are going to show that these surfaces are developable, following the method given by Mr.~O.~Bonnet. Let us take as parameters the two rectangular coordinates $\alpha$ and $\beta$ in the plane to which the surface is applicable. The coordinates $x$, $y$, $z$ of any point on the surface are functions of $\alpha$ and $\beta$, and we have
\[
dx^2+dy^2+dz^2=d\alpha^2+d\beta^2,
\]
which gives the three identities
\[
\begin{aligned}
\left(\frac{\partial x}{\partial\alpha}\right)^2+\left(\frac{\partial y}{\partial\alpha}\right)^2+\left(\frac{\partial z}{\partial\alpha}\right)^2&=1,\\
\left(\frac{\partial x}{\partial\beta}\right)^2+\left(\frac{\partial y}{\partial\beta}\right)^2+\left(\frac{\partial z}{\partial\beta}\right)^2&=1,\\
\frac{\partial x}{\partial\alpha}\,\frac{\partial x}{\partial\beta}+\frac{\partial y}{\partial\alpha}\,\frac{\partial y}{\partial\beta}+\frac{\partial z}{\partial\alpha}\,\frac{\partial z}{\partial\beta}&=0.
\end{aligned}
\]

Now if we differentiate these three identities with respect to $\alpha$ and $\beta$ in turn and compare the resulting equations, we get at once
\[
\begin{aligned}
\frac{\dfrac{\partial^2 x}{\partial\alpha^2}}{\dfrac{\partial^2 x}{\partial\alpha\,\partial\beta}}
&=\frac{\dfrac{\partial^2 y}{\partial\alpha^2}}{\dfrac{\partial^2 y}{\partial\alpha\,\partial\beta}}
=\frac{\dfrac{\partial^2 z}{\partial\alpha^2}}{\dfrac{\partial^2 z}{\partial\alpha\,\partial\beta}},\\[0.8em]
\frac{\dfrac{\partial^2 x}{\partial\beta^2}}{\dfrac{\partial^2 x}{\partial\alpha\,\partial\beta}}
&=\frac{\dfrac{\partial^2 y}{\partial\beta^2}}{\dfrac{\partial^2 y}{\partial\alpha\,\partial\beta}}
=\frac{\dfrac{\partial^2 z}{\partial\beta^2}}{\dfrac{\partial^2 z}{\partial\alpha\,\partial\beta}}.
\end{aligned}
\]

From the first two equalities we conclude that the three functions of $\alpha$ and $\beta$
\[
\frac{\partial x}{\partial\alpha},\qquad\frac{\partial y}{\partial\alpha},\qquad\frac{\partial z}{\partial\alpha}
\]
are functions of one of them. Likewise, by the second pair of equalities,
\[
\frac{\partial x}{\partial\beta},\qquad\frac{\partial y}{\partial\beta},\qquad\frac{\partial z}{\partial\beta}
\]
are also functions of one of them. Hence, by the relation
\[
\frac{\partial x}{\partial\alpha}\,\frac{\partial x}{\partial\beta}+\frac{\partial y}{\partial\alpha}\,\frac{\partial y}{\partial\beta}+\frac{\partial z}{\partial\alpha}\,\frac{\partial z}{\partial\beta}=0,
\]
\Folio{426}%
these \emph{six} partial derivatives are functions of the same parameter. Now we have
\[
\begin{aligned}
\frac{\partial z}{\partial\alpha}&=p\,\frac{\partial x}{\partial\alpha}+q\,\frac{\partial y}{\partial\alpha},\\
\frac{\partial z}{\partial\beta}&=p\,\frac{\partial x}{\partial\beta}+q\,\frac{\partial y}{\partial\beta},
\end{aligned}
\]
where $p$ and $q$ are, as usual, the partial derivatives of $z$ with respect to $x$ and $y$. It follows that $p$ and $q$ are functions of the same parameter, that is, that $p$ is a function of $q$. \emph{The surface is therefore developable.}

\Para{5.} Let us prove the converse, that every developable surface is applicable to a plane. We consider the developable surface as the locus of the tangents to a space curve. If $x$, $y$, $z$ designate an arbitrary point $\mathrm{P}$ of this space curve, and $x_1$, $y_1$, $z_1$ are the coordinates of any point $\mathrm{P}_1$ on the generator tangent to the curve at $\mathrm{P}$, we have
\[
\begin{aligned}
x_1&=x+l\alpha,\\
y_1&=y+l\beta,\\
z_1&=z+l\gamma.
\end{aligned}
\]

Clearly $l$ represents the distance $\mathrm{PP}_1$, and we regard $x$, $y$, $z$, as well as the three cosines $\alpha$, $\beta$, $\gamma$, as functions of the arc $s$ of the cuspidal edge. For the square $ds_1^2$ of an arc on the surface we have
\[
ds_1^2=dx_1^2+dy_1^2+dz_1^2,
\]
and, remembering that
\[
\frac{1}{\mathrm{R}^2}=\frac{d\alpha^2+d\beta^2+d\gamma^2}{ds^2},
\]
we have
\[
ds_1^2=(ds+dl)^2+l^2\,\frac{ds^2}{\mathrm{R}^2}.
\]

The radius of curvature $\mathrm{R}$ is a function of $s$. We must show that $ds_1^2$ can be put in the form of the square of the element of arc
\Folio{427}%
in a plane. To this end, let us write
\[
ds_1^2=\left(ds+dl+i\,\frac{l\,ds}{\mathrm{R}}\right)\left(ds+dl-i\,\frac{l\,ds}{\mathrm{R}}\right),
\]
where $i$ is the usual symbol for imaginaries.

Neither of these two factors is an exact total differential with respect to $s$ and $l$. But
\[
e^{i\int\frac{ds}{\mathrm{R}}}\left(ds+dl+i\,\frac{l\,ds}{\mathrm{R}}\right)
\]
is the total differential of
\[
le^{i\int\frac{ds}{\mathrm{R}}}+\int e^{i\int\frac{ds}{\mathrm{R}}}\,ds.
\]

Let us denote this function of $l$ and $s$ by $\mathrm{A}+i\mathrm{B}$, where $\mathrm{A}$ and $\mathrm{B}$ are real functions of $l$ and $s$. We shall have
\[
\begin{aligned}
d\mathrm{A}+i\,d\mathrm{B}&=e^{i\int\frac{ds}{\mathrm{R}}}\left(ds+dl+i\,\frac{l\,ds}{\mathrm{R}}\right),\\
d\mathrm{A}-i\,d\mathrm{B}&=e^{-i\int\frac{ds}{\mathrm{R}}}\left(ds+dl-i\,\frac{l\,ds}{\mathrm{R}}\right)
\end{aligned}
\]
and consequently
\[
ds_1^2=d\mathrm{A}^2+d\mathrm{B}^2,
\]
which proves, as we wished, that \emph{the surface is applicable to a plane}.

Carrying the calculation further will lead us to an interesting result. Put
\[
\int_0^s\frac{ds}{\mathrm{R}}=\sigma,
\]
and we shall then have for $\mathrm{A}$ and $\mathrm{B}$
\[
\begin{aligned}
\mathrm{A}&=l\cos\sigma+\int_0^s\cos\sigma\,ds,\\
\mathrm{B}&=l\sin\sigma+\int_0^s\sin\sigma\,ds.
\end{aligned}
\]

$\mathrm{A}$ and $\mathrm{B}$ represent the rectangular coordinates in the plane to which we apply the surface, and the preceding formulas completely solve the problem of applying the surface
\Folio{428}%
to the plane. Now consider the curve $\mathrm{C}_1$ we get by putting $l=0$. It corresponds to the cuspidal edge $\mathrm{C}$ of the developable surface. The equations of this curve $\mathrm{C}_1$ are
\[
\begin{aligned}
\mathrm{A}_1&=\int_0^s\cos\sigma\,ds,\\
\mathrm{B}_1&=\int_0^s\sin\sigma\,ds.
\end{aligned}
\]

The elementary arc $ds_1$ of $\mathrm{C}_1$ is equal to the arc $ds$ of $\mathrm{C}$, since
\[
ds_1^2=d\mathrm{A}_1^2+d\mathrm{B}_1^2=ds^2.
\]

We have already met these expressions for $\mathrm{A}_1$ and $\mathrm{B}_1$, when we calculated the coordinates of the points of a plane curve whose radius of curvature is given as a function of the arc (Chap.~XII, §~11).

We can conclude from this that the plane curve $\mathrm{C}_1$ and the space curve $\mathrm{C}$ have the same radii of curvature at corresponding points. Thus when we apply a developable surface to a plane, its cuspidal edge becomes a plane curve and the radii of curvature are preserved.

Finally, since
\[
\cos\sigma=\frac{d\mathrm{A}_1}{ds_1},\qquad
\sin\sigma=\frac{d\mathrm{B}_1}{ds_1},
\]
the generators of the surface become the tangents to the curve $\mathrm{C}_1$ in the plane. All these results are almost obvious from the geometry.

\Para{6.} Given the quadratic form
\[
ds^2=\mathrm{E}\,du^2+2\mathrm{F}\,du\,dv+\mathrm{G}\,dv^2,
\]
where $\mathrm{E}$, $\mathrm{F}$, $\mathrm{G}$ are functions of $u$ and $v$, let us see how to determine whether it corresponds to a developable surface, that is, whether we can reduce it to the form
\[
d\mathrm{X}^2+d\mathrm{Y}^2.
\]

If we express $ds^2$ as a product of two factors, which of course must be conjugate imaginaries, we can
\Folio{429}%
write
\[
ds^2=(a\,du+b\,dv)(a'\,du+b'\,dv)=(d\mathrm{X}+i\,d\mathrm{Y})(d\mathrm{X}-i\,d\mathrm{Y}).
\]

There must therefore be a factor $\mu$, a function of $u$ and $v$, such that
\[
\mu(a\,du+b\,dv)\qquad\text{and}\qquad \frac{1}{\mu}(a'\,du+b'\,dv)
\]
are exact total differentials. Put $\mu=e^f$. The equations
\[
\begin{aligned}
\frac{\partial(\mu a)}{\partial v}&=\frac{\partial(\mu b)}{\partial u},\\
\frac{\partial\left(\dfrac{1}{\mu}a'\right)}{\partial v}&=\frac{\partial\left(\dfrac{1}{\mu}b'\right)}{\partial u},
\end{aligned}
\]
become
\[
\begin{aligned}
a\,\frac{\partial f}{\partial v}-b\,\frac{\partial f}{\partial u}&=\frac{\partial b}{\partial u}-\frac{\partial a}{\partial v},\\
a'\,\frac{\partial f}{\partial v}-b'\,\frac{\partial f}{\partial u}&=\frac{\partial a'}{\partial v}-\frac{\partial b'}{\partial u}.
\end{aligned}
\]

They give us
\[
\frac{\partial f}{\partial u}\qquad\text{and}\qquad\frac{\partial f}{\partial v}
\]
as known functions of $u$ and $v$. Let $\dfrac{\partial f}{\partial u}=\mathrm{P}$, $\dfrac{\partial f}{\partial v}=\mathrm{Q}$. All we shall have to do now is check whether $\dfrac{\partial\mathrm{P}}{\partial v}=\dfrac{\partial\mathrm{Q}}{\partial u}$.

\Unit{15.II}
\begin{headc}
\textbf{II. --- Conformal representation of a plane on a plane.}
\end{headc}

\Para{7.} Consider two planes with rectangular coordinates $(x,y)$ and $(\mathrm{X},\mathrm{Y})$. We establish a correspondence between the points of these planes, say
\[
\begin{aligned}
\mathrm{X}&=\mathrm{P}(x,y),\\
\mathrm{Y}&=\mathrm{Q}(x,y).
\end{aligned}
\]

From what we saw in §~2, the necessary and sufficient condition for this transformation to \emph{preserve angles} is that
\[
d\mathrm{X}^2+d\mathrm{Y}^2=\lambda(dx^2+dy^2),
\]
\Folio{430}%
where $\lambda$ is independent of the differentials, that is, depends only on $x$ and $y$.

Let us write this condition more explicitly. It amounts to the two relations
\[
\left(\frac{\partial\mathrm{P}}{\partial x}\right)^2+\left(\frac{\partial\mathrm{Q}}{\partial x}\right)^2
=\left(\frac{\partial\mathrm{P}}{\partial y}\right)^2+\left(\frac{\partial\mathrm{Q}}{\partial y}\right)^2,
\]
\[
\frac{\partial\mathrm{P}}{\partial x}\,\frac{\partial\mathrm{P}}{\partial y}+\frac{\partial\mathrm{Q}}{\partial x}\,\frac{\partial\mathrm{Q}}{\partial y}=0.
\]

These are the two equations the functions $\mathrm{P}$ and $\mathrm{Q}$ must satisfy. We can simplify them, for the second gives
\[
\frac{\dfrac{\partial\mathrm{P}}{\partial x}}{\dfrac{\partial\mathrm{Q}}{\partial y}}
=\frac{\dfrac{\partial\mathrm{Q}}{\partial x}}{-\dfrac{\partial\mathrm{P}}{\partial y}};
\]
the common value of these ratios is
\[
\pm\frac{\sqrt{\left(\dfrac{\partial\mathrm{P}}{\partial x}\right)^2+\left(\dfrac{\partial\mathrm{Q}}{\partial x}\right)^2}}
{\sqrt{\left(\dfrac{\partial\mathrm{P}}{\partial y}\right)^2+\left(\dfrac{\partial\mathrm{Q}}{\partial y}\right)^2}},
\]
and, by the first equation, is equal to $\pm1$.

Thus we have either
\[
\frac{\partial\mathrm{P}}{\partial x}=\frac{\partial\mathrm{Q}}{\partial y},\qquad
\frac{\partial\mathrm{P}}{\partial y}=-\frac{\partial\mathrm{Q}}{\partial x},
\]
or
\[
\frac{\partial\mathrm{P}}{\partial x}=-\frac{\partial\mathrm{Q}}{\partial y},\qquad
\frac{\partial\mathrm{P}}{\partial y}=+\frac{\partial\mathrm{Q}}{\partial x},
\]
and to pass from the second system to the first, we need only change $\mathrm{Q}$ to $-\mathrm{Q}$. We can therefore confine ourselves to the first system
\[
\begin{aligned}
\frac{\partial\mathrm{P}}{\partial x}&=\frac{\partial\mathrm{Q}}{\partial y},\\
\frac{\partial\mathrm{P}}{\partial y}&=-\frac{\partial\mathrm{Q}}{\partial x}.
\end{aligned}
\]

We shall soon meet this system again. It plays a considerable part in Analysis. If $\mathrm{P}$ and $\mathrm{Q}$ satisfy these two relations, the transformation
\[
\mathrm{X}=\mathrm{P}(x,y),\qquad\mathrm{Y}=\mathrm{Q}(x,y)
\]
\Folio{431}%
preserves angles. Transformations of this type often go by the name of \emph{conformal representation} of a plane on a plane.

We have left aside the second system we found. Geometrically, we pass from the second system to the first by reflecting the transformed figure in the axis $\mathrm{OX}$.

\Para{8.} We shall find the following observation very useful later. Let $\mathrm{V}(x,y)$ be a function satisfying the equation
\[
\frac{\partial^2\mathrm{V}}{\partial x^2}+\frac{\partial^2\mathrm{V}}{\partial y^2}=0.
\]

If we make the conformal transformation
\[
x=\mathrm{P}(\mathrm{X},\mathrm{Y}),\qquad y=\mathrm{Q}(\mathrm{X},\mathrm{Y}),
\]
$\mathrm{V}$ becomes a function of $\mathrm{X}$ and $\mathrm{Y}$, and \emph{it satisfies the equation}
\[
\frac{\partial^2\mathrm{V}}{\partial\mathrm{X}^2}+\frac{\partial^2\mathrm{V}}{\partial\mathrm{Y}^2}=0.
\]

To see this we need only verify the relation
\[
\frac{\partial^2\mathrm{V}}{\partial\mathrm{X}^2}+\frac{\partial^2\mathrm{V}}{\partial\mathrm{Y}^2}
=\left[\left(\frac{\partial\mathrm{P}}{\partial\mathrm{X}}\right)^2+\left(\frac{\partial\mathrm{P}}{\partial\mathrm{Y}}\right)^2\right]
\left(\frac{\partial^2\mathrm{V}}{\partial x^2}+\frac{\partial^2\mathrm{V}}{\partial y^2}\right),
\]
by calculating the derivatives of a composite function according to the elementary rules. The reader will also verify that
\[
\left(\frac{\partial\mathrm{V}}{\partial\mathrm{X}}\right)^2+\left(\frac{\partial\mathrm{V}}{\partial\mathrm{Y}}\right)^2
=\left[\left(\frac{\partial\mathrm{P}}{\partial\mathrm{X}}\right)^2+\left(\frac{\partial\mathrm{P}}{\partial\mathrm{Y}}\right)^2\right]
\left[\left(\frac{\partial\mathrm{V}}{\partial x}\right)^2+\left(\frac{\partial\mathrm{V}}{\partial y}\right)^2\right].
\]

\Para{9.} We shall find an interesting example of a transformation that preserves angles by considering the system of confocal ellipses and hyperbolas
\[
\frac{x^2}{\lambda^2}+\frac{y^2}{\lambda^2-c^2}=1.
\]

If $\lambda^2>c^2$, we have an ellipse, and if $\lambda^2<c^2$, a hyperbola. Put
\Folio{432}%
$c=1$ and consider the curves
\[
\begin{array}{llrl}
\displaystyle\frac{x^2}{\lambda^2}+\frac{y^2}{\lambda^2-1}=1&
\quad\text{with}&\lambda^2>1\quad&\text{(ellipses)},\\\noalign{\vskip 5pt}
\displaystyle\frac{x^2}{\mu^2}+\frac{y^2}{\mu^2-1}=1&
& (0<\mu^2<1)\quad&\text{(hyperbolas)}.
\end{array}
\]

If we suppose that $x$ and $y$ are positive, each pair of values of $\lambda^2$ and $\mu^2$ determines a point $(x,y)$. In fact, solving the equations gives us
\[
\begin{aligned}
x^2&=\lambda^2\mu^2,\\
y^2&=(\lambda^2-1)(1-\mu^2),
\end{aligned}
\]
and it follows that
\[
dx^2+dy^2=(\lambda^2-\mu^2)\left(\frac{d\lambda^2}{\lambda^2-1}+\frac{d\mu^2}{1-\mu^2}\right).
\]

Now if we put
\[
\frac{d\lambda}{\sqrt{\lambda^2-1}}=d\alpha,\qquad
\frac{d\mu}{\sqrt{1-\mu^2}}=d\beta,
\]
we shall have
\[
dx^2+dy^2=m(d\alpha^2+d\beta^2);
\]
so the correspondence between $(x,y)$ and $(\alpha,\beta)$ preserves angles. We have, moreover,
\[
\begin{aligned}
\alpha&=\log\left(\lambda+\sqrt{\lambda^2-1}\right),\\
\beta&=\operatorname{arc\,sin}\mu,
\end{aligned}
\]
and consequently, replacing $\lambda$ and $\mu$ by their values in terms of $\alpha$ and $\beta$,
\[
\tag{3}
\left\{
\begin{aligned}
x&=\tfrac{1}{2}(e^\alpha+e^{-\alpha})\sin\beta,\\
y&=\tfrac{1}{2}(e^\alpha-e^{-\alpha})\cos\beta.
\end{aligned}
\right.
\]

The reader will verify that this transformation is of the second type.

When the point $(\alpha,\beta)$ moves in its plane along a line parallel to one of the axes, the point $(x,y)$ traces out an ellipse or a hyperbola. All these ellipses and hyperbolas are confocal. From this we shall easily deduce a remarkable property of the system, but let us begin by defining what Lamé means by isothermal curves.

\Folio{433}%
\Para{10.} It is shown in the mathematical theory of heat that if the points of a plane are in thermal equilibrium, that is, if the temperature $\mathrm{V}$ at each point is simply a function of its coordinates $x$ and $y$ and is independent of time, this function $\mathrm{V}(x,y)$ satisfies the equation
\[
\tag{4}
\frac{\partial^2\mathrm{V}}{\partial x^2}+\frac{\partial^2\mathrm{V}}{\partial y^2}=0.
\]

For a given state of thermal equilibrium, a family of curves
\[
\varphi(x,y)=\mathrm{const.}
\]
is said to be \emph{isothermal} if the temperature is the same at all the points of each of these curves. The temperature will, however, vary from one curve to another. For the curves $\varphi=\mathrm{C}$ to be isothermal, it is necessary and sufficient that there be a function of $\varphi$ satisfying equation (4), since $\mathrm{V}(x,y)$ must be a function of $\varphi$. Let us find the condition for this to be so. Put
\[
\mathrm{V}=\mathrm{V}(\varphi).
\]

Substitution in equation (4) gives
\[
\frac{d^2\mathrm{V}}{d\varphi^2}
\left[\left(\frac{\partial\varphi}{\partial x}\right)^2+\left(\frac{\partial\varphi}{\partial y}\right)^2\right]
+\frac{d\mathrm{V}}{d\varphi}
\left(\frac{\partial^2\varphi}{\partial x^2}+\frac{\partial^2\varphi}{\partial y^2}\right)=0,
\]
which we shall write
\[
\frac{\dfrac{d^2\mathrm{V}}{d\varphi^2}}{\dfrac{d\mathrm{V}}{d\varphi}}
=-\frac{\dfrac{\partial^2\varphi}{\partial x^2}+\dfrac{\partial^2\varphi}{\partial y^2}}
{\left(\dfrac{\partial\varphi}{\partial x}\right)^2+\left(\dfrac{\partial\varphi}{\partial y}\right)^2}.
\]

The left-hand side depends only on $\varphi$. The same must be true of the right-hand side. Now, given $\varphi$, we can form the right-hand side. A necessary condition for the family $\varphi=\mathrm{C}$ to be isothermal is that this right-hand side reduce to a function of $\varphi$. This condition is also sufficient, for if it holds, the preceding relation lets us find the function $\mathrm{V}(\varphi)$ by a quadrature.

Let us show that \emph{a transformation that preserves angles transforms
\Folio{434}%
a family of isothermal curves into another family of isothermal curves.}

Thus we make a transformation of $x$ and $y$ of the kind we considered above
\[
\begin{aligned}
x&=\mathrm{P}(\mathrm{X},\mathrm{Y}),\\
y&=\mathrm{Q}(\mathrm{X},\mathrm{Y});
\end{aligned}
\]
we have a family of isothermal curves
\[
\varphi(x,y)=\mathrm{C};
\]
it is transformed into the family
\[
\Phi(\mathrm{X},\mathrm{Y})=\mathrm{C}:
\]
we must show that the family $\Phi=\mathrm{C}$ is isothermal too.

Indeed, we saw (§~8) that
\[
\frac{\partial^2\Phi}{\partial\mathrm{X}^2}+\frac{\partial^2\Phi}{\partial\mathrm{Y}^2}
=\left[\left(\frac{\partial\mathrm{P}}{\partial\mathrm{X}}\right)^2+\left(\frac{\partial\mathrm{P}}{\partial\mathrm{Y}}\right)^2\right]
\left(\frac{\partial^2\varphi}{\partial x^2}+\frac{\partial^2\varphi}{\partial y^2}\right),
\]
and that
\[
\left(\frac{\partial\Phi}{\partial\mathrm{X}}\right)^2+\left(\frac{\partial\Phi}{\partial\mathrm{Y}}\right)^2
=\left[\left(\frac{\partial\mathrm{P}}{\partial\mathrm{X}}\right)^2+\left(\frac{\partial\mathrm{P}}{\partial\mathrm{Y}}\right)^2\right]
\left[\left(\frac{\partial\varphi}{\partial x}\right)^2+\left(\frac{\partial\varphi}{\partial y}\right)^2\right];
\]
so, on dividing,
\[
\frac{\dfrac{\partial^2\Phi}{\partial\mathrm{X}^2}+\dfrac{\partial^2\Phi}{\partial\mathrm{Y}^2}}
{\left(\dfrac{\partial\Phi}{\partial\mathrm{X}}\right)^2+\left(\dfrac{\partial\Phi}{\partial\mathrm{Y}}\right)^2}
=\frac{\dfrac{\partial^2\varphi}{\partial x^2}+\dfrac{\partial^2\varphi}{\partial y^2}}
{\left(\dfrac{\partial\varphi}{\partial x}\right)^2+\left(\dfrac{\partial\varphi}{\partial y}\right)^2}.
\]

If, then, the right-hand side is a function of $\varphi$, we can be sure that the left-hand side will be a function of $\varphi$ and consequently of $\Phi$. The curves $\Phi=\mathrm{C}$ are therefore isothermal.

\Para{11.} Let us return to the confocal ellipses and hyperbolas we studied in §~9. The transformation (3), which preserves angles, transforms these ellipses and hyperbolas into two systems of straight lines
\[
\alpha=\mathrm{const.},\qquad\beta=\mathrm{const.}
\]

\Folio{435}%
Now these systems of straight lines are obviously isothermal systems. Thus we have the following theorem of Lamé.

\emph{Confocal ellipses and hyperbolas form a system of orthogonal and isothermal curves.}

\Unit{15.III}
\begin{headc}
\textbf{III. --- Some examples of conformal representation.\\ On linear substitutions.}
\end{headc}

\Para{12.} The theory of functions of a complex variable will give us systems of functions $\mathrm{P}(x,y)$ and $\mathrm{Q}(x,y)$ with which we can construct a conformal representation. Without anticipating the general considerations that belong at the beginning of Volume II, let us simply take a rational fraction of $z$, $\mathrm{F}(z)$, with real or imaginary quantities as the coefficients of this rational function. If we now set
\[
z=x+iy\qquad (i=\sqrt{-1});
\]
we can write $\mathrm{F}(z)$ in the form
\[
\mathrm{P}(x,y)+i\mathrm{Q}(x,y),
\]
where $\mathrm{P}$ and $\mathrm{Q}$ are real rational functions of $x$ and $y$. Now, differentiating both sides of the identity
\[
\mathrm{F}(z)=\mathrm{P}(x,y)+i\mathrm{Q}(x,y)
\]
first with respect to $x$ and then with respect to $y$, we have
\[
\begin{aligned}
\mathrm{F}'(z)&=\frac{\partial \mathrm{P}}{\partial x}+i\frac{\partial \mathrm{Q}}{\partial x},\\
i\mathrm{F}'(z)&=\frac{\partial \mathrm{P}}{\partial y}+i\frac{\partial \mathrm{Q}}{\partial y}.
\end{aligned}
\]
From this we conclude that
\[
i\left(\frac{\partial \mathrm{P}}{\partial x}+i\frac{\partial \mathrm{Q}}{\partial x}\right)=\frac{\partial \mathrm{P}}{\partial y}+i\frac{\partial \mathrm{Q}}{\partial y}
\]
and hence
\[
\begin{aligned}
\frac{\partial \mathrm{P}}{\partial x}&=\frac{\partial \mathrm{Q}}{\partial y},\\
\frac{\partial \mathrm{P}}{\partial y}&=-\frac{\partial \mathrm{Q}}{\partial x}.
\end{aligned}
\]
The transformation
\[
\mathrm{X}=\mathrm{P}(x,y),\qquad \mathrm{Y}=\mathrm{Q}(x,y)
\]
\Folio{436}%
will therefore preserve angles. If we set $\mathrm{X}+i\mathrm{Y}=\mathrm{Z}$, we can express this transformation by the single equation $\mathrm{Z}=\mathrm{F}(z)$.

\Para{13.} We shall study the particularly simple case in which
\[
\mathrm{F}(z)=\frac{az+b}{cz+d}\qquad (ad-bc\ne 0),
\]
where $a$, $b$, $c$, $d$ are four real or imaginary constants. We then have the linear substitution expressed by the equation
\[
\tag{5} \mathrm{Z}=\frac{az+b}{cz+d},
\]
which makes the point $(\mathrm{X},\mathrm{Y})$ correspond to the point $(x,y)$. Let us show that this transformation has a geometric interpretation.

Let us first consider the substitution
\[
\mathrm{Z}=az.
\]
If we set
\[
\mathrm{Z}=\mathrm{R}e^{i\Omega},\qquad z=re^{i\omega},\qquad a=ke^{i\alpha},
\]
we shall have
\[
\mathrm{R}=kr,\qquad \Omega=\omega+\alpha.
\]

To find the image of a point or, more generally, of a figure, we need only apply a homothety about the origin with ratio $k$ and rotate the result through an angle $\alpha$ about the origin.

A second special case, simpler still, is the one in which
\[
\mathrm{Z}=z+b;
\]
the transformation is plainly equivalent to a translation equal and parallel to the line joining the origin to the point representing the imaginary quantity $b$.

Let us pause over one more special case, that in which
\[
\mathrm{Z}=\frac{1}{z}.
\]
We then have
\[
\mathrm{R}=\frac{1}{r},\qquad \Omega=-\omega.
\]
\Folio{437}%
The point $(\mathrm{X},\mathrm{Y})$ is therefore the reflection in $\mathrm{O}x$ of the image of $(x,y)$ by inversion $(\mathrm{R}r=1)$.

It is easy to see that we can get the general transformation
\[
\mathrm{Z}=\frac{az+b}{cz+d}
\]
by combining the preceding transformations. Indeed, we can write
\[
\mathrm{Z}=p+\frac{1}{cz+d}.
\]

If, then, we carry out the successive transformations
\[
\begin{aligned}
z'&=cz,\\
z''&=z'+d,\\
z'''&=\frac{1}{z''},\\
\mathrm{Z}&=p+z''',
\end{aligned}
\]
one after another, we shall have the transformation we wanted, using only the special cases just given.

\Para{14.} \emph{The transformation (5) takes one circle into another.} The proof is immediate, since each of the component transformations takes a circle into a circle. For a homothety and a translation this is obvious, and for inversion it is a well-known theorem. It is also easy to prove the proposition directly. To do so, let us start with a form of the equation of the circle that is often useful. From now on, as a general rule, we shall denote the complex conjugate of a quantity by the same letter with the subscript zero. Thus
\[
\mathrm{A}=\alpha+i\beta,\qquad \mathrm{A}_0=\alpha-i\beta.
\]

With this convention we can write the equation of any circle as
\[
\tag{6} zz_0+\mathrm{A}z+\mathrm{A}_0z_0+\mathrm{B}=0\qquad (z=x+iy),
\]
where $\mathrm{A}$ is a complex quantity and $\mathrm{B}$ is real. This equation
\Folio{438}%
is in fact equivalent to
\[
x^2+y^2+2\alpha x-2\beta y+\mathrm{B}=0.
\]

If, then, we wish to find the image of the circle (6) under the substitution (5), we need only replace $z$ by its value in terms of $\mathrm{Z}$. Now for $z$ we have an expression of the same form
\[
z=\frac{a'\mathrm{Z}+b'}{c'\mathrm{Z}+d'},
\]
and on substituting in (6) the relation becomes
\[
\mathrm{ZZ}_0+\mathrm{A}'\mathrm{Z}+\mathrm{A}'_0\mathrm{Z}_0+\mathrm{B}'=0,
\]
where $\mathrm{B}'$ is real. So this again will be the equation of a circle.

\Para{15.} We shall now take a still more special case by supposing that $a$, $b$, $c$, $d$ are real and that, in addition,
\[
ad-bc=1.
\]

Substitutions of this form occur in several important theories. We shall denote the substitution
\[
z'=\frac{az+b}{cz+d}
\]
by
\[
\left(z,\frac{az+b}{cz+d}\right),
\]
which means that we replace $z$ by $\dfrac{az+b}{cz+d}$.

This substitution takes the half-plane above the axis $\mathrm{O}x$ of real quantities into itself, that is, to every point of this half-plane there corresponds a point of the same half-plane. Indeed, from the equation
\[
\mathrm{X}+i\mathrm{Y}=\frac{a(x+iy)+b}{c(x+iy)+d},
\]
we find at once that
\[
\mathrm{Y}=\frac{y}{(cx+d)^2+c^2y^2}\,:
\] $\mathrm{Y}$ therefore has the same sign as $y$. To a point on the axis $\mathrm{O}x$ there corresponds a point on the same line. The substitution will
\Folio{439}%
obviously also take the half-plane below $\mathrm{O}x$ into itself. From now on we shall consider only the upper half-plane, that is, the points for which $y>0$.

Consider a circle with its center on $\mathrm{O}x$ and therefore orthogonal to this line. The substitution will take it into another circle, which must be orthogonal to the image of $\mathrm{O}x$, that is, to $\mathrm{O}x$. Hence the new circle will again have its center on the axis of $x$. In particular, every straight line perpendicular to $\mathrm{O}x$ will go into such a circle.

\Para{16.} Consider an infinite sequence of substitutions, all of the form
\[
\left(z,\frac{az+b}{cz+d}\right)
\] ($a$, $b$, $c$, $d$ real and $ad-bc=1$). We say \emph{they form a group} if, whenever we take any two substitutions in the sequence and perform them in succession, we come back to a substitution in the sequence. Most of the work has dealt with the case in which we can get all these substitutions by composing a finite number of them, that is, by taking a product of any number of positive or negative powers of a fixed finite set of substitutions. By a positive power of a substitution we mean that substitution performed a certain number of times in succession. To define the negative powers we need only define the power $-1$ of a substitution. If $\mathrm{S}$ denotes a substitution, we understand by $\mathrm{S}^{-1}$ the inverse substitution giving $z'$ in terms of $z$ by the relation
\[
z=\frac{az'+b}{cz'+d},
\]
so that if we perform the substitution $\mathrm{S}$ followed by the substitution $\mathrm{S}^{-1}$, we come back to the identity substitution $(z,z)$.

The group so formed is said to be \emph{discontinuous} in the half-plane if, for any point $\mathrm{A}$ of this half-plane off the real axis, there is no substitution in the group that takes $\mathrm{A}$ into a point different from $\mathrm{A}$ and at a distance from it less than a quantity given in advance, however small. Mr.~Poincaré developed the theory of these groups, which he called
\Folio{440}%
\emph{Fuchsian groups}\footnote{H. \textsc{Poincaré}, \emph{Théorie des groupes fuchsiens} (\emph{Acta mathematica}, vol.~I).}, and gave the general law of their formation.

It was in the theory of elliptic functions that the first Fuchsian group came to light long ago. Mr.~Hermite investigated this group, made up of the substitutions
\[
\left(z,\frac{az+b}{cz+d}\right),
\] \emph{where $a$, $b$, $c$, $d$ are integers} (\emph{Mémoire sur la théorie des équations modulaires}). Mr.~Klein made a complete study of linear groups with integral coefficients in his memorable studies of modular functions. It is of the greatest interest for the theory of the transformation of elliptic functions\footnote{F. \textsc{Klein}, \emph{Vorlesungen über die Theorie der elliptischen Modulfunctionen}.}.

\Para{17.} We shall confine ourselves to a few essential remarks on the \emph{group} formed by the substitutions
\[
\left(z,\frac{az+b}{cz+d}\right),
\]
where $a$, $b$, $c$, $d$ are any four real integers satisfying the relation $ad-bc=1$.

First we must show that this group really is \emph{discontinuous}. Since the relation
\[
\mathrm{Z}=\frac{az+b}{cz+d}
\]
gives
\[
\mathrm{Y}=\frac{y}{(cx+d)^2+c^2y^2},
\]
we see that if
\[
|\mathrm{Y}-y|<\varepsilon,
\]
the denominator
\[
(cx+d)^2+c^2y^2
\]
is less than $\dfrac{y}{y-\varepsilon}$. The integers $c$ and $d$ can therefore take
\Folio{441}%
only a limited number of values. On the other hand, if
\[
\frac{az+b}{cz+d}=z+\eta,
\]
where $|\eta|$, like $\varepsilon$, is less than some fixed very small number,
\[
\operatorname{mod}(az+b)
\]
will not exceed a bound that is easy to calculate. So $a$ and $b$ too can take only a limited number of values. Since there are only finitely many substitutions to consider, no substitution can take $z$ into a value that differs from it by as little as we please. \emph{The group is therefore discontinuous.}

It is essential to this argument that $y$ differ from zero, that is, that the point $z$ lie off the real axis.

For points on the real axis, on the contrary, the group is not discontinuous. We can easily see this by considering the substitution of the group
\[
\mathrm{Z}=\frac{(1+ac)z-a^2}{c^2z+1-ac},
\]
where $a$ and $c$ denote any two integers. We can write this substitution as
\[
\frac{1}{c\mathrm{Z}-a}=\frac{1}{cz-a}+c.
\]

If, then, we start from an arbitrary point $z$ and repeat this substitution infinitely many times, we shall have infinitely many points tending to the point
\[
\mathrm{Z}=\frac{a}{c}.
\]

Now if $z$ is real, all the points we get in this way are real. Hence in the neighborhood of $\dfrac{a}{c}$ we have infinitely many corresponding points, contrary to the hypothesis that the group is discontinuous on the real axis.

\Para{18.} The discontinuous group we have just studied leads us to divide the half-plane into infinitely many triangles. It is this interesting
\Folio{442}%
result that I should like to point out. I shall connect it with the arithmetical theory of the reduction of definite quadratic forms. We must therefore first digress a little to introduce, with Lagrange, the notion of a \emph{reduced quadratic form}.

Consider a quadratic form
\[
f(x,y)=ax^2+2bxy+cy^2,
\]
where $a$, $b$, $c$ are any real quantities satisfying the inequalities
\[
a>0,\qquad c>0,\qquad b^2-ac<0,
\]
which we express by saying that the form is \emph{positive definite}.

Imagine making all the substitutions in $x$ and $y$ with positive or negative \emph{integral coefficients}
\[
\left.\begin{aligned}
x&=\alpha x'+\beta y'\\
y&=\gamma x'+\delta y'
\end{aligned}\right\}\qquad(\alpha\delta-\beta\gamma=1);
\]
we shall thus have infinitely many quadratic forms, said to be \emph{equivalent} to the first, in which the coefficients of $x^2$ and $y^2$ are obviously positive and the discriminant is the same.

Among all these equivalent forms we wish to find one or more with special properties.

To this end let us first take, from the set of equivalent forms, those in which the coefficient of $x^2$ is as small as possible. From the forms we have set aside, let us now take the form or forms in which the coefficient of $y^2$ is itself as small as possible. We shall show that if we call such a form
\[
\mathrm{F}=\mathrm{A}x^2+2\mathrm{B}xy+\mathrm{C}y^2
\]
we necessarily have
\[
\tag{7} \mathrm{A}\le \mathrm{C},\qquad 2|\mathrm{B}|\le \mathrm{A}.
\]

The first inequality is obvious, since if it did not hold we need only make the substitution
\[
x=-y',\qquad y=x'
\]
to get a form in which the coefficient of $x'^2$ would be smaller than that of $x^2$ in $\mathrm{F}$, contrary to our hypothesis.

\Folio{443}%
To prove the second inequality let us make the substitution
\[
\left.\begin{aligned}
x&=x'-\mu y'\\
y&=y'
\end{aligned}\right\}\qquad(\mu\ \text{any integer}),
\]
and the form will become
\[
\mathrm{A}(x'^2-2\mu y'x'+\mu^2y'^2)+2\mathrm{B}y'(x'-\mu y')+\mathrm{C}y'^2;
\]
so we have
\[
\mathrm{C}-2\mathrm{B}\mu+\mathrm{A}\mu^2\ge \mathrm{C},
\]
which implies
\[
2|\mathrm{B}|\le \mathrm{A}.
\]

The coefficients of the forms $\mathrm{F}$ will therefore satisfy the two inequalities (7). We call forms that satisfy these conditions \emph{reduced forms}.

If we set
\[
\mathrm{B}^2-\mathrm{AC}=-\mathrm{D}\qquad(\mathrm{D}>0),
\]
we have, for a reduced form,
\[
\mathrm{A}^2\le \mathrm{AC},\qquad 4\mathrm{B}^2\le \mathrm{A}^2\le \mathrm{AC};
\]
and so
\[
3\mathrm{B}^2\le \mathrm{AC}-\mathrm{B}^2=\mathrm{D}.
\]
Thus
\[
|\mathrm{B}|\le\sqrt{\frac{\mathrm{D}}{3}}\qquad\text{and}\qquad \mathrm{A}^2\le \mathrm{AC}=\mathrm{AC}-\mathrm{B}^2+\mathrm{B}^2;
\]
and hence
\[
\mathrm{A}\le\sqrt{\frac{4}{3}\mathrm{D}}.
\]

We thus have bounds for the coefficients $\mathrm{A}$ and $\mathrm{B}$ in terms of the discriminant $\mathrm{D}$, which is the same for all the equivalent forms.

We shall prove that a system of equivalent quadratic forms generally contains \emph{only one form} satisfying the conditions (7). For suppose there are two equivalent forms satisfying these conditions
\[
\mathrm{A}x^2+2\mathrm{B}xy+\mathrm{C}y^2\qquad\text{and}\qquad \mathrm{A}'x^2+2\mathrm{B}'xy+\mathrm{C}'y^2,
\]
for which we have simultaneously
\[
\begin{aligned}
\mathrm{A}&\le \mathrm{C}, & 2|\mathrm{B}|&\le \mathrm{A},\\
\mathrm{A}'&\le \mathrm{C}', & 2|\mathrm{B}'|&\le \mathrm{A}'.
\end{aligned}
\]

\Folio{444}%
Let $\mathrm{A}'$ be the smaller of the quantities $\mathrm{A}$ and $\mathrm{A}'$. We may then write
\[
\mathrm{A}'\le \mathrm{A},
\]
from which we conclude that
\[
\mathrm{AA}'\le\frac{4}{3}\mathrm{D}.
\]

I suppose that the substitution with integral coefficients
\[
(x,\,y,\,\alpha x+\beta y,\,\gamma x+\delta y)\qquad(\alpha\delta-\beta\gamma=1)
\]
takes the first form into the second. We have
\[
\begin{aligned}
\mathrm{A}'&=\mathrm{A}\alpha^2+2\mathrm{B}\alpha\gamma+\mathrm{C}\gamma^2,\\
\mathrm{B}'&=\mathrm{A}\alpha\beta+\mathrm{B}(\alpha\delta+\beta\gamma)+\mathrm{C}\gamma\delta.
\end{aligned}
\]

Now
\[
\mathrm{AA}'=(\mathrm{A}\alpha+\mathrm{B}\gamma)^2+\mathrm{D}\gamma^2,
\]
and since
\[
\mathrm{AA}'\le\frac{4}{3}\mathrm{D},
\]
it follows that
\[
\text{either}\quad\gamma=0,\qquad\text{or}\quad\gamma=\pm1.
\]

$1^\circ$ Let us first take the case $\gamma=0$. Then $\alpha=\delta=\pm1$ and so
\[
\mathrm{A}=\mathrm{A}',\qquad \mathrm{B}'=\pm \mathrm{A}\beta+\mathrm{B}.
\]
Now
\[
|\mathrm{B}'|\le\frac{\mathrm{A}'}{2}=\frac{\mathrm{A}}{2}\qquad\text{and}\qquad |\mathrm{B}|\le\frac{\mathrm{A}}{2}.
\]

For $\mathrm{B}'-\mathrm{B}=\pm \mathrm{A}\beta$ to hold, the only possible values of $\beta$ are $0$, $\pm1$.

If $\beta=0$, we have $\mathrm{B}'=\mathrm{B}$, and the forms coincide.

If $\beta=\pm1$, we have $\mathrm{B}'=-\mathrm{B}=\pm\dfrac{\mathrm{A}}{2}$, which gives the two forms
\[
\mathrm{A}x^2\pm \mathrm{A}xy+\mathrm{C}y^2,\qquad \mathrm{A}x^2\mp \mathrm{A}xy+\mathrm{C}y^2.
\]

$2^\circ$ Suppose now that $\gamma=\pm1$. In the calculations that follow, the upper signs will correspond to the case $\gamma=+1$, the lower signs to $\gamma=-1$. We shall have
\[
\mathrm{A}'=\mathrm{A}\alpha^2\pm2\mathrm{B}\alpha+\mathrm{C};
\]
now
\[
\mathrm{A}'\le \mathrm{A}\le \mathrm{C},
\]
\Folio{445}%
so
\[
\mathrm{A}\alpha^2\pm2\mathrm{B}\alpha\le0,
\]
and since
\[
2|\mathrm{B}|\le \mathrm{A},
\]
which implies
\[
\mathrm{A}\alpha^2\pm2\mathrm{B}\alpha\ge0,
\]
it follows that
\[
\mathrm{A}\alpha^2\pm2\mathrm{B}\alpha=0,
\]
and hence
\[
\mathrm{A}'=\mathrm{C},\qquad\text{hence}\qquad \mathrm{A}=\mathrm{A}'=\mathrm{C}.
\]

The relation $\mathrm{A}\alpha^2\pm2\mathrm{B}\alpha=0$ implies either $\alpha=0$ or $\alpha^2=1$, since $2|\mathrm{B}|\le \mathrm{A}$.

\emph{If $\alpha$ equals zero}, we find, on referring back to the value of $\mathrm{B}'$,
\[
\mathrm{B}'+\mathrm{B}=\pm \mathrm{A}\delta,
\]
and since
\[
|\mathrm{B}'|\le\frac{\mathrm{A}}{2},\qquad |\mathrm{B}|\le\frac{\mathrm{A}}{2},
\]
it follows that we have
\[
\text{either}\quad\delta^2=0,\qquad\text{or}\quad\delta^2=1.
\]

In the first case, the form $(\mathrm{A}',\mathrm{B}',\mathrm{C}')$ differs from the form $(\mathrm{A},\mathrm{B},\mathrm{C})$ only in the sign of the second coefficient.

In the second case the relation
\[
\mathrm{B}'^2-\mathrm{A}'\mathrm{C}'=\mathrm{B}^2-\mathrm{AC}
\]
gives
\[
(-\mathrm{B}\pm \mathrm{A}\delta)^2-\mathrm{AC}'=\mathrm{B}^2-\mathrm{AC},
\]
from which we deduce
\[
\mathrm{C}'=2\mathrm{A}\mp2\mathrm{B}\delta=2(\mathrm{A}\mp \mathrm{B}\delta).
\]
Now
\[
\mathrm{B}'=-\mathrm{B}\pm \mathrm{A}\delta
\]
and hence
\[
\mathrm{C}'=\pm2\mathrm{B}'\delta\qquad(\text{since}\;\delta^2=1).
\]

But since the form $(\mathrm{A}',\mathrm{B}',\mathrm{C}')$ is reduced, we have
\[
\mathrm{C}'\ge \mathrm{A}'
\]
and hence
\[
\pm2\mathrm{B}'\delta\ge \mathrm{A}'.
\]

This inequality is impossible since $2|\mathrm{B}'|\le \mathrm{A}'$. Thus,
\Folio{446}%
in the form $(\mathrm{A}',\mathrm{B}',\mathrm{C}')$, we have
\[
2|\mathrm{B}'|=\mathrm{A}'.
\]

\emph{If $\alpha^2$ equals unity}, we have
\[
2\mathrm{B}=\mp \mathrm{A}\alpha.
\]

Referring back to the value of $\mathrm{B}'$, we find
\[
\mathrm{B}'+\mathrm{B}=\mathrm{A}\alpha\beta,
\]
and since
\[
|\mathrm{B}|\le\frac{\mathrm{A}}{2},\qquad |\mathrm{B}'|\le\frac{\mathrm{A}}{2},
\]
we can only have $\beta=0$ or $\beta^2=1$.

In the first case the form $(\mathrm{A}',\mathrm{B}',\mathrm{C}')$ differs from $(\mathrm{A},\mathrm{B},\mathrm{C})$ only in the change of sign of the middle term.

In the second case, since here $|\mathrm{B}|=\dfrac{\mathrm{A}}{2}$, we shall have
\[
2|\mathrm{B}'|=\mathrm{A}'.
\]

This is the same conclusion as before.

This discussion leads to the following conclusion. \emph{In a system of equivalent positive definite forms there is only one reduced form}
\[
\mathrm{A}x^2+2\mathrm{B}xy+\mathrm{C}y^2,
\] \emph{except in the case in which}
\[
\text{either}\quad \mathrm{A}=\mathrm{C},\qquad\text{or}\quad2|\mathrm{B}|=\mathrm{A}.
\]

The calculation above shows us how to construct the equivalent reduced forms in these cases.

\Para{19.} Let us now return to the group of linear substitutions
\[
\left(z,\frac{az+b}{cz+d}\right)\qquad(ad-bc=1),
\]
where $a$, $b$, $c$, $d$ are integers. Here is how I shall connect the study of this group with the theory of the reduction of quadratic forms set out in the preceding paragraph. If we set
\[
z=x+iy,
\]
\Folio{447}%
the real part of $\dfrac{az+b}{cz+d}$ will be
\[
\frac{ac(x^2+y^2)+(ad+bc)x+bd}{c^2(x^2+y^2)+2cdx+d^2},
\]
and the square of its absolute value is equal to
\[
\frac{a^2(x^2+y^2)+2abx+b^2}{c^2(x^2+y^2)+2cdx+d^2}.
\]

I consider the quadratic form in the indeterminates $\mathrm{X}$ and $\mathrm{Y}$
\[
\tag{F} \mathrm{X}^2+2x\mathrm{XY}+(x^2+y^2)\mathrm{Y}^2,
\]
where $x$, $y$ have fixed values $(y>0)$. If we apply to this form the substitution
\[
(\mathrm{X},\,\mathrm{Y},\,d\mathrm{X}+b\mathrm{Y},\,c\mathrm{X}+a\mathrm{Y}),
\]
it becomes
\[
\begin{aligned}
&[c^2(x^2+y^2)+2cdx+d^2]\mathrm{X}^2\\
&\qquad+2[(x^2+y^2)ac+(ad+bc)x+bd]\mathrm{XY}\\
&\qquad+[a^2(x^2+y^2)+2abx+b^2]\mathrm{Y}^2.
\end{aligned}
\]

Now we can choose the integers $a$, $b$, $c$, $d$ $(ad-bc=1)$ so that this form is reduced. We shall then have
\[
\begin{gathered}
c^2(x^2+y^2)+2cdx+d^2<a^2(x^2+y^2)+2abx+b^2,\\
-\frac{1}{2}<\frac{(x^2+y^2)ac+(ad+bc)x+bd}{c^2(x^2+y^2)+2cdx+d^2}<\frac{1}{2}.
\end{gathered}
\]

Thus if we choose the integers $a$, $b$, $c$, $d$ suitably, the absolute value of $\dfrac{az+b}{cz+d}$ will be greater than unity, and its real part will lie between $-\dfrac{1}{2}$ and $+\dfrac{1}{2}$.

We may also say that \emph{to every point $z$ of the half-plane there corresponds, by a suitable substitution of the group, a point in the triangle formed in the half-plane by the straight lines $x=\dfrac{1}{2}$, $x=-\dfrac{1}{2}$ and the circle $x^2+y^2=1$}. The third vertex of this curvilinear triangle is at infinity in the direction of $\mathrm{O}y$. We call this triangle the \emph{fundamental} polygon of the group.

\emph{Moreover, in general only one point
\Folio{448}%
in the preceding triangle corresponds to the point $z$.} Indeed, if the point $(x,y)$ lies inside the triangle (and not on its perimeter), the quadratic form $\mathrm{F}$ is a reduced form, and by the theorem of the preceding paragraph no other equivalent form is reduced.

The points on the perimeter of the triangle correspond in pairs under a substitution of the group.

The substitution
\[
(z,\,z+1)
\]
takes the side $\mathrm{BB}'$ into the side $\mathrm{CC}'$, and the substitution
\[
\left(z,-\frac{1}{z}\right)
\]
takes the arc $\widehat{\mathrm{AB}}$ into the arc $\widehat{\mathrm{AC}}$ (\emph{fig.}~21).

If we make conformal representations of the preceding \emph{fundamental} triangle, using all the substitutions of the group, we shall get infinitely many curvilinear triangles whose sides are arcs of circles normal to $\mathrm{O}x$.
\begin{center}
{\small Fig.~21.}\par\nobreak\vspace{0.15em}
\begin{tikzpicture}[x=1.5cm,y=1.5cm,line cap=round,line join=round]
\begin{scope}
\clip (-0.5,3.5)--(-0.5,{sqrt(3)/2}) arc[start angle=120,end angle=60,radius=1]--(0.5,3.5)--cycle;
\foreach \s in {0.26,0.37,...,4.11}{\draw[line width=0.28pt] (-0.52,{\s-0.52})--(0.52,{\s+0.52});}
\end{scope}
\draw[line width=0.4pt] (-2.10,0)--(3.08,0);
\draw[line width=0.4pt] (0,-0.65)--(0,3.88);
\draw[line width=0.4pt] (-1,0) arc[start angle=180,end angle=0,radius=1];
\draw[line width=0.4pt] (-0.5,0)--(-0.5,{sqrt(3)/2}) (0.5,0)--(0.5,{sqrt(3)/2});
\draw[line width=1.05pt] (-0.5,3.5)--(-0.5,{sqrt(3)/2}) arc[start angle=120,end angle=60,radius=1]--(0.5,3.5);
\node[below left,inner sep=1pt] at (0,0) {$\mathrm{O}$};
\node[below,inner sep=2pt] at (-0.54,0) {$-\frac{1}{2}$};
\node[below,inner sep=2pt] at (0.45,0) {$+\frac{1}{2}$};
\node[below left,inner sep=1pt] at (3.08,0) {$x$};
\node[right,inner sep=1pt] at (0,3.62) {$y$};
\node[above right,inner sep=1pt] at (0,1.02) {$\mathrm{A}$};
\node[above left,inner sep=1.2pt] at (-0.5,{sqrt(3)/2}) {$\mathrm{B}$};
\node[above right,inner sep=1.2pt] at (0.5,{sqrt(3)/2}) {$\mathrm{C}$};
\node[left,inner sep=1.5pt] at (-0.5,3.37) {$\mathrm{B}'$};
\node[right,inner sep=1.5pt] at (0.5,3.37) {$\mathrm{C}'$};
\end{tikzpicture}
\end{center}
Any points two of these triangles have in common must lie on their perimeters. Indeed, if it were otherwise, such a common point, according as we considered it as belonging to
\Folio{449}%
one or the other of these triangles, would correspond to two points in the \emph{interior} of the fundamental triangle. This is impossible, since no two points inside this last triangle can correspond to each other under a substitution of the group. \emph{The half-plane is thus divided into infinitely many curvilinear triangles}, and any two of these triangles are conformal representations of each other\footnote{Besides the work of Mr.~Klein already cited, one may consult Mr.~Dedekind's memoir on this subject, \emph{Ueber die elliptischen Modul-Functionen} (\emph{Journal de Crelle}, vol.~83).}.

\Para{20.} The point of view I took above to connect the theory of the substitution
\[
\left(z,\frac{az+b}{cz+d}\right)
\]
with the theory of quadratic forms can be extended to give the substitutions of a \emph{half-space}, analogous to the preceding substitutions\footnote{E. \textsc{Picard}, \emph{Sur un groupe de transformations des points de l'espace situés du même côté d'un plan} (\emph{Bulletin de la Société mathématique}, 1884).}.

First we must show how Mr.~Hermite generalized the notion of a quadratic form by considering quadratic forms in conjugate indeterminates. Mr.~Hermite gives this name to forms such as
\[
\mathrm{AXX}_0+\mathrm{BXY}_0+\mathrm{B}_0\mathrm{X}_0\mathrm{Y}+\mathrm{CYY}_0,
\]
in which $\mathrm{X}$ and $\mathrm{X}_0$, like $\mathrm{Y}$ and $\mathrm{Y}_0$, are two conjugate complex variables. The coefficients $\mathrm{A}$ and $\mathrm{C}$ are real, and $\mathrm{B}_0$ is the conjugate of $\mathrm{B}$. If we apply to $\mathrm{X}$ and $\mathrm{Y}$ a substitution
\[
\begin{aligned}
\mathrm{X}&=d\mathrm{X}'+b\mathrm{Y}',\\
\mathrm{Y}&=c\mathrm{X}'+a\mathrm{Y}',
\end{aligned}
\]
where $a$, $b$, $c$, $d$ are complex quantities, and if we take care to apply to $\mathrm{X}_0$ and $\mathrm{Y}_0$ the conjugate substitution
\[
\begin{aligned}
\mathrm{X}_0&=d_0\mathrm{X}'_0+b_0\mathrm{Y}'_0,\\
\mathrm{Y}_0&=c_0\mathrm{X}'_0+a_0\mathrm{Y}'_0,
\end{aligned}
\]
\Folio{450}%
the given form goes into another of the same kind. Here again there is an invariant analogous to that of real forms, namely the expression
\[
\mathrm{BB}_0-\mathrm{AC}.
\]

When this expression is negative and $\mathrm{A}>0$, $\mathrm{C}>0$, we again call the form \emph{positive definite}.

With these remarks in mind I consider the following form, which will take the place of the form $\mathrm{F}$ of §~19,
\[
\mathrm{XX}_0+x\mathrm{XY}_0+x_0\mathrm{X}_0\mathrm{Y}+(xx_0+y^2)\mathrm{YY}_0,
\]
where $x$ denotes an arbitrary complex quantity and $y$ a positive real quantity.

The substitution with arbitrary complex coefficients
\[
(\mathrm{X},\,\mathrm{Y},\,d\mathrm{X}+b\mathrm{Y},\,c\mathrm{X}+a\mathrm{Y})\qquad(ad-bc=1)
\]
takes it into
\[
\mathrm{A}'\mathrm{XX}_0+\mathrm{B}'\mathrm{XY}_0+\mathrm{B}'_0\mathrm{X}_0\mathrm{Y}+\mathrm{C}'\mathrm{YY}_0,
\]
if we set
\[
\begin{aligned}
\mathrm{A}'&=cc_0(xx_0+y^2)+dc_0x+d_0cx_0+dd_0,\\
\mathrm{B}'&=ca_0(xx_0+y^2)+a_0dx+cb_0x_0+db_0,\\
\mathrm{C}'&=aa_0(xx_0+y^2)+ba_0x+b_0ax_0+bb_0.
\end{aligned}
\]

We are thus led to a transformation of the complex variable $x$ and the sum $xx_0+y^2$, a substitution we can write as
\[
\tag{S}
\left\{\begin{aligned}
x'&=\frac{ca_0(xx_0+y^2)+a_0dx+cb_0x_0+db_0}{cc_0(xx_0+y^2)+dc_0x+d_0cx_0+dd_0},\\[0.65em]
x'x'_0+y'^2&=\frac{aa_0(xx_0+y^2)+ba_0x+b_0ax_0+bb_0}{cc_0(xx_0+y^2)+dc_0x+d_0cx_0+dd_0}.
\end{aligned}\right.
\]

To a pair of values of the complex quantity $x$ and the positive quantity $y$ these formulas assign a perfectly definite pair of values of $x'$ and $y'$ ($y'$ being positive like $y$). From the very way we arrived at this substitution it is clear that the product of two such substitutions, corresponding to the values $a$, $b$, $c$, $d$ and $a'$, $b'$, $c'$, $d'$ $(ad-bc=a'd'-b'c'=1)$, will again be a substitution of the same kind.

We can give this result a geometric form.
\Folio{451}%
Let $\mathrm{O}\xi$, $\mathrm{O}\eta$, $\mathrm{O}\zeta$ be a system of rectangular axes and consider the \emph{half-space} above the plane of $\xi\eta$ $(\zeta>0)$. To each point $(\xi,\eta,\zeta)$ there corresponds a pair of values of the complex quantity $x$ and the positive quantity $y$ if we set
\[
x=\xi+i\eta,\qquad y=\zeta,
\]
and conversely.

The substitution (S) thus gives a transformation of the half-space into itself. It is entirely analogous to the transformation of the half-plane into itself given by the linear substitution with real coefficients.

Mr.~Poincaré was the first to study this transformation of space. He arrived at it by geometric considerations. It plays an essential part in the theory of Kleinian groups\footnote{H. \textsc{Poincaré}, \emph{Mémoire sur les groupes kleinéens} (\emph{Acta mathematica}, vol.~III).}.

The method we followed to get (S) makes it easy to study the case in which $a$, $b$, $c$, $d$ are four complex integers, that is, of the form $m+ni$ ($m$ and $n$ integers), satisfying the relation
\[
ad-bc=1.
\]

The substitutions $\mathrm{S}$ then form a discontinuous group. For this group we find a \emph{fundamental polyhedron} bounded by the four planes
\[
\xi=\frac{1}{2},\qquad\xi=-\frac{1}{2},\qquad\eta=\frac{1}{2},\qquad\eta=-\frac{1}{2}
\]
and the sphere
\[
\xi^2+\eta^2+\zeta^2=1\,:
\]
this polyhedron is quite analogous to the fundamental triangle we met above. But to pursue this point would take me too far, and I shall simply refer to my article cited above.

\Unit{15.IV}
\begin{headc}
\textbf{IV. --- Map of a surface.}
\end{headc}

\Para{21.} By a \emph{geographical map} of a surface we mean a representation of a surface on a plane such that to every point of the
\Folio{452}%
plane there corresponds a point of the surface. The most interesting maps are those that preserve angles, that is, those in which the angle between any two lines in the plane equals the angle between the corresponding lines on the surface. Under these conditions the infinitely small parts of the surface and of the map are similar.

Let
\[
ds^2=\mathrm{E}\,du^2+2\mathrm{F}\,du\,dv+\mathrm{G}\,dv^2
\]
be the square of the element of arc on the surface. If we express $u$ and $v$ in terms of the rectangular coordinates $\mathrm{X}$ and $\mathrm{Y}$ in the plane of the map, we must have (§~2)
\[
\mathrm{E}\,du^2+2\mathrm{F}\,du\,dv+\mathrm{G}\,dv^2=\lambda(d\mathrm{X}^2+d\mathrm{Y}^2)
\]
an equation which says that the squares of the line elements in the plane and on the surface are proportional. The problem of geographical maps thus comes down to expressing $u$ and $v$ in terms of $\mathrm{X}$ and $\mathrm{Y}$ so that, apart from a factor, the form representing $ds^2$ reduces to $\overline{d\mathrm{X}}^{\,2}+\overline{d\mathrm{Y}}^{\,2}$.

As Lagrange showed, we can make this reduction in infinitely many ways. It is obvious \emph{a priori} that from one map we can derive all the others by applying to it any transformation that preserves angles, the kind of transformation we studied in Section II. To prove that the reduction we have in view is possible, we must rely on the following result, to which we shall have to return in greater detail in the theory of equations of the first order.

Given an expression
\[
\mathrm{P}\,dx+\mathrm{Q}\,dy,
\]
where $\mathrm{P}$ and $\mathrm{Q}$ are arbitrary functions of $x$ and $y$, there is a function $\mu$ of $x$ and $y$ such that
\[
\mu(\mathrm{P}\,dx+\mathrm{Q}\,dy)
\]
is a total differential. For this it is necessary and sufficient that
\[
\mathrm{P}\frac{\partial\mu}{\partial y}-\mathrm{Q}\frac{\partial\mu}{\partial x}+\mu\left(\frac{\partial \mathrm{P}}{\partial y}-\frac{\partial \mathrm{Q}}{\partial x}\right)=0.
\]
\Folio{453}%
We shall have no difficulty in admitting for the moment that there is a function $\mu$ of $x$ and $y$ (indeed, infinitely many) satisfying this single equation. We shall call $\mu$ an integrating factor of the expression $\mathrm{P}\,dx+\mathrm{Q}\,dy$.

With this understood, let us return to
\[
ds^2=\mathrm{E}\,du^2+2\mathrm{F}\,du\,dv+\mathrm{G}\,dv^2\qquad(\mathrm{EG}-\mathrm{F}^2>0).
\]
We can resolve this quadratic form in $du$ and $dv$ into a product of two factors that are conjugate imaginaries. Let
\[
ds^2=(a\,du+b\,dv)(a'\,du+b'\,dv);
\]
then $a$ and $a'$, $b$ and $b'$ are conjugate imaginary functions of the two real variables $u$ and $v$. The expression
\[
a\,du+b\,dv
\]
will have an integrating factor, which we shall write in the form $m+ni$ to bring out its real and imaginary parts. We thus have
\[
(m+ni)(a\,du+b\,dv)=d\mathrm{X}+i\,d\mathrm{Y},
\]
where $\mathrm{X}$ and $\mathrm{Y}$ are certain functions of $u$ and $v$.

Similarly,
\[
(m-ni)(a'\,du+b'\,dv)=d\mathrm{X}-i\,d\mathrm{Y};
\]
and hence
\[
ds^2(m^2+n^2)=d\mathrm{X}^2+d\mathrm{Y}^2.
\]

The two functions $\mathrm{X}$, $\mathrm{Y}$ of $u$, $v$ thus establish the correspondence we sought between the points of the surface and the points of the plane $(\mathrm{X},\mathrm{Y})$.

Since finding the integrating factor generally requires us to integrate an equation of the first order, the calculation above proves only that the reduction is theoretically possible.

\Para{22.} Let us take a few simple examples. Let us set ourselves the problem of making a map of a sphere. Taking its center as origin and denoting by $\psi$ and $\theta$ the longitude and the complement of the latitude of a
\Folio{454}%
point $(x,y,z)$, we have
\[
\begin{aligned}
x&=\mathrm{R}\sin\theta\cos\psi,\\
y&=\mathrm{R}\sin\theta\sin\psi,\\
z&=\mathrm{R}\cos\theta,
\end{aligned}
\]
where $\mathrm{R}$ is the radius of the sphere. We find at once that
\[
ds^2=\mathrm{R}^2(d\theta^2+\sin^2\theta\,d\psi^2).
\]

To bring $ds^2$ to the form $\mu(d\mathrm{X}^2+d\mathrm{Y}^2)$ we can write
\[
ds^2=\mathrm{R}^2\sin^2\theta\left(\frac{d\theta^2}{\sin^2\theta}+d\psi^2\right).
\]

We need then only set
\[
d\mathrm{X}=\frac{d\theta}{\sin\theta},\qquad d\mathrm{Y}=d\psi,
\]
which gives
\[
\mathrm{X}=\log\operatorname{tang}\frac{\theta}{2},\qquad \mathrm{Y}=\psi.
\]

We now have a map in which the parallels and meridians are represented by lines parallel to the coordinate axes. This is \emph{Mercator's map}.

We can construct another map of the sphere as follows. Let us write $ds^2$ in the form
\[
ds^2=4\cos^4\frac{\theta}{2}\left(\frac{\mathrm{R}^2\,d\theta^2}{4\cos^4\dfrac{\theta}{2}}+\mathrm{R}^2\operatorname{tang}^2\frac{\theta}{2}\,d\psi^2\right).
\]

If we set $\rho=\mathrm{R}\operatorname{tang}\dfrac{\theta}{2}$, we shall then have
\[
ds^2=4\cos^4\frac{\theta}{2}(d\rho^2+\rho^2\,d\psi^2).
\]

The quantity in brackets represents the square of the line element in a plane referred to polar coordinates ($\rho$ and $\psi$). Consequently, if we set
\[
\mathrm{X}=\rho\cos\psi,\qquad \mathrm{Y}=\rho\sin\psi,
\]
\Folio{455}%
we shall have
\[
ds^2=4\cos^4\frac{\theta}{2}(d\mathrm{X}^2+d\mathrm{Y}^2),
\]
a form corresponding to a geographical map. It is easy to interpret this result geometrically. Let us take the stereographic projection onto the plane of the equator, with the viewpoint at the south pole of the sphere. If $a$ is the stereographic projection of the point $\mathrm{A}(\theta,\psi)$, we shall obviously have
\[
\mathrm{O}a=\mathrm{R}\operatorname{tang}\frac{\theta}{2}.
\]

The polar coordinates of the point $a$ in the plane are therefore $\mathrm{R}\operatorname{tang}\dfrac{\theta}{2}$ and $\psi$. So the map we have found is simply \emph{the map by stereographic projection}. The preceding calculation leads to the well-known result that this transformation preserves angles.

\Para{23.} Let us finish by making a map of the ellipsoid
\[
\frac{x^2}{a^2}+\frac{y^2}{b^2}+\frac{z^2}{c^2}=1\qquad(a>b>c).
\]

We shall use the elliptic coordinates $\lambda$ and $\mu$ on this surface. The parameter $\lambda$, which we suppose to lie between $-a^2$ and $-b^2$, corresponds to the hyperboloid of two sheets
\[
\frac{x^2}{a^2+\lambda}+\frac{y^2}{b^2+\lambda}+\frac{z^2}{c^2+\lambda}=1.
\]

$\mu$, lying between $-b^2$ and $-c^2$, corresponds to the hyperboloid of one sheet
\[
\frac{x^2}{a^2+\mu}+\frac{y^2}{b^2+\mu}+\frac{z^2}{c^2+\mu}=1.
\]

The three preceding equations give
\[
\begin{aligned}
x^2&=\frac{a^2(a^2+\lambda)(a^2+\mu)}{(a^2-b^2)(a^2-c^2)},\\[0.35em]
y^2&=\frac{b^2(b^2+\lambda)(b^2+\mu)}{(b^2-c^2)(b^2-a^2)},\\[0.35em]
z^2&=\frac{c^2(c^2+\lambda)(c^2+\mu)}{(c^2-a^2)(c^2-b^2)}.
\end{aligned}
\]

\Folio{456}%
Let us calculate
\[
ds^2=dx^2+dy^2+dz^2;
\]
we have
\[
\begin{aligned}
2\frac{dx}{x}&=\frac{d\lambda}{a^2+\lambda}+\frac{d\mu}{a^2+\mu},\\[0.35em]
2\frac{dy}{y}&=\frac{d\lambda}{b^2+\lambda}+\frac{d\mu}{b^2+\mu},\\[0.35em]
2\frac{dz}{z}&=\frac{d\lambda}{c^2+\lambda}+\frac{d\mu}{c^2+\mu}
\end{aligned}
\]
and consequently
\[
4\,ds^2=\mathrm{M}_1\,d\lambda^2+\mathrm{M}_2\,d\mu^2;
\]
where we set
\[
\begin{aligned}
\mathrm{M}_1&=\frac{x^2}{(a^2+\lambda)^2}+\frac{y^2}{(b^2+\lambda)^2}+\frac{z^2}{(c^2+\lambda)^2},\\[0.35em]
\mathrm{M}_2&=\frac{x^2}{(a^2+\mu)^2}+\frac{y^2}{(b^2+\mu)^2}+\frac{z^2}{(c^2+\mu)^2}.
\end{aligned}
\]

To calculate $\mathrm{M}_1$ and $\mathrm{M}_2$ quickly, let us proceed as Jacobi does (\emph{Vorlesungen über Dynamik}). Put
\[
u(t)=1-\frac{x^2}{a^2+t}-\frac{y^2}{b^2+t}-\frac{z^2}{c^2+t},
\]
then we have
\[
\left(\frac{\partial u}{\partial t}\right)_{t=\lambda}=\frac{x^2}{(a^2+\lambda)^2}+\frac{y^2}{(b^2+\lambda)^2}+\frac{z^2}{(c^2+\lambda)^2}=\mathrm{M}_1.
\]

But on the other hand, since $u(t)$ vanishes for $t=0$, $t=\lambda$, $t=\mu$, we can write
\[
u(t)=\frac{t(t-\lambda)(t-\mu)}{(a^2+t)(b^2+t)(c^2+t)},
\]
and so
\[
\left(\frac{\partial u}{\partial t}\right)_{t=\lambda}=\frac{\lambda(\lambda-\mu)}{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}.
\]
Thus
\[
\mathrm{M}_1=\frac{\lambda(\lambda-\mu)}{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)},\qquad
\mathrm{M}_2=\frac{\mu(\mu-\lambda)}{(a^2+\mu)(b^2+\mu)(c^2+\mu)}.
\]

We therefore have
\[
\begin{aligned}
4\,ds^2=(\mu-\lambda)\biggl[&\frac{-\lambda}{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}\,d\lambda^2\\
&+\frac{\mu}{(a^2+\mu)(b^2+\mu)(c^2+\mu)}\,d\mu^2\biggr].
\end{aligned}
\]

\Folio{457}%
This formula gives us a geographical map of the ellipsoid at once. We need only set
\[
\begin{aligned}
\mathrm{X}&=\int\sqrt{\frac{-\lambda}{(a^2+\lambda)(b^2+\lambda)(c^2+\lambda)}}\,d\lambda,\\[0.55em]
\mathrm{Y}&=\int\sqrt{\frac{\mu}{(a^2+\mu)(b^2+\mu)(c^2+\mu)}}\,d\mu.
\end{aligned}
\]

The two systems of lines of curvature of the surface, corresponding to $\lambda=\mathrm{const.}$ and $\mu=\mathrm{const.}$, will be represented on the map by lines parallel to the coordinate axes.

\begin{center}{\small END OF VOLUME I.}\end{center}

\begin{center}{\scriptsize 16941\qquad Paris. --- Printed by \textsc{Gauthier-Villars et Fils}, quai des Grands-Augustins 55.}\end{center}

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Each entry leads to the page of the print on which the term is explained or first stands, in both texts. The two numbers on the right are pages of this reader. The line below names works in English that use the term; they are listed \Go{sources}{at the end}. Where no work is named, the word is ordinary mathematical English. ``Our own rendering'' means that we found no established English word. \par\smallskip
\noindent Most of these words had their English form by 1910, in Hedrick's translation of Goursat's \emph{Cours d'analyse} and in the books of Eisenhart, Jessop and Salmon on geometry. Chlee, who translated this volume before us, is named beside the words that the two translations share. Where Chlee has another word, it is given.\par
\par\medskip
\TermHeading
\Subhead{Integrals}\Rule
\TermRow{1}{oscillation}{oscillation}{f-2}{\Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}; the difference between the greatest and the least value in an interval}
\TermRow{2}{loi, mode de subdivision}{rule of subdivision}{f-3}{our own rendering; Chlee: \emph{subdivision law}, \emph{subdivision method}}
\TermRow{3}{intégrale définie; intégrale indéfinie}{definite integral; indefinite integral}{f-vii}{\Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}}
\TermRow{4}{sous le signe somme}{under the integral sign}{f-vii}{\Go{ref-2}{Goursat I}, \Go{ref-17}{Kellogg}, \Go{ref-1}{Chlee}}
\TermRow{5}{limite supérieure}{upper limit; upper bound}{f-8}{\Go{ref-2}{Goursat I}, \Go{ref-4}{Whittaker--Watson}; of an integral, of a set of values}
\TermRow{6}{théorème des accroissements finis}{mean value theorem}{f-9}{\Go{ref-2}{Goursat I}; Goursat: \emph{law of the mean}; Chlee: \emph{theorem of finite increments}}
\TermRow{7}{détermination}{branch, value}{f-9}{our own rendering; one of the values of a function that has several; Chlee: \emph{determination}}
\TermRow{8}{transcendante}{transcendental function}{f-13}{\Go{ref-4}{Whittaker--Watson}, \Go{ref-5}{Forsyth 1893}, \Go{ref-2}{Goursat I}; Picard uses the adjective as a noun}
\TermRow{9}{champ d'intégration}{region of integration}{f-32}{\Go{ref-17}{Kellogg}; Goursat and Chlee: \emph{field of integration}}
\TermRow{10}{intégrale curviligne}{curvilinear integral}{f-70}{\Go{ref-2}{Goursat I}, \Go{ref-10}{Harkness--Morley 1893}, \Go{ref-12}{Hancock 1910}, \Go{ref-1}{Chlee}; now also \emph{line integral}}
\TermRow{11}{contour fermé}{closed contour}{f-vii}{\Go{ref-2}{Goursat I}, \Go{ref-6}{Forsyth IV}, \Go{ref-1}{Chlee}}
\TermRow{12}{sens positif}{positive sense}{f-78}{\Go{ref-2}{Goursat I}; the direction in which a contour is described; Chlee: \emph{positive direction}}
\TermRow{13}{sens direct}{direct sense}{f-118}{\Go{ref-10}{Harkness--Morley 1893}; from left to right for an observer who stands along the normal; in the plane it is the positive sense, from $OX$ to $OY$}
\TermRow{14}{méthode des variations}{method of variations}{f-74}{\Go{ref-1}{Chlee}; now \emph{calculus of variations}}
\TermRow{15}{intégrale double; intégrale triple}{double integral; triple integral}{f-vii}{\Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}}
\TermRow{16}{intégrale de surface}{surface integral}{f-113}{\Go{ref-2}{Goursat I}, \Go{ref-17}{Kellogg}, \Go{ref-1}{Chlee}}
\TermRow{17}{qui n'a qu'un côté}{having only one side}{f-111}{of a surface, now \emph{one-sided}; Picard makes a Möbius strip out of paper}
\TermRow{18}{contour apparent}{apparent contour}{f-130}{\Go{ref-21}{Smith}, \Go{ref-1}{Chlee}; the outline of a surface that is projected on a plane}
\TermRow{19}{angle solide}{solid angle}{f-121}{\Go{ref-17}{Kellogg}, \Go{ref-1}{Chlee}}
\TermRow{20}{déterminant fonctionnel}{functional determinant}{f-86}{\Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}; the Jacobian}
\TermRow{21}{différentielle totale exacte}{exact total differential}{f-309}{\Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}; Goursat has \emph{exact} and \emph{total differential}}
\TermRow{22}{formule de Stokes; théorème de Green}{Stokes' formula; Green's theorem}{f-120}{\Go{ref-17}{Kellogg}, \Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}}
\TermRow{23}{multiplicité}{manifold}{f-129}{\Go{ref-7}{Birkhoff}, \Go{ref-13}{Klein}; Chlee: \emph{multiplicity}}
\Subhead{Rational and algebraic functions}\Rule
\TermRow{24}{fraction rationnelle}{rational fraction}{f-vii}{\Go{ref-10}{Harkness--Morley 1893}, \Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}}
\TermRow{25}{fractions simples; éléments simples}{partial fractions; simple elements}{f-43}{\Go{ref-19}{Greenhill}, \Go{ref-2}{Goursat I}, \Go{ref-3}{Goursat II}; Chlee has \emph{simple elements} for both, sometimes \emph{simple fractions}}
\TermRow{26}{courbe unicursale}{unicursal curve}{f-304}{\Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}; a curve whose points are rational functions of a parameter}
\TermRow{27}{intégrale hyperelliptique}{hyperelliptic integral}{f-42}{\Go{ref-18}{Baker 1897}, \Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}}
\TermRow{28}{intégrale de première, de seconde, de troisième espèce}{integral of the first, of the second, of the third kind}{f-45}{\Go{ref-10}{Harkness--Morley 1893}, \Go{ref-3}{Goursat II}, \Go{ref-1}{Chlee}}
\TermRow{29}{intégrale abélienne}{Abelian integral}{f-50}{\Go{ref-10}{Harkness--Morley 1893}, \Go{ref-18}{Baker 1897}, \Go{ref-2}{Goursat I}}
\TermRow{30}{racines communes}{common roots}{f-85}{\Go{ref-20}{Burnside--Panton}, \Go{ref-1}{Chlee}; of two or more equations}
\Subhead{Laplace's equation and potential}\Rule
\TermRow{31}{équation de Laplace}{Laplace's equation}{f-141}{\Go{ref-17}{Kellogg}, \Go{ref-4}{Whittaker--Watson}, \Go{ref-1}{Chlee}}
\TermRow{32}{principe de Dirichlet; problème de Dirichlet}{Dirichlet's principle; Dirichlet problem}{f-141}{\Go{ref-17}{Kellogg}, \Go{ref-1}{Chlee}}
\TermRow{33}{intégrale de Gauss}{Gauss's integral}{f-153}{\Go{ref-17}{Kellogg}, \Go{ref-1}{Chlee}}
\TermRow{34}{méthode de la moyenne arithmétique}{method of the arithmetic mean}{f-158}{\Go{ref-17}{Kellogg}, \Go{ref-5}{Forsyth 1893}; Carl Neumann's method for Dirichlet's problem}
\TermRow{35}{surface biétoilée}{doubly starred surface}{f-158}{our own rendering; after Neumann's \emph{zweisternig}: every tangent plane passes through one or the other of two fixed points}
\TermRow{36}{potentiel}{potential}{f-163}{\Go{ref-17}{Kellogg}, \Go{ref-4}{Whittaker--Watson}, \Go{ref-1}{Chlee}}
\TermRow{37}{masse attirante}{attracting mass}{f-163}{\Go{ref-8}{Moulton}, \Go{ref-1}{Chlee}}
\TermRow{38}{couche superficielle}{surface layer}{f-177}{\Go{ref-1}{Chlee}; Kellogg: \emph{surface distribution}}
\TermRow{39}{densité superficielle}{surface density}{f-178}{\Go{ref-17}{Kellogg}, \Go{ref-1}{Chlee}}
\TermRow{40}{surface de niveau}{level surface}{f-179}{\Go{ref-8}{Moulton}, \Go{ref-1}{Chlee}; the potential is constant on it; Kellogg: \emph{equipotential surface}}
\TermRow{41}{ellipsoïdes homothétiques}{homothetic ellipsoids}{f-187}{\Go{ref-17}{Kellogg}, \Go{ref-1}{Chlee}; of the same shape, and placed alike}
\TermRow{42}{surfaces homofocales du second degré}{confocal quadrics}{f-398}{\Go{ref-14}{Eisenhart}, \Go{ref-4}{Whittaker--Watson}, \Go{ref-21}{Smith}, \Go{ref-15}{Salmon}; Chlee: \emph{homofocal surfaces}}
\Subhead{Series}\Rule
\TermRow{43}{série uniformément convergente}{uniformly convergent series}{f-195}{\Go{ref-11}{Harkness--Morley 1898}, \Go{ref-4}{Whittaker--Watson}, \Go{ref-3}{Goursat II}, \Go{ref-1}{Chlee}}
\TermRow{44}{série absolument convergente}{absolutely convergent series}{f-199}{\Go{ref-4}{Whittaker--Watson}, \Go{ref-10}{Harkness--Morley 1893}, \Go{ref-12}{Hancock 1910}, \Go{ref-1}{Chlee}}
\TermRow{45}{série entière}{power series}{f-202}{\Go{ref-11}{Harkness--Morley 1898}, \Go{ref-2}{Goursat I}, \Go{ref-3}{Goursat II}, \Go{ref-1}{Chlee}}
\TermRow{46}{intervalle de convergence}{interval of convergence}{f-207}{\Go{ref-2}{Goursat I}, \Go{ref-11}{Harkness--Morley 1898}}
\TermRow{47}{intégrale eulérienne de seconde espèce}{Eulerian integral of the second kind}{f-209}{\Go{ref-4}{Whittaker--Watson}, \Go{ref-1}{Chlee}; the gamma function}
\TermRow{48}{suite limitée}{finite sum}{f-35}{our own rendering; a sum that breaks off, in contrast to a series; Chlee: \emph{limited series}, \emph{limited sequence}}
\TermRow{49}{série de Fourier; série trigonométrique}{Fourier series; trigonometric series}{f-216}{\Go{ref-4}{Whittaker--Watson}, \Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}}
\TermRow{50}{fonction à variation limitée}{function of bounded variation}{f-225}{Goursat and Chlee: \emph{of limited variation}}
\TermRow{51}{conditions de Dirichlet}{Dirichlet's conditions}{f-227}{\Go{ref-2}{Goursat I}, \Go{ref-4}{Whittaker--Watson}, \Go{ref-1}{Chlee}; under them the Fourier series represents the function}
\TermRow{52}{intégrale de Poisson}{Poisson integral}{f-248}{\Go{ref-17}{Kellogg}, \Go{ref-10}{Harkness--Morley 1893}, \Go{ref-1}{Chlee}}
\TermRow{53}{représentation approchée}{approximate representation}{f-256}{\Go{ref-1}{Chlee}; of a function by a finite sum}
\TermRow{54}{série à double entrée}{series with two indices}{f-264}{our own rendering; he also says \emph{série double}, double series; Chlee: \emph{double-entry series}}
\TermRow{55}{forme quadratique définie et positive}{positive definite quadratic form}{f-266}{\Go{ref-1}{Chlee}}
\TermRow{56}{fonction thétafuchsienne}{theta-Fuchsian function}{f-288}{\Go{ref-5}{Forsyth 1893}, \Go{ref-9}{Ford}; Poincaré's word}
\Subhead{Curves}\Rule
\TermRow{57}{contact d'ordre $n$}{contact of order $n$}{f-318}{\Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}}
\TermRow{58}{cercle osculateur; plan osculateur; sphère osculatrice}{osculating circle; osculating plane; osculating sphere}{f-296}{\Go{ref-2}{Goursat I}, \Go{ref-14}{Eisenhart}, \Go{ref-1}{Chlee}}
\TermRow{59}{point d'inflexion; point de rebroussement}{point of inflection; cusp}{f-324}{\Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}}
\TermRow{60}{courbure moyenne d'un arc}{average curvature of an arc}{f-328}{\Go{ref-2}{Goursat I}; Chlee: \emph{mean curvature}, which now belongs to surfaces}
\TermRow{61}{développée; développante}{evolute; involute}{f-328}{\Go{ref-2}{Goursat I}, \Go{ref-14}{Eisenhart}, \Go{ref-1}{Chlee}}
\TermRow{62}{point asymptote}{asymptotic point}{f-333}{a spiral winds round it without end}
\TermRow{63}{courbe gauche}{space curve}{f-vii}{\Go{ref-14}{Eisenhart}; Goursat and Chlee: \emph{skew curve}; Eisenhart also: \emph{twisted curve}}
\TermRow{64}{cubique gauche}{twisted cubic}{f-316}{\Go{ref-16}{Jessop}, \Go{ref-14}{Eisenhart}; Goursat and Chlee: \emph{skew cubic}}
\TermRow{65}{point où le plan osculateur est stationnaire}{point where the osculating plane is stationary}{f-341}{\Go{ref-1}{Chlee}; four consecutive points lie in the plane; Salmon: \emph{stationary plane}}
\TermRow{66}{droite polaire}{polar line}{f-344}{\Go{ref-14}{Eisenhart}, \Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}; the intersection of the normal plane with the next one}
\TermRow{67}{coordonnées ponctuelles; coordonnées tangentielles}{point coordinates; tangential coordinates}{f-349}{\Go{ref-16}{Jessop}, \Go{ref-14}{Eisenhart}, \Go{ref-1}{Chlee}; the curve as a set of points; as the envelope of a moving plane}
\TermRow{68}{point stationnaire}{stationary point}{f-349}{\Go{ref-15}{Salmon}, \Go{ref-1}{Chlee}; like a cusp on a plane curve}
\TermRow{69}{sécante double}{bisecant}{f-351}{a line that meets the curve twice; Jessop: \emph{chord}; Chlee: \emph{double secant}}
\TermRow{70}{point double apparent}{apparent double point}{f-351}{\Go{ref-15}{Salmon}, \Go{ref-16}{Jessop}, \Go{ref-1}{Chlee}; two branches seem to cross there when the curve is seen from a given point}
\TermRow{71}{rang; classe}{rank; class}{f-351}{\Go{ref-16}{Jessop}, \Go{ref-15}{Salmon}, \Go{ref-1}{Chlee}; of a space curve: the degree of the surface of its tangents; the number of its osculating planes through a point}
\TermRow{72}{rayon de courbure; torsion}{radius of curvature; torsion}{f-360}{\Go{ref-2}{Goursat I}, \Go{ref-14}{Eisenhart}, \Go{ref-1}{Chlee}}
\TermRow{73}{normale principale; binormale}{principal normal; binormal}{f-361}{\Go{ref-14}{Eisenhart}, \Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}}
\TermRow{74}{surface polaire}{polar surface}{f-372}{\Go{ref-1}{Chlee}; the envelope of the normal planes of a space curve; Eisenhart: \emph{polar developable}}
\TermRow{75}{hélice}{helix}{f-374}{\Go{ref-14}{Eisenhart}, \Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}; a curve whose tangents make a constant angle with a fixed direction}
\TermRow{76}{courbure géodésique}{geodesic curvature}{f-377}{\Go{ref-14}{Eisenhart}, \Go{ref-1}{Chlee}}
\TermRow{77}{chaînette}{catenary}{f-424}{\Go{ref-2}{Goursat I}, \Go{ref-14}{Eisenhart}, \Go{ref-1}{Chlee}}
\Subhead{Surfaces}\Rule
\TermRow{78}{enveloppe}{envelope}{f-289}{\Go{ref-2}{Goursat I}, \Go{ref-14}{Eisenhart}, \Go{ref-16}{Jessop}, \Go{ref-1}{Chlee}}
\TermRow{79}{caractéristique}{characteristic}{f-291}{\Go{ref-14}{Eisenhart}, \Go{ref-1}{Chlee}; the curve in which a surface of the family touches the envelope}
\TermRow{80}{surface développable}{developable surface}{f-295}{\Go{ref-14}{Eisenhart}, \Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}}
\TermRow{81}{arête de rebroussement}{cuspidal edge}{f-298}{\Go{ref-15}{Salmon}, \Go{ref-16}{Jessop}, \Go{ref-1}{Chlee}; the curve that the generators of a developable surface touch; the plane sections have a cusp there. Goursat and Eisenhart: \emph{edge of regression}}
\TermRow{82}{surface réglée}{ruled surface}{f-301}{\Go{ref-14}{Eisenhart}, \Go{ref-16}{Jessop}, \Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}}
\TermRow{83}{génératrice}{generator}{f-295}{\Go{ref-14}{Eisenhart}, \Go{ref-16}{Jessop}, \Go{ref-2}{Goursat I}; the straight line that describes a ruled surface; Chlee: \emph{generatrix}}
\TermRow{84}{courbe double}{double curve}{f-304}{\Go{ref-16}{Jessop}, \Go{ref-15}{Salmon}, \Go{ref-1}{Chlee}; along it two sheets of a surface cross}
\TermRow{85}{conoïde; plan directeur}{conoid; director plane}{f-408}{\Go{ref-2}{Goursat I}, \Go{ref-14}{Eisenhart}; the generators are parallel to the director plane; Goursat and Salmon: \emph{directing plane}}
\TermRow{86}{nappe}{sheet}{f-304}{\Go{ref-14}{Eisenhart}, \Go{ref-17}{Kellogg}, \Go{ref-1}{Chlee}}
\TermRow{87}{section normale}{normal section}{f-381}{\Go{ref-2}{Goursat I}, \Go{ref-14}{Eisenhart}, \Go{ref-1}{Chlee}}
\TermRow{88}{rayons de courbure principaux}{principal radii of curvature}{f-383}{\Go{ref-14}{Eisenhart}, \Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}}
\TermRow{89}{ombilic}{umbilic}{f-384}{\Go{ref-2}{Goursat I}; a point where all normal sections have the same curvature; Eisenhart: \emph{umbilical point}}
\TermRow{90}{à courbures opposées}{with opposite curvatures}{f-384}{\Go{ref-1}{Chlee}; the surface lies on both sides of its tangent plane, like a saddle}
\TermRow{91}{tangentes principales}{principal tangents}{f-385}{\Go{ref-16}{Jessop}, \Go{ref-1}{Chlee}; the tangents of the asymptotic lines, now \emph{asymptotic directions}}
\TermRow{92}{ligne de courbure}{line of curvature}{f-388}{\Go{ref-14}{Eisenhart}, \Go{ref-2}{Goursat I}, \Go{ref-16}{Jessop}, \Go{ref-1}{Chlee}}
\TermRow{93}{trajectoire orthogonale}{orthogonal trajectory}{f-393}{\Go{ref-14}{Eisenhart}, \Go{ref-1}{Chlee}}
\TermRow{94}{système triple orthogonal}{triply orthogonal system}{f-395}{\Go{ref-2}{Goursat I}, \Go{ref-14}{Eisenhart}}
\TermRow{95}{surface canal}{canal surface}{f-400}{\Go{ref-14}{Eisenhart}, \Go{ref-1}{Chlee}; the envelope of a moving sphere of constant radius}
\TermRow{96}{conique focale}{focal conic}{f-403}{\Go{ref-14}{Eisenhart}, \Go{ref-21}{Smith}, \Go{ref-1}{Chlee}; the vertices of the cones of revolution through a conic lie on it}
\TermRow{97}{cyclide de Dupin}{Dupin's cyclide}{f-403}{\Go{ref-14}{Eisenhart}, \Go{ref-16}{Jessop}, \Go{ref-13}{Klein}, \Go{ref-1}{Chlee}}
\TermRow{98}{ligne asymptotique}{asymptotic line}{f-404}{\Go{ref-14}{Eisenhart}, \Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}}
\TermRow{99}{surface tétraédrale}{tetrahedral surface}{f-409}{\Go{ref-14}{Eisenhart}, \Go{ref-1}{Chlee}}
\TermRow{100}{rapport anharmonique}{cross ratio}{f-411}{\Go{ref-14}{Eisenhart}, \Go{ref-9}{Ford}; Chlee and older books: \emph{anharmonic ratio}}
\TermRow{101}{surfaces applicables}{applicable surfaces}{f-423}{\Go{ref-14}{Eisenhart}, \Go{ref-1}{Chlee}; they can be bent into one another without stretching}
\TermRow{102}{hélicoïde gauche à plan directeur}{right helicoid}{f-423}{\Go{ref-14}{Eisenhart}; word for word \emph{a skew helicoid with a director plane}: the normals of a cylinder along a helix}
\Subhead{Lines in space}\Rule
\TermRow{103}{congruence de droites}{congruence of straight lines}{f-305}{\Go{ref-16}{Jessop}, \Go{ref-14}{Eisenhart}; the lines depend on two parameters; Goursat: \emph{line congruence}; Chlee: \emph{congruence of lines}}
\TermRow{104}{foyer}{focus}{f-307}{\Go{ref-1}{Chlee}; of a generator in a congruence, of a plane in a linear complex; Jessop and Eisenhart: \emph{focal point}}
\TermRow{105}{surface focale}{focal surface}{f-307}{\Go{ref-14}{Eisenhart}, \Go{ref-16}{Jessop}, \Go{ref-2}{Goursat I}, \Go{ref-1}{Chlee}}
\TermRow{106}{droite singulière; surface des singularités}{singular line; surface of singularities}{f-312}{\Go{ref-16}{Jessop}, \Go{ref-1}{Chlee}; of a complex; Jessop: \emph{singular line}, \emph{singular surface}}
\TermRow{107}{complexe linéaire}{linear complex}{f-314}{\Go{ref-16}{Jessop}, \Go{ref-1}{Chlee}; the lines whose coordinates satisfy one linear equation}
\TermRow{108}{pôle; plan polaire}{pole; polar plane}{f-314}{\Go{ref-16}{Jessop}, \Go{ref-1}{Chlee}; in a linear complex}
\TermRow{109}{droites conjuguées}{conjugate lines}{f-314}{\Go{ref-16}{Jessop}, \Go{ref-1}{Chlee}; in a linear complex; Jessop mostly: \emph{polar lines}}
\TermRow{110}{mouvement hélicoïdal}{screw motion}{f-315}{\Go{ref-16}{Jessop}; a rotation about an axis with a translation along it; Eisenhart: \emph{helicoidal motion}}
\Subhead{Transformations, groups and maps}\Rule
\TermRow{111}{transformation homographique; substitution linéaire}{homographic transformation; linear substitution}{f-51}{\Go{ref-5}{Forsyth 1893}, \Go{ref-6}{Forsyth IV}, \Go{ref-1}{Chlee}; now \emph{projective transformation}, \emph{Möbius transformation}}
\TermRow{112}{représentation conforme}{conformal representation}{f-431}{\Go{ref-5}{Forsyth 1893}, \Go{ref-14}{Eisenhart}, \Go{ref-3}{Goursat II}, \Go{ref-1}{Chlee}; now \emph{conformal map}}
\TermRow{113}{courbes isothermes}{isothermal curves}{f-433}{\Go{ref-14}{Eisenhart}, \Go{ref-1}{Chlee}; Eisenhart: \emph{isothermic}}
\TermRow{114}{homothétie}{homothety}{f-437}{every distance from a fixed point grows in the same ratio}
\TermRow{115}{transformation par rayons vecteurs réciproques}{inversion}{f-437}{\Go{ref-14}{Eisenhart}, \Go{ref-5}{Forsyth 1893}; word for word \emph{transformation by reciprocal radius vectors}: $\mathrm{R}r=1$}
\TermRow{116}{groupe discontinu}{discontinuous group}{f-440}{\Go{ref-5}{Forsyth 1893}, \Go{ref-9}{Ford}, \Go{ref-1}{Chlee}}
\TermRow{117}{groupe fuchsien; groupe kleinéen}{Fuchsian group; Kleinian group}{f-440}{\Go{ref-5}{Forsyth 1893}, \Go{ref-9}{Ford}, \Go{ref-1}{Chlee}}
\TermRow{118}{forme quadratique réduite}{reduced quadratic form}{f-442}{\Go{ref-22}{Mathews}, \Go{ref-21}{Smith}, \Go{ref-1}{Chlee}}
\TermRow{119}{triangle fondamental}{fundamental triangle}{f-448}{\Go{ref-22}{Mathews}, \Go{ref-1}{Chlee}; no two points in it correspond to each other; Ford: \emph{fundamental region}}
\TermRow{120}{carte géographique}{geographical map}{f-451}{\Go{ref-1}{Chlee}}
\TermRow{121}{facteur intégrant}{integrating factor}{f-453}{\Go{ref-14}{Eisenhart}, \Go{ref-1}{Chlee}}
\TermRow{122}{projection stéréographique}{stereographic projection}{f-455}{\Go{ref-14}{Eisenhart}, \Go{ref-5}{Forsyth 1893}, \Go{ref-3}{Goursat II}, \Go{ref-1}{Chlee}}
\Subhead{Ways of speaking}\Rule
\TermRow{123}{premier membre; second membre}{left-hand side; right-hand side}{f-8}{\Go{ref-2}{Goursat I}, \Go{ref-4}{Whittaker--Watson}; Chlee: \emph{first member}, \emph{right-hand side}}
\TermRow{124}{module}{absolute value}{f-36}{\Go{ref-4}{Whittaker--Watson}, \Go{ref-3}{Goursat II}, \Go{ref-10}{Harkness--Morley 1893}; of a complex number, which Picard keeps apart from the \emph{valeur absolue} of a real one; also \emph{modulus}, as Chlee has it}
\TermRow{125}{géomètre}{mathematician}{f-50}{the French word of that time for every mathematician; Chlee: \emph{geometer}}
\TermRow{126}{pour fixer les idées}{to be definite, for definiteness}{f-2}{}
\TermRow{127}{tang; arc tang}{tang; arc tang}{f-9}{his way of writing the tangent and its inverse}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the signs of the print. This page explains those that are no longer used, or that have a meaning of their own in this book. The links on the right open the page on which a sign is introduced or first stands.\par
\Subhead{Conventions of this edition}
\noindent The notes at the foot of the page are numbered through the volume; the print numbers them on every page. The title pages keep the wording of the print. Titles of works stay in their own language in the translation. The figures are drawn anew after the print. A small circle in the French text marks a \Go{misprints}{misprint of the print}. A small dot, in both texts, marks a place on which there is a remark.\par
\Subhead{How the book refers to itself}
\KSym{21}{\S~3, \quad (6), \quad \emph{fig.}~15}{The numbered paragraphs and the formulas are counted anew in every chapter. \S~3 is paragraph~3 of the same chapter; for another chapter the number of the chapter is given. The figures are counted through the volume.}
\Subhead{Values, limits and derivatives}
\KSym{5}{$\lvert a\rvert, \quad \operatorname{mod}\mathrm{I}$}{The absolute value of a real quantity, and of a complex one. The letters mod stand for the French \emph{module}, modulus (\Go{e-f-36}{p.~36}).}
\KSym{15}{$1.2\ldots n$}{The product of the numbers from $1$ to $n$, now written $n!$.}
\KSym{15}{$\left[\,f(x)\,\right]_a^b$}{The difference $f(b)-f(a)$.}
\KSym{30}{$f'_\alpha(x,\alpha), \quad f''_{\alpha^2}(x,\alpha)$}{The first and the second partial derivative with respect to $\alpha$.}
\KSym{66}{$\tang x, \quad \arctang x$}{The tangent and the inverse tangent. Many-valued functions such as $\arctang x$ have several branches; which one is meant is said each time (\Go{e-f-9}{p.~9}).}
\Subhead{Integrals}
\KSym{71}{$\int_{\mathrm{C}} \mathrm{P}\,dx+\mathrm{Q}\,dy$}{The integral along the curve $\mathrm{C}$, in the direction in which the curve is described. The positive direction is defined on \Go{e-f-78}{p.~78}.}
\KSym{109}{$\dfrac{\mathrm{D}(x,y)}{\mathrm{D}(u,v)}$}{The functional determinant of $x$ and $y$ with respect to $u$ and $v$, now the Jacobian. On \Go{e-f-99}{pp.~99}--101 $\mathrm{D}$ alone stands for it.}
\KSym{101}{$\varepsilon=\pm1$}{In a change of variables, the sign that makes the new element of area positive. Elsewhere $\varepsilon$ is a small positive quantity.}
\KSym{138}{$\dfrac{d\mathrm{V}}{dn}$}{The derivative of $\mathrm{V}$ in the direction $n$, as a rule that of the normal to a surface.}
\KSym{139}{$\Delta\mathrm{V}$}{The sum of the three second derivatives $\frac{\partial^2\mathrm{V}}{\partial x^2}+\frac{\partial^2\mathrm{V}}{\partial y^2}+\frac{\partial^2\mathrm{V}}{\partial z^2}$, now the Laplacian. On p.~33 and in other places $\Delta$ stands for an increment.}
\Subhead{Curves and surfaces}
\KSym{71}{$\widehat{\alpha\beta}, \quad \overline{ab}$}{An arc of a curve, and the length of a segment (\Go{e-f-96}{p.~96}).}
\KSym{107}{$p, \quad q$}{The partial derivatives of $z$ as a function of $x$ and $y$: $p=\frac{\partial z}{\partial x}$, $q=\frac{\partial z}{\partial y}$.}
\KSym{296}{$r, \quad s, \quad t$}{The second derivatives $\frac{\partial^2z}{\partial x^2}$, $\frac{\partial^2z}{\partial x\,\partial y}$, $\frac{\partial^2z}{\partial y^2}$. A developable surface satisfies $rt-s^2=0$.}
\KSym{420}{$ds^2=\mathrm{E}\,du^2+2\mathrm{F}\,du\,dv+\mathrm{G}\,dv^2$}{The square of the element of arc on a surface whose points depend on the parameters $u$ and $v$.}

\clearpage\Drop{misprints}{0}{Misprints of the print}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints of the print}
\noindent The French text follows the print, misprints included; it was compared with photographs of the print twice. A small circle in the text marks a misprint and leads to this list. The translation gives the corrected reading. The right reading comes from a calculation, from the same formula elsewhere in the book or from the sentence itself; the last column says which, where it is not obvious. The spelling of the time is no misprint.\par\medskip
\MisHeading
\Mis{p917a}{toc}{contents}{intégales}{intégrales}{spelling}
\Mis{p918a}{toc}{contents}{\textsc{intégrations}}{\textsc{intégration}}{the title on p.~195 has the singular}
\Mis{p918b}{toc}{contents}{convergence conforme}{convergence uniforme}{the heading on p.~227 has the right word}
\Mis{p918c}{toc}{contents}{221}{227}{the section begins on p.~227}
\Mis{p919a}{toc}{contents}{360}{365}{the section begins on p.~365}
\Mis{p919b}{toc}{contents}{Meunier}{Meusnier}{the name of the mathematician; right on p.~380}
\Mis{p919c}{toc}{contents}{Joachimstal}{Joachimsthal}{the name of the mathematician; so on pp.~394 and 399 too}
\Mis{p9a}{f-9}{p.~9}{recontrent}{rencontrent}{spelling}
\Mis{p10a}{f-10}{p.~10}{$(x_{i+1}-x_1)$}{$(x_{i+1}-x_i)$}{the $i$-th interval, as in the sum above}
\Mis{p12a}{f-12}{p.~12}{$\psi^2(t)$}{$\psi'^2(t)$}{the prime is missing; the sum before has it}
\Mis{p13a}{f-13}{p.~13}{$4\mathrm{R}^2\sin^2\frac{\theta}{2}\,d\theta$}{$4\mathrm{R}^2\sin^2\frac{\theta}{2}\,d\theta^2$}{this is $ds^2$; the next line gives $ds$}
\Mis{p14a}{f-14}{p.~14}{nützlische}{nützliche}{spelling}
\Mis{p29a}{f-29}{p.~29}{IV.}{V.}{the fifth section of the chapter; so in the contents}
\Mis{p30a}{f-30}{p.~30}{l'égalité demandée}{l'inégalité demandée}{what is asked for is that the difference be less than $\varepsilon$ in absolute value}
\Mis{p32a}{f-32}{p.~32}{$\sqrt{x(x-\alpha)}$}{$\sqrt{x(\alpha-x)}$}{between the limits $x(x-\alpha)$ is negative}
\Mis{p34a}{f-34}{p.~34}{§ 17}{§ 16}{the curve whose areas give an alternating series is in § 16}
\Mis{p36a}{f-36}{p.~36}{extention}{extension}{spelling}
\Mis{p36b}{f-36}{p.~36}{$\int_a^b\psi(x)$}{$\int_a^b\psi(x)\,dx$}{the differential is missing}
\Mis{p45a}{f-45}{p.~45}{§ 16}{§ 15}{the theorem on an infinite limit of integration is in § 15}
\Mis{p45b}{f-45}{p.~45}{le premier cas}{le second cas}{what follows supposes that $\mathrm{R}(a)$ is not zero; the case $\mathrm{R}(a)=0$ comes after it}
\Mis{p50a}{f-50}{p.~50}{$a_0x^4+a_1x^2+a^2$, twice}{$a_0x^4+a_1x^2+a_2$}{$\mathrm{R}(x)=a_0x^4+a_1x^2+a_2$}
\Mis{p50b}{f-50}{p.~50}{étant un polynôme}{$f$ étant un polynôme}{the letter is missing}
\Mis{p53a}{f-53}{p.~53}{$-m+2\ge m-1$}{$p-m+2\ge m-1$}{$\lambda$ has the degree $p-m+2$; so $p\ge2m-3$}
\Mis{p54a}{f-54}{p.~54}{les coordonnées}{les ordonnées}{all these points have the abscissa $a$}
\Mis{p56a}{f-56}{p.~56}{Placons}{Plaçons}{cedilla}
\Mis{p57a}{f-57}{p.~57}{$(y-y_2)(y-y_{m-1})$}{$(y-y_2)\cdots(y-y_{m-1})$}{all factors from $y_1$ to $y_{m-1}$; (11) has the dots}
\Mis{p61a}{f-61}{p.~61}{$r(y_1]$}{$r(y_1)$}{bracket}
\Mis{p68a}{f-68}{p.~68}{$\cot^n x=\sum\ldots$}{$\cot^n x=\mathrm{C}+\sum\ldots$}{the formula for $\cot^2x$ just above has the constant $-1$; the formula on the next page has the constant $\mathrm{C}$}
\Mis{p75a}{f-75}{p.~75}{la variation de $\delta \mathrm{I}$}{la variation $\delta \mathrm{I}$}{$\delta \mathrm{I}$ is itself the variation of $\mathrm{I}$}
\Mis{p75b}{f-75}{p.~75}{$\varphi(x)\,dx$}{$(x-a)(x-a')\varphi(x)\,dx$}{$\delta y$ is equal to $(x-a)(x-a')\varphi(x)\,\delta\alpha$}
\Mis{p76a}{f-76}{p.~76}{$\varphi(x)$}{$(x-a)(x-a')\varphi(x)$}{the same as on p. 75}
\Mis{p76b}{f-76}{p.~76}{$\delta \mathrm{Q}=\frac{\partial \mathrm{P}}{\partial x}\delta x$}{$\delta \mathrm{Q}=\frac{\partial \mathrm{Q}}{\partial x}\delta x$}{differential of $\mathrm{Q}$}
\Mis{p77a}{f-77}{p.~77}{$\frac{\partial \mathrm{P}}{\partial x}$ and $\frac{\partial \mathrm{Q}}{\partial y}$, three times}{$\frac{\partial \mathrm{P}}{\partial y}$ and $\frac{\partial \mathrm{Q}}{\partial x}$}{the condition is the one found on p. 76}
\Mis{p81a}{f-81}{p.~81}{; Puis, pour aller}{; puis, pour aller}{capital after a semicolon}
\Mis{p88a}{f-88}{p.~88}{$x_{n-1}\mathrm{X},\ y_{p-1}\mathrm{Y}$}{$x_{n-1},\ \mathrm{X},\ y_{p-1},\ \mathrm{Y}$}{a comma is missing in each line}
\Mis{p98a}{f-98}{p.~98}{$y_1>y_2$}{$y_1<y_2$}{the limits run from $y_1$ up to $y_2$, as $x_1<x_2$ before}
\Mis{p102a}{f-102}{p.~102}{une valeur fixe de $\alpha$}{une valeur fixe de $\beta$}{a curve $\alpha$ has a fixed $\alpha$, a curve $\beta$ a fixed $\beta$}
\Mis{p104a}{f-104}{p.~104}{de coordonnées}{d'ordonnées}{both points have the abscissa $x$}
\Mis{p131a}{f-131}{p.~131}{auss}{aussi}{last letter missing}
\Mis{p149a}{f-149}{p.~149}{$\frac{\cos\varphi}{r_2}$}{$\frac{\cos\varphi}{r^2}$}{exponent}
\Mis{p158a}{f-158}{p.~158}{Newtonische potential}{Newton'sche Potential}{the title of Neumann's book}
\Mis{p159a}{f-159}{p.~159}{à l'intérieur de $s$}{à l'intérieur de $\mathrm{S}$}{$\mathrm{S}$ is the surface, $s$ a point on it}
\Mis{p160a}{f-160}{p.~160}{ou}{où}{accent}
\Mis{p170a}{f-170}{p.~170}{$\iint\Delta\mathrm{V}\,dx\,dy\,dz$}{$\iiint\Delta\mathrm{V}\,dx\,dy\,dz$}{an integral over the volume}
\Mis{p174a}{f-174}{p.~174}{$\frac{1}{2\pi}$}{$\frac{1}{4\pi}$}{the terms in $\mathrm{E}'$ and $\mathrm{E}''$ cancel; the factor of the line above stays}
\Mis{p187a}{f-187}{p.~187}{$p\alpha\varepsilon\,d\sigma$}{$p\alpha\delta\,d\sigma$}{$\delta$ is the density of the shell, p.~186}
\Mis{p189a}{f-189}{p.~189}{le rayon $r$}{le rayon $r'$}{$r'$ is the radius of the sphere, $r$ the distance in (10)}
\Mis{p197a}{f-197}{p.~197}{elles-même}{elles-mêmes}{plural}
\Mis{p202a}{f-202}{p.~202}{$a^nx_0^n$}{$a_nx_0^n$}{a coefficient of the series}
\Mis{p228a}{f-228}{p.~228}{formule (6)}{formule (7)}{half the sum of the two limits is formula (7); (6) stands on p.~222}
\Mis{p231a}{f-231}{p.~231}{$a_0=\frac{1}{\pi}\int$}{$a_0=\frac{1}{2\pi}\int$}{by \S~1, p.~216; only so is $a_0=-2\log2$}
\Mis{p231b}{f-231}{p.~231}{$2\frac{(-1)^m}{m}$}{$2\frac{(-1)^{m+1}}{m}$}{the sum must vanish for $x=0$}
\Mis{p234a}{f-234}{p.~234}{$\frac{1}{n}$}{$\frac{1}{m}$}{the index of the coefficients is $m$}
\Mis{p238a}{f-238}{p.~238}{l'un deux}{l'un d'eux}{apostrophe}
\Mis{p254a}{f-254}{p.~254}{où}{ou}{accent}
\Mis{p271a}{f-271}{p.~271}{développpera}{développera}{spelling}
\Mis{p275a}{f-275}{p.~275}{$(2k+1)\pi i$, $(2k'+1)\pi i$}{$(2k+1)\pi$, $(2k'+1)\pi$}{$x''$ and $y''$ are real}
\Mis{p278a}{f-278}{p.~278}{$\frac{2}{\omega}$}{$\frac{1}{\omega}$}{the mean value of $f$ over a period is $\frac{1}{\omega}$}
\Mis{p279a}{f-279}{p.~279}{numerators $\beta$ and $-\beta'$}{numerators $\beta'$ and $-\beta$}{from $u=\alpha x+\beta y$, $v=\alpha'x+\beta'y$; compare $\mathrm{A}$ and $\mathrm{B}$ on p.~280}
\Mis{p293a}{f-293}{p.~293}{$\frac{\partial f}{\partial a}\delta a$}{$\frac{\partial\varphi}{\partial a}\delta a$}{the second line differentiates $\varphi$}
\Mis{p310a}{f-310}{p.~310}{$\frac{\partial a}{\partial q}-\frac{\partial b}{\partial p}$}{$\frac{\partial a}{\partial p}-\frac{\partial b}{\partial q}$}{from the quadratic equation above; only so does it agree with the condition for normals}
\Mis{p319a}{f-319}{p.~319}{$(x'-x^2)$}{$(x'-x)^2$}{the square stands inside the bracket}
\Mis{p338a}{f-338}{p.~338}{$-f''(t_0)$}{$-\frac{1}{1.2}f''(t_0)$}{the coefficient of $(t-t_0)^2$, as for plane curves}
\Mis{p342a}{f-342}{p.~342}{les coordonnées}{les paramètres}{$t+h$ is a value of the parameter $t$, as $\lambda(t+h)$ in the same sentence shows}
\Mis{p342b}{f-342}{p.~342}{\S~6}{\S~5}{the osculating circle as a limit: end of \S~5, p.~325}
\Mis{p345a}{f-345}{p.~345}{conctact}{contact}{spelling}
\Mis{p346a}{f-346}{p.~346}{$\mathrm{B}y$, $\mathrm{B}^2y$}{$\mathrm{B}\,dy$, $\mathrm{B}\,d^2y$}{the letter $d$ is missing twice; equations of the osculating plane, p.~342}
\Mis{p347a}{f-347}{p.~347}{$v_0-v_0$}{$v-v_0$}{the expansion is in $u-u_0$ and $v-v_0$}
\Mis{p355a}{f-355}{p.~355}{\S~24}{\S~25}{Chasles's theorem stands in \S~25, p.~354}
\Mis{p356a}{f-356}{p.~356}{$d^2z\,ax$}{$d^2z\,dx$}{one letter wrong}
\Mis{p356b}{f-356}{p.~356}{$\mathrm{A}\alpha+\mathrm{B}\gamma+\mathrm{C}\gamma$}{$\mathrm{A}\alpha+\mathrm{B}\beta+\mathrm{C}\gamma$}{as in the other two lines}
\Mis{p358a}{f-358}{p.~358}{$\frac{dz\,d^2y-d^2z\,dy}{y}$}{$\frac{d^2z\,dy-dz\,d^2y}{y}$}{sign, from the two relations above; the conclusion stays}
\Mis{p364a}{f-364}{p.~364}{$d^3y\ \ d^3y\ \ d^3z$}{$d^3x\ \ d^3y\ \ d^3z$}{third row of the determinant}
\Mis{p372a}{f-372}{p.~372}{$a_2+b^2$}{$a^2+b^2$}{exponent}
\Mis{p379a}{f-379}{p.~379}{$\frac{d\mathrm{R}}{d\mathrm{S}}$}{$\frac{d\mathrm{R}}{ds}$}{$s$ is the arc}
\Mis{p383a}{f-383}{p.~383}{actes}{axes}{a wrong word}
\Mis{p383b}{f-383}{p.~383}{$\frac{1}{\mathrm{R}_2}=r_2$}{$\frac{1}{\mathrm{R}_2}=t_1$}{the formula above for $\omega=\frac{\pi}{2}$}
\Mis{p386a}{f-386}{p.~386}{$s(1+q^2)-pqs$}{$s(1+q^2)-pqt$}{from the elimination of $d\alpha$, $d\beta$; compare the condition for an umbilic below}
\Mis{p389a}{f-389}{p.~389}{Rodrigue}{Rodrigues}{the name of the mathematician}
\Mis{p390a}{f-390}{p.~390}{Rodrigue}{Rodrigues}{as on p.~389}
\Mis{p394a}{f-394}{p.~394}{Joachimstal, twice}{Joachimsthal}{the name of the mathematician}
\Mis{p399a}{f-399}{p.~399}{Joachimstal}{Joachimsthal}{as on p.~394}
\Mis{p403a}{f-403}{p.~403}{sera un hyperboloïde}{sera sur un hyperboloïde}{a point; compare the clause before}
\Mis{p404a}{f-404}{p.~404}{tangentes}{normales}{as the beginning of \S~20 says}
\Mis{p412a}{f-412}{p.~412}{$d\mu_2$}{$d\mu^2$}{exponent}
\Mis{p417a}{f-417}{p.~417}{$x^2=\mathrm{C}(ct^2-a)$}{$x^2t^2=\mathrm{C}(ct^2-a)$}{put $y=tx$ in the equation before}
\Mis{p417b}{f-417}{p.~417}{$z=\frac{\mathrm{A}_2\lambda+\mathrm{B}_2}{\mathrm{A}\lambda+\mathrm{B}}$}{$y=\frac{\mathrm{A}_2\lambda+\mathrm{B}_2}{\mathrm{A}\lambda+\mathrm{B}}$}{the second of the three coordinates}
\Mis{p418a}{f-418}{p.~418}{poiuts}{points}{a turned letter}
\Mis{p432a}{f-432}{p.~432}{$4(\lambda^2-\mu^2)$}{$(\lambda^2-\mu^2)$}{calculated from $x$ and $y$ above; what follows is not affected}
\Mis{p433a}{f-433}{p.~433}{$\partial\varphi^2$, $\partial\varphi$}{$d\varphi^2$, $d\varphi$}{$\mathrm{V}$ depends on $\varphi$ alone; the line before has $d$}
\Mis{p434a}{f-434}{p.~434}{transforme les angles}{conserve les angles}{(3) preserves angles, p.~432}
\Mis{p436a}{f-436}{p.~436}{$\mathrm{Z}=f(z)$}{$\mathrm{Z}=\mathrm{F}(z)$}{the function is called $\mathrm{F}(z)$ in \S~12}
\Mis{p436b}{f-436}{p.~436}{a substitution}{la substitution}{a letter is missing}
\Mis{p438a}{f-438}{p.~438}{(2)}{(6)}{the equation of the circle is (6)}
\Mis{p453a}{f-453}{p.~453}{$dx-i\,d\mathrm{Y}$}{$d\mathrm{X}-i\,d\mathrm{Y}$}{conjugate of $d\mathrm{X}+i\,d\mathrm{Y}$ above}
\Subhead{Remarks on the content}
\noindent These places stand unchanged in both texts. A small dot in the text leads here.\par\medskip
\Rule
\Rem{p127a}{f-127}{p.~127}{}{Picard took this up himself in the autumn of 1891. In two notes (\emph{Comptes rendus}, 7~September and 16~November) he wrote the exact number of the roots as an integral. Kronecker wrote to him that the solution stood in his own memoir of 1878, and said so in the \emph{Comptes rendus} of 28~December. Picard did not agree, because there the domain has to be divided anew for each system of equations (\href{https://www.numdam.org/item/JMPA_1892_4_8__5_0/}{\emph{Journal de mathématiques pures et appliquées} (4) 8 (1892)}, 5--24, note on p.~6). Cédric Vergnerie has written on this dispute: \emph{Une controverse entre Émile Picard et Leopold Kronecker}, \href{https://doi.org/10.1007/s00407-019-00241-z}{Archive for History of Exact Sciences 74 (2020)}, 131--164. We could not read his article.}
\Rem{p159b}{f-159}{p.~159}{}{$\mathrm{U}-\mathrm{U}_s$ lies between $m-\mathrm{M}$ and $\mathrm{M}-m$. The inequality that follows is right.}
\Rem{p199a}{f-199}{p.~199}{}{The print has no number~4 in this chapter.}
\Rem{p327a}{f-327}{p.~327}{}{The two signs should be exchanged: for $\alpha=1$, $\beta=0$ the formulas give $\beta'=-\lambda$, so that $\lambda=-1$ when $\mathrm{MI}$ has the direction of $\mathrm{O}y$. Formulas (4) are not affected.}
\Rem{p384a}{f-384}{p.~384}{}{It is $\frac{1}{\mathrm{R}}$ that vanishes for $\omega=0$; $\mathrm{R}$ becomes infinite there.}
\clearpage\Drop{sources}{0}{Works cited in the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Works cited in the glossary}
\noindent The numbers after a work lead back to the entries of the glossary that name it.\par\medskip
\GRef{1}{Émile Picard, \emph{Treatise on Analysis, Vol I}, translated by Chlee, 28~August 2025: the earlier translation of this volume.\enspace\href{https://www.scribd.com/document/962782804/Traite-Danalyse-Picard-2}{\sffamily\footnotesize [Online]}\enspace{\sffamily\footnotesize \Go{g-1}{1}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-10}{10}, \Go{g-11}{11}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-18}{18}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-24}{24}, \Go{g-26}{26}, \Go{g-27}{27}, \Go{g-28}{28}, \Go{g-30}{30}, \Go{g-31}{31}, \Go{g-32}{32}, \Go{g-33}{33}, \Go{g-36}{36}, \Go{g-37}{37}, \Go{g-38}{38}, \Go{g-39}{39}, \Go{g-40}{40}, \Go{g-41}{41}, \Go{g-43}{43}, \Go{g-44}{44}, \Go{g-45}{45}, \Go{g-47}{47}, \Go{g-49}{49}, \Go{g-51}{51}, \Go{g-52}{52}, \Go{g-53}{53}, \Go{g-55}{55}, \Go{g-57}{57}, \Go{g-58}{58}, \Go{g-59}{59}, \Go{g-61}{61}, \Go{g-65}{65}, \Go{g-66}{66}, \Go{g-67}{67}, \Go{g-68}{68}, \Go{g-70}{70}, \Go{g-71}{71}, \Go{g-72}{72}, \Go{g-73}{73}, \Go{g-74}{74}, \Go{g-75}{75}, \Go{g-76}{76}, \Go{g-77}{77}, \Go{g-78}{78}, \Go{g-79}{79}, \Go{g-80}{80}, \Go{g-81}{81}, \Go{g-82}{82}, \Go{g-84}{84}, \Go{g-86}{86}, \Go{g-87}{87}, \Go{g-88}{88}, \Go{g-90}{90}, \Go{g-91}{91}, \Go{g-92}{92}, \Go{g-93}{93}, \Go{g-95}{95}, \Go{g-96}{96}, \Go{g-97}{97}, \Go{g-98}{98}, \Go{g-99}{99}, \Go{g-101}{101}, \Go{g-104}{104}, \Go{g-105}{105}, \Go{g-106}{106}, \Go{g-107}{107}, \Go{g-108}{108}, \Go{g-109}{109}, \Go{g-111}{111}, \Go{g-112}{112}, \Go{g-113}{113}, \Go{g-116}{116}, \Go{g-117}{117}, \Go{g-118}{118}, \Go{g-119}{119}, \Go{g-120}{120}, \Go{g-121}{121}, \Go{g-122}{122}}}
\GRef{2}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~I, translated by Earle Raymond Hedrick. Boston: Ginn, 1904.\enspace{\sffamily\footnotesize \Go{g-1}{1}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-8}{8}, \Go{g-10}{10}, \Go{g-11}{11}, \Go{g-12}{12}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-26}{26}, \Go{g-27}{27}, \Go{g-29}{29}, \Go{g-45}{45}, \Go{g-46}{46}, \Go{g-49}{49}, \Go{g-51}{51}, \Go{g-57}{57}, \Go{g-58}{58}, \Go{g-59}{59}, \Go{g-60}{60}, \Go{g-61}{61}, \Go{g-66}{66}, \Go{g-72}{72}, \Go{g-73}{73}, \Go{g-75}{75}, \Go{g-77}{77}, \Go{g-78}{78}, \Go{g-80}{80}, \Go{g-82}{82}, \Go{g-83}{83}, \Go{g-85}{85}, \Go{g-87}{87}, \Go{g-88}{88}, \Go{g-89}{89}, \Go{g-92}{92}, \Go{g-94}{94}, \Go{g-98}{98}, \Go{g-105}{105}, \Go{g-123}{123}}}
\GRef{3}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, translated by Earle Raymond Hedrick and Otto Dunkel. Boston: Ginn, 1916.\enspace{\sffamily\footnotesize \Go{g-25}{25}, \Go{g-28}{28}, \Go{g-43}{43}, \Go{g-45}{45}, \Go{g-112}{112}, \Go{g-122}{122}, \Go{g-124}{124}}}
\GRef{4}{Edmund Taylor Whittaker and George Neville Watson, \emph{A Course of Modern Analysis}, third edition. Cambridge: University Press, 1920.\enspace{\sffamily\footnotesize \Go{g-5}{5}, \Go{g-8}{8}, \Go{g-31}{31}, \Go{g-36}{36}, \Go{g-42}{42}, \Go{g-43}{43}, \Go{g-44}{44}, \Go{g-47}{47}, \Go{g-49}{49}, \Go{g-51}{51}, \Go{g-123}{123}, \Go{g-124}{124}}}
\GRef{5}{Andrew Russell Forsyth, \emph{Theory of Functions of a Complex Variable}. Cambridge: University Press, 1893.\enspace{\sffamily\footnotesize \Go{g-8}{8}, \Go{g-34}{34}, \Go{g-56}{56}, \Go{g-111}{111}, \Go{g-112}{112}, \Go{g-115}{115}, \Go{g-116}{116}, \Go{g-117}{117}, \Go{g-122}{122}}}
\GRef{6}{Andrew Russell Forsyth, \emph{Theory of Differential Equations}, part~III, \emph{Ordinary Linear Equations}, vol.~IV. Cambridge: University Press, 1902.\enspace{\sffamily\footnotesize \Go{g-11}{11}, \Go{g-111}{111}}}
\GRef{7}{George David Birkhoff, \emph{Dynamical Systems}. New York: American Mathematical Society, 1927.\enspace{\sffamily\footnotesize \Go{g-23}{23}}}
\GRef{8}{Forest Ray Moulton, \emph{An Introduction to Celestial Mechanics}, second revised edition. New York: Macmillan, 1914.\enspace{\sffamily\footnotesize \Go{g-37}{37}, \Go{g-40}{40}}}
\GRef{9}{Lester R.~Ford, \emph{An Introduction to the Theory of Automorphic Functions}. London: G.~Bell, 1915.\enspace{\sffamily\footnotesize \Go{g-56}{56}, \Go{g-100}{100}, \Go{g-116}{116}, \Go{g-117}{117}}}
\GRef{10}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions}. New York: Macmillan, 1893.\enspace{\sffamily\footnotesize \Go{g-10}{10}, \Go{g-13}{13}, \Go{g-24}{24}, \Go{g-28}{28}, \Go{g-29}{29}, \Go{g-44}{44}, \Go{g-52}{52}, \Go{g-124}{124}}}
\GRef{11}{James Harkness and Frank Morley, \emph{Introduction to the Theory of Analytic Functions}. New York: Macmillan, 1898.\enspace{\sffamily\footnotesize \Go{g-43}{43}, \Go{g-45}{45}, \Go{g-46}{46}}}
\GRef{12}{Harris Hancock, \emph{Lectures on the Theory of Elliptic Functions}, vol.~I. New York: Wiley, 1910.\enspace{\sffamily\footnotesize \Go{g-10}{10}, \Go{g-44}{44}}}
\GRef{13}{Felix Klein, \emph{The Evanston Colloquium: Lectures on Mathematics}, reported by Alexander Ziwet. New York: Macmillan, 1894.\enspace{\sffamily\footnotesize \Go{g-23}{23}, \Go{g-97}{97}}}
\GRef{14}{Luther Pfahler Eisenhart, \emph{A Treatise on the Differential Geometry of Curves and Surfaces}. Boston: Ginn, 1909.\enspace{\sffamily\footnotesize \Go{g-42}{42}, \Go{g-58}{58}, \Go{g-61}{61}, \Go{g-63}{63}, \Go{g-64}{64}, \Go{g-66}{66}, \Go{g-67}{67}, \Go{g-72}{72}, \Go{g-73}{73}, \Go{g-75}{75}, \Go{g-76}{76}, \Go{g-77}{77}, \Go{g-78}{78}, \Go{g-79}{79}, \Go{g-80}{80}, \Go{g-82}{82}, \Go{g-83}{83}, \Go{g-85}{85}, \Go{g-86}{86}, \Go{g-87}{87}, \Go{g-88}{88}, \Go{g-92}{92}, \Go{g-93}{93}, \Go{g-94}{94}, \Go{g-95}{95}, \Go{g-96}{96}, \Go{g-97}{97}, \Go{g-98}{98}, \Go{g-99}{99}, \Go{g-100}{100}, \Go{g-101}{101}, \Go{g-102}{102}, \Go{g-103}{103}, \Go{g-105}{105}, \Go{g-112}{112}, \Go{g-113}{113}, \Go{g-115}{115}, \Go{g-121}{121}, \Go{g-122}{122}}}
\GRef{15}{George Salmon, \emph{A Treatise on the Analytic Geometry of Three Dimensions}, vol.~II, fifth edition, edited by Reginald A.~P.~Rogers. London: Longmans, Green, 1915.\enspace{\sffamily\footnotesize \Go{g-42}{42}, \Go{g-68}{68}, \Go{g-70}{70}, \Go{g-71}{71}, \Go{g-81}{81}, \Go{g-84}{84}}}
\GRef{16}{C.~M.~Jessop, \emph{A Treatise on the Line Complex}. Cambridge: University Press, 1903.\enspace{\sffamily\footnotesize \Go{g-64}{64}, \Go{g-67}{67}, \Go{g-70}{70}, \Go{g-71}{71}, \Go{g-78}{78}, \Go{g-81}{81}, \Go{g-82}{82}, \Go{g-83}{83}, \Go{g-84}{84}, \Go{g-91}{91}, \Go{g-92}{92}, \Go{g-97}{97}, \Go{g-103}{103}, \Go{g-105}{105}, \Go{g-106}{106}, \Go{g-107}{107}, \Go{g-108}{108}, \Go{g-109}{109}, \Go{g-110}{110}}}
\GRef{17}{Oliver Dimon Kellogg, \emph{Foundations of Potential Theory}. Berlin: Springer, 1929.\enspace{\sffamily\footnotesize \Go{g-4}{4}, \Go{g-9}{9}, \Go{g-16}{16}, \Go{g-19}{19}, \Go{g-22}{22}, \Go{g-31}{31}, \Go{g-32}{32}, \Go{g-33}{33}, \Go{g-34}{34}, \Go{g-36}{36}, \Go{g-39}{39}, \Go{g-41}{41}, \Go{g-52}{52}, \Go{g-86}{86}}}
\GRef{18}{Henry Frederick Baker, \emph{Abel's Theorem and the Allied Theory, including the Theory of the Theta Functions}. Cambridge: University Press, 1897.\enspace{\sffamily\footnotesize \Go{g-27}{27}, \Go{g-29}{29}}}
\GRef{19}{Alfred George Greenhill, \emph{The Applications of Elliptic Functions}. London: Macmillan, 1892.\enspace{\sffamily\footnotesize \Go{g-25}{25}}}
\GRef{20}{William Snow Burnside and Arthur William Panton, \emph{The Theory of Equations}, second edition. Dublin: Hodges, Figgis, 1886.\enspace{\sffamily\footnotesize \Go{g-30}{30}}}
\GRef{21}{Henry John Stephen Smith, \emph{Report on the Theory of Numbers} (1859--1865), in his \emph{Collected Mathematical Papers}, vol.~I. Oxford: Clarendon Press, 1894.\enspace{\sffamily\footnotesize \Go{g-18}{18}, \Go{g-42}{42}, \Go{g-96}{96}, \Go{g-118}{118}}}
\GRef{22}{George Ballard Mathews, \emph{Theory of Numbers}, part~I. Cambridge: Deighton, Bell, 1892.\enspace{\sffamily\footnotesize \Go{g-118}{118}, \Go{g-119}{119}}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This is the whole of the first volume of Émile Picard's \emph{Traité d'analyse}, in French and in English, after the first edition (Paris: Gauthier-Villars et fils, 1891). The work grew out of Picard's lectures at the Paris Faculty of Sciences. Two more volumes on the theory of functions and on differential equations followed; they are not in this edition. Later editions of the first volume were revised.\par

\Subhead{The author}
\noindent Émile Picard was born in Paris on 24~July 1856 and died there on 11~December 1941. He was thirty-four when this volume came out. In the \Go{e-intro}{introduction} he thanks Georges Simart, who went over the manuscript and the proofs.\par

\Subhead{\AtKey{earlier}Earlier translation}
\noindent This volume was translated into English in 2025: Émile Picard, \emph{Treatise on Analysis, Vol I}, translated by Chlee, dated 28~August 2025, 416~pages (\href{https://www.scribd.com/document/962782804/Traite-Danalyse-Picard-2}{Scribd, document 962782804}). It has the same text as this edition, that of 1891, in English alone. We did not know of it when we made ours from the French. On 29~December 2026 the two were laid side by side, sentence by sentence, and where they seemed to say different things, the French decided. In 53 places we then changed our English. Some words are now as Chlee has them, such as \emph{cuspidal edge} (\Go{e-f-298}{p.~298}) and the two \emph{edges} of a cut (\Go{e-f-81}{p.~81}). Elsewhere neither version was easy to understand, and we wrote the sentence anew. Three times the reason was a slip of the print (pp.~\Go{e-f-54}{54}, \Go{e-f-104}{104} and \Go{e-f-342}{342}). The \Go{glossary}{glossary} gives Chlee's word beside ours. This edition also has the French text, to which the English is linked page by page, and a list of the misprints of 1891. Chlee has also translated the second and the third volume (Scribd, documents \href{https://www.scribd.com/document/962782806/Traite-Danalyse-Picard-1}{962782806} and \href{https://www.scribd.com/document/962782787/Traite-Danalyse-Picard}{962782787}). An unfinished Japanese translation of the \emph{Traité} by Toshiya Saitō was printed by the mathematics department of Keio University in 2002 (577~pages, \href{https://ci.nii.ac.jp/ncid/BA57726156}{CiNii BA57726156}); we have not seen it. Many terms have their English form here from Earle Raymond Hedrick's translation of Édouard Goursat's \emph{Cours d'analyse}, which appeared in 1904.\par

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} give the page of every chapter and section in both languages. The words at the head of a page open the same section in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation the number stands beside the line in which the page begins, to within a few words. The \Go{symbols}{guide to the notation} explains Picard's signs, the \Go{glossary}{glossary} his words. The contents printed in the book name some pages and headings differently from the text; both are kept.\par

\Subhead{The French text}
\noindent The text is an AI transcription. It was read against photographs of the print page by page, twice. Mistakes had been put into it on purpose, and the readers were not told; in the second reading they found 459 of 464. Every word was looked up in a French dictionary by a program. The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints}, 95 in all, are listed with their corrections. The 21 figures are drawn anew after the print.\par

\Subhead{The English text}
\noindent The English text is an AI translation, made from the text of this edition. The model was told to imagine the author speaking today: every sentence translated in full and clear at the first reading, the author's images kept, the English as formal as the author meant to sound, and nothing added. The instructions in full are \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/blob/main/editions/picard/how_it_was_made.yaml}{on GitHub}. A program compared the formulas, page marks and notes with the original. The whole translation was then read beside the original, paragraph by paragraph, and corrected. Mistakes had been put in for this reading too: in pp.~1--87 29 of 30 were found, and in the rest of this book and three others 58 of~60.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent Pages 1--87 were transcribed by ChatGPT in June 2026, which also drew Figures 1 and 2; the model was not recorded. OpenAI GPT-6.2 Sol at reasoning effort max transcribed pp.~88--457 on 27~December 2026, in twenty parts, translated them and drew Figures 8 to 21; on the same day it made a new translation of the introduction, the contents and pp.~1--87. OpenAI GPT-6.3 Astra at reasoning effort max (Codex) put the parts together. Claude Sonnet 5.6 at effort medium read the transcription against the print, in twenty runs each time, and Claude Opus 5.5 at effort high decided the doubtful places. Claude Opus 5.5 at effort medium, in five runs, read the English of pp.~88--457 beside the original, Claude Opus 5.6 at effort max that of the opening. Claude Opus 5.6 also compared the English with Chlee's: at effort max the 791 pairs of sentences that a program had marked, at effort medium 1,581 others. In the remaining pairs, about 1,520, the two have nearly the same words; the words that differ were read there as a list.
The translator and the readers noted places where the book itself seemed wrong. Claude Opus 5.5 at effort high looked them up in the photographs, and other runs of Claude Opus 5.5 and 5.6 at effort high tried to refute each correction by calculation. Claude Opus 5.6 at effort max decided what remained, added the misprints it found itself, drew Figures 3 to 7, made the glossary, the guide to the notation and the remarks, and set the reader.\par\smallskip
\noindent The transcription follows the \href{https://archive.org/details/traitdanalyse01pica}{copy of the Boston Public Library}, the second reading the \href{https://archive.org/details/traitedanalyse01picarich}{copy of the University of California}, both at the Internet Archive. The photographs are not reproduced. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/picard}{on GitHub}.\par\smallskip
\noindent The book is in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, drawing, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}